\documentclass[11pt,letterpaper]{article}
\ifdefined\pdfobjcompresslevel\pdfobjcompresslevel=3\relax\pdfcompresslevel=9\relax\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,left=1.02in,right=1.02in,top=.93in,bottom=.97in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{array,booktabs,xcolor}
\usepackage{float,tikz}
\usetikzlibrary{arrows.meta,calc}
\definecolor{deepblue}{HTML}{234967}
\usepackage[colorlinks,linkcolor=deepblue,citecolor=deepblue,urlcolor=deepblue,bookmarksnumbered,bookmarksdepth=2,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Alp\"oge's proof of the generalized Riemann hypothesis for Dirichlet L-functions},
  pdfauthor={Yutian Li}, pdfsubject={A detailed exposition}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\src}[3]{\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/#1.lean\#L#2}{\nolinkurl{#3}}}
\newcommand{\leanproof}[1]{\par\nopagebreak[4]\smallskip\nopagebreak[4]\noindent
  {\footnotesize\raggedright\textit{Lean.}\enspace #1.\nobreak\hfill\qedhere\par}}
\newcommand{\leanref}[1]{\par\nopagebreak[3]\smallskip\noindent
  {\footnotesize\raggedright\textit{Lean.}\enspace #1.\par}\smallskip}

\newcommand{\mathsrc}[3]{\href{https://github.com/leanprover-community/mathlib4/blob/56a005855ea17e0b0958f73ec801ae140b0a1679/#1.lean\#L#2}{\nolinkurl{#3}}}

\newcommand{\Slink}[3]{\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/#1.lean\##2}{#3}}
\newcommand{\Lread}[3]{\Slink{#1}{#2}{#3}}

\newcommand{\thetaLarge}{\operatorname{thetaLarge}}
\newcommand{\thetaSmall}{\operatorname{thetaSmall}}
\newtheorem{checkpointlemma}[theorem]{Lemma}
\newtheorem{checkpointtheorem}[theorem]{Theorem}
\newtheorem{checkpointcorollary}[theorem]{Corollary}
\newtheorem{checkpointproposition}[theorem]{Proposition}
\newcommand{\proofcode}[2]{\par\nopagebreak[3]\smallskip\noindent{\footnotesize\raggedright\textit{Lean#1.}\enspace #2.\nobreak\hfill\qedhere\par}}
\newcommand{\rangeref}[3]{\Slink{#1}{#2}{\nolinkurl{#3} \textup{(#2)}}}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\HS}{\mathrm{HS}}
\newcommand{\sfini}{s_{\mathrm{fin}}}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\codim}{codim}

\numberwithin{equation}{section}
\title{\bfseries Alp\"oge's proof of the generalized Riemann hypothesis\\
for Dirichlet \(L\)-functions\\[0.45em]
{\large\normalfont A detailed exposition}}
\author{Yutian Li\\
  {\small\href{mailto:yutianlee@gmail.com}{\nolinkurl{yutianlee@gmail.com}}}}
\date{\small 28 November 2026}
\makeatletter
\def\ps@grh{\def\@oddhead{\normalfont\footnotesize\itshape\leftmark\hfil}
  \let\@evenhead\@oddhead\def\@oddfoot{\hfil\normalfont\thepage\hfil}
  \let\@evenfoot\@oddfoot
  \def\sectionmark##1{\markboth{\thesection\quad ##1}{}}
  \def\subsectionmark##1{}}
\makeatother
\begin{document}
\maketitle
\vspace{-1.3em}
\begin{abstract}
We present Alp\"oge's proof of the generalized Riemann hypothesis for
Dirichlet \(L\)-functions. Its arithmetic assertion is an upper bound
for a weighted sum of prime powers in a residue class. A quadratic
twist isolates a hypothetical zero in the Mellin transform of this sum.
Landau's theorem on Mellin integrals excludes the zero by the sign of a real residue.
To prove the upper bound, one estimates the Gram determinant of a family
of theta lifts. Divisibility of CM derivatives at finite places gives the
prime sum. Bounds for congruences between Hecke eigenforms control the
denominators in the reverse determinant inequality. At a cutoff \(x\),
the chain contains at least \(\sqrt{x}\) lifts, which gives the exponent
\(1/2\) in the prime-sum bound.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Let \(\chi\) be a Dirichlet character modulo a positive integer \(q\).
Its \(L\)-function is initially defined by
\[
 L(s,\chi)=\sum_{n\ge1}\chi(n)n^{-s},\qquad \Re s>1.
\]
The zeros of its meromorphic continuation govern the error in counting
primes in residue classes modulo \(q\).
The Euler product gives nonvanishing to the right of \(1\). The
functional equation of a primitive character pairs a zero in the
open critical strip at \(s\) with a zero of the conjugate character at \(1-s\). The problem is to exclude zeros in
the intervening half-strip \(1/2<\Re s<1\)
\cite{davenport,dlmf}.

\begin{theorem}[The generalized Riemann hypothesis for Dirichlet characters]
\label{thm:grh}
Let \(\chi\) be any Dirichlet character, including the character of
conductor one. Its meromorphic \(L\)-function has no zero in
\(\Re s>1/2\). Every zero in \(0<\Re s<1\) has real part \(1/2\).
For a principal character the point \(s=1\) is a simple pole.
\end{theorem}

\begin{corollary}[The Riemann hypothesis]\label{cor:rh}
Every zero \(\rho\) of the Riemann zeta function in \(0<\Re\rho<1\)
satisfies \(\Re\rho=\tfrac12\).
\end{corollary}
\begin{proof}
The unique Dirichlet character \(\chi\) modulo \(1\) takes the value \(1\)
at every positive integer. Thus \(L(s,\chi)=\zeta(s)\) for \(\Re s>1\)
by their Dirichlet series, and everywhere by meromorphic continuation.
The result follows from Theorem~\ref{thm:grh}.
\leanproof{\mathsrc{Mathlib/NumberTheory/LSeries/DirichletContinuation}{66}{DirichletCharacter.LFunction_modOne_eq}.
Lean proves \src{Main}{5}{riemannHypothesis} using the functional equation
in \src{New/Main}{47}{New.zeta_zeros_on_line}}
\end{proof}

Levent Alp\"oge obtained this proof with Claude \cite{alpoge}.
Section~\ref{sec:main-proof} gives the proof of Theorem~\ref{thm:grh}.
Its arithmetic input is an upper bound for a prime sum in an imaginary
quadratic field. Odd powers of inert primes have weight two, while split
primes have weight zero. For each rectangle considered below, the same
quadratic field works for every character of the chosen modulus.

\subsection*{The prime sum that detects a zero}
Put \(Q=18480q\) and choose a prime \(d\equiv Q/2-1\pmod Q\).
Write \(\chi_d(n)=(n/d)\) for the Legendre symbol, \(\varphi\) for
Euler's function, and \(\Lambda\) for the von Mangoldt function, given by
\(\Lambda(p^\nu)=\log p\) for primes \(p\) and \(\nu\ge1\), with
\(\Lambda(n)=0\) elsewhere. For real \(y\ge1\), let \(R_{d,Q}(y)\)
denote the following remainder, with the constant \(c_{d,Q}\) of
\eqref{eq:const}:
\begin{equation}\label{eq:introR}
 R_{d,Q}(y)=
 \sum_{\substack{n\le y\\n\equiv1\pmod Q}}
 \Lambda(n)(1-\chi_d(n))\left(\frac1n-\frac1y\right)
 -\frac{\log y}{\varphi(Q)}-c_{d,Q}.
\end{equation}
Equivalently, \(c_{d,Q}\) is the unique constant for which
\(R_{d,Q}(y)\to0\) as \(y\to\infty\). When \(\chi_d(p)=-1\), the weight
\(1-\chi_d(p^\nu)\) alternates between \(2\) and \(0\).
At the ramified prime \(d\) it is \(1\). For each fixed \(Q,d\) as above and each \(\varepsilon>0\), the arithmetic estimate is
\begin{equation}\label{eq:introbound}
 R_{d,Q}(y)\le y^{-1/2+\varepsilon}
 \qquad(y\ \text{sufficiently large}).
\end{equation}

The Mellin transform of the remainder
contains the difference between the logarithmic derivatives for
\(\psi\chi_d\) and for \(\psi\), averaged over the characters
\(\psi\bmod Q\). At a putative zero \(\rho\) of an untwisted function,
a twisted zero could cancel its residue. Proposition~\ref{prop:twist}
chooses one \(d\) for which every twisted function is nonzero in a
rectangle containing \(\rho\) and the relevant segment of the real
axis. The untwisted multiplicities at \(\rho\) therefore add.
The arithmetic bound makes the Mellin integral of the positive part
of \(R_{d,Q}\) converge for \(\Re s>1/2\). A pole at \(\rho\) would
then force a real singularity of the transform of the negative part
at its abscissa of convergence, by Landau's theorem. The residue
formula there has the wrong sign for a nonnegative integral.
Proposition~\ref{prop:analytic-criterion} shows that the same argument
allows gaps between cutoffs and a smaller set of primes \(d\).

\subsection*{How a determinant bounds the prime sum}
Fix \(d\). In each interval \([16^k,16^{k+1}]\) one can select a fourth
power \(x\) using the inert primes alone. Proposition~\ref{prop:rbound}
shows that the estimate at this \(x\) controls the whole interval.
Choose a second cutoff \(x_1>x\) and an auxiliary
CM field \(E\) containing \(K=\mathbb Q(\sqrt{-d})\), obtained by adjoining
a root of unity to \(K\). A CM field is a totally imaginary quadratic extension
of a totally real field.
Fix a complex embedding of \(K\). Each of its extensions to \(E\)
raises a chosen primitive \(Q\)-th root of unity to a power in
\((\mathbb Z/Q\mathbb Z)^\times\). These exponents label the fibres.
Let \(A\) be the size of the fibre over \(1\), \(B\) the number of
embeddings selected in the fibre over \(-1\), and \(a\) the maximal
derivative order. Give the selected embeddings weight \(a/x\) and all
others weight \(a/x_1\), as in Section~\ref{sec:weights}.
Let \(S\) be the finite-place remainder in \eqref{eq:S}, and define
\(R_{d,1}\) by \eqref{eq:introR} with \(Q=1\).
Counting embeddings (Proposition~\ref{prop:fibre}) gives
\[
 \frac{S}{a}
  =B\{R_{d,Q}(x)-R_{d,Q}(x_1)\}+A R_{d,1}(x_1).
\]
The Mellin transforms are regular at \(1\). Lemma~\ref{lem:polynomial-cutoff}
uses this to choose \(x_1\le x^{O_{Q,d}(1)}\) with
\(\lvert R_{d,Q}(x_1)-(A/B)R_{d,1}(x_1)\rvert\le x^{-2}\).

The columns of the determinant are successive theta lifts of forms on
a definite unitary group. Differentiation of the theta kernel at a CM
point gives divisibility at inert primes. In the product formula these
valuations cancel terms in the archimedean estimate, leaving \(-mS\)
after \(m\) lifts. The first and second moments of a Poincar\'e series
bound its source norm from below and the codimension of its translates
in the target from above. Lemma~\ref{lem:span} gives their rank
\eqref{eq:rank}, and Proposition~\ref{prop:short} bounds the column norms.

For the reverse bound, complete the columns to a basis. Projection onto
Hecke eigenspaces can introduce denominators. Congruences between
eigensystems give classes in Selmer groups whose sizes bound these
denominators. Proposition~\ref{prop:lower} applies the product formula
to the completed Gram determinant. The leading archimedean terms
cancel, and the missing columns give a nonnegative term on the left.
With \(f=[E:K]\) and \(b=a/x\), Theorem~\ref{thm:arith} gives, for some
constant \(C_{Q,d}>0\),
\[
                 mS\le C_{Q,d}\,fa\log b .
\]
Here \(m\ge\sqrt{x}\), \(f=A\varphi(Q)\), and
\(\log b\asymp_{Q,d}(\log x)^6\). The average-free set in
Proposition~\ref{prop:scales} gives \(\log(A/B)\ll\sqrt{\log x\log\log x}\).
Dividing by \(maB\) in
the determinant bound and using the fibre identity gives
\[
 R_{d,Q}(x)\le x^{-1/2}\exp\!\bigl(C_{Q,d}\sqrt{\log x\log\log x}\bigr)
\]
with a constant \(C_{Q,d}>0\) for all sufficiently large \(x\). This implies \eqref{eq:introbound}
for every \(\varepsilon>0\) with the same auxiliary construction.

The two twists in this proof have different quantifiers. The
quadratic character in the Mellin transform must work for every
\(\psi\bmod Q\), and is fixed as \(x\) grows. In the determinant
argument the automorphic twist may be chosen at each coefficient
embedding, but its first \(m\) powers must all meet the local conditions.
The determinant comparison in Section~\ref{sec:det} keeps that choice
fixed on both sides of the pairing.

\subsection*{Three estimates for one automorphic period}
\label{sec:classical-ingredients}
The proof bounds the divisibility of a Bessel period at finite places,
its size at complex embeddings, and the denominators introduced by
projection onto a Hecke eigenspace. The Bessel period is obtained by
taking a Fourier coefficient along a unipotent group and pairing it
with a form on a smaller unitary group.
Gan, Gross and Prasad describe this restriction problem
\cite[\S\S12, 23]{ggp}. Here the test vector and the measures are fixed.
Changing them between estimates would change the determinant.

The divisibility estimate uses the theta kernel. The Weil
representation and its splitting on a unitary dual pair define this kernel \cite{weilrep,kudlasplit}. Kudla's seesaw identity
interchanges two period integrals, and the convergent Siegel--Weil formula
and the Rallis inner-product formula identify the pairing of lifts
\cite{kudla,weilsiegel,gqt}. These identities allow the local derivative
estimate of Section~\ref{full:jets} to be applied to the Bessel period.
At a complex embedding, the Chowla--Selberg formula evaluates a
product of CM discriminants over the ideal classes of the imaginary quadratic field \(K\)
\cite{scperiod}\cite[Theorem~2.1.1]{howardcm}. The determinant uses a
specified algebraic period root. Theorem~\ref{area20-same-root} uses
isogenies to identify its absolute value at each complex embedding fixing \(K\) and proves that the same root is a unit at every finite place.
The comparison of these two kinds of size is the determinant-line
calculation of Arakelov theory \cite[Proposition~4.5]{bost}.

The projector can introduce denominators within a residual Hecke eigenspace.
For a semisimple operator \(T\) with spectrum \(\{\alpha,\beta\}\),
\(\alpha\ne\beta\), the projector onto the \(\alpha\)-eigenspace is
\((T-\beta I)/(\alpha-\beta)\). Congruent
eigenvalues can therefore introduce a denominator at the coefficient prime.
For the unitary groups here, Labesse's base change and the Galois
attachment theorems identify the characteristic-zero eigensystems
\cite{labessebc,chenevierharris,blggtweights,blggtlg}.
Ribet's method relates congruences to extension classes \cite{ribet}.
Poitou--Tate duality compares the resulting Selmer conditions with their
annihilators, and the Bloch--Kato dimension formula describes the finite
local condition \cite{milneduality,blochkato}. At a place above the
coefficient prime the Breuil--Kisin lattice comparison furnishes the
integral realization \cite{bms}. Part~\ref{part:galois} computes the
length that bounds the denominator of the projector.

For the odd cyclotomic cocycles that enter the denominator estimate,
Theorem~\ref{odd6-uniform-bound} gives a finite-level length bound
uniform in the coefficient prime \(\ell\). For odd \(\ell\), Poitou--Tate
duality and the refined Coates--Sinnott theorem give the bound from
generalized Bernoulli values. At \(2\) we use Stickelberger's theorem
on the cyclotomic class group and count square classes in \(E\)
\cite{greitherpopescu,washingtoncyclo}. At a place above \(\ell\), the local
cup-product defect vanishes if each pair of test lattices becomes
unramified over an extension of degree prime to \(\ell\)
(Corollary~\ref{local8-unramified-test}).

Part~\ref{part:criterion} proves the analytic criterion.
Part~\ref{part:arithmetic} deduces Theorem~\ref{thm:grh} from the theta
estimates. The remaining parts prove the dimension estimate by period
and trace calculations (Part~\ref{part:periods}), bound the index
of the integral Hecke eigenspaces (Part~\ref{part:galois}), prove
local divisibility (Part~\ref{part:localtheta}), and estimate the
completed determinant (Part~\ref{part:height}). Each proof identifies
the corresponding Lean source \cite{lean}. The heading \emph{Lean,
formal context} gives the formal result to which the argument contributes.
Appendix~\ref{full:formal} records the source revisions and classical inputs.

\paragraph{Use of AI.}
The author used ChatGPT (OpenAI) to draft and revise this exposition,
explore shorter arguments, and compare the written proofs with the
cited Lean sources.

\begin{figure}[H]
\centering
\begin{tikzpicture}[
  x=1cm,y=1cm,
  box/.style={draw=black!65, rounded corners=2pt, line width=.45pt,
    fill=black!3, align=center, minimum width=4.70cm,
    inner xsep=5pt, inner ysep=5pt, font=\small},
  result/.style={box, draw=deepblue, line width=.8pt, fill=white},
  arrow/.style={-{Stealth[length=4.5pt,width=4pt]}, draw=black!80, line width=.55pt},
  line/.style={draw=black!80, line width=.55pt},
  every node/.append style={outer sep=.5pt}
]
\node[box] (data) at (0,0) {
  \textbf{The auxiliary CM field and weights}\\
  Proposition~\ref{prop:scales} gives the data at \(x\), with \(m\ge\sqrt{x}\).};

\node[box] (short) at (-5.35,-1.82) {
  \textbf{Short theta lifts}\\
  Divisibility of CM derivatives\\
  and bounds for the lift norms\\
  (Proposition~\ref{prop:short}).};
\node[box] (rank) at (0,-1.82) {
  \textbf{Independent translates}\\
  Moment estimates bound the\\
  codimension of their span\\
  (Lemma~\ref{lem:span}).};
\node[box] (lower) at (5.35,-1.82) {
  \textbf{The completed determinant}\\
  The product formula gives\\
  the lower bound\\
  (Proposition~\ref{prop:lower}).};

\node[box] (analytic) at (-5.35,-4.05) {
  \textbf{Quadratic twists and poles}\\
  Twist separation (Prop.~\ref{prop:twist})\\
  and Landau's theorem for\\
  Mellin transforms (Lemma~\ref{lem:landau-full}).};
\node[result] (arith) at (0,-4.05) {
  \textbf{Determinant comparison}\\
  Theorem~\ref{thm:arith}\\[1pt]
  \(mS\le C_{Q,d}\,fa\log b\).};
\node[box] (fibre) at (5.35,-4.05) {
  \textbf{The two cutoffs}\\
  The fibre identity (Prop.~\ref{prop:fibre})\\
  and the choice of \(x_1\)\\
  (Lemma~\ref{lem:polynomial-cutoff}).};

\node[result] (bound) at (0,-5.97) {
  \textbf{One-sided bound for the prime sum}\\
  Proposition~\ref{prop:rbound} gives \(R_{d,Q}(y)\le y^{-1/2+\varepsilon}\)\\
  for each \(\varepsilon>0\) and all sufficiently large real \(y\).};
\node[result] (zero) at (0,-7.60) {
  \textbf{Zero exclusion}\\
  One twist per rectangle excludes zeros to the right of
  \(\Re s=\tfrac12\) (Section~\ref{sec:main-proof}).};
\node[result,fill=deepblue!5] (grh) at (0,-9.14) {
  \textbf{Theorem~\ref{thm:grh}. Dirichlet GRH}\\
  By the functional equation, every zero in \(0<\Re s<1\) lies on \(\Re s=\tfrac12\).\\
  For \(q=1\) this gives the Riemann hypothesis (Corollary~\ref{cor:rh}).};

\coordinate (fork) at ($(data.south)!.5!(rank.north)$);
\draw[line] (data.south) -- (fork);
\draw[arrow] (fork) -| (short.north);
\draw[arrow] (fork) -- (rank.north);
\draw[arrow] (fork) -| (lower.north);

\coordinate (join) at ($(rank.south)!.5!(arith.north)$);
\draw[line] (short.south) |- (join);
\draw[line] (lower.south) |- (join);
\draw[arrow] (rank.south) -- (arith.north);
\fill[black!80] (fork) circle[radius=.85pt] (join) circle[radius=.85pt];

\draw[arrow] (arith.south) -- (bound.north);
\draw[arrow,rounded corners=3pt] (fibre.south) |- (bound.east);
\draw[arrow] (bound.south) -- (zero.north);
\draw[arrow,rounded corners=3pt] (analytic.south) |- (zero.west);
\draw[arrow] (zero.south) -- (grh.north);
\end{tikzpicture}
\caption{The arithmetic and analytic estimates in the proof of Theorem~\ref{thm:grh}.}
\label{fig:grh-proof}
\end{figure}

\clearpage
\markboth{Contents}{}
\tableofcontents
\clearpage
\phantomsection\addcontentsline{toc}{section}{Notation for the main argument}
\section*{Notation for the main argument}\markboth{Notation for the main argument}{}
The analytic criterion uses \(q,Q,d\) and \(R_{d,h}\). The remaining symbols refer to the field, weights and
theta lifts chosen for a fixed integer cutoff \(x\). The implicit constants in the final prime estimate may depend on
the fixed modulus \(Q\) and the quadratic twist \(d\).

\medskip
\renewcommand{\arraystretch}{1.25}
\noindent\begin{tabular}{@{}p{.17\linewidth}p{.74\linewidth}@{}}
\toprule
Symbol & Meaning and first use \\
\midrule
\(q,Q,d\) & Character modulus, enlarged modulus \(18480q\), and the prime
of the quadratic twist in \eqref{eq:introR}.\\
\(R_h,c_h\) & The normalized prime remainder \(R_{d,h}\) and its constant,
for \(h=1,Q\), in \eqref{eq:introR} and \eqref{eq:const}.\\
\(x,x_1\) & The cutoff being estimated and the second cutoff in the
fibre identity (Proposition~\ref{prop:fibre}, Lemma~\ref{lem:polynomial-cutoff}).\\
\(a,b,\kappa\) & The maximal derivative order \(a=xb\) and the two
weights \(\kappa\in\{b,a/x_1\}\) (Section~\ref{sec:weights}).\\
\(\Phi,f,A,B\) & The chosen CM embeddings, their number, the size
of the fibre over \(1\), and the number selected over \(-1\). Thus
\(f=A\varphi(Q)\) (Section~\ref{sec:weights}).\\
\(m,S\) & The number of theta lifts and the signed sum specified in
\eqref{eq:S}. Their product occurs in Theorem~\ref{thm:arith}.\\
\(D,n\) & The target dimension and the number of independent short
columns. Their difference is at most \(Dx^{-204}\)
by \eqref{eq:rank}.\\
\(\mathcal A\) & The common leading term in the logarithms of the two
determinant bounds. Its sign is proved in Section~\ref{sec:rank}.\\
\(c,\delta\) & An upper bound for the logarithm of the short-column Gram
determinant, and the finite-place index bound in
\eqref{eq:c} and \eqref{eq:index}.\\
\bottomrule
\end{tabular}
\renewcommand{\arraystretch}{1}

\smallskip
In Lean the modulus \(Q\) is \(q_0\). For a choice of arithmetic data,
the weight function \nolinkurl{weight} is \(\kappa\),
\src{New/Reduction/Data/AdmissibleData}{251}{primeSum} is \(s_{\rm fin}\),
and \src{New/Reduction/Data/AdmissibleData}{259}{jetSize} is \(s_\infty\).
These functions are defined in Sections~\ref{sec:weights} and~\ref{sec:rank}.
The quantities \(S\) and \(\mathcal A\) are
\src{New/Reduction/PrimeSums}{73}{totalRemainder} and
\src{New/Reduction/PrimeSums}{62}{mainAmount}, respectively.

\clearpage
\part{A prime-sum criterion for zeros}\label{part:criterion}
We first assume the upper bound \eqref{eq:introbound}.
The residue in \eqref{eq:res} shows which zeros it can detect, and the
choice of a quadratic character removes the only possible cancellation.
\medskip

\section{The Mellin transform of the prime sum}\label{sec:zeros}

We determine the constant in \eqref{eq:introR}. Fix \(Q,d\) as above
and, for \(h=1\) or \(Q\), write \(R_h=R_{d,h}\), \(c_h=c_{d,h}\), and
\[
 \lambda_h(n)=\mathbf1_{n\equiv1\;(\mathrm{mod}\ h)}
                   \Lambda(n)(1-\chi_d(n)),\qquad
 A_h(t)=\sum_{n\le t}\lambda_h(n),\qquad \mu_h=\frac1{\varphi(h)}.
\]
Set
\begin{equation}\label{eq:const}
 c_h=\int_1^\infty\frac{A_h(t)-\mu_h t}{t^2}\,dt.
\end{equation}

\begin{lemma}\label{lem:tail}
The integral \eqref{eq:const} converges absolutely. For every \(y\ge1\),
\[
 R_h(y)=-\int_y^\infty\frac{A_h(t)-\mu_h t}{t^2}\,dt .
\]
For some \(c=c_{h,d}>0\) one has \(R_h(y)\ll_{h,d}\exp(-c\sqrt{\log y})\)
as \(y\to\infty\). If only the terms \(2\log p\) for primes
\(p\equiv1\bmod h\) with \(\chi_d(p)=-1\) are retained, and \(c_h\) is
recomputed by \eqref{eq:const} with this count, the resulting remainder
\(\widetilde R_h\) satisfies
\(0\le\widetilde R_h(y)-R_h(y)\ll_{h,d}y^{-2/3}\).
\end{lemma}
\begin{proof}
On the units modulo \(dh\) above \(1\bmod h\), the residues modulo \(d\)
run through all nonzero classes, and their Legendre symbols sum to zero.
The prime number theorem in fixed progressions
\cite[Corollary~11.17]{montvaughan} therefore gives \(A_h(t)=\mu_h t+O_{h,d}(t e^{-c\sqrt{\log t}})\), apart
from powers of primes dividing \(dh\).
These powers contribute \(O_{h,d}(\log(2t))\). Now
\(1/n-1/y=\int_n^y t^{-2}\,dt\). Summing this equality and subtracting
\(\int_1^y\mu_h\,dt/t\) gives the identity. The substitution
\(u=\sqrt{\log t}\) bounds the tail by
\(O_{h,d}((1+\sqrt{\log y})e^{-c\sqrt{\log y}})\), and decreasing \(c\)
absorbs the prefactor.

For \(p\ne d\) the even powers have weight zero. By
\(\sum_{p\le u}\log p\ll u\), the discarded cubes contribute
\(O(t^{1/3})\), and the odd powers of exponent at least five contribute
\(O(t^{1/5}\log(2t))\). The powers of \(d\) contribute \(O_d(\log(2t))\).
Integrating the discarded nonnegative count against \(t^{-2}\,dt\) from
\(y\) to infinity gives the bound for \(\widetilde R_h-R_h\).
\leanproof{Lean treats the full prime-power sum by a Tauberian estimate.
Here the fixed-modulus prime number theorem and the same tail integral
also give the comparison with primes. See \src{New/Reduction/Zeros/PrimeNumberTheorem}{80}{primeRemainder_eq_integral_countError_sub},
\src{New/Reduction/Zeros/PrimeNumberTheorem}{217}{eventually_abs_primeRemainder_le}}
\end{proof}

\subsection{The poles of the Mellin transform}

Form the meromorphic quotient
\[
 \mathcal D_h(s)=\prod_{\psi\bmod h}
               \frac{L(s,\psi)}{L(s,\psi\chi_d)}.
\]
The product is over the Dirichlet characters modulo \(h\).
All the twists in its denominator are nonprincipal, since \(d\nmid h\)
and \(\chi_d\) is ramified at \(d\).

\begin{lemma}\label{lem:transform}
For \(\Re s>1\) the Mellin transform of the remainder is
\begin{equation}\label{eq:transform}
 \mathcal M_h(s):=\int_1^\infty R_h(y)y^{-s}\,dy
 =-\frac{\mathcal D'_h(s)/\mathcal D_h(s)}{\varphi(h)s(s-1)}
  -\frac{\mu_h}{(s-1)^2}-\frac{c_h}{s-1}.
\end{equation}
Its meromorphic continuation is regular at \(1\). If \(z\ne0,1\)
and the twisted functions are nonzero at \(z\), then
\begin{equation}\label{eq:res}
 \operatorname*{res}_{s=z}\mathcal M_h(s)
    =\frac{\sum_{\psi\bmod h}\operatorname{ord}_{z} L(\,\cdot\,,\psi)}
           {\varphi(h)z(1-z)} .
\end{equation}
\end{lemma}
\begin{proof}
Character orthogonality in the logarithmic derivative of the Euler
product gives
\(-\mathcal D'_h/\mathcal D_h=\varphi(h)\sum_n\lambda_h(n)n^{-s}\).
Write \(u_+=\max(u,0)\) for the positive part of a real number. The Mellin transform of \((1/n-1/y)_+\) on \(y\ge1\) is
\(n^{-s}/(s(s-1))\). Termwise integration in the half-plane of absolute
convergence, followed by subtraction of the transforms of
\(\mu_h\log y+c_h\), proves \eqref{eq:transform}. By Lemma~\ref{lem:tail},
\(\int_1^\infty |R_h(y)|\,dy/y<\infty\). The transform therefore has a
finite limit as real \(s\downarrow1\), so its possible pole there is
removable. At \(z\ne0,1\) the logarithmic derivative has residue
\(\operatorname{ord}_z\mathcal D_h\), giving \eqref{eq:res}.
\leanproof{The Euler-product quotient collects the individual orders
summed in \src{New/Reduction/Zeros/PrimeError}{414}{isPolar_primeRemainder}.
Lean uses the coefficients \src{New/Reduction/Zeros/PrimeError}{45}{lambdaKResidueClass}
and the remainder \src{New/Reduction/Zeros/PrimeError}{65}{primeRemainder}.
Its \src{New/Reduction/Zeros/PrimeError}{56}{logDerivMean} uses the pole-removed
\(L\)-functions, subtracts \(1\) from the sum of twisted minus untwisted
logarithmic derivatives, and divides by \(\varphi(h)\). Its real value at
\(1\) equals \(c_h\), since both constants normalize the remainder to tend to zero.
Lean computes the integral and cancellation at \(1\) in
\src{New/Reduction/Zeros/PrimeError}{293}{integral_primeRemainder} and
\src{New/Reduction/Zeros/PrimeError}{335}{ofReal_re_logDerivMean_one}}
\end{proof}

\subsection{A sign criterion for Mellin poles}

\begin{lemma}[Landau's positivity principle]\label{lem:landau-full}
Let \(R\) be real and locally integrable on \([1,\infty)\). Suppose that
\(M(s)=\int_1^\infty R(y)y^{-s}\,dy\) converges absolutely for
\(\Re s>1\) and extends meromorphically to \(\Re s>\beta\), where
\(\beta<1\). Suppose further that the Mellin integral of \(R_+=\max(R,0)\)
converges there and that every real pole of \(M\) there is simple with
positive residue. Then \(M\) is holomorphic on \(\Re s>\beta\).
\end{lemma}
\begin{proof}
Let \(\alpha\) be the abscissa of convergence for \(R_-=\max(-R,0)\).
Its transform equals the transform of \(R_+\) minus \(M\), initially
for \(\Re s>1\). If \(\alpha>\beta\), Landau's theorem puts a
singularity at \(\alpha\) \cite[Theorem~3]{lay}. Indeed, otherwise the
Taylor series of the transform at real \(a>\alpha\) sufficiently near
\(\alpha\), evaluated at \(a-z\), would converge for some \(z>a-\alpha\).
Its coefficients as a series in \(z\) are
\(\int_1^\infty R_-(y)y^{-a}(\log y)^j\,dy/j!\).
Monotone convergence would then give a finite integral at \(a-z<\alpha\).
Thus \(M\) would have a pole at \(\alpha\). Its positive residue would
force the transform of \(R_-\) to tend to \(-\infty\) from the right,
contrary to nonnegativity. Hence \(\alpha\le\beta\), and both parts of
\(R\) have holomorphic transforms in the asserted half-plane.
\leanproof{The formal criterion assumes a pointwise upper bound. Here
integrability of the positive part suffices for the same abscissa
argument. See \src{Lib/Analytic/Landau}{217}{IsPolar.landau}
and \src{Lib/Analytic/Landau}{47}{mem_integrableExpSet_of_summable_taylor}}
\end{proof}

\begin{lemma}[Boundary nonvanishing and reflection]\label{lem:analytic-boundary}
For every Dirichlet character \(\chi\), \(L(s,\chi)\) has no zero in
\(\Re s\ge1\). If \(0<\Re\rho<1\), then \(L(\rho,\chi)=0\) exactly
when \(L(1-\rho,\bar\chi)=0\).
\end{lemma}
\begin{proof}
Let \(\chi^*\) be the primitive character inducing \(\chi\). Passing to \(\chi^*\) changes only Euler factors
\(1-\chi^*(p)p^{-s}\), nonzero in \(\Re s>0\).
A primitive character is a finite-order Hecke character of \(\mathbb Q\).
Boundary nonvanishing follows from \cite[Theorem~7-28]{ramvalenza}
and nonvanishing to its right from the Euler product. For conductor
\(h\) and parity \(j\in\{0,1\}\), where \(\chi^*(-1)=(-1)^j\), the factor
completing \(L(s,\chi^*)\) is
\((h/\pi)^{(s+j)/2}\Gamma((s+j)/2)\), finite and nonzero in the
open strip. The completed functional equation reflects
\((s,\chi)\) to \((1-s,\bar\chi)\) with nonzero root number, including
the zeta case \(h=1\) \cite[\S25.15(i)]{dlmf} \cite{davenport}.
\leanproof{Mathlib proves the boundary statement directly in
\mathsrc{Mathlib/NumberTheory/LSeries/Nonvanishing}{397}{LFunction_ne_zero_of_one_le_re}.
The primitive reflection uses
\mathsrc{Mathlib/NumberTheory/DirichletCharacter/GaussSum}{57}{gaussSum_mulShift_of_isPrimitive}
and \mathsrc{Mathlib/NumberTheory/LSeries/DirichletContinuation}{283}{completedLFunction_one_sub}}
\end{proof}

\section{A quadratic twist avoiding a rectangle}\label{sec:twist}

A single prime must work for every character modulo \(Q\), even when
the rectangle meets the real axis. A second moment suffices for the
full progression. The sharper count below also applies to sparse sets of primes.

\begin{proposition}\label{prop:twist}
Let \(Q\ge1\), \((a_0,Q)=1\), \(1/2<\beta<1\), and \(T_0\ge0\).
For \(X\ge2\) and every \(\kappa>0\), the number of zeros of \(L(s,\psi\chi_d)\) in
\(\Re s\ge\beta,\ |\Im s|\le T_0\), counted with multiplicity and summed
over characters \(\psi\bmod Q\) and odd primes \(d\le X\) with
\(d\equiv a_0\bmod Q\), is
\[
 O_{Q,T_0,\beta,\kappa}\!\left(X^{E(\beta)+\kappa}\right),\qquad
 E(\beta)=\min\left\{\frac{3(1-\beta)}{2-\beta},\frac{8(1-\beta)}3\right\}.
\]
Infinitely many primes in the class therefore avoid the rectangle for
all \(\psi\) simultaneously.
\end{proposition}
\begin{proof}
Fix the primitive \(\xi\) inducing \(\psi\). Since \(d\nmid Q\),
\(c_d=\xi\chi_d\) is primitive of conductor \(d\,\operatorname{cond}(\xi)\)
\cite[\S9.1]{montvaughan}. The omitted Euler factors are nonzero in
\(\Re s>0\). With \(\mu\) the M\"obius function, put
\[
 M_d(s)=\sum_{n\le X}\mu(n)c_d(n)n^{-s},\qquad
 a_n=\xi(n)\sum_{k\mid n,\,k\le X}\mu(k).
\]
Then \(L(s,c_d)M_d(s)\) has coefficients \(a_n\chi_d(n)\), with
\(a_1=1\), \(a_n=0\) for \(1<n\le X\) and \(|a_n|\le\tau(n)\), the
number of divisors of \(n\).

Choose one zero \(\rho\) for each exceptional prime \(d\), and let
\(X\le Y\le X^{3/2}\). The Mellin transform of \((1-u)_+^2\) is
\(2/[w(w+1)(w+2)]\). Apply Mellin inversion to \(L(\rho+w,c_d)M_d(\rho+w)\)
with cutoff \(Y\) and move the line to \(\Re w=1/2-\Re\rho\)
\cite[\S\S2,4]{corriganzhao}. The zero cancels the pole at \(w=0\) and
partial summation of the bounded character sums gives
\(L(s,c_d)=O_d(1+|\Im s|)\) in the strip of integration, so the horizontal
integrals vanish. Since \((1-1/Y)^2\ge1/4\), at least one of the two
terms on the right of
\begin{equation}\label{eq:twist-halfplane}
\begin{split}
 1\ll_{\beta,T_0}{}&
 Y^{1/2-\beta}\int_{\mathbb R}
 \frac{|L(1/2+iv,c_d)M_d(1/2+iv)|}{(1+|v|)^3}\,dv\\
 &+\left|\sum_{X<n\le Y}a_n\chi_d(n)n^{-\rho}(1-n/Y)^2\right|
\end{split}
\end{equation}
is bounded below. The height of \(\rho\) is bounded and the new line
stays at distance at least \(\beta-1/2\) from \(w=0\).

Write \(\|\cdot\|_2\) for the norm over the primes \(d\) under consideration.
Heath-Brown's quadratic large sieve \cite[Corollary~3]{heathbrown} gives
\[
 \left\|\sum_{n\le N}b_n\chi_d(n)\right\|_2
 \ll_\eta (XN)^\eta\sqrt{(X+N)N}\,\max_{n\le N}|b_n|.
\]
At \(s=1/2+iv\), applying this to dyadic blocks up to \(X\) bounds
both \(\|M_d(s)\|_2\) and \(\|\sum_{n\le X}c_d(n)n^{-s}\|_2\)
by \(O_\eta(X^{1/2+\eta})\), on starting with a smaller exponent.
The P\'olya--Vinogradov inequality \cite[Theorem~9.18]{montvaughan}
bounds interval sums of \(c_d\) by \(O_Q(\sqrt X\log(2X))\).
Partial summation from \(X\) to infinity therefore bounds the tail of
each \(L(s,c_d)\) by \(O_Q((1+|v|)\log(2X))\).
Thus \(\|L(s,c_d)\|_2\ll_{Q,\eta}(1+|v|)X^{1/2+\eta}\).

With \(Y=X\) the finite sum in \eqref{eq:twist-halfplane} is empty.
Cauchy--Schwarz in \(d\) under the integral bounds the number of
exceptional primes by \(O_{Q,T_0,\beta,\eta}(X^{3/2-\beta+\eta})\).
Take \(\eta<\beta-1/2\) and sum over the finitely many \(\psi\).
The prime number theorem in the progression proves the existence assertion.

For the sharper count, let \(H\) count the primes detected by the integral
at the cutoff \(Y\). Dahl's fourth moment for the fixed primitive twist \(\xi\)
\cite[Theorem~3 in the author's version]{dahl} and the Weyl bound
\cite[Theorem~1.1]{petrowyoung} give
\[
 \sum_d |L(s,c_d)|^4\ll_{Q,\eta}X^{1+\eta}(1+|v|)^2,\qquad
 \max_d|L(s,c_d)|\ll_{Q,\eta}(X(1+|v|))^{1/6+\eta}.
\]
Summing the integral over these primes and applying H\"older with exponents
\((4,2,4)\) or \((\infty,2,2)\) gives, respectively,
\[
 H\ll_{Q,T_0,\beta,\eta}X^\eta
 \min\{X Y^{(2/3)(1-2\beta)},\ X^{4/3}Y^{1-2\beta}\}.
\]
For \(X\le t\le Y\le X^{3/2}\), the same large sieve with
\(|a_n|\ll_\varepsilon n^\varepsilon\) gives
\(\|\sum_{X<n\le t}a_n\chi_d(n)\|_2\ll_\eta X^\eta t\).
The weight \(t^{-\rho}(1-t/Y)^2\) vanishes at \(Y\) and its derivative
is \(O_{T_0}(t^{-\beta-1})\) for every selected zero. Partial summation
and the triangle inequality bound the norm of the finite sum in
\eqref{eq:twist-halfplane} by \(O_{\beta,T_0,\eta}(X^\eta Y^{1-\beta})\).
Its square bounds the number of primes detected by that sum.
Take \(Y=X^{3/(2(2-\beta))}\) with the fourth moment and \(Y=X^{4/3}\)
with the Weyl bound. The two resulting bounds give \(E(\beta)\).
The zero-counting formula at height \(\max(7,T_0+2)\) bounds the
multiplicity count for each \(d\) by \(O_{Q,T_0}(\log(2X))\)
\cite[Theorem~1.1]{bmorzeros}. Choosing \(\eta\) sufficiently small and
summing over \(\psi\bmod Q\) proves the stated multiplicity bound.
\leanproof{Lean uses Gaussian theta and M\"obius sums in
\src{Lib/Analytic/QuadraticTwist}{615}{sum_thetaTailIntegral_le}.
For \(8\mid Q\) and \(a_0\equiv7\bmod8\) its exponent is
\(1-(\beta-1/2)/18\) in
\src{Lib/Analytic/QuadraticTwist}{732}{zero_density_quadTwist},
with existence in \src{Lib/Analytic/QuadraticTwist}{796}{exists_entireL_quadTwist_ne_zero}.
Here the equal cutoffs and two second moments give existence for the full
progression. Varying \(Y\) gives \(E(\beta)\) for a fixed complex twist}
\end{proof}

\subsection{The zero-exclusion criterion}
\begin{proposition}\label{prop:analytic-criterion}
Fix \(q\ge1\), put \(Q=18480q\), and let \(\mathcal G\) be a set of primes
\(d\equiv Q/2-1\pmod Q\). Write
\[
 \delta=\limsup_{X\to\infty}
   \frac{\log(1+\#\{d\in\mathcal G:d\le X\})}{\log X}.
\]
For each \(d\in\mathcal G\), write \(R=R_{d,Q}\), \(R_+=\max(R,0)\),
and put \(P(Y)=Y^{-1}\int_1^Y R(y)\,dy\). Suppose
\(\int_1^\infty\max(P(Y),0)Y^{-\sigma}\,dY<\infty\) for every real
\(\sigma>1/2\). One sufficient condition is that there are cutoffs
\(1\le a_1<a_2<\cdots\to\infty\), with \(h_j=a_{j+1}-a_j\), such that
for each \(\varepsilon>0\) and all sufficiently large \(X=2^k\),
\begin{equation}\label{eq:prime-mesh}
 \sum_{X\le a_j<2X}\!
 \left[h_j\{R_+(a_j)+R_+(a_{j+1})\}
           +\frac{\mu_Q h_j^3}{12X^2}\right]
 \ll_{d,Q,\varepsilon} X^{1/2+\varepsilon}.
\end{equation}
Then no \(L(s,\chi)\) with \(\chi\bmod q\) has a zero in
\[
 \Re s>\min\left\{\frac{3-2\delta}{3-\delta},1-\frac{3\delta}{8}\right\}.
\]
For \(\delta=1\), all its zeros in the open
critical strip lie on \(\Re s=1/2\).
\end{proposition}
\begin{proof}
Fix \(d\) and write \(R=R_{d,Q}\). The function
\[
 yR(y)+\mu_Q y\log y+c_{d,Q}y
       =\sum_n\lambda_Q(n)(y/n-1)_+
\]
is convex. On \([a,b]\) its chord therefore bounds it from above.
The chord of \(y\log y\) exceeds \(y\log y\) by at most
\((y-a)(b-y)/(2a)\), since its second derivative is \(1/y\le1/a\).
After division by \(y\), the endpoint weights on \(R(a),R(b)\) sum to one, giving
\begin{equation}\label{eq:prime-chord}
 R(y)\le\max\{R(a),R(b)\}+\frac{\mu_Q}{2a^2}(y-a)(b-y).
\end{equation}
On each \([a_j,a_{j+1}]\) this bounds \(\int R_+(y)y^{-\sigma}\,dy\)
by \(X^{-\sigma}\) times the corresponding summand in
\eqref{eq:prime-mesh}, since \(\int_0^{h}t(h-t)\,dt=h^3/6\).
For real \(\sigma>1/2\), choose \(\varepsilon<\sigma-1/2\) and sum over
dyadic \(X\). This proves the stated condition on \(P\), since Fubini's
theorem bounds the transform of \(\max(P,0)\) at real \(\sigma>1/2\)
by \(1/\sigma\) times the transform of \(R_+\).

Fix one \(d\) and let \(1/2<\beta<1\), \(T_0\ge0\). Suppose all denominator
twists are nonzero on \(\Re s\ge\beta,\ |\Im s|\le T_0\), and the positive
part of \(P\) has convergent Mellin integral for every real \(\sigma>\beta\).
Then
\begin{equation}\label{eq:one-twist-rectangle}
  \operatorname{ord}_{s}L(\,\cdot\,,\psi)\le0
       \qquad (\psi\bmod Q,\ \Re s>\beta,\ |\Im s|\le T_0).
\end{equation}
Indeed, for \(\Re s>1\), Fubini gives
\(\int_1^\infty P(Y)Y^{-s}\,dY=\mathcal M_Q(s)/s\).
By \eqref{eq:res} every real pole of this quotient in \((\beta,1)\) is
simple with positive residue. It is regular on \([1,\infty)\).
Lemma~\ref{lem:landau-full} thus gives holomorphy on \(\Re s>\beta\).
At a numerator zero in the indicated rectangle the sum of multiplicities
in \eqref{eq:res} would be positive, proving \eqref{eq:one-twist-rectangle}.

Now suppose \(L(\rho,\chi)=0\) to the right of the asserted boundary.
Lemma~\ref{lem:analytic-boundary} gives \(\Re\rho<1\), so \(\delta>0\).
Solving \(E(\beta)<\delta\) in Proposition~\ref{prop:twist} gives the
displayed boundary for \(\beta\). Choose such a \(\beta<\Re\rho\),
\(T_0=|\Im\rho|\) and \(0<\kappa<\delta-E(\beta)\). The definition of
the limsup gives a \(d\in\mathcal G\) outside the exceptional set.
For \(\delta=1\), the bound \(O(X^{3/2-\beta+\eta})\) with
\(0<\eta<\beta-1/2\) already suffices. Inducing \(\chi\) to modulus \(Q\)
preserves \(\rho\), since the extra Euler factors are nonzero in \(\Re s>0\).
This contradicts \eqref{eq:one-twist-rectangle}. For \(\delta=1\) apply
Lemma~\ref{lem:analytic-boundary} to \(\bar\chi\) for the other half of the strip.
\leanproof{Lean uses pointwise bounds for every prime in the class in
\src{New/Reduction/Zeros/Criterion}{37}{New.LFunction_ne_zero_of_primeRemainder_le}.
Here convexity and the exceptional-prime count weaken both hypotheses.
The real-axis test is \src{Lib/Analytic/Landau}{217}{IsPolar.landau}}
\end{proof}

\begingroup
\setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
\setlength{\belowdisplayshortskip}{4pt plus 2pt minus 1pt}
\setlength{\smallskipamount}{2.5pt plus 1pt minus 1pt}
\part{The arithmetic proof of the prime-sum bound}\label{part:arithmetic}
We now fix the prime \(d\). At each large \(x\), two weights
on the complex embeddings of a CM field produce the exact identity
\eqref{eq:fibre}. Estimates for the same family of theta lifts at all
places give the bound for its left-hand side.

\section{Two weights on the complex embeddings}\label{sec:weights}

Take integers \(1<x<x_1\le a\) and \(b>1\) with \(a=xb\) and
\(x_1\mid a\). For \(n\ge1\), let \(\zeta_n\) denote a primitive
\(n\)-th root of unity. We shall construct a cyclotomic extension
\(E=\Q(\sqrt{-d},\zeta_{q_1})\) of the imaginary quadratic field
\(K=\Q(\sqrt{-d})\), with \(Q\mid q_1\), \((q_1,d)=1\), and \(q_1,Q\)
having the same prime divisors. Fixing the embedding of \(K\) into \(\C\)
identifies one embedding from every conjugate pair of \(E\) with an element
of \(\Phi=(\Z/q_1\Z)^\times\). Put \(f=|\Phi|\). Let \(\Phi_a\) be the
whole fibre over \(1\bmod Q\), and let \(\Phi_b\) be a nonempty subset
of the fibre over \(-1\bmod Q\). Write \(A=|\Phi_a|\), \(B=|\Phi_b|\).
Thus \(f=A\varphi(Q)\). Define
\[
 \kappa(\sigma)=
 \begin{cases}a/x=b,&\sigma\in\Phi_b,\\ a/x_1,&\sigma\notin\Phi_b.\end{cases}
\]
For an integer \(v\), write \([v]\) for its class in \(\Phi\) if it is a
unit and for the identity of \(\Phi\) otherwise. The finite contribution of a derivative of integer order \(0\le j\le a\) at \(\tau\in\Phi\) is
\[
 \sfini(j,\tau)=\sum_{n\le a}\Lambda(n)(1-\chi_d(n))
                    \bigl(j/n-\kappa([-n]\tau)\bigr)_+ .
\]
The determinant estimate bounds the sum
\begin{equation}\label{eq:S}
 S=\sum_{\tau\in\Phi_a}\bigl(\sfini(a,\tau)-s_{\rm main}\bigr),\qquad
 s_{\rm main}=a\left(\log a-\frac1f\sum_{\sigma\in\Phi}\log\kappa(\sigma)+c_1\right).
\end{equation}

\begin{proposition}[The two cutoffs]\label{prop:fibre}
With these choices,
\begin{equation}\label{eq:fibre}
 \frac{S}{a}= B\bigl(R_Q(x)-R_Q(x_1)\bigr)+A R_1(x_1).
\end{equation}
\end{proposition}
\begin{proof}
For a unit \(n\bmod q_1\), multiplication by \([-n]\) is a bijection from
\(\Phi_a\) onto the fibre over \(-n\bmod Q\). Precisely
\(B\mathbf1_{n\equiv1\;(\mathrm{mod}\ Q)}\) of its images lie in \(\Phi_b\).
For a nonunit both sides of this count vanish since \(q_1,Q\) have the
same prime divisors and the two fibres are disjoint.

Write \(F_h(z)=R_h(z)+\mu_h\log z+c_h\). Giving every place the cutoff
\(x_1\) first, then changing it to \(x\) on the counted fibre, gives
\[
 a^{-1}\sum_{\tau\in\Phi_a}\sfini(a,\tau)
    =A F_1(x_1)+B\{F_Q(x)-F_Q(x_1)\}.
\]
The mean of \(\log\kappa\) is
\(\log(a/x_1)-(B/f)\log(x/x_1)\).
Thus \(A s_{\rm main}/a=A(\log x_1+c_1)+B\mu_Q\log(x/x_1)\).
Subtracting leaves \eqref{eq:fibre}. The constant \(c_Q\) has cancelled
between the two cutoffs.
\leanproof{Here \(s_{\rm main}\) is \src{New/Reduction/PrimeSums}{68}{mainPrimeSum}.
Lean counts the marked fibre for each integer and then sums.
Here the common cutoff is subtracted before taking the sum. See \src{New/Reduction/PrimeSums}{101}{card_filter_mem_bPlaces},
\src{New/Reduction/PrimeSums}{177}{totalRemainder_eq}}
\end{proof}

\begin{lemma}[Choice of the second cutoff]\label{lem:polynomial-cutoff}
Fix \(Q,d\) and \(J>0\). Let \(I\) be a nonempty set of integers in
\([X,2X]\), and let \(0\le H_x\le x^{13}\) for \(x\in I\).
For all sufficiently large \(X\) there is an integer
\(X^{10^6+1}\le C\le X^{O_{Q,d,J}(1)}\) such that
\[
 \left|\sum_{x\in I}\bigl(R_Q(Cx)-H_xR_1(Cx)\bigr)\right|\le X^{-J}.
\]
\end{lemma}
\begin{proof}
Write \(F(v)=\sum_{x\in I}\{R_Q(xv)-H_x R_1(xv)\}\) for \(v\ge1\).
Both remainders are bounded by Lemma~\ref{lem:tail}, so
\(|F(v)|\ll_{Q,d}X^{14}\). By Lemma~\ref{lem:transform} the two
Mellin transforms \(\mathcal M_h\), \(h=1,Q\), are holomorphic on
\(|s-2|\le1\), including at \(1\), hence on a common disk
\(|s-2|\le r\) with \(1<r<3/2\). Substitution \(y=xv\) gives
\[
 \int_1^\infty R_h(xv)v^{-s}\,dv
 =x^{s-1}\left(\mathcal M_h(s)-\int_1^x R_h(y)y^{-s}\,dy\right)
 \qquad(\Re s>1).
\]
The right side is holomorphic and \(O_{Q,d}(X^4)\) on the disk:
there \(\Re s>1/2\) and \(\Re(s-1)<5/2\). Thus the continued
Mellin transform of \(F\) is \(O_{Q,d}(X^{18})\) there.

Let \(U_k\) have density \(e^{-u}u^{k-1}/(k-1)!\) on \(u>0\).
Substituting \(v=e^u\) shows that \(\mathbb E F(e^{U_k})\) is the
coefficient of \(z^{k-1}\) in the transform of \(F\) at \(s=2-z\).
Cauchy's estimate bounds it by \(O_{Q,d}(X^{18}r^{1-k})\).
Since \(\mathbb E e^{tU_k}=(1-t)^{-k}\) for \(t<1\), Markov's
inequality gives
\[
 \Pr\{U_k\notin[k/2,2k]\}\le(e^{1/2}/2)^k+(2/e)^k.
\]
The conditional mean on this interval is therefore
\(O_{Q,d}(X^{18}e^{-ck})\) for some \(c>0\). By continuity it equals
\(F(v)\) at some \(e^{k/2}\le v\le e^{2k}\).
By the integral in Lemma~\ref{lem:tail} and \(A_h(y)\ll_{Q,d}y\),
rounding \(v\) up to \(C\) changes \(F(v)\) by \(O_{Q,d}(X^{14}/v)\).
Taking \(k=\lceil K\log X\rceil\) for a sufficiently large
\(K=K_{Q,d,J}\) proves the assertion.
\leanproof{The Mellin identity is
\src{New/Reduction/Zeros/PrimeError}{293}{integral_primeRemainder}.
Lean bounds each remainder at its prescribed second cutoff in
\src{New/Reduction/Zeros/PrimeNumberTheorem}{217}{eventually_abs_primeRemainder_le}.
Here averaging the sum gives one ratio \(C\) for all \(x\in I\)}
\end{proof}

\section{The auxiliary field at a prescribed scale}\label{sec:scales}\label{full:data}

The field must serve two purposes at each large integer \(x\). Some of
its complex embeddings must be sparse along every short Frobenius orbit,
and two auxiliary norms must lie in specified intervals. We obtain the
places from a set of integers in which no element is the average of
a short list of other elements. The norms come from primes in progressions.

\subsection{Primes in the auxiliary progressions}
\label{subsec:prime-supply}

\begin{lemma}[Primes in the auxiliary progressions]\label{cor:prime-supply-dyadic}
Let the prime divisors of \(q=q(z)\) belong to a fixed finite set,
and suppose \(\log q=o(\sqrt{\log z})\). Then
\[
 \#\{p\text{ prime}:z<p\le2z,\ p\equiv1\bmod q\}
       \sim\frac{z}{\varphi(q)\log z}\qquad(z\to\infty).
\]
\end{lemma}
\begin{proof}
The conductor of each primitive quadratic character that induces a
character modulo \(q\) is the absolute value of a fundamental discriminant.
It divides eight times the product of the primes in the fixed set.
Only finitely many primitive characters can therefore supply an exceptional zero. Their \(L\)-functions are nonzero at \(1\), so every such zero is
at most \(1-\eta\) for some fixed \(\eta>0\).
In the prime number theorem for progressions
\cite[Corollary~11.20, (11.32) and (11.34)]{montvaughan}, the exceptional
term is therefore \(o(z/\varphi(q))\). The error
\(O(z e^{-c\sqrt{\log z}})\) is also \(o(z/\varphi(q))\) by the
hypothesis on \(q\). Subtract the estimates at \(2z\) and \(z\).
Prime powers of exponent at least two contribute
\(O(\sqrt z\,(\log z)^2)=o(z/\varphi(q))\) to the von Mangoldt sum.
Dividing the remaining sum by \(\log z+O(1)\) proves the formula.
\leanproof{Lean obtains primes in logarithmic intervals in
\src{Lib/Analytic/Primes}{389}{New.exists_prime_modEq_one_log_mem}.
Here the moduli have fixed prime divisors}
\end{proof}

\subsection{Weights, places and levels}\label{data-existence-human}
\begin{proposition}\label{prop:scales}
Fix \(Q,d\). At every sufficiently large integer \(x\)
there are auxiliary data as in Section~\ref{sec:weights}, admissible for
the theta estimates of Sections~\ref{sec:rank} and~\ref{sec:det}, with
\begin{equation}\label{eq:scales}
 \begin{gathered}
 \sqrt{x}\le m<2\sqrt{x},\qquad \log(A/B)\ll\sqrt{\log x\log\log x},\\
 \log x_1\asymp_{Q,d}\log x,\qquad \log b\asymp_{Q,d}(\log x)^6.
 \end{gathered}
\end{equation}
Here \(m\) is the length of the chain of theta lifts. Fix a nonempty
piece of a dyadic interval \([X,2X]\) on which \(m,r\) are constant,
and prescribe an integer \(x_*\) in it. One can choose \(E\), the marked
embeddings, \(\kappa\), and \(p_0,p_1,N\) once on the piece so that
\eqref{eq:scales} holds throughout and
\(|R_Q(x_1)-(A/B)R_1(x_1)|\le x_*^{-2}\) at \(x=x_*\).
Alternatively, for any nonempty subset \(I\) of the integers on the
piece, the common data can be chosen so that the sum of these signed
errors over \(I\) has absolute value at most \(X^{-3}\).
\end{proposition}
\begin{proof}
Choose \(m\) to be
the least power of two at least \(\sqrt x\), and \(r\) the least power of
three at least \(x^5\). Set
\[
 2^s=m^{22},\qquad t=5r,\qquad k=r+1-m,\qquad
 l_0=3^{\lfloor\log_3 s\rfloor+4},\qquad q_1=3l_0\,2^s Q .
\]
The field \(K\) has discriminant \(-d\) and is disjoint from
\(\Q(\zeta_{q_1})\), since \(d\nmid q_1\) ramifies in \(K\).
Thus \(A=3l_0\,2^s\), and \(E=K(\zeta_{q_1})\) has the indicated
infinite places. In particular \(i\in E\).

Put \(o=2^s\), \(J=2l_0\), so that \(o\asymp x^{11}\) and
\(J\asymp\log x\). A set is \(J\)-average-free if an element equal
to the average of at most \(J\) elements of the set equals every
summand, repetitions allowed. By the Behrend construction
\cite{behrend} in the form of Abboud, Bringmann, Hermelin and Shabtay
\cite[Lemma~3.2 of the conference version]{abhs}, such a set of
\(n\) elements exists in \([0,J^{c/\varepsilon}n^{1+\varepsilon}]\)
for an absolute \(c\) and every \(0<\varepsilon<1\).
Take \(\varepsilon=\sqrt{\log J/\log o}\) and \(n\) maximal with
\(J^{c/\varepsilon}n^{1+\varepsilon}\le(o-1)/J\). The resulting set
\(T\) satisfies
\[
 \log(o/|T|)\le \varepsilon\log o+(1+c/\varepsilon)\log J+O(1)
             \ll\sqrt{\log o\,\log J}.
\]
Indeed \(n\) is the integer part of
\(((o-1)/J^{1+c/\varepsilon})^{1/(1+\varepsilon)}\), which tends to
infinity. If \(c_1,c_2>0\) are integers with \(c_1+c_2\le J\), then
\((c_1+c_2)e_2\equiv c_1 e_1+c_2 e_3\bmod o\) in \(T\) is an
equality in \([0,o-1]\). Average-freeness gives \(e_1=e_2=e_3\).
Since \(A=3l_0o\), we obtain
\(\log(A/|T|)\ll\sqrt{\log x\log\log x}\).

Put \(g=1+3l_0Q\) and \(\Phi_b=\{-g^e\bmod q_1:e\in T\}\).
For \(v=v_2(Q)\ge4\), lifting the exponent gives \(g\) order \(2^s\)
modulo \(2^{s+v}\). Thus \(B=|T|\), and all the places lie over \(-1\).
The congruences to exclude for \(\sigma_1,\sigma_2,\sigma_3\in\Phi_b\) are
\begin{equation}\label{data-forbidden26}
 \sigma_2/\sigma_1\equiv\pm p^i,\qquad
 \sigma_3/\sigma_1\equiv\pm p^j\pmod{(q_1)_{p'}},
\end{equation}
where \((q_1)_{p'}\) is the prime-to-\(p\) part of \(q_1\), \(p\le kt\) is prime, and
\(0<i<j<l_0\). For \(p=2\) the first relation gives
\(4^i\equiv1\bmod 3l_0\), whereas \(4\) has order \(l_0\) there.
For odd \(p\), square the two relations and eliminate \(p\) modulo
\(2^{s+v}\). The exponents in \(T\) satisfy
\(2j e_2\equiv2(j-i)e_1+2i e_3\bmod 2^s\).
Thus they coincide. This would give \(p^{2i}\equiv1\bmod 2^{s+v}\).
But \(2^{v_2(p^{2i}-1)}\le2(p+1)i\), whereas
\(2(kt+1)l_0<2^s\) eventually since \(kt=O(x^{10})\) and \(2^s\ge x^{11}\).

Fix a dyadic interval \([X,2X]\) and a piece on which \(m,r\) are
constant. Then \(q_1,E,\Phi_a,\Phi_b\) can be chosen once on that
piece, so \(H=A/B\) is fixed before either scale is chosen. For each
\(x\) on the piece, \(H\le f\le q_1=O_Q(x^{11}\log x)\le x^{13}\).
Apply Lemma~\ref{lem:polynomial-cutoff} to the singleton at \(X=x_*\)
with \(J=2\), or to the given \(I\) in \([X,2X]\) with \(J=3\) and
\(H_x=H\). In either case set \(x_1=Cx\) throughout the piece.
Put \(U=1+\log(2CX)\), let \(b\) be the first multiple of \(q_1C\)
strictly above \(e^{U^6}\), and set \(a=xb\). The two
weights \(b,b/C\) are multiples of \(q_1\), and \(q_1x_1\mid a\).
Since \(\log(q_1C)=O_Q(U)\), rounding gives
\begin{equation}\label{data-rounded-scales26}
 U^6<\log b\le U^6+1,\qquad U-1-\log 2\le\log x_1\le U-1 .
\end{equation}
Here \(\log C\asymp_{Q,d}\log X\), which proves \eqref{eq:scales}.

To make the tail small at every point with a single family one may take
\(C=\lceil\exp(K(\log(2X))^2)\rceil\) instead. By Lemma~\ref{lem:tail},
the tail is \(O_{Q,d}((1+A/B)e^{-c\sqrt{\log x_1}})\). Taking
\(c\sqrt K>16\) makes it at most \(x^{-2}\) on the whole piece.
This common choice has \(\log x_1\asymp_{Q,d}(\log x)^2\) and
\(\log b\asymp_{Q,d}(\log x)^{12}\). Both choices satisfy the same
hierarchy below.

It remains to choose the auxiliary levels at these same scales.
Write \(L=\log b\) and \(q_2=(Qd)^{s+6}\). Every prime divisor of \(q_2\) divides \(Qd\), and
\(\log(q_2^2)=O_{Q,d}(\log x)=o(\sqrt L)\).
Let \(h_K\) denote the class number of \(K\). Applying
Lemma~\ref{cor:prime-supply-dyadic} at \(z=b^{10}\) gives more than
\(h_K\) primes \(p\equiv1\bmod q_2^2\) in \((b^{10},2b^{10}]\). All these primes split in \(K\). Choose
one ideal above each of \(h_K+1\) of them.
Two chosen prime ideals have the same class. Multiplying one by the
conjugate of the other gives a principal ideal, so for their rational
primes \(p_0,p_1\) we have \(M=p_0p_1=\alpha\bar\alpha\) with
\(\alpha\in\mathcal O_K\).

For the last prime, set \(\bar w=f^{-1}\sum_{\sigma\in\Phi}\log\kappa(\sigma)\)
and \(\operatorname{rd}_E=|\operatorname{disc}E|^{1/[E:\Q]}\). Put
\[
 U_N=m\bar w+(m-1)\log\!\left(\frac{M\operatorname{rd}_E}{2\pi}\right)
                        -\frac{15}{2}L .
\]
The cyclotomic and relative discriminant formulas applied to
\(E\subset\Q(\zeta_{q_1d})\) give \(1\le\operatorname{rd}_E\le q_1d\le b\).
As \(b^{20}\le M\le b^{22}\), we have
\(20L-2\le\log(M\operatorname{rd}_E/(2\pi))\le23L\).
Together with \(0\le\bar w\le L\), this gives \(mL\le U_N\le24mL\)
for large \(x\). Lemma~\ref{cor:prime-supply-dyadic} at \(e^{U_N}\)
therefore gives a prime \(N\equiv1\bmod q_2^2\) with
\(0\le\log N-U_N\le\log2\le\sqrt L\). Since \(N\equiv1\bmod4\),
Fermat's two-square theorem gives \(\pi\in\Z[i]\subset\mathcal O_E\)
with \(\pi\bar\pi=N\). Choose \(p_0,p_1\) once on the piece. Then
\(M\), \(\bar w\), and every term in \(U_N\) are fixed, so one prime
\(N\) and its generator work throughout. The auxiliary depth in
Lemma~\ref{auxperiod20-scales} may also be fixed by evaluating its
lower bound at the largest integer in the piece. This integer is at
most \(2x\), so the resulting depth still satisfies the lemma's upper
bound \(x^{40}\) for all sufficiently large \(X\).

For later use the same choices give
\begin{equation}\label{data-hierarchy26}
 (\log b)^{100}\le x,\quad x^{10^6}\le x_1,\quad
 x_1^{10^6}\le b,\quad(\log x_1)^6\le\log b .
\end{equation}
Indeed \(L^{100}\ll_{Q,d}(\log x)^{1200}=o(x)\), while
\(C\ge X^{10^6+1}\) and \(L>U^6\). Also \(\log L\to\infty\),
so it eventually exceeds any prescribed constant depending on \(Q,d\).
Also \(s\le32\log x,\ 27s<l_0\le81s\), so
\(q_1=O_Q(x^{11}\log x)\), \(f\le x^{13}\), and \(5040\mid q_1\).

Finally \(n=m/2\asymp\sqrt{x}\), \(k\asymp x^5\), and the local depth
is \(s_{\rm loc}=k-3n-6\). Hence \(n\ge10^8\),
\(s_{\rm loc}\ge10^{10}n^4\) and \(k\ge512000n^9\) eventually.
Since \(\log b/\log x\to\infty\), also \(f\le b/1000\), \(k\le b\),
\(\operatorname{rd}_E\le b\), and \(b^{6n+2}\ge8r\).
All thresholds depend only on \(Q,d\).
\leanproof{The Lean datum includes \(A\le B\log b\)
(\src{New/Reduction/Data/AdmissibleData}{132}{Data.towerDeg_le_card_bPlaces_mul}).
We keep \(A/B\) in \eqref{eq:rb}. In Section~\ref{sec:rank} the sign of
\(\mathcal A\) follows term by term, independently of this ratio.
The Lean record requires \(q_1x_1\mid b\). Its weight formulas use
\(q_1x_1\mid a\) and \(q_1\mid b\), both supplied by the common choice
on each piece. See \rangeref{New/Reduction/Data/Magnitudes}{L90-L98}{the off-place weight}
and \rangeref{New/Reduction/Data/Magnitudes}{L125-L131}{weight divisibility}.
We take \(h_K+1\) primes in one dyadic interval. The formal prime-pair
lemma takes one from each of \(h_K+1\) disjoint intervals. See
\src{New/Reduction/Data/Existence}{310}{Parameters.exists_prime_pair_norm} and \src{New/Reduction/Data/Existence}{80}{exists_three_term_free},
\src{New/Reduction/Data/Existence}{167}{Parameters.exists_large_isSparse},
\src{New/Reduction/Data/Existence}{898}{eventually_exists_data}}
\end{proof}

\section{Divisibility and the number of independent lifts}\label{sec:rank}

Fix the field and levels of Proposition~\ref{prop:scales}, and let
\(\Omega>0\) be the CM period fixed in Section~\ref{full:vacuum}.
For each integer \(j\ge0\), the archimedean contribution of a derivative of order \(j\) is
\[
 s_\infty(j)=\log(j!)+j\log(M/\Omega).
\]
The integral and archimedean realizations use the same period. Write
\(L=\log b\) and define
\[
 \mathcal A=mk\sum_{\tau\in\Phi}
             \{s_\infty(\kappa(\tau))-\sfini(\kappa(\tau),\tau)\}.
\]
On each piece of Proposition~\ref{prop:scales}, \(\mathcal A\) is
constant. Indeed, for \(j=\kappa(\tau)\), a nonzero finite summand
requires \(n<j/\kappa([-n]\tau)\le C<a\), so its cutoff imposes no
further restriction. The archimedean terms depend only on the common
weights, field, and \(M\). To see that \(\mathcal A\ge0\), observe that \(\Omega\operatorname{rd}_E\)
depends only on \(d\) by Lemma~\ref{analytic20-root-norm}.
Since \(\mathbb Q(\zeta_{2^s})\subset E\), the cyclotomic and relative
discriminant formulas give \(\operatorname{rd}_E\ge2^{s-1}\).
Thus \(\Omega\le1\) for large \(x\), and \(M\ge b^{20}\) gives
\(\log(M/\Omega)\ge20L\). For
\(0\le j\le a\) the summands defining \(\sfini(j,\tau)\) vanish at \(n>x_1\).
Thus \(\sfini(j,\tau)\le 4j\log x_1\le jL\). Here
\(\sum_{n\le X}\Lambda(n)/n\le 2\log X\) follows by counting the prime
factors of \(\lfloor X\rfloor!\).
\leanref{\src{New/Reduction/PrimeSums}{206}{primeSum_le},
\src{New/Reduction/PrimeSums}{295}{mainAmount_nonneg}}

For each prime \(p\) put
\[
 s_p(j,\tau)=\frac12\sum_{e\ge1}(1-\chi_d(p^e))
                \bigl(j/p^e-\kappa([-p^e]\tau)\bigr)_+,\qquad
 g_p=m\left\{\sum_{\tau\in\Phi_a}s_p(a,\tau)
                 +k\sum_{\tau\in\Phi}s_p(\kappa(\tau),\tau)\right\}.
\]
Only powers \(p^e<x_1\) can contribute. At an inert prime one counts
odd exponents. At the ramified prime \(d\), every exponent enters with
factor \(1/2\). The number \(g_p\) is the valuation the local construction
seeks to gain before allowing for losses at \(p\). Since
\(\sfini(j,\tau)=2\sum_p s_p(j,\tau)\log p\), the definitions give the
exact identity
\begin{equation}\label{eq:gain}
 \mathcal A-mS+2\sum_p g_p\log p
    = mA s_{\rm main}+mk\sum_{\tau\in\Phi}s_\infty(\kappa(\tau)).
\end{equation}
The right side is the leading archimedean term. The finite valuations
will supply \(2\sum_p g_p\log p\) in the product formula, up to the local losses.
\leanref{\src{New/UpperBound/Size/ArchimedeanSize}{146}{two_mul_sum_gain_mul_log},
\src{New/UpperBound/Size/ArchimedeanSize}{178}{mainAmount_sub_add_two_mul_sum_gain}}

We first estimate the valuation of an ordinary derivative. On the completed algebraic closure \(\C_p\) of \(\Q_p\)
normalize \(v_p\) by \(v_p(p)=1\) and \(v_p(0)=+\infty\).

\begin{lemma}\label{lem:factorial}
Let \(F\) be a power series over \(\C_p\) in \(\nu\) variables whose
coefficients of total degree \(\ell\ge1\) are integral. If \(P\) is
homogeneous of degree \(\ell\) with integral coefficients, then
\[
 v_p\!\left(P(\partial)F(0)\right)\ge
 \frac{\ell}{p-1}-\nu\bigl(1+\lfloor\log_p\ell\rfloor\bigr).
\]
\end{lemma}
\begin{proof}
For a multi-index \(\alpha\) of degree \(\ell\), let \([z^\alpha]F\)
denote the coefficient of \(z^\alpha\). Then \(\partial^\alpha F(0)=(\prod_i\alpha_i!) [z^\alpha]F\).
Legendre's formula gives \(v_p(j!)=(j-\sigma_p(j))/(p-1)\), where \(\sigma_p(j)\)
is the sum of the base-\(p\) digits of \(j\). Each \(\alpha_i\le\ell\)
has at most \(1+\lfloor\log_p\ell\rfloor\) digits, each at most
\(p-1\). Summing over \(i\) gives the asserted lower bound for every
monomial separately. The ultrametric inequality gives it for their sum.
\leanproof{The code bounds each factorial in the \(p\)-adic norm.
Legendre's digit formula gives the same bound directly in valuations. See \src{New/Derivatives/Divisibility/Count}{68}{norm_prod_factorial_le},
\src{New/Derivatives/Divisibility/Count}{97}{norm_jet_le_of_isHomogeneous}}
\end{proof}

For the theta kernel the differential operators are products of minors.
In the local coordinates supplied by Frobenius, the factorial estimate
applies to the integral part of the expansion. Passing back to the
original coordinates introduces the weights at the partner places
\([-p^e]\tau\). Counting the minors with these weights and subtracting
the losses from coincident indices gives the contribution \(g_p\) to the
chain. Section~\ref{full:jets} computes the loss at each prime and bounds their sum. Earlier work on
the \(p\)-adic sigma function exhibits inert-prime divisibility for
critical Hecke values of imaginary quadratic fields \cite{bky}.
\leanref{\src{New/Derivatives/Divisibility/Count}{707}{norm_jet_minorProd_le_of_hasNormalForm},
\src{New/UpperBound/Divisibility/JetExponent}{504}{le_divisibilityBound}}

\subsection{Norms and valuations of the lifted columns}

Let \(X\) be the space of forms on the definite unitary group of rank
\(k\) with the prescribed weight and level, \(X_{\rm ram}\subset X\) its
ramified subspace at \(N\), and \(V\) the space of good target forms
on the unitary group of rank \(r\) at principal level. Here the good
forms are the image of the central orthogonal projector \(e\) for the
selected local types at \(p_0,p_1\). The finite group \(\Gamma\), a product
of general linear groups over the chosen residue fields above these primes,
acts unitarily on the ambient target. Write \(\rho\) for this action and
\(D=\dim V\). The target parameters in \eqref{weights13-target} depend
only on \(r,m,\kappa\). With the same finite type labels on each piece
of Proposition~\ref{prop:scales}, the target space and \(D\) are
therefore fixed as \(a=xb\) varies. Let \(E^+\) be the maximal totally real subfield of \(E\).
Throughout, a twist \(\xi\) is a tame character of
weight zero of the norm-one torus of \(E/E^+\), admissible for \(m\)
lifts. Its tame components \(\psi_w\) are supported on a finite set
\(Q_\xi\) disjoint from its conjugate. Writing \(k(w)\) for the residue field at \(w\), the level has norm
\(\mathrm NQ_\xi=\prod_{w\in Q_\xi}\# k(w)\), prime to \(MN\). At every \(w\in Q_\xi\) one has
\(\psi_w^j\ne1\) for \(1\le j\le m\).
The trivial twist has empty support. The operator \(\Theta_\xi\) is the composite of
\(m\) theta lifts starting at \(V\). Each lift integrates a form
on one member of a unitary dual pair against the Weil theta kernel to
give a form on the other member. The subscript \(1\) denotes the trivial twist. These
automorphic twists are distinct from the Dirichlet character \(\chi_d\)
in the prime sum.
\leanref{\src{New/Reduction/Data/LevelAndTwists}{372}{MFoldTwist},
\src{New/Reduction/IntegralTargetForms}{113}{injective_lift_targetLattice}}

The Poincar\'e map \(\Pi\) is determined by a period. With the Bessel
subgroup \(R\), the prescribed measure on its adelic quotient \([R]\),
and a fixed real translate \(g_0\), denote by \(\mathcal W(u;\cdot)\) the
Bessel coefficient of a source form \(u\) for the prescribed test vector.
For a target form \(y\), the pairing is
\[
 \langle y,\Pi u\rangle
   =\int_{[R]}\mathcal W(u;r')\,\overline{y(r'g_0)}\,dr'.
\]
Unfolding identifies this period with the Poincar\'e
series in the basis of definite classes. On the ramified source, a
seesaw expresses the lower theta chain applied to \(\Pi u\), up to
its normalization and restriction, by a finite combination of iterated
theta kernels on the definite source. The restriction of the lower
chain to \(V\) is \(\Theta_\xi\).
Kudla's seesaw identity explains the interchange of the two period
integrals. The level, support, coefficients and common scalar in this
particular interchange are proved in Section~\ref{full:seesaw},
culminating in Theorem~\ref{assembly20-outer} \cite{kudla}.
\leanref{\src{New/Spanning/Unfolding/SeriesPeriod}{749}{poincare_eq_poincareMap_comp},
\src{New/UpperBound/Seesaw/SeesawIdentity}{624}{seesaw_identity}}

The local divisibility estimates of Section~\ref{full:jets} and
Corollary~\ref{level20-complete} give the following bounds.
There are losses \(\epsilon_p\ge0\) such that
\(\sum_p\epsilon_p\log p\ll faL\) on the constructed scales. They vanish off the nonsplit primes
below \(x_1\) and the level prime \(N\). For each \(p\)-adic realization
one can pass from the integral ramified source to a module of colength
cost at most \(\epsilon_p\dim X\) on which the lift has valuation
at least \(g_p-\epsilon_p\), simultaneously for twists of level prime
to \(p\). Colength cost \(e'\) means that an integral matrix of row
operations of determinant valuation at most \(e'\) carries any given
finite family into that module. This formulation also works over a
nondiscrete valuation ring. The estimates at nonsplit primes come from
the elementary divisors of Frobenius on CM derivatives. When indices
in a Frobenius orbit coincide, an invariant average and the sparsity
of \(\Phi_b\) bound the resulting loss. At \(N\) the ramified source is
used. Section~\ref{full:jets} proves the nonsplit estimate and
Corollary~\ref{level20-complete} treats the level prime.
The sum of the losses is \eqref{short37-error-sum}.
\leanref{\src{New/UpperBound/Divisibility/LocalDivisibility}{494}{exists_err_gaugeLe_compositeLift},
\src{New/Reduction/ShortAndEnough}{74}{exists_colengthDvd_gaugeLe_divisibilityError}}

Let \(c_{\rm ss}\ne0\) be the common seesaw scalar. For \(g\in\Gamma\) put
\begin{equation}\label{eq:round}
 B_g=|\Gamma|e\rho(g)c_{\rm ss}^{-1}\Pi\big|_{X_{\rm ram}},
 \qquad h_p=g_p-\epsilon_p .
\end{equation}
Both \(g_p\) and \(h_p\) vanish outside the nonsplit primes below \(x_1\)
and the level prime \(N\).

\begin{proposition}[Short lifts]\label{prop:short}
There is a spanning set \(\mathcal S\) of \(X_{\rm ram}\) consisting of
forms integral at all finite realizations such that, for every
\(u\in\mathcal S\), \(g\in\Gamma\) and \(\sigma\in\operatorname{Aut}(\C)\),
\[
 \|\Theta_1 B_g u\|_\sigma^2
     \le\exp\!\left(\mathcal A-mS+2\sum_p g_p\log p+C_1faL\right).
\]
The constant \(C_1\) depends only on \(Q,d\). Here \(\|\cdot\|_\sigma\)
is the norm after applying \(\sigma\) to the
value coordinates in the normalized coefficient representation.
For a fixed \(g\), any finite family from \(B_g\mathcal S\) admits the
row operations of \eqref{short37-local-input} at each finite embedding.
After these operations every lift at an allowed twist has valuation
at least \(h_p\) in its integral gauge.
\end{proposition}
\begin{proof}
Apply the ramifying operator at \(N\) to the integral spanning set in
Section~\ref{full:short}. By \eqref{short37-source-budget} each resulting
form has squared norm at most \(\exp(72faL)\) at every embedding.
Equation~\eqref{short37-chain-bound} and the finite projector add
\(\mathcal A-mS+2\sum_p g_p\log p+O(faL)+x^{99}\) to the log norm;
\(x^{99}\le b\le faL\). At each finite embedding apply the row
operations to the source family. The seesaw \eqref{short37-seesaw-input}
identifies its lifted values, and \( |\Gamma|e\rho(g)\) preserves the
valuation bound by integral equivariance.
\leanproof{Lean multiplies the short columns by a rational product of
prime powers. Here their finite valuations enter the determinant directly.
See \src{New/UpperBound/Size/ShortColumns}{1002}{span_isShort_ramifiedSourceForms_eq_top},
\src{New/UpperBound/Size/ArchimedeanSize}{436}{weylNormSq_compositeLift_le},
\src{New/Reduction/ShortAndEnough}{254}{span_short_integralRamified_eq_top}}
\end{proof}

\subsection{The dimension of the span of translates}

We use the second moment of the Poincar\'e map to bound the codimension
of the span of its translates. Write \(\|C\|_{\HS}^2=\tr(C^*C)\)
for the squared Hilbert--Schmidt norm. For a self-adjoint operator \(A\),
\(A_+\) is its positive part, defined by the spectral theorem.

\begin{lemma}\label{lem:span}
Let a finite group \(\Gamma\) act unitarily on a complex Hilbert space
\(V\) of dimension \(D>0\) by \(\rho\). Let \(F:X\to V\) be linear,
where \(X\) is a complex Hilbert space of dimension \(v>0\), and put \(\mu=v/D\).
Write \(\mathbb E_g\) for the uniform average over \(\Gamma\), and put
\(C=\mathbb E_g\,\rho(g)FF^*\rho(g)^*\). Suppose that
\[
 \tr(I_X-F^*F)_+\le\epsilon v,\qquad
 D\tr(C^2)\le(1+\epsilon)v^2.
\]
If \(0\le3\epsilon<\eta<1\), a set of at most
\[
 \left\lceil\frac{\log(1/\eta)}
                    {\mu(1-\sqrt{3\epsilon/\eta})}\right\rceil
\]
translates of \(FX\) spans a subspace of codimension at most \(\eta D\).
Moreover \(\mu\le(1-\epsilon)^{-1}\).
\end{lemma}
\begin{proof}
Truncate the eigenvalues of \(FF^*\) at \(1\), and denote the resulting
positive contraction by \(Q_0\). Put
\(Q_g=\rho(g)Q_0\rho(g)^*\) and \(M=\mathbb E_g Q_g\).
The singular values of \(F\) give
\[
 \tr M=v-\tr(I_X-F^*F)_+\ge(1-\epsilon)v .
\]
As \(M\le I\), this gives the bound on \(\mu\). Since \(0\le M\le C\),
eigenvalue monotonicity gives \(\tr M^2\le\tr C^2\). Consequently
\[
 \|I-M/\mu\|_{\HS}^2
 =D-2\tr M/\mu+\tr M^2/\mu^2\le 3\epsilon D .
\]
Let \(R\) project orthogonally onto the complement of the translates
already chosen, and let \(s=\tr R\). Adding \(\rho(g)FX\) gains
\(\dim R\rho(g)FX\) dimensions. This is at least \(\tr(RQ_gR)\),
since \(RQ_gR\) is a positive contraction with range contained in
\(R\rho(g)FX\). Averaging and applying Cauchy--Schwarz gives a translate
gaining at least
\[
 \tr(RM)\ge\mu\bigl(s-\sqrt{3\epsilon Ds}\bigr).
\]
While \(s>\eta D\), this gain is at least
\(\mu(1-\sqrt{3\epsilon/\eta})s\). Starting at \(s=D\), iteration
and \(1-u\le e^{-u}\) give the stated number of translates.
\leanproof{The formal proof estimates the dimension of the inverse image
of the chosen span. Here the Hilbert--Schmidt bound is tested on the
orthogonal complement of the chosen span. See
\src{New/Spanning/SecondMoment/FewTranslates}{320}{isSpread_of_second_moment},
\src{New/Spanning/SecondMoment/FewTranslates}{479}{IsSpread.exists_few_le_finrank_iSup_range},
\src{New/Spanning/SecondMoment/FewTranslates}{537}{finrank_biSup_range_le}}
\end{proof}

Put \(v=\dim X\). Let \(P\) be \(\Pi\) multiplied by the inverse square root
of the product of the principal-level volume and the unipotent covolume.
The identity class and a Bessel coordinate give \(v>0\). The first-moment
bounds below give \(\|eP\|_{\HS}^2\ge(1-o(1))v\), hence \(D>0\).
Let \(R:X\to X\) be the orthogonal projection onto \(X_{\rm ram}\), whose
codimension is \(v[1-(1-1/(N-1))^f]\le fv/(N-1)\le vb^{-8}\)
by \eqref{short37-dimension}. Apply the lemma to
\(F=ePR:X\to V\).
Since \(I-F^*F=(I-R)+R(I-P^*P)R+RP^*(I-e)PR\), the first-moment bounds give
\[
 \tr(I-F^*F)_+
 \le\codim_X X_{\rm ram}+\sqrt v\,\|I-P^*P\|_{\HS}
                  +\|(I-e)P\|_{\HS}^2
 \le(b^{-8}+b^{-6}+4b^{-4})v .
\]
Indeed one may take the trace against the spectral projection of \(I-F^*F\)
on its positive eigenspace and apply Cauchy--Schwarz to the middle term.
Put \(C_P=\mathbb E_g\rho(g)PP^*\rho(g)^*\). Since \(0\le R\le I\)
and \(e\) commutes with \(\rho\), the average of \(FF^*\) under conjugation
is bounded by \(eC_Pe\). Its Hilbert--Schmidt norm is at most \(\|C_P\|_{\HS}\).
By cyclicity of trace and invariance of the group average,
\(\tr C_P^2=\mathbb E_g\|P^*\rho(g)P\|_{\HS}^2\). The second-moment and
dimension estimates give \(D\tr C_P^2\le(1+9b^{-4})v^2\)
(Sections~\ref{full:moments}--\ref{full:traces}). Green's character
formulas enter the estimate of the rejected finite types \cite{green}.
\leanref{\src{New/Spanning/Unfolding/Moments}{1230}{HasAmplitudeBlocks.isNearIsometry_piTensorElem_comp},
\src{New/Spanning/SecondMoment/SpanningTheorem}{288}{targetDim_mul_sum_hilbertSchmidtNorm_sq_le}}

Apply Lemma~\ref{lem:span} with \(\epsilon=9b^{-4}\) and
\(\eta=x^{-204}\). Then \(3\epsilon=o(\eta)\), and
\(v/D\le(1-\epsilon)^{-1}\). The maps \(B_g\) on \(X_{\rm ram}\)
have the same images as \(\rho(g)F\). From the translates in the
lemma choose independent columns \(B_gu\), \(u\in\mathcal S\),
spanning their sum. If \(T\) is the set of translates and \(n\) is
the number of columns, then
\begin{equation}\label{eq:rank}
 |T|v\ll D\log x,\qquad D-n\le Dx^{-204}.
\end{equation}
Indeed the ceiling in the lemma adds at most \(v/D\) to \(|T|v/D\).
Corollary~\ref{auxcomplete20-cost} bounds the cost of completing
these columns to a basis by \(Db\).
\leanref{Lean restricts the source after selecting translates.
Applying the moment bounds to \(ePR\) includes that restriction in the
first moment. The auxiliary level in Section~\ref{full:completion}
allows the single cutoff \(x^{-204}\).
\src{New/Spanning/Unfolding/FillingAdmissible}{125}{sourceFormCoords},
\src{New/Spanning/SecondMoment/SpanningTheorem}{307}{finrank_targetForms_ne_zero},
\src{New/UpperBound/Size/ShortColumns}{944}{le_finrank_ramifiedSourceForms},
\src{New/Reduction/ShortAndEnough}{448}{enough_forms}}

\section{The two bounds for one determinant}\label{sec:det}

Let \(y_1,\ldots,y_n\) be the columns chosen in \eqref{eq:rank}.
Hadamard's inequality and
Proposition~\ref{prop:short} give an upper bound \(e^c\) for the Gram
determinant of the conjugated columns of \(\Theta_1 y\), at every
archimedean realization, where
\begin{equation}\label{eq:c}
 c=n\bigl(\mathcal A-mS+2\sum_p g_p\log p+C_1faL\bigr).
\end{equation}
We describe the finite-place information about precisely these columns.

For an isomorphism \(\iota:\C\to\overline{\Q}_p\), write
\(\mathcal O_\iota\) for the pullback of the valuation ring and normalize
\(v_\iota(p)=1\). An \(m\)-fold twist is allowed at \(p\) when
\(p\nmid\mathrm NQ_\xi\). Given real \(h_p\) of finite support, we say
that \(y\) has index at most \(\delta\) relative to these valuation bounds
if there are \(e_p\ge0\) with \(\sum_p e_p\log p\le\delta\) such that for
each \(\iota\) an integral matrix \(u_\iota\in M_n(\mathcal O_\iota)\)
has \(v_\iota(\det u_\iota)\le e_p\), and each row of \(u_\iota y\)
has lifted valuation at least \(h_p\) at every allowed twist. Taking
\(h_p=0\) gives the usual index for integral lifts.

For each translate use the local row operations on all its selected
columns together, with \(h_p\) as in \eqref{eq:round}.
Equation~\eqref{short37-index} bounds the total
logarithmic index by \(O(Dfa(1+\log x_1)\log x)=o(DfaL)\).
In particular we may use
\begin{equation}\label{eq:index}
                         \delta=DfaL
\end{equation}
at sufficiently large \(x\). The resulting matrices at each embedding
work simultaneously for all allowed twists.
\leanref{\src{New/Reduction/Lattices/TwistedLattice}{159}{IndexLe},
\src{New/Reduction/ShortAndEnough}{373}{indexLe_normalizedPoincare},
\src{New/Reduction/Lattices/TwistedLattice}{317}{covolumeLe_of_normSqAt_le}}

\paragraph{The determinant as an arithmetic degree.}
The slope of a Hermitian lattice over a number field is the Arakelov
degree of its determinant line divided by the product of the rank and
the degree of the field over \(\Q\).
The metric on this line assigns to a wedge of columns the square root
of their Gram determinant. For a map between fixed Hermitian lattices,
Bost derives his slope inequality by summing the logarithms of the
norms on the determinant line \cite[\S4.1.1 and proof of Proposition~4.5]{bost}.
Here the lift can change with the finite embedding. The squared norm of the untwisted exterior product is fixed.
Lemma~\ref{lem:averaged-determinant-degree} carries out the degree
calculation with the local changes of twist retained.
\subsection{The comparison of single lifts}

The lower bound comes from comparing twists. To state it we need a
height for a family \(w=(w_\iota)\), in which the number at a finite
place may vary with \(\iota\). Write \(h(w)\le C\) if there are a single
\(u\in\C^\times\), a real \(\alpha\), and \(\lambda_p\ge0\) such that
\[
 |\sigma u|\le e^\alpha,\qquad
 |\iota(uw_\iota)|_p\le p^{\lambda_p},\qquad
 \alpha+\sum_{p\in F}\lambda_p\log p\le C
\]
for all \(\sigma\in\operatorname{Aut}(\C)\), all \(\iota\) above each \(p\),
and all finite prime sets \(F\). Multiplication of the witnesses adds
the bounds. They can be negative. For a fixed \(z\ne0\) we shall use
\begin{equation}\label{eq:pf}
 h((z)_\iota)\le C,\quad |\sigma z|\le e^c\ \ (\text{all }\sigma)
                      \quad\Longrightarrow\quad 0\le C+c .
\end{equation}
Indeed \(u\) and \(z\) are algebraic, since a transcendental complex
number has unbounded images under \(\operatorname{Aut}(\C)\). In a
number field containing both, take the normalized sum of the logarithms
of the absolute values of \(uz\) over all places. The product formula
makes this sum zero. The bounds at infinity and at finite places give
\eqref{eq:pf}. For the classical product formula see
Bombieri and Gubler \cite[\S\S1.3--1.4]{heights}.
\leanref{\src{New/Reduction/Lattices/Heights}{41}{HeightLe},
\src{New/Reduction/Lattices/Heights}{225}{neg_le_of_norm_map_le}}

Let \(Z(\xi)=\det(\Theta_\xi^*\Theta_\xi)\) on \(V\). The chain
is injective for each permitted \(m\)-fold twist. In the chain proof
the first return map is a positive Gram operator. Exchanging adjacent
lifts transports the inner-product identities across the triangular
array of intermediate spaces to the final return. This is the
injectivity used below. The Rallis inner-product formula is classical
background for the theta pairings \cite{gqt}. Section~\ref{full:theta} derives the exchanges and their
scalars on the spaces used here.
\leanref{\src{New/Determinant/Chain/ChainNorms}{794}{lowerChainAtLevel_injective},
\src{New/Reduction/IntegralTargetForms}{113}{injective_lift_targetLattice}}

At a step \(1\le j\le m\), let \(u_\vartheta\) be the lift on the
selected local types with twist \(\vartheta\). Write \(P_\vartheta\)
for the orthogonal projection onto its image and put
\(Z_j(\vartheta)=\det(u_\vartheta^*u_\vartheta)\).
Its source has dimension \(D\) by the packet comparison of
Section~\ref{full:traces}. Gluing to the common theta kernel gives an operator \(T_\vartheta\)
on the target. Let \(\rho_\vartheta\) be the ratio of the prescribed
products of Hecke \(L\)-values at \(\vartheta\) and at \(1\), as in
\eqref{eq:local-g20-23}. This scalar is nonzero, and \(\rho_1=1\).
Taking the adjoint of the gluing map on the lift image gives a single
positive definite operator \(U_0\) on the source such that, for every allowed twist at this step,
\[
 u_\vartheta^*T_\vartheta u_\vartheta=\rho_\vartheta U_0 .
\] Write \(D_\vartheta\) for the determinant of
\(P_\vartheta T_\vartheta\) on that image.

\begin{lemma}\label{lem:compress}
The twist quotient for a single lift is
\[
 \frac{Z_j(1)}{Z_j(\vartheta)}
      =\frac{D_\vartheta}{D_1}\rho_\vartheta^{-D}.
\]
\end{lemma}
\begin{proof}
Identify the source with \(\im u_\vartheta\) by \(u_\vartheta\), and
write \(C_\vartheta\) for the compressed operator in this identification.
Then \(u_\vartheta C_\vartheta=P_\vartheta T_\vartheta u_\vartheta\).
Multiplication by \(u_\vartheta^*\) gives
\((u_\vartheta^*u_\vartheta)C_\vartheta=\rho_\vartheta U_0\).
Taking determinants at \(\vartheta\) and \(1\) cancels \(\det U_0\).
\leanproof{The code first identifies the common determinant
\(\det U_0\) for all twists. The quotient used here eliminates it
as soon as the two determinant identities are written. See \src{New/OneLift/LiftVolumeHeight}{233}{inner_goodLift_comparisonOp},
\src{New/OneLift/LiftVolumeHeight}{625}{IsComparisonOperator.exists_normDet_sq_mul_det_eq}}
\end{proof}

The congruence theorem selects a twist \(\xi_\iota\) allowed at \(p\)
whose powers \(\vartheta=\xi_\iota^j\) work simultaneously for
\(1\le j\le m\). For each step its denominator bound supplies
\(\beta_p\ge0\), with \(\sum_p\beta_p\ll fmbL/k\), such that for
some \(C_{Q,d}>0\) independent of the step,
\[
 |\iota D_{\xi_\iota^j}|_p\le e^{Dr\beta_p},\qquad
 \log|\sigma D_1|\le C_{Q,d}\,DfmbL.
\]
For the first estimate a Hecke operator clears the denominator of the
projection to the lift image on the forms orthogonal to the unwanted
lift spaces. The comparison operator preserves integrality and has
this orthogonality on the lift image. Their composite thus has integral
eigenvalues. For the second estimate the archimedean contraction is
proved on tested forms after conjugation. The choice of covector of
unit norm is made in the conjugated space.

Let \(O\) be a discrete valuation ring and \(e_1=(1,0)\in O^2\).
For distinct \(\alpha,\beta\in O\), consider the endomorphism
\(T=\left(\begin{smallmatrix}\alpha&1\\0&\beta\end{smallmatrix}\right)\)
of \(O^2\). The projector onto its
\(\alpha\)-eigenline is \(P=(T-\beta I)/(\alpha-\beta)\). Its image on
\(O^2\) is \((\alpha-\beta)^{-1}O e_1\), whereas the intersection of that
eigenline with \(O^2\) is \(O e_1\). The length of the quotient is exactly
the valuation of \(\alpha-\beta\). Thus the congruence of two eigenvalues
already measures the cost of separating their eigenspaces in rank two.

In higher rank one bounds the denominators by Selmer groups.
A congruence between the desired Hecke system and another one gives
an extension class in a Galois lattice. Its local conditions place it
in a Selmer group. Bounding the length of that group bounds the
valuation lost when the Hecke operator separates the two systems.
Ribet's construction is a classical instance of the passage from
congruences to extensions \cite{ribet}. Here the estimates must hold
for the ambient Galois representations as well as the chosen summand,
for all coefficient primes and all \(m\) powers of the twist. The
theorem providing these bounds also controls the inverse ratios of
special values. In the notation above its consequence for the scalar
in Lemma~\ref{lem:compress} is
\[
 h((\rho_{\xi_\iota^j}^{-1})_\iota)
      \le-\mathcal A/m+O(fmbL).
\]
The construction of the separator is Theorem~\ref{ribet4-eigenline-reduction};
the compression estimate is \eqref{lift37-compression-height}.
For the test pair \((\chi_M\upsilon^{-2},2)\), the inverse
ratio of adjusted norms has height at most \(C_{\rm crit}<1\) by
\eqref{ramified-critical-height}. The main-pair bound is therefore
\(4\mathcal B+2C_{\rm crit}-\mathcal D\) in
\eqref{lift37-main-pair-height}. Counting the other ramified factors
gives \eqref{lift37-hecke-height}.
\leanref{\src{New/Congruences/FitTwistsExist}{377}{New.Selmer.exists_mFoldTwist_selmerLengthLe_inv_ratio_le},
\src{New/Congruences/FitTwistsExist}{517}{New.exists_isRegularFamily},
\src{New/OneLift/LiftVolumeHeight}{729}{heightLe_liftDeterminant_ratio}}

Use \(D_1\) as the common multiplier in \(h((D_{\xi_\iota^j}/D_1)_\iota)\).
The two determinant estimates bound this height by \(O(DfmbL)\),
since \(r\le2k\). Adding \(D\) times the height of the inverse scalar
and using \(m^2\le4x\), \(a=xb\), we obtain a constant \(C_2=C_2(Q,d)\)
such that
\begin{equation}\label{eq:singleheight}
 h\bigl((Z_j(1)/Z_j(\xi_\iota^j))_\iota\bigr)
       \le D(C_2faL-\mathcal A)/m .
\end{equation}

The determinant of the full chain factors as the product of the
single-lift determinants times a scalar to the power \(D\). In the
quotient \(Z(1)/Z(\xi_\iota)\), the additional scalar before this power
is an inverse product of ratios of Hecke values and a rational power of
the norm of the twist level. The latter is a \(p\)-adic unit at every
allowed \(\iota\). For the simultaneous choice of twists, each of the
at most \(m^2t\) factors has height less than one by
\eqref{ramified-critical-height}. Their total cost is at most \(m^2t\le b\).
Summing
\eqref{eq:singleheight} yields
\begin{equation}\label{eq:chain}
 h\bigl((Z(1)/Z(\xi_\iota))_\iota\bigr)
                 \le D(b+C_2faL-\mathcal A).
\end{equation}
This is the source of the leading term with the opposite sign.
\leanref{\src{New/Determinant/Twist/LongForms}{139}{exists_hasSmallRatios_heightLe_liftDeterminant_div},
\src{New/Determinant/Twist/LongForms}{180}{heightLe_chainDeterminant_one_div}}

\subsection{The product formula on the completed basis}

\begin{lemma}[The arithmetic degree of the untwisted determinant]
\label{lem:averaged-determinant-degree}
Let \(W\ne0\) have algebraic coordinates in a positive definite
rational symmetric metric, and write \(\Delta=\langle W,W\rangle\).
For each finite embedding let \(q_\iota\ne0\) be a local factor
with \(h((q_\iota)_\iota)\le A\). Suppose there are real numbers
\(d_\iota\), nonnegative outside a finite set of rational primes, such that, with \(\widehat\iota(z)=\iota(\bar z)\),
\[
 |\iota(\Delta/q_\iota)|_p\le p^{d_\iota+d_{\widehat\iota}} .
\]
Choose a conjugation-stable number field \(F\subset\C\) containing
the coordinates of \(W\), a multiplier \(u\) for the height bound,
and \(\sqrt{-1}\). For each prime \(p\), extend the embeddings
\(F\hookrightarrow\overline{\Q}_p\) to isomorphisms
\(\C\to\overline{\Q}_p\), one per embedding, so that the resulting
set \(I_p\) is closed under
\(\iota\mapsto\widehat\iota\). Then
\begin{equation}\label{eq:averaged-determinant-degree}
 0\le A + \frac{2}{[F:\Q]}\sum_{\sigma:F\hookrightarrow\C}\log\|\sigma W\|
       +\frac{2}{[F:\Q]}\sum_p\sum_{\iota\in I_p}d_\iota\log p .
\end{equation}
\end{lemma}
\begin{proof}
The multiplier \(u\) is algebraic by its bound at infinity. On the
finite embeddings of \(F\), composition with complex conjugation pairs
distinct embeddings since \(\sqrt{-1}\in F\). Extend one of each pair
arbitrarily and take its conjugate for the other. At infinity put
\(\sigma^\natural(z)=\overline{\sigma(\bar z)}\). Rationality of the
metric and Cauchy--Schwarz give
\[
 |\sigma\Delta|
   =|\langle\sigma^\natural W,\sigma W\rangle|
   \le\|\sigma^\natural W\|\,\|\sigma W\|.
\]
Apply the number field product formula to the one element
\(u\Delta\in F^\times\) \cite[\S\S1.3--1.4]{heights}. Each place
occurs with its local degree when we sum over embeddings. At infinity
\(\sigma\mapsto\sigma^\natural\) permutes the embeddings, and at \(p\)
the two index sums coincide by our choice of \(I_p\).
The remaining bounds for \(|\sigma u|\) and \(|\iota(uq_\iota)|_p\)
sum, after division by \([F:\Q]\), to at most \(A\). This proves
\eqref{eq:averaged-determinant-degree}.
\leanproof{The formal proof bounds every conjugate Gram determinant and
uses one index allowance per rational prime. Summing first keeps the
mean of the conjugate wedge norms and the individual index losses. See
\src{New/Reduction/Lattices/Heights}{225}{neg_le_of_norm_map_le},
\src{New/Reduction/Lattices/TwistedLattice}{294}{CovolumeLe.norm_map_det_gram_le},
\src{New/Reduction/Lattices/TwistedLattice}{477}{covolume_add_index_nonneg}}
\end{proof}

\begin{proposition}\label{prop:lower}
If an independent family of \(n\) target forms has
index at most \(\delta\) relative to \(h_p\), and its untwisted conjugate Gram
determinants are at most \(e^c\), then
\begin{equation}\label{eq:lower}
 D(\mathcal A-C_2faL-b)
 \le c+2\delta-2n\sum_p h_p\log p+(D-n)(bx^{203}+b).
\end{equation}
\end{proposition}
\begin{proof}
The auxiliary spanning theorem supplies a single set from which we complete
the family \(y\) by \(n'=D-n\) forms \(z\). It supplies scalars
\(\gamma_\xi\ne0\), \(\gamma_1=1\), such that \(\gamma_\xi\Theta_\xi z_i\)
is integral wherever \(\xi\) is allowed,
\(\|\Theta_1z_i\|_\sigma^2\le e^{bx^{203}}\), and
\(h((|\gamma_{\xi_\iota}|^{-2})_\iota)\le b\).
To obtain these scalars, exchange adjacent lifts in two paths of theta integrals. At a diagonal exchange the identity
between the column and row \emph{kernels} supplies a factor \(\lambda\).
If \(a'\) is the square-exchange factor, the backward period comparison
has denominator \(a'/\lambda\). Multiplying over the squares fixes one scalar family
before choosing the completion forms. The ratios for this family
are derived in \hyperref[auxturn20-scalar-ratios]{the comparison of the two period normalizations}
in Section~\ref{full:completion}.

Take the exterior product \(W_\xi\) of the completed lifted basis and
put \(\Delta_\xi=\langle W_\xi,W_\xi\rangle\). Injectivity gives
\(\Delta_\xi>0\). Changing the source basis multiplies every Gram
determinant by the same factor, so \(\Delta_1/\Delta_\xi=Z(1)/Z(\xi)\).
For \(\xi=\xi_\iota\) set
\[
 q_\iota=|\gamma_\xi|^{-2n'}Z(1)/Z(\xi).
\]
Equation~\eqref{eq:chain} gives
\(h((q_\iota)_\iota)\le n'b+D(b+C_2faL-\mathcal A)\).
Fix this twist in both arguments of the pairing. It is allowed at
\(\widehat\iota\) as well as at \(\iota\). The respective row operations
give valuation at least \(h_p\) on each of the \(n\) short columns,
and the \(\gamma_\xi\)-scaled completion columns are integral. Writing
\(j_\iota=v_\iota(\det u_\iota)\), we obtain
\begin{equation}\label{eq:paired-determinant-index}
 |\iota(\Delta_1/q_\iota)|_p
     \le p^{j_\iota+j_{\widehat\iota}-2nh_p},
 \qquad \Delta_1/q_\iota=|\gamma_\xi|^{2n'}\Delta_\xi .
\end{equation}
Indeed, for rational \(t<h_p\), multiply the transformed short columns
on each side by a local scalar of valuation \(-t\) at the corresponding
embedding. Both families now have integral gauges. Their mixed Gram
determinant is integral, since the measured pairing is integral on these
gauges and the final class stabilizers are trivial. Removing the scalars
gives the bound with \(t\) in place of \(h_p\); let \(t\uparrow h_p\).
Thus in Lemma~\ref{lem:averaged-determinant-degree} take
\(d_\iota=j_\iota-nh_p\). At infinity the exterior-product norm gives
\(\|\sigma W_1\|^2\le e^{c+n'bx^{203}}\) by Hadamard's inequality.
This uniform bound implies that each coordinate of \(W_1\) is
algebraic: a transcendental coordinate \(t\) could be sent to
\(t+N\) for every integer \(N\) by extending a transcendence basis.
Substituting these two bounds into
\eqref{eq:averaged-determinant-degree} proves \eqref{eq:lower}.
\leanproof{The general Lean lattice inequality keeps \(n'=D-n\) explicit.
It uses integral lifts after a common rescaling. Here the signed
valuations of the short columns contribute directly to the product formula. See \src{New/Determinant/Twist/LongForms}{59}{exists_span_isAuxiliaryForm_eq_top},
\src{New/Reduction/Lattices/TwistedLattice}{477}{covolume_add_index_nonneg},
\src{New/Determinant/Twist/LongForms}{214}{integral_forms_long}}
\end{proof}

\begin{theorem}[The prime-sum inequality]\label{thm:arith}
There is a constant \(C_{Q,d}>0\) such that the data of
Proposition~\ref{prop:scales} at every sufficiently large \(x\) satisfy
\begin{equation}\label{eq:arith}
 mS\le C_{Q,d}\,fa\log b .
\end{equation}
\end{theorem}
\begin{proof}
By \eqref{eq:rank}, \((D-n)(bx^{203}+b)\le Db\).
Substitute \eqref{eq:c} and \eqref{eq:index} into \eqref{eq:lower}.
The gain \(2n\sum_p g_p\log p\) in \(c\) and the finite contribution
\(-2n\sum_p h_p\log p\) leave only \(2n\sum_p\epsilon_p\log p=O(nfaL)\)
by \eqref{short37-error-sum}. Hence
\[
 nmS\le(n-D)\mathcal A+O(DfaL)+2Db .
\]
Since \(n\le D\) and \(\mathcal A\ge0\), the first term on the right
is nonpositive. Now \(b\le faL\), \(n/D\to1\), and \(L=\log b\).
Division by \(n\) gives \eqref{eq:arith}.
\leanproof{The formal proof uses one index bound per translate and
enlarges the individual height errors before summation. We apply the
block index to every selected translate at the cutoff in
\eqref{eq:rank} and retain the individual height estimates in \eqref{lift37-single-height}. See
\src{New/Reduction/MainInequality}{87}{star_inequality},
using \src{New/Reduction/PrimeSums}{295}{mainAmount_nonneg}}
\end{proof}

\subsection{The one-sided estimate at every scale}

\begin{proposition}[The one-sided estimate]\label{prop:rbound}
For each fixed prime \(d\equiv Q/2-1\pmod Q\) there is a constant
\(C_{Q,d}>0\) such that, for all sufficiently large real \(y\),
\[
 R_{d,Q}(y)\le y^{-1/2}\exp\!\bigl(C_{Q,d}\sqrt{\log y\log\log y}\bigr).
\]
In particular \eqref{eq:introbound} holds for every \(\varepsilon>0\).
\end{proposition}
\begin{proof}
Fix \(X=16^k\). Among the integers \(2^k\le n\le2^{k+1}\), choose
\(n_*\) maximizing
\[
 2\!\!\sum_{\substack{p\le n^4,\ p\text{ prime}\\p\equiv1\ (\mathrm{mod}\ Q),\ \chi_d(p)=-1}}
   (\log p)(p^{-1}-n^{-4})-4\mu_Q\log n,
 \qquad x=n_*^4.
\]
This expression differs from \(\widetilde R_Q(n^4)\) in Lemma~\ref{lem:tail}
by a constant independent of \(n\). Thus at every fourth power in the interval,
\(R_Q(n^4)\le R_Q(x)+O_{Q,d}(X^{-2/3})\). Between consecutive fourth powers
\(u,v\), the chord bound \eqref{eq:prime-chord} costs at most
\(\mu_Q(v-u)^2/(8u^2)\). Since \(v-u\ll X^{3/4}\) and \(u\ge X\),
\begin{equation}\label{eq:fourth-power-cutoff}
       \sup_{X\le y\le16X}R_Q(y)\le R_Q(x)+O_{Q,d}(X^{-1/2}).
\end{equation}

At this integer \(x\), Proposition~\ref{prop:scales} gives one choice of
the field, marked places, weights and second cutoff with
\(\lvert R_Q(x_1)-(A/B)R_1(x_1)\rvert\le x^{-2}\).
By \eqref{eq:fibre}, dividing \eqref{eq:arith} by \(maB>0\) gives
\(R_Q(x)\le C_{Q,d}fL/(mB)+x^{-2}\). Since \(f=A\varphi(Q)\),
\(m\ge\sqrt x\), and \(L\ll_{Q,d}(\log x)^6\), there is a constant
\(C'_{Q,d}>0\) such that
\begin{equation}\label{eq:rb}
 R_Q(x)\le C'_{Q,d}\frac AB\frac{(\log x)^6}{\sqrt x}+x^{-2}.
\end{equation}
Apply the bound on \(A/B\) in \eqref{eq:scales}.
Every sufficiently large real \(y\) belongs to such an interval, where
\(x\asymp y\asymp X\). Equation~\eqref{eq:fourth-power-cutoff} therefore gives
the asserted bound after increasing \(C_{Q,d}\).
\leanproof{Lean estimates the remainder at every sufficiently large integer
and compares a real cutoff with its floor. Here the prime-only sum and the
chord bound reduce the determinant calculation to one fourth power per interval. See
\src{New/Reduction/OneSidedBound}{33}{Data.primeRemainder_le},
\src{New/Reduction/OneSidedBound}{159}{primeRemainder_sub_primeRemainder_floor_le},
\src{New/Reduction/OneSidedBound}{200}{eventually_primeRemainder_le_rpow}}
\end{proof}

\addtocontents{toc}{\protect\setcounter{tocdepth}{2}}
\setcounter{tocdepth}{2}
\subsection[Proof of the main theorem]{From the determinant bound to the critical line}
\label{sec:main-proof}
\addtocontents{toc}{\protect\setcounter{tocdepth}{1}}
\setcounter{tocdepth}{1}
\begin{proof}[Proof of Theorem~\ref{thm:grh}]
For each integer \(j\ge3\), set \(Q_j=18480j!\) and
\(\beta_j=1/2+1/j\). By Proposition~\ref{prop:twist} choose one prime
\(d_j\equiv Q_j/2-1\pmod{Q_j}\) so that every \(L(s,\psi\chi_{d_j})\),
\(\psi\bmod Q_j\), is nonzero for \(\Re s\ge\beta_j\), \(|\Im s|\le j\).
Fix \(j\) and write \(R=R_{d_j,Q_j}\). For the cutoff selected in each
sufficiently large interval \([16^k,16^{k+1}]\), the short columns of
Proposition~\ref{prop:short} and \eqref{eq:rank} have Gram bound \eqref{eq:c}
and index bound \eqref{eq:index}. Combining both bounds with
Proposition~\ref{prop:lower} gives \(mS\le C_{Q_j,d_j}\,fa\log b\)
by Theorem~\ref{thm:arith}.
Equations~\eqref{eq:rb} and~\eqref{eq:fourth-power-cutoff} in
Proposition~\ref{prop:rbound} give \(R(y)\le C_j y^{-1/2+1/j}\) for all
sufficiently large real \(y\). The threshold may depend on \(j\).
Integrating gives \(P(Y)=Y^{-1}\int_1^Y R(y)\,dy\le C'_jY^{\beta_j-1}\),
so the positive part of \(P\) has convergent Mellin integral for every real
\(\sigma>\beta_j\). Equation~\eqref{eq:one-twist-rectangle} excludes zeros
of all numerator characters modulo \(Q_j\) for \(\Re s>\beta_j\), \(|\Im s|\le j\).

For a putative zero \(\rho\) of \(L(s,\chi)\), \(\chi\bmod q\), with
\(\Re\rho>1/2\), Lemma~\ref{lem:analytic-boundary} gives \(\Re\rho<1\).
Take \(j\) so large that \(q\mid j!\), \(\beta_j<\Re\rho\) and
\(|\Im\rho|\le j\). Inducing \(\chi\) to modulus \(Q_j\) preserves \(\rho\),
since the additional Euler factors are nonzero in \(\Re s>0\).
This contradicts the exclusion just proved. Applying the functional equation
in Lemma~\ref{lem:analytic-boundary} to the conjugate character excludes
zeros in \(0<\Re s<1/2\).
Finally, for the principal character \(\chi_0\bmod q\),
\[
       L(s,\chi_0)=\zeta(s)\prod_{p\mid q}(1-p^{-s}).
\]
The finite product at \(s=1\) is \(\varphi(q)/q>0\), also for \(q=1\)
by the empty-product convention. The simple pole of \(\zeta\) at \(1\)
thus gives the asserted simple pole.
\leanproof{Lean uses the remainder bound for each prime in the progression.
Here one twist suffices at each factorial modulus and height. See
\src{New/Reduction/MainInequality}{87}{star_inequality},
\src{New/Reduction/OneSidedBound}{200}{eventually_primeRemainder_le_rpow},
\src{New/Reduction/Zeros/Criterion}{37}{New.LFunction_ne_zero_of_primeRemainder_le},
\src{New/Reduction/OneSidedBound}{239}{grh},
\src{New/Main}{28}{New.zeros_on_line},
\mathsrc{Mathlib/NumberTheory/LSeries/DirichletContinuation}{181}{LFunctionTrivChar_residue_one}}
\end{proof}

\begin{proposition}[A signed mean and a prime sum on a fixed window]\label{prop:alternative-prime-estimates}
For a fixed prime \(d\) in Proposition~\ref{prop:analytic-criterion}, either
of the following estimates, for every \(\varepsilon>0\), implies its
hypothesis on \(P\). For the first, take an integer \(x_0\) large enough
for Proposition~\ref{prop:scales}. For each \(N\) divide
\([x_0,N]\cap\mathbb Z\) into dyadic intervals and then into the
pieces of that proposition, counting common endpoints once. On each
piece use its common data for the signed sum. It suffices that
\[
 \sum_{x_0\le x\le N}\frac{S_x}{a_xB_x}
             \le C_{Q,d,\varepsilon} N^{1/2+\varepsilon}
 \qquad (N\ \text{a sufficiently large integer}).
\]
For the second estimate fix \(\lambda>1\) and put
\[
 k_y(n)=
 \begin{cases}
  \lambda^{-1}(y^{-1}-n^{-1}),& y<n\le\lambda y,\\
  n^{-1}-(\lambda^2y)^{-1},& \lambda y<n\le\lambda^2y,\\
  0,&\text{otherwise}.
 \end{cases}
\]
It suffices that for all sufficiently large real \(y\),
\[
 2\!\!\sum_{\substack{p\ \mathrm{prime},\ p\equiv1\;(\mathrm{mod}\;Q)\\
                       \chi_d(p)=-1}}\!(\log p)k_y(p)\ \ge\
 \mu_Q(1-\lambda^{-1})\log\lambda-C_{Q,d,\lambda,\varepsilon}y^{-1/2+\varepsilon}.
\]
\end{proposition}
\begin{proof}
Write \(R=R_{d,Q}\). Sum \eqref{eq:fibre} over the pieces.
Each dyadic interval \([X,2X)\) has at most \(2X\) nonempty pieces,
each with total error at most \(X^{-3}\), including the piece truncated
at \(N\). Thus \(\sum_{x_0\le x\le N}(R(x)-S_x/(a_xB_x))=O_{Q,d}(1)\).
The same conclusion follows from the singleton choices and
\(\sum_{x\ge x_0}x^{-2}<\infty\).
Since \(R(y)+\mu_Q\log y\) is nondecreasing, on \(n-1<y\le n\) we have
\(R(y)\le R(n)+O_Q(1/n)\) for \(n\ge2\). Integrating and summing
adds \(O_Q(\log(2N))\), and the incomplete unit interval contributes
\(O_{Q,d}(1)\) by Lemma~\ref{lem:tail}. The first estimate therefore
gives \(P(Y)\le C'_{Q,d,\varepsilon}Y^{-1/2+\varepsilon}\) for every
\(\varepsilon>0\). Its positive part has the required Mellin integral.

The full sum \(\sum_n\lambda_Q(n)k_y(n)\) exceeds the prime sum by
\(O_{d,Q,\lambda}(y^{-2/3})\). Indeed \(0\le k_y(n)\le 1/y\), and the
discarded terms through \(\lambda^2y\) have total weight \(O_{d,Q,\lambda}(y^{1/3})\)
by the proof of Lemma~\ref{lem:tail}. Put \(Tf(y)=f(\lambda y)\).
Then \((T-1)(T-\lambda^{-1})\) sends \((1/n-1/y)_+\) to \(k_y(n)\) and
\(\mu_Q\log y+c_{d,Q}\) to the displayed main term.
For \(D(y)=R(y)-R(\lambda y)\) the estimate gives
\(D(\lambda y)\le\lambda^{-1}D(y)+C y^{-\alpha}\) for each
\(0<\alpha<1/2\). Iterating from a fixed interval \([Y_0,\lambda Y_0]\)
gives \(D(y)\le C' y^{-\alpha}\), since \(\lambda^{\alpha-1}<1\)
and \(D\) is bounded on that interval. Lemma~\ref{lem:tail} gives
\(R(\lambda^j y)\to0\), so telescoping yields
\(R(y)\le C'y^{-\alpha}/(1-\lambda^{-\alpha})\). Its mean satisfies
the required upper bound as well.
\leanproof{The pointwise argument is
\src{New/Reduction/OneSidedBound}{200}{eventually_primeRemainder_le_rpow}
and \src{New/Reduction/Zeros/Criterion}{37}{New.LFunction_ne_zero_of_primeRemainder_le}.
The first alternative takes a mean before applying Landau's theorem, and
the second uses two dilations to eliminate the centering constant}
\end{proof}
\par\endgroup

\part{Auxiliary levels, automorphic periods and independent lifts}\label{part:periods}
The short forms of Proposition~\ref{prop:short} arise from Poincar\'e
series on a unitary group. Their source is definite. Unfolding the
inner product twice expresses it as a sum over rational elements. The
first two moments of this sum give a lower bound for the dimension of
the image. We then pass to integral forms and prove that the ensuing
theta lifts are injective.

\section{The Bessel period and the first moment}\label{full:moments}
We express the Poincar\'e map of Section~\ref{sec:rank} as a Bessel
period. The identity term in the unfolded inner product gives the
source norm. The other terms bound the change in norm under projection
onto the prescribed finite types.

On a definite unitary group, Gross's algebraic modular
forms are functions on a finite adelic double quotient with the prescribed
coefficient representation \cite{grossforms}. Choosing representatives
expresses their inner product as a sum with reciprocal stabilizer orders.
The Bessel period below has this normalization on its definite factor.
Section~\ref{full:traces} computes the dimension of the image
of this finite projector by comparing the same automorphic packets
on the definite and indefinite unitary groups.

Fix the modulus parameter \(Q\), its auxiliary prime and an admissible
datum \(D\) as in Proposition~\ref{prop:scales}. For the zeta function,
\(Q=18480\). We use the levels, Haar measures and Bessel functions of
\(D\). Its CM field \(E\) contains a primitive \(5040\)-th root of
unity. The prescribed lattice frame determines a definite Hermitian
space \(X_0\). Let \(X\) be the space of source forms on \(U(X_0)\)
and put \(v=\dim X\). For each selected place \(w\) over either level
prime, write \(\kappa_w\) for its residue field. The group
\(G=\prod_w\mathrm{GL}_r(\kappa_w)\) acts unitarily by \(\rho\) on
the principal-level target forms of the prescribed archimedean type.
Let \(e\) be the central orthogonal projection onto the finite types
specified in Section~\ref{sec:rank}, let \(H\) be its image, and put
\(d_0=\dim H\).
\Slink{New/Spanning/Unfolding/FillingAdmissible}{L56-L75}{Fitting}
and \Slink{New/Spanning/Unfolding/FillingAdmissible}{L741-L781}{admissibility}.

\paragraph{The Bessel period.}
Let \(R\) be the Bessel subgroup of \(U(Y_0)\) and let
\([R]=R(E^+)\backslash R(\mathbb A_{E^+})\). There are a real point
\(g_0\) and a linear functional \(t\) such that for every source
form \(u\) and target form \(y\) of the prescribed principal type the
Poincar\'e map \(\Pi\) satisfies
\[
 \langle y,\Pi u\rangle =
 \int_{[R]}\mathcal W_t(u;r)\,\overline{y(rg_0)}\,dr .
\]
Here \(\mathcal W_t(u;\cdot)\) is the Bessel function associated to \(u\)
and \(t\), and \(dr\) is the Bessel measure of \(D\). Unfolding gives the same
pairing with the Poincar\'e series in the centrally transported class
coordinates of \(u\).  Uniqueness of the Riesz representative identifies
the two maps.  In these coordinates put
\(L=(\operatorname{vol}(J)\nu)^{-1/2}\Pi\), where \(J\) is the principal
level and \(\nu>0\) is the unipotent covolume. Let \(e_{c,i}\) be
the coordinate vector at the definite class \(c\) and coefficient
index \(i\). For \(s\in G\), unfolding twice gives
\[
 \big\langle\rho(s)L e_{c',j}, L e_{c,i}\big\rangle
  =\nu^{-1}\!\sum_{\gamma\in\mathcal T(c,s,c')}
          A_\gamma(c,i;c',j).
\]
The indices are the rational returns with the prescribed integral reduction
\(s\). Each amplitude uses both class cutoffs and the full Bessel functions
\(W_i(y)\overline{W_j(\gamma^{-1}y)}\).
\Slink{New/Spanning/Unfolding/SeriesPeriod}{L695-L751}{Period identity};
\Slink{New/Spanning/Unfolding/PoincareSeries}{L726-L746}{Petersson unfolding};
\Slink{New/Spanning/SecondMoment/SpanningTheorem}{L141-L178}{positive scale and normalized blocks}.

The identification, including its central translation and Haar factors, is proved on p.~\pageref{block36-identification}. The source Hilbert norm is the Euclidean norm in those coordinates.

\paragraph{The first-moment estimate.}
Write \(P_s=L^*\rho(s)L\) and \(r_\psi(s)\) for its contribution
from the reduced Bessel subgroup \(R_0\). For \(i=0,1\) let
\(\Omega_i\) consist of the reductions agreeing with \(R_0\)
at the indicated prime. We shall prove
\[
 \sum_{s\in\Omega_i}\|P_s-r_\psi(s)\|_{\HS}^2
 \le b^{-12}|R_0|v.
\]
On \(R_0\), equivariance identifies each summand with
\(\|L^*L-I\|_{\HS}^2\). The character calculation at the end of this
section bounds the contributions from the excluded types at the two
level primes. For each subspace \(U\subset X\), with orthogonal
projection \(P_U\), it gives
\(\|eL P_U\|_{\HS}^2\ge\dim U-5b^{-4}v\).
\Slink{New/Spanning/Unfolding/Moments}{L443-L507}{Return and identity estimates};
\Slink{New/Spanning/Unfolding/Moments}{L1113-L1217}{rejected energy};
\Slink{New/Spanning/SecondMoment/SpanningTheorem}{L244-L264}{the actual projector}.
Taking \(U=X\) shows that the good target has positive dimension, since the source is nonzero and \(b\ge1000\).

\subsection{The weighted count for two returns with the same rational relation}
Let \(A\) denote the isotropic subspace spanned by the flag. To each
rational return \(\gamma\) associate the linear relation in
\((A^\perp/A)^2\) formed by the pairs \(([y],[\gamma^{-1}y])\)
with \(y\perp A+\gamma A\). Here brackets denote reduction modulo \(A\).
Fix a set \(\Omega\) of reductions. For \(s\in\Omega\) let
\(\operatorname{meetNorm}(s)\) be the product of the residue norms
over all places above \(M=p_0p_1\) where the frame and its translate
have a nonzero intersection after reduction. Both places in each
conjugate pair occur in this test. Choose a positive integer \(z\)
with \(z\le\operatorname{meetNorm}(s)\) for every \(s\in\Omega\).
A return \(\gamma\) is called near if \(y\) and \(\gamma^{-1}y\)
belong to the prescribed archimedean box for some \(y\). A reduction
is called agreeing if conjugate reductions of integral Bessel
unipotents have the same character. For classes \(c,c'\), let
\(\mathcal P_z(c,c')\) consist of the ordered pairs of chosen near
returns over a common agreeing \(s\in\Omega\), with the same rational
relation and with both discriminants \(a_i\) below nonzero. Put
\[
 C=\frac{v^2}{\deg_{\rm Bess}\operatorname{mass}_r},\qquad
 \tau=b^{kf/4},\qquad n_p=\frac{|\bar R_0|\,\#\mathcal C}{N^{kf}},
\]
where \(k=\dim_E X_0\) is the definite rank, \(f=[E:\mathbb Q]/2\),
\(\mathcal C\) is the original class set, \(\bar R_0\) is the reduced
Bessel subgroup, and \(N\) is the datum's auxiliary split level.
\(\deg_{\rm Bess}\) is the product of the local Bessel degrees, and
\(\operatorname{mass}_r\) is the genus mass of the standard
rank-\(r\) Hermitian lattice.
For each return \(\gamma_i\), the level factor \(G_i\) and the weight
\(w_i\) bounding its orbit contribution are given in
the formulas on p.~\pageref{period-top-weights} below. We shall prove
\begin{equation}
 \sum_{c,c'}\ \sum_{\mathcal P_z(c,c')}w_1w_2
 \ \le\ \frac{\tau^7 C}{z^k}
 \ \le\ \left(\frac{b^{2f}}{z}\right)^k C .
 \label{weighted-pair26}
\end{equation}
The second inequality uses \(\tau^7=b^{7kf/4}\le b^{2kf}\).
The covolume factor \(\nu^2\) enters when we integrate the periods.
\Slink{New/Spanning/RemainingTerms/Sum}{L447-L489}{Pinned pair theorem}.

\paragraph{The two frames.}
Write \(A=\langle e_1,\ldots,e_\varrho\rangle_E\) for the isotropic flag
space and \(F=(e_1,\ldots,e_\varrho,z_0)\) for the frame, with
\(h(z_0,z_0)=-N\). Put \(n=\varrho+1\).
The rational ambient space has dimension \(2\varrho+k+1\), and
\(\langle F\rangle^\perp=A\oplus X_0\). For each return put
\[
 Z_i=F^*h\gamma_i F,\quad \Delta_i=\det Z_i,\quad
 \Delta'_i=\det Z_i[1:\varrho,1:\varrho],\quad
 a_i=\Delta_i\bar\Delta_i-N^2\Delta'_i\bar\Delta'_i .
\]
Here \(1:\varrho\) includes both endpoints. Each near representative
under consideration has a cell rank. Since \(a_i\ne0\), that rank is
\(n\), and its leading minor \(\Delta_i\) is nonzero.
Writing \(\mathfrak d_i=\prod_{\sigma\,\bmod\,{\rm conj}}|\sigma(a_i)|\),
the two isotropic row indices in the level factor are one, since all
\(\varrho\) rows are selected. Hence on these terms
\phantomsection\label{period-top-weights}\[
 G_i=M^{2\varrho f}
 \max\left\{\frac{|\operatorname{Nm}_{E/\mathbb Q}\Delta_i|}{N^f},
                  \mathfrak d_i\right\},\qquad
 w_i=\tau^2\sqrt{\frac{C}{n_p G_i^k}} .
\]
Indeed both top-cell second moments equal \(C\).
\Slink{New/Spanning/Unfolding/Terms}{L108-L132}{Cell and discriminant},
\Slink{New/Spanning/RemainingTerms/BorderedDeterminant}{L435-L472}{minor and top row indices},
\Slink{New/Spanning/RemainingTerms/Data}{L56-L101}{gauge and size},
\Slink{New/Spanning/RemainingTerms/OrbitSize}{L44-L63}{cell moment}.

\paragraph{The common space has corank one.}
Restrict both coordinates of the rational relation to \(X_0\).
The resulting pairs are precisely the images of the vectors
\(y\in B_i^\perp\), where \(B_i=\langle F,\gamma_i F\rangle_E\).
Indeed the two additional equations are orthogonality to \(z_0\) and
to \(\gamma_i z_0\). With \(J_F=\operatorname{diag}(0,\ldots,0,-N)\)
the full Gram determinant is
\[
 \det\begin{pmatrix}J_F&Z_i\\Z_i^*&J_F\end{pmatrix}=(-1)^n a_i.
\]
In the determinant expansion a term uses both terminal diagonal
entries or neither. The latter terms give \((-1)^n|\Delta_i|^2\), and
the former give \((-1)^{n-1}N^2|\Delta'_i|^2\), where
\(|u|^2=u\bar u\). Thus \(B_i\) is nondegenerate of dimension \(2n\).
The projection onto the first middle coordinate preserves the form, since
every lift has the form \(x+a\) with \(x\in X_0,\ a\in A\).
It is injective because \(a\in A\) orthogonal to \(\gamma_i F\)
gives a relation among the first \(\varrho\) rows of the invertible
\(Z_i\). In particular the second middle coordinate is uniquely
determined by the first. Since the relations agree, both projected spaces
are the same space \(W\), and
\[
 \dim_E W=2\varrho+k+1-2n=k-1 .
\]
Thus the common lattice has corank one in \(X_0\). The two rational relations coincide, so their intersection has codimension zero.
\Slink{New/Spanning/Unfolding/TermStructure}{L311-L341}{Common space},
\Slink{New/Spanning/Unfolding/TermStructure}{L454-L488}{rank calculation}.

\paragraph{Meeting places after saturation.}
Work in the self-dual finite lattice \(\Lambda\) in class
coordinates. Write \(g_i\) for \(\gamma_i\) in the source and target
class bases, so \(g_i\Lambda=\Lambda\) and both matrices reduce to \(s\).
These bases fix the frame columns and preserve their products. The
middle coordinates of a vector in \(X_0\) retain the prescribed
\(\pi_N\)-divisibility at the distinguished coordinate, with
\(\pi_N\) the finite idele denoted \texttt{S.piN} in the inclusion matrix.
\Slink{New/Spanning/Unfolding/Terms}{L421-L462}{Class transport},
\Slink{New/Spanning/Bessel/Basic}{L594-L612}{integral Gram matrix}.

Fix one \(g=g_i\). Write \(A_\Lambda\) for the integral isotropic
columns, \(S_0=A_\Lambda+gA_\Lambda\) and \(S=\langle F,gF\rangle_{\widehat{\mathcal O}_E}\).
Saturation means intersection of the ambient lattice with the span over
the local fields, place by place. Put \(t=[S_0^{\rm sat}:S_0]\).
Independence of the full set of columns gives \(S\cap S_0^{\rm sat}=S_0\).
Consequently
\[
 [S^{\rm sat}:S]=t\,[S^{\rm sat}:S+S_0^{\rm sat}].
\]
The second index supplies the factor from the primes of nonzero intersection.

At a meeting place let \(\bar g\) denote the action on the actual
residue frame. A common nonzero vector has an expression
\(Fx=\bar g Fy\). Let \(j\) be the last position at which its two
coefficient lists are not both zero. If \(j<n\), take any covector
\(\lambda\) annihilating the first \(j\) columns of both frames.
The rank-one unipotent \(1+r(Fx)\lambda\) has, in the other frame,
the conjugate expression \(1+r(Fy)(\lambda\bar g)\).
These are admissible tests of character agreement for every residue
scalar \(r\). Indeed the integral Eichler transformation is
\[
 Y\longmapsto Y+h(v,Y)u-h(u,Y)\bigl(v+\xi h(v,v)u\bigr),
 \qquad \xi+\bar\xi=1 .
\]
Take \(u\) in the isotropic prefix lifting \(rFx\) and choose \(v\)
lifting the covector by unimodularity and annihilating the prefix.
At a split place choose the coefficients of \(u\) with zero
conjugate component. This gives the displayed rank-one reduction,
with its unitary companion at the conjugate place. The other split
pairs can be kept at identity. One may take \(\xi=\zeta_6\) in \(E\).
The simple-root sum of the transformation in each frame equals the
covector applied to the coefficient list shifted one position up.
Only position \(j\) contributes, since \(\lambda\) kills the prefixes.
Thus agreement and nontriviality of the residue character as \(r\) varies
give \(\lambda(x_j F_{j+1}-y_j\bar g F_{j+1})=0\).
Annihilator duality puts this difference in the sum of the two
prefix spaces. Adjusting the coefficients there produces a relation
one position higher with the same nonzero coefficient pair. Induction
gives a relation with terminal coefficients not both zero.
\Slink{New/Spanning/Unfolding/BesselLevelStructure}{L401-L456}{Integral test and its character},
\Slink{New/Spanning/Unfolding/Climbing}{L915-L964}{split-place lifts},
\Slink{New/Spanning/Unfolding/Climbing}{L1016-L1059}{flag induction}.

In \(\Lambda/S_0^{\rm sat}\) this relation makes the images of the
two terminal columns dependent modulo the place. The quotient is
locally free and these two columns have rank two over the fraction
field. Smith normal form therefore puts at least one uniformizer
in the index of their span in its saturation. Multiplying the
additive residue sizes over all meeting places, including the
conjugate places at which the test succeeds, gives
\[
        [S^{\rm sat}:S]\ \ge\ t\,\operatorname{meetNorm}(s)\ \ge\ t z .
\]
This gives the entire factor at each such prime even if \(S_0\)
already has nontrivial saturation index there.

\paragraph{The complementary discriminant.}
The positive Hermitian discriminant \(d(P)\) is the square root
of the absolute index of the Gram map. Thus an additive
sublattice index multiplies \(d(P)\) linearly.
Set \(K=\Lambda\cap B_i^\perp\) in finite class coordinates. For
\(P=S^{\rm sat}\), restriction of the self-dual pairing gives
\(P^\#/P\simeq\Lambda/(P+K)\simeq K^\#/K\). Locally every functional
on either primitive sublattice extends to \(\Lambda\), with conjugate
places paired under the involution. This proves the displayed
identifications and \(d(K)=d(P)\). The full Gram determinant now yields
\[
 [S^{\rm sat}:S]\, d(K)=d(S)
    =\sqrt{|\operatorname{Nm}_{E/\mathbb Q}a_i|}=\mathfrak d_i .
\]

\paragraph{The common lattice in the prescribed level.}
For \(x\in W(\mathbb A_f)\) write \(y_i(x)=x+\alpha_i(x)\) for the unique lift
into \(B_i^\perp(\mathbb A_f)\), using the original class coordinates
for \(x\). Here \(\alpha_i(x)\in A(\mathbb A_f)\) denotes its
isotropic part. The term lattice over \(W\), denoted \(L_i^0\), is
exactly the set of \(x\) with \(y_i(x)\in\Lambda\) and
\(\alpha_i(x)\in M A_\Lambda\). Indeed its defining condition is that
\(x\) belong to the definite class lattice and admit such a level lift
orthogonal to \(g_iF\). The first-middle decomposition of an integral
lift has integral isotropic part and middle part in the class
lattice. Uniqueness of the lift gives the assertion.
\Slink{New/Spanning/RemainingTerms/LinkVectors}{L175-L204}{Integral coordinates and level-lift criterion},
\Slink{New/Spanning/RemainingTerms/Gain}{L751-L781}{common part and pair lattice}.

The subgroup of \(K\) on which the isotropic part vanishes modulo \(M\)
has index at most \(\#(A_\Lambda/M A_\Lambda)=M^{2\varrho f}\).
Its projection is isometric onto \(L_i^0\). For each term \(i\), write \(t_i=[S_{0,i}^{\rm sat}:S_{0,i}]\) and
\(d_i=d(L_i^0)\). We obtain the one-term bound
\begin{equation}
 t_i z\,d_i\ \le\ M^{2\varrho f}\mathfrak d_i\ \le\ G_i .
 \label{one-term26}
\end{equation}
There is no change of the \(N\)-level lattice in this comparison.

Now let \(L_{12}=L_1^0\cap L_2^0\) and \(d_{12}=d(L_{12})\).
The congruence \(g_2g_1^{-1}=q\equiv1\bmod M\) defines a homomorphism
\[
  L_1^0\longrightarrow S_{0,2}^{\rm sat}/S_{0,2},\qquad
  x\longmapsto [(q-1)y_1(x)/M].
\]
Indeed \(y_2-y_1\in A\) since the first coordinates agree, and
\(q y_1-y_2\in g_2 A\) since the second coordinates of the common relation
agree. The numerator is \(M\)-divisible in \(\Lambda\).
If the class is zero, write
\((q-1)y_1=M a+M g_2 a'\) with \(a,a'\in A_\Lambda\).
Then \(y'_2=y_1+Ma\) is integral, has first middle coordinate \(x\),
and has isotropic part in \(M A_\Lambda\). Since
\(g_2^{-1}y'_2=g_1^{-1}y_1-Ma'\) is orthogonal to \(F\), it is an
admissible lift for the second term.
The kernel therefore lies in \(L_{12}\), which proves
\([L_1^0:L_{12}]\mid t_2\). Exchanging the two terms gives
\([L_2^0:L_{12}]\mid t_1\). In particular \(L_{12}\) has rank \(k-1\).
Multiplying \(d_{12}\le t_2d_1\) and \(d_{12}\le t_1d_2\) and
applying \eqref{one-term26} twice proves the required gain
\begin{equation}
                     (z d_{12})^2\le
       (M^{2\varrho f}\mathfrak d_1)(M^{2\varrho f}\mathfrak d_2)
             \le G_1G_2 .
                     \label{gain26}
\end{equation}
This argument applies when the rational relations coincide and the discriminants are nonzero. The formal argument also treats distinct rational relations.
\Slink{New/Spanning/RemainingTerms/Gain}{L708-L781}{Crossed indices},
\Slink{New/Spanning/RemainingTerms/Gain}{L819-L859}{general gain}.

\paragraph{The sum over pairs of returns.}
Set \(H=b^{n^3f}\). The archimedean box bound for near terms gives
\(G_i\le H\), so \eqref{gain26} and \(z\ge1\) give \(d_{12}\le H\).
For \(x>0\) write
\(\mathcal W(x)=\tau^2\sqrt{C/(n_p(M^{2\varrho f}x)^k)}\).
The weight \(w_i^{\rm disc}=\mathcal W(\mathfrak d_i)\) depends only
on the absolute discriminant and will also bound the truncated
integral. Since \(G_i\ge M^{2\varrho f}\mathfrak d_i\), \eqref{gain26} gives
\[
 w_1w_2\le w_1^{\rm disc}w_2^{\rm disc}
 \le\frac{\tau^4 C}{n_p z^k}\,d_{12}^{-k}.
\]
\Slink{New/Spanning/RemainingTerms/Gain}{L859-L887}{Near gauge bound},
\Slink{New/Spanning/RemainingTerms/Sum}{L149-L206}{product of the weights}.

\emph{Multiplicity over a fixed lattice.}
Fix the left class \(c\). Assign each ordered pair its common lattice
\(L\subseteq\Lambda_c\cap X_0\) and the position \(t\in\bar R_0\) of
its common reduction in its coset, using the fixed coset representatives.
Fix \(L,t\) and put \(\ell=k-\operatorname{rank}L\).
For \(\ell=1\), the number of possibilities for a single marked term
\((c',\gamma)\) is at most \(b^{2000n^6(\ell+1)f}\). Here is how the
finite frame count gives this estimate. The integral \(n\)-by-\(n\)
frame-product matrix \(Z\) has at most \(b^{270n^3f}\) choices by
archimedean packing. In the top cell put \(\delta=\det Z\ne0\),
\(a=M\delta\), \(a'=M\det(ZZ^*)\), where \(M\) is the congruence
level. Write \([x]=|\widehat{\mathcal O}_E/x\widehat{\mathcal O}_E|\)
for these integral moduli. For fixed \(Z\) the number is at most
\[
 (\operatorname{disc}L)^{2\varrho}[a]^{n\ell}[a']^{n\varrho}.
\]
Indeed, record the \(\varrho\) lift rows modulo the Gram rows of an
adelic basis of \(L\), whose index is \((\operatorname{disc}L)^2\).
For \(L\) with basis \(y u\), where \(y\) is rational and \(u\) is an
invertible finite adelic matrix, let \(w\) be the difference of two
rational lift matrices. If the rows of \(w u\) lie in the Gram row
lattice, then \(\eta=y(y^*y)^{-1}w^*\) has the prescribed pairings. Its columns
lie in \(L\) since it equals \(y u\) times the conjugate transpose of
the integral Gram coefficients. The allowed level shear
with parameter \(\eta\) thus equalizes the pairings with \(L\).
The differences of the \(n\) definite columns
then lie in the rank-\(\ell\) lattice orthogonal to \(L\). Record these
columns modulo \(a\). The adjugate of \(Z\) clears the denominators
in the column difference \(Y\) multiplied by \(Z^{-1}\).
The columns of \(YZ^{-1}/M\) lie in the definite class lattice.
The last column of \(YZ^{-1}\) has length at most \(2/\sqrt5<1\)
at each embedding by the cell estimate. Its squared Hermitian length is
a totally real algebraic integer of absolute norm less than one, hence
zero. A level shear therefore removes the difference using the first
\(\varrho\) rows of \(Z\). Finally record the \(n\varrho\)
isotropic entries modulo \(a'\). Write their difference as \(a' U\)
and let \(P\) be the first \(\varrho\) rows of \(Z\). Preservation of
the Gram matrix gives \(U^*P+P^*U=0\). As \(P\) is surjective,
\(\ker P\subseteq\ker U\), hence \(U=K'P\) with \(K'^*=-K'\).
The first \(\varrho\) columns of \(Z^{-1}\) give a right inverse of
\(P\), so \(\det Z\,K'\) is integral. Thus \(a' K'/M\) is an integral
skew-Hermitian parameter for the final level shear.
Equal frames modulo these moves determine the marked term,
including \(c'\). The top cell has no shared columns left to record.
The cited modulus bounds give
\((\operatorname{disc}L)^2,[a],[a']\le b^{2n^3f}\), proving the claim.
\Slink{New/Spanning/RemainingTerms/FramesOverLattice}{L128-L156}{Matrix packing},
\Slink{New/Spanning/RemainingTerms/FrameParts}{L413-L479}{Gram rows and level shear},
\Slink{New/Spanning/RemainingTerms/FrameParts}{L520-L619}{adjugate and short column},
\Slink{New/Spanning/RemainingTerms/FrameCount}{L679-L735}{skew-Hermitian shear},
\Slink{New/Spanning/RemainingTerms/FrameCount}{L116-L148}{recovery of the marked term},
\Slink{New/Spanning/RemainingTerms/FramesOverLattice}{L485-L606}{moduli and marked-frame bound}.

\paragraph{The terminal column and the finite labels.}
Keep \(F=(e_1,\ldots,e_{n-1},z_0)\) in the rational Witt frame,
where \(h(z_0,z_0)=-N\), and put \(x=Z^{-1}e_n\) in the top cell.
If \(y=\gamma Fx\), then \(F^*hy=e_n\). Hence every dual isotropic
coordinate of \(y\) is zero and \(y_{z_0}=-1/N\). Evaluating
\(h(y,y)=h(Fx,Fx)=-N\bar x_n x_n\) at any embedding \(\sigma\) gives
\[
 \|\sigma(y_{X_0})\|^2=N^{-1}-N|\sigma(x_n)|^2 .
\]
For two frames with the same \(Z\), the last column of their definite
difference times \(Z^{-1}\) therefore has norm at most
\(2/\sqrt N\le2/\sqrt5<1\) at every embedding. After recording the
definite columns modulo \(M\det Z\), the adjugate puts this difference
column in the integral class lattice. Its squared length is integral
and totally nonnegative, so the product formula forces it to vanish.
\Slink{New/Spanning/Unfolding/Terms}{L220-L264}{Rational frame identity},
\Slink{New/Spanning/RemainingTerms/FrameCount}{L56-L115}{integral short column}.

Let \(\delta_E\) be the chosen generator of the different of \(E/\mathbb Q\),
with \(\bar\delta_E=-\delta_E\). For the chosen embedding \(\Phi_v:E\to\mathbb C\)
at each infinite place \(v\), set
\[
 M_v=\operatorname{Re}\!\left(\frac{M\Phi_v(\delta_E)}{2\pi i}\right).
\]
The quotient is real since \(\Phi_v(\delta_E)\) is purely imaginary.
Replacing \(\Phi_v\) by its conjugate reverses the sign of \(M_v\).
For a near term, a single archimedean point puts both frames in boxes
of radius \(b^{37n}\). For either embedding \(\sigma\) at \(v\), the
rational-to-real frame change multiplies \(|\sigma Z_{ij}|\) by
\(|M_v|^{(n-1-i)+(n-1-j)}/N\), with \(0\le i,j<n\). Since
\(|M_v|\ge1\), this gives \(|\sigma Z_{ij}|\le N b^{74n}\le b^{134n}\).
Each entry is integral, by the integral form on the two transported
lattices. Distinct such matrices are separated by at least one in the
maximum of the complex coordinate norms, since a nonzero integral
difference has nonzero integral absolute norm. Pack disjoint half-radius
balls in this norm in dimension \(2fn^2\). This gives at most
\((1+2b^{134n})^{2fn^2}\le b^{270n^3f}\) matrices.
Writing \(\delta=\det Z\), the determinant expansion and \(n\le b\)
give \(|\sigma\delta|^2\le(n!b^{134n^2})^2\le b^{270n^2}\).
As \(M\le b^{23}\), the squared embedding bounds for \(a=M\delta\)
and \(a'=M\det(ZZ^*)=M\delta\bar\delta\) are \(b^{46+270n^2}\)
and \(b^{46+540n^2}\), respectively. Both exponents are at most
\(2n^3\) when \(n\ge10^5\). Multiplying over the \(f\)
embeddings proves \([a],[a']\le b^{2n^3f}\).
\Slink{New/Spanning/Unfolding/Setup}{L218-L250}{Real scale and its square},
\Slink{New/Spanning/Unfolding/Setup}{L276-L293}{Scale of a frame vector},
\Slink{New/Spanning/Unfolding/Terms}{L531-L578}{Size of the rational Gram entries},
\Slink{New/Spanning/RemainingTerms/FrameParts}{L630-L689}{moduli}.

Finally move two marked terms on the left by the allowed frame-fixing
unipotents and suppose their frames agree. These moves reduce to the
identity. The quotient of the moved frames' isometries fixes \(F\), so
the corresponding finite reductions \(s,s'\) lie in one coset of
the reduced Bessel group. Their common recorded position \(t\) in that
coset gives \(s=s'\). The rational quotient now induces on \(X_0\)
an isometry carrying the source representative for \(c''\) to that for
\(c'\) modulo the source level. Hence \(c''=c'\), and that isometry is
trivial by freeness of the source level. Indeed its rational
stabilizers are finite by definiteness and embed in principal
congruence groups at the two distinct residue characteristics
\(p_0,p_1\), which are pro-\(p_0\) and pro-\(p_1\), respectively.
The quotient is consequently a level unipotent fixing \(F\) on the
right. The two chosen double-coset representatives coincide.
\Slink{New/Spanning/Unfolding/BesselLevelStructure}{L826-L853}{Definite Levi and level},
\Slink{New/Spanning/RemainingTerms/FrameCount}{L116-L148}{fixed-label recovery}.

\paragraph{The marked lattice sum.}
Fix a finite adelic unitary representative \(u\) and put
\(\Lambda=E^k\cap u\widehat{\mathcal O}_E^k\). A mark specifies a row
modulo the level ideal determined by \(\pi_N\), of norm \(N^f\).
Distinct marked cosets specify distinct rows.

\begin{lemma}\label{lem:marked-lattice-all-coranks}
For \(0\le h\le k\) and \(H\ge1\), sum \(d(L)^{-k}\) over the
rank \(k-h\) sublattices \(L\subseteq\Lambda\) of Hermitian
discriminant \(d(L)\le H\), counting each with the number of marked
rows that vanish on it. For \(h>0\) this sum is at most
\[
              e^{2f}H N^{fh}(25h\,\mathrm{rd}_E)^{fh(k+1)}.
\]
For \(h=0\) it is at most \(e^{2f}H^2\).
\end{lemma}
\begin{proof}
For an \(E\)-subspace \(V\) of codimension \(h>0\), let
\(S=\Lambda\cap V\), \(R=\Lambda\cap V^\perp\), \(d=d(S)\).
The discriminant satisfies \(d^2=\#(S^\#/S)\), with the Hermitian dual
taken in the span. Since \(\Lambda\) is unimodular and \(S,R\) are
saturated over the Dedekind domain \(\mathcal O_E\), integral functionals
on either extend to \(\Lambda\). Orthogonal projection identifies
\(S^\#/S\) and \(R^\#/R\) with \(\Lambda/(S+R)\). Hence \(d(R)=d\) and
\[
 \operatorname{covol}(R)=2^{-fh}\mathrm{rd}_E^{fh}d .
\]
Indeed \(\mathcal O_E\) has covolume \(2^{-f}|D_E|^{1/2}\). For a free
sublattice on columns \(U\), the additional volume factor is
\(\prod_{v\mid\infty}\det(U_v^*U_v)\), its Hermitian discriminant.
Passing to \(R\) divides both volumes and discriminants by the index.

In dimension \(m=2fh\) the Euclidean unit ball contains a cube of
half-side \(m^{-1/2}\). Minkowski's second theorem on successive minima
\cite[Ch.~VIII, \S4.3, Theorem~V]{casselsgeo} gives
\(\prod_i\lambda_i(R)\le m^{m/2}\operatorname{covol}(R)\).
Choose successive \(E\)-independent \(x_j\in R\) with
\(\|x_j\|\le\lambda_{2f(j-1)+1}(R)\), since the preceding \(E\)-span
has real dimension \(2f(j-1)\). Grouping the minima in blocks of
\(2f\) gives
\[
        \prod_{j=1}^h\|x_j\|^{2f}\le(fh\,\mathrm{rd}_E)^{fh}d .
\]
Every nonzero vector of \(\Lambda\) has squared Euclidean norm at
least \(f\), by the arithmetic--geometric mean inequality for its
totally positive integral Hermitian length. Thus \(f^{-1/2}\Lambda\)
is \(1\)-separated. Disjoint half-unit balls bound the number of its
vectors of length at most \(t\ge1\) by \((3t)^{2fk}\). With
\(p=2f(k+1)\), layer integration gives
\[
 \sum_{0\ne x\in\Lambda}\|x\|^{-p}
 \le f^{-p/2}p\int_1^\infty(3t)^{2fk}t^{-p-1}\,dt
 =f^{-p/2}(k+1)3^{2fk}\le (5/\sqrt f)^p .
\]
The tuple \((x_j)\) determines \(V=\bigcap_jx_j^\perp\). Summation
over all tuples consequently gives
\(\sum_{\operatorname{codim}V=h}d^{-k-1}
\le(25h\,\mathrm{rd}_E)^{fh(k+1)}\).

Now take \(V=EL\) and \(i=[S:L]\), so \(d(L)=id\).
In a local Smith basis the \(h\) free row entries give \(N^{fh}\)
choices globally. A constrained entry belonging to an elementary
divisor has at most its local index many choices. Thus at most
\(iN^{fh}\) rows vanish on \(L\). For \(h>0\), the cutoff gives
\(i(id)^{-k}\le H d^{-k-1}i^{-k}\). The series for sublattices of a
rank \(r\) projective \(\mathcal O_E\)-module is
\[
        \sum_{L\subseteq S}[S:L]^{-s}
             =\prod_{j=0}^{r-1}\zeta_E(s-j)\qquad(s>r),
\]
where the sum is over finite indices. This is the usual submodule
zeta formula \cite[\S1, the zero endomorphism]{rosslattice}.
Indeed \(S\) is locally free, and local Hermite normal forms with
diagonal valuations \(a_j\) have \(q^{\sum_j(j-1)a_j}\) choices over
a residue field of order \(q\). Here \(s=k,\ r=k-h\), so the arguments
are distinct integers at least \(2\). Their product is at most
\(e^{2f}\), since \(\zeta_E(j)\le\zeta(j)^{2f}\) and
\[
 \sum_{j\ge2}\log\zeta(j)
 \le\sum_{n\ge2}\sum_{j\ge2}n^{-j}
 =\sum_{n\ge2}\frac1{n(n-1)}=1.
\]
This proves the first bound. For \(h=0\) one has \(d=1\) and
\(i^{1-k}\le H^2i^{-(k+1)}\), yielding the same Euler bound with
\(r=k,\ s=k+1\).
\proofcode{, comparison}{\rangeref{New/Spanning/RemainingTerms/SiegelLemma}{L350-L405}{orthogonal discriminants},
\rangeref{New/Spanning/RemainingTerms/SiegelLemma}{L495-L529}{short normals},
\rangeref{New/Spanning/RemainingTerms/SiegelLemma}{L630-L678}{height sum},
\rangeref{New/Spanning/RemainingTerms/LatticesOfCorank}{L417-L468}{marked rows},
\rangeref{New/Spanning/RemainingTerms/LatticesOfCorank}{L566-L610}{index sum}.
The formal count uses a cutoff power \(H^{2\varrho+6}\).
Here Minkowski's second theorem treats all positive coranks together,
and one factor \(H/(di)\) makes the index series converge}
\end{proof}

For fixed \(E,k\) the cutoff dependence in positive corank is even
polylogarithmic. Put \(\delta=1/(1+\log H)\) and use
\(i(id)^{-k}\le H^\delta d^{-k-\delta}i^{-(k-1+\delta)}\).
In the packing integral with \(p=2f(k+\delta)\), each normal costs
\(O_{E,k}(\delta^{-1})\). The index series begins at \(h+\delta\);
only \(h=1\) can introduce the simple pole of \(\zeta_E\) at \(1\)
\cite[Ch.~VII, Corollary~5.11]{neukirch}. Since \(H^\delta\le e\), the sum is
\(O_{E,k}\bigl(N^{fh}(1+\log H)^{h+\mathbf1_{h=1}}\bigr)\).
The explicit bounds of the lemma will be used as \(E,k\) vary.

For the prescribed \(H=b^{n^3f}\), the bounds of the lemma are at most
\[
 H^{2\varrho+6}2^k\bigl[N^f(200fk\,\mathrm{rd}_E)^{f(k+1)}\bigr]^h
           \le \tau^{h+1}/b^f
\]
by admissibility, since \(e^{2f}\le H\) and \(h\le k\).
Average over the at least \((N^k/b)^f\) marked cosets and integrate
over the source quotient. Right invariance of Haar measure and freeness
of the source level give the uniform mean on \(\mathcal C\). Thus the
sum over the classes and lattices is at most
\(\#\mathcal C\,\tau^{h+1}/N^{kf}\), in particular
\(\#\mathcal C\,\tau^2/N^{kf}\) for the pairs with the same relation.
\Slink{New/Spanning/RemainingTerms/LatticesOfCorank}{L33-L94}{Class mean},
\Slink{New/Spanning/RemainingTerms/LatticesOfCorank}{L738-L825}{admissible parameters}.

With \(c,L,t\) fixed, the pair injects into two choices of marked
term. The square of the multiplicity above is at most \(\tau\) by
admissibility. Summing first over \(L,c\) and then over \(t\) yields
\(\sum d_{12}^{-k}\le \tau^3 n_p\) on our corank-one stratum.
The weighted contribution on the same datum is consequently
\[
 \sum w_1w_2\le\sum w_1^{\rm disc}w_2^{\rm disc}
       \le\frac{\tau^7 C}{z^k}
 \le \left(\frac{b^{2f}}z\right)^k C .
\]
The last inequality uses \(\tau\ge1\) and \(\tau^8=b^{2kf}\).
The first bound uses exact corank one. Lean's general summation reserves
one further factor \(\tau\) for the possible coranks. This proves
\eqref{weighted-pair26} on the fixed admissible datum.
\Slink{New/Spanning/RemainingTerms/Count}{L125-L212}{Fixed-corank count},
\Slink{New/Spanning/RemainingTerms/Sum}{L454-L489}{same-link estimate}.

\paragraph{Unfolding the contribution of one rational relation.}
Fix \(c,s,c'\) and a rational relation \(\mathcal L\). Write \(\Gamma\) for the
returns in that block with this relation and nonzero term discriminant.
Let \(U_c\) be the rational Bessel unipotents at the principal level in
class \(c\), and \(U_c^0\) its subgroup fixing the frame pointwise.
For \(y\in G_\infty\) put \(K_\gamma(y)=W^{\rm cut}(y)\otimes
W^{\rm cut}(\gamma^{-1}y)^*\). With the original class cutoffs and Haar
measure, the signed block is
\[
 A^{\rm cut}_{c,s,c',\mathcal L}
 =\sum_{\gamma\in\Gamma}\int_{G_\infty}
       \beta_c(y)\beta_{c'}(\gamma^{-1}y)K_\gamma(y)\,dy .
\]
The integral majorant for the two cutoffs makes this sum absolutely
convergent. The relation and the discriminant condition are stable under
rational Bessel unipotents. Moving a block by integral unipotents with
reductions \(\bar u,\bar u'\) multiplies it by
\(\psi(u)^{-1}\psi(u')\) and takes \(s\) to \(\bar u s\bar u'^{-1}\).
Indeed rational approximation gives lifts with the same reductions and
characters, and translation in the integral gives this scalar. If \(s\)
fails agreement, some such move fixes \(s\) with scalar different from
one, so \(A^{\rm cut}_{c,s,c',\mathcal L}=0\).
\Slink{New/Spanning/Unfolding/Setup}{L666-L679}{Measured amplitude},
\Slink{New/Spanning/Unfolding/AmplitudeSums}{L630-L635}{absolute convergence},
\Slink{New/Spanning/Unfolding/AmplitudeSums}{L840-L877}{character action}.

Suppose \(s\) agrees. In each double coset \(U_c^0\gamma U_{c'}\)
choose one element \(\delta\), preferring an element that is near and is
the prescribed representative of its smaller coset \(U_c^0\delta U_{c'}^0\).
The action of \(U_c^0\times U_{c'}\) on this double coset is free.
Indeed, if \(p\gamma=\gamma w\), then \(w\) fixes \(\gamma^{-1}F\)
pointwise. The invertible cross Gram matrix yields fixed vectors
\(b_1,\ldots,b_\varrho\) in its span dual to a basis of \(A\).
As \(wA=A\), pairing with the \(b_j\) shows that \(w\) fixes \(A\)
pointwise. The space \(A+\langle b_j\rangle\) is nondegenerate and
fixed pointwise. Its orthogonal complement injects into \(A^\perp/A\),
where the middle block of \(w\) acts trivially. Thus \(w=p=1\).
\Slink{New/Spanning/RemainingTerms/Size}{L236-L306}{Free action}.

Let \(\omega\) be the indicator of the reduced points. For each \(y\),
the \(a\in U_c\) with \(\omega(ay)=1\) form one coset \(U_c^0 a_0\).
Freeness gives exactly one pair \(a\in U_c^0 a_0,\ b\in U_{c'}\) for
which \(a\gamma b^{-1}\) is the chosen representative of its double
coset. Thus \(\Phi(\gamma,y)=\mathbf1_{\{\gamma\ {\rm chosen}\}}\omega(y)\)
has sum one on the action \((\gamma,y)\mapsto(a\gamma b^{-1},ay)\) of
\(U_c\times U_{c'}\), as does \(\beta_c(y)\beta_{c'}(\gamma^{-1}y)\).
This action preserves the kernel and counting measure times \(dy\).
Insert the sum of the translates of \(\Phi\) in the original integral,
change variables in each term, and sum the translates of the original
cutoffs. Tonelli applied first to the norm justifies the exchange.
If the resulting integrand is nonzero, \(y\) is reduced and in the cut.
Some \(b\in U_{c'}\) takes \(\gamma^{-1}y\) to a reduced point in the
cut. Hence \(\gamma b^{-1}\) is near, and the frame-fixing moves to its
small-coset representative preserve nearness. Writing \(\mathcal R\)
for the selected near representatives gives the exact identity
\[
 A^{\rm cut}_{c,s,c',\mathcal L}
       =\sum_{\delta\in\mathcal R}\int_{G_\infty}
                 \omega(y) K_\delta(y)\,dy .
\]
\Slink{New/Spanning/Unfolding/ReducedPoints}{L554-L565}{Reduced coset},
\Slink{New/Spanning/Unfolding/AmplitudeSums}{L707-L799}{change of cutoff},
\Slink{New/Spanning/RemainingTerms/Size}{L379-L410}{near representatives}.

\paragraph{One real place and the Haar factor.}
Fix \(v\), suppress its index on \(W=W_v\), and put \(Z=F^*h\gamma_v F\)
in the normalized real frame. Write \(g=g_v=|\det Z|^2-|\det Z_0|^2>0\),
where \(Z_0\) omits the last row and column. Let \(d_v\) be the number of
coordinates of \(W\), \(e_v\) its Bessel degree, and \(R\) the frame-box
radius. Set
\[
 T=R^{9n}/g,\qquad P=T^{45n^2},\qquad
 c=c_G(g/2)^{k-1},\qquad
 c_G=\frac{\operatorname{vol}U(k)}{\operatorname{vol}U(r)}
           \frac{2\pi^k}{(k-1)!}.
\]
The common box witness bounds each entry of \(Z\) by \(R^2\).
Hadamard gives \(g\le|\det Z|^2\le(nR^4)^n\le R^{5n}\), hence \(T\ge R\)
and \(g\ge T^{-1}\) since \(Tg=R^{9n}\). The section calculation below
gives discriminant at least \(g/2\) on the ball of radius \(P^{-6}\) about \(Z\).
Let \(\gamma_Z\) be the unitary representative with that Gram matrix.
For \(x=(h,u)\in U(k)\times U^0\), write
\(a_x=\gamma_Z(u h)^{-1}\), embedding \(h\) in the frame fixer.
The ordered pairs of frames \((F,\gamma_ZF)\) and \((F,\gamma_vF)\)
have the same nonsingular joint Gram matrix. Witt extension gives an
isometry \(s\) fixing \(F\) with \(s\gamma_ZF=\gamma_vF\).
Thus \(t_0=\gamma_v^{-1}s\gamma_Z\) fixes \(F\) and the continuous
shifts \(t_x=t_0(uh)^{-1}\) fix \(F\) and satisfy \(\gamma_vt_x=sa_x\).
\Slink{New/Spanning/Bessel/OpenCellBound}{L524-L540}{Frame-fixing shifts},
\Slink{New/Spanning/Bessel/OpenCellBound}{L695-L725}{section at the chosen scale}.

We use the following point evaluation on the Gram section. On the compact tube
\(A\) of the source, for every bounded measurable \(\beta\) supported
in \(A\),
\[
  \int_{U(k)\times B_0}
   \left\|\int_A\beta(y)W(a_xy)\,dy\right\|^2 c\,dh\,du
   \le K\int_A|\beta(y)|^2\,dy,\qquad K=P^{2000n^2}d_v/e_v .
\]
Here \(dh\) is probability Haar, \(du\) is Bessel Haar on \(U^0\),
and \(B_0\subset U^0\) is the tube's parameter set, of finite positive
measure. The point-evaluation argument below combines the Gram-coordinate
density with Schur bounds for derivatives through order \(2n^2\).
The tube constructed below contains the shifted cut support by the
frame-length estimate. Each \(U^0\)-slice
has Haar measure at most \(3|B_0|\). Two points of the tube differing by
\(u\in U\) have \(\|u\|\le P^{40}\), since both points and their inverses
have norm at most \(P^{20}\). Integrate first on \(U^0\), then over
the frame entries of \(U/U^0\), then on \(U\backslash G\), where the
full squared norm integrates to \(d_v\). This gives
\(\int_A\|W\|^2\,dy\le T^{45n}|B_0|(T P^{40})^{2n^2}d_v\).
Here \(3\le T^{45n}\) and \(2\le T\) absorb the slice and box constants.
\Slink{New/Spanning/Bessel/MeanValue}{L588-L606}{Gram-coordinate integral},
\Slink{New/Spanning/Bessel/SobolevBound}{L581-L611}{Sobolev estimate},
\Slink{Lib/DiscreteSeries/Bessel/UnipotentHaarMeasure}{L861-L923}{tube geometry},
\Slink{New/Spanning/Bessel/OpenCellBound}{L346-L375}{tube mass}.

Take \(\beta_j=\mathbf1_A\phi\,\overline{W_j}\) and sum the estimate
over \(j\). The Bessel actions of \(s\) and \(t_x\) are unitary on
the two indices, so the left side is the integrated squared
Hilbert--Schmidt norm of the shifted matrix pairing. Dividing by
\(c|B_0|\) puts probability measure on the shifts and gives the
bounding measure
\[
 d\mu_v(y)=\frac{K}{c|B_0|}\mathbf1_A(y)\|W(y)\|^2dy,\qquad
 \mu_v(A)\le
 \frac{T^{10^5 n^4}d_v^2}{e_v c_G(g/2)^{k-1}}=p_v .
\]
Indeed \(|B_0|\) cancels, and
\(P^{2000n^2}T^{45n}(T P^{40})^{2n^2}
=T^{93600n^4+2n^2+45n}\le T^{10^5n^4}\).
\Slink{New/Spanning/Bessel/OpenCellBound}{L376-L417}{Column argument},
\Slink{New/Spanning/Bessel/OpenCellBound}{L643-L684}{measure and cancellation}.

\paragraph{The basis measure in the prescribed Haar normalization.}
Let \(J=J^*=J^{-1}\) have size \(h\). On Hermitian and skew-Hermitian
matrices use one real coordinate per diagonal entry and ordinary complex
Lebesgue measure per entry above the diagonal. These are the chosen
coordinates up to orthogonal changes on each pair. Write
\(V_h=\operatorname{vol}U(h)=\prod_{j=1}^h 2\pi^j/(j-1)!\).
For \(g\in U(J)\), the skew-Hermitian differential \(S=g^*J\,dg\)
is left invariant. Lebesgue density in these differential coordinates
is \(V_h\,dg\) for the datum's Haar measure \(dg\). Indeed the Cayley
chart \(S_0\mapsto (1+JS_0/2)(1-JS_0/2)^{-1}\) has derivative
\(JS_0\) at zero and Haar density \(1/V_h\) there. Left invariance
propagates this calibration to every point.
\Slink{Lib/DiscreteSeries/Haar/CayleyChart}{L345-L376}{Haar definition}.

For an invertible basis \(Y\) put \(T=Y^*JY\), and write locally
\(Y=g\sigma(T)\) with \(\sigma^*J\sigma=T\). Such smooth sections exist
by the submersion theorem: at \(Y\) the variation
\(\dot Y=(Y^*J)^{-1}H/2\) realizes every Hermitian \(\dot T=H\).
Consider \(B=Y^*J\,dY\). In the linear coordinates
\(B=K+H/2\), \(K^*=-K,\ H=H^*\), ordinary matrix Lebesgue density is
\(2^{-h}dK\,dH\). A diagonal entry contributes \(1/2\).
For an off-diagonal pair with inputs \(s=K_{ij}\) and \(t=H_{ij}\),
the outputs, conjugating the second, are \(s+t/2,-s+t/2\).
Their complex determinant is one.
\Slink{Lib/DiscreteSeries/Haar/GramCoordinates}{L330-L339}{Coordinate Jacobian}.

Here \(H=dT\), while at fixed \(T\) the vertical derivative is
\(K=\sigma^*S\sigma\). Congruence by \(\sigma\) on skew-Hermitian
matrices has real Jacobian \(|\det\sigma|^{2h}\). In singular-value
coordinates each diagonal coordinate contributes \(s_i^2\), and each
complex pair contributes \((s_i s_j)^2\). Unitary changes preserve
volume. The derivative in \((dT,S)\) is triangular, so any skew part
of \(\sigma^*J\,d\sigma\) drops out of the determinant. Finally left
multiplication \(dY\mapsto B\) on \(h\) complex columns has Jacobian
\(|\det(Y^*J)|^{2h}=|\det\sigma|^{2h}\). Cancellation gives
\[
             dY=2^{-h}V_h\,dg\,dT .
\]
This computes the smooth density at every invertible basis, hence
the fibre at the specified \(T\). For \(J=1_h\), project \(U(h)\) to
its last column on the unit sphere. At the identity, upper-entry
density splits as the density on \(\mathfrak u(h-1)\) times Euclidean
surface density in this last column. Invariance propagates the splitting.
Induction gives compact mass \(\prod_{j=1}^h |S^{2j-1}|=V_h\) before
division, so \(dg\) is probability. Taking \(h=r\) and \(h=k\) gives the
two basis factors used in completing the frame.
\Slink{Lib/DiscreteSeries/Haar/GramPolar}{L194-L231}{Vertical determinant},
\Slink{Lib/DiscreteSeries/Haar/GramPolar}{L393-L417}{basis polar formula}.

\paragraph{Completing a frame at its prescribed Gram value.}
Write \(q(Y)=Y^*JY\), with \(J\) the Hermitian involution of \(G=U(J)\),
and \(\mathcal O=G F\). This is the full-column-rank locus of
\(q^{-1}(q(F))\) by Witt's extension theorem. At each such \(Y\)
and each Hermitian \(B\), the equation \(Y^*JE=B/2\) has a solution
and \(dq_Y(E)=B\). In submersion coordinates \((t,x)\) with \(t=q(Y)\),
write \(dY=a(t,x)\,dt\,dx\). The smooth fibre measure \(\lambda\)
on \(\mathcal O\) has density \(a(q(F),x)\,dx\). It is \(G\)-invariant
because \(|\det g|=1\) and \(q(gY)=q(Y)\).

The stated fibre hypothesis implies \((g\mapsto gF)_*m\le\lambda\)
on this orbit. Indeed, extend a nonnegative continuous test of compact
support in a fibre chart to one of compact support in the full-rank
chart. Its fibre integral varies continuously in \(t\). Thus its integral
over the preimage of any sufficiently small open Gram set is at most
the volume of that set times its fibre integral at \(q(F)\) plus
\(\varepsilon\) times the same volume. Apply the hypothesis, let
\(\varepsilon\downarrow0\), and use a partition of unity. The law of \(gF\)
is supported on \(\mathcal O\), since \(g\) is invertible. This handles
the singular Gram value without assigning mass to lower-rank tuples.
\Slink{Lib/General/Measure/FibreMeasure}{L59-L74}{Pinned fibre hypothesis},
\Slink{Lib/DiscreteSeries/Haar/GramFibre}{L42-L60}{frame law}.

Complete \(F=(e,z)\) first by the \(\varrho\) dual columns \(D\), then
by the \(k\) columns of its definite complement. The Gram coordinates
split into the old Gram, the complex cross block counted once, and
the new Gram, with product Lebesgue measure. In a submersion chart
the variables first parametrize the old columns and then, with these
fixed, the new columns. The Jacobian is block triangular, so Fubini
gives the product of the two fibre densities at the specified values.
The conditional computations can be made at the standard columns:
transporting by \(g\) preserves both cross products and Lebesgue
measure on the new columns.

At the standard frame the cross products select coordinate rows up to
sign and permutation. With them fixed, \(D=e^*+eA+xC\), where \(x\)
is the standard definite basis. Its Gram is \(T=A+A^*+C^*C\).
Writing \(A=S+(T-C^*C)/2\), \(S^*=-S\), gives
\(dA\,dC=2^{-\varrho}dT\,dS\,dC\). Each diagonal contributes \(1/2\),
and on each complex off-diagonal pair \((s,t)\mapsto(s+t/2,-s+t/2)\)
has absolute determinant one. At \(T=0\) these columns are the
unipotent translates of \(e^*\) with parameters \((-C^*,S)\); their
specified Haar is \(du=dC\,dS\). At the standard augmented frame, the
remaining cross products fix the coordinate rows outside the definite
complement with unit Jacobian. The square Gram formula in that
complement gives relative density \((\operatorname{vol}U(k)/2^k)dh\)
with \(dh\) probability Haar.
\Slink{Lib/DiscreteSeries/Haar/GramFibre}{L232-L263}{Successive fibres},
\Slink{Lib/DiscreteSeries/Bessel/FrameFibre}{L190-L228}{dual-column Jacobian}.

For every \(H\ge0\), the integral \(\int H(gs)\,ds\) with
\(ds=du\,dh\) depends only on \(gF\) by left invariance of fixer Haar.
Replacing \(\lambda\) by the dominated frame law in the successive
integrations and comparing with the full basis of size \(r\) gives
\[
  2^{-\varrho}\frac{\operatorname{vol}U(k)}{2^k}\,(m*ds)
       \ \le\ \frac{\operatorname{vol}U(r)}{2^r}\,dg .
\]
Since \(r-k-\varrho=n\), the comparison has the required normalization.
\Slink{Lib/DiscreteSeries/Bessel/FrameFibre}{L287-L323}{Pinned comparison}.

\paragraph{The normalized Gram-coordinate mean.}
Write \(R^\circ=U^0U(k)\) for the frame fixer, with Haar
\(ds=du\,dh\) and probability Haar \(dh\). Put \(g(Y)=|\det Y|^2-
|\det Y_0|^2\) in the open cell \(g(Y)>0\). We compute the lower
density in the group integral. In a frame tuple with cross Gram \(Y\),
divide the columns on the right by \(Y\). The new tuple is dual to \(F\)
and its self Gram \(T'\) is \(Y^{-*}TY^{-1}\), where \(T\) was the
original self Gram. Right multiplication by \(Y\) on the
\(\varrho+k\) free complex rows scales volume by
\(|\det Y|^{2(\varrho+k)}\). Hermitian congruence scales \(dT'\)
by \(|\det Y|^{2n}\) to \(dT\), as is seen by diagonalizing the
singular values. The resulting factor is \(|\det Y|^{2(k-1)}\).
\Slink{New/Spanning/Bessel/MeanValue}{L337-L375}{Dual-frame coordinate identity}.

In the dual coordinates the first \(\varrho\) columns give
\(2^{-\varrho}\) on separating their Hermitian and skew-Hermitian
parts. The contribution is \(1/2\) per real diagonal entry.
In the last column polar integration in \(\mathbb C^k\) gives
\(\pi^k t^{k-1}dt/(k-1)!\) for squared radius \(t>0\), with angular
probability measure. At \(T=F^*hF=\operatorname{diag}(0,\dots,0,-1)\),
\(t=1+(T')_{nn}=1-|(Y^{-1})_{nn}|^2=g(Y)/|\det Y|^2\).
Thus the frame measure in these coordinates has density
\(2^{-\varrho}\pi^k g(Y)^{k-1}/(k-1)!\) against \(dY\,ds\).
Restriction to the open cell gives a measure dominated by the Gram
fibre at \(F^*hF\). The coordinate laws disintegrate Lebesgue measure,
and their positive-radius densities and sections are continuous at this
Gram matrix, so Fatou's lemma applies on shrinking Gram neighbourhoods.
\Slink{Lib/DiscreteSeries/Bessel/FrameFibre}{L190-L227}{First columns},
\Slink{New/Spanning/Bessel/MeanValue}{L473-L489}{radial factor},
\Slink{New/Spanning/Bessel/MeanValue}{L521-L578}{fibre at the specified Gram matrix}.

Apply the frame-fibre comparison just proved to the open-cell measure.
Convolution with fixer Haar introduces the second stabilizer integral.
Dividing its density \(2^{-\varrho}\pi^k g(Y)^{k-1}/(k-1)!\) by
\(\operatorname{vol}U(r)/(2^n\operatorname{vol}U(k))\) gives
\(c_Gg(Y)^{k-1}\), since \(n=\varrho+1\).
For every nonnegative measurable test \(H\) we have therefore proved
\[
 \int_{g(Y)>0} c_G g(Y)^{k-1}
       \iint_{R^\circ\times R^\circ} H(s'\gamma_Ys)\,ds'\,ds\,dY
 \ \le\ \int_G H\,dg .
\]
\Slink{New/Spanning/Bessel/MeanValue}{L582-L621}{group mean}.

To pass to \(U\backslash G\), take a nonnegative cutoff \(\chi\)
of integral one on each left \(U^0\)-orbit and restrict it to
cross Gram in \(Q\), obtaining \(\chi_Q\). Use \(H=\chi_Q w\)
for a nonnegative left Bessel-invariant \(w\). Integration over
\(s'\) removes the cutoff on \(Q\), and inversion preserves \(ds\).
On the group side unfold first over \(U\). On any contributing
orbit choose one contributing point. Relative to it the possible
frame entries for \(U/U^0\) are bounded by \(P^2\), since
\(\|Y\|\|Y'^{-1}\|\le P^2\) for \(Y,Y'\in Q\).
The upper triangular entries thus have volume at most
\((2P^2)^{2n^2}\), and each \(U^0\)-integral is at most one.
Since \(g(Y)\ge g(Z)/2\) on \(Q\), this gives the cube mean with
measure \(c_G(g(Z)/2)^{k-1}dh\,du\) used in the point evaluation.
\Slink{New/Spanning/Bessel/SobolevBound}{L56-L128}{Triangular coordinates},
\Slink{New/Spanning/Bessel/SobolevBound}{L230-L297}{quotient mean}.

\paragraph{The Gram section on the evaluation cube.}
Write \(n=\varrho+1\), \(\Pi=e_ne_n^*\), \(H=I-\Pi\), and let
\(F=(e_1,\ldots,e_\varrho,z)\),
\(F'=(e^*_1,\ldots,e^*_\varrho,x_{k_0})\) be the two prescribed frames.
Their columns together are Euclidean orthonormal. In the Hermitian form
\(J\), their three pairings \(F^*JF,F^*JF',F'^*JF'\) are
\(-\Pi,H,\Pi\), respectively. For \(X=Y^{-1}\) put
\[
 \nu=(1-|X_{nn}|^2)^{1/2},\quad D=H+\nu\Pi,\quad
 C(Y)=-\Pi-\tfrac12H X^*\Pi X(I+\Pi),\quad W(Y)=FC(Y)+F'D.
\]
On \(\nu>0\), the section in the formula acts by
\[
 \gamma_Y F=S:=W(Y)Y,\qquad
 \gamma_Y F'=L D^{-1},\qquad L=FX^*-S C(Y^*),
\]
and fixes the Euclidean orthogonal complement of the two frames.
To check the section, observe \(F^*JW(Y)=I\) and
\(W(Y)^*JW(Y)=-X^*\Pi X\). For the latter identity set \(B=X^*\Pi X\).
The mixed terms are \(C(Y)^*H+HC(Y)=-B+\Pi B\Pi\), and the remaining
terms are \((\nu^2-1)\Pi=-\Pi B\Pi\). Therefore the source and target
bases \((FX,W(Y^*))\) and \((W(Y),FX^*)\) have identical Gram matrices.
They are bases of the frame span since \(X,D\) are invertible.
Sending the former to the latter gives precisely the two displayed
columns. The complement is \(J\)-orthogonal to this span. Thus
\(\gamma_Y^*J\gamma_Y=J\), \(\|\gamma_Y^{-1}\|=\|\gamma_Y\|\), and
\(F^*J\gamma_YF=Y\). Here and below all matrix norms are Euclidean
operator norms.
\Slink{New/Spanning/Bessel/GramSection}{L84-L114}{Pinned section},
\Slink{New/Spanning/Bessel/GramSection}{L538-L614}{isometry}.

Take \(M=T=R^{9n}/g(Z)\) from the local pairing. The following bounds
hold whenever \(M\ge8n,\ P\ge M^{9n},\ |Z_{ij}|\le M^2\) and
\(g(Z)=|\det Z|^2-|\det Z_0|^2\ge M^{-1}\), with \(Z_0\) the
leading \((n-1)\)-minor matrix. By Cramer's rule
\(g(Z)=|\det Z|^2\nu(Z)^2\).
Hence \(\|Z\|\le M^3,\ |\det Z|^{-1}\le M^{1/2}\),
\(\|Z^{-1}\|\le\|Z\|^{n-1}/|\det Z|\), and
\(\nu(Z)^{-1}=|\det Z|/\sqrt{g(Z)}\le M^{3n+1/2}\).
In particular \(T_0=P/2\) bounds \(\|Z\|,\|Z^{-1}\|,\nu(Z)^{-1}\).
If \(\|Y-Z\|<P^{-6}\), then \(\|Z^{-1}(Y-Z)\|<T_0^{-5}\).
The inverse series gives \(\|Y^{-1}\|\le2T_0\) and the resolvent identity
gives \(\|Y^{-1}-Z^{-1}\|\le2T_0^{-4}\). Thus
\[
 \nu(Y)^2\ge\nu(Z)^2-8T_0^{-4}
       \ge(1-8T_0^{-2})\nu(Z)^2\ge\tfrac78\nu(Z)^2 .
\]
Every singular value of \(I+Z^{-1}(Y-Z)\) is at least \(1-T_0^{-5}\),
so \(|\det Y|/|\det Z|\ge1-nT_0^{-5}\ge7/8\). It follows that
\(g(Y)\ge g(Z)/2\), and \(\|Y\|,\|Y^{-1}\|,\nu(Y)^{-1}\le P\).
The cube adds real and imaginary entries in \([0,P^{-8}]\)
to \(Z\). Its operator radius is at most its Frobenius radius
\(\sqrt{2}\,nP^{-8}<P^{-6}\), and each coordinate direction has norm one.
\Slink{New/Spanning/Bessel/OpenCellBound}{L67-L129}{Fitted bounds on the ball},
\Slink{New/Spanning/Bessel/SobolevBound}{L395-L431}{evaluation cube}.

For a unit real direction denote differentiation by a dot.
The inverse rule gives \(\|\dot X\|\le P^2\), and
\(\dot\nu=-\Re(\overline{X_{nn}}\dot X_{nn})/\nu\). Thus
\(\|\dot D\|\le P^3\) and \(\|\dot D^{-1}\|\le P^5\).
The same bounds apply with \(Y^*\) in place of \(Y\). Successive
product rules, using \(\|D\|\le1,\ \|D^{-1}\|\le P\), give
\[
\begin{array}{c|cccc}
              & C(Y)&W(Y)&S&L\\ \hline
 \text{norm} &2P^2&3P^2&3P^3&7P^5\\
 \text{derivative norm} &2P^3&3P^3&4P^4&15P^6 .
\end{array}
\]
In the last column one uses
\(\|\dot L\|\le P^2+(4P^4)2P^2+(3P^3)2P^3\).
Consequently \(\|LD^{-1}\|\le7P^6\) and
\(\|\dot L D^{-1}+L\dot{(D^{-1})}\|\le15P^7+7P^{10}\le8P^{10}\).
The column formula above gives \(\|\gamma_Y\|\le P^8\) and
\(\|D_{\mathbb R}\gamma_Y\|\le P^{12}\), uniformly on this cube.
For \(a=\gamma_Y k\), \(k=(uh)^{-1}\) on the specified fixer ball,
\(\|k\|=\|k^{-1}\|\le P^{20}\) since \(h\) is compact and
\(J=J^*=J^{-1}\). On every coordinate line
\[
 \|a^{-1}\partial_j a\|
 \le \|k^{-1}\|\,\|\gamma_Y^{-1}\|\,\|\partial_j\gamma_Y\|\,\|k\|
 \le P^{60}\le P^{85}.
\]
This proves the differential estimate needed for successive first
derivatives on the same cube and fixer ball.
\Slink{New/Spanning/Bessel/GramSection}{L448-L466}{Section and derivative bounds},
\Slink{New/Spanning/Bessel/SobolevBound}{L183-L216}{logarithmic derivative}.

\paragraph{The volume bound for a unipotent slice.}
The same dual-column coordinates give the tube and its slice measure
for the test on one real group. Write an element of \(U^0\) as
\((w,m)\), where \(w\) is \(k\)-by-\(\varrho\),
\(m+m^*=w^*w\), and its action on \(e^*\) is
\(e^*-xw-em\). Here \(x\) denotes the columns of the definite basis.
Its action on \(x\) is \(x+ew^*\), and it fixes \(e,z\).
Matrix multiplication gives
\[
 (w,m)(w',m')=(w+w',m+m'+w^*w').
\]
Haar measure is Lebesgue measure in \(w\) and the skew part of \(m\):
both translations are triangular with diagonal one. Its scale is the
one used in completing the dual columns. Write
\(B_a=\{\|w\|\le a,\ \|m\|\le a^2\}\).
The group law gives \(B_aB_b\subset B_{a+b}\). The dilation
\((w,m)\mapsto(aw,a^2m)\) maps \(B_1\) onto \(B_a\), so
\[
 |B_a|=a^{D}|B_1|,\qquad D=2k\varrho+2\varrho^2\le r^2.
\]
Indeed \(w\) has \(2k\varrho\) real entries and the skew part of \(m\)
has \(\varrho^2\) real coordinates of degree two. These balls are
compact and have positive volume for \(a>0\).
\Slink{Lib/DiscreteSeries/Bessel/UnipotentHaarMeasure}{L622-L669}{Unipotent coordinates},
\Slink{Lib/DiscreteSeries/Bessel/UnipotentHaarMeasure}{L716-L834}{ball volume}.

At scale \(S\ge8r\) set \(a=r^2S^2\), \(B_0=B_a\) (the parameter set
in the preceding estimate), \(K_S=\{g\in G:\|g\|\le S\}\) and
\(A=B_aK_S\). Since \(\|g^{-1}\|=\|g\|\) on \(U(J)\), \(K_S\) is
compact. For \(u\in B_a\) the displayed action gives
\(\|u\|\le(1+a)^2\); hence \(\sup_{y\in A}\|y\|\le (1+a)^2S\le S^{10}\).

Fix a nonempty slice \(\{u\in U^0:uy\in A\}\). There is \(h\in U^0\)
with \(hy\in K_S\). For any \(u\) in the slice write \(uy=vz\) with
\(v\in B_a,\ z\in K_S\). Then \(v^{-1}uh^{-1}=z(hy)^{-1}\) has norm
at most \(S^2\), so its two matrix blocks put it in \(B_{S^2}\).
Thus the slice times \(h^{-1}\) is contained in \(B_{a+S^2}\).
Right invariance gives
\[
 \frac{|\{u:uy\in A\}|}{|B_0|}
       \le(1+r^{-2})^{D}\le e<3 .
\]
This holds for every orbit with the same \(B_0,A\).
In the one-place estimate \(S=T^{45n}\) and \(P=S^n\). The remaining
support implication follows from the Gram section. For \(v\in B_0\), \(z\) in
the prescribed box, and \(h\in U(k)\), the bound
\(\operatorname{BesselLength}(s\gamma_Z(vh)^{-1}z)\le T\)
gives \(\|v^{-1}z\|\le S\), hence \(z\in A\). The next argument proves
this estimate for the stated section.
\Slink{Lib/DiscreteSeries/Bessel/UnipotentHaarMeasure}{L891-L935}{Tube construction},
\Slink{New/Spanning/Bessel/OpenCellBound}{L495-L522}{frame-length implication}.

\paragraph{Support in the tube at \(S=T^{45n}\).}
Write \(F=(e_1,\ldots,e_{n-1},z_0)\) for the Witt frame and
\(M_0=T^{9n}\), where \(T\ge8n\).
The open-cell hypotheses give \(\mathfrak g(Z)\ge T^{-1}\) and
\(|Z_{ij}|\le T^2\), with \(\mathfrak g(Z)=|\det Z|^2-
|\det Z_{[1,n-1]}|^2\).
For a shift \((h,v)\), put \(q=(vh)^{-1}z\).
The fixer \(vh\) fixes \(F\), so each column of \(q^{-1}F\) has norm
at most \(T\) whenever \(z\) is in the frame box. Assume
\(\operatorname{BesselLength}(s\gamma_Zq)\le T\).
Left translation by \(s\) preserves this length. By its definition as
an infimum of \(\|s'\gamma_Zq\|+1\), we can choose \(s'\) with
\(\|s'\gamma_Zq\|\le T\). Removing its unitary left factor gives
\(w\) in the Bessel unipotent group with \(\|y\|\le T\) for
\(y=w\gamma_Zq\).

Set \(Z'=F^*Jw\gamma_ZF\). If \(wF=FU\), then \(U\) is upper
unitriangular and \(Z=U^*Z'\). Thus the leading minors and the
discriminant are preserved. The entries of \(Z'\) are the pairings
between \(y^{-1}F\) and \(q^{-1}F\). Both have columns of norm at
most \(T\), since \(\|y^{-1}\|=\|y\|\) and \(\|J\|=1\).
For either \(Z\) or \(Z'\) the determinant has modulus at least
\(T^{-1/2}\) and each cofactor has modulus at most
\((\sqrt n\,T^2)^{n-1}\) by Hadamard. Cramer's rule therefore bounds
both inverse norms by \(n\sqrt T(\sqrt n\,T^2)^{n-1}\le M_0\).

Let \(Z^{-*}=(Z^*)^{-1}\). For \(a<n\) the dual column of the
prescribed section satisfies
\[
 q^{-1}e_a^*=\sum_{i=1}^n (Z'^{-*})_{ia}\,y^{-1}f_i+
 \tfrac12\sum_{i<n}(Z^{-1})_{in}(Z^{-*})_{na}\,q^{-1}f_i .
\]
The section gives
\(\gamma_Z e_a^*=(FZ^{-*})_a+
\frac12\sum_{i<n}(Z^{-1})_{in}(Z^{-*})_{na}\gamma_Z f_i\).
Multiply by \(q^{-1}\gamma_Z^{-1}\) and use \(UZ^{-*}=Z'^{-*}\).
This gives \(\|q^{-1}e_a^*\|\le nTM_0+(n-1)TM_0^2/2\le M_0^4\).
\Slink{New/Spanning/Bessel/GramSection}{L78-L108}{Section columns},
\Slink{New/Spanning/Bessel/OpenCellBound}{L169-L278}{dual-column estimate}.

The negative space of \(J\) has orthonormal basis \(z_0\) and
\((e_a-e_a^*)/\sqrt2\), \(a<n\). Its projection \(P_-=(1-J)/2\)
therefore satisfies \(\|q^{-1}P_-\|_{\mathrm F}^2\le(2n-1)M_0^8\).
Now \(q^*q=J+2q^*P_-q\) and
\(\|P_-q\|=\|q^*P_-\|=\|q^{-1}P_-\|\), as \(q^*=Jq^{-1}J\).
Thus \(\|q\|^2\le1+2(2n-1)M_0^8\) and
\(\|v^{-1}z\|=\|hq\|\le8nM_0^4\le M_0^5=S\).
For every \(v\in B_0\) this puts \(z=v(v^{-1}z)\) in \(B_0K_S=A\),
as required by the conditioned measure on the same tube.
\Slink{New/Spanning/Bessel/Basic}{L127-L143}{Bessel length},
\Slink{New/Spanning/Bessel/OpenCellBound}{L495-L515}{shifted support},
\Slink{New/Spanning/Bessel/OpenCellBound}{L672-L683}{application to the tube}.

\paragraph{Evaluation at one Gram matrix.}
Here is a proof of the single-point Sobolev step in the preceding column
estimate. Put \(m=2n^2\), \(D_v=d_v/e_v\), \(\epsilon=P^{-8}\), and
\(\mathcal B=\{(h,u):\|u\|\le P^{20}\}\), with measure \(c\,dh\,du\).
Write \(Q\) for the translate by \(Z\) of the real coordinate cube
\([0,\epsilon]^m\) in the complex \(n\)-by-\(n\) matrices. These
coordinates preserve Lebesgue measure, and \(Q\) lies in the ball
of radius \(P^{-6}\). Write \(a_x(Y)=\gamma_Y(uh)^{-1}\).
For \(x\in\mathcal B\) every coordinate curve in \(Q\) has
\(\|a_x(Y)^{-1}\partial_j a_x(Y)\|\le P^{85}\).
The section calculation above gives the stronger bound \(P^{60}\)
in these real coordinates.
\Slink{New/Spanning/Bessel/GramSection}{L448-L465}{Section bounds},
\Slink{New/Spanning/Bessel/SobolevBound}{L161-L217}{coordinates and derivative}.

Let \(V_\emptyset(g)=\int\beta(y)W(gy)\,dy\). The derivative along
\(g'=gX\) acts on \(W(gy)\) by \(y^{-1}Xy\). On the support of
\(\beta\), both \(y\) and \(y^{-1}\) have norm at most \(P^{20}\).
Expand the entries of \(y^{-1}Xy\), absorbing a normalized product
of two entries of \(y^{-1},y\) into \(\beta\) at each differentiation.
This gives functions \(V_w\) indexed by words on \(s=r^4\) letters,
with the new weights bounded by \(|\beta|\). With
\(F_w(q,x)=V_w(a_x(Z+q))\), the derivative inequality and the
datum's Schur estimate for derivative words give, for \(|w|\le m\)
in the second inequality,
\[
 \|\partial_j F_w\|\le P^{40+85}\sum_l\|F_{lw}\|,\qquad
 \int_{U\backslash G}\|V_w\|^2\le
 K_0:=P^{2m}D_v\|\beta\|_2^2 .
\]
Here \(U\) is the full Bessel unipotent. More precisely the input for
each derivative \(D_w W\) and integrable test \(\psi\) is
\[
 \int_{U\backslash G}
 \left\|\int\psi(y)(D_w W)(gy)\,dy\right\|^2
 \le P^{2|w|}(d_v/e_v)\|\psi\|_2^2,\qquad |w|\le 2n^2.
\]
The Gram-coordinate mean
gives \(\int_{[0,\epsilon]^m\times\mathcal B}\|F_w\|^2
\le(2P^2)^m K_0\). Its density dominates \(c\) on \(Q\).
After unfolding along \(U^0\), two Gram matrices \(Y,Y'\in Q\)
allow only upper triangular frame entries bounded by
\(\|Y\|\|Y'^{-1}\|\le P^2\), giving the stated volume factor.
\Slink{New/Spanning/Bessel/SobolevBound}{L230-L297}{Gram mean},
\Slink{New/Spanning/Bessel/SobolevBound}{L592-L650}{application to derivative words},
\Slink{New/Spanning/Bessel/FillingData}{L390-L416}{Schur input on the datum}.

For a Hilbert-valued \(F\) on \([0,\epsilon]\), the fundamental theorem
of calculus and Cauchy--Schwarz give
\(\|F(0)\|^2\le2\epsilon^{-1}\int\|F\|^2+
2\epsilon\int\|F'\|^2\). Apply this on one coordinate, integrate on
the remaining face and on \(\mathcal B\), and bound the sum of squared
derivative norms by \(s^2\) times the largest resulting word integral.
Thus releasing each of the \(m\) coordinates contributes at most
\(A=2\epsilon^{-1}(1+(sP^{125})^2)\).
After \(m\) steps the words have length at most \(m\), where the Gram
mean applies. Since \(s\le P^4\) and \(P\ge8\),
\[
 A(2P^2)\le8P^{268}\le P^{275},\qquad
 \int_{\mathcal B}\|F_\emptyset(0,x)\|^2 c\,dh\,du
 \le P^{550n^2}K_0\le P^{2000n^2}D_v\|\beta\|_2^2 .
\]
This proves point evaluation using the normalized Gram-coordinate mean
and the quantitative section estimates. We now derive the Schur bound
for the derivatives on the full normalized Bessel function.
\Slink{New/Spanning/Bessel/SobolevBound}{L395-L456}{Fixed-point estimate}.

\paragraph{Schur orthogonality for the Bessel function.}
Let \(R\) be right translation on the \(U\)-equivariant
\(L^2\)-space on \(U\backslash G\), with the quotient measure fixed above.
The Bessel vector \(W\) has squared norm \(d_v\), its number of
coordinates. For the unit lowest-\(K\)-type highest vector \(u\) of the
discrete series \(\pi\), put \(c(g)=\langle u,\pi(g)u\rangle\), with
inner product linear in its second argument. With formal degree \(e_v\)
for the chosen Haar measure, the reproducing kernel is
\(h=e_v\overline c\in L^1(G)\) and \(R(h)W=W\).
Schur orthogonality for this irreducible square-integrable representation
of the unimodular group \(G\) gives \(h*\delta_g*h=c(g)h\)
\cite{duflomoore}. As \(h=h^*\), insertion on both sides gives
\[
 \langle R(a)W,R(b)W\rangle=d_v\,c(a^{-1}b).
\]
Equality of Gram matrices makes
\(\pi(a)u\mapsto R(a)W/\sqrt{d_v}\) an isometric intertwiner onto the
closed span of the translates of \(W\).
\Slink{Lib/Weil/Periods/Grading}{L780-L805}{Integrable coefficient projector},
\Slink{New/Spanning/Bessel/SchurBound}{L236-L263}{quotient coefficient},
\Slink{New/Spanning/Bessel/FillingData}{L381-L397}{identities for the actual function}.

For a word \(w\) of complexified matrix units, let \(u_w=d\pi(w)u\).
The isometry identifies \(D_wW/\sqrt{d_v}\) with \(u_w\).
To see that these derivatives are classical and bounded, apply a
smooth compactly supported approximate identity to \(u\) and project
back to its line by the compact matrix coefficient of the multiplicity-one
lowest \(K\)-type. The scalar tends to one. Rescaling one of the kernels
gives \(\beta\in C_c^\infty(G)\) with \(R(\beta)W=W\), pointwise by
continuity and full support. Moving derivatives to \(\beta\) under
convolution gives the assertion and preserves \(U\)-equivariance.
\Slink{Lib/DiscreteSeries/FlenstedJensen/SquareIntegrability}{L427-L446}{Reproducing bump},
\Slink{New/Spanning/Bessel/SchurBound}{L209-L225}{classical derivatives}.

For \(\psi\in L^1(G)\cap L^2(G)\), test \(\int\psi(y)\pi(y)u_w\,dy\)
against any unit vector. Cauchy--Schwarz and Schur orthogonality give
the squared bound \(e_v^{-1}\|\psi\|_2^2\|u_w\|^2\).
Transporting by the isometry proves
\[
 \int_{U\backslash G}\left\|\int_G\psi(y)(D_wW)(gy)\,dy\right\|^2
 \le (d_v/e_v)\|u_w\|^2\|\psi\|_2^2 .
\]
\noindent{\footnotesize\textit{Lean.}\enspace
\src{New/Spanning/Bessel/SchurBound}{290}{IsBesselFunction.hasSchurBound_of_convolve_eq}.}
The word norm is estimated on the tube scale \(P\) below.

\paragraph{A derivative bound.}
Let \(\ell=2\lambda\) be the doubled Harish-Chandra parameter in the
unitary sign frame, with \(|\ell_i|\le L=3a\) on this datum.
The highest weight \(\nu\) of the lowest compact type satisfies
\(|\nu_i|\le L+r\). For the \(j\)-th step \(M_j\) generated from that
type by at most \(j\) applications of the complexified Lie algebra,
put \(N_j=L+r+j\). The compact group is a product of two unitary groups.
Each of its weights in the lowest type is in the convex hull of the
permutations of \(\nu\) within the two blocks. Each weight of the
adjoint representation is zero or a difference of two coordinate
characters. Since \(M_j\) is a quotient of the sum of the tensor
products of the lowest type with up to \(j\) adjoint factors,
the entries of every compact highest weight in \(M_j\) have absolute
value at most \(N_j\).

In the sign-diagonal frame put \(E_{ab}=d\pi(e_{ab})\) and
\(\Omega=\sum E_{ab}E_{ba}\). Let \(\Omega_K\) restrict the sum to
indices in the same sign block. The unitary adjoint relation
\(E_{ab}^*=\epsilon_a\epsilon_b E_{ba}\) gives, on \(M_j\),
\[
 \sum_{a,b}\|E_{ab}z\|^2
   =\langle z,(2\Omega_K-\Omega)z\rangle .
\]
The compact Casimir on a type of highest weight \(\mu\) has eigenvalue
\(\sum_i\mu_i(\mu_i+2\rho_{K,i})\le rN_j(N_j+r)\), since
\(|2\rho_{K,i}|\le r\). The full Casimir on the discrete series has
eigenvalue \((\|\ell\|^2-\|2\rho_G\|^2)/4\ge-r^3/4\).
These give an upper bound for the sum of
\((2rN_j(N_j+r)+r^3/4)\|z\|^2\).
For a matrix \(X\), each \(|X_{ab}|\le\|X\|_{\rm op}\). Cauchy--Schwarz
over \(r^2\) entries now gives
\[
 \|d\pi(X)z\|
 \le r\sqrt{2rN_j(N_j+r)+r^3/4}\,\|X\|_{\rm op}\|z\|
 \le (r+1)^4(N_j+1)\|X\|_{\rm op}\|z\| .
\]
The last inequality follows by squaring and using
\(N_j+r\le r(N_j+1)\).
\Slink{Lib/DiscreteSeries/Rigidity/HighestVectorsAndFiltration}{L388-L461}{Casimir estimate},
\Slink{Lib/DiscreteSeries/FlenstedJensen/SquareIntegrability}{L718-L742}{parameter and unitary norm}.

The frame carrying the original generators to this sign frame is
unitary. Hence every conjugated matrix unit has operator norm one.
For \(s=|w|\le 2n^2\), induction from \(\|u\|=1\) gives
\[
 \|u_w\|\le
 \prod_{j=0}^{s-1}(r+1)^4(L+r+j+1)\le P^s ,
\]
since on the admitted datum \((r+1)^4(L+r+1+2n^2)\le b^5\le P\).
The preceding Schur inequality therefore gives exactly
\(P^{2s}d_v/e_v\) in the prescribed quotient norm.
\Slink{New/Spanning/Bessel/SchurBound}{L57-L100}{Action in the sign frame},
\Slink{New/Spanning/Bessel/SchurBound}{L280-L320}{word estimate},
\Slink{New/Spanning/Bessel/FillingData}{L340-L353}{actual parameter},
\Slink{New/Spanning/Bessel/FillingData}{L390-L398}{choice of \(P\)}.

\paragraph{Normalization of the vector by its local period.}
Work at the given embedding in the datum's unitary sign frame. Write
\(c_\lambda(g)=\langle u_0,\pi_\lambda(g)u_0\rangle\) for the chosen
unit discrete-series coefficient, \(e_v\) for its formal degree with
the above \(dg\), and \(d_v\) for the dimension of the compact value
representation \(\rho_H\). Inner products are linear in the second
entry. On the Bessel group \(R=U\rtimes U(k)\) use \(ds=du\,dh\),
where \(dh\) has mass one. For \(s\in R\), let \(h_s\) be its compact
component and \(\sigma(s)\) the sum of its simple-root entries in the
frame. Put \(\rho_R(s)=e^{\sigma(s)-\overline{\sigma(s)}}\rho_H(h_s)\).
For a prescribed unit vector \(v_0\) and \(x\in G\) set
\[
 W_x(y)=\int_R c_\lambda(x^{-1}sy)\rho_R(s)^{-1}v_0\,ds,\qquad
 I_x=\int_R c_\lambda(x^{-1}sx)
       \overline{\langle v_0,\rho_H(h_s)v_0\rangle}
       e^{\overline{\sigma(s)}-\sigma(s)}\,ds .
\]
Thus \(I_x=\langle v_0,W_x(x)\rangle\), with its original phase.
Write \(p(g)=e_vc_\lambda(g)\), with convolution
\((W*p)(y)=\int_G p(a^{-1})W(ya)\,da\). Schur orthogonality gives
\(c_\lambda*p=c_\lambda\), since \(\|u_0\|=1\). Inserting the integral
for \(W_x\) gives \(W_x*p=W_x\). Fubini here uses \(p\in L^1(G)\)
and the uniform bound on \(\int_R|c_\lambda(x^{-1}sy)|\,ds\) for the
large-gap parameter. The latter also bounds \(W_x\), while unfolding
\(\int_{U\backslash G}\int_R|c_\lambda(x^{-1}sy)|\,ds\,dy
=\|c_\lambda\|_1\) shows that \(W_x\) is square integrable. In this
unfolding the invariant quotient measure is used on left \(U\)-invariant
norms; on general integrands the corresponding group integral is taken
with the datum's quotient cutoff.
\Slink{New/Spanning/Bessel/Average}{L139-L157}{Bessel average},
\Slink{New/Spanning/Bessel/LargeFunction}{L607-L651}{absolute convergence and reproduction}.

Set \(\Phi(g)=\overline{p(x^{-1}g)}\langle v_0,W_x(g)\rangle\).
The function is integrable. The relation \(W_x(sy)=\rho_R(s)W_x(y)\)
gives \(\int_R\Phi(sy)\,ds=e_v\|W_x(y)\|^2\). Unfold and put
\(g=xa\). Since \(p(a^{-1})=\overline{p(a)}\),
\[
 e_v\|W_x\|_{L^2(U\backslash G)}^2
   =\int_G\Phi(g)\,dg=\langle v_0,(W_x*p)(x)\rangle=I_x .
\]
The needed quantitative input is that for the compact type
and parameter at this embedding there exists \(x\) such that
\begin{equation}
 \operatorname{BesselLength}(x)\le b^{5n},\qquad
 V_x:=\operatorname{vol}_R\{s:\|x^{-1}sx-1\|\le1\}
       \le b^{60(r+k)^2}|I_x| .
 \label{local-stationary27}
\end{equation}
The ball contains a neighbourhood of the identity and is compact, so
\(0<V_x<\infty\). Equation \eqref{local-stationary27} gives both
\(\|W_x\|_2>0\) and the ball-to-norm estimate used in the decay bound.
One may choose \(W=(\sqrt{d_v}/\|W_x\|_2)W_x\); a unit scalar in
this choice cancels in its squared norms and self-pairings. The next
argument reduces \eqref{local-stationary27} to a pointwise estimate
on the signed phase at one position.
\Slink{New/Spanning/Bessel/LargeFunction}{L681-L766}{Norm and period},
\Slink{New/Spanning/Bessel/LargeFunction}{L388-L446}{stationary point},
\Slink{New/Spanning/Bessel/FillingData}{L361-L393}{specialization with \(\beta=b^3\)}.

\paragraph{The stationary frame on the prescribed datum.}
At an infinite place \(v\) put \(n=\varrho+1\), \(r=k+2n-1\),
\(B=\mathrm{liftWeight}(0,v)\), and \(a_c=\mathrm{columnCount}(v,1)\).
The large-group parameter \(\lambda\) has \(k-1\) positive-sign
entries \(k/2-1-i\) on \(X\), followed by \(2n\) entries
\(-B-(j+\tfrac12)\Delta\) of sign \(\epsilon_j=(-1)^j\).
The lowest weight is \(\mu=\lambda-C/2\), where \(C_i\) counts
the signs below minus those above \(i\), multiplied by its sign.
The alternating tail sums to zero, so \(C_i=k-2-2i\) on \(X\).
On the tail, \(X\) contributes \(-(k-1)\epsilon_j\) and the
other tail entries contribute \(-\epsilon_j\). Thus \(\mu|_X=0\) and
\[
 \xi_j=-B-(j+\tfrac12)\Delta+(k/2)(-1)^j .
\]
Since \(\Delta=2r^8>k\), \(2n\le r\le\Delta\), and \(\Delta^2\le B\),
the \(\xi_j\) are strictly decreasing integers in \([-3B,-B]\).
\Slink{New/Reduction/Data/LevelAndTwists}{L153-L176}{Row parameter},
\Slink{Lib/DiscreteSeries/FlenstedJensen/Defs}{L304-L314}{lowest-weight formula},
\Slink{New/Determinant/AuxiliaryForms/DeepLevelPoincarePeriod}{L103-L156}{ordered weights}.
The compact lowest weight \(\mu_H\) vanishes
on \(X\) and equals \(a_c\ge0\) on its remaining coordinate.
Here \(B\ge1\), \(D_0=3B+a_c\le b^2\) and \(8nr\le b\).
\Slink{New/Spanning/Bessel/FillingData}{L225-L254}{Compact weight},
\Slink{New/Spanning/Bessel/FillingData}{L280-L288}{size},
\Slink{New/Spanning/Bessel/FillingData}{L361-L378}{specialization}.

Set \(P(t)=\prod_i(t-\xi_i)\). To a real polynomial \(F\)
associate the vector \([F]\), zero on \(X\), with coordinates
\(F(\xi_i)/\sqrt{|P'(\xi_i)|(a_c-\xi_i)}\) elsewhere.
Since \(\operatorname{sgn}P'(\xi_i)=(-1)^i\), its signed Hermitian
pairing on these real vectors is
\[
 h([F],[G])=\sum_i\frac{F(\xi_i)G(\xi_i)}{P'(\xi_i)(a_c-\xi_i)} .
\]
Write \(w_j=[t^j(t-a_c)]\) for \(0\le j\le2\varrho\) and
\(y=\sqrt{P(a_c)}[1]\). Lagrange interpolation gives
\(\sum_i F(\xi_i)/P'(\xi_i)=[t^{2n-1}]F\) for
\(\deg F\le 2n-1\). Apply it to \(-t^{i+j}(t-a_c)\) and
\(-t^j\), respectively. Partial fractions at \(t=a_c\) give
\(\sum_i((a_c-\xi_i)P'(\xi_i))^{-1}=1/P(a_c)\). Hence
\[
 h(w_i,w_j)=
 \begin{cases}0&i+j<2\varrho,\\-1&i+j=2\varrho,\end{cases}
 \qquad h(y,w_j)=0,\qquad h(y,y)=1.
\]
Multiplication by \(\mu\) sends \(w_j\) to \(w_{j+1}\) for
\(j<2\varrho\), and \(\mu y=a_c y+\sqrt{P(a_c)}w_0\).
Define \(i_0\) to be the identity on \(X\) and to send the extra
compact basis vector to \(y\). It is an isometry and
\(i_0^\dagger\mu i_0=\mu_H\).
The vectors \(w_0,\dots,w_\varrho\) are independent by evaluation
at the \(2n\) distinct nodes. Together with \(i_0\) they therefore
have exactly the signed Gram matrix of the standard compact basis and
the Bessel frame \(e_1,\ldots,e_\varrho,z\).
Witt extension, after the fixed Euclidean unitary sign change \(p\),
gives \(x\) carrying \(p i_0\) and \(p(w_0,\ldots,w_\varrho)\)
to those prescribed columns.
\Slink{New/Appendix/DiscreteSeries/StationaryPosition}{L699-L747}{Stationary-position theorem},
\Slink{New/Spanning/Bessel/LargeFunction}{L226-L285}{Witt extension}.

\paragraph{Bessel length of the stationary frame.}
The integral gaps imply \(|P'(\xi_i)|\ge1\). Thus
\(|(w_j)_i|\le D_0^{j+1/2}\), so every \(p w_j\) has Euclidean
norm at most \(M=\sqrt r\,D_0^{2n}\). Let \(J\) be the standard
Hermitian involution in the split frame and Gram--Schmidt the vectors
\(p w_0,\ldots,p w_\varrho\) in their given order, without rescaling,
to get \(u_0,\ldots,u_\varrho\). Each \(u_i\) pairs to \(-1\)
with \(p w_{2\varrho-i}\), because all its earlier correction terms
pair to zero. Hence \(M^{-1}\le\|u_i\|\le M\). The isotropic vectors
\(u_i\), \(i<\varrho\), have isotropic duals \(Ju_i/\|u_i\|^2\).
These \(2\varrho\) columns are mutually Euclidean orthogonal and
their lengths are at most \(M\). Their Euclidean orthogonal complement
is \(J\)-stable with signature \((k,1)\). It contains \(u_\varrho\),
which has signed norm \(-1\).

In that complement choose orthonormal positive and negative directions
along the components of \(u_\varrho\), of lengths \(s,c\), with
\(c^2-s^2=1\). The isometry sending the unit negative vector to
\(u_\varrho\) is a two-dimensional boost with norm
\(c+s\le2\|u_\varrho\|\), extended by the identity in the other
positive directions. For \(s=0\) only a compact change is needed.
Combining the dual columns and this middle isometry yields an isometry
\(g\) from the standard frame with \(\|g\|=\|g^{-1}\|\le2M\).
The product \(xg\) changes the standard Bessel frame by an upper
unitriangular matrix, since Gram--Schmidt only adds earlier vectors.
It therefore belongs to the Bessel subgroup \(R\), and
\(g^{-1}=(xg)^{-1}x\) measures the required left-coset length. Thus
\[
 \inf_{s\in R}(1+\|sx\|)\le1+2M\le8n\sqrt r\,D_0^{2n}
   \le b^{4n+1}\le b^{5n}.
\]
The period uses the original \(x\) carrying the prescribed compact
columns. \Slink{New/Spanning/Bessel/LargeFunction}{L158-L173}{Frame criterion for \(R\)},
\Slink{New/Spanning/Bessel/Basic}{L543-L571}{dual-frame length bound}.

For the scale used below put \(\beta=b^3\), \(t=(r+k)^2\log\beta\).
The datum has \(k\le r\), \(r\ge x_{\rm sc}^5\) and
\((\log b)^{100}\le x_{\rm sc}\), where \(x_{\rm sc}\) denotes the
admissible scale. Thus \(t\le12r^2x_{\rm sc}^{1/100}\). At the
admissible scales \(x_{\rm sc}\ge10^8\), this gives
\(10^{30}t^3\le r^7\). Both doubled parameters have absolute values
bounded by \(L=3a\), where \(r+k+L\le\beta\), and the opposite-sign
gaps of the large-group parameter allow excess \(H=r^7\).
\Slink{New/Reduction/Data/AdmissibleData}{L96-L118}{Admissible scales},
\Slink{New/Spanning/Bessel/FillingData}{L281-L303}{magnitude bounds},
\Slink{New/Spanning/Bessel/FillingData}{L347-L379}{parameter gaps}.

\paragraph{The Bessel character of the stationary frame.}
Let \(v_1,\ldots,v_n\) be the stationary chain, \(A=\langle
v_1,\ldots,v_{n-1}\rangle\), \(z=v_n\), and \(H_0\) the image of
the compact space under its stationary isometry. Write \([\, ,\,]\)
for the ambient Hermitian form and \(\dagger\) for its adjoint.
The Gram relations give \(A^\perp=A\oplus H_0\oplus\mathbb Cz\)
and \([z,z]=-1\). The weight \(\mu=\mu^\dagger\) sends \(v_j\) to
\(v_{j+1}\) for \(j<n\) and compresses on \(H_0\) to \(\mu_H\).

For \(s\in R\), in this frame \(Y=g-I\) sends each \(v_j\) into
\(\langle v_1,\ldots,v_{j-1}\rangle\) and acts on \(H_0\) modulo \(A\)
as \(h-I\). These are exactly the defining triangular action and compact
block of the Bessel group in the frame carried by \(x\).
If \(\sigma(g)\) denotes the sum of the coefficients of \(v_j\) in
\(Yv_{j+1}\), it is the prescribed simple-root sum \(\sigma(s)\).
On the chain a product of two strictly flag-lowering maps lowers by
two positions. Thus \(\sigma\) adds under multiplication and
\(\sigma(g^{-1})=-\sigma(g)\). Both \(Y\) and \(Y^\dagger=g^{-1}-I\)
lower the flag.
\Slink{New/Spanning/Bessel/LargeFunction}{L294-L335}{Flag and compact action in the actual frame}.

Complete \(A\) by a dual isotropic subspace orthogonal to
\(H_0\oplus\mathbb Cz\), and write \(\xi_j\) for the coordinate of
\(v_j\) in this Witt decomposition. Define
\[
             L=\sum_{j<n}v_{j+1}\xi_j,\qquad M=\mu-L-L^\dagger .
\]
The image of \(L\) is orthogonal to \(A\), so \(L^\dagger A=0\).
It follows that \(MA=0\) and \(\im M\subset A^\perp\).
The trace of \(MY\) can be computed on \(A^\perp/A\), since \(Y\)
preserves the filtration \(A\subset A^\perp\) and the two other
diagonal blocks of \(MY\) vanish. On that quotient \(Y\) has blocks
\((h-I)\oplus0\). The \(H_0\)-compression of \(M\) is \(\mu_H\),
as \(L\) vanishes on \(H_0\). Thus
\[
 \tr(MY)=\tr(\mu_H(h-I)),\qquad
 \tr(LY)=\sum_{j<n}\xi_j(Yv_{j+1})=\sigma(g),\qquad
 \tr(L^\dagger Y)=\overline{\sigma(g^{-1})}.
\]
Adding gives the weighted trace identity with exactly the exponent
\(\sigma(s)-\overline{\sigma(s)}\) used in \(I_x\). The unweighted
trace of \(Y\) is \(\tr(h-I)\), since its actions on \(A\) and on the
dual quotient are strictly triangular. The latter is adjoint to
the action of \(g^{-1}-I\) on \(A\).

Finally, a unitary on the common zero-weight coordinates \(X\), extended
by identity, fixes the chain pointwise. In the frame carried by \(x\)
it therefore belongs to the Bessel group and its compact action is the
same unitary on \(X\), extended by identity there as well. This supplies
the simultaneous translation used in localization.
\Slink{New/Appendix/DiscreteSeries/Positions}{L432-L484}{The two trace identities},
\Slink{New/Appendix/DiscreteSeries/PositionGroup}{L309-L366}{Common unitary subgroup},
\Slink{New/Spanning/Bessel/LargeFunction}{L334-L358}{Transport to the Bessel group}.

\paragraph{How much control of the signed phase suffices.}
Set \(\beta=b^3\), \(D=(r+k)^2\) and \(\delta=(200\beta^5)^{-1}\).
Fix a candidate \(x\) at this place with the length bound in
\eqref{local-stationary27}. Write \(\theta(s)\) for the integrand of
\(I_x\), \(J_s=(x^{-1}sx)\oplus h_s\) in the unitary sign frames,
\(G(s)=(2/\|J_s\|)^{9D}\), and \(v_*=\operatorname{vol}_R
\{s:\|J_s-1\|\le\delta\}\). We use operator norm here. The first
block is proper on \(R\), and \(J_1=1\), so \(0<v_*<\infty\).
The large-gap coefficient decay gives \(|\theta|\le G^2\):
the second block is unitary, the first has norm at least one, and
the gap permits the power \(18D\).
\Slink{New/Appendix/DiscreteSeries/Periods}{L354-L381}{Coefficient decay}.

The phase input for this test is the following pointwise estimate
on that same \(R\) for the chosen \(x\):
\begin{equation}
          \bigl(|\theta(s)|-2\Re\theta(s)\bigr)_+
                \le 12\beta^{-100D}\qquad(s\in R).
          \label{phase-defect27}
\end{equation}
It permits a negative real part where the coefficient has very small
modulus. The deficit is also at most \(3|\theta|\). Taking the geometric
mean of the two bounds gives an integrable error \(6\beta^{-50D}G\).
On the small ball \(|\theta|\ge1/4\). Indeed both matrix logarithms
have norm at most \(2\delta\) and belong to the respective Lie algebras,
by the convergent logarithm series and the unitary defining equation.
The first derivative estimate proved above, at word length one, bounds
the change of each unit coefficient along \(\exp(tX)\) by
\(\beta^5\|X\|\). Here the two ranks and the parameter bound total at
most \(\beta\). The twist has modulus one. Thus each coefficient has
modulus at least \(1-2\beta^5\delta>1/2\).
\Slink{New/Appendix/DiscreteSeries/Periods}{L235-L255}{Small-ball bound},
\Slink{New/Appendix/DiscreteSeries/Periods}{L320-L355}{phase estimate}.

A single covering argument controls the integrated error. In the set
of matrices \(J_s\) of norm at most \(M\ge1\), take a maximal family
separated by more than \(\delta/M\). Disjoint half-radius balls in real
dimension \(2D\) bound its cardinality by \((1+2M^2/\delta)^{2D}\).
Since \(\|J_t^{-1}\|=\|J_t\|\), each \(J_s\) is within \(\delta/M\)
of some \(J_t\) with \(\|J_sJ_t^{-1}-1\|\le\delta\).
The preimages are thus covered by right translates of the small ball.
With \(K=(1+8/\delta)^{2D}\le\beta^{12D}\), right invariance gives
\[
 V_x\le\operatorname{vol}_R\{\|J_s\|\le2\}\le K v_*,
 \qquad \int_R G(s)\,ds
 \le 2^{9D}K v_* \sum_{j\ge0}2^{-5Dj}
 \le 2^{9D+1} K v_* .
\]
Indeed the \(j\)-th annulus \(2^j\le\|J_s\|\le2^{j+1}\) contributes at most
\(2^{4Dj}K v_*\) in volume. The same count proves \(G^2\) integrable.
Since \(\beta\ge10^{12}\), \(6\beta^{-50D}\int G\le v_*/8\).
Integrating the phase inequality therefore gives
\[
  v_*/4\le\int_R|\theta|\le 2\Re I_x+v_*/8,\qquad
  V_x\le16\beta^{12D}|I_x|\le\beta^{13D}|I_x| .
\]
This is within the required allowance \(\beta^{20D}\). For the
bounded-length position it therefore suffices to prove \eqref{phase-defect27}
for the prescribed coefficients and character. We start with the compact
coefficient.
\Slink{New/Spanning/Bessel/LargeFunction}{L388-L444}{Position on the datum},
\Slink{New/Appendix/DiscreteSeries/Periods}{L270-L355}{phase control}.

\paragraph{Removing the compact coefficient from the phase estimate.}
Let \(t=D\log\beta\), \(\eta=e^{-100t}\), and take a neighbourhood
of the identity in both blocks of Frobenius radius \(d\) with
\(dt\le10^{-12}\). At this embedding the highest weight of \(U(k)\)
is \(a_c=\mathrm{columnCount}(v,1)\) in one coordinate \(j\) and zero
elsewhere. The highest vector of \(\operatorname{Sym}^{a_c}\mathbb C^k\)
is \(e_j^{\otimes a_c}\) in the corresponding ordering. Hence the
compact coefficient at \(h\) is \(c_H(h)=h_{jj}^{a_c}\).
\Slink{New/Spanning/Bessel/FillingData}{L133-L151}{Highest-vector coefficient},
\Slink{New/Spanning/Bessel/FillingData}{L225-L254}{compact weight}.

For unitary \(h\) with \(\|h-I\|_{\rm F}\le d\), put \(A=-i\log h\).
It is Hermitian and \(\|A\|_{\rm op}\le2d\). Let \(X\) have its
spectral distribution in \(e_j\), so \(m=\mathbb EX=A_{jj}\) and
\(h_{jj}=\mathbb E e^{iX}\). Write \(Y=X-m\), \(v_2=\mathbb E Y^2\).
Then \(|Y|\le4d\) and Taylor's formula with integral remainder gives
\[
 \mathbb E e^{iY}=1-v_2/2+r_0,\qquad |r_0|\le(4d/6)v_2.
\]
Here \(v_2\le16d^2\). Using
\(|\log(1+z)-z|\le |z|^2/(1-|z|)\) at \(z=-v_2/2+r_0\) gives
\(\log\mathbb E e^{iY}=-v_2/2+r_1,\ |r_1|\le3d v_2\).
Consequently \(c_H(h)e^{-ia_cm}=\exp(-q+E)\), with
\(q=a_c v_2/2\), \(|E|\le6dq\). If \(q\le200t\), this differs
from \(e^{-q}\) by at most \(e^{-q}(e^{1200dt}-1)\le e^{-q}/10\).
If \(q>200t\), its modulus is at most \(\eta\).
In both cases it is within \(A_0/10+\eta\) of some \(A_0\in[0,1]\),
including when \(a_c v_2=0\).

Write \(\mu,\mu_H\) for the two diagonal lowest weights. At a stationary
position the linear functional
\(\mathcal T(B,C)=\tr(\mu B)-\tr(\mu_H C)\) satisfies
\(\mathcal T(g_s-I,h_s-I)=\phi(s)=\sigma(s)-\overline{\sigma(s)}\),
an additive character with values in \(i\mathbb R\), where
\(g_s=x^{-1}sx\) in the sign frame. Apply this identity to \(s^i\).
The binomial expansion of \((g_s-I)^j,(h_s-I)^j\) now gives zero
under \(\mathcal T\) for \(j\ge2\), since the \(j\)-th finite difference
of \(i\phi(s)\) is zero. The logarithm series proves
\(\mathcal T(\log g_s,\log h_s)=\phi(s)\). Thus \(\theta(s)\) is the
product of the two phase-corrected coefficients, with the compact
one conjugated. The required estimate on the noncompact coefficient is
\[
 \exists\,a\in[0,1]\quad
 \left|c_\lambda(g)e^{-\tr(\mu\log g)}-a\right|\le a/10+\eta .
\]
Indeed if the two approximants are \(a,c\in[0,1]\), the product is
within \(0.21ac+2.2\eta+\eta^2\le ac/3+4\eta\) of \(ac\).
This implies \eqref{phase-defect27} there. To pass to all \(s\), the
source uses localization: either \(|\theta(s)|\le\eta\), or the same
signed value occurs in the small neighbourhood above. We verify the dichotomy below at the position constructed for this datum.
\Slink{New/Appendix/DiscreteSeries/Localization}{L313-L331}{Logarithmic phase},
\Slink{New/Appendix/DiscreteSeries/Periods}{L320-L349}{localization},
\Slink{New/Appendix/DiscreteSeries/GaussianShape}{L327-L350}{noncompact estimate}.

\paragraph{The compact measure in the noncompact coefficient.}
Let \(K=U(r_+)\times U(r_-)\), \(r_++r_-=r\), with probability Haar
\(du\). For an integral weight \(w\), let \(M_w\) denote its product
of principal minors. With \(a=\min_i w_i\), \(b'=\max_i w_i\) and
\(P_j\) the coordinate projection onto \(\{i:w_i\ge j\}\), it is
\[
 M_w(u)=(\det u)^a\prod_{a<j\le b'}\det(P_juP_j|_{\operatorname{im}P_j}).
\]
Write \(Q_w(B)=\sum_{i,j}|w_i-w_j|\,|B_{ij}|^2\).
For any such projection \(P\), let \(A=PuP|_{\operatorname{im}P}\)
and \(C=(1-P)uP|_{\operatorname{im}P}\). Unitarity gives
\(A^*A=1-C^*C\). Multiplying \(1-x\le e^{-x}\) over the
eigenvalues of \(C^*C\),
\[
 |\det A|^2\le e^{-\|C\|_{\rm F}^2}
              =e^{-\|[P,u]\|_{\rm F}^2/2}.
\]
Indeed \(Pu(1-P)\) and \(C\) have the same squared Frobenius norm,
as \(\tr(AA^*)=\tr(A^*A)\). The modulus of the determinant character
is one. Each ordered pair of indices is separated by exactly
\(|w_i-w_j|\) of the projections, so multiplication proves
\[
                  |M_w(u)|^2\le e^{-Q_w(u)/2}.
\]
\Slink{New/Appendix/DiscreteSeries/GaussianShape}{L93-L110}{Counting cuts},
\Slink{New/Appendix/DiscreteSeries/GaussianShape}{L124-L141}{pinned minor bound}.

For \(w=\mu\), the highest weight of the lowest \(K\)-type, let
\(m(u)=|M_\mu(u)|^2\) and \(N_\mu=\int_K m(u)\,du\). In each sign block
order the coordinates by decreasing \(\mu_i\). A principal minor is
the coefficient of the corresponding unit wedge of the initial basis
vectors. The tensor of these wedges, tensored with the determinant
character to the power \(a\), is a unit highest vector of weight
\(\mu\). It generates the irreducible Cartan component \(V_\mu\), since
the highest weight line in this tensor product is one-dimensional.
Thus \(M_\mu(u)\) is its diagonal coefficient. Number the coordinates within each ordered sign block. For \(i<j\)
in a block put
\(b_{ij}=(\mu_i-\mu_j)/(j-i)\ge0\). Then, for real \(s\ge0\),
\begin{equation}\label{eq:compact-highest-coefficient-moments}
 \int_K m(u)^s\,du=\prod_{i<j\ {\rm in\ the\ same\ block}}(1+s b_{ij})^{-1}.
\end{equation}
For integral \(s\), the \(s\)-fold tensor power of the highest vector
generates \(V_{s\mu}\). Schur orthogonality gives \((\dim V_{s\mu})^{-1}\),
and Weyl's dimension formula gives the product \cite[eqs.~(18)--(21)]{sugitamoments}.
In particular \(N_\mu=1/\dim V_\mu\).
For independent uniform variables \(U_{ij}\) on \([0,1]\), the variable
\(\prod U_{ij}^{b_{ij}}\) has the same integer moments as \(m(u)\).
Polynomial approximation on \([0,1]\) gives equality in distribution
and hence equality of all real moments \(s\ge0\).
The formal estimate uses the dimension at \(s=1\).
\Slink{Lib/DiscreteSeries/FlenstedJensen/Defs}{L326-L339}{Lowest weight},
\Slink{New/Appendix/DiscreteSeries/GaussianShape}{L42-L82}{normalization estimate}.

\paragraph{The normalized coefficient and its splittings.}
Write \(K=U(r_+)\times U(r_-)\), \(\ell=2\lambda\),
\(\nu=\lambda+\rho_G\) and \(\mu=\nu-2\rho_c\), with roots ordered
by decreasing \(\ell\). Write \(M_\gamma\) for the weight product of
principal minors used above. Fix an invertible matrix \(Y\). Let \(G_c\) be the product of the
two complex general linear groups on the sign blocks and \(B_c\)
its upper triangular subgroup in decreasing \(\ell\)-order. For
\(p,s\in G_c\) with \(sY^{-1}p\) accretive, define
\[
 I(p,s)=\int_K \Psi_{p,s}(k)\,dk,\qquad
 \Psi_{p,s}(y)=
 \frac{M_\mu(py)M_\mu(y^*s)}
      {M_\nu(y^*sY^{-1}py)}\quad (y\in G_c).
\]
Initial-column and initial-row determinants under \(b\in B_c\) give
\(\Psi_{p,s}(yb)=|b^{\mu-\nu}|^2\Psi_{p,s}(y)\), where
\(b^\gamma=\prod_i b_{ii}^{\gamma_i}\). Here both \(\nu\) and \(\mu\)
decrease weakly in each block. This factor, \(|b^{-2\rho_c}|^2\),
is the real Jacobian of the action of \(x\in G_c\) at the flag \(kB_c\)
when \(xk=k'b\) by block QR. Indeed the two unitary frames are isometries
for a \(K\)-invariant flag metric, while the complex tangent determinant
of \(b\) is \(\prod_{i>j}b_{ii}/b_{jj}\) over pairs in the same block,
by its action on matrices modulo the upper triangular algebra. Probability
Haar pushes to invariant probability volume on \(G_c/B_c\). Thus changing
variables on this flag manifold gives
\[
 I(px,x^*s)=\int_K\Psi_{p,s}(xk)\,dk=I(p,s).
\]
The integral is holomorphic in \(p,s\) because accretivity keeps the
denominator uniformly nonzero locally for compact \(K\). Differentiate
the last identity for \(x=\exp(tA)\), then \(x=\exp(itA)\), \(t\) real.
By complex linearity the differentials in \((pA,0)\) and
\((0,A^*s)\) both vanish. Take \(x=(s^*)^{-1}\) in the invariance
identity to reduce to \(s=I\). The allowed \(p\)'s then form a convex set
in the block diagonal algebra, since \(Y^{-1}p\) must have positive
Hermitian part. Thus \(I(p,s)\) is independent of the splitting.

For \(Y=g\in U(J)\), set \(a=(g+JgJ)/2\).
The matrix \(g^{-1}a=(I+g^{-1}(g^*)^{-1})/2\) is positive definite.
By Jacobi's complementary-minor identity
\(M_\nu(H^{-1})=M_{-\nu}(H)\) on the accretive domain.
Consequently \(I(a,I)/N_\mu\), \(N_\mu=\int_K|M_\mu|^2\), is exactly
the definition of \(c_\lambda(g)\). For any splitting
\(g=pzq^*\) with \(p,q\in G_c\) and \(z\) accretive, evaluation at
\((p,q^*)\) gives the normalized integral with numerator
\(M_\mu(pk)\overline{M_\mu(qk)}\) and denominator \(M_{-\nu}(k^*zk)\).
The same independence applies to any accretive \(Y\), by starting at
\((I,I)\). The discrete-series realization of this coefficient as a
unit-vector coefficient with the prescribed formal degree is used in
the Schur argument above.
\Slink{Lib/DiscreteSeries/FlenstedJensen/Defs}{L180-L201}{Definition of the coefficient},
\Slink{Lib/DiscreteSeries/FlenstedJensen/CasimirEigenfunction}{L246-L325}{Flag density and invariance},
\Slink{Lib/DiscreteSeries/FlenstedJensen/CasimirEigenfunction}{L376-L435}{descent and splitting}.

\paragraph{A dimension-free remainder for one compressed determinant.}
Let \(P\) be an orthogonal projection and \(S=I-P\). Suppose
\(\|A_i\|_{\rm op}\le h\le1/20\) for \(i=1,2,3\), and put
\(\zeta=\max_i\|[P,A_i]\|_{\rm F}\). The determinant of the compression of
\(e^{A_1}e^{A_2}e^{A_3}\) to \(P\mathbb C^r\) is
\[
 \exp\!\left(\sum_i\tr(PA_i)+
 \frac12\sum_i\tr(PA_iSA_i)+
 \sum_{i<j}\tr(PA_iSA_j)+R_P\right),
 \qquad |R_P|\le40h\zeta^2 .
\]
The two powers of the commutator allow summation over all weight cuts
even when many of the weights are large.

On \(P\mathbb C^r\), set \(C(z)=P\prod_i e^{zA_i}P\) and
\(B(z)=\prod_i e^{zPA_iP}\). In a word of length \(j\), compare
its compression with the product of its compressed letters. Insert
\(I=P+S\) between the letters, and group terms according to their
first passage from \(P\) to \(S\) and their first return. Once those
two positions are specified, sum over the rest of the word without
inserting projections. The intervening \(P\)- and \(S\)-blocks have
operator norm at most \(h\) per letter. The two crossing blocks
have Hilbert--Schmidt norm at most \(\zeta\). The trace norm of the
difference is therefore at most \(\binom j2 h^{j-2}\zeta^2\) for
\(j\ge2\), and is zero for \(j<2\).

The exponential coefficients for words of length \(j\) sum to \(3^j/j!\).
Thus the series of trace norms of the coefficients of \(C-B\) is
bounded coefficient by coefficient by \(d(t)=\tfrac92 t^2\zeta^2 e^{3ht}\).
For \(C-I\) and \(B-I\) the corresponding operator-norm majorant is
\(p(t)=e^{3ht}-1\), with \(p(1)<1\). Telescoping the difference of
the \(j\)th powers in the logarithm series gives the majorant
\(\sum_{j\ge1}d(t)p(t)^{j-1}=d(t)/(1-p(t))\) for
\(\tr\log C-\tr\log B\). Here \(\tr\log B=z\sum_i\tr(PA_i)\)
by determinants and continuity from zero. The quadratic term of
the difference comes from a single exit and return, which contributes
\(\tr(PA_iSA_j)\) with coefficient one for \(i<j\) and one half for
\(i=j\). The sum of the terms of degree at least three at \(z=1\)
is bounded in absolute value by
\[
 \frac{d(1)}{1-p(1)}-\tfrac92\zeta^2
  =9\zeta^2\frac{e^{3h}-1}{2-e^{3h}}\le40h\zeta^2 ,
\]
using \(e^{3h}\le7/6\) and \(e^{3h}-1\le3he^{3h}\).

\smallskip\noindent\emph{Comparison with Lean.}
Lean scales the off-diagonal blocks by a complex parameter and uses
evenness to gain its square. Counting the first exit and return gives
the two Hilbert--Schmidt factors directly. The other letters need only
an operator-norm bound. The formal result assumes
\(\|A_i\|_{\rm F}\le h\) and gives the constant \(10^4\).
\leanref{\src{New/Appendix/DiscreteSeries/MinorSecondOrder}{523}{norm_logMinorRemainder_le},
\src{New/Appendix/DiscreteSeries/MinorSecondOrder}{556}{exists_det_one_add_proj_mul_eq_exp}}

\paragraph{The signed quadratic term in the noncompact coefficient.}
Let \(g=e^Z\in U(r_+,r_-)\), \(h=\|Z\|_{\rm F}\le 2d\),
\(h\le1/20\), \(r=r_++r_-\).  Use the parameter
\(\ell=2\lambda\) of the datum, its compact signs \(\sigma_i\),
\(\nu=\lambda+\rho_G\), \(w=-\nu\), and \(\mu=\nu-2\rho_c\).
Order each sign block by decreasing \(\ell_i\).
Let \(U,V\) be the strict lower and upper parts of the sign-block
diagonal of \(Z\), respectively, and put
\[
 (A_1,A_2,A_3)=(-U,Z,-V),\qquad Y=e^{A_1}e^{A_2}e^{A_3}.
\]
Write \(M_b\) for the weight product of principal minors. With \(dk\)
probability Haar on \(K=U(r_+)\times U(r_-)\), set
\[
 F(H)=\frac{\int_K |M_\mu(k)|^2/M_w(k^*Hk)\,dk}
                {\int_K |M_\mu(k)|^2\,dk}.
\]
Both \(H=e^Z,Y\) have positive Hermitian part, since their operator
distance from \(1\) is at most \(e^{3h}-1<1\). Thus the compressed
matrices occurring in the denominator are invertible. The normalized
Flensted--Jensen formula gives \(c_\lambda(g)=F(e^Z)=F(Y)\).
For the second equality use its splitting formula for \(Y=p e^Z q^*\),
with \(p=e^{-U}\) and \(q=(e^{-V})^*\). It replaces the numerator
at \(e^Z\) by \(M_\mu(pk)\overline{M_\mu(qk)}\). Both \(p,q\)
are lower unitriangular in each sign block. The entries of \(\mu\)
are weakly decreasing there. Between consecutive coordinates of a
block the drops in \(\lambda,\rho_G\) are each at least one, and
the drop in \(2\rho_c\) equals two. Each row set defining a
\(\mu\)-minor therefore consists of initial segments of the two blocks.
Left multiplication by \(p\) or \(q\) effects a determinant-one
row operation on these rows. The numerator stays \(|M_\mu(k)|^2\).
\Slink{Lib/DiscreteSeries/FlenstedJensen/CasimirEigenfunction}{L406-L435}{Normalized coefficient and splitting formula},
\Slink{New/Appendix/DiscreteSeries/OneMinor}{L214-L249}{triangular reduction}.

For a threshold \(P=\mathbf1_{\{w_i\ge j\}}\) let \(D=kPk^*\) and
\[
 x=\|[P,Z]\|_{\rm F},\quad e=\|[P,k]\|_{\rm F}
    =\|D-P\|_{\rm F},\qquad z=x+2he.
\]
Masking entries gives \(\|[P,A_a]\|_{\rm F}\le x\), whence
\(\|[D,A_a]\|_{\rm F}\le z\). For an orthogonal projection \(S\) write
\[
 H_S=\sum_{a\le b}'\tr\big(SA_a(1-S)A_bS\big),
\]
where the diagonal terms have weight \(1/2\).
The second-order expansion of the compressed determinant at \(D\) is
\[
 \log\det(DYD|_{\operatorname{im}D})
    =\tr\!\left(D\sum_a A_a\right)+H_D+R_D,\qquad
                  |R_D|\le 10^4hz^2 .
\]
Here the logarithm continues from the identity. In each sign block
\(\sum A_a\) is diagonal. Since \(D\) preserves the sign blocks and
\(\sum_i|D_{ii}-P_{ii}|=\sum_{i,j:P_{ii}\ne P_{jj}}|k_{ij}|^2=e^2\),
the linear term differs from \(\tr(PZ)\) by at most \(he^2\).
Each off-diagonal block \(DA_a(1-D)\) differs from \(PA_a(1-P)\)
in Frobenius norm by at most \(2he\), by replacing its two projections
one at a time. Both blocks have norm at most \(z\), as do their
reverse-direction counterparts. Cauchy--Schwarz for each trace gives
\(|H_D-H_P|\le (9/2)4hez=18hez\).

For \(i\in P,\ j\notin P\) we have \(\ell_i<\ell_j\), because
\(\lambda+\rho_G\) increases strictly with \(\ell\).
Write \(s=Z_{ij}\), \(s'=Z_{ji}=-\sigma_i\sigma_j\bar s\).
At equal signs the entries of \((A_1,A_2,A_3)\) in the two directions
are \((-s,s,0)\) and \((0,s',-s')\). Their contribution to \(H_P\)
is \(-ss'/2=|s|^2/2\). At opposite signs the triples are
\((0,s,0)\) and \((0,s',0)\), giving \(ss'/2=|s|^2/2\).
Thus \(H_P=x^2/4\). Conjugation by \(k\) identifies the compression
at \(D\) with the \(P\)-minor of \(k^*Yk\). Its logarithm differs from
\(\tr(PZ)+x^2/4\) by at most \(10^5h(x^2+e^2)\), by the three bounds
above and \(2h\le1/10\).
\Slink{New/Appendix/DiscreteSeries/OneMinor}{L317-L350}{Linear term},
\Slink{New/Appendix/DiscreteSeries/OneMinor}{L461-L543}{quadratic sign},
\Slink{New/Appendix/DiscreteSeries/OneMinor}{L570-L627}{one-minor bound}.

Put \(a=\min w_i\), \(b=\max w_i\), and \(P_j=\mathbf1_{\{w_i\ge j\}}\).
In \(M_w(k^*Yk)=(\det Y)^a\prod_{a<j\le b}\det_{P_j}(k^*Yk)\)
the full determinant is exactly \(e^{\tr Z}\). Since
\(\sum P_j=\operatorname{diag}(w)-aI\), the linear terms add to
\(\tr(wZ)\), writing a weight in a trace for its diagonal matrix.
Each ordered pair \(i,j\) crosses exactly \(|w_i-w_j|\) cuts. With
\(Q_w(C)=\sum_{ij}|w_i-w_j|\,|C_{ij}|^2\), we obtain
\[
 M_w(k^*Yk)=\exp\{\tr(wZ)+q+R_0(k)\},\quad
 q=\tfrac14Q_w(Z)\ge0,\quad
 |R_0(k)|\le 10^5h\{4q+Q_w(k)\}.
\]
This includes all determinant twists \(a\in\mathbb Z\). The entries
of \(2\rho_c=\nu-\mu\) have absolute value at most \(r\). Hence
\(|\tr((\nu-\mu)Z)|\le r^2h\) and
\(Q_w(k)\le Q_\mu(k)+2r\|k\|_{\rm F}^2=Q_\mu(k)+2r^2\).
Setting \(R(k)=\tr((\nu-\mu)Z)-R_0(k)\) gives
\[
 M_w(k^*Yk)=\exp\{q-\tr(\mu Z)-R(k)\},\qquad
 |R(k)|\le10^6d\,\big(q+Q_\mu(k)+r^2\big).
\]
The continuous logarithms for the individual compressions give a
measurable choice of \(R\). Taking the reciprocal gives the Gaussian
\(e^{-q}\) in the normalized integral for \(e^{-\tr(\mu Z)}c_\lambda(g)\).
\Slink{New/Appendix/DiscreteSeries/GaussianShape}{L146-L187}{Product of minors},
\Slink{New/Appendix/DiscreteSeries/GaussianShape}{L190-L262}{comparison of the two weights}.

\paragraph{Averaging the Gaussian on the compact group.}
Write \(r\) for the size of the noncompact unitary group, \(K\) for
its maximal compact subgroup and \(dk\) for probability Haar. Put
\(Z=\log g\), \(w=-(\lambda+\rho_G)\),
\(Q_\nu(A)=\sum_{i,j}|\nu_i-\nu_j|\,|A_{ij}|^2\), and
\(q=Q_w(Z)/4\). Let \(\mu\) be the highest weight of the lowest \(K\)-type and
\(M_\mu(k)\) its unit highest-vector coefficient.
Give \(K\) the probability measure \(d\mathbb P=m(k)\,dk/N_\mu\). The normalized Flensted--Jensen
integral and the logarithmic denominator estimate give
\[
 c_\lambda(g)e^{-\tr(\mu Z)}
    = e^{-q}\int_K e^{R(k)}\,d\mathbb P(k),\qquad
 |R(k)|\le\alpha\big(q+Q_\mu(k)+r^2\big),\quad
 \alpha=10^6d ,
\]
where \(\|g-I\|_{\rm F}\le d\) and \(\|Z\|_{\rm F}\le2d\).
Only \(e^{R(k)}\), determined by the nonvanishing denominator, enters
the integral.
\Slink{New/Appendix/DiscreteSeries/GaussianShape}{L232-L279}{Denominator and integral},
\Slink{New/Appendix/DiscreteSeries/GaussianShape}{L345-L371}{application at \(\log g\)}.

Since \(m(k)\le e^{-Q_\mu(k)/2}\), formula
\eqref{eq:compact-highest-coefficient-moments} gives, for \(0\le\alpha\le1/4\),
\[
 \int_K e^{\alpha Q_\mu(k)}\,d\mathbb P(k)
 \le \frac{\int_K m(k)^{1-2\alpha}\,dk}{N_\mu}
 \le (1-2\alpha)^{-r(r-1)/2}\le e^{2\alpha r^2}.
\]
Indeed each factor of the ratio is at most \((1-2\alpha)^{-1}\),
and \(-\log(1-2\alpha)\le4\alpha\).
With \(t=(r+k)^2\log\beta\) we have \(t\ge\max(1,r^2)\) and \(dt\le10^{-12}\). The absolute error
from \(e^{-q}\) is at most \(e^{-q}(\exp(\alpha(q+3r^2))-1)\), by
\(|e^z-1|\le e^{|z|}-1\). For \(q\le200t\) this is at most \(e^{-q}/10\)
since \(203\alpha t\le203\cdot10^{-6}\). For \(q>200t\), bounding it by
\(\exp(-(1-\alpha)q+3\alpha t)\) gives at most \(e^{-100t}\).
Thus the required \(a\in[0,1]\) is \(e^{-Q_w(\log g)/4}\).
The formal proof uses a pointwise estimate and the compact
normalization bound. The estimate for the moment ratio is uniform in \(\mu\).
\Slink{Lib/DiscreteSeries/Character/WeylCharacterFormula}{L858-L875}{Compact dimension},
\Slink{New/Appendix/DiscreteSeries/GaussianShape}{L300-L340}{pinned error bound}.

\paragraph{Determinant decay outside the Gaussian region.}
Put \(J=\operatorname{diag}(\varepsilon_i)\), \(a(g)=(g+JgJ)/2\) and
\(Y(g)=g-a(g)\). Let \(H\) be any nonnegative integer at most the gap
between opposite-sign entries of the undoubled parameter \(\lambda\).
The hypothesis \(\mathrm{HasLargeGap}(H)\) gives gap \(500r^3+H\)
and in particular allows the prescribed \(H=r^7\).
For the normalized coefficient the exact estimate is
\[
                  |c_\lambda(g)|^2|\det a(g)|^H\le1 .
\]
To see this, first take \(y=y^*>0\) in \(U(J)\) and write \(a=a(y)\).
Then \(y^{-1}=JyJ\), \(\det y=1\), and \(a=(y+y^{-1})/2>0\).
Jacobi's complementary-minor identity gives
\(\Delta_{I^c}(y)=\Delta_I(y^{-1})=\Delta_I(y)\) for each coordinate
set \(I\). Put \(\nu=\lambda+\rho\), where positive roots are ordered
by \(\lambda\). In this ordering \(\rho\) is decreasing along with
\(\lambda\), so all opposite-sign gaps of \(\nu\) are at least \(H\).
At integer threshold \(j\), set
\(A=\{\nu_i\ge j\}\), \(B=\{\nu_i+H\ge j\}\) and \(S=B\setminus A\).
The weights on \(S\) lie in \([j-H,j)\), so its indices have one sign
if \(S\ne\varnothing\). Thus \(\Delta_S(a)=\Delta_S(y)\).
Hadamard--Fischer on \(a\) and on \(y\) gives
\[
 \Delta_B(a)\le\Delta_A(a)\Delta_S(y)
   =\Delta_A(a)\Delta_{A\sqcup B^c}(y)
   \le\Delta_A(a)\Delta_A(y)\Delta_B(y).
\]
Multiply over the thresholds between a common lower and upper bound of
\(\nu,\nu+H\), retaining the common determinant prefactor for \(a\).
This gives \(M_{\nu+H}(a)\le M_\nu(a)M_\nu(y)M_{\nu+H}(y)\).
Since \(M_{\nu+H}(x)=(\det x)^H M_\nu(x)\) and \(M_\nu(a)>0\),
\((\det a)^H\le M_\nu(y)^2=M_{-\nu}(y)^2\), the last equality
following by complementing the cuts and changing \(j\) to \(1-j\).
\Slink{Lib/DiscreteSeries/FlenstedJensen/SquareIntegrability}{L184-L253}{Principal-minor bound}.

Write \(g=k_0y\) in polar form, \(k_0\in K\). For \(u\in K\),
\(a(u^*yu)=u^*a(y)u\) and \(a(g)=k_0a(y)\).
The normalized polar formula at this same place is
\[
 c_\lambda(g)=N_\mu^{-1}\int_K
 \frac{M_\mu(k_0u)\overline{M_\mu(u)}}{M_{-\nu}(u^*yu)}\,du,\qquad
 N_\mu=\int_K|M_\mu(u)|^2\,du .
\]
Every denominator is positive and at least \(|\det a(g)|^{H/2}\).
Cauchy--Schwarz and left invariance of \(du\) give an upper bound
\(N_\mu\) for the integral of the absolute numerator, proving the claim.
Finally \(a(g)^*a(g)=1+Y(g)^*Y(g)\), by expanding \(g^*Jg=J\).
Taking determinants and using
\(\prod_i(1+s_i^2)\ge1+\sum_i s_i^2\) for the singular values of \(Y(g)\)
gives the far-region bound \(|c_\lambda(g)|^4\le
(1+\|Y(g)\|_{\mathrm F}^2)^{-H}\).
It also gives the operator-norm decay used in the covering argument.
If \(s=\|g\|_{\rm op}>1\), the eigenvalues of \(y\) include \(s,s^{-1}\)
because \(JyJ=y^{-1}\). Both contribute \((s+s^{-1})/2\) to
\(\det a(y)\), with all other factors at least one. Thus
\(|\det a(g)|\ge(s/2)^2\). For \(s\ge2\) this yields
\(|c_\lambda(g)|\le(2/s)^j\) for each \(0\le j\le H\).
For \(1\le s\le2\) the same inequality follows from \(|c_\lambda(g)|\le1\).
\Slink{Lib/DiscreteSeries/FlenstedJensen/PsiKTypes}{L87-L101}{Normalized polar formula},
\Slink{Lib/DiscreteSeries/FlenstedJensen/SquareIntegrability}{L255-L292}{determinant decay},
\Slink{New/Appendix/DiscreteSeries/Localization}{L505-L537}{fourth-power bound}.

\paragraph{Localization at the same stationary position.}
Write \((g,h)=(x^{-1}sx,h_s)\) in the sign frames, \(J=\operatorname{diag}(\epsilon_i)\),
and \(Y=(g-JgJ)/2\), \(F=\|Y\|_{\rm F}\). Set \(u=10^{-13}/t\).
The first parameter has excess gap \(H=r^7\ge10^{30}t^3\).
The determinant decay proved above gives \(|c_\lambda(g)|^4\le(1+F^2)^{-H}\).
If \(F\ge u\), use \(\log(1+u^2)\ge u^2/2\) and \(Hu^2/8\ge1250t\).
The compact coefficient and character have modulus at most one, so
\(|\theta(s)|\le e^{-100t}\), which implies \eqref{phase-defect27}.
\Slink{New/Appendix/DiscreteSeries/Localization}{L497-L536}{Determinant and Frobenius norm},
\Slink{New/Spanning/Bessel/FillingData}{L347-L379}{Gap on the chosen parameter}.

Suppose \(F\le u\). The stationary frame above has the following properties.
The two factors contain a common positive subspace \(X\) of weight zero,
and the image of the Bessel group contains the diagonal \(U(X)\).
The weights satisfy \(-3B\le\mu_i\le-B\) off \(X\), \(B\ge1\), and
\(\mu_H\ge0\). On the group we have
\[
 \tr(g-I)=\tr(h-I),\qquad
 \tr(\mu(g-I))-\tr(\mu_H(h-I))=\phi(s)\in i\mathbb R .
\]
The \(i\)-th diagonal entry of \(gJg^*=J\) gives
\(\|(g-I)_{i,*}\|_2^2=2\sum_j|Y_{ij}|^2-2\Re(g_{ii}-1)\).
Multiply by \(-\mu_i\) and sum. Since \(h\) is unitary,
\(\Re\tr(\mu(g-I))=\Re\tr(\mu_H(h-I))\le0\).
Thus the sum of the squared row norms off \(X\) is at most \(6F^2\).
The same argument with \(g^*Jg=J\) bounds the columns off \(X\) by
\(6F^2\).

Set \(a=g_{XX}\), \(c=g_{X^\perp X}\). Then
\(a^*a-I=-c^*J|_{X^\perp}c\) has Frobenius norm at most \(6u^2\).
In the polar decomposition \(a=U|a|\) one has
\(\||a|-I\|_{\rm F}\le\|a^*a-I\|_{\rm F}\le u\).
Translate on the left by the diagonal copy of \(U^*\).
Each highest vector is fixed by this copy. Indeed its compact
matrix coefficient on \(U(X)\) is the determinant to weight zero,
as every proper weight cut contains all of \(X\) or none of it.
The weighted trace identity also gives zero character there.
Thus the translated point \(s'\) has the same signed value and
the same \(F\). Its \(X\)-block is \(|a|\). The row and column bounds
at \(s'\) give \(\|g'-I\|_{\rm F}^2\le u^2+12u^2\).
The unweighted trace identity and the row formula summed over all
rows give \(\|h'-I\|_{\rm F}^2=\|g'-I\|_{\rm F}^2-2F^2\).
Both factors are within \(4u\) of identity. Since \(4ut<10^{-12}\),
the two coefficient estimates and logarithmic phase cancellation give
\eqref{phase-defect27} at \(s'\), hence at \(s\). This proves the
defect bound throughout the group at the chosen \(x\).
Inserting it in the covering estimate yields
\[
  0<V_x\le16\beta^{12(r+k)^2}|I_x|
       \le b^{60(r+k)^2}|I_x|,\qquad
  \operatorname{BesselLength}(x)\le b^{5n}.
\]
In particular the same local \(W_x\) can be normalized in the prescribed
quotient norm.
\Slink{New/Appendix/DiscreteSeries/Localization}{L540-L586}{Weighted row and column bounds},
\Slink{New/Appendix/DiscreteSeries/Localization}{L643-L712}{Polar translation},
\Slink{New/Appendix/DiscreteSeries/Periods}{L320-L349}{Phase defect}.

\paragraph{A decay majorant for the normalized local pair.}
At this place write \(M=9r^2\), \(i=3r^3f\),
\(m=60(r+k)^2\), and \(L=\max_j|2\lambda_j|\).
The datum gives \(i\le r^7\), \(r+L+1\le b^4\), \(b\ge2000\).
Write \(\phi(g)=(2/\|g\|)^M\), \(\ell=\operatorname{BesselLength}\)
and \(u(y)=\max(1,\ell(y)/b^{6n})\).
The determinant proof works with every exponent up to the full
opposite-sign gap \(500r^3+r^7\). Its operator-norm consequence gives
\( |c_\lambda(g)|\le(2/\|g\|)^{M+j}\) for \(j=0,i\).
\Slink{New/Spanning/Bessel/LargeFunction}{L513-L525}{Coefficient decay},
\Slink{New/Spanning/Bessel/FillingData}{L380-L391}{datum bounds}.

For \(g=x^{-1}sy\), \(s\in R\), submultiplicativity and
\(\|g\|\ge1\) give \(\ell(y)=\ell(xg)\le\ell(x)\|g\|\),
so \(\ell(y)/b^{6n}\le\|g\|/2\). The two choices of \(j\) give
\(u(y)^i|c_\lambda(g)|\le\phi(g)\).
Let \(C=\sqrt{d_v}/\|W_x\|_2\),
\(h(y)=C\int_R\phi(x^{-1}sy)\,ds\).
The compact type and twist are unitary and the cutoff lies in \([0,1]\),
so \(u^i\|W^{\rm full,cut}\|\le h\).
Right invariance gives \(h(sy)=h(y)\) for \(s\in R\), and
unfolding with the prescribed \(ds=du\,dh_K\), \(\int dh_K=1\),
gives \(\int_{U\backslash G}h=C\int_G\phi\).
\Slink{New/Spanning/Bessel/LargeFunction}{L105-L125}{Unfolding},
\Slink{New/Spanning/Bessel/CutTailBound}{L139-L190}{length weight}.

Here are both Haar estimates in the same operator norm. For a
homomorphism \(j:S\to G\) with right Haar \(ds\), put
\(V(\delta)=\operatorname{vol}\{s:\|j(s)-1\|\le\delta\}\),
\(0<\delta\le1\). For \(t\ge1\), pack the set
\(\{j(s)z:\|j(s)z\|\le t\}\) at separation \(\delta/t\).
Disjoint half-radius balls in real dimension \(2r^2\) give at most
\((3t^2/\delta)^{2r^2}\) centres. Since
\(\|(j(s)z)^{-1}\|=\|j(s)z\|\), their right translates of the
\(\delta\)-ball cover its preimage. For any \(M\ge8r^2\) the same
argument with \(\phi(g)=(2/\|g\|)^M\) gives
\begin{equation}\label{eq:translated-haar-bound}
 \int_S\phi(j(s)z)\,ds\le
 2^M(3/\delta)^{2r^2}V(\delta)
 \int_1^\infty Mt^{4r^2-M-1}\,dt
 \le 2^{M+1}(3/\delta)^{2r^2}V(\delta).
\end{equation}
For \(j(s)=x^{-1}sx\), \(z=x^{-1}y\), \(\delta=1\), this gives
\(h\le a:=C16^M V_x\). For \(j=\mathrm{id}_G\), \(z=1\),
take \(\delta=(200(r+L+1)^5)^{-1}\). On this ball \(\|\log g\|\le2\delta\),
so the first derivative bound \((r+L+1)^5\) gives
\(|c_\lambda(g)|\ge1/2\). Thus \(e_v V(\delta)\le4\) by
\(e_v\int_G|c_\lambda|^2=1\). As \(3/\delta\le b^{25}\),
\(16^Me_v\int_G\phi\le8\cdot32^M b^{50r^2}\le b^{99r^2}\).
By \eqref{local-stationary27}, \(C^2 V_x\le b^m e_v d_v\). Hence
\[
 a\int_{U\backslash G}h=C^2 V_x16^M\int_G\phi
       \le b^{m+99r^2}d_v\le b^{400r^2}d_v ,
\]
using \(k\le r\). The factors of \(e_v\) cancel because both
integrations use the same \(dg\).
\Slink{Lib/DiscreteSeries/Haar/TotalMass}{L368-L404}{Packing},
\Slink{Lib/DiscreteSeries/FlenstedJensen/SquareIntegrability}{L864-L950}{formal-degree integral},
\Slink{New/Spanning/Bessel/CutTailBound}{L348-L399}{normalized majorant}.

\paragraph{A cutoff shared by all infinite places.}
The reduced indicator \(\omega\) can couple the embeddings. To combine
the one-place estimates let \(m_v\) be the probability law of the shift
and \(\mu_v\) the bounding measure just constructed. With \(A_v\) the
compact tube and \(t_v=t_v(x_v)\), the local contraction sends a test
\(\phi\) to the matrix
\[
 (T_v\phi)(x_v)=\int_{A_v}\phi(y)
 W_v(\gamma_v t_v y)\,W_v(t_v y)^*\,dy,\qquad
 \|T_v\phi\|_{L^2(m_v;\HS)}\le\|\phi\|_{L^2(\mu_v)} .
\]
All the shifts fix the frame. Write \(m=\bigotimes m_v\),
\(\mu=\bigotimes\mu_v\). The tensor product of the \(T_v\) is a
contraction on Hilbert tensor products. For a product test, Fubini
identifies it with the integral of the product kernel on \(\prod A_v\).
The same identification holds for bounded measurable tests. Indeed on
each compact tube use the finite measure \(\mu_v+dy|_{A_v}\).
Conditional expectations on increasing finite rectangular partitions
approximate the test by uniformly bounded rectangular simple functions
in the product control measure and, along a subsequence, almost
everywhere. This controls both \(\mu\) and product Haar. For each fixed
shift the full kernel is bounded on the compact product, so dominated
convergence identifies the integral there. Fatou gives the contraction
for this test. In particular
\[
 \int\|( {\textstyle\bigotimes_v}T_v)\omega\|_{\HS}^2\,dm
       \le\int|\omega|^2\,d\mu\le\prod_v p_v .
\]
Choose one simultaneous shift with squared norm at most \(\prod_v p_v\)
in the full-measure set on which the tubes contain the shifted cut
support. For the latter assertion, a reduced point in the cut is in the
frame box, and the other vector in the cut has Bessel length at most
\(b^{6n+2}\le R\). The frame-fixing shift preserves the box and \(\omega\).
Thus on the product tube compare the full kernel to the cut kernel.
Left invariance of Haar restores the original cut integral, including
its signs. To put its indices in the order of the measured block apply
this argument to \(\gamma^{-1}\) and take adjoints; the cross Gram
matrix becomes \(Z^*\), with the same discriminant. This proves
\[
 \left\|\int\omega(y)K_\gamma^{\rm cut}(y)\,dy\right\|_{\HS}
 \le \sqrt{\prod_v p_v}+E_\gamma,\qquad
 E_\gamma=\int\omega(y)
       \|K_\gamma^{\rm full}(y)-K_\gamma^{\rm cut}(y)\|_{\HS}\,dy .
\]
The common near witness supplies the two box conditions in each local
estimate. No independence assumption on \(\omega\) occurs in the proof.
\Slink{New/Spanning/Bessel/OpenCellPairing}{L95-L155}{Product of contractions},
\Slink{New/Spanning/Bessel/OpenCellPairing}{L167-L207}{shifted cut support},
\Slink{New/Spanning/Bessel/OpenCellPairing}{L240-L270}{adjoint},
\Slink{New/Spanning/Unfolding/ReducedPoints}{L637-L661}{invariance and boxes}.

\paragraph{Putting the product on the arithmetic scale.}
Let \(x=\mathfrak d_\gamma\). At each infinite place \(B=\langle F,\gamma
F\rangle\) has negative index \(n\). Indeed it contains \(z_0\) of
negative norm, and \(B\cap z_0^\perp\) is nondegenerate and contains the
totally isotropic space \(A\) of dimension \(n-1\). The ambient negative
index is \(n\). The sign of the Gram determinant
\((-1)^n\sigma_v(a_\gamma)\) is therefore \((-1)^n\).
The integral class frames have integral cross products, so \(a_\gamma\)
is an algebraic integer and \(x=\sqrt{|\operatorname{Nm}a_\gamma|}\ge1\).
The scale of the \(a\)-th frame vector is \(M_v^{\varrho-a}/\sqrt N\).
Write \(s_{v,a}=M_v^{2(\varrho-a)}/N\) for its square, \(0\le a\le\varrho\),
\(s_v=\prod_a s_{v,a}\), and \(L_*=\prod_{v,a}s_{v,a}^{k+2(\varrho-a)}\).
The normalized determinant acquires the factor \(s_v\), and its
penultimate minor the factor \(Ns_v\). Thus \(g_v=s_v^2|\sigma_v(a_\gamma)|\).
Set \(\alpha=10^5n^4,\ d_B=\prod_v d_v,\ e_B=\prod_v e_v\).
For \(P_*\) the product of the \(p_v\) evaluated at \(g_v=s_v^2\), this gives
\[
       \prod_v p_v=P_*\,x^{-(\alpha+k-1)},\qquad
       P_*\le 2^{kf}\tau\,\frac{d_B^2}{e_B c_G^f L_*^2}.
\]
Indeed \(1\le|M_v|\le b^{23}\), \(1\le N\le b^{60n}\) give
\(b^{-60n^2}\le s_v\le b^{46n^2}\) and
\(\prod_a s_{v,a}^{k+2(\varrho-a)}\le s_v^k b^{92n^3}\).
Hence \(R^{9n}/s_v^2\le b^{453n^2}\). The exponent of \(b\) spent
per place is at most \(453n^2\alpha+92n^2+184n^3\le10^5n^9\le k/4\)
by admissibility. Multiplication over the \(f\) places gives the bound.
\Slink{New/Spanning/Unfolding/Terms}{L338-L373}{Frame scaling},
\Slink{New/Spanning/RemainingTerms/Size}{L413-L423}{integrality},
\Slink{New/Spanning/RemainingTerms/OrbitSize}{L140-L213}{product and size}.

Write \(V=(2/\mathrm{rd}_E)^f\), with \(\mathrm{rd}_E\) the root
discriminant, and put
\[
 c_S=\left(\frac{\pi^k}{(k-1)!\,N^k}\right)^f
       |\mathrm{disc}(E)|^{1/4}V^k,\qquad
 A_*=|\bar R_0|\#\mathcal C\, M^{f\varrho(2k+2\varrho+1)} c_S .
\]
For \(X_*=200 f k\,\mathrm{rd}_E\), admissibility gives \(X_*^{1000}\le b\).
Since \((k-1)!\le X_*^k\), \(V\ge X_*^{-f}\), and \(n\le k\),
we have \(c_S V^n\ge N^{-kf} X_*^{-3kf}\). As \(2^{kf}X_*^{3kf}\le\tau\),
this implies \(2^{kf} n_p M^{2\varrho fk}\le\tau A_*V^n\).
The following genus-mass and covolume calculations give
\[
 A_*V^n\le(1+b^{-9}) C e_B c_G^f(\nu L_*/d_B)^2 .
\]
Multiplying gives \(n_p M^{2\varrho fk}P_*\le
(1+b^{-9})\tau^2\nu^2C\le(\nu\tau^2/2)^2 C\), since \(\tau^2\ge8\).
As \(\alpha+k-1\ge k\) and \(x\ge1\), we obtain
\(\sqrt{\prod_v p_v}\le\nu\mathcal W(x)/2\).
\Slink{New/Spanning/RemainingTerms/OrbitSize}{L265-L392}{Arithmetic comparison},
\Slink{New/Spanning/Unfolding/FillingAdmissible}{L529-L587}{calibration on the datum}.

\paragraph{One step of the genus mass.}
Let \(F=E^+\), \(f=[F:\mathbb Q]\), \(d_F=|\operatorname{disc}F|\),
\(\eta\) the quadratic character of \(E/F\), and
\(M_j=\sum_{[\Lambda]\in\operatorname{gen}(\mathcal O_E^j)}
 |\operatorname{Aut}(\Lambda)|^{-1}\) for the standard definite form.
These are the class masses in the unfolding because the adelic double cosets
are precisely these lattice classes and the stabilizer is their full
unitary automorphism group. The prescribed \(E\) contains
\(\zeta_{5040}\), so \(E=F(\sqrt{-1})=F(\zeta_3)\).
The defining polynomials have discriminants \(-4,-3\), one of which
is a unit at every finite place. Thus \(E/F\) is unramified at all
finite places and \(d_F=\operatorname{rd}_E^f\).
\Slink{Lib/SiegelWeil/Mass}{L72-L102}{Adelic genus mass},
\Slink{New/Derivatives/Field/PrimeDecomposition}{L138-L143}{roots of unity}.

For \(j\ge1\), the definite Hermitian mass formula gives
\begin{equation}\label{eq:unitary-genus-ratio}
 \frac{M_{j+1}}{M_j}
 =\left(\frac{\operatorname{rd}_E^{\,j+1/2}j!}
                  {(2\pi)^{j+1}}\right)^f L_F(j+1,\eta^{\,j+1}).
\end{equation}
In rank \(m\) the discriminant contributes \(d_F^{m^2/2}\), the
archimedean factor is
\(\prod_{a=1}^{m}((a-1)!/(2\pi)^a)^f\), and the Tamagawa
number \(2\) cancels. The standard lattice is self-dual everywhere.
At a place of norm \(q\), the relative finite factor for rank \(m\)
over rank \(m-1\) is \((1-\eta(\mathfrak p)^m q^{-m})^{-1}\).
Indeed the split and inert reductive fibres are
\(\mathrm{GL}_m(\mathbb F_q)\) and \(\mathrm U_m(\mathbb F_q)\),
with orders \(q^{m^2}\prod_{a=1}^m(1-\eta(\mathfrak p)^a q^{-a})\).
The lattices are unimodular over a quadratic \'{e}tale algebra, also at
\(\mathfrak p\mid2\). Reduction lifts smoothly since for a
unitary basis the linear correction is \(X+X^*\), onto Hermitian
matrices, by surjectivity of the residue trace on the diagonal
and free choice in one entry of each off-diagonal pair.
\href{https://doi.org/10.1215/S0012-7094-00-10535-2}{Gan--Yu, Thm.\ 10.20},
\href{https://www.math.uni-bielefeld.de/~mkirschm/papers/herm.pdf}{Kirschmer,
Thm.\ 4.2.3, Prop.\ 4.2.7(3), Lemma 4.2.9}.

For \(s=j+1\ge3\), use \(|\log(1-z)|\le2|z|\) for real
\(|z|\le1/2\). There are at most \(f\) places above each rational prime,
each with norm at least that prime. The full Euler product thus gives
\[
 |\log L_F(s,\eta^s)|\le2f\sum_{m\ge2}m^{-s}
 \le2f\,2^{-s}\bigl(1+2/(s-1)\bigr)\le4f\,2^{-s}.
\]
Here the middle bound follows by integrating from \(2\) to infinity.
In the prescribed Haar norms,
\(\prod_v\operatorname{sph}_{j+1,v}=
 ((2\pi)^{j+1}/(j!\operatorname{rd}_E^{j+1/2}))^f\),
by the product of the chosen generators of the different.
Consequently the logarithm of this product minus \(\log(M_j/M_{j+1})\)
is exactly \(\log L_F(j+1,\eta^{j+1})\).
For \(j\ge k\ge4\varrho+12\) and \(8f\le2^\varrho\), its absolute value
is at most \(4f\,2^{-(j+1)}\le2/2^\varrho\).
The formal proof obtains the same estimate from the norm-one
Siegel--Weil coefficient and an adelic Gauss-sum bound.
\Slink{Lib/SiegelWeil/OneVector/SiegelClassSum}{L848-L888}{Pinned mass ratio},
\Slink{New/Spanning/Unfolding/FrameMass}{L203-L226}{sphere normalization}.

\paragraph{Genus mass at the source level.}
Write \(m_j\) for the genus mass of the standard rank-\(j\) Hermitian
lattice over \(E\), \(n_X=\#\mathcal C\), \(H=|\bar H|\) for the
order of the reduced compact subgroup, \(Q_N=N^{kf}\), and
\(Y=(N^k-1)^f\). Then
\[
 n_X=H Y m_k,\qquad C=\frac{(n_X d_B)^2}{e_B m_r}.
\]
Indeed the embedded integral compact group fixes the prescribed last
row modulo the chosen place on each of the \(f\) split factors at
\(N\). In each \(\mathrm{GL}_k(\mathbb F_N)\) the orbit of that row
consists of the \(N^k-1\) nonzero rows. Reduction is onto there
(lift on the chosen half and take the inverse adjoint on its conjugate).
The further level at \(M=p_0p_1\) is the kernel of reduction with
image \(\bar H\), giving total index \(Y H\).
The level is free. For a rational stabilizer \(g\), \(k-\tr g\)
is integral and vanishes modulo the \(f\) selected primes over
\(p_0\), so a nonzero norm would be at least \(p_0^f\).
Definiteness at all infinite places bounds the norm by
\((2k)^{2f}<p_0^f\). Thus \(\tr g=k\), and unitarity forces
\(g=1\). Above a standard genus class with stabilizer \(\Gamma\),
the number of refined classes is consequently \(YH/|\Gamma|\).
Summing proves the count.
\Slink{New/Spanning/Unfolding/FillingAdmissible}{L339-L403}{Lattice condition and class count},
\Slink{New/UpperBound/Objects/LiftChains}{L513-L541}{free level},
\Slink{New/Spanning/Unfolding/FillingAdmissible}{L430-L439}{main second moment}.

Put \(w_v=|\Phi_v(\delta_E)|\) and write
\[
 S_{j,v}=\frac{(2\pi)^j}{w_v^{j-1/2}(j-1)!},\qquad
 F_v=N^k\prod_{j=k+1}^r S_{j,v},\qquad F_*=\prod_v F_v .
\]
The sphere factor is radial integration on \(\mathbb C^j\) for the
prescribed quotient measure. The consecutive-rank estimate gives
\(\big|\log\prod_v S_{j+1,v}-\log(m_j/m_{j+1})\big|\le2^{1-\varrho}\).
Telescoping yields
\[
 \log\frac{F_*m_r}{Q_Nm_k}\le(r-k)2^{1-\varrho}.
\]
Since \(\log(N^k/(N^k-1))\le1/(N^k-1)\le2/N\), the source
even allows two copies of \(Q_N/Y\) within the factor \(1+b^{-9}\).
Indeed write \(t=\log b\ge2\), \(m=2\varrho+2=r-k+1\).
Admissibility gives \(m\ge\sqrt x\ge t^{50}\),
\(f\le x^{12}\le m^{24}\) and \(N\ge b^m\).
For \(m\ge2^{50}\), \(\log(16m)+9m^{1/50}\le m/4\) and
\(\log(16m^{24})\le 2(m-9)\). Hence
\[
 (r-k)2^{1-\varrho}+4f/N
 \le 4m\,2^{-m/2}+4m^{24}e^{-mt}
 \le b^{-9}/2\le\log(1+b^{-9}).
\]
\Slink{New/Spanning/Unfolding/FrameMass}{L201-L275}{Sphere products and error budget},
\Slink{New/Reduction/Data/Sizes}{L12-L25}{admissible ranges},
\Slink{New/Reduction/Data/LevelAndTwists}{L226-L238}{lower level bound}.

\paragraph{Cancellation with the unipotent covolume and the real fibre.}
Let \(D_E=|\operatorname{disc}E|\), \(R_E=D_E^{1/(2f)}\),
\(V=(2/R_E)^f\), \(a=\varrho(k+\varrho)\), \(n=\varrho+1\).
The split reduction of the unipotent group is upper block
unitriangular with block sizes \(1,\ldots,1,k+1,1,\ldots,1\);
it has \(\binom{2\varrho}{2}+2\varrho(k+1)=2a+\varrho\) free entries.
Thus its order at the \(f\) selected places over each \(p_i\) is,
in total, \(u_M=M^{f(2a+\varrho)}\). The block diagonal identifies
the compact factor after reduction, so
\(|\bar R_0|=Hu_M\) and \(A_*=H u_M^2n_Xc_S\).
\Slink{New/Spanning/Unfolding/ReducedGroups}{L289-L356}{Split unipotent reduction},
\Slink{New/Spanning/Unfolding/ReducedGroups}{L584-L625}{compact factor}.

With the prescribed unipotent Haar measure, the class covolume has
\[
 \nu L_* = \frac{u_M D_E^{\varrho/4}}{Q_N V^a}.
\]
In detail, row \(h<\varrho\) has \(q_h=k+1+2(\varrho-1-h)\) free
complex entries and one imaginary entry. For the defined squared
frame scales \(s_{v,h}\), its free lattice has covolume
\(\big(V^{-1}\prod_v M^2/s_{v,h}\big)^{q_h}\).
Indeed the free block contains the entire middle block of the given
class basis and has determinant \(\det(h_c)/\bar\pi_N\).
Unitarity gives index one for \(\det(h_c)\), and \(\pi_N\bar\pi_N=N\)
gives index \(N^{-f}\) for the block. This cancels the product
\(N^{-f}\) of the squared column scales (each pair of dual scales cancels).
Its imaginary lattice has covolume \(D_E^{1/4}\prod_v M/s_{v,h}\).
Indeed the skew integers are
\(i\mathcal O_{E^+}\), and the discriminant of \(E/E^+\) divides both
\((4)\) and \((3)\) using \(i,\zeta_3\in E\).
To lift an integral free row \(l\), use its hyperbolic pair and
the remaining block with form \(J'\). The upper unitriangular
three-block matrix with upper entries
\(Ml,-M^2\theta l(J')^{-1}l^*,-M(J')^{-1}l^*\) in positions
\((1,2),(1,3),(2,3)\) is unitary since
\(\theta=-\zeta_3\) has trace one. It has level \(M\) since the
given lattice is unimodular. Adding \(Ms\) in position \((1,3)\)
realizes every skew integral translation. Successive reduction of the
rows, last first, gives a product fundamental domain.
Now \(\sum_h q_h=a\), \(q_h+1=k+2(\varrho-h)\), and
\(s_{v,\varrho}=N^{-1}\), so the last index in \(L_*\) contributes
\(Q_N^{-1}\). The split class basis and its unimodularity are used here.
\Slink{New/Spanning/Unfolding/CutoffIntegral}{L177-L200}{Class basis},
\Slink{New/Spanning/Unfolding/ReducedPoints}{L202-L250}{unimodular lattice},
\Slink{New/Spanning/Unfolding/CutoffIntegral}{L488-L539}{Class determinant and free lattice},
\Slink{New/Spanning/Unfolding/CutoffIntegral}{L552-L632}{integral row lifts},
\Slink{New/Spanning/Unfolding/CutoffIntegral}{L639-L746}{Haar covolume}.

Write \(B_j=2\pi^j/(j-1)!\), so \(c_G=B_k/\prod_{j=k+1}^r B_j\)
and \(c_S=(B_k/2)^fD_E^{1/4} V^k/Q_N\). In
\(F_*c_G^f\) the factorials cancel termwise. Since
\(\prod_v w_v=R_E^f\) and
\(\sum_{j=k+1}^r(j-1)=(2\varrho+1)(k+\varrho)=k+n+2a-1\),
the remaining powers of \(2\) and \(R_E\) give the exact identity
\[
       F_*c_G^f D_E^{\varrho/2}=c_S Q_N^2 V^{n+2a}.
\]
Substitution, including the free class count, gives
\[
 \frac{A_* V^n}{C e_B c_G^f(\nu L_*/d_B)^2}
 =\frac{H F_*m_r}{n_X}
 =\frac{F_*m_r}{Q_Nm_k}\frac{Q_N}{Y}\le1+b^{-9}.
\]
\Slink{New/Spanning/Unfolding/FrameMass}{L306-L352}{Real and finite constants},
\Slink{New/Spanning/Unfolding/FillingAdmissible}{L529-L587}{scaled Siegel constant}.

\paragraph{Separation of distinct frames in the truncation estimate.}
Here the norm of a tuple of frames is the maximum over its columns and
archimedean places of the Euclidean norm of a column.
The cutoff uses a domain of representatives modulo \(M\mathcal O_E\)
inside the box \(\max_v|z_v|\le b^{26}\). Its size has a short proof.
In \(\mathbb C^f\) give the embedding lattice
\(\Lambda=\iota(\delta_E^{-1}\mathcal O_E)\) the usual real Euclidean
inner product. The trace pairing gives
\(\Lambda^*=2\overline{\iota(\mathcal O_E)}\). The product formula
and AM--GM give \(\lambda_1(\Lambda^*)\ge2\sqrt f\).
Banaszczyk's Euclidean transference theorem in dimension \(2f\) therefore
bounds the covering radius of \(\Lambda\) by \(\sqrt f/2\).
After multiplication by \(M\delta_E\), any coset has a representative
with \(|z_v|\le M|\Phi_v(\delta_E)|\sqrt f/2\le b^{26}\) simultaneously.
Here \(M\le b^{23}\), \(|\Phi_v(\delta_E)|\le b\) and \(2f\le b\).
Each coset meets the compact box finitely, so its lexicographically
least representative gives a Borel section. The argument below applies
to the chosen domain, using only these same bounds.
\href{https://doi.org/10.1007/BF01445125}{Banaszczyk, Math.\ Ann.\ 296 (1993), Theorem 2.2},
\Slink{New/Spanning/RemainingTerms/Box}{L143-L181}{Bounded residue domain}.

On the support of the class cutoff the triangular coordinates of
Gram--Schmidt above the diagonal belong to that domain in rational
coordinates. Passing to the real frame multiplies them by scale
ratios of modulus at most one. The orthogonalized \(a\)-th column has
norm at most \(\operatorname{BesselLength}(z_v)\). Indeed its norm is
the distance to the preceding span, invariant under adding earlier
columns. For every Bessel left translate the frame changes by such
unitriangular operations, and the translated column length is bounded
by the operator norm of the inverse, equal to that of the translate.
Adding at most \(n\le b\) columns bounds the original frame vectors by
\(b^{27}\operatorname{BesselLength}(z_v)\). At length
\(\le b^{6n+2}t'\) this is at most \(\rho=b^{37n}t'\) for \(t'\ge1\).
\Slink{New/Spanning/RemainingTerms/Box}{L267-L312}{Comparison in the actual bases}.

Compare two returns by setting \(z=\gamma_0^{-1}y\) and
\(g=\gamma_0^{-1}\gamma_1\), with the rational elements embedded in
the real groups at each place. The finite lattice conditions for \(g\)
are those for the two right classes. Put
\[
 \delta_{va}=\|z_v^{-1}(g_v-I)f_a\|,\qquad
                         F=(f_0,\ldots,f_\varrho)=(e_1,\ldots,e_\varrho,z_0).
\]
Suppose all \(\delta_{va}<1/(N\rho)\). The rational frame Gram
differences \(h(f_j,(g-I)f_a)\) are algebraic integers, by pairing the
integral frame columns in the finite class bases. Their normalized
archimedean readings have absolute value at most \(\rho\delta_{va}\)
by Cauchy--Schwarz against \(z_v^{-1}f_j\). The factor relating
the normalized reading to the rational one is
\(M_v^{2\varrho-a-j}/N\), with \(|M_v|\ge1\).
Thus every conjugate has absolute value less than one and all these
differences vanish. They fix the dual isotropic and \(z_0\) coordinates
of \(gf_a\). Preservation of its signed norm then sets its remaining
positive definite component equal to zero. Consequently
\((g-I)f_a\) belongs to the isotropic span for every \(a\).
\Slink{New/Spanning/Unfolding/Terms}{L615-L625}{Integrality in the class bases},
\Slink{New/Spanning/Unfolding/Packing}{L142-L210}{Rigid Gram readings}.

If an isotropic coefficient in such a column is nonzero, take the
largest row index \(i\) with this property, and call its coefficient
\(d_i\). This is still an algebraic integer, since the definite class
bases preserve the indicated entries. At each \(v\) choose a real
unipotent \(w\) with \(\|wz_v\|\le b^{6n+2}t'\), using the slack
of one in Bessel length and discarding the compact unitary factor.
On the isotropic columns \(w\) is upper unitriangular. Thus row \(i\)
of \(w(g_v-I)f_a\) reads precisely \(d_i\) multiplied at \(v\) by
the frame scale ratio, whose inverse has modulus at most
\(b^{23\varrho}\). It follows that
\[
 |(d_i)_v|\le b^{23\varrho}\|wz_v\|\delta_{va}
             \le \rho\delta_{va}<1 .
\]
This contradicts the product formula. Hence \(gF=F\). Distinct rational
frames are \(1/(N\rho)\)-separated in the archimedean box.

At a fixed reduction label the ratio of terms with identical frames
is a frame fixer at principal level. Its component in the definite
group identifies the two right classes. Freeness of the source level
then makes that component the identity. Taking ratios with any fixed
member thus injects the fibre into its rational class unipotent
group. Its cutoff weights sum to at most one by the partition of
unity. This proves the separation and multiplicity used in the
weighted volume count below.
\Slink{New/Spanning/Unfolding/Packing}{L213-L348}{Integral isotropic entries and separation},
\Slink{New/Spanning/Unfolding/BesselLevelStructure}{L826-L853}{Freeness at the prescribed level},
\Slink{New/Spanning/Unfolding/Packing}{L473-L505}{Cutoff weight of a frame}.

\paragraph{Truncation of both Bessel vectors.}
Fix \(c,s\), sum over the right class \(c'\), and write
\(x=\gamma^{-1}y\) for each return in the stable set under consideration.
Let \(i=r^3f\), \(d_B=\prod_v d_v\), and set
\[
 u_v(y_v)=\max\{1,\operatorname{BesselLength}(y_v)/b^{6n}\},
 \qquad U(y)=\prod_v u_v(y_v).
\]
Use the decay majorants \(h_v\) for the chosen normalized cut pair.
They are invariant under the real Bessel subgroup and satisfy
\[
 u_v^{3i}\|W_v^{\rm full,cut}\|\le h_v\le a_v,\qquad
       a_v\int_{U_v^{\rm unip}\backslash G_v} h_v
                 \le b^{400r^2}d_v .
\]
The quotient measure here is the one induced by the prescribed
unipotent Haar measure. The construction above proves these local bounds.
See the
\Slink{New/Spanning/Bessel/CutTailBound}{L348-L399}{construction of the decay majorant}.
Where the two kernels differ, a local length at \(x\) or \(y\) exceeds
\(b^{6n+2}/2\), so \(U(x)U(y)\ge b\). The norm of a pure tensor is
the product of the norms. Apply the triangle inequality and use \(2i\)
powers of the two lengths to obtain
\[
 \|K_\gamma^{\rm full}(y)-K_\gamma^{\rm cut}(y)\|
 \le 2b^{-2i}\prod_v h_v(y_v)\prod_v a_v\,U(x)^{-i}.
\]

For fixed \(y\), let \(F_y(t)\) be the sum of \(\beta_{c'}(x)\)
over the terms with \(U(x)\le t\), where \(t\ge1\).
The frame separation estimate puts the distinct frames in a ball
of radius \(2Rt\), with separation at least \(1/(NRt)\), in real dimension
\(m_0=2nrf\), where \(R=b^{37n}\). Equal frames have equal right
class and differ by a frame-fixing unipotent of that class, so their
weights sum to at most one. Disjoint balls of half the separation give
\(F_y(t)\le(1+4NR^2t^2)^{m_0}\le(b^{6n^2}t^2)^{m_0}\).
Since \(i>4m_0\), integration in \(t\) gives
\[
 \sum_{c',\gamma}\beta_{c'}(x)U(x)^{-i}
   =i\int_1^\infty F_y(t)t^{-i-1}\,dt
   \le 2b^{12n^3rf}.
\]
\Slink{New/Spanning/Unfolding/Packing}{L282-L349}{Frame separation},
\Slink{New/Spanning/Unfolding/Packing}{L438-L505}{class weights}.

Unfolding the left cutoff integrates it along the real unipotent group
to \(\nu\), for every \(c\) and every quotient point. Thus
\(\int\beta_c(y)\prod_v h_v(y_v)\,dy=\nu\prod_v\int h_v\).
Multiplication of the three bounds yields
\[
 \sum_{c',\gamma}\int\beta_c(y)\beta_{c'}(x)
     \|K_\gamma^{\rm full}(y)-K_\gamma^{\rm cut}(y)\|\,dy
 \le 4\nu d_B b^{-2r^3f+12n^3rf+400r^2f}
 \le \tfrac{\nu}{2}b^{-k^3f}.
\]
Indeed \(d_B\le b^{2kf}\), \(8\le b\), and
\(12n^3r+400r^2+2k+1\le402r^2\le r^3\) by \(12n^3+500\le k<r\).
The same calculation without the saving \(b^{-2i}\) gives absolute
convergence. The cutoff-change identity applies also to this nonnegative
difference norm, so its bound carries over to the selected representatives
in each fixed right class.
\Slink{New/Spanning/Unfolding/CutoffIntegral}{L722-L745}{Class covolume},
\Slink{New/Spanning/Unfolding/AmplitudeSums}{L151-L175}{product quotient integral},
\Slink{New/Spanning/Unfolding/AmplitudeSums}{L450-L520}{majorant integral and exponents},
\Slink{New/Spanning/Unfolding/AmplitudeSums}{L603-L630}{summed cut error}.

\paragraph{The squared norm for a fixed rational relation.}
The preceding estimates give the cut-block bound needed for the pair
count. If the selected set \(\mathcal R\) is empty, the block vanishes.
Otherwise every selected representative has
\(1\le x\le b^{270n^2f}\), and \(M\le b^{23}\), \(C\ge n_p\).
Consequently
\[
 w_\gamma^{\rm disc}=\mathcal W(x)\ge
 b^{-(23\varrho+135n^2)fk}\ge b^{-k^3 f}.
\]
The last inequality follows from \(k^2\ge23\varrho+135n^2\).
Thus a single representative bounds the total truncation error
\(\sum_{\mathcal R}E_\gamma\le\nu b^{-k^3f}/2\).
Summing \(\|\int\omega K_\gamma^{\rm cut}\|_{\HS}\le
\nu w_\gamma^{\rm disc}/2+E_\gamma\) and using the triangle
inequality in the unfolded block yields
\[
  \|A^{\rm cut}_{c,s,c',\mathcal L}\|_{\HS}
  \le\nu\sum_{\mathcal R}w_\gamma^{\rm disc}
  \le\nu\sum_{\mathcal N_{c,s,c',\mathcal L}}w_\gamma^{\rm disc}.
\]
Here \(\mathcal N\) contains all near representatives of the smaller
frame-fixing double cosets in this block; each selected representative
occurs once. In expanding the square, each ordered pair determines
its reduction and its relation for fixed \(c,c'\). The discriminant-weight
form of \eqref{weighted-pair26} now gives
\[
 \mathcal E(\Omega):=
 \sum_{c,c'}\sum_{s\in\Omega,\,\mathcal L}
       \|A^{\rm cut}_{c,s,c',\mathcal L}\|_{\HS}^2
 \le \nu^2\,\tau^7 C/z^k .
\]
The unfolding divides by \(\nu^2\) in the normalized square. On
\(\Omega_i\), take \(z=p_i^{2f}\ge(M/b)^f\). Since
\(C\le(M/b^6)^{kf}J_0\), where \(J_0=|\bar R_0|v\),
even the allowance \(\tau^8=b^{2kf}\) gives
\(\mathcal E(\Omega_i)/\nu^2\le b^{-3kf}J_0\).
The sharper individual weight \(w_\gamma\) in the Lean source requires
a separate Schur estimate when the frame minor dominates. The preceding
pair count absorbs the larger \(w_\gamma^{\rm disc}\) throughout this
contribution from pairs with the same relation.
\Slink{New/Spanning/RemainingTerms/Size}{L483-L551}{Open-cell block},
\Slink{New/Spanning/RemainingTerms/Size}{L643-L704}{two branches for the individual gauge},
\Slink{New/Spanning/RemainingTerms/Sum}{L759-L833}{sum over blocks},
\Slink{New/Spanning/Unfolding/FillingAdmissible}{L691-L723}{admissible ratio \(C/J_0\)},
\Slink{New/Spanning/Unfolding/SquareExpansion}{L644-L693}{level-prime budget}.

\paragraph{The complementary pair estimate.}
Partition the cut sum on the remaining rational terms \(\Gamma_*\)
by the rational relation when \(a_\gamma\ne0\), assigning all \(a_\gamma=0\)
to one extra part. Retain the squared norm of each nonzero-discriminant
sum over the relation. In the expansion, all other inner products are bounded in
modulus by the product of the corresponding block norms. This includes
the square of the extra part. Put \(m=k f\). With the full level gauge
of each term we claim
\[
 \sum_{c,c'}\ \sum_{\substack{\text{near pairs over an agreeing block}\\
        a_1a_2=0\ \mathrm{or}\ \mathcal L_1\ne\mathcal L_2}}
        w_1 w_2 \le b^{-m}J_0 . \tag{*}
\]
A pair determines its reduction, so summing this majorant charges it
once. Here \(w_\gamma=\tau^2\sqrt{D_j/(n_pG_\gamma^k)}\) at cell \(j\),
where \(D_j=C\) at the top and \(D_j=J_0/\tau^{16}\) below.
\Slink{New/Spanning/RemainingTerms/Sum}{L374-L447}{Other-pair estimate},
\Slink{New/Spanning/RemainingTerms/Size}{L643-L704}{all-cell orbital bound},
\Slink{New/Spanning/RemainingTerms/Sum}{L605-L670}{expansion by pieces}.

Let \(i\) be the codimension of the intersection in the first relation,
\(\ell\) the corank of the common definite lattice, and \(d\) its
discriminant. The lattice count below gives, for each \(\ell\le n^3\),
\(\sum_{\ell\ \mathrm{fixed}} d^{-k}\le n_p\tau^{\ell+2}\).
If \((\eta d)^2\le G_1G_2\) and the two cell moments are at most \(D\),
then \(w_1w_2\le\tau^4 D\,\eta^{-k}d^{-k}/n_p\) directly from their
definitions. Thus an upper bound for \(\tau^{\ell+6}D\eta^{-k}\),
uniform on each corank, also bounds that corank's contribution.
The integral splitting and congruence determinant below give
\[
        \big[d(M/2)^{if}\big]^2\le G_1G_2 .
\]
For pairs with the same rational relation in \((*)\), the cell classification gives two
vanishing discriminants, \(\ell=0\), and \(D=J_0/\tau^{16}\). Take
\(\eta=1\), with bound \(J_0/\tau^{10}\).
For distinct rational relations it gives \(i\ge1\), \(\ell\le i+1\),
\(D=C\). Take \(\eta=(M/2)^{if}\) and \(u=\tau(2/M)^m\le1\),
since \(M\ge2b\) and \(\tau^4=b^m\). Then, using the admissible
bound \(C\le(M/b^6)^m J_0\),
\[
 \tau^{\ell+6} C\eta^{-k}\le \tau^7u^i C
 \le \tau^8 (2/b^6)^mJ_0\le \tau^{-12}J_0 .
\]
Thus at fixed \(\ell\) each product is at most
\(d^{-k}J_0/(n_p\tau^{\ell+12})\), including when both kinds of pairs
occur at that corank. Summation and \(n^3+1\le\tau\) give
\(\tau^{-9}J_0\le b^{-m}J_0\) as claimed. Below we prove the
geometric gain, the lattice count and the comparison with the measured
cut blocks on this same datum.
\Slink{New/Spanning/RemainingTerms/Gain}{L819-L859}{General discriminant gain},
\Slink{New/Spanning/RemainingTerms/Gain}{L69-L101}{link dimensions and cell ranks},
\Slink{New/Spanning/RemainingTerms/Count}{L125-L212}{all-corank count},
\Slink{New/Spanning/RemainingTerms/Sum}{L240-L306}{corank summation}.

\paragraph{Which cells enter the pair count.}
Use zero-based flag indices in this paragraph. Write \(Z=F^*h\gamma F\)
and \(A=\langle e_0,\ldots,e_{\varrho-1}\rangle\). The two frame spans
meet exactly when \(a_\gamma=0\). Indeed if \(Zy=0\), the nonpositive
vector \(\gamma Fy\) belongs to \(F^\perp=A\oplus X_0\). Positivity on
\(X_0\) puts it in \(A\). If \(Z\) is invertible, the only possible line
of shared coefficients is \(y=Z^{-1}e_{\rm last}\), up to a scalar,
where \(e_{\rm last}\) is the terminal coordinate vector. Its definite part has squared
norm \(a_\gamma/(N|\det Z|^2)\) at every embedding, as in the terminal
column calculation. This vanishes precisely when the vector is shared.
In the singular case \(a_\gamma=0\): the same norm calculation on the
last adjugate column gives \(a_\gamma\ge0\), whereas \(\det Z=0\)
gives \(a_\gamma=-N^2|\delta_{n-1}|^2\le0\).
\Slink{New/Spanning/Unfolding/Link}{L862-L932}{Discriminant and common vectors}.

If \(a_\gamma\ne0\) the cell is \(j=n\). Suppose \(a_\gamma=0\) and
the rational characters agree. Let \(j\) be the smallest top index of
a nonzero shared vector, taking the larger of the last indices of its
two coordinate lists. The flag calculation below carries its leading
pair to every higher index. At the terminal index the two norms agree,
so after scaling the pair is \((\zeta,1)\) with \(\zeta\bar\zeta=1\).
It follows that the shared vectors at indices \(j,\ldots,n-1\)
span all tail coordinates triangularly in each frame. The leading
\(j\)-minor is nonzero. Otherwise take a nonzero \(y\) supported below
\(j\) in the kernel of that minor. The vector \(\gamma Fy\) is
orthogonal to the first \(j\) columns of \(F\) and to all shared
vectors, since it belongs to \(\gamma A\). These span \(F\) together,
so \(Zy=0\). The first paragraph gives a shared vector. Carry its own
leading coefficient pair to the terminal index. Equality of the
terminal norms then forces both original leading coefficients to be
nonzero. Since \(y\) is supported below \(j\), this contradicts
minimality. Finally \(j=0\) implies
\(\gamma A=A\) by triangularity, excluded in \(\Gamma_*\).
\Slink{New/Spanning/Unfolding/Climbing}{L737-L794}{Propagation of a leading pair},
\Slink{New/Spanning/Unfolding/Climbing}{L1206-L1282}{leading minor and cell rank}.

In a lower cell the terminal shared vector identifies the two
terminal functionals up to a norm-one factor, so the graph over
\(X_0\) returning to \(X_0\) has dimension \(k\). In the top cell
it has dimension \(k-1\): the two disjoint frame spans have total
dimension \(2n\), and the projection of their orthogonal complement
to the graph has kernel \(A\cap\gamma A=0\). Intersecting this subspace with the second relation reduces its dimension by at most \(i\), the codimension of the intersection of the two relations in the first. Thus \(\ell\le i+1\), and if the rational relations coincide and one discriminant vanishes, both vanish and \(\ell=0\).
\Slink{New/Spanning/Unfolding/TermStructure}{L445-L489}{Dimension in each cell}.

For a near term, each rational Gram entry has modulus
\(\le b^{134n}\) at every embedding in the same box. The determinant
expansion and \(n\le b\) bound every leading minor by \(b^{135n^2}\).
Hence \(D,\mu\le b^{270n^2 f}\), where \(D=\prod_v|a_{\gamma,v}|\)
and \(\mu=|\mathrm{Nm}\,\delta_j|/N^{2f(j-\varrho)_+}\).
Both row indices are at least one. From \(M\le b^{23}\) and
\(N\le b^{60n}\) the level gauge satisfies
\(G\le b^{(46n+60n+270n^2)f}\le H=b^{n^3f}\).
The gain proved below, \(d\ge1\), and \(M/2\ge b^{18}\)
now give \(d\le H\) and \(18i\le n^3\). In particular
\(\ell\le n^3\), in the range of the lattice count.
\Slink{New/Spanning/RemainingTerms/Gain}{L867-L918}{Near gauge},
\Slink{New/Spanning/RemainingTerms/Sum}{L85-L140}{corank cutoff}.

\paragraph{The factor \(M/2\) for distinct rational relations.}
In each pair of middle coordinates interchange the two \(z_0\)-coordinates.
The difference of the original two signed forms then becomes the
difference of two copies of the positive form \(H=\operatorname{diag}(I_k,N)\).
Each relation is the graph of an \(H\)-isometry \(U_j\). Indeed it is
isotropic by preservation of the form. Its dimension is
\(\dim(A_0+\gamma A_0)^\perp-\dim(A_0\cap\gamma A_0)=r-2\varrho=k+1\),
where \(A_0\) is the isotropic flag space and the intersection is the
kernel of the two middle-coordinate maps taken together. Positivity
makes each coordinate projection injective. The induced metric on the
graph is the \(H\)-metric on the first coordinate. Let
\(K=\ker(U_1-U_2)\), and choose rational complements to the shared graph
in the two relations, of dimension \(i\). Write \(A,B\) for bases of their
source coordinates and \(\mathfrak a,\mathfrak b\) for the determinant
ideals of lattices in these bases. For example the positive
discriminant of the first lattice is
\(\Delta_1=\mathrm N(\mathfrak a)\prod_v\det(A_v^*H_v A_v)\).
\Slink{New/Spanning/RemainingTerms/BorderedDeterminant}{L156-L170}{Metric and discriminant},
\Slink{New/Spanning/RemainingTerms/Gain}{L162-L204}{positive graph coordinates}.

The cross pairing in these bases is \(P=A^*H(I-U_1^{-1}U_2)B\).
The image of \(I-U_1^{-1}U_2\) is \(K^\perp\) and its kernel is \(K\).
Thus \(P\) is nonsingular. At each embedding the operator in parentheses
has norm at most two. Applying its \(i\)-th exterior power and
Cauchy--Schwarz gives
\[
 |\det P_v|\le 2^i
 \sqrt{\det(A_v^*H_vA_v)\det(B_v^*H_vB_v)}.
\]
Suppose the two complement lattices admit integral lifts after adding
vectors of the common graph. Such additions leave the cross pairing
unchanged. For integral lifts \(t,t'\) in the class basis, the difference
of the two signed pairings is \(t^*J(1-g_1g_2^{-1})t'\), where \(J\)
is the integral lattice Gram matrix and the two class matrices reduce
to the same \(s\). It lies in \(M\widehat{\mathcal O}_E\). This follows
by subtracting the two Gram products before projection to the middle:
all removed isotropic parts pair to zero with their respective lifts.
Consequently
\((\det P)\bar{\mathfrak a}\mathfrak b\subseteq M^i\mathcal O_E\).
Taking ideal norms and using the archimedean inequality gives
\[
 M^{2if}\le |\operatorname{Nm}_{E/\mathbb Q}\det P|\,
             \mathrm N(\mathfrak a)\,\mathrm N(\mathfrak b)
       \le 2^{2if}\Delta_1\Delta_2 .
\]
\Slink{New/Spanning/RemainingTerms/Cut}{L639-L689}{Integral lifts over one reduction},
\Slink{New/Spanning/RemainingTerms/Gain}{L212-L273}{determinant bound}.

The integral splitting below chooses these lifted lattices with
\(t_j d^{\rm com}_j\Delta_j\le G_j\) for each term. Here
\(t_j\) is its torsion index and \(d^{\rm com}_j\) is the
discriminant of its lattice on the common definite space.
Given this construction and the crossed-index bounds
\(d\le t_2d^{\rm com}_1,\ d\le t_1d^{\rm com}_2\),
multiplication immediately yields \([d(M/2)^{if}]^2\le G_1G_2\).
The crossed-index argument extends to lower cells as follows. In
the first term's lattice on the common definite space, choose a
linear section \(x\mapsto y_1\) of the integral level lifts locally,
by lifting a basis over each discrete valuation ring. The common relation
gives a lift \(y_2\) with the same two middle coordinates over the
fraction field. Hence \((g_2g_1^{-1}-1)y_1\in A_0+g_2 A_0\).
Congruence puts its quotient by \(M\) in the saturation of
\(A_\Lambda+g_2 A_\Lambda\). The zero-class calculation above produces
the integral second lift \(y'_2=y_1+Ma\), even when that lift is
nonunique. Thus the index divides \(t_2\), and interchange gives
the other index. This uses only the level-lift descriptions of the
two common parts.
\Slink{New/Spanning/RemainingTerms/Cut}{L452-L488}{Required splittings},
\Slink{New/Spanning/RemainingTerms/Cut}{L538-L565}{construction in the source},
\Slink{New/Spanning/RemainingTerms/Gain}{L702-L781}{general crossed indices}.

\paragraph{The discriminant of the rational relation.}
Fix one term \(\gamma\) in cell \(j\), in its given class lattice \(\Lambda\).
Put \(s=\min(j,\varrho)\), \(I=A_0\cap\gamma A_0\) and
\(H=(I^\perp\cap\Lambda)/(I\cap\Lambda)\).
The shared flags give \(\varrho-s\) independent vectors in \(I\),
one at each isotropic index beyond \(s\). The first \(s\) vectors
of each flag, together with its terminal vector, have nonsingular
cross-pairing matrix of determinant \(\delta_*\). In fact at the top
\(\delta_*=\delta_j\). Below the top, eliminate the first \(j\) entries
in the terminal column using the invertible leading block. The cell
relation identifies the resulting vector on the second side with
\(\zeta z_0+a\) on the first, \(a\in A_0\), \(\zeta\bar\zeta=1\).
Thus the final Schur entry is \(-N\zeta\), and
\[
   |\operatorname{Nm}\delta_*|=N^{2f}\mu,\qquad
   \mu=|\operatorname{Nm}\delta_j|/N^{2f(j-\varrho)_+}.
\]
The same nonsingularity bounds \(\dim I\) by \(\varrho-s\), since
every vector of \(I\) pairs to zero with the opposite frame.
\Slink{New/Spanning/RemainingTerms/BorderedDeterminant}{L674-L730}{Cell and terminal minor}.

Work at the finite places, taking conjugate places together. Even
above \(N\) the lattice basis has terminal block
\(\left(\begin{smallmatrix}0&-1\\-1&-N\end{smallmatrix}\right)\)
of determinant \(-1\), so the full form is unimodular. The quotient
\(H\) is self-dual. Indeed the primitive summand
\(I\cap\Lambda\) has integral dual vectors by self-duality of
\(\Lambda\). The Gram matrix of these two lists has blocks
\(\left(\begin{smallmatrix}0&1\\1&*\end{smallmatrix}\right)\), hence
their orthogonal complement identifies with \(H\).
Write \(J\) for its Gram matrix, \(F\) for the classes of the first
\(s\) isotropic vectors of each flag, and \(p=(z_0,\gamma z_0)\) for
the two terminal classes. Adjoin two independent vectors of Gram
\(NI_2\) and put
\[
 \widehat J=J\oplus NI_2,\qquad
 B=\begin{pmatrix}F&p\\0&I_2\end{pmatrix}.
\]
Ordering each flag with its own enlarged terminal vector gives the
Gram matrix of \(B\) zero diagonal blocks and cross determinant
\(\delta_*\). In particular \(F\) has rank \(2s\) and spans the
classes of \(A_0+\gamma A_0\), by dimension.

Let \(F_0\) generate its saturation, of index \(h\) over the lattice
generated by \(F\), and replace \(F\) by \(F_0\) in \(B\) to obtain \(B_0\).
Choose an integral basis \((Q,U)\) of \(H\) with
\(F_0^*J(Q,U)=(1,0)\), possible by primitivity and self-duality.
The columns \(U\) are the classes of integral lifts of the whole relation.
Their Gram matrix in its positive metric equals \(Y^*\widehat JY\), where
\[
 Y=\binom{U}{-p^*JU/N}.
\]
Indeed both signed middle Gram matrices equal \(U^*JU\), and correcting
their mean to the induced metric adds \(N^{-1}(p^*JU)^*(p^*JU)\).
The field-valued change of basis \(S=((Q,0),(0,I_2),Y)\) has
determinant \(\pm\det(Q,U)\), a unit even above \(N\), since its bottom
row block in \(Y\) does not affect that determinant. Put
\(K=S^*\widehat JS\). One has
\[
 B_0^*\widehat JS=(C,0),\qquad
 C=\begin{pmatrix}1&0\\p^*JQ&NI_2\end{pmatrix}.
\]
Thus \(\det(B_0^*\widehat JB_0)\) is \(N^4\) times the leading
principal minor of \(K^{-1}\) of order \(2s+2\). Jacobi's
complementary-minor identity makes this
\(N^4\det(Y^*\widehat JY)/\det K\), where \(\det K\) is \(N^2\)
times a unit. Passing back from \(F_0\) to \(F\) multiplies the
absolute ideal norm of the Gram determinant by \(h^2\).
Taking its square root gives the exact identity for the lattice
\(P^1\) of integral lifts in the relation,
\[
                      h\,d(P^1)=|\operatorname{Nm}\delta_*|/N^{2f}=\mu .
\]
\Slink{New/Spanning/RemainingTerms/LinkLattice}{L232-L315}{Bordered Jacobi identity},
\Slink{New/Spanning/Unfolding/BesselLevelStructure}{L363-L382}{unimodular lattice basis},
\Slink{New/Spanning/RemainingTerms/OrthogonalLifts}{L230-L254}{metric on lifts}.

Starting from the columns of \(F\), adjoin the remaining isotropic
columns on the first side, then those on the second, then saturate.
Pairing with the opposite full frame in the first two steps surjects
onto the corresponding quotients of row lattices of orders \(R,R'\).
In the last step quotienting by \(I\cap\Lambda\) preserves the
saturation quotient, since \(I\cap\Lambda\) already lies in the first
full flag lattice. Thus \(tRR'\mid h\), where \(t\) is the torsion
index. The \(A_0\)-coordinate of an integral lift modulo
\((I\cap\Lambda)+M(A_0\cap\Lambda)\) is independent of its choice.
The target has order \(M^{2sf}\), since \(I\cap\Lambda\) is primitive
of corank \(s\) there. On the kernel \(P^+\) one can subtract an
integral vector of \(I\) to obtain a level lift. Consequently
\[
                     t\,d(P^+)\le M^{2sf}\mu/(RR').
\]
\Slink{New/Spanning/RemainingTerms/OrthogonalLifts}{L415-L443}{Three indices},
\Slink{New/Spanning/RemainingTerms/LinkLattice}{L776-L840}{level-lattice estimate}.

\paragraph{Restriction to the common definite lattice.}
In the first relation \(V\), let \(D_0\) be its intersection with the
second relation, and \(U_0\) the simultaneous kernel of the two terminal
forms in \(D_0\). Use the orthogonal decomposition
\(V=U_0\perp (D_0\ominus U_0)\perp(V\ominus D_0)\) for the positive
induced metric. Put \(P_0=P^+\cap U_0\), let \(C\) be the orthogonal
projection of \(P^+\cap D_0\) on the second summand, and let \(P_t\)
be the projection of \(P^+\) on the third. Over each local ring an
integral basis can be adapted to the two primitive intersections.
Its matrix in this decomposition is block triangular, so
\[
                 d(P^+)=d(P_0)d(C)d(P_t).
\]
Elements of \(P_t\) have level lifts after adding elements of \(D_0\).
On \(U_0\) the definite part of the first coordinate is an isometry:
both terminal entries vanish and the two signed middle forms agree.
Its image of \(P_0\) lies in the term lattice by the level-lift
criterion and spans the common definite space. Thus the lattice
defining \(d^{\rm com}\), obtained by intersecting that space with the
term lattice, contains this image and \(d^{\rm com}\le d(P_0)\).
In particular the terminal bound \(d(C)G_*\ge\mu\), with
\(G_*=\max\{\prod_v|a_{\gamma,v}|,N^f\mu\}\), gives
\[
            t\,d^{\rm com}\,d(P_t)\le M^{2sf}G_* /(RR')=G_\gamma .
\]
Here \(R=R'=1\) on the top cell and \(a_\gamma=0\) below it,
which identifies the right side with the original level gauge.
\Slink{New/Spanning/RemainingTerms/Cut}{L116-L150}{Orthogonal slicing},
\Slink{New/Spanning/RemainingTerms/Cut}{L339-L375}{definite lattice},
\Slink{New/Spanning/RemainingTerms/Cut}{L543-L637}{link splitting}.

\paragraph{Index bound for the kernels of the two terminal forms.}
In the shared graph let \(C\) be the lattice obtained by projecting
orthogonally off the simultaneous kernel of the two terminal forms.
Write \(h\) for its rank. The forms are injective taken together on
its span. A lift of a vector of \(C\) differs from its projection by
a vector killed by both forms. In the class coordinates their
values on an integral lift \(t\) are the pairings with the last columns
of the two integral frames, so they are integral at every finite place.
In positive graph coordinates the two forms are represented, up to
sign and order, by \(z^+\) and \(U^{-1}z^+\). Indeed their values
before the interchange of terminal coordinates are \(-Nt_z\) and
\(-N(\gamma^{-1}t)_z\).
\Slink{New/Spanning/RemainingTerms/Cut}{L48-L69}{Transport of the terminal rows},
\Slink{New/Spanning/RemainingTerms/Cut}{L162-L196}{integrality on lifts}.

Let \(\delta_j\) be the leading frame minor in cell \(j\), and put
\[
 \mu=\frac{|\operatorname{Nm}_{E/\mathbb Q}\delta_j|}
                {N^{2f(j-\varrho)_+}},\qquad
 G_*=\max\{D,N^f\mu\},\qquad D=\prod_{v\mid\infty}|a_{\gamma,v}|.
\]
For \(j\le\varrho\) the terminal flag relation gives
\(a+\zeta z_0=\gamma(a'+z_0)\) with \(a,a'\in A_0\) and
\(\zeta\bar\zeta=1\). Pairing with \(t\perp A_0+\gamma A_0\) makes
the two rows proportional, so \(h\le1\).
If \(h=2\), then \(j=n=\varrho+1\). Write \(F\) for the frame,
\(Z=F^*J\gamma F\), and \(q=Z^{-1}e_n\). The vector \(t=\gamma Fq\)
has \(F^*Jt=e_n\), hence terminal coordinate \(-1/N\);
\(\gamma^{-1}t=Fq\) has zero definite part and terminal coordinate
\(q_n=\delta_{n-1}/\delta_n\). Interchanging the terminal coordinates
gives \(U(t_{X_0},q_n)=(0,-1/N)\). Thus the terminal coordinate of
\(U^{-1}z^+\) is \(u=-N\delta_{n-1}/\delta_n\). The Gram determinant
of the two rows is \(N^2(1-|u_v|^2)\) at \(v\), and its product over
the \(f\) complex places is \(D/\mu\), since
\(a_\gamma=\delta_n\bar\delta_n-N^2\delta_{n-1}\bar\delta_{n-1}\).
For one row the corresponding product is \(N^f\), and for no rows
it is \(1\). Each applicable product is at most \(G_*/\mu\).
\Slink{New/Spanning/Unfolding/Link}{L123-L136}{Terminal flag relation},
\Slink{New/Spanning/RemainingTerms/LinkVectors}{L257-L338}{terminal Gram determinant},
\Slink{New/Spanning/RemainingTerms/BorderedDeterminant}{L415-L421}{normalized minor}.

Choose \(h\) independent rows on \(C\), with representing columns \(V\).
For a rational basis \(B\) of its span and coefficient determinant ideal
\(\mathfrak a\) of \(C\), put \(P=V^*HB\). Then
\((\det P)\mathfrak a\subseteq\mathcal O_E\) is a nonzero integral
ideal. By exterior Cauchy--Schwarz at each complex place,
\[
 1\le \mathrm N(\mathfrak a)|\operatorname{Nm}_{E/\mathbb Q}\det P|
 \le d(C)\prod_{v\mid\infty}\det(V_v^*H_vV_v)
 \le d(C)\,G_*/\mu .
\]
This gives the required cut \(d(C)G_*\ge\mu\) when \(x=1\), including
the rank-zero case with empty determinants.
\Slink{New/Spanning/RemainingTerms/Cut}{L245-L315}{Terminal cut inequality}.

For each \(0\le h\le k\), apply the class average following
Lemma~\ref{lem:marked-lattice-all-coranks} to the lattice obtained by
the terminal cuts. Its total marked weight is at most
\(\#\mathcal C\,\tau^{h+1}/N^{kf}\). We next count the frames giving
one such lattice.

\paragraph{Counting the shared columns in every lower cell.}
Fix the left class \(c\), the reduction label \(t\), and an integral lattice
\(L\subset\Lambda_c\cap X_0\) of corank \(h\) and discriminant
\(d\le b^{n^3f}\). Only count near terms with \(L\subseteq L_\gamma^M\).
Write \(F=(e_0,\ldots,e_{\varrho-1},z_0)\), \(n=\varrho+1\),
and use zero-based indices. For a lower cell \(0\le j<n\), form \(Y\)
from the first \(j\) rows of the frame-product matrix \(Z\) followed
by rows \(j,\ldots,n-1\) of the identity. Its determinant \(\delta\)
is the nonzero leading minor defining the cell.

For each \(a\ge j\) the defining common vector has coefficients on
\(\gamma F\) supported through \(a\), with coefficient one at \(a\).
Backward elimination therefore gives a common vector \(\gamma Fx=Fw\)
with any prescribed tail \(x_{j:n}\). Take the tail of \(e_l\), \(l\ge j\).
Pairing with \(e_0,\ldots,e_{j-1}\) gives zero since these vectors
are orthogonal to \(F\). Hence \(Yx=e_l\). It follows that each column
\(W_l=\gamma F\operatorname{adj}(Y)e_l\), \(l\ge j\), lies in
\(\langle F\rangle\). Record its first \(\varrho\) coordinates, and
use zero columns for \(l<j\). The recorded entries are integral since
the class representatives fix the isotropic coordinates, the transported
frame is integral, and \(Y\) is integral. All level moves fixing \(F\)
pointwise preserve these entries.
\Slink{New/Spanning/Unfolding/Link}{L141-L176}{Triangular elimination},
\Slink{New/Spanning/RemainingTerms/BorderedDeterminant}{L510-L545}{shared columns},
\Slink{New/Spanning/RemainingTerms/FramesOverLattice}{L175-L219}{integrality and count}.

Here is the cost of the extra coordinates. At an infinite place, let
\(F_y\) denote the normalized frame at the witnessing point \(y\).
Its columns, and those of \(F_{\gamma^{-1}y}\), have norm at most
\(b^{37n}\). The cut at \(y\) gives a Bessel unipotent \(u\) with
\(\|uy\|\le b^{7n}\), by the definition of Bessel length as the infimum
of \(\|sy\|+1\) and removal of the compact factor of \(s\).
Its action \(T\) on the standard normalized frame is unitriangular.
Taking coordinates in \(u y F_yx\) shows that
\(\|Tx\|_\infty\le b^{7n}\|F_yx\|\), hence
\(|T_{ai}|\le b^{44n}\). The cofactor expansion and \(n\le b\) give
\[
 \|x\|_\infty
 \le b^{1+(2+44n)\varrho+7n}\|F_yx\|
 \le b^{46n^2}\|F_yx\|.
\]
Write \(v=\operatorname{adj}(Y)e_l\), \(Fw=\gamma Fv\). The corresponding
normalized coefficient lists are \((\sigma(w_i)/s_i)_i\) at \(y\) and
\((\sigma(v_i)/s_i)_i\) at \(\gamma^{-1}y\), with \(|s_a/s_i|\le b^{23\varrho}\)
from the basis scales. The resulting vectors coincide. Apply the last
display at \(y\) and the triangle inequality at \(\gamma^{-1}y\).
Since \(|\sigma(v_i)|\le b^{(2+134n)\varrho}\) by cofactors and
the bound on \(Z\), each recorded \(w_a\) satisfies
\[
 |\sigma(w_a)|\le
 b^{46n^2+1+23\varrho+37n+(2+134n)\varrho}\le b^{182n^2}.
\]
Distinct integral records are one-separated in the maximum embedding
norm by the product formula. Packing half-radius balls gives at most
\((1+2b^{182n^2})^{2fn\varrho}\le b^{366n^4f}\) records.
\Slink{New/Spanning/Bessel/Basic}{L125-L138}{Cut representative},
\Slink{New/Spanning/RemainingTerms/FrameCount}{L196-L244}{coordinate bound},
\Slink{New/Spanning/RemainingTerms/FrameCount}{L267-L322}{basis and cofactor bounds},
\Slink{New/Spanning/RemainingTerms/FrameCount}{L394-L443}{two-box estimate}.

\paragraph{Recovering the frame in a lower cell.}
Write \(P\) for the first \(\varrho\) rows of \(Z\).
The lift sorting over \(L\) contributes \(d^{2\varrho}\) as before.
Indeed its equation is \(D_\gamma^*p+MP^*w=0\), where \(D_\gamma\)
is the \(X_0\)-block and \(pa\) is an adelic basis of \(L\) with
\(p\) rational. Containment in \(L_\gamma^M\) gives finite adelic
solutions with \(wa\) integral. Rational row reduction and additive
approximation in the kernel give a rational \(w\) satisfying the
same open integrality condition. The Gram-row shear equalizes these
pairings within each lift label. Thus the \(n\) definite difference
columns lie in the rank-\(h\) lattice perpendicular to \(L\).
Sorting relative to a fixed origin modulo \(M\delta\) costs
\([M\delta]^{nh}\). For equal residues, let \(X\) be the definite
difference. Then \(XY^{-1}/M\) is integral in the class lattice
by the adjugate formula. Its columns of index \(\ge j\) vanish
since the \(W_l\) lie in \(\langle F\rangle\), which has zero
\(X_0\)-projection. Consequently \(X=M\eta P\), with \(\eta\)
the first \(\varrho\) columns of \(XY^{-1}/M\). The level shear
of parameter \(\eta\) makes the definite blocks agree.
\Slink{New/Spanning/RemainingTerms/FrameParts}{L365-L481}{Integral lifts and shears},
\Slink{New/Spanning/RemainingTerms/FrameParts}{L554-L619}{denominator clearing}.

The dual isotropic and \(z_0\) coordinates are already fixed by \(Z\).
Sort the remaining isotropic coordinates modulo
\(a'=M\delta\bar\delta\), at cost \([a']^{n\varrho}\). Write the
difference as \(a'U\). Preservation of the Hermitian form gives
\(U^*P=-P^*U\). The equal shared labels imply
\((U\operatorname{adj}Y)e_l=0\) for \(l\ge j\).
For \(\alpha\) the first \(\varrho\) columns of \(\operatorname{adj}Y\),
this implies \(U\alpha P=U\operatorname{adj}(Y)Y=\delta U\).
The integral matrix
\[
 K=\bar\delta\,U\alpha-\delta(U\alpha)^*-\alpha^*P^*U\alpha
\]
is skew-Hermitian, and \(KP=\delta\bar\delta\,U\). Indeed, in \(KP\)
the last two terms cancel by the two preceding identities. The central
level shear adds \(MKP\), so the frames agree. Fixed-label recovery
then identifies the right class and the chosen double-coset term.
This argument includes \(j=0\), for which \(Y=I\).
\Slink{New/Spanning/RemainingTerms/FrameCount}{L605-L735}{Skew extension and central shear},
\Slink{New/Spanning/RemainingTerms/FrameCount}{L116-L148}{marked-term recovery}.

The determinant estimate for the top cell applies to \(Y\), whose new
entries are zero or one. Hence \([M\delta],[a'],d^2\le b^{2n^3f}\).
Include the top-cell count already proved, at most \(b^{2f}\) cell
labels, and \(b^{270n^3f}\) matrices \(Z\). The logarithm to base \(b\)
of the total number of terms over \(c,t,L\) is at most
\[
 f\{2+270n^3+366n^4+2n^3(\varrho+nh+n\varrho)\}
 \le 2000n^6(h+1)f.
\]
For \(h\le n^3\), the square of this multiplicity bound is at most
\(\tau=b^{kf/4}\), since \(k\ge1000(2n)^9\). Multiply the preceding
class sum for the lattices by \(\tau\) and by \(|\bar R_0|\) for the
common reduction label. On this same datum the ordered-pair sum of
\(d^{-k}\) at corank \(h\) is at most \(n_p\tau^{h+2}\).
\Slink{New/Spanning/RemainingTerms/FramesOverLattice}{L482-L606}{Multiplicity over one lattice}.

\paragraph{The projected-volume determinant at one real place.}
Use the real-place normalization \(h(u,v)=u^*Jv\), \(J^2=1\) and
\(h(z,z)=-1\). Write \(F=(e_1,\ldots,e_\varrho,z)\),
\(A_0=\langle e_1,\ldots,e_\varrho\rangle\), \(F^\perp=A_0\oplus X_0\),
and \(Y=yV_-\). Projection onto \(Y\) along its positive orthogonal
complement is an isomorphism on each of \(\langle F\rangle\) and
\(\langle\gamma F\rangle\). Indeed both have dimension \(\dim Y\)
and are nonpositive. Let \(\nu\) be the ratio of the projected
complex volumes of \(\gamma F\) and \(F\), in the metric \(-h\) on \(Y\).
For a cell \(j\) put \(i=\min(j,\varrho)\), \(m=i+1\),
\(F_b=(e_1,\ldots,e_i,z)\), \(Z=F^*J\gamma F\) and \(B=F_b^*J\gamma F_b\).

In a lower cell \(i=j\), eliminate the skipped isotropic coefficients
of the terminal shared flag vector by subtracting the earlier shared
vectors in descending order. This gives \(w=\gamma F_b c=F x\), with
\(c_m=1\), \(|x_z|=1\). Thus \(Bc=-x_z e_m\). Replacing the last column
of \(B\) by \(Bc\) leaves its determinant unchanged, giving
\(|\det B|=|\delta_j(Z)|\) for the leading minor \(\delta_j(Z)\).
At the top \(B=Z\), so the same formula holds. The cell minor is
nonzero. The shared vectors at the skipped isotropic indices span
a space \(W\subseteq A_0\cap\gamma A_0\) of dimension \(\varrho-i\)
by their triangular leading coefficients.

The map \(u\mapsto F^*Ju\) on \(Y\) is invertible by the projection
just proved. There is therefore a unique matrix \(\omega_0\) in \(Y\)
having the same frame products as \(\gamma F_bB^{-1}\). Its subframe
products form the identity. Apply Gram--Schmidt for \(-h\) starting
at the last column. This gives \(\omega=\omega_0L\) with \(L\)
invertible lower triangular and \(\omega^*J\omega=-I_m\). Both
\(\omega,L\) may be fixed using only \(y,Z\). The columns of \(\omega\)
are orthogonal to \(W\), since \(W\subset\gamma A_0\) annihilates
\(\gamma F_b\) and \(W\subset\langle F\rangle\). In both projected
volumes replace the skipped columns by the same ordered basis of
shared flag vectors. The triangular column changes have determinant
of modulus one. The common projected columns cancel, and \(\omega\)
is an orthonormal basis of their orthogonal complement in \(Y\).
As \(F_b^*J\omega=L\), this gives
\[
       \nu=\frac{|\det(\omega^*J\gamma F_b)|}{|\det L|}.
\]
\Slink{New/Spanning/RemainingTerms/OneRealPlace}{L360-L426}{Projected-volume ratio},
\Slink{New/Spanning/RemainingTerms/OneRealPlace}{L473-L514}{triangular basis},
\Slink{New/Spanning/RemainingTerms/OneRealPlace}{L713-L800}{bordered minor}.

Set \(\omega'=\gamma F_bB^{-1}L\), \(K=\omega^*J\omega'\).
The differences \(\omega'-\omega\) annihilate \(F\), so their Gram is
\(v^*v\) for their \(X_0\)-components \(v\). Expanding and using
\(\omega'^*J\omega'\le0\) gives
\(-K-K^*\ge I_m+v^*v\). For \(H=(-K-K^*)/2>0\),
\(-K=H^{1/2}(I+\mathrm i S)H^{1/2}\) with \(S=S^*\);
each eigenvalue of \(I+\mathrm i S\) has modulus at least one.
Consequently \(|\det K|\ge\det H\ge 2^{-m}\det(I_m+v^*v)\).
The volume identity gives \(|\det K|=\nu|\det L|^2/|\det B|\).
Sylvester's determinant identity yields
\[
          |\det B|\det(I_k+vv^*)\le 2^m|\det L|^2\nu .
\]
\Slink{New/Spanning/RemainingTerms/OneRealPlace}{L630-L684}{Geometric determinant lower bound}.

If \(\|y^{-1}f_a\|\le\rho\) for all frame vectors, pairing with the
Euclidean unit vectors \(y^{-1}\omega_a\in V_-\) gives
\(|L_{aa}|\le\rho\), whence \(|\det L|\le\rho^m\). In the lower cell
the last column of \(L\) is \(L_{mm}e_m\), so
\(\omega'_m=-(L_{mm}/x_z)w\). It lies in \(\langle F\rangle\) and
is orthogonal to \(\omega'_m-\omega_m\). Its norm for \(h\) is
\(-|L_{mm}|^2\), giving \(|L_{mm}|^2=1+\|v_m\|^2\).
At the top \(\omega_m\perp A_0\). A Bessel unipotent \(u\) has
\(u^{-1}z-z\in A_0\), so pairing \(u^{-1}z\) with \(\omega_m\) gives
the same \(L_{mm}\). This pairing is bounded by
\(\|(uy)^{-1}z\|\le\|uy\|\), since \(J\) is a unitary involution.
The Bessel length is \(\inf_{s\in S}(1+\|sy\|)\). Its compact
factor acts unitarily, so length at most \(\theta\) gives some
\(u\) with \(\|uy\|\le\theta\). In both cases
\[
 \frac{|L_{mm}|^2}{\det(I_k+v_mv_m^*)}
 \le\theta^{2(j-i)} .
\]
\Slink{New/Spanning/RemainingTerms/OneRealPlace}{L544-L599}{Frame-box bound},
\Slink{New/Spanning/Bessel/Basic}{L127-L140}{Bessel length},
\Slink{New/Spanning/RemainingTerms/OneRealPlace}{L802-L914}{terminal-column bounds}.

\paragraph{The Schur weight in the prescribed coordinates.}
Put \(e=\min(j,\varrho)\), \(s=k+e\). In the local unit frame let
\(B\) be the \((e+1)\)-row subframe block and \(L\) the lower
triangular product matrix of the preceding calculation. An Eichler
translation with parameter \(X\in\mathbb C^{e\times k}\) adds \(X^*\)
times the first \(e\) rows of \(B\) to the definite part of the moved
frame. Multiplication by \(B^{-1}L\) thus adds \(X^*\) times the
first \(e\) rows of \(L\) to the difference matrix. Its terminal
column \(v_z\) stays fixed. With \(L_1\) the initial \(e\)-square
block, \(H_z=I+v_zv_z^*\), and \(c\) the adjoint of the other
initial difference columns, the local estimate gives the majorant
\[
 \left(\frac{2^{e+1}|\det L|^2}{|\det B|}\right)^s
 \det\!\left(H_z+(L_1^*X+c)^*(L_1^*X+c)\right)^{-s}
\]
for the inverse \(s\)-th power of the projected-volume ratio.
All volumes of complex coordinates here are ordinary Lebesgue volumes.
\Slink{New/Spanning/RemainingTerms/OneRealPlace}{L677-L705}{Affine frame change},
\Slink{New/Spanning/RemainingTerms/OneRealPlace}{L928-L1002}{local weight}.

For positive \(H\), the determinant lemma and the change of variable
\(u=wH^{1/2}\) give, for \(t>k\),
\[
 \int_{\mathbb C^{1\times k}}\det(H+u^*u)^{-t}\,du
 = \det(H)^{1-t}\,\frac{\pi^k\Gamma(t-k)}{\Gamma(t)} .
\]
The scalar integral follows by polar coordinates. Integrate the rows
of \(L_1^*X+c\) successively at exponents \(k+e,\ldots,k+1\).
Each scalar factor is at most \(\pi^k/k!\le1\) since \(k\ge7\).
The affine row change contributes \(|\det L_1|^{-2k}\); the remaining
determinant is \(\det(H_z)^{-k}\).
Using \(|\det L|=|\det L_1|\,|L_{zz}|\), \(|\det L|\le R^{e+1}\)
and \(|L_{zz}|^2/\det H_z\le\theta^{2(j-e)}\), the local integral is at most
\[
   (2R^2)^{(e+1)e}\big(2^{e+1}\theta^{2(j-e)}\big)^k
           |\det B|^{-(k+e)}.
\]
\Slink{Lib/General/Analysis/HolomorphicIntegrals}{L617-L687}{Affine matrix integral}.

The shift has rows scaled by \(M/\mathrm{basisScale}_v(e_a)\).
Put \(w_v=|M_v|^{\sum_{a<j}(\varrho-a)_+}\),
\(d_v'=|\delta_{j,v}|\). Its determinant has modulus
\((M\sqrt N)^e/w_v\), while \(|\det B|=w_v^2d_v'/N^j\).
For the latter identity the common terminal flag in a lower cell
adds a last diagonal factor of modulus one to the leading minor
after subtracting the earlier rows and columns; at the top it is the
whole minor. The inverse real Jacobian is
\(\big((M\sqrt N)^e/w_v\big)^{-2k}\). It cancels \(w_v\)
in the \(k\)-th power, leaving a factor
\(w_v^{-2e}\le1\). Now \(R=b^{37n},\ \theta=b^{6n+2}\).
For \(e\ge1\), \(2^{e+1}\theta^{2(j-e)}\le b^{13e}\):
below the top \(j=e\), and at the top \(e=n-1\ge10^5\).
Since \(\prod_v d_v'\ge1\) by integrality and
\((2R^2)^{e+1}N^j\le b^{135n^2}\), the combined \(e\)-th power
contributes at most \(b^{135n^3f}\le\tau\) by admissibility.
Thus the product of the integrals after the row scaling is at most
\begin{equation}\label{minor-kernel29}
        \tau\,(b^{13}/M^2)^{ekf}\,\mu^{-k/2},
 \qquad \sqrt\mu=\frac{\prod_v d_v'}{N^{(j-e)f}} .
\end{equation}
\Slink{New/Spanning/RemainingTerms/SchurOrbit}{L156-L182}{Unit subframe determinant},
\Slink{New/Spanning/RemainingTerms/SchurOrbit}{L638-L780}{row Jacobian and product}.

\paragraph{Summing over a single double coset.}
Fix \(c,s,c'\) and a representative \(\gamma\) of cell \(j>0\).
Denote its frame-fixing double coset by \(\mathcal O\), set
\(e=\min(j,\varrho)\), and let \(I_1,I_2\) be the same two row indices
used in the lattice discriminant. Write \(B_c\) for the original
class cutoff restricted to the box, \(W^\flat\) for the product of
the cut Bessel functions, and \(r_v(g,y)>0\) for the projected-volume
ratio. The directed Schur integral is
\[
 S_c(g)=\int B_c(y)\|W^\flat(y)\|^2 B_{c'}(g^{-1}y)
                       \prod_v r_v(g,y)^{-(k+e)}\,dy .
\]
On the support of the integrand, \(y\) and \(g^{-1}y\) both belong
to the prescribed box. The ratios for \((g,y)\) and \((g^{-1},g^{-1}y)\) are reciprocals.
Cauchy--Schwarz, first in \(y\), then over \(\mathcal O\), bounds
the square of the sum of absolute cut amplitude majorants by
\((\sum_{g\in\mathcal O} S_c(g))(\sum_{g\in\mathcal O} S_{c'}(g^{-1}))\).
\Slink{New/Spanning/RemainingTerms/SchurTest}{L37-L67}{Boxed weights},
\Slink{New/Spanning/RemainingTerms/SchurTest}{L106-L145}{reciprocal weights}.

Here is the multiplicity in the first sum. A right frame fixer leaves
\(\gamma F\) fixed. A left frame fixer at level \(M\) changes its middle
coordinates by integral combinations of \(M\) times the isotropic
rows of \(Z\), as is seen by multiplying its middle row block into
the dual isotropic coordinates of \(\gamma F\). The terminal coordinate
is fixed by \(Z\). In a local basis of the primitive definite lattice
there are \(k\) rows to record modulo the span of the first \(e\)
isotropic rows, so there are at most \(I_1^k\) residue lists.
Choose one base point in each nonempty list. Within one list the
difference of definite parts is \(M\,q\,\xi\), with \(\xi\) the
first \(e\) isotropic rows of the rational \(Z\). A rational right
inverse of \(\xi\) gives the unique rational \(q\); its columns
are integral in the class coordinates by the defining residue
condition. Thus the shifts range in the conjugate archimedean
embedding of \((\Lambda_c\cap X_0)^e\).
\Slink{New/Spanning/RemainingTerms/SchurOrbit}{L91-L135}{Integral difference},
\Slink{New/Spanning/RemainingTerms/SchurOrbit}{L354-L474}{recovery from the row classes}.

At a fixed \(q\), all remaining differences of frames lie in \(A\).
In the box they therefore occupy a translate of a real
subspace of dimension at most \(2f n\varrho\), one isotropic
vector for each frame column and place. The frame separation and
class-cutoff packing proved above give a total cutoff weight at most
\(b^{6n^2(2fn\varrho)}\le\tau\) on this fibre. This weights repeated
frames by their own class cutoff. A fundamental parallelepiped \(D_c\)
of the column lattice has volume at least one. Indeed its real Gram
entries are \(\tfrac12\mathrm{Tr}_{E/\mathbb Q}(a)\), with \(a\)
an integral Hermitian pairing. Since \(\mathbb Q(i)\subset E\),
this is the real part of \(\mathrm{Tr}_{E/\mathbb Q(i)}(a)\in\mathbb Z[i]\).
Hence its squared covolume is a positive integer.
\Slink{New/Spanning/RemainingTerms/SchurOrbit}{L479-L526}{Packing one fibre},
\Slink{New/Spanning/RemainingTerms/ColumnLattice}{L207-L259}{Column covolume}.

For every \(y\) in this box and every real \(u\) fixing the frame, take
\(u^{-1}(p_0)_\infty\) as reference, where \(p_0\) is the base point
in the residue list. It has the same frame products since \(uF=F\).
The shift by \(x\) replaces the conjugate embedding of \(q\) by
\(\bar\iota(q)+x\). The majorant may depend on \(u,y\), but its integral
bound \eqref{minor-kernel29} is uniform in both. Summing its translates
and integrating over \(D_c\) gives the full integral by tiling.
Division by \(\operatorname{vol}D_c\) contributes at most one.
This average is valid inside the original integral: disintegrate
along the real frame-fixing unipotent group. Its left arithmetic
subgroup permutes the double coset, and the remaining varying cutoff
on the orbit has translates summing to one. The quotient integral
is invariant under right shifts by unimodularity. The indicator of the box and the norm of \(W^\flat\) are constant on the orbit.
The integral of the original cutoff against \(\|W^\flat\|^2\) is
at most \(\nu d_B\), by the local quotient norms, where \(d_B\)
is the number of Bessel coordinates. With \eqref{minor-kernel29}
these facts give
\[
 \sum_{g\in\mathcal O} S_c(g)
 \le \nu d_B\,\tau^2 (b^{13}/M^2)^{ekf}
                   (I_1/\sqrt\mu)^k .
\]
Inverting the orbit exchanges \(c,c'\) and replaces \(I_1\) by \(I_2\)
with the same \(\mu\).
\Slink{New/Spanning/RemainingTerms/SchurOrbit}{L576-L630}{translated majorant},
\Slink{New/Spanning/RemainingTerms/SchurTest}{L246-L315}{quotient averaging},
\Slink{New/Spanning/RemainingTerms/SchurOrbit}{L806-L874}{One directed sum}.

\paragraph{Matching the level gauge.}
Put \(m=kf\) and \(D_j=C\) at the top, \(D_j=J_0/\tau^{16}\)
below. When \(D=\prod_v|a_{\gamma,v}|\le N^f\mu\),
\[
       G_\gamma=M^{2ef}N^f\mu/(I_1 I_2).
\]
After the two applications of Cauchy--Schwarz the bound for the
square of the orbit sum, divided by \(\nu^2\tau^4\), is
\[
    d_B^2 (b^{13}/M^2)^{2em}
                 (I_1I_2/\mu)^k
    \le \frac{D_j}{n_p\,G_\gamma^k}.
\]
To see the last inequality multiply by \(n_pG_\gamma^k\).
Use \(n_p N^{kf} d_B=J_0\), \(d_B\le\tau^8\), and
\(b^{13}/M\le b^{-4}\). The result is at most
\(J_0\tau^{8-32e}\le D_j\), since \(e\ge1\) and \(C\ge J_0\).
The measured orbit bound is thus \(\nu w_\gamma\) on this branch.
When \(D>N^f\mu\) the discriminant is nonzero, \(j=n\), and
\(I_1=I_2=1\). The open-cell bound already proved for the signed
kernel uses \(D\) there and gives the required \(\nu w_\gamma\)
after grouping the terms by the chosen representatives. Both
branches are stable under the rational unipotents on both sides:
their triangular frame actions preserve the leading minors and
the term discriminant. A nonzero cut contribution has a near
representative. Summing by cell and branch bounds the block norm
by \(\nu\sum_\gamma w_\gamma\) on its agreeing reduction.
On a disagreeing reduction translation by a character witness
annihilates the stable block. The orbit bound can now be applied to
the cross products in \((*)\) at precisely the gauge used to count
the pairs.
\Slink{New/Spanning/RemainingTerms/SchurOrbit}{L876-L921}{Schur product},
\Slink{New/Spanning/RemainingTerms/SchurOrbit}{L949-L999}{gauge conversion},
\Slink{New/Spanning/RemainingTerms/Size}{L654-L704}{two branches},
\Slink{New/Spanning/RemainingTerms/Size}{L730-L772}{stable block}.

\paragraph{Which rational terms survive on \(\Omega_i\).}
Write \(F=(f_1,\ldots,f_n)=(e_1,\ldots,e_\varrho,z_0)\)
with \(h(z_0,z_0)=-N\), \(A=\langle e_1,\ldots,e_\varrho\rangle\),
and \(R_{\rm rat}\) for the rational Bessel group. Its elements send each
\(f_j\) to itself modulo the earlier columns. Write \(\Gamma_*\) for
the terms with nonzero term discriminant together with the agreeing
zero-discriminant terms with \(\gamma A\ne A\). Here agreement means
\(\psi_U(u_f)=\psi_U(u'_f)\) for the finite character whenever \(u\gamma=\gamma u'\) with
\(u,u'\) rational Bessel unipotents. Every \(\gamma\in R_{\rm rat}\)
preserves \(A\) and fixes \(e_1\). The first column of its frame Gram
matrix and of its leading \(\varrho\)-minor is zero, so
\(a_\gamma=0\) and \(\gamma\notin\Gamma_*\).
The Bessel contribution in the second moment of Section~\ref{full:second}
is therefore disjoint from the sum over the remaining rational terms.
\Slink{New/Spanning/Unfolding/TermStructure}{L824-L843}{Remaining terms}.

Suppose \(\gamma\notin\Gamma_*\) agrees. Then \(\gamma A=A\).
In a relation \(Fx=\gamma Fy\) supported on the first \(j\) columns,
the coefficient pair \((x_j,y_j)\) can be carried unchanged to position
\(j+1\) when \(j<n\). Indeed take any \(E\)-linear form \(l\) killing
both prefixes. Set \(w=tFx=t\gamma Fy\), \(l=h(v,\cdot)\). The
rational isometry
\(Y\mapsto Y+l(Y)w-h(w,Y)(v+\tfrac12h(v,v)w)\)
belongs to both frame unipotents since \(w\) lies in each isotropic prefix
and \(v\) is orthogonal to both. On each frame column its correction
is just the covector value times the common isotropic vector. Thus the
two simple-root sums are \(t x_j l(f_{j+1})\) and
\(t y_j l(\gamma f_{j+1})\). Agreement for every \(t\in E\) forces
their coefficients to agree, since scaling absorbs \(-M\delta_E\)
and the finite additive character is nontrivial on \(E\).
Annihilator duality puts \(x_j f_{j+1}-y_j\gamma f_{j+1}\) in the
sum of the prefixes, giving the next relation. At the terminal position
equality of the norms gives \(x_j\bar x_j=y_j\bar y_j\).
\Slink{New/Spanning/Unfolding/BesselLevelStructure}{L401-L459}{Eichler transformation},
\Slink{New/Spanning/Unfolding/Climbing}{L730-L794}{rational character and terminal norm}.

Now expand \(\gamma e_1\) in \(A\). If its last nonzero coefficient
were at \(j>1\), the pair there would be \((x_j,0)\), contradicting
the norm equality. Hence \(\gamma e_1=\zeta e_1\),
\(\zeta\bar\zeta=1\). Carry \((\zeta,1)\) to each successive
position. By induction the two earlier spans coincide and
\(\gamma f_j\equiv\zeta f_j\) modulo that span. The frame criterion
gives \(\zeta^{-1}\gamma\in R_{\rm rat}\). Over an integral class block,
the basis and both class transports fix the first column line with its
generator. The eigenvalue \(\zeta\) is therefore integral, and
\(s\in\zeta\bar R_0\) since \(\zeta^{-1}=\bar\zeta\) is integral.
If \(s\in\Omega_i\), it fixes \(e_1\) at all \(f\) selected places
above \(p_i\), so \(\zeta\equiv1\) there. A nonzero
\(\mathrm{Nm}_{E/\mathbb Q}(\zeta-1)\) has absolute value at least
\(p_i^f\) and at most \(2^{2f}\), impossible since \(p_i>4\).
\Slink{New/Spanning/Unfolding/SquareExpansion}{L99-L151}{Flag criterion},
\Slink{New/Spanning/Unfolding/SquareExpansion}{L171-L233}{integral scalar},
\Slink{New/Spanning/Unfolding/SquareExpansion}{L608-L622}{level test}.

The remaining terms outside \(R_{\rm rat}\cup\Gamma_*\) disagree.
For each such orbit unfold its kernel through the closed unipotent
group \(L=U_\infty\cap\gamma U_\infty\gamma^{-1}\). Its discrete
stabilizer \(\Lambda\) lies in \(L\), and the integrand restricted to
\(\Lambda\backslash L\) transforms by the quotient of the two characters.
A rational witness gives a right translation with multiplier other than
one. Since \(L\) is unimodular, the integral vanishes. Absolute
convergence and unfolding in stages therefore identify the full and cut
amplitude sums outside \(R_{\rm rat}\), respectively, with those of \(\Gamma_*\)
on every fixed \((c,s,c')\) with \(s\in\Omega_i\).
\Slink{New/Spanning/Unfolding/Climbing}{L540-L632}{Orbit integrals},
\Slink{New/Spanning/Unfolding/SquareExpansion}{L518-L551}{block identity}.

\paragraph{Passing to the full return on the two level-prime sets.}
For either \(i\) the cut contribution from nonzero-discriminant equal
relations on \(\Omega_i\), divided by \(\nu^2\), is at most \(b^{-3kf}J_0\).
With \((*)\) and its orbital majorant the cut second moment on
\(\Gamma_*\) is consequently at most \((b^{-3kf}+b^{-kf})J_0\).
We verify the change of this cut square to the full return.
For any fixed \(c,s\), the cut-tail integral already proved bounds
the sum over \(c'\) of the norms of the differences of the full and cut
blocks by \(\nu b^{-k^3 f}/2\). Their squared norms therefore sum to
at most \(\nu^2 b^{-2k^3 f}/4\). This holds for every subset of
rational terms, by absolute majorization. In the finite group there are
\[
   |G|\le (p_0p_1)^{r^2f}=M^{r^2f}\le b^{23r^2f}
\]
reductions. Since \(r\le2k\), \(k\ge1000\), we have
\(23r^2 f+40\le 2k^3f\). Also \(\#\mathcal C\le
|\bar R_0|\#\mathcal C\,d_B=J_0\). Summing the row bound and dividing
by \(\nu^2\) gives a full-minus-cut second moment at most \(b^{-40}J_0\).
\Slink{New/Spanning/RemainingTerms/Size}{L153-L220}{Total cut error}.

On the prescribed \(\Omega_i\) the full block outside the Bessel
subgroup is the full block of \(\Gamma_*\), by the flag and character
calculation. The measured \(\ell^2\) triangle inequality now gives
\[
 \left(\sum_{s\in\Omega_i}\|P_s-r_\psi(s)\|_{\HS}^2\right)^{1/2}
 \le \left(b^{-20}+b^{-3kf/2}+b^{-kf/2}\right)\sqrt{J_0}
 \le b^{-6}\sqrt{J_0}.
\]
Here \(kf\ge40\) and \(b\ge1000\). This completes the passage from
the complementary-pair bounds to the full return bound
on each of the two sets. For the good projection it remains to
bound the contribution of the two rejected finite types.
\Slink{New/Spanning/Unfolding/SquareExpansion}{L551-L595}{Full and cut squares},
\Slink{New/Spanning/Unfolding/SquareExpansion}{L644-L693}{two prime sets}.

\paragraph{The dimension discarded at either level prime.}
Fix \(q=p_i\), \(r=\#\mathrm{RowIndex}\), \(f=\#\{w\text{ chosen above }p_i\}\),
and abbreviate the order of the residue character at the tower exponent
\(s\) by \(m_0=q_2(s)=(q_0d)^{s+6}\).
For \(G=\mathrm{GL}_r(\mathbb F_q)\), a squarefree monic label
\(c=\prod P\) of degree \(r\) with \(c(0)\ne0\) selects the Green
character with partition \((1)\) at each Frobenius orbit corresponding
to \(P\). The fixed faithful multiplicative character gives this
correspondence. Green's character parametrization and degree formula give
distinct irreducibles for distinct labels, with degrees
\[
 \chi_c(1)=\frac{\prod_{i=1}^r(q^i-1)}{\prod_{P\mid c}(q^{\deg P}-1)} .
\]
The identity coefficient of its central idempotent is
\(\chi_c(1)^2/|G|\), its share of the regular representation. Since
\(|G|=q^{r(r-1)/2}\prod_{i=1}^r(q^i-1)\) and the denominator in
the degree formula is at most \(q^r\), this share is at least
\(q^{-r}\prod_{i=1}^r(1-q^{-i})\ge q^{-r}(1-r/q)\).
\href{https://doi.org/10.1090/S0002-9947-1955-0072878-2}{Green, \emph{The characters of the finite general linear groups}, \S8, Theorem~14},
\Slink{Lib/LocalGL/Green/TauFunctions}{L716-L778}{label degrees},
\Slink{Lib/LocalGL/Green/LabelCharacters}{L277-L302}{irreducibility}.

Draw \(f\) independent uniform monic degree-\(r\) polynomials. A
polynomial is allowed if it is a label and avoids every \(m_0\)-th root
of unity in \(\mathbb F_q\). The probability of a forbidden root,
including zero, is at most \((1+m_0)/q\). For each \(1\le d'\le r/2\)
there are at most \(q^{d'}\) monic degree-\(d'\) choices for a repeated
factor and at most \(q^{r-2d'}\) multiples of its square. Thus the
probability of a repeated factor is at most \(r/q\).
There are exactly \(\varphi(q^r-1)/r\) primitive polynomials, since
each generator of \(\mathbb F_{q^r}^{\times}\) has a Frobenius orbit
of size \(r\). By Rosser and Schoenfeld's totient estimate
\(n/\varphi(n)\ll\log\log(3n)\) \cite[Theorem~15]{rosserschoenfeld},
the primitive fraction
\(u=\varphi(q^r-1)/(rq^r)\) satisfies
\(u\gg1/[r\log(r\log q)]\) at these levels.

A tuple is good when all entries are allowed and some entry is
primitive. Its probability of failure is at most
\(f(1+m_0+r)/q+e^{-fu}\). Each good tuple has regular-representation
share at least \((1-r/q)^f\) times its uniform probability, by the
tensor product formula. As \(1-(1-r/q)^f\le fr/q\), the identity
coefficient of \(x_i=1-\sum_{c\ {\rm good}}e_c\), the rejected
projector in the group algebra of the \(i\)-th prime factor, is at most
\[
                \frac{f(1+m_0+2r)}q+
                \exp\!\left(-\frac{c f}{r\log(r\log q)}\right)
\]
for an absolute \(c>0\).
\leanref{The selected tuples are the same in Lean. The totient estimate
improves the probability of missing all primitive labels.
\rangeref{New/Spanning/MainTerm/BadTypes}{L220-L272}{Tuple bound}}

On the same datum write \(x=\exp(\log X)\) for its first scale.
The size bounds give \(m_0\le b^{1/9}\), \(f\le b/1000\),
\(r=k+2\varrho+1\le 2b\), \(b^{10}\le q\le b^{11}\),
\(r\le3x^5\), \(f\ge x^{11}\), and \(x\ge(\log b)^{100}\).
The first term is at most \(6b^{-8}/1000\).
Since \(r\le3x^5\), \(\log q\le11\log b\le11x^{1/100}\)
and \(f\ge x^{11}\), we have
\(9r\log(r\log q)\log b=o(f)\).
The second term is at most \(b^{-9}\), so their sum is at most \(b^{-8}/2\)
for each of the two projectors.
\Slink{New/Reduction/Data/Magnitudes}{L76-L85}{Scales},
\Slink{New/Reduction/Data/Magnitudes}{L423-L428}{row rank},
\Slink{New/Reduction/Data/Magnitudes}{L487-L506}{degree and level prime},
\Slink{New/UpperBound/Objects/LiftChains}{L588-L604}{residue-character order},
\Slink{New/Spanning/SecondMoment/SpanningTheorem}{L216-L247}{the actual two projectors}.

\smallskip\noindent\emph{Other irreducible labels.}
Let \(u_0=q^{r/3}\) and choose a prime \(p_*\ne3\) dividing
\(u_0^2+u_0+1>3\), which is \(3\bmod9\). Then
\(\operatorname{ord}_{p_*}(q)=r\), since \(p_*\nmid u_0-1\).
For a generator \(g\) take \(\xi=g^e\) with \((e,3p_*)=1\) and
\(p^2\nmid e\) for every other \(p\mid m_0\). For every prime power \(\ell^a\),
\(\xi^{\ell^a}\) retains the full \(3\)- or \(p_*\)-part of \(q^r-1\)
and hence lies outside the maximal proper subfield \(\mathbb F_{q^{r/3}}\).
At \(p\mid m_0\), the order of the norm has valuation at least
\(v_p(q-1)-1>v_p(m_0)\), since \(m_0^2\mid q-1\) and \(v_p(m_0)\ge2\).
Multiplying by an \(m_0\)-th root in \(\mathbb F_q^\times\) preserves
both conclusions, since Frobenius fixes the multiplier and its norm has
order dividing \(m_0\). As \(p_*\ge7\), the Chinese remainder theorem
gives a fraction \(\ge(2/3)(6/7)\prod_{n\ge2}(1-n^{-2})=2/7\) of
the exponents, hence \(\ge2(1-q^{-r})/(7r)\ge1/(5r)\) of all monic
degree-\(r\) polynomials. With these labels the cuspidality test in
\eqref{target-dimension26-local-projector} uses irreducibility. The
two order properties above would replace the primitive-place hypothesis
of Theorem~\ref{liftlabels20-main-range} in the proof of
Theorem~\ref{matrix13-selected-types}.

\paragraph{The finite Bessel character mean.}
Extend the reduced unipotent character \(\psi\) by zero to the residue
group \(G\) and let \(\psi^\natural(s)=|G|^{-1}\sum_{g\in G}\psi(gsg^{-1})\).
We need \(\sum_s|\psi^\natural(s)|^2\le2\).
Use the local group at the chosen split places and their conjugates;
write \(K\) for its integral points, \(J=K(M)\) for the principal
congruence subgroup and \(V=\operatorname{vol}(K)\). Reduction
identifies \(K/J\) with \(G\): each matrix at a chosen place lifts
integrally and determines the inverse adjoint at its conjugate.
Let \(\chi_M\) be the extended local Bessel character. On \(K\) it
is the pullback of \(\psi\), since unipotent membership and the
simple-root character modulo \(M\) both factor through reduction.
Consequently
\[
 a(x):=\int_K\chi_M(yxy^{-1})\,dy=V\psi^\natural(\bar x)
 \qquad(x\in K).
\]
Each residue class has measure \(\operatorname{vol}(J)\).
The local mass \(\mathcal M_T(K)\) integrates \(|a|^2\) over the
entire local group. The finite shell estimate on
p.~\pageref{whole-mass30} is obtained from the local lattice and
character alone and is independent of the first-moment estimate. With
\(n=\varrho+1\) it gives
\begin{equation}\label{eq:finite-bessel-coset-count}
 V^2\operatorname{vol}(J)\sum_{s\in G}|\psi^\natural(s)|^2
  =\int_K |a(x)|^2\,dx
  \le\mathcal M_T(K)\le V\operatorname{vol}(J)(V+2^{-n}).
\end{equation}
The lower volume bound \eqref{eq:finite-bessel-pivot} gives
\(2^{-n}\le V\); cancellation proves the claim.

\smallskip\noindent\emph{Comparison with Lean.}
The formal proof allows any family of distinct residue classes.
Taking every class turns its coset sum into the single integral over \(K\).
\leanref{\src{New/Spanning/Unfolding/Moments}{840}{integral_extendedBesselChar_conj_eq},
\src{New/Spanning/Unfolding/Moments}{900}{sum_sq_norm_integral_extendedBesselChar_conjugate_le},
\src{New/Spanning/Unfolding/Moments}{991}{sum_norm_reducedCharMean_sq_le}}

\paragraph{Trace on the rejected finite type.}
Write \(v=\dim X\). For \(s\) supported on one prime factor,
\(\operatorname{tr}r_\psi(s)=v\psi(s)\). In a diagonal class block,
the definite unitary part \(\delta\) of a rational Bessel return is
integral up to conjugacy and reduces to the identity at the other
prime \(p\). Thus \(\operatorname{tr}(\delta-1)\) is divisible by the
product of its \(f\) chosen places. Its absolute norm is at most
\((2k)^{2f}<p^f\), so \(\operatorname{tr}(\delta-1)=0\). Unitarity at infinity gives
\(\delta=1\). A unipotent return translates the identity block by
\(\psi(s)\), and away from its reduced group there is no diagonal
return. Embed the single prime factor by \(\iota_i(s)\), the identity
at the other prime. For its central rejected idempotent \(x\) the trace
sum is unchanged on replacing \(\psi(\iota_i(s))\) by
\(\psi^\natural(\iota_i(s))\). The squared sum on this slice is bounded
by the full sum over \(G\). Cauchy--Schwarz gives
\[
 |\operatorname{tr}r_\psi(x)|
 \le v\sqrt{2\sum_s|x(s)|^2}
 =v\sqrt{2x(1)}\le b^{-4}v .
\]
The middle equality uses \(x=x^*=x^2\) at the identity in the group
algebra. For the error \(A(s)=P_s-r_\psi(s)\), cut it to the set
\(\bar R_0G_i\) from the return estimate. Right convolution by \(x\)
is an orthogonal projection on square-summable operator-valued
functions. On each \(h\in\bar R_0\) the resulting value has the same
Hilbert--Schmidt norm as \(A_x=\sum_s x(s)A(s)\), by left equivariance
and unitarity on \(\bar R_0\). The return estimate therefore gives
\(|\bar R_0|\|A_x\|_{\HS}^2\le b^{-12}|\bar R_0|v\). Consequently
\(\|xL\|_{\HS}^2\le (b^{-4}+b^{-6})v\) by taking the trace of
\(L^*xL=r_\psi(x)+A_x\).
\Slink{New/Spanning/Unfolding/Moments}{L607-L663}{Convolution on the cut},
\Slink{New/Spanning/Unfolding/Moments}{L747-L784}{diagonal trace},
\Slink{New/Spanning/Unfolding/Moments}{L1024-L1084}{central trace},
\Slink{New/Spanning/Unfolding/Moments}{L1113-L1165}{rejected energy}.

Let \(x_0,x_1\) be these commuting rejected projectors. Then
\(e=(1-x_0)(1-x_1)\) and \(1-e\le x_0+x_1\). For every source
subspace \(U\), write \(\pi=\operatorname{pr}_U\). The identity
\(\|L\pi\|_{\HS}^2=\dim U+\tr((L^*L-I)\pi)\) and
\(\|\pi\|_{\HS}=\sqrt{\dim U}\le\sqrt v\) give
\(\|L\pi\|_{\HS}^2\ge\dim U-b^{-6}v\) by the full return estimate.
Orthogonality and \(\|(1-e)L\pi\|_{\HS}\le\|(1-e)L\|_{\HS}\) now give
\[
 {\quad\|eL\pi\|_{\HS}^2
     \ge \dim U-(2b^{-4}+3b^{-6})v
     \ge \dim U-5b^{-4}v .\quad}
\]
Every term is measured on the same admissible datum.

\section{The second moment at finite and infinite places}\label{full:second}
Pairs of returns may have the same reduction without being equal. We integrate first on a fixed reduction class and then sum over classes. Keeping the two returns in the same lattice fixes the power of the level in the resulting bound.

\paragraph{The local integral for a prescribed vector.}
For \(j\) chosen places over \(p_0\), fix a nonzero frame vector
at each selected place or its conjugate, as prescribed. Let \(\Omega\)
consist of the open reductions in the common stabilizer. The required
nonzero-discriminant estimate is
\[
        \mathcal E(\Omega)\le(1+b^{-4})b^{-6kj}\nu^2 C .
\]
Here \(\mathcal E\) is the sum, over rational relations, of the
squared norms of the corresponding truncated sums. Consider first
the local integral at one place where a vector is prescribed.
\Slink{New/Spanning/MainTerm/EnergyEstimate}{L619-L641}{Fixed-vector link energy}.

Take one selected conjugate pair of places, with integral group \(K\),
level kernel \(K_M\), and \(Z\) the preimage of the vector stabilizer.
Use the filling measure \(\mathrm{vol}\), \(V=\mathrm{vol}(K)\),
\(z=\mathrm{vol}(Z)\), \(v_M=\mathrm{vol}(K_M)\), and put
\[
  \mathcal M(Z)=\int_{G_{\rm loc}}
     \left|\int_Z\chi_M(yxy^{-1})\,dy\right|^2dx .
\]
Here \(\chi_M\) extends the local Bessel character from the unipotent
group to its product with \(K_M\), by right \(K_M\)-invariance and by
zero off this product. Since \(K_M\) is normal in \(K\) and
\(\chi_M\) equals one on \(K_M\), the inner integral equals \(z\)
there. For the complementary integral we shall prove
\begin{equation}\label{shell-gap29}
 \int_{G_{\rm loc}\setminus K_M}
   \left|\int_Z\chi_M(yxy^{-1})\,dy\right|^2 dx
       \le z v_M B^{-(t+1+n)},\qquad B=b^9 .
\end{equation}
The left side includes the integral positions \(K\setminus K_M\).
We estimate it by summing over the two denominator orders at the split pair.
\Slink{New/Spanning/Frames/FiniteShells}{L660-L721}{Shell bound and normalization}.

Take \(t=k-10^{10}n^4\). Admissibility gives
\(t+1+n+2\cdot10^9n^4\le k,\ 6k\le9t,\ t+1<r\).
Since \(\mathrm{GL}_r(\mathbf F_{p_0})\) acts transitively on nonzero
vectors, also for the inverse adjoint action, \(V/z=p_0^r-1\ge B^{t+1}\).
The isotropic flag gives \(n\) successive coordinate charts. In each
chart, restricting the scalar to \(R^\times\) and the remaining
parameters to their integral boxes gives integral factors.
The integral Heisenberg coordinates have volume one, each scalar has
mass \((1-p_0^{-1})^2\), and the terminal stabilizer has integral
mass one. The chart Jacobian at a unit has modulus one. Counting
this part of the convolution gives \(V\ge(1-p_0^{-1})^{2n}\ge2^{-n}\ge B^{-n}\).
\Slink{New/Spanning/Frames/StandardLevel}{L956-L986}{Integral part of the floor charts}.
We deduce the one-place estimate
\[
                 \frac{\mathcal M(Z)}z\le b^{-6k}\frac{\mathcal M(K)}V .
\]
\begin{proof}
The contribution of \(K_M\) to \(\mathcal M(Z)\) is exactly \(z^2v_M\).
On its complement apply \eqref{shell-gap29}. Using
\(z\le VB^{-(t+1)}\) and \(B^{-n}\le V\), we obtain
\[
 \frac{\mathcal M(Z)}z
 \le v_M\bigl(z+B^{-(t+1+n)}\bigr)
 \le 2Vv_M B^{-(t+1)}\le Vv_M B^{-t}.
\]
The last inequality uses \(B\ge2\). For the full integral group, the
same computation on \(K_M\) gives \(\mathcal M(K)\ge V^2v_M\).
Since \(B=b^9\) and \(9t\ge6k\), the asserted inequality follows.
\proofcode{}{\src{New/Spanning/Frames/FiniteShells}{693}{massIntegral_le_main_add_error},
\src{New/Spanning/Frames/FixedLines}{266}{index_comap_vectorFixer},
\src{New/Spanning/Frames/FixedLines}{309}{IsFillingData.massIntegral_mul_le_of_relIndex_eq}}
\end{proof}

Conjugate pairs of marked places are disjoint. Taking the product
of these local comparisons gives the factor \(b^{-6kj}\), with
the full integral group at the other places. Applying this factor to
\(\mathcal E(\Omega)\) also uses the source's comparison with the
top orbital densities, the full-group mass normalization, and its sieve for the other frequencies.
\Slink{New/Spanning/Frames/FixedLines}{L285-L374}{One-place reduction},
\Slink{New/Spanning/Frames/FixedLines}{L817-L874}{product of local groups},
\Slink{New/Spanning/MainTerm/FiniteSieveSystem}{L265-L327}{finite sieve system},
\Slink{New/Spanning/MainTerm/EnergyEstimate}{L582-L615}{upper-moment comparison}.

\paragraph{Exact denominator ideals at one conjugate pair.}\label{shell-sum30}
We prove \eqref{shell-gap29}. At these two places
the integer ring \(R\) is a product of two discrete valuation rings
of residue size \(p_0\). Write \(g\) for the level element and use
\(|c|\) for the additive Haar modulus of multiplication by \(c\) on
this product, with \(\operatorname{vol}(R)=1\).
For \(x\) put \(D_x=(x-1)/g\). The ideal clearing all entries
of \(D_x\) is \(J=cR\) of index \(I=|c|^{-1}=p_0^{a+b}\), where
\(a,b\ge0\) are the maximum denominator orders in the two components.
Here \(I=1\) if and only if \(x-1\in gM_r(R)\), the defining congruence
of \(K_M\) in \(G_{\rm loc}\). Indeed such an \(x\) is integral, and
its inverse is integral by the unitary identity for the unimodular form.
Consequently the sets \(H_J=\{x:J(x)=J\}\) with \(a+b>0\) partition
\(G_{\rm loc}\setminus K_M\), including every integral \(x\) whose
reduction is different from the identity.

Here are the local inputs to this summation. For an active \(y\), meaning
\(\langle W_Z(y),W_Z(yx)\rangle\ne0\), let \(\mathfrak d_l(y,x)\)
be the set of pairings with \(e_l\) of stable vectors on stage \(l\)
(the \(l\)-th step of the isotropic flag);
its inverse volume is the depth. Use the unit-scale gauge \(\Gamma\).
The stable-coordinate and matrix calculations below give, at each
\(l<\varrho\), an integral
\(d_l\in\mathfrak d_l(y,x)\), nonzero in both components, with
\(|d_l|=\operatorname{vol}(\mathfrak d_l(y,x))\), such that
\[
       C_yD_x\text{ is integral},\qquad
       C_y=\prod_{l<\varrho}d_l\bar d_l .
\]
In particular the uniform denominator \(C_y^{99n}\) also works.
If \(I>1\), some \(d_l\) is a
nonunit of \(R\). Writing \(u=\min_l\operatorname{vol}(\mathfrak d_l)\)
therefore gives \(u\le p_0^{-1}\le B^{-1}\). Also \(C_y\in J\),
so \(u^{2\varrho}\le |C_y|\le I^{-1}\). At each active \(y\)
there is consequently a stage of depth at least
\(\max(B,I^{1/(2\varrho)})\).
\Slink{New/Spanning/Frames/Levels}{L203-L225}{Stable products and depth},
\Slink{New/Spanning/Frames/FiniteDepth}{L168-L220}{integral readings},
\Slink{New/Spanning/Frames/Depth}{L879-L912}{matrix denominator estimate}.

Let \(\mathcal W(x)\) denote the square root of the weighted product
of squared correlations for \(W_Z\) at the initial stage of the
flag. The tuples of preceding Weyl parameters are empty, so both
weights are one and the two correlations coincide. Write \(s\)
for the volume exponent of the free coordinates and \(U\) for the
unipotent mass. We use two moment estimates. If each active
\(y\) has a stage of depth at least \(d\), the signed integrand in
\eqref{shell-gap29} is at most \(U^2 d^{-s}\mathcal W(x)\).
Away from the contributing positions the majorant vanishes. On the
contributing positions of \(H_J\) the one-frame bound gives
\[
  U^2\int_{H_J\cap\mathrm{positions}}\mathcal W(x)\,dx
   \le z v_M\,2^{1500000n^3+25000n^2+1}I^{50000n^2}.
\]
Indeed \(c\bar c\) clears \(D_x\), so the auxiliary frame gauge
has loss \(2I^2\); the unit gauge has loss two.
Their respective powers in the one-frame bound are \(25000n^2\)
and \(1500000n^3+1\). The shell normalization times \(U^2\) is at
most \(zv_M\). These are statements in the filling Haar measure.
\Slink{New/Spanning/Frames/Densities}{L125-L142}{Weighted square product},
\Slink{New/Spanning/Frames/Gains}{L425-L460}{floor-zero depth gain},
\Slink{New/Spanning/Frames/OneFrame}{L699-L730}{one-frame integral},
\Slink{New/Spanning/Frames/FiniteShells}{L298-L318}{shell normalization},
\Slink{New/Spanning/Frames/FiniteShells}{L693-L721}{signed integrand}.

Put \(h=t+1+n\), \(h'=h+10^9n^4\). The prescribed dimension bound gives
\(s-h'\ge9\cdot10^7n^4\), since \(h'+10^8n^4\le k\).
For \(I>1\) the depth gain just obtained is at most
\[
 B^{-h'}I^{-(s-h')/(2\varrho)}
       \le B^{-h'}I^{-50000n^2-2}.
\]
Including the integral for one frame, the sum over all denominator
ideals in the complement is at most
\(\sum_{a,b\ge0,\ a+b>0}p_0^{-2(a+b)}=(1-p_0^{-2})^{-2}-1<2\). Finally
\(2^{1500000n^3+25000n^2+2}\le B^{10^9n^4}\), which proves
\eqref{shell-gap29} from the displayed local inputs.
The following paragraphs verify the geometric and measure estimates
at the selected split pair.
\Slink{New/Spanning/Frames/FiniteShells}{L270-L291}{Free dimension margin}.

\paragraph{The same congruence coset and the stable-coordinate ideals.}
Work at the selected split pair. Set \(A=F\times F\),
\(R=\mathcal O_F\times\mathcal O_F\), and let \(\mathcal U\) be the
local unipotent group. The local level \(g\) is integral and invertible
in \(A\). The finite Bessel vector has one coordinate for each right
coset \(K_M c\) in \(Z\):
\[
      W_Z(y)_c=\chi_M(yc^{-1}),\qquad
      \operatorname{supp}\chi_M=\mathcal U K_M .
\]
If \(\langle W_Z(y),W_Z(yx)\rangle\ne0\), at least one coordinate is
nonzero at both arguments. Choose its representative \(c\in Z\).
There are \(u,v\in\mathcal U\) with \(P=uy\in K_Mc\) and
\(P'=v yx\in K_Mc\). Both matrices and their inverses are integral.
Moreover \(P^{-1}P'\in K_M\), since \(c\in K\) normalizes \(K_M\).
In particular
\[
     (P'-P)/g=P\,((P^{-1}P'-1)/g)\ \in M_r(R).
\]
The choice of \(P,P'\) works simultaneously for the entire flag.
\Slink{New/Spanning/Frames/BesselVector}{L207-L264}{Coset coordinates and common support},
\Slink{New/Spanning/Frames/FiniteDepth}{L184-L217}{common integral representatives}.

Put \(E_l=\langle e_0,\dots,e_{l-1}\rangle_A\). To obtain a stable
reading at index \(l\), take \(w\in E_l^\perp\) and \(w'=w+a\)
with \(a\in E_l\). Require that \(y^{-1}w\) and \((yx)^{-1}w'\)
are integral and congruent modulo \(g\). The possible coordinates
\(w(e_l^*)\) form the set \(\mathfrak d_l\) used in the depth estimate.
Here \(w(e_l^*)\) denotes the coefficient on the dual basis vector.
These conditions are linear. Indeed, on the subspace
\(S=E_l^\perp\times E_l\), take the inverse image of \(R^{2r}\)
under the map
\[
 (w,a)\longmapsto
 \left(y^{-1}w,\ \frac{y^{-1}w-(yx)^{-1}(w+a)}{g}\right).
\]
This map on the ambient \(A^{2r}\) is invertible by solving the two
displayed equations in order. Its inverse image intersected with \(S\)
is a full \(R\)-lattice in \(S\), since componentwise it lies between
two powers of the uniformizer times the coordinate lattice of \(S\).
Projection onto \(w(e_l^*)\) is surjective on \(S\),
since \(e_l^*\in E_l^\perp\). On the lattice its image is therefore a
product of two nonzero fractional ideals of \(\mathcal O_F\).

At an active pair this image lies in \(R\). In fact \(P y^{-1}w=uw\)
is integral. A block upper unitriangular \(u\) preserves the coefficient
at \(e_l^*\) on \(E_l^\perp\): the only other dual coefficients its
row can read are the \(e_b^*\) coefficients with \(b<l\), which vanish.
Consequently \(\mathfrak d_l=d_l R\) for a generator \(d_l\in R\)
nonzero in both components. The Haar normalization \(\operatorname{vol}(R)=1\)
gives the exact equality \(\operatorname{vol}(\mathfrak d_l)=|d_l|\).
\Slink{New/Spanning/Frames/Levels}{L196-L223}{Stable coordinates},
\Slink{New/Spanning/Frames/FiniteDepth}{L79-L181}{principal ideals and depth}.

\paragraph{Clearing the matrix one isotropic line at a time.}\label{matrix-descent31}
In the integer coordinates at the selected pair let \(A\) be the
product of the two local fields, \(R\) its integer ring, \(L=R^r\),
and \(h(v,w)=v^*Jw\) the unimodular integral form. Write
\(g=\bar g\in R\cap A^\times\) for the level element, \(y_1=y\),
\(y_2=yx\), \(P_i=y_i^{-1}\) and
\(E(w,w')=(P_1w-P_2w')/g\).
Take lifts \(U_1=u y_1,\ U_2=v y_2\in K\) of the active
pair, with \(u,v\) Bessel unipotents and \((U_2-U_1)/g\) integral.
Let \(A_a=\langle e_0,\ldots,e_{a-1}\rangle_A\). A chosen reading
\(d_a\in R\cap A^\times\) has stable lifts with pairing \(d_a\)
against \(e_a\). Divide them by \(d_a\) to get \(\zeta,\zeta'\)
in \(A_a^\perp\), congruent modulo \(A_a\), with
\[
 h(e_a,\zeta)=1,\qquad P_1\zeta,\ E(\zeta,\zeta'),\
 P_2\zeta'\ \in d_a^{-1}L .
\]
Indeed the first stable lift reads integrally and the difference
of the two readings lies in \(gL\) before division.
\Slink{New/Spanning/Frames/Depth}{L779-L819}{Stable dual and upper quotient},
\Slink{New/Spanning/Frames/FiniteDepth}{L185-L219}{Integral boxed lifts}.

Put \(T_a=\prod_{a\le l<\varrho}d_l\bar d_l\).
We show that for every fractional ideal \(\mathfrak b\) and every
\(w\in A_a^\perp\) with \(P_1w\in\mathfrak b L\), there is a
\(w'\equiv w\bmod A_a\) with
\(E(w,w')\in T_a^{-1}\mathfrak b L\).
At \(a=\varrho\) take \(w'=v^{-1}uw\); a Bessel unipotent acts
trivially on \(A_\varrho^\perp/A_\varrho\). Then
\(E(w,w')=U_2^{-1}(U_2-U_1)P_1w/g\) belongs to \(\mathfrak b L\).

For the step from \(a+1\) to \(a\), write \(d=d_a\), \(T=T_{a+1}\),
\(f=u^{-1}e_a,\ f'=v^{-1}e_a\). Both lift \(e_a\bmod A_a\);
\(P_1 f=U_1^{-1}e_a\) and \(P_2 f'=U_2^{-1}e_a\) are integral.
Thus \(\lambda=h(e_a,w)=h(P_1f,P_1w)\in\mathfrak b\).
The vector \(w_0=w-\lambda\zeta\) lies in \(A_{a+1}^\perp\) with
\(P_1w_0\in d^{-1}\mathfrak b L\). The induction hypothesis gives
\(w'_0\equiv w_0\bmod A_{a+1}\) and
\(E(w_0,w'_0)\in T^{-1}d^{-1}\mathfrak b L\).
Let \(\mu\) be the \(e_a\)-coefficient of \(w'_0-w_0\).
Only this coefficient survives in
\(\mu=h(\zeta',w'_0)-h(\zeta,w_0)\). Hence
\[
 \frac{\mu}{g}
 =-h(E(\zeta,\zeta'),P_1w_0)-h(P_2\zeta',E(w_0,w'_0))
 \ \in (T d\bar d)^{-1}\mathfrak b .
\]
Here conjugate linearity in the first argument supplies \(\bar d^{-1}\).
The corrected lift \(w'=\lambda\zeta'+w'_0-\mu f'\) is congruent to
\(w\bmod A_a\). Its discrepancy is
\(\lambda E(\zeta,\zeta')+E(w_0,w'_0)+(\mu/g)P_2f'\);
each term lies in \(T_a^{-1}\mathfrak b L\). This proves the step.
\Slink{New/Spanning/Frames/Lengths}{L327-L366}{Coefficient of the removed line},
\Slink{New/Spanning/Frames/TwoGauges}{L99-L179}{Descent over the flag}.

At \(a=0\) take \(\mathfrak b=R\) and \(w=y_1e_j\) for each standard
basis vector. Then \(w'=w\), so \(T_0(1-x^{-1})/g\) is integral.
Taking its \(J\)-adjoint gives \(T_0(1-x)/g\) integral as well, since
\(\bar T_0=T_0\) and \(J,J^{-1}\) are integral. Thus \(C_y=T_0\)
already clears \(D_x\), which implies the stated \(C_y^{99n}\) bound.
The sharper exponent follows by working with fractional ideals in
the finite lattice. In the uniform estimate of the formal proof, the
exponents are \(9\) for the top quotient, \(32\) per line and \(4\)
for the final adjoint. Their sum is \(13+32\varrho\le99n\). With these lifts and the
specified coordinates this completes the matrix estimate.
\Slink{New/Spanning/Frames/TwoGauges}{L182-L206}{Columns and adjoint},
\Slink{New/Spanning/Frames/Depth}{L821-L845}{Uniform exponent}.

\paragraph{The Haar factor in the squared pairing.}
Write \(\eta\) for Haar measure on \(\mathcal U\), normalized by
\(\eta(\mathcal U\cap K)=1\), and
\(U=\eta(\mathcal U\cap K_M)\). These are precisely the datum's
measures: in the triangular coordinates of the successive Heisenberg
groups the integral subgroups have volume one; at level \(g\) their
product is \(U=\prod_{l<\varrho}\mathrm{floorModulus}(l)\).
Write \(\theta\) for the induced quotient measure on
\(\mathcal U\backslash G_{\rm loc}\), using the original Haar measure on
\(G_{\rm loc}\). The following two calculations fix the normalization
independently of the estimates for the individual flag steps.
\Slink{New/Spanning/Frames/StandardLevel}{L827-L889}{Congruence volumes in the prescribed measures}.

For any \(y,x\), integrate \({\bf1}_Z(uy)\chi_M(uyxy^{-1}u^{-1})\)
in \(u\in\mathcal U\). On \(uy\in K_M c\) its value is
\(\overline{\chi_M(yc^{-1})}\chi_M(yx c^{-1})\). Indeed
\(\chi_M(uyc^{-1})=1\) there, left translation by \(u\) multiplies
\(\chi_M\) by the unipotent character, and the final
\((uyc^{-1})^{-1}\) can be removed by right \(K_M\)-invariance.
The fibre \(uy\in K_M c\) has measure \(U\) if nonempty and is
nonempty precisely when \(\chi_M(yc^{-1})\ne0\). Summing in \(c\)
and integrating in the quotient gives the signed identity
\[
 \int_Z\chi_M(z'x{z'}^{-1})\,dz'
   =U\int_{\mathcal U\backslash G_{\rm loc}}
           \langle W_Z(y),W_Z(yx)\rangle\,d\theta(y)
\]
with the inner product linear in the second entry.
\Slink{New/Spanning/Frames/BesselVector}{L415-L443}{Unfolding a correlation},
\Slink{New/Spanning/Frames/BesselVector}{L659-L687}{quotient integral}.

There is also an exact calculation of the two-variable norm.
Let \(H\) be the image of \(\mathcal U\cap Z\) in \(Z/K_M\) and put
\(h=|H|=\eta(\mathcal U\cap Z)/U\). The support of \(W_Z\) in
the quotient is the disjoint union of the images of \(K_M c\), one
for each left \(H\)-orbit in \(Z/K_M\). Each image has measure
\(v_M/U\) by disintegrating \({\bf1}_{K_M c}\) along \(\mathcal U\).
At \(c\in Z\) precisely the \(h\) coordinates belonging to its orbit
are nonzero and have modulus one. On its whole orbit in the quotient
the vector agrees with \(W_Z(c)\) up to a unit phase: right \(K_M\)
fixes every coordinate and left \(\mathcal U\) scales all coordinates
by the same character. Different orbits have disjoint coordinate supports.
There are \(z/(h v_M)\) orbits. Hence
\[
 \begin{aligned}
 \iint|\langle W_Z(y),W_Z(y')\rangle|^2\,d\theta(y)d\theta(y')
 &=\frac{z}{h v_M}\left(\frac{v_M}{U}\right)^2h^2
 =\frac{zv_M\,\eta(\mathcal U\cap Z)}{U^3}\\
 &\le\frac{zv_M}{U^3}.
 \end{aligned}
\]
This gives the \(zv_M\) in the shell estimate after multiplying by
the product \(U\) of the flag-step moduli and the \(U^2\) from the
signed identity.
\Slink{New/Spanning/Frames/BesselVector}{L624-L655}{Pinned pairing norm inequality}.

\paragraph{A common sublattice and its exact depth moment.}
Let \(D=\dim_A X'\) be the number of free orthonormal coordinates,
\(s\) their volume exponent, and \(d=D-3\varrho=s+m+5\), where
the local datum has \(m+1\) additional hyperbolic pairs. Let
\(\iota:X'\to A^r\) denote the isometric coordinate inclusion.
At a point \(b_0\in K\) in the prescribed box and a contributing position \(x\),
write \(x=t^{-1}u t k_0\) with \(u\in\mathcal U,\ k_0\in K_M\).
Prescribe also up to \(\varrho\) linear equations \(Vw=0\) on \(X'\).
The common vectors \(\mathcal C\) satisfy these equations and have
integral, level-congruent readings of \(\iota w\) at \(b_0,b_0x\).

On each factor of \(A\), \(\operatorname{rank}(u^{-1}-1)\le2\varrho\).
Indeed \(u^{-1}-1\) maps \(E_\varrho^\perp\) into \(E_\varrho\), and
both the dimension of the latter and the codimension of the former are
\(\varrho\). Thus the simultaneous equations
\[
       Vw=0,\qquad (u^{-1}-1)t b_0^{-1}\iota w=0
\]
have nullity at least \(d\) in each factor. In each factor the intersection
of the nullspace with \(\mathcal O_F^D\) is saturated,
hence a direct summand by Smith normal form over the discrete valuation ring.
Choose \(d\) columns per factor from a basis of the summand and combine
them in a matrix \(Y\) which extends to \(\mathrm{GL}_D(R)\).
For \(w\in YR^d\) the second reading equals \(k_0^{-1}b_0^{-1}\iota w\).
It agrees modulo \(g\) with the first, so \(YR^d\subset\mathcal C\).
\Slink{New/Spanning/Frames/StandardLevel}{L586-L636}{Clearing the three sets of rows}.

For \(v\in A^D\) let \(J(v)\) be the fractional ideal generated by
the entries of \(Y^*v\), and put \(\phi(v)=1/\operatorname{vol}(J(v))\),
allowing \(+\infty\) on the null set where one component vanishes.
The products \(\langle v,\mathcal C\rangle\) contain \(\overline{J(v)}\);
their inverse volume is at most \(\phi(v)\). Also, for any two integral
congruent pairs, the difference of their pairings divided by \(g=\bar g\)
is integral, by bilinearity. Thus if all products with \(cv\) belong
to the set of such differences, then \(cJ(v)\subset R\). The volume
of possible \(c\) is at most \(\phi(v)\). These are the two estimates
for which the direct and inverse depth weights use the same function.

For any integral self-conjugate \(\alpha\in A^\times\) and \(j\ge0\),
the split calculation yields
\[
 \int_{\alpha^{-j}R^D}\phi(v)^s\,dv
 =|\alpha|^{-j(D-s)}
       \left(\frac{1-q^{-d}}{1-q^{-(d-s)}}\right)^2
 \ \le\ (2/|\alpha|)^{99n(j+1)} .
\]
To see this, complete \(Y\) to an integral basis. The adjoint basis
change preserves the box and its Haar measure. For \(d\) uniform
coordinates over one integer ring, their minimum valuation equals
\(i\ge0\) with probability \((1-q^{-d})q^{-di}\). Multiplication
by \(q^{si}\) and summation give the displayed one-factor ratio.
The two components are independent. Scaling the box multiplies volume
by \(|\alpha|^{-jD}\) and the integrand by \(|\alpha|^{js}\).
Finally \(d-s=m+5\), \(m<9n\), \(D-s=3\varrho+m+5\le99n\),
and \(q\ge4\). This computation is uniform in the position
and in the prescribed rows.
\Slink{New/Spanning/Frames/StandardLevel}{L638-L693}{Common bound and fitted dimension},
\Slink{New/Spanning/Frames/Levels}{L230-L258}{two depth inequalities}.

\paragraph{The density of a dot product.}\label{moment-dot-product-boxes}
Let \(F\) be a nonarchimedean local field, with integer ring \(\mathcal O\),
uniformizer \(\pi\), residue cardinality \(q\), and \(\operatorname{vol}(\mathcal O)=1\).
For \(d\ge2\), the dot product of two independent uniform vectors in
\(\mathcal O^d\) has continuous density
\[
 \rho(\beta)=(1-q^{-d})\sum_{j\ge0}q^{-j(d-1)}
                {\bf1}_{\pi^j\mathcal O}(\beta),\qquad
 \rho(0)=\frac{1-q^{-d}}{1-q^{1-d}} .
\]
The same upper bound \(\rho(0)\) holds on any translate of either or both boxes.
Indeed, conditional on the first vector \(x\ne0\), the dot product with
the second vector is uniform on a coset of the ideal generated by the
coordinates of \(x\). If the first box is \(\mathcal O^d\), this ideal is
\(\pi^j\mathcal O\) with probability \((1-q^{-d})q^{-jd}\).
This gives the formula for centered boxes and the bound for a translated
second box. If the first box is disjoint from \(\mathcal O^d\), the
least coordinate valuation is constant and negative, so the conditional
density is at most one. In both cases its supremum is integrable in \(x\).
Since its coset indicator is locally constant in \(\beta\), dominated
convergence gives continuity. The prescribed continuous fibre measure on
each box has the same density almost everywhere by disintegration,
hence at every \(\beta\).

At a split pair the rank-\(d=2m+4\) block form is \(x\cdot y\) up to
an integral unit. Scaling \(x,y\) by \(u_+^{-1},u_-^{-1}\), write
\(|u|=|u_+u_-|_F\). The fibre bound scales by \(|u|^{1-d}\), the
ratio of the ambient and value moduli. As
\(\rho(0)\le(1-q^{-m})^{-2}\), this gives the required split bound.
\leanref{\rangeref{Lib/General/Measure/QuadricDisintegration}{L249-L267}{QuadricDisintegration},
\rangeref{New/Spanning/Frames/StandardLevel}{L540-L557}{StandardLevel}.
The maximum of the dot-product density also bounds translated boxes}

For the one-frame moment the two Fourier charts solve the quadric in
disjoint blocks, leaving common free coordinates. The local argument
uses a common center for the supports in the Fourier charts after
passage modulo the earlier isotropic coordinates. At a step \(l<\varrho\)
the required comparison integrates the
weighted squared correlation over the \(l\)-th Heisenberg group and
bounds it by its next-step integral times
\(\mathrm{floorModulus}(l)\,\mathrm{kernelBound}^{\#\mathrm{FreeIndex}}
\,\Lambda^{4900n}\), with \(\Lambda\) the loss of the chosen gauge.
At the top the factor is one.
\Slink{New/Spanning/Frames/QuadricPlancherel}{L123-L165}{Two-block Fourier estimate},
\Slink{New/Spanning/Frames/OneFrame}{L417-L458}{common center},
\Slink{New/Spanning/Frames/OneFrame}{L459-L550}{weighted correlation inequality}.

\paragraph{The depth bound at the first stage.}
Fix the split conjugate pair, its level \(g\), an admissible position
\(x=t^{-1}utk'\) with \(u\in U,\ k'\in K(g)\), and the cut
vector \(W=W_Z\). Write \(R=\mathcal O\times\mathcal O\),
\(\operatorname{vol}(R)=1\), \(\varrho=n-1\), and
\(s=\mathrm{volumeExponent}\). We use the gauge of scale one.
At step \(a\), \(\theta_a\) is the prescribed orbit measure, and
\(\nu_a\) is the law of \(\sigma_a\cdots\sigma_0\) for the product
measure \(\prod_{b=0}^a d\theta_b(\sigma_b)\).
Write \(N_a\) for the set of points near at step \(a\), meaning they
can be moved into the integral box by the prescribed partial group.
Let \(d_a(y)=\operatorname{vol}(\mathfrak d_a(y,x))^{-1}\) for
\(a<\varrho\), with \(\mathfrak d_a\) the products with \(e_a\) of
the stable vectors of that stage. Put
\[
 w_a(y)=\prod_{b<a}d_b(y)^{-s},\qquad
 j_a(y)={\bf1}_{N_a}(y)w_a(y)^{-1}.
\]
\Slink{New/Spanning/Frames/Levels}{L203-L231}{Stable products and weights},
\Slink{New/Spanning/Frames/Correlations}{L51-L114}{floor measures and correlations}.

For every \(h\) and \(a<\varrho\) the split pair satisfies
\[
 \int {\bf1}_{N_{a+1}}(\sigma h)d_a(\sigma h)^s\,d\theta_a(\sigma)
 \le 4.                                                     \tag{P}
\]
If \(h\notin N_a\) the integrand vanishes. Otherwise translate \(h\)
into the integral group by the partial group at \(a\). This keeps the
integral since its integrand is left invariant by the partial group at
\(a+1\) and the orbit measure is right invariant on such tests.
For integral \(h\) and \(\sigma h\in N_{a+1}\), write
\(\xi\sigma h\in K\) with \(\xi\) unitriangular on the first \(a+1\)
frame vectors. The vector \(v=\sigma^{-1}e_a\) is the projection of
\((\xi\sigma)^{-1}e_a\) off the earlier hyperbolic pairs, since
\(\xi^{-1}e_a-e_a\) belongs to the earlier isotropic span and \(\sigma\)
fixes those pairs. Hence \(v\) is integral. The orbit measure pushes
forward under \(\sigma\mapsto v\) to the prescribed quadric at that stage
measure. In the basis adapted to the flag the free coordinates are \(z=E^*Hv\),
where \(H\) is the Gram matrix and \(E\) embeds the free block
\(R^{D_X}\). The change to the basis adapted to the flag has integral columns
and integral inverse since both Gram matrices are unimodular.
Disintegrate in a standard orthonormal block disjoint from \(z\).
For fixed outside coordinates its required form value is the total
value minus their form. At every such value the block unit-box
mass is at most \(2\) by the split dot-product density proved above.
The other coordinates off the free block have unit boxes of mass one.
Thus a nonnegative weight bounded by \(\Phi(z)\) on these points has
integral at most \(2\int_{R^{D_X}}\Phi(z)\,dz\).
\Slink{New/Spanning/Frames/QuadricPlancherel}{L45-L94}{Orbit chart},
\Slink{New/Spanning/Frames/Levels}{L385-L405}{orbit normalization},
\Slink{Lib/DiscreteSeries/Bruhat/QuadricBlocks}{L215-L254}{block disintegration},
\Slink{New/Spanning/Frames/QuadricVolumes}{L163-L201}{free coordinates}.

Use the primitive common summand \(Y\) of rank \(d=D_X-3\varrho=s+m+5\)
from the common-vector estimate, where the datum has \(m+1\) further
hyperbolic pairs. Transporting its vectors by \(\sigma\) gives stable
vectors since the free block is orthogonal to the earlier flag.
Their products with \(e_a\) contain the conjugate of the content ideal
of \(Y^*z\). The depth is therefore at most its index.
As \(Y^*z\) has uniform distribution on \(R^d\), the content bound is
\[
 \int_{R^{D_X}}[R:\operatorname{cont}(Y^*z)]^s\,dz
 \le \sum_I [R:I]^{-(d-s)}
 \le \zeta_R(m)\le 2 .
\]
Combined with the preceding fibre bound this proves (P).
\Slink{New/Spanning/Frames/StandardLevel}{L540-L557}{Ideal zeta and block bound},
\Slink{New/Spanning/Frames/StandardLevel}{L587-L672}{common summand},
\Slink{New/Spanning/Frames/Depth}{L263-L296}{one-floor estimate}.

Let \(C_b(y)\) denote the partial correlation of
\(\langle W(y),W(yx)\rangle\) integrated on the left against the
prescribed quotient measure from step \(b\). Set
\[
 P=\int|C_1(\sigma)|\,d\theta_0(\sigma),\quad
 S_a=\int w_a(y)|C_{a+1}(y)|^2\,d\nu_a(y),\quad
 S=\sum_{a=0}^{\varrho}S_a .
\]
Suppose every \(y\) with \(\langle W(y),W(yx)\rangle\ne0\)
has some \(a<\varrho\) with \(d_a(y)\ge D>0\).
Integrate successive orbit coordinates, retaining the signed tail
until the first such stage. At a shallow stage the triangle inequality
bounds its tail by the next integral of the absolute tail.
Later successive flag subgroups preserve the depths already read, and a branch
shallow throughout has zero terminal correlation by hypothesis.
Enlarging each first-deep piece to its full deep set therefore gives
\[
 P\le\sum_{a<\varrho}\int_{\{d_a\ge D\}}|C_{a+1}(y)|\,d\nu_a(y).
\]
Nonzero \(C_{a+1}\) implies \(y\in N_{a+1}\) by the support of
\(W\). On the deep piece this gives
\[
 |C_{a+1}(y)|^2\le D^{-s}j_{a+1}(y)\,w_a(y)|C_{a+1}(y)|^2 .
\]
Earlier depths are invariant under the current flag subgroup, and
\(\sigma h\in N_{a+1}\) implies \(h\in N_a\). Applying (P) thus
gives \(\int j_{a+1}(\sigma h)\,d\theta_a(\sigma)\le4j_a(h)\).
Iteration bounds \(\int j_{a+1}\,d\nu_a\le4^{a+1}\).
Cauchy--Schwarz first in each integral and then in the sum gives
\[
 P^2\le D^{-s}\left(\sum_{a<\varrho}4^{a+1}\right) S
 \le D^{-s}K S,\qquad K=2^{10^6n^3}.
\]
At the initial stage the two pivots coincide, so the form majorant is
\(P^2\), and the weighted product of squared correlations is \(K^3 S^2\).
It follows that the square of the majorant is at most
\(D^{-2s}K^3 S^2\). This proves the depth gain pointwise in \(x\).
Integrating \(K^{3/2}S\) in \(x\) is the separate one-frame estimate.
\Slink{New/Spanning/Frames/Gains}{L168-L231}{First deep floor},
\Slink{New/Spanning/Frames/Gains}{L233-L318}{weighted Cauchy--Schwarz},
\Slink{New/Spanning/Frames/Gains}{L425-L469}{coincident pivots}.

\paragraph{A common center for the two Fourier supports.}
Fix the split local datum, write \(M=g\) for its level element, and use its gauge and
\(K(M)\le Z\le K\). For \(a<\varrho\) write \(A_a=\langle e_i:i<a\rangle\),
\(U_a=U_{(<a)}\) for the earlier unipotent group, \(N_a\) for the
current Heisenberg group, \(G_a\) for the group fixing the earlier
hyperbolic pairs, and \(Q_a\) for the group unitriangular on the
earlier flag. The position ball \(\mathcal B\) requires \((x-1)/M\)
to have gauge size \(1\). Nearness at \(a\) means \(Q_ag\cap K\ne\varnothing\).
The coordinates of \(W_Z(g)\) are \(\chi_M(gc^{-1})\) for
\(K(M)c\subset Z\), with \(\chi_M\) supported on \(UK(M)\).
Consequently its support is contained in \(UK\), and translation on
the left by \(U\) gives its prescribed character. A nonzero partial
correlation above stage \(a\) therefore forces \(g\) near at \(a+1\):
some simultaneous translate contributing to its integral has
\(W_Z(\sigma g)\ne0\), with \(\sigma\in G_{a+1}\subseteq Q_{a+1}\).
This uses precisely the same vector with all its coset coordinates.
\Slink{New/Spanning/Frames/BesselVector}{L209-L231}{Coset coordinates},
\Slink{New/Spanning/Frames/Densities}{L457-L469}{support of the correlation}.

Fix the two arguments \(g,y\). A nonzero cut square at \((g,ny)\)
requires \(n\in N_a\) in the Heisenberg integral, nearness of \(g\)
at \(a+1\), and some \(\mu\in U_a\) with \(g^{-1}\mu n y\in\mathcal B\).
Indeed the cut includes the indicator of positive \(U_a\)-mass of
this last condition. If the cut integral is positive, take one
\(n_0\) in its support where the integrand is nonzero and choose
\(x_0=g^{-1}\nu_0 n_0y\in\mathcal B\), \(\nu_0\in U_a\).
Choose also \(\xi\in Q_{a+1}\) with \(B=\xi g\in K\).
Eliminating the earlier isotropic blocks writes \(\xi=t\nu\) with
\(\nu\in U_a\) and \(t\in G_a\cap Q_{a+1}=G_{a+1}N_a\).
Here the factorization at each preceding stage removes the
Heisenberg column of the corresponding hyperbolic pair and leaves
the unitary transformation on its orthogonal complement.
\Slink{Lib/DiscreteSeries/Bruhat/FloorMeasures}{L253-L279}{Flag factorization},
\Slink{New/Spanning/Frames/OneFrame}{L502-L530}{Support and basepoint}.

For any other \(n\) in this support put \(x=g^{-1}\mu ny\in\mathcal B\).
With \(D=t n_0n^{-1}t^{-1}\), the identity
\[
        (Bx_0)(Bx)^{-1}
          =t\nu\nu_0(n_0n^{-1})\mu^{-1}\nu^{-1}t^{-1}
          =uD,\qquad u\in U_a ,
\]
follows because \(G_a\) normalizes \(U_a\). Also \(D\in N_a\)
because \(G_{a+1}\) normalizes \(N_a\). Thus \(D e_a^*\in A_a^\perp\);
on \(A_a^\perp/A_a\) every \(u\in U_a\) acts as the identity.
The column \(((Bx_0)(Bx)^{-1}-1)e_a^*\) is therefore a lift of
\((D-1)e_a^*\) modulo \(A_a\). Divided by \(M\), it has size at most
\(14\), hence at most the required \(17\). Indeed its matrix is
\[
       B\big((x_0-1)/M-(x-1)/M\big)(Bx)^{-1}.
\]
The first two factors together have size \(4\). The position bound
gives \(x\) size \(3\), \(Bx\) size \(5\), and its unitary inverse
size \(9\); the product rule gives \(4+9+1=14\).
\Slink{New/Spanning/Frames/Depth}{L517-L568}{Matrix and column estimates},
\Slink{New/Spanning/Frames/OneFrame}{L419-L456}{Centering}.

The same \(B\) also bounds the variable on the quadric. Factor
\(t=s r\), \(s\in G_{a+1}\), \(r\in N_a\), and write \(b=a+1\).
Then \(s^{-1}\xi=r\nu\in U_b\). For almost every contributing
\(\sigma\in G_b\), the next correlation forces \(\sigma g\) near at
\(b+1\). The point \(\sigma s^{-1}B\) is also near there, since it
differs on the left by \(\sigma(s^{-1}\xi)\sigma^{-1}\in U_b\subset Q_{b+1}\).
Choose \(\eta\in Q_{b+1}\) with \(K_0=\eta\sigma s^{-1}B\in K\).
The vector \(s\sigma^{-1}f_b\) is the column of \(BK_0^{-1}\) at
the frame vector \(f_b\), with the earlier-stage coordinates removed:
\(\eta^{-1}f_b-f_b\in A_b\) and \(\sigma s^{-1}\) fixes the earlier
pairs. Hence its size is at most \(1+5+1=7\).
Both bounds now hold in the chart from the same \(n_0,\xi\).
For the untwisted one-frame step the frequency is \(M^{-1}\) and the
coordinate rescaling is \(M\), so their product has modulus one.
\Slink{New/Spanning/Frames/Correlations}{L398-L420}{Orbit column},
\Slink{New/Spanning/Frames/QuadricPlancherel}{L166-L185}{quadric support},
\Slink{New/Spanning/Frames/QuadricPlancherel}{L359-L417}{shared coordinates}.

\paragraph{The Fourier inequality at the nonterminal stages.}
Keep the center just constructed and put \(b_0=a+1\). Write
\(\theta_{b_0}\) for the next measure at that stage, \(h(u,w)=u^*Jw\), and
\(C_j\) for the partial correlation from stage \(j\). In Heisenberg
coordinates \(n(\omega,\beta)\), \(\beta\) is skew and
\[
 C_{b_0}(g,n(\omega,\beta)y)
 =\int\psi\big(-M^{-1}h(\omega,\sigma^{-1}f_{b_0})\big)
       C_{b_0+1}(\sigma g,\sigma y)\,d\theta_{b_0}(\sigma).
\]
Indeed, unfold one stage and move \(\sigma n\sigma^{-1}\) to the
left in the second argument. The sole adjacent entry of this
Heisenberg element on the frame is
\(-h(\omega,\sigma^{-1}f_{b_0})\); its central entry is off the
adjacent diagonal. This gives the displayed character with the
original level.
\Slink{New/Spanning/Frames/QuadricPlancherel}{L254-L283}{One-floor character}.

Write the center \(t=sr\) as above. In the integral over \(N_a\)
substitute \(n=r^{-1}s^{-1}n(Mv,\beta)srn_0\).
Both translations preserve Heisenberg Haar measure. Conjugation
by \(s\in G_{b_0}\) acts on its vector part by an isometry of
absolute determinant one and fixes the skew center. If \(\omega_0\)
is the vector part of \(n_0\), the phase becomes
\(\psi(-h(v+M^{-1}s\omega_0,w))\), where
\(w=s\sigma^{-1}f_{b_0}\). The shift gives a scalar of modulus one
depending only on \(w\). The cut is bounded by the squared modulus
of this integral.

The vector part has rank \(r_a=k+1+2(\varrho-a-1)\). Its scaling
has Jacobian \(|M|^{r_a}\), with \(|\cdot|\) the additive modulus on
the split algebra. On the centered support \(v\) has size \(17\).
For fixed \(v\) the \(e_a\)-entry of
\((n(Mv,\beta)^{-1}-1)e_a^*\) is \(c(v)-\beta\).
Thus the differences of allowed \(\beta\)'s divided by \(M\) have
size \(18\). In a split pair the skew line is \(\{(t,-t)\}\)
with its integral lattice of mass one. Its scaling by \(M\)
has modulus \(|M|^{1/2}\); its size-\(18\) ball has mass at most
\(\Lambda^{19}\). This bounds the integral in \(\beta\) by
\(|M|^{1/2}\Lambda^{19}\) times the squared transform at \(v\).
\Slink{New/Spanning/Frames/QuadricVolumes}{L241-L280}{Skew coordinate},
\Slink{New/Spanning/Frames/QuadricVolumes}{L290-L338}{two Haar factors}.

The image of \(d\theta_{b_0}\) under \(\sigma\mapsto w\) is the
prescribed quadric measure \(d\mu\). Below the terminal orbit, the
flag coordinate chart has density \(|t'|^{r_{b_0}}\,dt'\,du\,d\beta'\);
the quadric chart uses \((t',t'u,c(u)-\beta')\), giving the same
Jacobian. On the terminal orbit the measure at that stage is defined by
pushing the quadric chart through its isometry section. The
isometry \(s\) preserves both ambient volume and the form and hence
the continuous disintegration at this orbit value. Push the
correlation onto the quadric by conditional expectation, including
the unit phase. Its resulting density \(F(w)\) has size-\(7\)
support, and
\[
 \int |F|^2\,d\mu\le
 \int|C_{b_0+1}(\sigma g,\sigma y)|^2\,d\theta_{b_0}(\sigma).
\]
This inequality also follows by testing the pushforward against
an arbitrary \(L^2(\mu)\) function and applying Cauchy--Schwarz.
\Slink{New/Spanning/Frames/Levels}{L387-L439}{Floor chart Jacobian},
\Slink{New/Spanning/Frames/StandardLevel}{L379-L442}{terminal orbit chart},
\Slink{New/Spanning/Frames/QuadricPlancherel}{L198-L250}{correlation on the orbit}.

It remains to bound
\(\int_{v\ {\rm of\ size}\ 17}|\int\psi(-h(v,w))F(w)d\mu(w)|^2\,dv\).
Use the prescribed basis adapted to the flag on both sides. It carries product
volume to stage volume. Its Gram matrix swaps the two columns of
each hyperbolic pair and fixes the orthonormal coordinates. Applying
the Gram dual to a size-\(j\) vector gives coordinates of size \(j+4\).
Reserve two disjoint orthonormal blocks of rank \(d=2m+4\) and write
\(D_X\) for the number of remaining free orthonormal coordinates \(X'\).
On the input side use one reserved block \(z\), free variables \(u\in X'\)
and outer variables \(y'\). In these coordinates the quadric measure is
\[
                 dy'\,du\,d\mu_{\beta_0-Q(y',u)}(z),
\]
where \(\beta_0\) is the orbit value and \(Q\) denotes the form on
the complementary coordinates in the given value-line normalization.
This identity follows by Fubini disintegration of a sum of orthogonal
forms. It holds at the specified value: for a compactly supported
locally constant test the block density is continuous. Away from the
origin this follows by solving in a coordinate with nonzero derivative.
At the origin the test is constant on a small ball, whose continuous
density is the unit-box series above after scaling. Products of such
tests suffice on a split product. Integrating over the compact outer
support preserves continuity, so agreement almost everywhere gives
agreement at \(\beta_0\).
\Slink{Lib/DiscreteSeries/Bruhat/QuadricBlocks}{L224-L263}{Disintegration in a block},
\Slink{New/Spanning/Frames/QuadricVolumes}{L48-L121}{Coordinate sizes and blocks}.

For output stage volume the other reserved block has ordinary
product measure. Fix all output coordinates outside \(X'\).
The only phase involving the free output variable \(u'\) is
\(\psi(-\bar u'\cdot u)\); absorb the remaining phase into \(F\).
Apply Cauchy--Schwarz in the outer input variables, Plancherel in
\(u\), then Cauchy--Schwarz in the conditional \(z\)-measure.
Finally integrate the outer output variables, including their
reserved block. On each side, for original size \(j\), an ordinary
coordinate box contributes at most \(\Lambda^{j+5}\) per coordinate.
The reserved input block contributes at most \(\Lambda^{d(j+5)}\) by the
uniform split fibre bound above, and the reserved output block
obeys the same bound by volume. There are at most \(99n\)
coordinates outside \(X'\). The two square-norm losses are
therefore bounded by \(\Lambda^{99n(7+6)}\) on the input and
\(\Lambda^{99n(17+6)}\) on the output. Plancherel contributes
\(c^{D_X}\), with \(c=\mathrm{kernelBound}=1\) on this finite datum:
the frequency after rescaling is \(-M^{-1}\bar M=-1\).
Multiplying by the two Haar factors, the full squared-norm cost is at most
\[
 |M|^{r_a+1/2} c^{D_X}
 \Lambda^{19+99n(13+23)}
 \ \le\ \mathrm{floorModulus}(a)c^{D_X}\Lambda^{4900n}.
\]
All integrals on the right are for the original \(\theta_{a+1}\).
\Slink{New/Spanning/Frames/QuadricVolumes}{L123-L149}{Outer coordinate count},
\Slink{New/Spanning/Frames/StandardLevel}{L697-L749}{finite gauge},
\Slink{New/Spanning/MainTerm/FillingLevel}{L440-L451}{finite Plancherel normalization},
\Slink{New/Spanning/Frames/OneFrame}{L520-L538}{one-floor bound}.

\paragraph{The direct depth weight over the earlier unipotents.}
Work at the selected split pair, with local algebra \(A=K_p\times K_p\),
integer ring \(R\), product modulus \(|\cdot|\), integral hermitian
Gram matrix \(J\in\mathrm{GL}(R)\), level \(M=\bar M\in R\cap A^\times\)
and gauge \(\alpha=\bar\alpha\in R\cap A^\times\). Put
\(\Lambda=2/|\alpha|\), \(s=\text{volume exponent}\).
Let \(\mathcal B\) be the prescribed positions with
\((x-I)/M\in\alpha^{-1}\operatorname{Mat}(R)\).
Write \(d_a(g,z)\) for the volume of the stable pivot readings
at the two absolute points \(g,z\), so \(D_j(g,z)=\prod_{a<j}d_a(g,z)^s\).
Write \(U_{<j}\) for the earlier unipotents with their ordered Haar
convolution. We prove, for \(j\le\varrho\) and \(g\) near at \(j\),
\[
 \int_{U_{<j}}\!{\bf1}_{\mathcal B}(g^{-1}\nu y)D_j(g,\nu y)\,d\nu
 \ \le\ \prod_{a<j}\bigl(\Delta_a\Lambda^{496n}\bigr),\qquad
 \Delta_a=|M|^{r_a+1/2},\quad r_a=k+1+2(\varrho-a-1).
\]

First suppose \(g\) is an integral isometry and \(x_0=g^{-1}y\in\mathcal B\).
For a stage-\(a\) shear \(h=h(\omega,\beta)\), let \(S\) be the condition
that \(x_1=g^{-1}\nu h y\in\mathcal B\) for some \(\nu\in U_{<a}\).
Then \(H=y(\nu h y)^{-1}=g x_0x_1^{-1}g^{-1}=h^{-1}\nu^{-1}\) satisfies
\[
 (H-I)/M=g\big[(x_0-I)/M-(x_1-I)/M\big]x_1^{-1}g^{-1}
       \in\alpha^{-2}\operatorname{Mat}(R).
\]
Indeed \(x_1^{-1}=J^{-1}x_1^*J\in\alpha^{-1}\operatorname{Mat}(R)\).
On \(A_a^\perp/A_a\), with \(A_a=\langle e_i:i<a\rangle\),
\(\nu^{-1}\) is the identity. The column \((h^{-1}-I)e_a^*\) there
is \(-\omega+(b(\omega)-\beta)e_a\), with \(b\) independent of
\(\beta\). Thus \(v=\omega/M\in\alpha^{-2}L_{a+1}\), the scaled
lattice at that stage. At fixed \(\omega\) the allowed skew coordinates lie
in one translate of \(M\alpha^{-2}R^-\), of measure
\(|M|^{1/2}|\alpha|^{-1}\) since \(R^-\) has mass one.
The change \(\omega=Mv\) contributes \(|M|^{r_a}\).
\Slink{New/Spanning/Frames/Depth}{L512-L568}{Two positions},
\Slink{New/Spanning/Frames/QuadricVolumes}{L250-L275}{shear column},
\Slink{Lib/SiegelWeil/OneVector/FinitePlaceDensity}{L133-L147}{skew Haar}.

Let \(W\subset X'\) be the common vectors for the original \(g,y\),
with zero extra rows. A stable reading \(c=\langle e_a,\zeta\rangle\)
at \(g,hy\) has lifts \(\zeta,\zeta'\) congruent modulo \(A_a\).
For \(o\in W\), the integral congruent readings of these lifts and
of \(o\) give, by unitarity,
\[
 MR\ni\langle\zeta,o\rangle-\langle h^{-1}\zeta',o\rangle
       =\bar c\,\langle\omega,o\rangle .
\]
Here \(ho=o-\langle\omega,o\rangle e_a\) and \(o\perp A_a\).
Thus \(\langle c\,\operatorname{pr}_{X'}v,W\rangle\subset R\).
The common-vector content majorant \(\phi\) therefore bounds
\(d_a(g,hy)\) at \(\operatorname{pr}_{X'}v\), and its \(s\)-moment on
\(\alpha^{-2}R^{\dim X'}\) is at most \(\Lambda^{297n}\).
The integral orthonormal columns \(O\) spanning \(X'\) have integral
retraction \(O^*J\). Thus the lattice at that stage splits as their lattice
plus its orthogonal complement, with product Haar of unit lattice
mass. There are \(r_a-\dim X'\le99n\) complementary coordinates.
Their scaled volume is \(|\alpha|^{-2(r_a-\dim X')}\). Consequently
\[
 \int {\bf1}_{S}(h)d_a(g,hy)^s\,dh
 \le \Delta_a|\alpha|^{-1-2(r_a-\dim X')}\Lambda^{297n}
 \le \Delta_a\Lambda^{496n}.
\]
\Slink{New/Spanning/Frames/Depth}{L488-L510}{Pivot identity},
\Slink{New/Spanning/Frames/StandardLevel}{L637-L692}{content moment},
\Slink{New/Spanning/Frames/QuadricVolumes}{L124-L139}{complement size},
\Slink{New/Spanning/Frames/QuadricVolumes}{L163-L191}{orthonormal projection}.

For arbitrary \(y\), if the next integral is positive, right translate
by a contributing \(\tau\in U_{<a+1}\) so \(g^{-1}\tau y\in\mathcal B\).
In the convolution write \(\nu h\) with \(\nu\in U_{<a}\) and \(h\)
on stage \(a\). Replacing the second lift by \(\nu\zeta'\) preserves
its reading and its class modulo \(A_a\), so \(d_a(g,\nu z)=d_a(g,z)\).
The inner integral is therefore bounded by the previous uniform bound
times \({\bf1}_{S}(h)d_a(g,h\tau y)^s\). The one-stage inequality
iterates from \(D_0=1\). Finally choose \(\gamma n_0g\) integral,
where \(n_0\in U_{<j}\) and \(\gamma\) fixes the first \(j\) pairs.
Simultaneous transport by \(\gamma n_0\) preserves the stable readings.
In the boxed integral at \(\gamma n_0g,\gamma y\) substitute
\(\nu\mapsto n_0^{-1}\gamma^{-1}\nu\gamma\) to recover the original
integral. This preserves Haar since translations do, and conjugation
by \(\gamma\) acts unitarily on each earlier vector coordinate and
fixes its skew coordinate. The resulting exponent is within the
stated \(4600n\) allowance at every stage.
\Slink{New/Spanning/Frames/Depth}{L82-L110}{Transport of readings},
\Slink{New/Spanning/Frames/Depth}{L635-L739}{ascending convolution}.

\paragraph{How the local bounds give a moment for one frame.}
Use the same \(Z\) and write \(K_W(g,y)=\langle W_Z(g),W_Z(y)\rangle\).
Let \(P_{l+1}\) be its simultaneous correlation over the stages
strictly above \(l\), and \(\Theta_{\le l}\) the descending product of
the measures at the successive stages through \(l\). Put
\(h_l(g,x)=\prod_{a<l}\mathrm{depth}_a(g,x)^{-s}\). The sum entering
the unit-gauge majorant at the initial stage is
\[
 \mathcal N(x)=\sum_{l=0}^{\varrho}\int
      h_l(g,x)|P_{l+1}(g,gx)|^2\,d\Theta_{\le l}(g),
 \qquad \mathcal W(x)=2^{1500000n^3}\mathcal N(x).
\]
Indeed both factors in the weighted square product are identical
and its prefactor is \((2^{10^6 n^3})^3\) before taking the square root.
\Slink{New/Spanning/Frames/Correlations}{L84-L116}{Weighted square and its integral},
\Slink{New/Spanning/Frames/Densities}{L124-L139}{product for the two heads}.

Enclose the contributing part of \(H_J\) in the position ball
\(\mathcal B\) of the gauge \(\alpha=c\bar c\), where \(J=cR\).
Its loss is \(\Lambda=2I^2\). Let \(U_{<l}\) be the earlier
unipotent group with the product measure \(d\nu\). Define
\[
 F_l(g,y)=|P_{l+1}(g,y)|^2
 {\bf1}_{\{\operatorname{vol}\{\nu\in U_{<l}:
                         g^{-1}\nu y\in\mathcal B\}>0\}} .
\]
The two estimates needed in the passage through the flag are the
weighted integral in \(\nu\) over this ball, bounded by
\(\prod_{a<l}c_a\) at a near point \(g\), and the inequality
\[
 \int_{N_l}F_l(g,ny)\,dn
   \le c_l\int F_{l+1}(\sigma g,\sigma y)\,d\theta_{l+1}(\sigma).
\]
Here \(N_l\) is the current Heisenberg group,
\(c_l=\mathrm{floorModulus}(l)\Lambda^{4900n}\) for \(l<\varrho\),
and \(c_\varrho=1\). The finite-place self-dual Fourier normalization
has kernel bound one.

To insert the cut on the right, observe that its defining
positive-mass condition is invariant under simultaneous translation
by \(\sigma\) on stage \(l+1\). If the mass is zero, Fubini for
\(U_{<l+1}=U_{<l}N_l\) makes \(F_l(g,ny)=0\) for almost every \(n\).
Otherwise the right cut is one. At \(l=\varrho\) there is no Heisenberg
integration. The remaining integral is over the stabilizer \(H\).
The \(h\) with \(hg\in\mathcal U K\) occupy at most one right coset
of \(H\cap K\): for two such \(h\)'s, the ratio of their integral
representatives has Levi component \(h_1h_0^{-1}\in H\cap K\).
Its mass is at most one, and Cauchy--Schwarz gives \(c_\varrho=1\).
\Slink{New/Spanning/Frames/OneFrame}{L469-L502}{Cut at the following floor},
\Slink{New/Spanning/Frames/StandardLevel}{L192-L230}{terminal stabilizer measure}.

For the \(l\)-th term of \(\int_\mathcal B\mathcal N(x)\,dx\), set
\(x=g^{-1}\nu y\) and disintegrate Haar measure over
\(U_{<l}\backslash G_{\rm loc}\). The absolute value of \(P_{l+1}\)
is invariant under earlier unipotents in its second argument by
character equivariance. Where it is nonzero \(g\) is near. The first
estimate leaves \(\prod_{a<l}c_a\) times the integral of \(F_l\).
Disintegrate the quotient measure again along \(N_l\) and apply the
displayed inequality. In the quotient by \(U_{<l+1}\), the substitution
\(y\mapsto\sigma y\) preserves measure: \(\sigma\) fixes the earlier
hyperbolic pairs, and conjugation preserves their unipotent Haar
measure (the vector actions have determinant of norm one and the
central coordinates are fixed). Continue to the last stage. The last
cut square is at most \(|K_W|^2\), integrated in both variables against
the original quotient measure. This proves the reduction
\[
 \int_{\mathcal B}\mathcal N(x)\,dx
   \le n U\Lambda^{4900n\varrho}
              \iint |K_W|^2\,d\theta\,d\theta .
\]
The factor \(n=\varrho+1\) counts the initial terms, and \(U\)
is the product of the flag moduli. Inserting the exact pairing norm
above and using \(n\Lambda^{4900n\varrho}\le\Lambda^{25000n^2}\)
gives the bound for a single frame on a shell on page~\pageref{shell-sum30}.
Together with the pointwise depth gain this proves \eqref{shell-gap29}
and the factor \(b^{-6k}\) for the selected split pair.
\Slink{New/Spanning/Frames/OneFrame}{L550-L613}{Quotient measures at consecutive steps},
\Slink{New/Spanning/Frames/OneFrame}{L614-L675}{summation of the weighted squares}.

\paragraph{The orthonormal block at every finite place in \(T\).}
Let \(T\) be a finite set of places stable under conjugation,
\(A=\prod_{w\in T}E_w\), \(R=\prod_{w\in T}\mathcal O_w\),
\(A^-=\{x:\bar x=-x\}\), \(R^-=R\cap A^-\). Use the filling's
Haar measures, for which \(R\) and \(R^-\) have mass one.
Write \(|a|\) for the additive modulus on \(A\), and retain the
datum's skew unit \(\delta\in R^\times\) and integral trace-one element
\(\tau\). For its block of rank \(D=2m+4\) let \(\mu_\beta\) be the
prescribed fibre measure at \(\beta=\delta z^*z\in A^-\). We prove
\[
 \mu_\beta(a^{-1}R^D)\le\zeta_R(m)|a|^{-(D-1)}
 \qquad (\beta\in A^-,\ a\in A^\times).
\]
\Slink{New/Spanning/MainTerm/FillingLevel}{L396-L452}{Prescribed data},
\Slink{Lib/SiegelWeil/OneVector/StandardQuadrics}{L136-L149}{block estimate}.

The field contains \(i\) and an integral trace-one element, for instance
\(-\zeta_3\). For the given \(\tau\), \(i\tau-\overline{i\tau}=i\) is a unit, so
conjugation acts nontrivially on the residue field at each fixed place.
Thus over each place of the fixed field \(F=E^+\) the local integer
algebra is split or unramified quadratic. In either case there is a
unit \(c\) of norm \(-1\): in the split case take \((-1,1)\); in the
unramified case lift a finite-field norm solution one power of the
uniformizer at a time using surjectivity of the residue trace.
The columns \((1,c),(\bar\tau,-\tau c)\) have determinant \(-c\)
and hyperbolic Gram matrix. In the resulting \(h=m+2\) hyperbolic
pairs the block value is \(\delta\operatorname{Tr}(\sum_i\bar u_i v_i)\).

At each place of \(F\) the trace pairing is unimodular: its reduction
is the nondegenerate trace pairing of a separable residue algebra
\cite[Ch.~III, \S2]{neukirch}. In mutually dual integral bases the
form divided by the skew unit \(\delta\) is consequently an ordinary
dot product in \(2h=D\) coordinates over the fixed field. Both basis
changes preserve Haar measure and all translates of the unit box.
For residue cardinality \(q\) of the fixed field, the
\hyperref[moment-dot-product-boxes]{dot-product bound} is at most
\((1-q^{1-D})^{-1}\). This is bounded by the local factor of
\(\zeta_R(m)\), namely \((1-q^{-2m})^{-1}\) in the unramified case
and \((1-q^{-m})^{-2}\) in the split case. Multiply over the places.
Via \(\delta^{-1}\) the skew line identifies with the fixed algebra,
so a self-conjugate multiplier \(b\) acts on it with modulus \(|b|^{1/2}\).
Scaling by \(a^{-1}\) multiplies ambient volume by \(|a|^{-D}\) and
skew-line volume by \(|a|^{-1}\), since the value scales by
\((a\bar a)^{-1}\). This proves the asserted fibre bound for every
translate of \(a^{-1}R^D\).
\leanref{\rangeref{Lib/Adelic/Adeles/SemilocalProducts}{L414-L431}{SemilocalProducts},
\rangeref{Lib/SiegelWeil/OneVector/StandardQuadrics}{L96-L149}{StandardQuadrics}.
Trace-dual bases reduce all the local blocks to the same scalar density}

In the prescribed dimensions \(m=n+2\varrho+4\), \(n[E:\mathbb Q]\le2^{2\varrho}\).
The finite Euler product gives \(\zeta_R(m)\le\zeta(m)^{[E:\mathbb Q]}\).
The integral test gives \(\zeta(m)-1\le(1+2/(m-1))2^{-m}\le2^{1-m}\).
Thus \(n\log\zeta_R(m)\le2^{-n-3}\le\log(1+2^{-n})\), uniformly in \(T\).
\Slink{New/Spanning/Unfolding/Setup}{L112-L120}{Degree hypothesis},
\Slink{New/Spanning/MainTerm/FillingLevel}{L527-L555}{fitted ranks and Euler bound}.

\paragraph{The volume of the integral group at all places in \(T\).}
Use the original finite product \(A=\prod_{w\in T}E_w\), its integer
ring \(R\) of additive mass one, and the filling Haar measure on \(G(A)\).
Write \(K\) for the integral isometries, \(n=\varrho+1\) and \(m=3\varrho+5\).
With \(q_w=\#(\mathcal O_w/\mathfrak p_w)\), put
\[
 Z_m=\zeta_R(m)=\prod_{w\in T}(1-q_w^{-m})^{-1}.
 \qquad\text{Then}\qquad V_T=\operatorname{vol}(K)\le Z_m^n\le 1+2^{-n}.
\]
For the first inequality use the unit-box block bound \(Z_m\) on every
fibre of the standard rank \(2m+4\) block, in the filling measure.
Write \(Q_a\) for the group unitriangular on the first \(a\) frame
vectors, \(N_a=\{g:Q_ag\cap K\ne\varnothing\}\), and \(\theta_a\)
for the prescribed measure at that stage. For \(0\le a<n\) and every \(g\),
\[
          \int {\bf1}_{N_{a+1}}(\sigma g)\,d\theta_a(\sigma)\le Z_m.
\]
Indeed there is no contribution unless \(g\in N_a\).
Right translation on functions left invariant by \(Q_{a+1}\) allows
one to replace \(g\) by some \(g_0\in Q_ag\cap K\). If
\(\xi\sigma g_0\in K\) with \(\xi\in Q_{a+1}\), the current vector
\(\sigma^{-1}f_a\) is obtained from the integral column
\((\xi\sigma)^{-1}f_a\) by omitting the earlier hyperbolic pairs,
since \(\xi^{-1}f_a-f_a\) is in the earlier isotropic span. Its
coordinates in the basis adapted to the flag are integral by the integral Gram dual.
The pushforward of \(\theta_a\) is the prescribed quadric measure,
also for the last vector \(f_\varrho\). Integrate in the reserved
standard block. At each fixed value of the outside coordinates the
fibre has mass at most \(Z_m\), while the other integral coordinates
range over a box of mass one.
\Slink{New/Spanning/Frames/QuadricPlancherel}{L45-L109}{Floor translation and box},
\Slink{New/Spanning/Frames/Levels}{L385-L438}{orbit pushforward},
\Slink{New/Spanning/Frames/StandardLevel}{L889-L918}{reserved block}.

Let \(\mathcal U\) be the full flag unipotent group. Unfolding
\({\bf1}_K\) along \(\mathcal U\) gives the measure of the near set
\(\mathcal U K\) in \(\mathcal U\backslash G(A)\), because every
nonempty unipotent fibre is a translate of \(\mathcal U\cap K\) of
mass one in triangular coordinates. The quotient uses the \(n\)
successive orbit measures followed by the Haar measure of the
terminal stabilizer \(H\). Its normalization gives \(H\cap K\)
mass one. At any fixed \(y\), all \(h\in H\) with \(hy\in\mathcal U K\)
lie in one right coset of \(H\cap K\) if there are any. Indeed the
ratio of two corresponding integral representatives lies in \(K\)
and is block triangular with Levi factor \(h_1h_0^{-1}\in H\cap K\).
Hence the terminal mass is at most one. If any later stages can
bring \(\sigma g\) into \(\mathcal U K\), then \(\sigma g\in N_{a+1}\)
because those stages fix the earlier flag. Iterating the preceding
bound from the terminal measure gives \(V_T\le Z_m^n\).
\Slink{New/Spanning/Frames/StandardLevel}{L192-L229}{Stabilizer coset},
\Slink{New/Spanning/Frames/StandardLevel}{L881-L925}{unfolded integral volume},
\Slink{New/Spanning/Frames/Correlations}{L256-L300}{successive near sets}.

For \(T\) the chosen places and their conjugates we also need a lower
bound in this Haar measure. The product integer ring \(R\) has additive
volume one. Write \(u=\operatorname{vol}(R^\times)\).
At a nonterminal stage, restrict both Heisenberg coordinates to their integral
boxes of mass one and take a unit Weyl parameter. Its density
\(|c|^{d}\) is then one and the Weyl matrix is integral. At the terminal
stage the normalization of the quadric measure in the lattice datum
gives its integral chart mass at least \(u\), and the integral
stabilizer has mass one.
Convolution multiplies these lower bounds, since \(K\) is a subgroup.
There are \(n\) stages in all. As \(T\) contains at most \(4f\le b\)
places of residue size at least \(b^{10}\), we obtain
\begin{equation}\label{eq:finite-bessel-pivot}
 V_T\ge u^n\ge\Big(1-\sum_{w\in T}q_w^{-1}\Big)^n\ge2^{-n}.
\end{equation}
The upper bound \(V_T\le1+2^{-n}\) follows from the Euler product above.
\leanref{\src{New/Spanning/Frames/StandardLevel}{960}{le_partialGroupMeasure_boxSet},
\src{New/Spanning/Frames/FiniteDepth}{63}{inv_two_pow_le_groupMeasure}}

\paragraph{Absolute mass at the full finite set.}\label{whole-mass30}
Let \(R=\prod_{v\in T}\mathcal O_{E_v}\), with \(\operatorname{vol}(R)=1\),
and retain the filling Haar measure on the unitary group over this
product. Set \(Z=K,\ V_T=\operatorname{vol}(K)\), and
\(v_g=\operatorname{vol}(K(g))\). We check the modifications to the
one-frame estimate before summing the shells.

The lattice and denominator arguments are componentwise over discrete
valuation rings. The Hermitian descent still uses \(d_a\bar d_a\)
and the same common level \(g=\bar g\); this also covers places fixed
by conjugation. The common summand has the same rank in every component.
Its content function has unit-box moment
\[
 \prod_{v\in T}\frac{1-q_v^{-d}}{1-q_v^{-(d-s)}}
 \le\zeta_R(d-s)\le\zeta_R(m)\le2,\qquad d-s=m+5 .
\]
The scaled-box formula still contributes \(|\alpha|^{-j(D-s)}\) in the
product modulus. Use the preceding dot-product density bound for the solved
block in the quadric charts. Its unit-box bound is \(\zeta_R(m)\)
over the entire product, so the reciprocal-depth moment per stage
is at most \(\zeta_R(m)\zeta_R(m+5)\le4\).

In the direct depth and Fourier estimates, a self-conjugate scalar
on the skew line has Jacobian \(|\alpha|^{1/2}\), its integral
lattice has volume one, and the free-coordinate Fourier transform
is unitary in the prescribed measure. Thus the vector Jacobian
\(|g|^{r_a}\), skew Jacobian \(|g|^{1/2}\), and all gauge powers
in those estimates are unchanged. For instance the reserved
input block at size \(j+4\) contributes at most
\(\zeta_R(m)|\alpha|^{-(j+4)(2m+3)}
\le\Lambda^{(2m+4)(j+5)}\). All ordinary boxes are measured in product
Haar, giving one power of the product modulus per coordinate.
The two centered matrix identities hold over \(R\), and the orbit
formula holds factorwise, including on the terminal chart, since
the specified section uses the integral trace-one and skew units.
The leading chart coordinate is nonzero at every factor almost
everywhere, since \(T\) is finite and each coordinate hyperplane is null.
The filling character is trivial on traces and self-dual for these measures.
Consequently the same bound for a single frame on a shell applies with
\(\Lambda=2I^2\) and \(I=[R:J]\). The mass calculation for \(W_Z\)
used only cosets, so it also holds with \(Z=K\).
\Slink{New/Spanning/MainTerm/FillingLevel}{L396-L452}{Character and measure normalizations},
\Slink{New/Spanning/MainTerm/FillingLevel}{L512-L555}{large lattice over all of \(T\)}.

For \(I>1\) some stable generator is a nonunit, so the maximum depth
is at least \(\max(2,I^{1/(2\varrho)})\). Put \(h'=n+10^9 n^4\).
The same dimension margin gives
\(s-h'\ge9\cdot10^7n^4\ge2\varrho(50000n^2+m)\).
The depth factor in the squared pairing is therefore at most
\(2^{-h'}I^{-50000n^2-m}\). After the one-frame estimate the remaining
sum over denominator ideals contributes at most \(\zeta_R(m)\le2\).
The power \(2^{1500000n^3+25000n^2+2}\) is at most \(2^{10^9n^4}\).
The squared integral outside \(K(g)\) is thus at most \(2^{-n}V_Tv_g\).
On \(K(g)\) it equals \(V_T^2 v_g\). With the compact volume estimate
and the prescribed \(2^{-\varrho}\le b^{-6}\) this gives
\[
 {\quad \mathcal M_T(K)
 \le V_Tv_g(V_T+2^{-n})\le (1+b^{-6})V_Tv_g .\quad}
\]
\Slink{New/Spanning/MainTerm/FiniteSieveSystem}{L57-L87}{Full-group mass}.

\paragraph{The zero frequency on the same datum.}
Let \(j\) distinct places above \(p_0\) be marked. Partition \(T\) into
their \(j\) conjugate pairs and the remaining star-stable set. On each
pair take its marked-vector fixer, and on the remainder take the full
integral group. Their product \(Z\) contains every integral element
satisfying the marks. The local characters multiply: the unipotent
and congruence membership conditions are coordinatewise, the
simple-root sum is evaluated in the product algebra, and the additive
character is the product of the prescribed characters. Under this
decomposition the original group Haar is \(c>0\) times product Haar
by invariance. Each mass therefore scales by \(c^3\), and each group
volume by \(c\). In the relative comparison
\(\mathcal M_T(Z)\operatorname{vol}(K)\) and
\(\mathcal M_T(K)\operatorname{vol}(Z)\) acquire the same factor
\(c^4\). Tonelli after factoring the inner integrals gives
\[
 \mathcal M_T(Z)\operatorname{vol}(K)
 \le b^{-6kj}\mathcal M_T(K)\operatorname{vol}(Z).
\]
Consequently the product bound for the prescribed vectors on \(T\)
is independent of the normalizations of the local chart measures.
\Slink{New/Spanning/Frames/FixedLines}{L690-L750}{Haar factors in the mass},
\Slink{New/Spanning/Frames/FixedLines}{L817-L874}{choice of the local subgroups}.

At the initial stage the two parameter tuples are empty. By Fubini,
the product of the two copies of the correlation integral is
\(\big|\int\langle W_Z(y),W_Z(yx)\rangle\,d\theta(y)\big|^2\).
Integration over \(x\) and the signed identity above give
\(\mathcal I_0=\mathcal M_T(Z)/U^2\). Write
\(\operatorname{mass}_{\rm rel}(Z)=\operatorname{vol}(Z)v_g/U^2\)
for the relative mass (\nolinkurl{massRatio} in Lean). Then
\[
          0\le\frac{\mathcal I_0}{\operatorname{mass}_{\rm rel}(Z)}
             \le(1+b^{-6})b^{-6kj}.
\]
\Slink{New/Spanning/Frames/Densities}{L492-L509}{Empty heads and unit weight},
\Slink{New/Spanning/MainTerm/FiniteSieveSystem}{L142-L200}{normalized bottom of the sieve}.

\emph{The finite-place frequency estimate.} Assume the inverse level
is integral outside \(T\), and let \(f\) be the number of complex places.
Put
\(I(\xi)=|\xi|^{-1}\) in the product Haar modulus and
\(D(\xi)=[R:R\cap\xi^{-1}R]\), for \(\xi\) nonzero in every component.
For a sequence \(p\) of invertible Weyl parameters put
\(P_i=p_0\cdots p_i\). The weight \(H_l(p)\) below uses only the tuple
of its first \(l\) entries. The density of two such tuples and the associated
form are \Slink{New/Spanning/Frames/Densities}{L60-L65}{\texttt{headDensity}}
and \Slink{New/Spanning/Frames/Densities}{L97-L109}{\texttt{floorForm}} in Lean.
Set \(H_l(p)=\prod_{i<l} I(P_i)^{n^6/2}\) if every
such product is integral, zero otherwise. The two frequency cases use
\begin{equation}\label{nonzero-frequency30}
 \frac{|\mathcal I_l(p,q;\omega)|}{\operatorname{mass}_{\rm rel}(Z)}
 \le b^{n^9 f}\,
      \frac{I(\xi)^{(k-n^7)/2}}{D(\xi)^3}\,H_l(p)H_l(q)
                 \qquad(0\le l\le\varrho).
\end{equation}
Here \(\omega(x)=\psi(\xi\,\mathrm{Gram}(x)_{ll})\); the other needed
case is \(\omega=1,\ l=i+1,\ \xi=g^{-1}(p_i^{-1}-q_i^{-1})\).
In the second case the difference must be nonzero in every component.
We prove the first case at \(l=0\) and both cases for
\(1\le l\le\varrho\) on this same datum.
\Slink{New/Spanning/MainTerm/FiniteSieveSystem}{L96-L138}{Two frequencies and their required decay},
\Slink{New/Spanning/MainTerm/GlobalSieve}{L96-L105}{decay normalization},
\Slink{New/Spanning/Unfolding/BesselLevelStructure}{L348-L359}{head weights},
\Slink{New/Spanning/MainTerm/EnergyEstimate}{L582-L615}{global energy and sieve}.

\paragraph{Fourier decay at the first stage.}\label{residue-classes30}
Fix the full \(T\), the same subgroup \(Z\), and a frequency
\(\xi\in A^\times\). Let \(J=R\cap\xi^{-1}R\) and \(D=[R:J]\).
Write \(r\) for the ambient rank of the first quadric, and \(h(v,w)=v^*H w\)
for its integral unimodular form. Its orbit measure is the prescribed
fibre measure. We first bound the measure of each residue class.

For any \(a\in A^\times\), center \(x_0\in A^r\) and fibre value \(\beta\),
\[
 \mu_\beta(x_0+aR^r)\le \zeta_R(m)|a|^{r-1}.
\]
Indeed, scaling by \(a\) contributes \(|a|^{r-1}\) to the fibre measure.
In a translate of \(R^r\), fix the coordinates outside the reserved
orthonormal block. They range over a box of mass one and change only the
prescribed value on that block. The translated-block estimate above is
uniform in the value and the center, which proves the claim.

At the initial stage the lower integration variable is \(1\) and the tuples
are empty. At a fixed position \(x\) both factors use the same
\(F_x(\sigma)=P_1(\sigma,\sigma x)\). For \(F_x(\sigma)\ne0\),
some \(\gamma\in Q_1\) has \(\gamma\sigma\in K\). This group fixes
\(e_0\), so \(v=\sigma^{-1}e_0=(\gamma\sigma)^{-1}e_0\in R^r\).
The Fourier kernel on these orbit vectors \(v,w\) is
\(\psi(\xi h(v,w))\). It only sees the classes
of \(v\bmod\bar J R^r\) and \(w\bmod J R^r\).
Self-duality of \(R\) and \(H\in\mathrm{GL}_r(R)\) make this a
perfect pairing of finite groups of order \(D^r\). Consequently its
unnormalized character matrix has operator norm \(D^{r/2}\), by
orthogonality of its rows.
\Slink{New/Spanning/Frames/Gains}{L488-L509}{Orbit pairing at the two arguments},
\Slink{New/Spanning/MainTerm/FillingLevel}{L344-L365}{annihilator of the integral lattice}.

Integrate \(F_x\) over the preimage of each class under the orbit map.
For either partition the vector of these integrals has squared norm
at most \(\zeta_R(m)D^{1-r}\int|F_x|^2d\theta_0\), by
Cauchy--Schwarz on each class and the class-mass bound.
Multiplication by the character matrix gives the pointwise estimate
\[
 |{\cal A}_x(\xi)|\le
 \zeta_R(m)D^{\,1-r/2}\int |F_x|^2\,d\theta_0 .
\]
Here \({\cal A}_x\) is the twisted double integral at \(x\).
For \(\xi\in R\) its phase is identically one on its support, so
\(\mathcal I_0(p,q;\psi(\xi\,\mathrm{Gram}_{00}))=\mathcal I_0(p,q;1)\).

\paragraph{The two denominator factors.}
Keep \(D=[R:R\cap\xi^{-1}R]\) for the frequency, and \(I\) for the
index of the ideal clearing \((x-1)/g\). The two indices concern
different variables. Let \(\mathcal W(x)\) be the initial weighted
square from page~\pageref{shell-sum30}. Its term at \(a=0\) contains
the entire squared norm \(\int|F_x|^2d\theta_0\). The free coordinates
are a subspace of \(A^r\), so \(s\le r-2\) by \(D_X-3\varrho=s+m+5\).
The residue-class estimate and the prefactor in \(\mathcal W\) give
\(|{\cal A}_x(\xi)|\le D^{-s/2}\mathcal W(x)\).

Independently, taking absolute values of the two orbit integrals
bounds \(|{\cal A}_x(\xi)|\) by the same pair of absolute pivots as
at the empty tuple. On an active shell of index \(I\), the first-deep-stage
estimate gives \(|{\cal A}_x(\xi)|\le I^{-s/(2\varrho)}\mathcal W(x)\).
For \(I=1\) use the pivot bound at depth one, since integral stable
readings give depth at least one on the support. Away from the
contributing positions the pivots vanish.

Put \(t=k-n^7\), \(L=50000n^2+m\). Admissibility gives
\(t+6+10^8n^4\le k\), and the free-dimension calculation gives
\(s\ge t+6+9\cdot10^7n^4\ge t+6+2\varrho L\).
Taking the geometric mean of the two estimates with weights
\((t+6)/s\) and \(1-(t+6)/s\) yields
\[
 |{\cal A}_x(\xi)|\le D^{-(t+6)/2}I^{-L}\mathcal W(x).
\]
The one-frame shell integral contributes at most
\(\operatorname{mass}_{\rm rel}(Z)\,2^{1500000n^3+25000n^2+1}I^{50000n^2}\)
in the original measures. This also holds for \(I=1\) by the unit
position ball. Summation over the ideals contributes \(\zeta_R(m)\le2\).
Finally \(I(\xi)=|\xi|^{-1}\ge D^{-1}\); in valuations this just
drops the positive numerator factors. Thus for every \(\xi\in A^\times\),
\[
 \frac{|\mathcal I_0(p,q;\psi(\xi\,\mathrm{Gram}_{00}))|}
      {\operatorname{mass}_{\rm rel}(Z)}
 \le 2^{1500000n^3+25000n^2+2}D^{-(t+6)/2}
 \le b^{n^9 f}\frac{I(\xi)^{t/2}}{D^3}.
\]
This proves \eqref{nonzero-frequency30} at the initial stage with the
test at the original level. At the first stage the second orbit is
translated by the Weyl element of the tuple. The two supports then
have different sizes in a common coordinate system.
\Slink{New/Spanning/Frames/FiniteShells}{L266-L290}{Shell dimension margin},
\Slink{New/Spanning/Frames/Gains}{L505-L533}{two heads in a common gauge},
\Slink{New/Spanning/MainTerm/FiniteSieveSystem}{L96-L138}{required frequency loss}.

\paragraph{Distinct parameters at the first stage with external weight \(1\).}\label{gauge-one31}
Fix the admissible filling at the conjugation-stable set \(T\), with
\(A=\prod_{w\in T}E_w\), \(R=\prod_{w\in T}\mathcal O_w\), and
\(g=M|_T\). Assume \(M^{-1}\) is integral off \(T\). Use the same
\(K(g)\subseteq Z\subseteq K\), its vector \(W_Z\), and its Haar measures.
We first take \(\omega_{\rm ext}=1\) with
\(\xi=g^{-1}(p_0^{-1}-q_0^{-1})\in A^\times\), so the difference is
nonzero at every place of \(T\). All oscillation in this term comes
from the two Bessel characters. Write \(e=e_0\), \(e^*=e_0^*\),
\(P=p_0,\ Q=q_0\in A^\times\) and \(w_Pe=P e^*\).
Nearness at the first stage means that some element fixing \(e\) carries the
point into \(K\). In particular, if \(y\) and \(w_P^{-1}y\) are near,
the columns \(y^{-1}e,\ P y^{-1}e^*\) are integral. Their Hermitian
pairing is \(P\). A nonzero absolute majorant gives such a pair for
\(P,y\) and for \(Q,yx\): each nonzero pivot supplies a nonzero
correlation, its two arguments are near, and later stages fix \(e\).
Thus \(P,Q\in R\) whenever the majorant is nonzero anywhere. Otherwise
the form vanishes at all frequencies. This proves the zero-weight
case of \eqref{nonzero-frequency30}.
\Slink{Lib/DiscreteSeries/Bruhat/FloorGroups}{L157-L168}{Weyl action},
\Slink{New/Spanning/Frames/FiniteDepth}{L219-L261}{support of both heads}.

On this support take the integral self-adjoint scale
\[
 \alpha=g\,\overline{PQ}\,PQ,\qquad \Lambda=2/|\alpha|.
\]
The elements \(\alpha/P,\alpha/Q,\alpha/g\) and
\(\alpha(P^{-1}-Q^{-1})\) are integral. In this gauge,
size \(u\) means that multiplying by \(\alpha^u\) gives integral entries.
One common change of coordinates suffices for the two orbits. Indeed,
write a boxing element for \(y\) as \(s n_0\), with \(s\) fixing
\(e,e^*\) and \(n_0\) in the first Heisenberg group \(N_0\). Put
\(k_0=s n_0y\in K\), \(n'=s n_0s^{-1}\). Then
\[
 P n'e^*=k_0(P y^{-1}e^*)\in R^r,\qquad sy=(n')^{-1}k_0.
\]
The last column of \(n'\) is \((c,v,1)\) in the decomposition
\(Ae\oplus V_1\oplus Ae^*\); the other nonconstant entries are those
of \(-v^*H_1\), for the integral middle Gram matrix \(H_1\).
As \(\alpha/P,\alpha/\bar P\in R\), both \(\alpha n'\) and its
Hermitian adjoint \(\alpha(n')^{-1}\) are integral.
Hence \(sy\) has size one. Since \(s\) commutes with \(w_P\)
and \(\alpha w_P^{-1}\) is integral, \(s w_P^{-1}y\) has size two.
The corresponding supported orbit vectors have these same bounds.
For example, when \(\gamma\sigma y\in K\) with \(\gamma\) unitriangular
on the first two vectors and \(\sigma\) on the first stage, project
\((sy)(\gamma\sigma y)^{-1}e_1\) onto \(V_1\).
This gives \(s\sigma^{-1}e_1\) because \(\gamma^{-1}e_1-e_1\in Ae\).
\Slink{New/Spanning/Frames/Depth}{L751-L778}{Simultaneous change of coordinates},
\Slink{New/Spanning/Frames/Gains}{L505-L543}{two orbit supports}.

The depth estimate for the remaining lines is proved for arbitrary
tuple length on p.~\pageref{head-geometry32}.

\paragraph{The measure and the phase on the first Heisenberg section.}
Write \(P=p_0,\ Q=q_0,\ u=P^{-1}\).
Let \(w_P,w_Q\) be the length-one Weyl elements. Write \(C_j\) for
the partial correlation of the measured vector \(W_Z\) with the stated
Weyl ratio \(d=w_Q^{-1}w_P\) on the second argument (equivalently,
\(d\) has entry \(P/Q\) on \(e_0\)). Write \(h(z,y)=z^*Hy\).
For fixed arguments \(a,a'\), put \(F(\sigma)=C_2(\sigma a,\sigma a')\)
and \(y=\sigma^{-1}f_1\). The first Heisenberg group \(N\) has
coordinates \(\nu(\omega,\gamma)\), with \(\omega\) in the
middle space of rank \(r_0=k+1+2(\varrho-1)\) and \(\gamma\in A^-\).
For \(e=e_0,\ e^*=e_0^*\), the section point is
\[
 y'=\bar P\,\nu^{-1}e^*
    =\bar P(e^*-\omega+c\,e),\qquad h(e,y')=\bar P .
\]
Here \(c\) is the \(e\)-entry of \(\nu^{-1}e^*\).
The first-stage isometries fix both \(e,e^*\), so \(y\) is
orthogonal to both. Unfolding one stage in \(C_1(\nu a,\nu a')\)
conjugates \(\nu\) by \(\sigma\). The only adjacent entry in its
frame block is \(-h(\omega,y)\). The ratio \(d\) multiplies that
entry by \(P/Q\), and the first argument contributes its negative.
The raw discrepancy is \(\lambda=g^{-1}(P/Q-1)=-\xi P\).
Its character is \(\psi(-\lambda h(\omega,y))\).
Since \(h(y',y)=-P h(\omega,y)\), the signed identity is
\[
 C_1(\nu a,\nu a')
   =\int\psi(-\xi h(y',y))F(\sigma)\,d\theta_1(\sigma).
\]
\Slink{New/Spanning/Frames/QuadricPlancherel}{L254-L325}{Conjugation and the adjacent root},
\Slink{New/Spanning/Frames/Gains}{L855-L916}{phase on the section}.

Let \(S=\{\nu\in N:w_P\nu a\text{ is near at }1\}\). The estimate
is immediate if \(C_1(\nu a,\nu a')\) vanishes on \(S\).
Otherwise its active subset also has \(\nu a\) near, by support. There
the preceding common-center calculation, applied to \(w_P\nu a,\nu a\),
gives \(s_\nu\) fixing \(e,e^*\) with \(s_\nu\nu a\) of size
\(i=99n^2\), and \(P\) of size at most \(10n\).
Choose one contributing \(\nu_0\) and put \(s=s_{\nu_0}\).
For every contributing \(\nu\), the column
\[
 (s\nu_0\nu^{-1}s^{-1}-1)e^*
       =\big[(s\nu_0a)(s_\nu\nu a)^{-1}-1\big]e^*
\]
has size at most \(2i+6\) by the unitary inverse formula. Multiplying
by \(u^{-1}=P\) leaves it of size at most \(j=999n^2\).
At the initial stage there are no earlier isotropic directions to quotient out.
To bound the input orbit using the same \(s\), for \(F(\sigma)\ne0\)
take \(l\in Q_2\) with \(l\sigma a\in K\). Project the \(f_1\)-column
of \((s\nu_0a)(l\sigma a)^{-1}\) to the middle space. Since
\(l^{-1}f_1-f_1\in Ae\) and \(\nu_0\) acts trivially on
\(e^\perp/Ae\), the result is \(s y\), of size at most \(i+6\).
\Slink{New/Spanning/Frames/Gains}{L589-L610}{Column comparison},
\Slink{New/Spanning/Frames/Gains}{L647-L690}{support from a single center}.

Use \(d\nu=d\omega\,d\mu_-(\gamma)\), the original product Haar
measure with both integral coordinate lattices of mass one. Make the
substitution \(\nu=s^{-1}\nu(uv,\gamma)s\nu_0\). Right translation
preserves Haar measure. Conjugation by \(s\) fixes the skew centre
and has product determinant modulus one on the vector coordinates,
since \((\det s)\overline{\det s}=1\) there. The vector change
\(\omega=uv\) contributes \(|u|^{r_0}\). In these coordinates
the bounded column is \((\nu(uv,\gamma)^{-1}-1)e^*/u\).
It forces \(v\) into the box of size \(j\). Its \(e\)-entry before
division is \(c(v)-\gamma\), with \(c(v)\) independent of \(\gamma\).
Thus for fixed \(v\), the active skew slice \(S_v\), if nonempty,
lies in \(\gamma_0+D_v\), where \(\gamma_0\in S_v\) and
\(D_v=A^-\cap b_jR,\ b_j=u\alpha^{-(j+1)}\).

Let \(\tau+\bar\tau=1\) and \(\bar\delta=-\delta\) be the prescribed
integral trace-one element and skew unit. The additive isomorphism
\[
 (A^-)^2\longrightarrow A,\quad (d_1,d_2)\longmapsto\tau\delta^{-1}d_1+d_2
\]
has inverse \(z\mapsto(\delta(z+\bar z),\,z-\tau(z+\bar z))\).
It maps \((R^-)^2\) onto \(R\), so it sends \(\mu_-\otimes\mu_-\)
to the specified Haar measure on \(A\). Since \(\tau\delta^{-1}\in R\),
it sends \(D_v^2\) into \(b_jR\). Consequently
\[
 \mu_-(S_v)^2\le\mu_-(D_v)^2\le |b_j|,
 \qquad \mu_-(S_v)\le |u|^{1/2}|\alpha|^{-(j+1)/2}
                      \le |u|^{1/2}\Lambda^{j+2}.
\]
This is a bound on the skew slice for arbitrary \(u\in A^\times\).
At a split pair the single skew coordinate has to satisfy both
component bounds. Its allowed mass is at most their minimum.
Combining the slice bound with the vector Jacobian gives the
stage modulus \(\Delta_0(u)=|u|^{r_0+1/2}\) times the gauge loss.
\Slink{New/Spanning/Frames/Levels}{L258-L264}{Floor modulus},
\Slink{New/Spanning/MainTerm/FillingLevel}{L418-L452}{integral elements and normalized Haar},
\Slink{New/Spanning/Frames/QuadricVolumes}{L201-L232}{skew mass},
\Slink{New/Spanning/Frames/QuadricVolumes}{L237-L333}{Heisenberg Haar integration}.

The vector part after recentering is \(s^{-1}uv+\omega_0\).
The translate \(\omega_0\) contributes a unit phase depending only on
the input. The Fourier scalar on the variable \(v\) is
\(\vartheta=-\lambda\bar u=\xi P/\bar P\), hence
\(|\vartheta|=|\xi|\) in the product modulus. Under
\(\sigma\mapsto s\sigma^{-1}f_1\), the input measure pushes to the
first-stage quadric measure \(\mu\). With the unit phase included, write
\(F_*\) for the conditional mean of \(F\) on these fibres. It satisfies
\(\int|F_*|^2d\mu\le\int|F|^2d\theta_1\) and is supported in the
box of size \(i+6\). The output has ambient vector Haar measure.

Split the basis adapted to the flag as \(X'\oplus (X')^\perp\), and write
\(y=(a,z)\), \(v=(b,c)\), \(D_X=\dim_A X'\). Passing to this basis
adds four to each box exponent. Disintegrate the boxed input as
\(da\,d\mu_a(z)\), with \(da\) the original Haar measure.
With \(a\) fixed, solve the norm equation in one reserved orthonormal
block of rank \(d_B=6\varrho+14\). At coordinate size \(l=i+10\)
its mass is at most \(\Lambda^{d_B(l+1)}\) at every shifted norm.
The other \(r_0-D_X-d_B\) coordinates each contribute at most
\(\Lambda^{l+1}\). As \(r_0-D_X=20\varrho+40<99n\), this gives
\(\sup_a\mu_a(1)\le M_{\rm in}=\Lambda^{99n(i+12)}\).
On the output, box the disjoint reserved block and the other coordinates
of \(c\) at size \(j+4\). They have ordinary Haar volume at most
\(M_{\rm out}=\Lambda^{99n(j+6)}\).
\Slink{New/Spanning/Frames/QuadricVolumes}{L51-L163}{Floor coordinates and the two reserved blocks}.

For fixed \(c\) put
\(G_c(a)=\int\psi(\vartheta h(c,z))F_*(a,z)\,d\mu_a(z)\).
Cauchy--Schwarz gives \(\|G_c\|_2^2\le M_{\rm in}\|F_*\|_2^2\).
The transform at \((b,c)\) is now the ordinary Fourier transform of
\(G_c\) in the orthonormal coordinates \(a\), with kernel
\(\psi(\vartheta\bar b\cdot a)\). Integrating its square over all
\(b\in A^{D_X}\) gives exactly \(I(\xi)^{D_X}\|G_c\|_2^2\)
by self-dual Plancherel. Integrating over the allowed \(c\) gives the
squared-norm bound \(M_{\rm out}M_{\rm in}I(\xi)^{D_X}\|F\|_2^2\).
With the skew-slice loss included the gauge exponent is at most
\(j+2+99n(i+j+18)\le100n(i+j+31)\le10^6n^3\).
\Slink{New/Spanning/MainTerm/FillingLevel}{L418-L450}{Finite Plancherel normalization},
\Slink{New/Spanning/Frames/QuadricPlancherel}{L176-L253}{Fourier estimate},
\Slink{New/Spanning/Frames/QuadricPlancherel}{L383-L402}{its ambient output on the section}.

Consequently, for \(C_\Gamma=\Lambda^{10^6n^3}\), the section estimate is
\begin{equation}\label{heis-section31}
 \int_{S}|C_1(\nu a,\nu a')|^2d\nu
 \le I(\xi)^{D_X}\,\Delta_0(P^{-1})\,C_\Gamma
                    \int |C_2(\sigma a,\sigma a')|^2d\theta_1(\sigma).
\end{equation}
\Slink{New/Spanning/Frames/Levels}{L178-L188}{Free and reserved ranks},
\Slink{New/Spanning/MainTerm/FillingLevel}{L527-L545}{fitted dimension},
\Slink{New/Spanning/Frames/QuadricPlancherel}{L339-L413}{translated frequency},
\Slink{New/Spanning/Frames/Gains}{L918-L947}{section bound}.

\paragraph{The Fourier operator on two quadric fibres.}
Let the two orbit vectors lie in \(a_1^{-1}R^r\) and \(a_2^{-1}R^r\),
where \(a_1,a_2\in R\cap A^\times\) are self-adjoint. Equip both
fibres with their original orbit measures. For \(\eta\in A^\times\) put
\[
 B_0=|a_1a_2|^{-1},\qquad
 D'=[R:R\cap(\eta/(a_1a_2))^{-1}R].
\]
In the scaled variables \(a_1v,a_2w\) the character
\(\psi(\eta h(v,w))\) factors through the paired residue classes
of frequency \(\eta/(a_1a_2)\). Their character matrix has norm
\((D')^{r/2}\) by orthogonality. In the original variables each class
on the \(i\)-th fibre has mass at most
\(\zeta_R(m)(|a_i|D')^{1-r}\) by the translated-box estimate on
p.~\pageref{residue-classes30}. Cauchy--Schwarz on the classes then
bounds the operator norm by
\[
     \zeta_R(m)\,B_0^{1/2}(B_0/D')^{(r-2)/2}.
\]
Since \(D'\ge|\eta/(a_1a_2)|\), one has \(B_0/D'\le I(\eta)\).
The other Fourier estimate, for unequal last entries, uses
\eqref{heis-section31}. We now apply both estimates for all nonempty
tuples, including those with one entry.
\Slink{New/Spanning/Frames/Gains}{L64-L151}{Gram character on two orbits},
\Slink{New/Spanning/Frames/Gains}{L489-L566}{supports of the two orbit vectors}.

\paragraph{Integral minors for tuples of arbitrary length.}\label{head-geometry32}
Fix \(1\le j\le\varrho\). Write \(P_a=\prod_{i=0}^a p_i\),
\(Q_a=\prod_{i=0}^a q_i\), and \(P_{-1}=Q_{-1}=1\).
If \(z,w_p^{-1}z\) are near at \(j\), choose \(s,u\in Q_j\) with
\(sz,uw_p^{-1}z\in K\). In the integral matrix
\(S=s w_p u^{-1}=(sz)(uw_p^{-1}z)^{-1}\), take columns
\(e_0,\ldots,e_a\) and rows \(e_0^*,\ldots,e_{a-1}^*,i\), \(a<j\).
Their determinant is \(P_a(s e_a^*)_i\). Indeed \(u^{-1}\) acts on
these columns by an upper unitriangular matrix; \(w_p e_b=p_b e_b^*\);
and the first \(a\) selected rows of the resulting dual columns of
\(s\) are lower unitriangular followed by a zero last column.
Choosing \(i=e_a^*\) gives \(P_a\in R\); allowing every \(i\) gives
\(P_a z^{-1}e_a^*\in R^r\) since \((sz)^{-1}\) is integral.
Nonzero pivots give these two nearness conditions at \(y\) for \(p\)
and at \(yx\) for \(q\), since all later successive flag subgroups fix the first
\(j\) pairs and commute with the two Weyl elements. Thus all cumulative
products are integral on the nonzero support, even when individual
entries have poles.
\Slink{New/Spanning/Frames/TwoGauges}{L203-L296}{Integral minor},
\Slink{New/Spanning/Frames/FiniteDepth}{L221-L261}{both head supports}.

Set \(b_p=\prod_{a<j}P_a,\ b_q=\prod_{a<j}Q_a\) and
\(\alpha=g\overline{b_pb_q}\,b_pb_q,\ \Lambda=2/|\alpha|\).
Each \(P_a\) divides \(b_p\) in \(R\), so \(\alpha\) clears \(p_a\)
and \(p_a^{-1}\), ratios of successive cumulative products.
The same holds for \(q\), their conjugates and the inverse level.
To center the two supports, factor the boxing element \(s=t n_0\)
with \(t\) fixing the first \(j\) hyperbolic pairs and \(n_0\) in their
flag unipotent group. This factors off the induced isometry on the
middle quotient. Put \(U=t n_0t^{-1}\), so \(U(tz)=sz\).
Apply the minor just proved to \(tz,w_p^{-1}tz\), using \(U\)
as the boxing element. In the decomposition into the first isotropic
span, its middle space and its dual, write
\[
 U=\begin{pmatrix}A&B&C\\0&1&D\\0&0&E\end{pmatrix}.
\]
The last \(j\) columns \(Ue_a^*\) are integral after multiplication
by \(\alpha\). The block \(E\) is lower unitriangular, hence
\(\alpha^{j-1}E^{-1}\) is integral by the finite geometric sum.
Unitarity gives \(A=(E^{-1})^*\) and \(B=-A D^*H_{\rm mid}\).
Consequently \(\alpha^j U\) and its Hermitian adjoint
\(\alpha^j U^{-1}\) are integral. Thus \(tz\) has size \(j\),
and \(tw_p^{-1}z=w_p^{-1}tz\) has size \(j+1\).
Projecting a boxed next-frame column onto the middle space gives the
same two sizes for the supported orbit vectors: the next flag
unipotent changes that column only by the earlier isotropic span.
\Slink{New/Spanning/Frames/Depth}{L752-L778}{Common translate},
\Slink{New/Spanning/Frames/Correlations}{L398-L420}{projection of the orbit column}.

At every active pair with the translated nearness conditions,
\(c_a=gP_aQ_a\) is a stable reading for \(a<j\): the identical lifts
\(c_a e_a^*\) have both readings in \(g R^r\) by the minor formula.
Thus \(|d_a|\ge |c_a|\) for the stable generators.
The descent on p.~\pageref{matrix-descent31} bounds the position index by
\[
 I_x\le\prod_{a<\varrho}|d_a|^{-2}
 \le(\Lambda/2)^{2j}\prod_{j\le a<\varrho}|d_a|^{-2}.
\]
Here \(\prod_{a<j}|c_a|=|g|^j|b_pb_q|\ge(2/\Lambda)^j\).
If \(j<\varrho\) and \(I_x>\Lambda^{4j}\), a remaining stage has
depth at least \(I_x^{1/(4(\varrho-j))}\). For \(j=\varrho\) the
empty product gives \(I_x\le(\Lambda/2)^{2\varrho}\) throughout the
contributing support.
\Slink{New/Spanning/Frames/FiniteDepth}{L469-L545}{Depth after the head}.

\paragraph{Transport of all earlier depth weights.}\label{early-weights32}
Fix the position \(x\) and an integral self-adjoint scale \(\alpha\)
adapted to \(p\): \(\alpha/\prod_{b<l}p_b\in R\) for \(0\le l\le j\).
Set \(\Lambda=2/|\alpha|\), \(w_l=\mathrm{weylElem}(l,p)\),
\(h_l(z)=\prod_{b<l}\mathrm{depth}_b(z,x)^{-s}\), and
\(m_l(z)={\bf1}_{\mathrm{near}_l}(z)/h_l(z)\).
Write \(\eta_a\) for the original Haar measure on \(N_a\),
\(\eta_{<l}\) for Haar on \(U_{<l}\) in the successive Heisenberg
coordinates, and \(\vartheta_l\) for the descending product of the
orbit measures of stages \(0,\ldots,l-1\).
The lower point has measure \(\mu_l=\eta_{<l}*\vartheta_l\).
Put \(C=\Lambda^{10^6n^3}\) and
\(D_l=\prod_{a<l}\Delta_a(p_a^{-1})\), where
\(\Delta_a(t)=|t|^{r_a+1/2}\), \(r_a=k+1+2(\varrho-a-1)\).
For \(l\le b\), \(b_0\ge0\) measurable, left \(Q_b\)-invariant and
supported on points near at \(b\), and any \(\sigma\)-finite measure \(\nu'\),
\begin{equation}\label{transport32}
 \int b_0(z)m_l(w_l^{\pm1}z)\,d(\eta_{<l}*\nu')(z)
       \le C D_l\int b_0(z)\,d\nu'(z).
\end{equation}

Here is the calculation with an earlier unipotent \(\nu\in U_{<a}\)
still present. Let \(k_0\in K,\ u\in N_a\) and suppose
\(\gamma w_{a+1}u\nu k_0\in K\) for \(\gamma\in Q_{a+1}\). Write
\(T=(\gamma w_{a+1}u\nu)^{-1}\), which is integral. Its columns on
\(e_0,\ldots,e_a\) are those of
\(((u\nu)^{-1}e_b^*\bar p_b)_{b\le a}\) times an upper unitriangular
matrix, since \(\gamma^{-1} e_b-e_b\in\langle e_c:c<b\rangle\).
Take rows \(e_0^*,\ldots,e_{a-1}^*,t\). The dual block of
\((u\nu)^{-1}\) is lower unitriangular in this ordering. The minor
is therefore \((\prod_{b\le a}\bar p_b)((u\nu)^{-1}e_a^*)_t\),
also for a repeated row, when both sides vanish. The tuple condition
and projection off the earlier pairs give
\[
       z'=\bar p_a u^{-1}e_a^*\in\alpha^{-1}R^r,
\]
since \(\nu^{-1}\) acts trivially on
\(\langle e_b:b<a\rangle^\perp/\langle e_b:b<a\rangle\).
\Slink{New/Spanning/Frames/TwoGauges}{L209-L274}{Leading-column minor},
\Slink{New/Spanning/Frames/QuadricVolumes}{L449-L515}{projection to the section}.

In the common summand at \(k_0,k_0x\), impose the \(a\) extra equations
\((\nu\iota v)_{e_b}=0\) for \(b<a\). These are among the allowed
\(\varrho\) rows in the common-content calculation.
Transport the resulting vectors by \(w_{a+1}u\nu\). Their two
readings are integral and level-congruent. Their earlier dual
coordinates vanish by the extra equations, so they are stable at
stage \(a\). Their products with \(e_a\) give the common-content
majorant \(\mathrm{depth}_a\le\phi(z'_{X'})\), by the same projection.
In \(u=(\omega,\gamma_0)\), change the middle variable to
\(-\bar p_a\omega\), which contributes \(|p_a|^{-r_a}\).
On its box \(\alpha^{-1}R^{r_a}\), the integral of \(\phi^s\)
is at most \(2|\alpha|^{-(r_a-s)}\) by the scaled content moment on
\(X'\) and ordinary volume on the complement. At fixed middle
coordinate the skew parameters have differences in
\(\bar p_a^{-1}\alpha^{-1}R\), so their mass is at most
\(|p_a\alpha|^{-1/2}\) by the trace-one decomposition used for
\eqref{heis-section31}. The resulting integral of
\({\bf1}_{\mathrm{near}_{a+1}}\mathrm{depth}_a^s\) contributes at most
\(\Delta_a(p_a^{-1})\Lambda^{200n}\) since \(r_a-s+1<200n\).
\Slink{New/Spanning/Frames/Depth}{L315-L375}{Common rows and section Haar}.

The already read factor \(m_a(w_a\nu k_0)\) is constant in this
integration: the Weyl element at the new stage and \(u\) fix the earlier
pairs, commute with \(w_a\), and preserve the weight and the near cut
of length \(a\). On the new near set \(m_{a+1}=m_a\,\mathrm{depth}_a^s\).
Iterating the preceding estimate gives \(D_l\Lambda^{200nl}\le C D_l\).
For an outer point near at \(l\), rebox by \(s_0u_0\in Q_l\), with
\(u_0\in U_{<l}\) and \(s_0\) fixing the first \(l\) pairs.
Right translation by \(u_0\) preserves \(\eta_{<l}\); conjugation by
\(s_0\) has vector determinant of modulus one and fixes each skew
coordinate. It also commutes with \(w_l\). This proves the same
bound at every such point. Pulling \(b_0\) through the unipotent
integral proves \eqref{transport32}. For \(w_l^{-1}\) conjugate every
parameter, which keeps its modulus.
\Slink{New/Spanning/Frames/Depth}{L382-L482}{Iteration and reboxing}.

In particular at the second stage the full modulus is
\(D_2=\Delta_0(p_0^{-1})\Delta_1(p_1^{-1})\).
The earlier factor occurs in both uses of the transport inequality below.
\Slink{New/Spanning/Frames/Levels}{L705-L725}{Partial measure},
\Slink{New/Spanning/Frames/Levels}{L817-L840}{Weyl transport},
\Slink{New/Spanning/Frames/Gains}{L693-L779}{earlier inverse weight},
\Slink{New/Spanning/Frames/Gains}{L789-L854}{crossed sections}.

\paragraph{The signed integral and both squared norms at each stage.}\label{all-section32}
Fix \(1\le j=i+1\le\varrho\), a position \(x\), and a scale \(\alpha\) adapted to the parameters with loss \(\Lambda\). Write \(w_a=w_{p,<a}\) and
\(d=w_{q,<j}^{-1}w_j\). Set \(P=p_i,\ Q=q_i\),
\(r_i=k+1+2(\varrho-i-1)\), \(X=\dim_A X'\),
\(\Delta_a(u)=|u|^{r_a+1/2}\), \(D_a=\prod_{l<a}\Delta_l(p_l^{-1})\),
and \(C=\Lambda^{10^6n^3}\). Use the untwisted and \(d\)-twisted
correlations \(C_l^1,C_l^2\) of the same \(W_Z\). For kernel \(b=1,2\)
let \(E_a^b\) be the sum defining \(\mathcal N(x)\) above restricted to
\(l\ge a\), with \(C_{l+1}^b\) in place of \(P_{l+1}\).
Write \(B_b(u)\) for the sum from \(j\) with the first \(j\)
orbit variables held fixed at their product \(u\). Integrating \(B_b\)
over those variables gives \(E_j^b\).

On the Heisenberg group \(N_i\), all earlier hyperbolic pairs are
fixed. In its middle space of rank \(r_i\), the section and the
next orbit vector are \(y'=\bar P\nu^{-1}e_i^*
=\bar P(e_i^*-\omega+c e_i)\) and \(y=\sigma^{-1}f_j\).
The latter is orthogonal to \(e_i,e_i^*\).
Only the adjacent entry \(-h(\omega,y)\) of the conjugated
Heisenberg element contributes to the difference of simple-root
sums. The ratio \(d\) multiplies this entry by \(P/Q\); the earlier
entries give zero. Thus at \(\xi=g^{-1}(P^{-1}-Q^{-1})\in A^\times\),
\[
 C_j^2(\nu a,\nu a')=\int\psi(-\xi h(y',y))\,
                C_{j+1}^2(\sigma a,\sigma a')\,d\theta_j(\sigma).
\]
The superscript \(2\) labels the twisted kernel. The phase is integrated
before taking absolute values.
\Slink{New/Spanning/Frames/Gains}{L855-L916}{Section identity}.

Here the proof of \eqref{heis-section31} works on \(N_i\) with its
original Haar measure. To check the support, only \(\nu\) with both
\(w_j\nu a\) and \(\nu a\) near at \(j\) contribute. The common
change of coordinates gives \(s_\nu\in G_j\) with \(s_\nu\nu a\)
of size \(99n^2\), and the parameter \(P\) has size at most \(10n\).
Choose one such \(\nu_0\) and \(s=s_{\nu_0}\).
The column \((s\nu_0\nu^{-1}s^{-1}-1)e_i^*\) equals the
\(e_i^*\)-column of \((s\nu_0a)(s_\nu\nu a)^{-1}-1\),
since \(s,s_\nu\) fix that column. It has size at most \(198n^2+6\).
After multiplying by \(P\) it has size at most \(999n^2\).
Projecting the supported next vector off the first \(j\) pairs in
these same coordinates bounds \(sy\) by size \(99n^2+6\).
In \(\nu=s^{-1}\nu(P^{-1}v,\gamma)s\nu_0\), the vector Jacobian and
skew-volume bound of \eqref{heis-section31} give \(\Delta_i(P^{-1})\);
the effective Fourier scalar \(\xi P/\bar P\) has product modulus \(|\xi|\).
The same free-coordinate Plancherel estimate applies since
\(X+1\le r_i\le r_0,\ r_i-X<99n\). With
\(\phi_2(a)=|C_j^2(a,ax)|\), and \(B_2(a)\) the sum of weighted
squares from stage \(j\), this proves
\[
 \int_{\{w_j\nu a\ {\rm near}_j\}}\!\phi_2(\nu a)^2\,d\nu
 \le I(\xi)^X\Delta_i(P^{-1}) C\, B_2(a)/h_j(a).
\]
Here \(h_a\) denotes the positive depth weight of length \(a\).
At \(j=\varrho\), \(f_j=z\) has norm \(-N\). The orbit measure
is the prescribed measure at this value of the middle form. Its lattice
is unimodular since the first \(j\) hyperbolic planes split integrally
from the unimodular full lattice. The translated-box estimate uses the
reserved block and holds at every fibre value, including \(-N\).
\Slink{New/Spanning/Frames/Gains}{L613-L690}{Section support and Jacobian},
\Slink{New/Spanning/MainTerm/FillingLevel}{L460-L471}{integral lattice isometry},
\Slink{New/Spanning/Frames/TopFloor}{L146-L158}{last orbit vector}.

Write \(v_a={\bf1}_{\mathrm{near}_a}/h_a\), \(\mu_j\) for the full
measure below the tuple, and \(\Theta_j\) for the product of the first
\(j\) orbit measures in descending order. The squared correlations with their depth weights, and hence
their sums \(B_b\), are invariant under \(Q_j\) on the indicated
supports. Its unipotent part changes the correlation by a unit
character, and its isometry part preserves the orbit integral.
For a left \(G_j\)-invariant test, changing \(u\) to \(w_j^{\pm1}u\)
preserves the lower integral: disintegrate Haar measure over \(G_j\),
which commutes with \(w_j\). Thus \eqref{transport32} applies on both
sides, with cost \(CD_a\) at length \(a\).
\Slink{New/Spanning/Frames/OneFrame}{L106-L171}{Invariance of the weighted squares},
\Slink{New/Spanning/Frames/Levels}{L817-L840}{Weyl change of variables}.
For the Gram character choose \(\eta\) as on
p.~\pageref{frequency-budget31}, and first suppose \(I(\eta)<1\). On the two supported orbits the Gram entry has size
at most \(200n^2\). The two-box estimate applied with
box exponents \(60n^2+6,99n^2+6\) bounds the squared signed pivot by
\(C I(\eta)^X [B_1v_j](u)[B_2v_j](w_j^{-1}u)\).
Indeed the orbit
rank minus two is at least \(X\) and the box prefactor is at most
\(4\Lambda^{159n^2+12}\le C\).
Cross the inverse weights between the two factors in Cauchy--Schwarz.
Both integrals incur \(CD_j\), and
\(\int B_1d\Theta_j\le E_0^1,\ \int B_2d\Theta_j=E_j^2\),
by the definitions of the three sums.
\Slink{New/Spanning/Frames/Gains}{L64-L151}{Crossed Gram integrals},
\Slink{New/Spanning/Frames/Gains}{L489-L546}{Gram phase on the support}.

For unequal last entries put \(\phi_1(u)=|C_j^1(u,ux)|\).
The integrand has modulus \(\phi_1(u)\phi_2(w_j^{-1}u)\).
On common support use the squared Cauchy--Schwarz factors
\[
 h_i(u)\phi_1(u)^2\,v_j(w_j^{-1}u),\qquad
 {\bf1}_{\mathrm{near}_j}(u)\,[h_j\phi_2^2](w_j^{-1}u)
                                      v_i(w_iw_j^{-1}u).
\]
Their product is the square of the integrand: \(w_i w_j^{-1}\) is the
single last Weyl inverse, which fixes the earlier depth readings.
The first integral is bounded by \(CD_j\int h_i\phi_1^2\,d\Theta_j\).
In the second translate by \(w_j\), then integrate \(N_i\) first.
Both \(h_j\) and \(v_i(w_i\,\cdot)\) are constant on its fibres.
The displayed section bound cancels \(h_j\) and leaves
\(I(\xi)^X\Delta_i(P^{-1})C\,B_2(a)v_i(w_i a)\).
The \(i\) earlier Heisenberg integrations cost \(CD_i\);
the remaining integral is \(E_j^2\).
Finally \(\int h_i\phi_1^2\,d\Theta_j\) is one summand of \(E_0^1\).
Because \(\Delta_i(P^{-1})D_i=D_j\), the squared position integrand
in both branches is bounded, whenever \(I(\eta)<1\), by
\[
       I(\eta)^X\, C^3D_j^2 E_0^1 E_j^2 .
\]
In the unequal-entry branch \(\eta=\xi\). The bound by the absolute
pivot majorant applies for all frequencies. The comparison at the
last \emph{entry}, of length \(\varrho+1\), is a separate statement.
\Slink{New/Spanning/Frames/Gains}{L693-L773}{Earlier weights after section integration},
\Slink{New/Spanning/Frames/Gains}{L775-L854}{two modulus products},
\Slink{New/Spanning/Frames/Gains}{L943-L1003}{normalized position bound}.

\paragraph{Uniform summation over positions.}\label{general-shell32}
Fix \(1\le j\le\varrho\), put \(t=k-n^7\), \(r=t+12\),
\(L=50000n^2+m\), and write \(\mathcal P_x=C^3D_j^2 E_0^1E_j^2\)
for the product obtained above. The density of the tuples is
\(\kappa_j=\prod_{a<j}|p_aq_a|^{r_a/2}\).
For the exact denominator ideal \(J=(c)\) of \((x-1)/g\), let \(S_J\)
be its contributing shell and \(I=[R:J]\). The shell lies in the
position ball of scale \(c\bar c\), with loss \(\Lambda'=2I^2\). We claim
\begin{equation*}
 \kappa_j\int_{S_J}\sqrt{\mathcal P_x}\,dx
 \le \operatorname{mass}_{\rm rel}(Z)\,
       \Lambda^{1500000n^3+1}(\Lambda')^{25000n^2}.
 \tag{S}\label{two-shell31}
\end{equation*}
Let \(\Pi\) be the squared pairing norm on the two quotient variables,
and \(U\) the unipotent level volume. The one-frame bound, starting at
zero for the first kernel and at \(j\) for the second, gives
\[
 \int_{S_J}E_0^1\le U(\Lambda')^{25000n^2}\Pi,\qquad
 \int_{S_J}E_j^2\le U(\Lambda')^{25000n^2}\Pi
                   \prod_{a<j}|p_a/q_a|^{r_a+1}.
\]
Indeed \(d=w_q^{-1}w_p\) commutes with all stage groups from \(j\)
onwards. The orbit measures, the simple-root characters and the depth
weights are therefore the same in both iterations. The earlier
unipotents contribute unit characters to the second kernel. In its
terminal integral, translation by \(d\) on the second quotient
variable replaces the \(a\)-th Weyl parameter by
\(c_a=(p_a/q_a)c'_a\). Its measure \(|c_a|^{r_a}dc_a\) gives the
factor displayed above. Cauchy--Schwarz in \(x\) now leaves
\[
 \kappa_j^2 D_j^2\prod_{a<j}|p_a/q_a|^{r_a+1}
       =\prod_{a<j}|q_a|^{-1}=|Q_{j-1}|^{-1}\le\Lambda^2 ,
\]
since \(\alpha/Q_{j-1}\in R\). As \(U\Pi\le\operatorname{mass}_{\rm rel}(Z)\)
and \(C^{3/2}=\Lambda^{1500000n^3}\), this proves (S).
\Slink{New/Spanning/Frames/Levels}{L539-L593}{Weyl quotient measures},
\Slink{New/Spanning/Frames/OneFrame}{L499-L536}{character above the prescribed tuple},
\Slink{New/Spanning/Frames/OneFrame}{L665-L765}{integrated energies and density}.

Let \(F(x)\) be the integral over the lower point of the modulus of
the signed double orbit integral, and put \(V=\zeta_R(m)\). Let \(A(x)\) place the absolute values
inside that double integral as well.
The two branches give \(F(x)\le e^s\sqrt{\mathcal P_x}\) for
\(e=\min(1,\sqrt{I(\eta)})<1\); for \(e=1\) use
\(F\le A\le V\sqrt{\mathcal P_x}\), \(1\le V\le2\).
Indeed in the unit gauge the integral orbit lies in the unit-coordinate
box after reboxing. Fix its coordinates outside the reserved
orthonormal block. The remaining norm-fibre mass is at most \(\zeta_R(m)\)
at every shifted norm, and the fixed coordinates range over boxes of
volume one. This includes the final norm \(-N\).
\Slink{New/Spanning/Frames/QuadricPlancherel}{L101-L118}{Floor mass from the coordinate box}.
For \(j<\varrho\) and \(I>\Lambda^{4j}\), put
\(d_*=I^{1/(4(\varrho-j))}\). The minor calculation forces a depth
\(\ge d_*\) on some stage \(a\ge j\) at every active pair with both
translated frames near. A nonzero second pivot forces this nearness
throughout the first pivot's flag subgroup orbit. Stop at the first stage \(a\ge j\) where the depth is at least
\(d_*\), and apply Cauchy--Schwarz there. The inverse weight at step \(a+1\), integrated from step \(j\),
is at most \(4^{a-j+1}/h_j(u)\) by (P). The squared first pivot is
therefore bounded by \(C d_*^{-s}B_1(u)/h_j(u)\), with
\(\varrho^2 4^\varrho\le C\). Bound the second squared pivot by
\(V B_2(w_j^{-1}u)/h_j(w_j^{-1}u)\). Applying
\eqref{transport32} in the two orientations gives
\[
 A(x)\le V I^{-s/(8(\varrho-j))}\sqrt{\mathcal P_x}.
\]
For \(j=\varrho\), the majorant vanishes when \(I>\Lambda^{4j}\)
by the empty product of remaining depths.

Since \(s-r\ge9\cdot10^7n^4\ge 8\varrho L\), interpolation with
weights \(r/s\) and \(1-r/s\) leaves \(I^{-L}\) on the large shells.
On the other shells insert \(1\le\Lambda^{4jL}I^{-L}\).
After (S) the sum contributes at most \(\sum_J [R:J]^{-m}\le2\);
\(4jL+1500000n^3+25000n^2+3\le10^9n^4\).
Thus \(\kappa_j\int F\le \operatorname{mass}_{\rm rel}(Z)e^{t+12}\Lambda^{10^9n^4}\).
The same argument with \(e=1\) gives absolute integrability of the majorant.

\paragraph{The frequency denominator.}\label{frequency-budget31}
Write \(D=D(\xi)=[R:R\cap\xi^{-1}R]\),
\(\beta=\alpha^{200n^2}\), and \(B=|\beta|^{-1}\).
In the Gram case \(\beta h(v,w)\in R\) on the support. At each place
take \(\eta_v=\xi_v\) if \(v(\xi_v)\le v(\beta_v)\), and
\(\eta_v=\beta_v\) otherwise. Then \(\eta-\xi\in\beta R\), so the
character is unchanged. With \(q_v\) the residue cardinality,
\[
 I(\eta)=D^{-1}\prod_v q_v^{\min(\max(v(\xi_v),0),v(\beta_v))}
                  \le\min(I(\xi),B/D).
\]
For unequal last entries take \(\eta=\xi\). Here
\(\alpha^2\xi=\alpha^2g^{-1}(p_{j-1}^{-1}-q_{j-1}^{-1})\in R\),
so \(D\le B\). In either case
\(e^{t+12}=\min(1,I(\eta))^{(t+12)/2}
       \le I(\xi)^{t/2}(B/D)^6\).
\Slink{New/Spanning/Frames/FiniteShells}{L375-L457}{The frequency on the support}.
Finally \(H_j(p)=I(b_p)^{n^6/2}\) on the nonzero support, with the
same formula for \(q\), and
\(\Lambda=(2/|g|)(I(b_p)I(b_q))^2\).
Thus \(\Lambda^{10^9n^4}B^6\le(2/|g|)^{n^6} H_j(p)H_j(q)\),
since \(4(10^9n^4+1200n^2)\le n^6\). For the prescribed level,
\(|g|^{-1}=M^{2f}\) and \(M\le b^{23}\), whence
\((2/|g|)^{n^6}\le b^{(1+46f)n^6}\le b^{n^9 f}\).
If a cumulative product is nonintegral, the corresponding support
is empty by the minor calculation on p.~\pageref{head-geometry32}.
This proves \eqref{nonzero-frequency30} with \(D^{-6}\) for
\(1\le j\le\varrho\). The same shell summation covers \(j=1\).
\Slink{New/Spanning/Frames/FiniteShells}{L265-L340}{Shell interpolation and integrability},
\Slink{New/Spanning/Frames/FiniteShells}{L461-L558}{frequency and tuple factors}.

\paragraph{Recursion at a finite place.}\label{floor-recursion32}
Write \(p[c]\) for the tuple with entry \(j\) set to \(c\), using the
prescribed unit extension on the Haar-null complement of \(A^\times\).
For \(j<\varrho\), and any measurable \(|\phi|\le1\),
\[
 \int_A\phi(c)\mathcal I_{j+1}(p[c],q[c];1)\,dc
   =\mathcal I_j(p,q;\phi(\mathrm{Gram}_{jj})).
\]
To see the measure, expand both partial correlations at stage \(j\)
with orbit variables \(\sigma,\tau\) and lower point \(u\).
In the second orbit make the substitution
\(\tau=w_j(c)^{-1}n\sigma\), where here \(w_j(c)\) acts on the
single \(j\)-th plane. In this chart the measure is
\(|c|^{r_j} dc\,d\eta_j(n)\). Right translation by \(\sigma\) is
valid on this integrand: as a test of \(\tau\) it is left invariant
by \(Q_{j+1}\cap G_j\), and the orbit measure on those tests is
right \(G_j\)-invariant. Indeed the Gram reading is unchanged under
that left action, and the simultaneous unipotent phases in the
second correlation cancel there since the earlier Weyl ratio commutes
with \(G_j\). The new lower point \(n\sigma u\) has precisely measure
\(\eta_j*\theta_j*\mu_j=\mu_{j+1}\). The weight reads
\(\phi(h(f_j,\sigma\tau^{-1}f_j))=\phi(c)\);
the common entry cancels out of the Weyl ratio and multiplies
\(\kappa_j\) by \(|c|^{r_j}\). These identities give the displayed
formula. The integral of the absolute double-pivot integrand is
bounded by the integrable majorant just proved, so Fubini applies.
\Slink{New/Spanning/Frames/Densities}{L547-L615}{Orbit substitution and invariance},
\Slink{New/Spanning/Frames/Densities}{L643-L707}{descent with common entry}.

\paragraph{The Gram matrix of the last parameter.}\label{top-terminal32}
Let \(G_\varrho\) fix all the hyperbolic planes, \(z=f_\varrho\)
have norm \(-N\), and \(H\subset G_\varrho\) fix \(z\). Use the
prescribed Haar measure \(d\lambda\) on \(G_\varrho\) and the factorization
\(d\lambda=d\eta_H*d\theta_\varrho\).
For \(W=W_Z\) and \(\ell\in G_\varrho\) put
\[
 T_p(\ell)_{ab}=\kappa_\varrho(p,1)
 \int_G W(y)_a\,\overline{W(\ell w_p^{-1}y)_b}\,dy .
\]
Here \(a,b\) range over the original level cosets. For \(e=\ell^{-1}z\)
let \(\Phi_{pq}(e)=\int_H\langle T_p(h\ell),T_q(h\ell)\rangle\,dh\),
with value zero off the orbit. The definition is independent of the
lift by right invariance of \(dh\). The compactness and continuity
details appear below. The last stage identity with
\(\omega_\xi(y)=\psi(\xi h(z,yz))\) is
\[
 \mathcal I_\varrho(p,q;\omega_\xi)
 =\int_{G_\varrho}\omega_\xi(\ell^{-1})
                   \langle T_p(\ell),T_q(\ell)\rangle\,d\lambda(\ell)
 =\int\psi(\xi h(z,e))\Phi_{pq}(e)\,d\theta_{\rm quad}(e).
\]
For the first equality expand the two tensors and contract their coset
indices. In the two integration variables put \(y_2=y_1x\), then
disintegrate \(y_1=s u\), with \(s=h_1\sigma\) in the top group
and \(u\) in the lower measure \(\mu_\varrho\). In the \(\ell\)
integral substitute \(\ell=a s^{-1}\), \(a=h_2\tau\);
this uses right invariance of top-group Haar. The four vectors have
arguments \(su,sux,a w_p^{-1}u,a w_q^{-1}ux\). Their two contracted
inner products have opposite order, as in the original signed pivot.
The phase is \(\omega_\xi(\sigma\tau^{-1})\) because both \(h_i\)
fix \(z\). The product of the two scalar densities is exactly
\(\kappa_\varrho(p,q)\). This is the expanded definition of
\(\mathcal I_\varrho\). The second equality disintegrates \(h\ell\)
over \(e=\ell^{-1}z\) in these same measures.
\Slink{New/Spanning/Frames/TopCorrelation}{L251-L263}{Normalized tensor},
\Slink{New/Spanning/Frames/TopCorrelation}{L592-L669}{changes of variables},
\Slink{New/Spanning/Frames/TopFloor}{L460-L510}{terminal orbit}.

Take the specified \(\pi=\pi_N|_T\) with \(\pi\bar\pi=N\).
Put \(t=h(z,e)\); then \(e=x-tz/N\), \(x\perp z\), and
\(h(x,x)=t\bar t/N-N\). Write \(d\mu_t\) for the prescribed
norm-fibre measure at this value (its skew index includes \(\delta\)).
In the coordinates \(X_0\oplus A(z/\pi)\) the final line has norm
\(-1\); the coordinate along it is \(-t/\bar\pi\).
This basis has the same volume as the basis adapted to the flag: their Gram
determinants have unit modulus, so their change of basis has modulus
one. The change from \(t\) therefore contributes \(|\pi|^{-1}\).
The remaining measure is \(d\mu_t\). Indeed, solve the norm equation
in a hyperbolic pair of \(X_0\); after fixing the last coordinate the
same pair, chart and skew measure define the sphere at the shifted
norm. Equivalently, disintegrate ambient Haar in the norm variable
in these coordinates and use continuity of compact-test integrals
to evaluate at \(-N\). This proves
\[
 J_{\rm last}(p[t],q[t])=|\pi|^{-1}\int\Phi_{pq}(x-tz/N)\,d\mu_t(x),
 \quad
 \int_A\psi(\xi t) J_{\rm last}(p[t],q[t])\,dt
      =\mathcal I_\varrho(p,q;\omega_\xi).
\]
At a common \(t\) any finite linear combination of tuples has quadratic
form
\[
 |\pi|^{-1}\iint\Big\|\sum_p c_p T_p(h\ell_x)\Big\|^2\,dh\,d\mu_t(x),
 \qquad \ell_x^{-1}z=x-tz/N
\]
with zero integrand off the orbit. This proves positivity
for the last-entry matrix; division by \(\operatorname{mass}_{\rm rel}(Z)>0\)
preserves it.
\Slink{New/Spanning/Frames/FiberMeasures}{L413-L495}{Last-coordinate Haar factor},
\Slink{New/Spanning/Frames/TopFloor}{L522-L593}{terminal Fourier identity},
\Slink{New/Spanning/MainTerm/FiniteSieveSystem}{L244-L263}{positivity at a common entry}.

\paragraph{Support and continuity of the terminal density.}\label{top-support32}
Write \(G_\varrho\) for the fixer of the hyperbolic pairs, \(z\) for
the last vector, and \(H=(G_\varrho)_z\). Use the tensor \(T_p(l)\)
defined above for \(l\in G_\varrho\).
For \(p'\) near \(p\), the finitely many prefix valuations and
\(\kappa_\varrho(p',1)\) are constant. Choose one scale clearing all
the inverse prefixes and their conjugates in this neighborhood. If the
two factors are nonzero, \(y\in U K\) and \(w_{p'}^{-1}y\) is near at
\(\varrho\), since \(l\in G_\varrho\). In the common-box argument on
p.~\pageref{head-geometry32} take the boxing element in \(U\) itself.
Thus \(y\) belongs to a fixed compact matrix box \(C\) in \(G\).
The same bound holds for \(y'=lw_{p'}^{-1}y\) by interchanging the
two points and conjugating the tuple, since \(l\) commutes with \(w_{p'}\).
Consequently \(l=y'y^{-1}w_{p'}\) stays in a compact set for nearby
tuples. This bounds the support of the individual tensor integrands
before integration. Their boundedness on these compact sets also
justifies Fubini for the expanded tensor pairing above.

There is a single neighborhood of \((p,1)\) such that
\(T_{p'}(ls)=T_p(l)\) for every \(l\in G_\varrho\), \(s\in G_\varrho\)
in that neighborhood. Indeed compactness of \(C\) and openness of
\(K(g)\) imply \(y^{-1}w_p s w_{p'}^{-1}y\in K(g)\) for all \(y\in C\).
Right \(K(g)\)-invariance identifies the two integrands there.
Outside \(C\) both vanish. This gives local constancy jointly in the
tuple and relation with uniformity in the relation.
\Slink{New/Spanning/Frames/TopCorrelation}{L253-L302}{Tensor and congruence invariance},
\Slink{New/Spanning/Frames/TopCorrelation}{L350-L461}{uniform supports and translations}.

The fibre pairing at \(e=l^{-1}z\) integrates
\(\langle T_p(hl),T_q(hl)\rangle\) over \(H\), and is zero off this
orbit. Its support lies in the compact image of the support of the relation.
The orbit map has local sections: over each local fixed field
\(h(e,e)=-N\ne0\); a tangent vector \(ce+v\), \(v\perp e\),
\(c+\bar c=0\), is the value at \(e\) of the skew-adjoint map
sending \(e\) to \(ce+v\) and \(w\perp e\) to
\(-e\,h(v,w)/h(e,e)\). The local-field implicit-function theorem
applies, also on each split pair. Uniform right translations therefore
make the pairing locally constant on the quadric. Extend it to a
compactly supported step function \(\Phi\) on the ambient space:
cover its compact support by finitely many lattice cosets on which
the restriction is constant, take a common refinement and extend by
zero. If invariance under \(H\cap K(g)\) is needed, average the extension
over this compact group; \(W(ky)=W(y)\) there, and in the tensor integral
the substitution \(y\mapsto ky\) gives \(T_p(lk^{-1})=T_p(l)\).
\Slink{New/Spanning/Frames/TopFloor}{L316-L451}{Support, orbit section and step extension}.

This same \(\Phi\) works for all nearby lower tuples by the uniform
tensor identity. In the coordinates \(e=x-tz/N\), \(t=p_\varrho\),
nearby \(t'\) translate the argument by \(-(t'-t)z/N\), an additive
period of \(\Phi\). Only the norm-fibre parameter
\(\delta(t'\bar t'/N-N)\) varies. Its measure is weakly continuous
on compactly supported step tests by the hyperbolic-block
disintegration, including at zero. Since \(x\mapsto x-tz/N\) is a
closed affine embedding, its pullback of \(\Phi\) is such a test.
Multiplication by the fixed factor \(|\pi|^{-1}\) proves joint
continuity of the last-entry density; the definition uses only the
lower entries of \(q\).
\Slink{New/Spanning/Frames/FiberMeasures}{L53-L100}{Norm fibres},
\Slink{New/Spanning/Frames/TopFloor}{L591-L653}{joint continuity}.

For the subgroup \(Z\) chosen for the marked-place bottom estimate,
put
\[
 J_j=\frac{\mathcal I_j(p,q;1)}{\operatorname{mass}_{\rm rel}(Z)}
 \quad(j\le\varrho),\qquad
 J_{\varrho+1}=\frac{J_{\rm last}}{\operatorname{mass}_{\rm rel}(Z)} .
\]
Integration over a common entry gives \(J_j\) at zero frequency.
Equation \eqref{nonzero-frequency30} controls its Fourier transform
and the unequal-entry term. At the top, continuity and positivity
hold for these same tuples. These are the finite sieve hypotheses.
\Slink{New/Spanning/MainTerm/FiniteSieveSystem}{L283-L327}{Assembly on the chosen subgroup}.

\paragraph{The squared norm over a fixed rational column.}\label{fixed-fibre32}
Use \(Y=Z\) for the subgroup just constructed. Fix a left class \(c\), the value
\(t=\langle z,\gamma z\rangle\), and the rational \(X_0\)-part of
\(\gamma z\). Put \(\lambda=(c',\gamma)\) and
\(l_\lambda=(h_c^{-1}\gamma h_{c'})_T^{-1}\). All
\(l_\lambda^{-1}z=e\) are equal. Here \(\gamma\) fixes the hyperbolic
pairs, the class translates are integral off \(T\), the tuples are
units off \(T\), and \(M^{-1}\) is integral there. For each \(\lambda\)
use distinct reductions \(\bar n\) with \(n_T\in Y\). Write
\(\mathcal C=Y/K(g)\), \(v=\mu_G(K(g))\), \(v_H=\mu_H(H\cap K(g))\),
where \(H=(G_\varrho)_z\). Use the measures of the filling datum.

For an open reduction the leading flag minors stay nonzero over \(E\)
because their reductions are nonzero. The open Bruhat decomposition
writes a contributing element \(u w_p\gamma {u'}^{-1}\); its relation
determines \(\gamma\). The norm of its definite column gives
\(|\Phi_v(t)|^2-N^2=N\|(\gamma z)_{X_0,v}\|^2\).
The discriminant condition gives \(t\bar t-N^2\ne0\), so this is
positive at every embedding. We use the classification of
contributing tuples in the finite entry set, with their integral
representatives off \(T\). Distinct blocks give distinct tuples
\((c,c',\bar n,\gamma)\) because these entries recover the relation and reduction.
\Slink{New/Spanning/MainTerm/GlobalToLocal}{L383-L450}{Open-link representatives},
\Slink{New/Spanning/MainTerm/EnergyEstimate}{L636-L677}{application to finite subsums}.

Let \(V_p(l)\in\ell^2(\mathcal C^2)\) be the finite orbital tensor
with its density for the prescribed parameters \(\kappa_p\), \(U_{p,\lambda}\) the orbital
tensor of the cut Bessel function at \((w_p\gamma)_\infty\), and
\(A_{\lambda,\bar n,p}\) the corresponding global coset amplitude.
Suppose \(w=\rho_p\kappa_p\) is independent of \(p\) and
\(R_{pq}=\langle \rho_p U_{p,\lambda},\rho_q U_{q,\lambda}\rangle\)
is common to all \(\lambda\). Then
\begin{equation}\label{fixed-fibre-ineq32}
 v_Hv^2|\mathcal C|\,w^2
 \sum_{\lambda,\bar n}\Big\|\sum_p A_{\lambda,\bar n,p}\Big\|^2
 \ \le\ \Re\sum_{p,q}R_{pq}\,\mathrm{fiberPairing}_Y(p,q;e).
\end{equation}

The measured entry used here, for \(b=[n_T^{-1}a]\), is
\[
     V_p(l_\lambda)_{ab}\,U_{p,\lambda}
          = \kappa_p v\, A_{\lambda,\bar n,p}.
\]
Indeed, put \(x=(h_c^{-1}w_p\gamma h_{c'})_T\).
In the finite orbital integral the supporting \(K(g)\)-cosets,
after right translation by \(b\), are indexed by pairs
\(u,u'\in U/(U\cap K(g))\) with \(u^{-1}xu'\in n_TK(g)\).
Each contributes \(v\chi(u)\overline{\chi(u')}\). The global
unfolding uses the same pairs: unipotent approximation in the two
class lattices supplies representatives integral off \(T\), unique
modulo the respective class unipotents. For tuples integral with
integral inverse off \(T\), the unfolded contributing representatives
are integral there. The congruence at \(T\) is then the entire
reduction condition. Translation in the infinite orbital integral
contributes the same phase by the product character, trivial on the
rational unipotent group. This gives the displayed identity with
one factor of \(v\).
\Slink{New/Spanning/MainTerm/KloostermanSum}{L203-L253}{Finite orbital entry},
\Slink{New/Spanning/MainTerm/GlobalToLocal}{L729-L941}{class representatives, phases, and measured unfolding}.

Write \(d_{ab}(l)=(V_p(l)_{ab})_p\) and
\(\mathcal J(l)=\sum_{ab}d_{ab}(l)^*R\,d_{ab}(l)\).
Every summand is nonnegative. For fixed \(\lambda\), the
\((a,[n_T^{-1}a])\) are distinct as \((a,\bar n)\) vary by
normality of \(K(g)\) in \(Y\) and the definition of reduction.
At such an entry the quadratic form is
\(\|\sum_p V_p(l_\lambda)_{ab}\rho_p U_{p,\lambda}\|^2
=v^2w^2\|\sum_p A_{\lambda,\bar n,p}\|^2\).
Summing the selected entries gives the inner bound by
\(\mathcal J(l_\lambda)\), with the factor \(|\mathcal C|\).

Choose \(l_0\) in the nonempty fibre. In \(H\), the cosets
\((H\cap K(g))l_\lambda l_0^{-1}\) are disjoint.
Indeed coincidence puts the quotient of the two class translates
in the principal level, by integrality off \(T\). The fixed column
and \(t\) determine \(\gamma z\); the rational quotient therefore
lies in the definite stabilizer. The double cosets identify the
right classes, and freeness of the principal level identifies
the two rational elements. On each such coset
\(\mathcal J(h l_0)=\mathcal J(l_\lambda)\) by left
\(H\cap K(g)\)-invariance of the tensor. Right Haar measure gives
each coset mass \(v_H\). Positivity bounds the sum of their
integrals by \(\int_H\mathcal J(h l_0)\,dh\), the right side of
\eqref{fixed-fibre-ineq32} by definition. The empty family contributes
zero. This proves the fixed-fibre inequality given the displayed
common archimedean Gram. Summation over rational columns requires
the separate weighted Siegel estimate.
\Slink{New/Spanning/MainTerm/SiegelTopBound}{L466-L506}{Principal-level separation},
\Slink{New/Spanning/MainTerm/SiegelTopBound}{L551-L705}{fixed-fibre comparison},
\Slink{New/Spanning/Frames/TopFloor}{L203-L279}{Haar integral on the fibre}.

\paragraph{The common Gram on the fixed fibre.}\label{common-arch32}
Suppose \(p_a\) is a unit off \(T\) for \(a<\varrho\) and
\(|\Phi_v(t)|>N\) at every archimedean place, as in the top-stage sum.
Put \(p_\varrho=t\), \(s_{va}=M_v^{2(\varrho-a)}/N\),
\(x_{va}=s_{va}\Phi_v(p_a)\), \(c_v=x_{v\varrho}=\Phi_v(t)/N\), and
\(d_a=k-1+2(\varrho-a)\). Conjugation by the frame scales takes
\((w_p\gamma)_v\) to \(w_{x_v}\gamma_v\), with last frame entry
\(c_v\) for \(\gamma_v\).
\Slink{New/Spanning/MainTerm/FillingLevel}{L148-L170}{Rescaled Weyl element},
\Slink{New/Spanning/MainTerm/EnergyEstimate}{L438-L451}{rescaled last entry}.

At \(v\) use the truncated vector \(F\), with unitary value representation
\(\tau\) on \(\mathbb C^{I_v}\). Write
\(O(g)=\int F(y)F(g^{-1}y)^*\,dy\) in the prescribed Haar measure.
Its entries are absolutely integrable: for the tuples here, simultaneous
nonvanishing puts \(y\) in a bounded closed matrix ball, and \(F\) is
bounded. Let \(a(c_v)\) be the standard boost with last frame entry
\(c_v\). In \(X_0\oplus\mathbb Cz\) the \(z\)-column of \(\gamma_v\)
has last coordinate \(-c_v\) and \(X_0\)-part of squared length
\(|c_v|^2-1\). An \(h\in U(X_0)\) moves the boost column to this
column, and the remaining isometry fixes \(z\). Thus
\(\gamma_v=h\,a(c_v)h'\) with \(h'\in U(X_0)\).
The Weyl elements commute with \(h\). Substituting \(y=hy'\) and using
\(F(hy')=\tau(h)F(y')\) gives, for every tuple on this relation,
\[
 O(w_{x_v}\gamma_v)=\tau(h)\,O(w_{x_v}a(c_v))\,\tau(h').
\]
Both multipliers are unitary and independent of \(p\), so they preserve
all Hilbert--Schmidt inner products. This proves equality of the
cross terms as well as the diagonal terms.
\Slink{Lib/DiscreteSeries/Bruhat/ComplexPlace}{L245-L280}{Boost decomposition},
\Slink{New/Spanning/Frames/Densities}{L313-L335}{compact overlap},
\Slink{New/Spanning/Frames/RealBandLimits}{L125-L156}{local Gram transport}.

Set
\[
 r_{vp}=\frac{\sqrt{c_G}}{|I_v|}(|c_v|^2-1)^{(k-1)/2}
               \prod_{a<\varrho}|x_{va}|^{d_a},
 \qquad \rho_p=\prod_v r_{vp}.
\]
The top local form \(J_{v,n}(x_v(p),x_v(q))\) is the Gram
of \(r_{vp}O(w_{x_v}a(c_v))\) in these coordinates.
The cut vector and Haar measure at infinity are products, so Fubini
identifies \(U_{p,\lambda}\) with the tensor product of the actual
\(O(w_{x_v}\gamma_v)\). Hence
\(R_{pq}=\prod_v J_{v,n}(x_v(p),x_v(q))
 =\langle\rho_pU_{p,\lambda},\rho_qU_{q,\lambda}\rangle\) for
each \(\lambda\). Finally,
\(\kappa_p=\prod_{a<\varrho}|p_a|_T^{d_a/2}\).
The product formula gives
\(|p_a|_T^{1/2}\prod_v|\Phi_v(p_a)|=1\), so the common weight is
\[
 w=\rho_p\kappa_p=
\underbrace{\left(\prod_v\frac{\sqrt{c_G}}{|I_v|}
                   \prod_{a=0}^{\varrho}s_{va}^{d_a}\right)}_{r=\mathrm{normalizingConst}(k-1)}
 \prod_v(|\Phi_v(t)|^2-N^2)^{(k-1)/2}>0 .
\]
The hypotheses on the local model used here are the unitary
equivariance, cut support, and the choice of top form just given.
Construction and lower-stage bounds of that system are separate inputs.
\Slink{New/Spanning/Frames/RealBandLimits}{L705-L726}{Choice of top form},
\Slink{New/Spanning/Bessel/FillingData}{L396-L415}{filling's cut system},
\Slink{New/Spanning/MainTerm/EnergyEstimate}{L368-L407}{weight cancellation},
\Slink{New/Spanning/MainTerm/EnergyEstimate}{L422-L458}{product Gram}.

\paragraph{Summing the rational columns.}\label{column-siegel32}
Keep the filling datum of \eqref{fixed-fibre-ineq32}, with \(T\)
stable under conjugation, \(N^{-1}\) integral off \(T\), and the
lattice basis invertible there over the integers. Set
\[
 \beta=(t\bar t-N^2)/N,\qquad
 G_t=\prod_{\sigma\in\Phi}(|\sigma t|^2-N^2)^{k-1},\qquad
 e_t(y)=y-(t/N)z
\]
in the prescribed lattice basis. Assume \(|\sigma t|>N\) for all
\(\sigma\). For a rational column \(u=(\gamma z)_{X_0}\) the norm
identity is \(u^*u=\beta\). The matrix \(h_c^{-1}\gamma h_{c'}\)
is integral off \(T\). Since \(h_{c'}\) fixes \(z\) and the lattice
basis and its inverse are integral there, its \(z\)-column has integral
definite part \(x=h_c^{-1}u\) there. Its local point is \(e_t(x_T)\).
Count each pair \((c,u)\) once.
Let \(\Psi\ge0\) be the compactly supported, locally constant
extension of the weighted fibre pairing, invariant under
\(H\cap K(g)\), as on p.~\pageref{top-support32}. Such an extension
can be chosen nonnegative since the orbit value is an integral of
squared norms: take the positive part of the real extension before
averaging over \(H\cap K(g)\).

The test on finite adelic vectors is
\(f_t(y)=\mathbf1_{(\widehat{\mathcal O}_E^{\,T})^k}(y^T)\Psi(e_t(y_T))\),
where the indicator tests each coordinate outside \(T\).
It has compact support because \(e_t\) is a closed affine embedding.
The source level preserves integrality off \(T\) and acts through
\(H\cap K(g)\) at \(T\), hence preserves \(f_t\). The source level
is free, so its mass is its class number \(n_X\). Positivity bounds
the sum of the selected columns by the full weighted representation
sum. For \(k\ge3\), the definite one-vector Siegel formula gives the
latter as
\[
 n_X |d_E|^{1/4}\!
 \prod_{\sigma\in\Phi}\frac{\pi^k(\sigma\beta)^{k-1}}{(k-1)!}
 \ \mathrm{dens}(f_t,\beta).
\]
Here the finite phase is \(\psi_f(s(y^*y-\beta)/2)\), the self-adjoint
codifferent has volume one, and
\(V=\operatorname{vol}(\widehat{\mathcal O}_E)=2^f/\sqrt{|d_E|}\),
\(f=|\Phi|\).
\href{https://doi.org/10.1007/BF02391774}{Weil, Acta Math.\ 113, Thm.~5},
\Slink{Lib/SiegelWeil/OneVector/SiegelClassSum}{L650-L684}{one-vector coefficient in these measures}.

For the density bound retain the entire \(T\)-test.
The two factors in the Fourier integral are obtained by splitting
vectors at \(T\) and sending a self-adjoint frequency \(s_T\) to
the skew frequency \(-\delta_E s_T\). The integral vector and skew
frequency boxes at \(T\) both have volume one. With the prescribed
character, integration over increasing frequency boxes is the
average of the norm-fibre integral over shrinking slabs.
Continuity of that integral at \(\delta\beta_T\), with \(\delta\)
the prescribed skew unit, gives the \(T\)-factor
\(I_t=\int\Psi(e_t(y))\,d\nu_{\delta\beta_T}(y)\).
\Slink{New/Spanning/MainTerm/SiegelTopBound}{L112-L223}{Phase and Haar factorization},
\Slink{Lib/SiegelWeil/OneVector/FinitePlaceDensity}{L628-L670}{slab inversion under integrability}.

The factor away from \(T\) is bounded in absolute value by the
integral of the absolute standard-lattice Gauss sum over all
self-adjoint finite frequencies. For frequency \(s\), let \(I\)
be the conductor ideal of \(a\mapsto\psi_f(sa)\) on
\(\widehat{\mathcal O}_E\) and \(q=[\widehat{\mathcal O}_E:I]\).
Squaring and translating the inner integral kills every difference
outside \(I^k\) by character orthogonality. Thus the Gauss sum
is at most \(V^k q^{-k/2}\), uniformly in the constant phase.
Frequencies of conductor \(I\) occupy at most \(q\) codifferent
cosets, one per additive character of the quotient. Hence this
factor is at most \(V^k\zeta_E(m)\), \(m=3\varrho+4\),
since \(k/2\ge m+1\). In the prescribed range
\([E:\mathbb Q]\le2^{2\varrho}\), the Euler product and
\(\zeta(m)-1\le2^{1-m}\) give
\(\log\zeta_E(m)\le2^{-\varrho-3}\le\log(1+2^{-\varrho})\).
The datum gives \(2^{-\varrho}\le b^{-6}\).
Refine a compact step test at \(T\) into finitely many cosets
\(a+m R^k\) with one rational scalar \(m\ne0\).
Writing \(y=a+mu\) changes the quadratic frequency to \(m^2s\).
The cross term is linear in \(u\), so differencing adds only a scalar
of modulus one at each difference. The same conductor bound is
integrable after this fixed rescaling, as required for slab inversion.
\Slink{Lib/SiegelWeil/Mass}{L298-L420}{Gauss estimate by conductor},
\Slink{New/Spanning/MainTerm/SiegelTopBound}{L423-L449}{off-\(T\) and sphere bounds}.

Write \(\pi_T\bar\pi_T=N\) for the chosen level idele at \(T\).
Since \(|\pi_T|^2=|N|_T\) and \(N\) is a unit off \(T\), the
product formula for \(N\) gives \(|\pi_T|=N^{-f}\), and
\(\prod_\sigma(\sigma\beta)^{k-1}=N^{-f(k-1)}G_t\). Thus
\[
 \sum_{(c,u)}\Psi(e_t((h_c^{-1}u)_T))
 \le (1+b^{-6})\,n_X C_{\rm S}\,G_t\,|\pi_T|^{-1} I_t,\qquad
 C_{\rm S}=|d_E|^{1/4}V^k
       \left(\frac{\pi^k}{(k-1)!\,N^k}\right)^f .
\]
All tuples have last entry \(t\), so
\(|\pi_T|^{-1}I_t=\Re\sum_{p,q}R_{pq}J_{\rm last}(p,q)\)
for the unnormalized terminal density by its sphere definition.
\Slink{New/Spanning/MainTerm/SiegelTopBound}{L318-L350}{Product formula},
\Slink{New/Spanning/MainTerm/SiegelTopBound}{L738-L812}{weighted column sum}.

For the mass comparison put \(D=|\bar H||\bar U|^2\), with bars
denoting the integral reductions at \(M\). Integral \(H\) has
mass one and reduction kernel \(H\cap K(g)\), so
\(|\bar H|v_H=1\). The stage volumes multiply to
\(m_U=(M^f)^{-\varrho(2k+2\varrho+1)}=|\bar U|^{-1}\).
The cosets in \(Y\) have mass \(v\), giving
\(\operatorname{mass}_{\rm rel}(Y)=\mu_G(Y)v/m_U^2
=D\,v_H v^2|\mathcal C|\).
Finally \(C_{\rm scaled}=D n_X C_{\rm S}\), since multiplication
of the reduced unipotent and definite groups is bijective onto
the reduced Bessel subgroup. The common Gram calculation gives
\(w=r\sqrt{G_t}\). Summing
\eqref{fixed-fibre-ineq32} and cancelling \(G_t>0\) gives
\[
 r^2\sum_i\Big\|\sum_p A_{i,p}\Big\|^2
 \le (1+b^{-6}) C_{\rm scaled}\,
       \Re\sum_{p,q} R_{pq}
             \frac{J_{\rm last}(p,q)}{\operatorname{mass}_{\rm rel}(Y)} .
\]
The top sum for several \(t\)'s follows by addition. Each inner
sum still pairs tuples with the same last entry.
\Slink{New/Spanning/MainTerm/GlobalToLocal}{L548-L580}{Floor volumes},
\Slink{New/Spanning/MainTerm/SiegelTopBound}{L249-L304}{mass comparison},
\Slink{New/Spanning/MainTerm/SiegelTopBound}{L931-L966}{terminal cancellation}.

\paragraph{The truncated integral at a single infinite place.}\label{real-bottom32}
Write \(m=\varrho=n-1\), \(d\) for the number of value
coordinates, \(e=e_v\) for the formal degree, \(W\) for the full
vector and \(F=W^\flat\). Put \(\rho=b^{6n+2}\), \(t=b^{6r}\), and
\[
 C=\{x:\max_{ij}|(x-I)_{ij}|\le(t\rho^{11n})^{99n}\}.
\]
Let \(c_F=(\operatorname{vol}U(k)/\operatorname{vol}U(r))/(\lambda d)^2\),
where \(d\mu=\lambda\,dg\) is the successive Haar measure. The same quotient
measure comparison gives the factor \(\lambda\) in each copy of
\(K_F(x)=\langle F,R(x)F\rangle_{U\backslash G}\); the two bottom
correlations are conjugate. Thus the normalized absolute integrand is
\(c_F\lambda^3|K_F|^2dg\). The stated Haar comparison gives
\(c_F\lambda^3d^2\le1\).
\Slink{New/Spanning/Frames/RealPlaceGauge}{L493-L570}{Haar and quotient measures},
\Slink{New/Spanning/Frames/RealBandLimits}{L353-L392}{bottom correlations}.

The Schur identity already proved gives \(\|K_W\|_2=d/\sqrt e\).
The existing decay majorant gives
\(\|F-W\|_2\le b^{-r^3f}\sqrt d\): on the support of the difference
the length ratio exceeds \(b\). One can therefore extract \(3r^3f\) powers
from the majorant, whose squared integral is at most \(b^{400r^2}d\).
Since \(\|F\|_2\le\|W\|_2=\sqrt d\), unitarity gives
\(|K_F-K_W|\le2d\,b^{-r^3f}\). On \(C\), the operator norm is at most
\(b^{700nr}\): bound it by \(1+r^2(t\rho^{11n})^{99n}\) and use
\(\rho\le b^{7n}\), \(r\ge10^9n^3\). The preceding Haar packing
bound gives \(e\,\mathrm{vol}(C)\le b^{6300nr^3+99r^2}\).
As \(f\ge4000n\), the triangle inequality in \(L^2(C)\) bounds
the normalized contribution by \((1+b^{-12})^2/e\).
\Slink{New/Spanning/Bessel/CutTailBound}{L103-L132}{matrix ball},
\Slink{New/Spanning/Frames/RealBandLimits}{L423-L473}{exponent budget}.

\paragraph{A lower bound for depth outside the archimedean box.}
Suppose \(\langle F(y),F(yx)\rangle\ne0\).
Choose unipotents \(u,v\) with \(P=uy,\ Q=vyx\) of operator norm at
most \(\rho\). Their inverses have the same norms, since the Gram
matrix \(J\) is a Hermitian involution. Write \(X_a=\langle
e_0,\dots,e_{a-1}\rangle\). The real depth \(h_a\) is the infimum of
\(\|y^{-1}z\|^2+\|(yx)^{-1}z'\|^2\) subject to \(z'-z\in X_a\),
\(z\perp_J X_a\), and \(\langle e_a,z\rangle_J=1\).
The possible readings of vectors of squared length sum less than one
form a disc of area \(\pi/h_a\) by homogeneity, so the depth in the
stage weight is \(h_a/\pi\).
\Slink{New/Spanning/Frames/RealPlaceGauge}{L1229-L1301}{two lifts and disc area}.

If every \(h_a<T^2\) with \(T\ge\rho\), choose witnesses \(z_a,z'_a\)
of cost less than \(T^2\). In the Witt decomposition
\(X\oplus V\oplus X^\vee\), let \(R,S\) have columns \(uz_a,vz'_a\).
Their norms are at most \(\sqrt m\,\rho T\le T^3\).
Their dual blocks \(R_3,S_3\) are lower unitriangular, since the
unipotents preserve the flag and act trivially on successive quotients.
Write
\[
 w=uv^{-1}=\begin{pmatrix}A&B&C'\\0&I&D\\0&0&E\end{pmatrix},
 \qquad wS=R+(K,0,0)^t .
\]
Here \(K\) is strictly upper triangular, column \(a\) belonging to
\(X_a\). Isometry gives
\begin{gather*}
 R_3^*K=\operatorname{strictUpper}(S^*JS-R^*JR),\qquad E=R_3S_3^{-1},\\
 D=(R_2-S_2)S_3^{-1},\qquad A=E^{-*},\qquad B=-AD^*J_V .
\end{gather*}
Indeed \(R_3^*K\) is strictly upper, so it is recovered from its
sum with its adjoint. Finally \(C'=(R_1+K-AS_1-BS_2)S_3^{-1}\).
Both triangular inverses have norm at most \(T^{4m}\) by the finite
geometric series. Strict upper truncation increases the operator norm
by at most \(\sqrt m\), by the Frobenius norm. The displayed products
then give \(\|K\|\le T^{4m+8}\) and
\(\max(\|A\|,\|B\|,\|C'\|,\|D\|,\|E\|)\le T^{12m+16}\).
Consequently \(\|x-I\|=\|P^{-1}wQ-I\|\le T^{99n}\).
This proves the required contrapositive at the initial stage.
\Slink{New/Spanning/Frames/RealShells}{L311-L370}{real depth criterion}.

\paragraph{The initial sum outside the archimedean box.}
Write \(\mathcal M_0\) for the product of the two absolute pivots and
\(\mathcal P_0\) for their weighted square product in the gauge of
loss \(\rho^2\). They use the kernel \(\langle F(y),F(y')\rangle\)
twice. Let \(H\) be the least dyadic number \(\ge1\) bounding every
entry of \(x-I\), and \(S_H\) its shell. For \(x\in S_H\setminus C\)
the preceding argument applied with \(T=t\rho^{11n}\) and
\(T=(H/4)^{1/(99n)}\) shows that at every active \(y\)
\[
 \max_a h_a/\pi\ge D_H:=\max(t^2,H^{1/(99n)}).
\]
Indeed \(H/2<\max_{ij}|(x-I)_{ij}|\) and
\(H^{1/(99n)}>t\rho^{11n}\ge\pi\,4^{2/(99n)}\).
The deep vector gives the first bound below. The second follows by
integrating one frame in the original measures at the successive stages.
\begin{align}
 \mathcal M_0(x)&\le D_H^{-s}\sqrt{\mathcal P_0(x)}
       &&(x\in S_H\setminus C),\notag\\
 \int_{S_H}\sqrt{\mathcal P_0(x)}\,d\mu(x)
 &\le U_F\,\rho^{2A_0} H^{50000n^2},
 & A_0&=1500000n^3+25000n^2+1 .\label{real-one-frame32}
\end{align}
Here \(U_F=\pi^{2(k-5)m}\iint|\langle F(y),F(z)\rangle|^2\)
with the stage quotient measures in both variables. In the first
inequality the squared pivot carries \(D_H^{-s}\), and the majorant
is exactly this squared pivot. In the second, \(S_H\) lies in the
position ball of the gauge of loss \((\rho H)^2\).
\Slink{New/Spanning/Frames/Gains}{L429-L467}{identical pivots},
\Slink{New/Spanning/Frames/OneFrame}{L695-L715}{one-frame Haar estimate}.

The depth integral for the pointwise bound uses positive powers.
For every \(a<m,x,g\),
\[
 \int_{\{\sigma:\,\sigma g\ {\rm near\ at}\ a+1\}}
       \operatorname{depth}_a(\sigma g,x)^s\,d\theta_a(\sigma)
       \le(\rho^2)^{10000 n}
\]
Indeed the stage quotient identity for the stabilizer of the preceding
flag reduces to \(g\) in the box and sends \(\theta_a\) under
\(\sigma\mapsto v=\sigma^{-1}e_a\) to the prescribed quadric
measure. A contributing \(v\) has coordinates bounded by \(\rho^7\),
or \(\rho^{11}\) in the basis adapted to the flag.
Write \(u\) for its free positive coordinates. In their space of
dimension \(s+1+3n\) choose a subspace of dimension \(s+1\) on which
both \(g^{-1}\) and \((gx)^{-1}\) take values in the \(+1\) eigenspace
of \(J\). Each negative projection imposes at most \(n\) equations.
Let \(u_1\) be the orthogonal projection of \(u\) on this subspace.
For \(u_1\ne0\), \(w=u_1/\|u_1\|^2\) pairs to one with \(v\).
The vector \(\sigma w\) is orthogonal to the earlier frame, and the
two lengths of this lift are both \(\|w\|\); hence the stage depth
is at most \(2/(\pi\|u_1\|^2)\).
\Slink{New/Spanning/Frames/QuadricPlancherel}{L45-L94}{floor quotient and box},
\Slink{New/Spanning/Frames/RealPlaceGauge}{L944-L974}{common positive space}.

Put \(\Lambda=\rho^2\). In a unitary basis adapted to this subspace,
\(\|u\|^2\le r\rho^{22}\le\rho^{23}\); the other \(3n\) coordinates
lie in discs of radius \(\rho^{12}\). Polar coordinates in \(s+1\)
complex dimensions give
\[
 \int_{\|u_1\|^2\le\rho^{23}}(36/\|u_1\|^2)^s\,du_1
 =\pi(36\pi)^s\,\rho^{23}/s!\le4e^{144}\rho^{23}.
\]
With the complementary discs this contributes at most \(\Lambda^{99n\cdot12}\).
There are at most \(99n\) remaining coordinates in the basis adapted to the flag,
including an orthogonal block of two positive coordinates. Condition
on the others and solve the quadric in that block. Its squared-radius
density for the imaginary coordinate \(\beta=i\|z\|^2/2\)
is \(2\pi^2\|z\|^2\); in the box its fibre mass is at most
\(4\pi^2\rho^{22}\). Each other disc contributes \(\pi\rho^{22}\).
Together these factors contribute at most \(\Lambda^{99n\cdot13}\),
and \(99(12+13)<10000\). Iterated Cauchy--Schwarz against the
inverse depth weights now gives the squared-pivot bound by summing
over the first deep stage. Its factors are at most \(\Lambda^{10000nm}\)
times the square of the number of stages, absorbed in
\(\Lambda^{10^6n^3}\).
\Slink{New/Spanning/Frames/QuadricVolumes}{L92-L179}{two-coordinate disintegration},
\Slink{New/Spanning/Frames/Gains}{L234-L329}{weighted pivot estimate}.

\paragraph{The depth weight in the shell integral.}\label{real-depth34}
Put \(L=\rho H\), \(\Lambda=L^2\),
\(\mathcal B=\{x:\max_{ij}|(x-I)_{ij}|\le L\}\), and let
\(v_a(g,z)=\operatorname{depth}_a(g,g^{-1}z)^{-1}\)
be the area of the stable readings at the absolute points \(g,z\).
For \(g\) near at \(j\le m\), with the ordered successive Haar measure,
\[
 \int_{U_{<j}}\!{\bf1}_{\mathcal B}(g^{-1}\nu y)
       \prod_{a<j}v_a(g,\nu y)^s\,d\nu\le\Lambda^{100nj}.
\]
Initially take \(\|g\|\le\rho\), \(x_0=g^{-1}y\in\mathcal B\).
For a shear \(h=h(\omega,i t)\) on stage \(a\), suppose
\(x_1=g^{-1}\nu h y\in\mathcal B\) for some \(\nu\in U_{<a}\).
Since \(J=J^{-1}=J^*\), inverses have equal operator norm. Hence
\[
 \|h^{-1}\nu^{-1}-I\|=\|g(x_0-x_1)x_1^{-1}g^{-1}\|
 \le \rho^2(2rL)(1+rL)\le L^8
 \qquad(4\le L,\ 8r\le\rho\le L).
\]
Modulo \(X_a=\langle e_i:i<a\rangle\), the \(e_a^*\)-column of this
difference is \(-\omega+(b(\omega)-it)e_a\), since \(\nu\) acts
trivially on \(X_a^\perp/X_a\). Thus \(\|\omega\|\le L^8\), and the
allowed \(t\)'s at fixed \(\omega\) occupy length at most \(2L^8\).
The original measure is \(d\omega\,dt\) in these coordinates.
\Slink{Lib/DiscreteSeries/Bruhat/FloorMeasures}{L685-L690}{shear measure},
\Slink{Lib/DiscreteSeries/Bruhat/ComplexPlace}{L51-L65}{skew measure},
\Slink{New/Spanning/Frames/Depth}{L515-L568}{two positions}.

Choose an \((s+1)\)-plane \(S\) in the free positive coordinates \(X'\)
on which the negative projections of \(g^{-1}\) and \(y^{-1}\) vanish.
This contributes at most \(2n\) linear conditions and \(\dim X'=s+1+3n\).
For \(o\in S\), \(J\)-isometry gives
\(\|g^{-1}o\|=\|y^{-1}o\|=\|o\|\).
If \(c=\langle e_a,\zeta\rangle_J\) is a stable reading at \(g,hy\),
its lifts \(\zeta,\zeta'\) agree modulo \(X_a\) and satisfy
\(\|g^{-1}\zeta\|^2+\|(hy)^{-1}\zeta'\|^2<1\).
Since \(ho=o-\langle\omega,o\rangle_J e_a\),
\[
 |\bar c\langle\omega,o\rangle_J|
 =|\langle\zeta,o\rangle_J-\langle h^{-1}\zeta',o\rangle_J|
 \le\sqrt2\,\|o\|.
\]
Here Cauchy--Schwarz uses the two lifts together. With
\(p=\operatorname{pr}_S\omega\), the area of possible \(c\) is at most
\(2\pi/\|p\|^2\) for \(p\ne0\). The free coordinates are standard
positive axes, so the orthogonal splitting at \(S\) preserves Lebesgue
measure. Writing \(R=L^{16}\), polar integration gives
\[
 \int_{\|p\|^2\le R}(2\pi/\|p\|^2)^s\,dp
 =\frac{\pi(2\pi^2)^s}{s!}R\le\pi e^{2\pi^2}R .
\]
At most \(r-(s+1)=5n+4\le9n\) complex coordinates remain, each
costing at most \(\pi R\). Thus the one-shear cost is at most
\(2L^8\,\pi e^{2\pi^2}R(\pi R)^{9n}\le L^{153n+41}
\le\Lambda^{100n}\), using \(\pi e^{2\pi^2}\le4^{16}\).
\Slink{New/Spanning/Frames/Depth}{L488-L510}{reading identity},
\Slink{Lib/DiscreteSeries/Bruhat/ComplexPlace}{L100-L125}{axes and radial measure},
\Slink{New/Spanning/Frames/RealPlaceGauge}{L891-L895}{free dimension}.

For arbitrary \(y\), right translation by a contributing element
of \(U_{<a+1}\) arranges \(g^{-1}y\in\mathcal B\) whenever the
integral is positive. In the ordered convolution \(\nu h\),
\(\nu\in U_{<a}\) preserves the second lift modulo \(X_a\);
thus \(v_a(g,\nu h y)=v_a(g,h y)\). Integrate the earlier weights
first, uniformly in \(hy\), then apply the one-shear estimate.
Induction starts at \(j=0\). For \(g\) near at \(j\), move it into
the box by \(\gamma n_0\), with \(n_0\in U_{<j}\) and \(\gamma\)
fixing the first \(j\) hyperbolic pairs. Transport both lifts;
translation by \(n_0\) and conjugation by \(\gamma\) preserve the
ordered Haar measure (the latter acts by isometries of complex
determinant of modulus one on each earlier vector part and fixes
the centre). Here the stage modulus is \(1\).
\Slink{New/Spanning/Frames/Depth}{L635-L739}{iteration and transport}.

\paragraph{The Heisenberg integral for the cut Bessel vector.}\label{real-heis34}
Here \(F=W^\flat=\operatorname{besselCut}_b(W)\), where \(W\) is the
normalized Bessel average at the chosen embedding. The cut retains
the level-one unipotent character and is supported on
\(U\{g:\|g\|\le\rho\}\). Define \(K(g,y)=\langle F(g),F(y)\rangle\).
Write \(P_j(g,y)\) for its simultaneous left average over the stages
from \(j\) upwards, and \(P_{m+2}=K\).
\Slink{New/Spanning/Bessel/FillingData}{L380-L411}{the chosen cut},
\Slink{New/Spanning/Frames/RealShells}{L125-L135}{character and support}.
Set \(D=k-5\). Size \(j\) means coordinate modulus at most \(L^j\). Put
\[
 B_a(g,y)={\bf1}_{\{\int_{U_{<a}}{\bf1}_{\mathcal B}(g^{-1}v y)\,dv>0\}}
              |P_{a+1}(g,y)|^2 ,
\]
and let \(N_a\) be the current Heisenberg group. For \(a<m\),
\[
 \int_{N_a}B_a(g,ny)\,dn\ \le\
 \pi^{2D}\Lambda^{4900n}
 \int B_{a+1}(\sigma g,\sigma y)\,d\theta_{a+1}(\sigma).
\]
Indeed choose one contributing \(n_0\) and put \(x_n=g^{-1}v_nny\in
\mathcal B,\ v_n\in U_{<a}\), for each contributing \(n\).
Because \(P_{a+1}(g,n_0y)\ne0\), some simultaneous translate of
\(g\) from the higher stages belongs to the support of \(F\).
Thus \(B=t\nu g\in\operatorname{box}(\rho)\), where \(\nu\in U_{<a}\)
and \(t=s_0 r_0\) with \(s_0\in G_{a+1},\ r_0\in N_a\), by removing
the preceding Heisenberg columns. As in the common-center calculation,
\((Bx_{n_0})(Bx_n)^{-1}=v\,t n_0n^{-1}t^{-1}\) for some \(v\in U_{<a}\).
The \(e_a^*\)-columns agree modulo the preceding isotropic space.
The difference from the identity on the left is
\(B(x_{n_0}-x_n)x_n^{-1}B^{-1}\).
Since \(\|B^{\pm1}\|\le\rho,\ \|x_n^{\pm1}\|\le1+rL,\ L\ge8r\),
its entries have size at most \(17\). On the support of
\(P_{a+2}(\sigma g,\sigma y)\), nearness at \(a+2\) likewise gives
\(B'=\eta\sigma s_0^{-1}B\in\operatorname{box}(\rho)\) with
\(\eta\) unitriangular on the flag through \(f_{a+1}\).
Removing the preceding coordinates from the \(f_{a+1}\)-column
of \(B(B')^{-1}\) gives \(w=s_0\sigma^{-1}f_{a+1}\), of size at most \(7\).
\Slink{New/Spanning/Frames/OneFrame}{L417-L456}{center of the cut},
\Slink{New/Spanning/Frames/QuadricPlancherel}{L166-L186}{orbit support}.

Write \(n=r_0^{-1}s_0^{-1}n(\omega,i\tau)s_0 r_0n_0\).
Translations preserve Heisenberg Haar measure, and \(s_0\) acts on
the vector coordinates with determinant of modulus one, fixing the
center. Hence \(dn=d\omega\,d\tau\), with planar Lebesgue measure on
each complex coordinate. The column just bounded gives
\(|\omega_i|\le L^{17}\) and its central entry is \(c(\omega)-i\tau\).
At fixed \(\omega\) the permitted \(\tau\)'s have length at most
\(2L^{17}\le\Lambda^{19}\). Unfolding the next stage and using the
unipotent character of \(F\) gives the phase \(\psi(-h(\omega,w))\)
times a unit phase in \(w\) from the translation. Indeed the only
adjacent entry is the pairing of the vector coordinate with the
next frame vector and the level is \(1\).
Under \(\sigma\mapsto w\) the measure at that stage pushes forward to the
prescribed quadric measure \(d\mu_Q(w)\). Indeed, below the last
orbit the chart substitutes \(u\mapsto zu\) on \(\mathbb C^{r_{a+1}}\).
Its real Jacobian \(|z|^{2r_{a+1}}\) is the stage density. Translation
and reflection of the skew coordinate preserve its length measure.
On the last orbit, a vector with negative coordinate \(z\) has positive
part \(\sqrt{|z|^2-1}\,h e\), where \(e\) is a fixed unit vector and
\(h\) has probability Haar measure on \(U(k)\). In the value parameter
\(\langle v,v\rangle_J/2\),
polar coordinates give density
\(2\pi^k(|z|^2-1)_+^{k-1}/(k-1)!\) against \(d^2z\),
exactly the last stage density. The isometry \(s_0\) preserves the
form and ambient volume, hence the continuous disintegration.
\Slink{New/Spanning/Frames/Levels}{L387-L441}{flat chart},
\Slink{Lib/DiscreteSeries/Bruhat/ComplexPlace}{L397-L437}{last orbit}.
The phased amplitude pushes to \(f\,d\mu_Q\), with
\(\int|f|^2d\mu_Q\le\int|P_{a+2}|^2d\theta_{a+1}\)
by Cauchy--Schwarz against functions of \(w\).
\Slink{New/Spanning/Frames/QuadricPlancherel}{L198-L283}{orbit and character},
\Slink{New/Spanning/Frames/QuadricPlancherel}{L347-L401}{Haar substitution}.

Use the volume-preserving basis adapted to the flag, which enlarges either size
bound by at most \(4\). Its \(k-1\) orthonormal axes include two
reserved positive pairs, leaving \(D=(k-1)-4\) free axes. Split off the free coordinates
\(A,\xi\in\mathbb C^D\) on the input and output, with complements
\(z,d'\). There are at most \(99n\) complementary complex
coordinates. For fixed \(A\) the restricted input fibre has mass
\(M_i\le\Lambda^{99n(7+6)}\). In fact each ordinary coordinate of
size \(\ell=7+4\) contributes at most
\(\pi L^{2\ell}\le\Lambda^{\ell+1}\). On a reserved positive
\(\mathbb C^2\) the value parameter is \(t'=\|z'\|^2/2\) with Haar
\(dt'\). Differentiating \(\pi^2(2t')^2/2\) gives the full fibre
density \(4\pi^2t'\), at most \(4\pi^2L^{2\ell}\le
\Lambda^{2(\ell+1)}\) on the restricted block. This bound includes
the zero fibre since the density tends to zero. For continuous compactly
supported tests, polar integration on the sphere gives a continuous
density at every value. Integrating the other variables on compact
sets therefore gives the prescribed disintegration at the orbit value.
The complementary output coordinates
of size \(17+4\) have volume \(M_o\le\Lambda^{99n(17+6)}\).
For fixed \(d'\), set \(G_{d'}(A)=\int\psi(-h(d',z))f(A,z)\,d\mu_A(z)\),
where \(d\mu_Q=dA\,d\mu_A\).
Then \(\|G_{d'}\|_2^2\le M_i\|f\|_2^2\). Since
\(\psi(z)=\exp(2i\operatorname{Im}z)\), the ordinary Fourier
frequency for the free variables is a real orthogonal transform
of \(\xi/\pi\). Plancherel on the signed section gives
\[
 \int_{\mathbb C^D}\left|\int_{\mathbb C^D}
       \psi(-\xi^*A)G_{d'}(A)\,dA\right|^2d\xi=\pi^{2D}\|G_{d'}\|_2^2.
\]
Integrating \(d'\) and the skew slice contributes at most
\(M_o\Lambda^{19}\); the total loss exponent is
\(19+99n(13+23)\le4900n\). Finally, if the next close-position
mass is zero, the present cut vanishes almost everywhere by
\(U_{<a+1}=U_{<a}N_a\) and Fubini. If it is positive, simultaneous
translation by \(\sigma\in G_{a+1}\) preserves that mass.
This restores the next cut indicator and proves the assertion.
\Slink{Lib/DiscreteSeries/Bruhat/ComplexPlace}{L48-L82}{original measures},
\Slink{New/Spanning/Frames/RealPlaceGauge}{L1118-L1140}{sphere density},
\Slink{New/Spanning/Frames/QuadricPlancherel}{L112-L164}{free coordinates}.

\paragraph{The integral over a shell.}\label{real-iter34}
Put \(c_D=\Lambda^{100n}\), \(c_P=\pi^{2D}\Lambda^{4900n}\),
where \(\Lambda=(\rho H)^2\), and recall \(S_H\subset\mathcal B\).
Write \(\eta_a\) for the Heisenberg
measure, \(\theta_a\) for the measure at that stage,
\(\eta_{<l}=\eta_0*\cdots*\eta_{l-1}\), and
\(\Theta_l=\theta_l*\cdots*\theta_0\).
The terminal measures are \(\eta_m=\delta_1\) and
\(\theta_{m+1}\) the probability Haar measure of \(U(k)\).
Thus \(Q=\Theta_{m+1}\) represents the Bessel quotient and
\(\mu=\eta_{<l}*R_l\), with \(R_{m+1}=Q\) and
\(R_l=\eta_l*R_{l+1}\). These factorizations follow by moving each
earlier unipotent Haar measure past the later successive flag subgroups, which
normalize it with modulus one.
\Slink{New/Spanning/Frames/Levels}{L145-L173}{floor measures}.

For \(l<m\) the preceding section estimate contributes \(c_P\).
At \(l=m\) the same inequality contributes one by Cauchy--Schwarz in
\(\theta_{m+1}\). After integrating against \(R_{l+1}(dy)\),
one can remove \(\sigma\) from the second argument. Indeed
\(B_{l+1}(\sigma g,\cdot)\) is invariant under \(U_{<l+1}\) by
unitarity of the Bessel character, and \(\sigma\) preserves the
quotient integral by left invariance of \(\mu\) and modulus-one
conjugation on \(U_{<l+1}\). Integrating in \(g\) against \(\Theta_l\)
now produces \(\Theta_{l+1}\). At the end \(B_{m+1}\le |K|^2\).
Consequently
\[
 \iint B_l(g,y)\,dR_l(y)\,d\Theta_l(g)
 \le c_P^{m-l}\Pi_F,\qquad
 \Pi_F=\iint |K(g,y)|^2\,dQ(y)\,dQ(g).
\]
\Slink{New/Spanning/Frames/OneFrame}{L465-L618}{cutoff and quotient induction}.

Expanding the weighted square integral at the empty tuple gives
\[
 N(x)=\sum_{l=0}^{m}\int
   \left(\prod_{a<l}v_a(g,gx)^s\right)|P_{l+1}(g,gx)|^2\,d\Theta_l(g).
\]
In its \(l\)-th summand,
substitute \(x=g^{-1}\nu y\) using \(\mu=\eta_{<l}*R_l\).
The factor \(|P_{l+1}(g,\nu y)|^2\) is independent of \(\nu\).
Where it is positive, \(g\) is near at \(l\), so the direct
depth-weight integral on \(\mathcal B\) contributes at most \(c_D^l\).
Where the ball has zero mass the summand integrates to zero.
Thus the cost is \(c_D^l c_P^{m-l}\Pi_F\) for the \(l\)-th summand.
Since \(c_D\le c_P\), the sum contributes at most \(n c_P^m\Pi_F\).
At the empty tuple both kernels equal \(K\). The tuple modulus is one,
and the prefactor of the product of the two moments is
\(((\rho^2)^{10^6 n^3})^3\). Hence
\(\sqrt{\mathcal P_0}=(\rho^2)^{1500000n^3} N\).
Therefore
\[
 \int_{S_H}\sqrt{\mathcal P_0}\,d\mu
 \le n(\rho^2)^{1500000n^3}(\rho H)^{9800nm}
       \pi^{2(k-5)m}\Pi_F
 \le \rho^{2A_0}H^{50000n^2}U_F .
\]
Here \(n\le\Lambda^n\) and \(n+4900nm\le25000n^2\).
Both factors of \(Q\) belong to this same kernel. In the original
Bessel quotient measure each contributes precisely the Haar ratio
\(\lambda\) when evaluating the invariant integrand \(|K|^2\).
\Slink{New/Spanning/Frames/Densities}{L125-L134}{empty-head product},
\Slink{New/Spanning/Frames/OneFrame}{L209-L223}{sum over floors},
\Slink{New/Spanning/Frames/OneFrame}{L618-L671}{weighted summands},
\Slink{New/Spanning/Frames/RealShells}{L240-L268}{quotient normalization}.

\paragraph{Summing the remote shells.}
Schur's lemma for the compact type gives
\(\int F\otimes F^*\le I\) in the original quotient measure
(its trace is at most \(d\)); hence \(c_F U_F\le
\Theta=\pi^{(2m+1)k}\operatorname{vol}U(k)/\operatorname{vol}U(r)\).
The preceding inequalities now give
\[
 c_F\int_{C^c}\mathcal M_0\,d\mu
 \le \Theta\rho^{2A_0}t^{-s}
       \sum_{H=1,2,4,\ldots} H^{50000n^2-s/(198n)}
 \le 2\Theta\rho^{2A_0}t^{-s}\le b^{-12}/e .
\]
Indeed \(s\ge10^{10}n^4\), \(r=s+5n+5\), and the Weyl-dimension and
compact-volume products give \(e\Theta\le b^{4r^2}\).
These imply \(1+4r^2+14n A_0+12\le 6rs\).
Adding the near contribution gives \(|J_{v,0}|\le(1+b^{-10})/e\),
since \((1+b^{-12})^2+b^{-12}\le1+b^{-10}\) for \(b\ge2\).
\Slink{New/Spanning/Bessel/FillingData}{L176-L216}{degree and volume},
\Slink{New/Spanning/Frames/RealBandLimits}{L561-L599}{bottom mass}.

\paragraph{Fourier decay for the empty tuple.}\label{complex-empty35}
We retain the truncated vector, the measures at the successive stages, and the weighted
moments of \eqref{real-one-frame32}.  Write
\[
 m=n-1,\qquad D=k-5,\qquad k=s+3n+6,\qquad
 \rho=b^{6n+2},\qquad
 \Theta=\pi^{(2m+1)k}
       \frac{\operatorname{vol}U(k)}{\operatorname{vol}U(r)}.
\]
The prescribed parameter bounds used below are
\[
 b\ge2,\quad n\ge10^8,\quad \rho\ge8r,\quad
 s\ge10^{10}n^4,\quad k\ge n^7.
\]
As before, \(d\) is the dimension of the value representation,
\(d\mu=\lambda\,dg\), and
\[
 c_F=\frac{\operatorname{vol}U(k)}
          {\operatorname{vol}U(r)(\lambda d)^2}.
\]
Let \(\mathcal J_0(\nu)\) be the normalized initial stage form with weight
\(\psi(\nu\operatorname{Gram}_{00})\), where
\(\psi(z)=\exp(2i\operatorname{Im}z)\). Its Fourier estimate is
\begin{equation}\label{empty-wave35}
 d\,|\mathcal J_0(\nu)|
 \le \Theta b^{2000n^9}
       |\nu|^{-(k-n^7)}\min(1,|\nu|^{-1})^6,
 \qquad \nu\ne0.
\end{equation}
This is the case \(j=0\) of \eqref{complex-all-wave36}, proved below
for every tuple length. The following Plancherel estimate and Haar
normalization enter that proof.

\emph{The Fourier inequality on two quadrics.}
We first record the elementary measure argument, including the
reason for reserving two different positive blocks.  Suppose a
Hermitian coordinate space has \(D\) orthonormal coordinates \(x\),
two disjoint orthonormal blocks \(z,w\), each of complex dimension
two, and the remaining coordinates.  All these positive coordinates
are orthogonal to the remaining ones.  Let the input measure be
disintegrated in the block \(z\):
\[
 d\mu_{\rm in}(y)=da\,dx\,d\kappa_{a,x}(z).
\]
Here \(a\) denotes every coordinate outside \(x,z\), including the
coordinates in the other reserved block.  Disintegrate the output
measure in that other block:
\[
 d\mu_{\rm out}(v)=db\,d\xi\,d\kappa'_{b,\xi}(w).
\]
On the prescribed rectangular boxes suppose the \(a\)- and \(b\)-coordinate
volumes are at most \(A,A'\), uniformly in the free coordinates,
and the two conditional block masses
are at most \(M,M'\).  Then the operator
\[
 (T_\nu f)(v)=\int\psi(\nu h(v,y))f(y)\,d\mu_{\rm in}(y)
\]
from functions supported in the input box, restricted to the output
box, satisfies
\begin{equation}\label{two-quadric35}
 \int_{\rm out}|T_\nu f|^2\,d\mu_{\rm out}
 \le AA'MM'
        \left(\frac{\pi^2}{|\nu|^2}\right)^D
        \int_{\rm in}|f|^2\,d\mu_{\rm in}.
\end{equation}

Indeed the phase has the form
\[
 h(v,y)=\overline{\xi}\cdot x+
        \overline w\cdot a_w+\Phi_b(a,x,z),
\]
where \(a_w\) is the part of \(a\) in the output block.
For fixed \(b\), put
\[
 G_b(a,x)=\int
       \psi(\nu\Phi_b(a,x,z))f(a,x,z)\,d\kappa_{a,x}(z).
\]
Cauchy--Schwarz in \(a\) bounds \(|T_\nu f(v)|^2\) by
\[
 A\int
 \left|\int_{\mathbb C^D}
        \psi(\nu\overline{\xi}\cdot x)G_b(a,x)\,dx\right|^2 da.
\]
This bound is independent of \(w\); integration in its conditional
measure contributes \(M'\).  Enlarge the remaining \(\xi\)-integral to
all of \(\mathbb C^D\) and apply Plancherel:
\[
 \int_{\mathbb C^D}
   \left|\int_{\mathbb C^D}
          \psi(\nu\overline{\xi}\cdot x)g(x)\,dx\right|^2d\xi
   =\left(\frac{\pi^2}{|\nu|^2}\right)^D\int|g|^2.
\]
The factor follows from ordinary real Fourier transform with the
character \(\exp(2\pi i\,u\cdot v)\): the real linear frequency
change has determinant \((|\nu|/\pi)^{2D}\).
Cauchy--Schwarz in \(z\) contributes \(M\), and integration over \(b\)
contributes \(A'\).  This proves \eqref{two-quadric35}.  Truncation proves
the same assertion for measurable square-integrable amplitudes.
The two reserved blocks are disjoint precisely so that the \(w\)-term
depends only on \(a\); otherwise the first Cauchy--Schwarz step would
not remove the output fibre variable.

These disintegrations apply to the quadric measure in the
basis adapted to the flag.  In a positive \(\mathbb C^2\)-block the value variable
is \(t=\|z\|^2/2\), and its fibre density is
\[
 \frac{d}{dt}\left(\frac{\pi^2(2t)^2}{2}\right)
       =4\pi^2t\quad(t\ge0),
\]
with density zero for \(t<0\).  On the box \(|z_i|\le L^\ell\)
this is at most \(4\pi^2L^{2\ell}\).  The continuous density is zero
at \(t=0\), so no exceptional norm value is discarded.
The basis adapted to the flag preserves volume and enlarges a size exponent
by at most four. We take \(L\ge\rho\ge8r\).
With \(\Lambda=L^2\), each ordinary complementary
coordinate contributes at most
\(\pi L^{2\ell}\le\Lambda^{\ell+1}\), and a reserved pair contributes at
most \(\Lambda^{2(\ell+1)}\).  There are at most \(99n\)
complementary coordinates.  Thus input and output size exponents
\(j,i\), in the original basis, give the bound
\begin{equation}\label{boxed-quadric35}
 AA'MM'\le
       \Lambda^{99n(i+6)}\Lambda^{99n(j+6)}.
\end{equation}
The same computation applies with ordinary volume on the output:
one then disintegrates a product measure instead of a quadric.

\emph{Normalization of the quotient measure.}
Let
\[
 A_F=\int_{U\backslash G}F(y)F(y)^*\,dy.
\]
Compact equivariance makes \(A_F\) a scalar on the irreducible
value representation, and the cut norm gives
\(\operatorname{tr}A_F\le d\).  Thus \(0\le A_F\le I\) and
\(\operatorname{tr}(A_F^2)\le d\).
Both quotient measures in the definition of \(U_F\) are
\(\lambda\) times the original measure.  Hence
\[
 U_F=\pi^{2Dm}\lambda^2\operatorname{tr}(A_F^2),
 \qquad
 d\,c_FU_F\le
 \pi^{2Dm}\frac{\operatorname{vol}U(k)}{\operatorname{vol}U(r)}.
\]
In particular,
\begin{equation}\label{empty-normalization35}
 d\,c_FU_F\,\pi^k\le\Theta.
\end{equation}

\paragraph{Archimedean Fourier decay with the earlier parameters fixed.}\label{complex-general36}
Retain the normalization and the parameters on
p.~\pageref{complex-empty35}, in particular
\[
 m=n-1,\quad D=k-5=s+3n+1,\quad K=k-n^7,\quad
 \rho=b^{6n+2}\ge8r,\quad n\ge10^8.
\]
For a tuple \(p=(p_0,p_1,\ldots)\) of nonzero complex numbers, write
\(P_l=\prod_{a<l}p_a\), and define
\begin{equation}\label{complex-head-weight36}
 H_j(p)=\prod_{l=1}^{j}
   \left({\bf1}_{\{|P_l|\le b^{60n^2}\}}
                 \max(1,|P_l|^{-1})^{n^6}\right),\qquad H_0=1.
\end{equation}
Let \(\mathcal I_j(p,q;\omega)\) be the stage form in the original
measures at the successive stages, including its density for the prescribed parameters, and put
\(\mathcal J_j=c_F\mathcal I_j\). We prove both estimates
\begin{align}
 d\,|\mathcal J_j(p,q;\psi(\nu\operatorname{Gram}_{jj}))|
 &\le \Theta b^{2000n^9}|\nu|^{-K}
       \min(1,|\nu|^{-1})^6 H_j(p)H_j(q),
       \label{complex-all-wave36}\\
 d\,|\mathcal J_{i+1}(p,q;1)|
 &\le \Theta b^{2000n^9}|\nu|^{-K}
       \min(1,|\nu|^{-1})^6 H_{i+1}(p)H_{i+1}(q),
       \label{complex-all-heads36}
\end{align}
The wave bound holds for \(0\le j\le m\) and \(\nu\ne0\). The distinct-parameter bound holds for \(i+1\le m\), with \(\nu=p_i^{-1}-q_i^{-1}\ne0\).
Here and below absolute values on complex scalars are their usual
moduli. Thus the modulus of multiplication on complex additive Haar
measure is \(|z|^2\). This convention matters in all the parameter factors.

\emph{The lower measure and the two weighted moments.}
Choose \(L\ge\rho\) such that
\[
 |P_l|^{-1},\ |Q_l|^{-1}\le L\quad(0\le l\le j),
 \qquad Q_l=\prod_{a<l}q_a,
\]
and put \(\Lambda=L^2\), \(\mathcal C=\Lambda^{10^6n^3}\).
Size \(t\) means coordinate modulus at most \(L^t\).
Write \(\mathcal Q_j\) for the flag group denoted by
\(\mathrm{partialUnitriangularGroup}(j)\), \(G_j\) for the group
fixing the first \(j\) hyperbolic pairs, and \(U_{<j}\) for the
unipotent group of those pairs. Retain the measures \(\eta_a\),
\(\theta_a\), and put
\[
 \vartheta_j=\theta_{j-1}*\cdots*\theta_0,
 \qquad \mathfrak m_j=\eta_{<j}*\vartheta_j,
 \qquad \vartheta_0=\delta_1.
\]
These are the lower-point measures. The measure
\(\mathfrak m_j\) need not be replaced by Haar measure on \(G\).
For a \(G_j\)-left-invariant integrand its integral is invariant under
left multiplication by \(w_j(p)\). Indeed the remaining stages
give Haar measure on \(G_j\), their convolution with
\(\mathfrak m_j\) gives the full group Haar measure, and
\(w_j(p)\) centralizes \(G_j\). Haar invariance and the quotient
factorization therefore give precisely this restricted invariance.
This is also the Weyl transport used in the earlier-weight argument on p.~\pageref{early-weights32}.

Set \(w=w_j(p)\), \(\delta=w_j(q)^{-1}w_j(p)\), and
\[
 K_1(g,y)=\langle F(g),F(y)\rangle,
 \qquad K_\delta(g,y)=\langle F(g),F(\delta y)\rangle.
\]
For either kernel write \(P_l^\delta\) for its correlation over the
stages from \(l\) upwards; the superscript \(1\) denotes \(K_1\).
At a fixed position \(x\), let
\[
 h_l(g)=\prod_{a<l}\operatorname{depth}_a(g,x)^{-s},
 \qquad m_l(g)=\frac{{\bf1}_{\mathrm{near}_l}(g)}{h_l(g)}.
\]
The depths are positive and finite; the stable readings form a
nondegenerate bounded disc. Define the nonnegative sums
\[
 B_l^\delta(g)=\sum_{t=l}^{m}\int
    h_t(\sigma g)|P_{t+1}^\delta(\sigma g,\sigma gx)|^2
                      \,d(\theta_t*\cdots*\theta_l)(\sigma),
 \qquad
 N_l^\delta(x)=\int B_l^\delta(g)\,d\vartheta_l(g).
\]
In particular
\[
 N_l^\delta(x)=\sum_{t=l}^{m}\int
         h_t(g)|P_{t+1}^\delta(g,gx)|^2\,d\vartheta_{t+1}(g).
\]
The functions \(B_j^1,B_j^\delta\) are \(\mathcal Q_j\)-left-invariant
and vanish off \(\mathrm{near}_j\). This follows by moving the
flag group through the measure at that stage: its unipotent factors multiply
the correlation by a unit complex number, while its stage factors
are absorbed by quotient invariance. Also
\[
 \int |P_{j+1}^\delta(\sigma g,\sigma gx)|^2\,d\theta_j(\sigma)
       \le B_j^\delta(g)/h_j(g),\qquad N_j^1\le N_0^1.
\]

For \(a<m\) put
\[
 d_a=k+1+2(m-a-1),\qquad
 \Delta_a(z)=|z|^{2d_a+1},\qquad
 A_l(p)=\prod_{a<l}\Delta_a(p_a^{-1}).
\]
The two-frame weighted product, including all earlier moduli, is
\begin{equation}\label{complex-product36}
 \mathcal P_j(x;L)=A_j(p)^2\mathcal C^3
                          N_0^1(x)N_j^\delta(x).
\end{equation}
All uses of Tonelli and Cauchy--Schwarz below can first be made with
nonnegative truncations. The shell estimates subsequently prove
finiteness of the needed integrals.

\emph{Head minors and a common frame.}
The leading-column determinant calculation on
p.~\pageref{head-geometry32} is an identity over \(\mathbb C\).
If \(g,w^{-1}g\) are near at \(j\), choose \(s,u\in\mathcal Q_j\)
with \(sg,uw^{-1}g\) in the operator-norm box of radius \(\rho\).
The matrix
\[
 S=s w u^{-1}=(sg)(uw^{-1}g)^{-1}
\]
has entries at most \(\rho^2\). The minor with columns
\(e_0,\ldots,e_a\) and rows \(e_0^*,\ldots,e_{a-1}^*,v\)
is \(P_{a+1}(s e_a^*)_v\). With \(v=e_a^*\) it is
\(P_{a+1}\). Since its order is at most \(n\), the determinant
bound gives, with ample slack,
\begin{equation}\label{complex-minors36}
 |P_l|\le\rho^{9n},\qquad
 |(s e_a^*)_v|\le L^{10n},\qquad
 |p_a|,|p_a|^{-1}\le L^{10n}\quad(a<j).
\end{equation}
The second assertion divides the minor by \(P_{a+1}\); the last
uses ratios of consecutive products. The estimates use
\(n,r\le L\), so that the factorials and sums in the minors
are included in the displayed powers.

Factor \(s=t n_0\) with \(t\in G_j\), \(n_0\in U_{<j}\), and
put \(U=t n_0t^{-1}\). Then \(U(tg)=sg\) and
\(Ue_a^*=s e_a^*\). In the Witt decomposition through stage \(j\),
\[
 U=\begin{pmatrix}A&B&C_0\\0&I&D_0\\0&0&E\end{pmatrix},
 \qquad A=E^{-*},\qquad B=-A D_0^*J_{\rm mid}.
\]
The columns just bounded bound \(C_0,D_0,E\) by \(L^{10n}\).
As \(E\) is lower unitriangular, its inverse is the finite
geometric sum of at most \(j\) powers of \(E-I\); its entries
are at most \(L^{12n^2}\). The displayed identities then bound
all entries of \(U\), and of \(U^{-1}=JU^*J\), by \(L^{24n^2}\).
Multiplication by the boxed matrix, and then by \(w^{-1}\), yields
\begin{equation}\label{complex-centre36}
  |(tg)_{ab}|\le L^{60n^2},\qquad
  |(tw^{-1}g)_{ab}|\le L^{99n^2}.
\end{equation}
The same \(t\) is essential: it preserves the Hermitian pairing
between the two orbit vectors.

On a contributing pair the minor calculation also applies at
\(gx\) with the tuple \(q\). Nonzero partial correlations imply
the requisite nearness by a contributing higher-stage translate,
and those successive flag subgroups commute with \(w_j(p),w_j(q)\).
Consequently a nonzero form or absolute pivot majorant
\(\mathcal M_j\) has
\( |P_l|,|Q_l|\le\rho^{9n}\le b^{60n^2}\).
If any of these inequalities fails, the form and
\(\mathcal M_j\) vanish. No such assertion is needed for the
weighted product \(\mathcal P_j\). This proves the support indicator in
\eqref{complex-head-weight36}.
\Slink{New/Spanning/Frames/TwoGauges}{L203-L435}{head minors and common size},
\Slink{New/Spanning/Frames/Depth}{L752-L778}{common translate}.

\emph{Transport of inverse depth weights at the complex place.}
We require the complex version of \eqref{transport32}:
for \(l\le b_0\), and a measurable nonnegative function \(B\)
which is \(\mathcal Q_{b_0}\)-left-invariant and supported near at \(b_0\),
\begin{equation}\label{complex-transport36}
 \int B(g)m_l(w_l(p)^{\pm1}g)\,
                       d(\eta_{<l}*\zeta)(g)
       \le A_l(p)\mathcal C\int B(g)\,d\zeta(g).
\end{equation}
Here \(\zeta\) is any sigma-finite measure. We give the analytic
calculation, since the complex Haar exponents differ from the
nonarchimedean exponents.

Fix a point \(y\) in the prescribed box, an earlier \(\nu_0\in U_{<a}\), and
\(\gamma=\mathbf n(\omega,it)\in N_a\). On the set where
\(w_{a+1}(p)\gamma\nu_0 y\) is near at \(a+1\), the leading minors
applied with the conjugate tuple and boxing element
\((\gamma\nu_0)^{-1}\) imply
\[
 z'=\bar p_a\gamma^{-1}e_a^*
    =\bar p_a\bigl(e_a^*-\omega+c(\omega,t)e_a\bigr)
          \quad\hbox{has size }20n.
\]
In fact \(\bar p_a(\gamma\nu_0)^{-1}e_a^*\) has that size by
\eqref{complex-minors36}; it is congruent to \(z'\) modulo
\(X_a\), and \(z'\) has zero coordinates on the earlier pairs,
so projection gives the assertion. The coefficient of \(it\)
in \(c(\omega,t)\) has modulus one.

In the free positive space \(X'\), of dimension \(D=s+1+3n\),
impose the at most \(m\) equations
\((\nu_0\iota v)_{e_b}=0\), \(b<a\), together with the
negative projections of \(y^{-1}\iota v\) and
\((yx)^{-1}\iota v\). There are at most \(3n\) linear
conditions. Their common kernel contains an orthonormal
\((s+1)\)-plane \(S\). For \(v\in S\), both transformed
vectors are in the positive eigenspace of \(J\); hence their
Euclidean lengths equal \(\|v\|\).
The ball of radius \(1/2\) in \(S\) consists of admissible common
vectors. Transport by \(w_{a+1}\gamma\nu_0\) gives stable lifts at
stage \(a\); the additional equations give the earlier
orthogonality conditions. Their readings are the products with
the free component \(z'_{X'}\). Therefore the stable-reading
disc contains the disc of radius
\(\|\operatorname{pr}_S z'_{X'}\|/2\), and
\[
 \operatorname{depth}_a(w_{a+1}\gamma\nu_0y,x)
       \le\phi(z'_{X'}),\qquad
 \phi(v)=\frac{36}{\|\operatorname{pr}_S v\|^2}.
\]
At zero projection the bound is interpreted as \(+\infty\), a
null set in the ensuing Lebesgue integral.

For every \(t_0\ge0\), polar coordinates prove
\begin{equation}\label{complex-common-moment36}
 \int_{|v_i|\le L^{t_0}}\phi(v)^s\,dv
                     \le\Lambda^{99n(t_0+1)}.
\end{equation}
Indeed a unitary decomposition into \(S\oplus S^\perp\)
preserves volume and puts both components in the ball of squared
radius \(R=D L^{2t_0}\le L^{2t_0+1}\). The integral in \(S\) is
\[
 \frac{36^s\pi^{s+1}R}{s!}\le\pi e^{36\pi}R.
\]
The remaining \(3n\) coordinates contribute at most \((\pi R)^{3n}\).
Since \(L\ge\rho\ge8r\) and \(n\ge10^8\), this is less than
the right side of \eqref{complex-common-moment36}. Bounds on the
projected complements are uniform in the free coordinates; enlarging
the projections to these fixed balls is legitimate for nonnegative
integrands.

Now change the vector part of the Heisenberg coordinate to
\(-\bar p_a\omega\). There are \(d_a\) complex coordinates, so
this contributes exactly \(|p_a|^{-2d_a}\). At a fixed vector coordinate,
the condition \(|\bar p_a c(\omega,t)|\le L^{20n}\) bounds the
allowed real \(t\)'s by length \(2L^{20n}/|p_a|\).
Change to the volume-preserving basis adapted to the flag, increasing a size
exponent by at most four; use
\eqref{complex-common-moment36} on the free coordinates and disc
volumes on the at most \(99n\) complementary coordinates.
The resulting loss is bounded, very generously, by
\[
 \Lambda^{20n+3+99n(20n+7)+99n(20n+6)}
                  \le\Lambda^{10^6n^2}.
\]
Thus the one-stage estimate is
\[
 \int_{N_a}{\bf1}_{\mathrm{near}_{a+1}}
       \operatorname{depth}_a(w_{a+1}\gamma\nu_0y,x)^s\,d\gamma
       \le\Delta_a(p_a^{-1})\Lambda^{10^6n^2}.
\]
The earlier inverse weight is constant in this integration: the
new Weyl and Heisenberg factors preserve the earlier pairs and their
stable readings. Iteration over \(a<l\) gives
\(A_l(p)\Lambda^{10^6n^2l}\le A_l(p)\mathcal C\).
For an arbitrary point near at \(l\), rebox using an element
\(t\nu\in G_lU_{<l}\). Right translation by \(\nu\) preserves
unipotent Haar measure, and conjugation by \(t\) has complex
vector determinant of modulus one and fixes each real centre.
It also commutes with \(w_l\). This proves the estimate uniformly
at all near points. Pulling the invariant \(B\) out of the
unipotent integral proves \eqref{complex-transport36}.
For \(w_l^{-1}\), replace the tuple by its conjugate; all displayed
moduli remain the same.
\Slink{New/Spanning/Frames/Depth}{L315-L482}{section transport},
\Slink{New/Spanning/Frames/RealPlaceGauge}{L944-L1055}{common positive subspace}.

\emph{The twisted one-frame shell bound and the density cancellation.}
The one-frame proof on pp.~\pageref{real-depth34}--\pageref{real-iter34}
also applies to \(N_j^\delta\). Here is why its hypotheses and
normalizations persist. The element \(\delta\) normalizes the
Bessel unipotent group and commutes with \(G_j\). Its character
on each Heisenberg stage \(a\ge j\) is therefore unchanged.
The direct depth-weight integral uses only the two absolute points
\(g,y\), so its proof is unchanged. The squared correlation is
invariant under unipotent translation in its second variable, since
the possibly changed character still has modulus one. In the
Heisenberg descent from any stage \(a\ge j\), the character is
exactly the one used on p.~\pageref{real-heis34}; its cost remains
\(\pi^{2D}(L'^2)^{4900n}\). The terminal compact averaging has
mass one. The same quotient induction consequently gives, on the
position ball of radius \(L'\ge\rho\),
\begin{equation}\label{complex-oneframe36}
 \int N_j^\delta(x)\,d\mu(x)
       \le\pi^{2Dm}(L'^2)^{25000n^2}\Pi_\delta,
 \qquad
 \Pi_\delta=\iint|\langle F(g),F(\delta y)\rangle|^2
                                      \,dQ(y)\,dQ(g).
\end{equation}
The integral on the left is restricted to that ball. More explicitly,
the summand with index \(l\ge j\) contributes at most
\((L'^2)^{100nl}[\pi^{2D}(L'^2)^{4900n}]^{m-l}\Pi_\delta\).
Summing at most \(n\) terms and using
\(n+4900nm\le25000n^2\) proves the stated bound.

To compute \(\Pi_\delta\), put \(t_a=p_a/q_a\). On the
\(a\)-th Heisenberg group, conjugation by \(\delta\) has vector
Jacobian \(|t_a|^{2d_a}\) and centre Jacobian \(|t_a|^2\).
The later diagonal pairs have mutually cancelling determinants of
absolute value one. Thus its modulus on the full Bessel unipotent
group is
\[
 J_j=\prod_{a<j}|p_a/q_a|^{2(d_a+1)}.
\]
Disintegrating group Haar measure into unipotent Haar measure and
\(Q\) shows that
\(\int \Phi(\delta y)\,dQ(y)=J_j\int\Phi(y)\,dQ(y)\)
for unipotent-invariant nonnegative \(\Phi\).
The sign of this Jacobian can also be read directly: the
substitution \(n\mapsto\delta n\delta^{-1}\) contributes
\(J_j^{-1}\), while left translation on the full group contributes
one. Hence \(\Pi_\delta=J_j\Pi_1\).

The density for the prescribed parameters in the complex convention is
\(\kappa_j=\prod_{a<j}|p_aq_a|^{d_a}\). The exact cancellation is
\begin{equation}\label{complex-head-cancel36}
 \kappa_j^2 A_j(p)^2 J_j
 =\prod_{a<j}|p_aq_a|^{2d_a}|p_a|^{-(4d_a+2)}
                         |p_a/q_a|^{2d_a+2}
 =|Q_j|^{-2}\le L^2.
\end{equation}
Applying Cauchy--Schwarz in \(x\) to
\eqref{complex-product36}, then using
\eqref{complex-oneframe36} twice with \(L'=LH\), gives
\begin{equation}\label{complex-shell36}
 \kappa_j\int_{S_H}\sqrt{\mathcal P_j(x;L)}\,d\mu(x)
       \le U_F L^{2A_0}H^\alpha,
 \quad
 A_0=1500000n^3+25000n^2+1,
 \quad\alpha=50000n^2.
\end{equation}
Indeed the square root of \eqref{complex-head-cancel36} is at
most \(L\le\Lambda\), the factor \(\mathcal C^{3/2}\) is
\(\Lambda^{1500000n^3}\), and
\(U_F=\pi^{2Dm}\Pi_1\). This explicitly accounts for every tuple
modulus. The normalization from \eqref{empty-normalization35}
remains
\begin{equation}\label{complex-normalization36}
               d c_F U_F\pi^k\le\Theta.
\end{equation}
\Slink{New/Spanning/Frames/OneFrame}{L618-L790}{twisted moments and density cancellation}.

\emph{Separation of two frames.}
We spell out the Cauchy--Schwarz step so that the earlier tuple
moduli are not hidden. If \(B,B'\) are nonnegative,
\(\mathcal Q_j\)-left-invariant and supported near at \(j\), and
\[
 f(g)^2\le R\,\frac{B(g)}{h_j(g)}
                       \frac{B'(w^{-1}g)}{h_j(w^{-1}g)},
\]
cross the two inverse weights and apply Cauchy--Schwarz in
\(d\mathfrak m_j(g)\). The two resulting integrals are
\[
 \int B(g)m_j(w^{-1}g)\,d\mathfrak m_j(g),\qquad
 \int B'(w^{-1}g)m_j(g)\,d\mathfrak m_j(g).
\]
The first is bounded by \eqref{complex-transport36}. In the
second, the restricted Weyl invariance described above changes
\(g\) to \(wg\); then the same transport applies. Thus
\begin{equation}\label{complex-cross36}
 \left(\int f\,d\mathfrak m_j\right)^2
       \le R A_j(p)^2\mathcal C^2
                         \left(\int B\,d\vartheta_j\right)
                         \left(\int B'\,d\vartheta_j\right).
\end{equation}
The transformed integrand is \(G_j\)-left-invariant because
\(w\) commutes with \(G_j\), and the weights and \(B'\) have
that invariance; hence no unjustified invariance of
\(\mathfrak m_j\) is used.

\emph{The wave estimate at a fixed position.}
For fixed \(x,g\) unfold the next stage and put
\[
 f(\sigma)=P_{j+1}^1(\sigma g,\sigma gx),\qquad
 f'(\tau)=P_{j+1}^\delta(\tau w^{-1}g,\tau w^{-1}gx),
 \qquad v_\sigma=\sigma^{-1}f_j.
\]
Here \(f_j=e_j\) for \(j<m\), and \(f_m\) is the negative
terminal frame vector. The signed inner integral is exactly
\[
 I_\nu(x,g)=\iint\psi(\nu h(v_\sigma,v_\tau))
                f(\sigma)\overline{f'(\tau)}
                           \,d\theta_j(\tau)\,d\theta_j(\sigma).
\]
This is the identity
\(\operatorname{Gram}_{jj}(\sigma\tau^{-1})
=h(\sigma^{-1}f_j,\tau^{-1}f_j)\), with no change of frequency.
When the integral contributes, \eqref{complex-centre36} provides
one \(t\in G_j\). On the supports of \(f,f'\), the orbit
vectors \(t v_\sigma,t v_\tau\) have sizes
\(60n^2+6,99n^2+6\), respectively. To see this, box the point
\(\sigma g\), compare its next-frame column with that of \(tg\),
and project off the earlier isotropic span. The flag unipotent
changes the column only in that span. This is the same projection
argument used for the quadric pushforward in
p.~\pageref{real-heis34}; it also applies on the terminal negative orbit.

The pushforward measures are exactly the quadric measures proved
there. Apply \eqref{two-quadric35}--\eqref{boxed-quadric35} to
one amplitude and Cauchy--Schwarz against the other. The loss
exponent is at most
\[
 99n(60n^2+12)+99n(99n^2+12)\le10^6n^3.
\]
It follows that
\[
 |I_\nu(x,g)|^2\le
    \left(\frac{\pi^2}{|\nu|^2}\right)^D\mathcal C
       \frac{B_j^1(g)}{h_j(g)}
       \frac{B_j^\delta(w^{-1}g)}{h_j(w^{-1}g)}.
\]
Using \eqref{complex-cross36} and \(N_j^1\le N_0^1\), we obtain
\begin{equation}\label{complex-wave-point36}
 \phi_\nu(x)^2\le
    \left(\frac{\pi^2}{|\nu|^2}\right)^D\mathcal P_j(x;L),
 \qquad
 \phi_\nu(x)=\int |I_\nu(x,g)|\,d\mathfrak m_j(g).
\end{equation}
\Slink{New/Spanning/Frames/Gains}{L65-L161}{crossed weights},
\Slink{New/Spanning/Frames/Gains}{L476-L587}{wave and common frame}.

\emph{Unequal last tuples: the exact section phase.}
Let \(j=i+1\le m\) and
\(\nu=p_i^{-1}-q_i^{-1}\ne0\).
For \(\gamma=\mathbf n(\omega,it)\in N_i\), conjugation by
\(\delta\) multiplies its only relevant adjacent root entry by
\(p_i/q_i\). The two simultaneous Bessel characters therefore
differ by \(p_i/q_i-1\). Moving this factor through the next
stage is the same block calculation as on p.~\pageref{all-section32};
the entry read there is \(-h(\omega,\sigma^{-1}f_j)\).
Unfolding that stage gives
\begin{align*}
 P_j^\delta(\gamma g,\gamma g')
  &=\int\psi\bigl(-(p_i/q_i-1)h(\omega,v_\sigma)\bigr)
                  P_{j+1}^\delta(\sigma g,\sigma g')\,d\theta_j(\sigma),\\
 z'(\gamma)&=\bar p_i\gamma^{-1}e_i^*
       =\bar p_i(e_i^*-\omega+c(\omega,t)e_i),\\
 h(z'(\gamma),v_\sigma)&=-p_i h(\omega,v_\sigma).
\end{align*}
The last identity holds because \(v_\sigma\) is orthogonal to
\(e_i,e_i^*\). Since \(\nu p_i=1-p_i/q_i\), the phase in the
first line is exactly
\begin{equation}\label{complex-section-phase36}
                         \psi(-\nu h(z'(\gamma),v_\sigma)).
\end{equation}
The skew coordinate drops out of this phase.

We next prove the section estimate
\begin{equation}\label{complex-section36}
 \int_{\{\gamma:w_j(p)\gamma g\ \mathrm{near}_j\}}
       |P_j^\delta(\gamma g,\gamma g')|^2\,d\eta_i(\gamma)
 \le\left(\frac{\pi^2}{|\nu|^2}\right)^D
       \Delta_i(p_i^{-1})\mathcal C
       \int |P_{j+1}^\delta(\sigma g,\sigma g')|^2
                                      \,d\theta_j(\sigma).
\end{equation}
Only points with \(\gamma g\) also near at \(j\) can contribute.
Choose one such \(\gamma_0\). By \eqref{complex-centre36}, there is
\(t_0\in G_j\) with \(t_0\gamma_0g\) of size \(99n^2\).
For each contributing \(\gamma\), choose \(t_\gamma\in G_j\) with
\(t_\gamma\gamma g\) of that size.
Both \(t_0,t_\gamma\) fix \(e_i^*\).
Consequently the \(e_i^*\)-column of
\[
        t_0\gamma_0(t_0\gamma)^{-1}-I
\]
equals that of \((t_0\gamma_0g)(t_\gamma\gamma g)^{-1}-I\). It has size
\(198n^2+6\). The parameter bound in
\eqref{complex-minors36} gives \(|p_i|\le L^{10n}\), so the
column multiplied by \(\bar p_i\) has size at most \(999n^2\).

Use the Haar-preserving substitution
\[
            \gamma=t_0^{-1}\mathbf n(\omega,it)t_0\gamma_0.
\]
Then \(t_0\gamma_0(t_0\gamma)^{-1}=\mathbf n(\omega,it)^{-1}\).
Thus the scaled vector coordinate \(\zeta=\bar p_i\omega\)
lies in a box of size \(999n^2\), and for fixed \(\zeta\) the
allowed skew coordinate has length at most
\(2L^{999n^2}/|p_i|\). The vector change costs
\(|p_i|^{-2d_i}\). Together the exact tuple cost is
\(\Delta_i(p_i^{-1})\).

Under this substitution, the phase is the Fourier phase of
frequency \(\nu\) in \(\zeta\) against \(t_0v_\sigma\),
times a unit phase depending only on \(v_\sigma\).
Indeed the vector part of \(\gamma\) is
\(t_0^{-1}\omega+\omega_0\); multiplying it by \(\bar p_i\)
and using preservation of \(h\) gives the assertion from
\eqref{complex-section-phase36}. No extra factor \(|p_i|\)
remains in the frequency. The input vectors \(t_0v_\sigma\)
have size at most \(99n^2+6\): compare with the boxed centre
\(t_0\gamma_0g\) and project away \(e_i\) and the earlier isotropic
coordinates, on which \(\gamma_0\) alone changes the next vector.

Apply the flat-output version of \eqref{two-quadric35}, using the
quadric input and ordinary volume in \(\zeta\). Integrate the
skew slice afterwards. The total loss exponent is at most
\[
 99n(99n^2+12)+99n(999n^2+6)+(999n^2+1)
                   \le10^6n^3.
\]
This proves \eqref{complex-section36}, including its precise Haar
factor. The argument applies to all measurable amplitudes by
the same truncation and conditional Cauchy--Schwarz used for
\eqref{two-quadric35}.

\emph{The earlier weights in the section estimate.}
Put \(\phi_1(g)=|P_j^1(g,gx)|\),
\(\phi_2(g)=|P_j^\delta(g,gx)|\), and \(w_l=w_l(p)\).
For weight one, the double stage integral factors, and its
absolute value is \(\phi_1(g)\phi_2(w_j^{-1}g)\).
The function \(h_i\phi_1^2\) is \(\mathcal Q_j\)-left-invariant and
supported near at \(j\); \(\phi_2\) is \(G_j\)-left-invariant.
Define
\[
 u(g)={\bf1}_{\mathrm{near}_j}(w_jg)
                  h_j(g)m_i(w_i g)\phi_2(g)^2.
\]
On the contributing set,
\(m_i(w_iw_j^{-1}g)=h_i(g)^{-1}\), since the last Weyl factor
does not affect an earlier stable reading. Hence
\[
 (\phi_1(g)\phi_2(w_j^{-1}g))^2
 =h_i(g)\phi_1(g)^2\,m_j(w_j^{-1}g)\,u(w_j^{-1}g).
\]
Cauchy--Schwarz produces two integrals. By
\eqref{complex-transport36}, the first is at most
\[
 A_j(p)\mathcal C\int h_i(g)\phi_1(g)^2\,d\vartheta_j(g)
                      \le A_j(p)\mathcal C N_0^1(x).
\]
For the second, restricted Weyl invariance replaces
\(u(w_j^{-1}g)\) by \(u(g)\). The function is indeed
\(G_j\)-left-invariant. Factor the unipotent measure into
\(\eta_i\) and \(\eta_{<i}\), which may be interchanged because
the former normalizes the latter with modulus one.
Both \(h_j(\gamma g)\) and \(m_i(w_i\gamma g)\) are constant as
\(\gamma\in N_i\) varies. Apply \eqref{complex-section36} first;
\(\int|P_{j+1}^\delta|^2d\theta_j\le B_j^\delta/h_j\)
cancels \(h_j\). Apply \eqref{complex-transport36} to the
remaining \(i\) earlier stages. Writing
\(R_\nu=(\pi^2/|\nu|^2)^D\), the second integral is at most
\[
 R_\nu\Delta_i(p_i^{-1})\mathcal C\,
              A_i(p)\mathcal C\int B_j^\delta\,d\vartheta_j
                   =R_\nu A_j(p)\mathcal C^2N_j^\delta(x).
\]
Multiplication of these two bounds proves
\begin{equation}\label{complex-head-point36}
 \left(\int\phi_1(g)\phi_2(w_j^{-1}g)\,d\mathfrak m_j(g)\right)^2
       \le\left(\frac{\pi^2}{|\nu|^2}\right)^D
                                      \mathcal P_j(x;L).
\end{equation}
In particular the modulus of every earlier tuple occurs twice, as
required by \eqref{complex-product36}.
\Slink{New/Spanning/Frames/Gains}{L618-L694}{section centring},
\Slink{New/Spanning/Frames/Gains}{L715-L854}{earlier weights},
\Slink{New/Spanning/Frames/Gains}{L862-L954}{exact section phase}.

\emph{The absolute bound and remote positions.}
Let \(\mathcal M_j(x)\) be the integral in the lower point of
the product of the two absolute pivots. For either wave or
distinct-parameter integrand just considered, denote its lower-point
absolute integral by \(\phi(x)\). Then
\[
 \phi(x)\le\mathcal M_j(x),\qquad
 \phi(x)\le (\pi/|\nu|)^D\sqrt{\mathcal P_j(x;L)}.
\]
The mass bound, uniformly at every stage \(j\le m\), is
\[
                       V=(\pi\rho^{24})^k\rho^{9999n}\ge1.
\]
After the stage quotient reduction a supported
orbit has size at most seven, or eleven in the basis adapted to the flag.
Its \(D\) free coordinates contribute at most \(\rho^{24D}\);
the remaining coordinates, including the positive pair used to
disintegrate the quadric, contribute at most \(\rho^{2574n}\).
These quantities are bounded by \(V\). This also covers the
terminal negative quadric.
Cauchy--Schwarz in each pivot, followed by
\eqref{complex-cross36}, therefore gives
\begin{equation}\label{complex-mass36}
                       \mathcal M_j\le V\sqrt{\mathcal P_j}.
\end{equation}

If every active point has a stage \(a\ge j\) of depth at least
\(T_1\), the argument at the first stage exceeding the depth threshold already proved before the depth-weight calculation on
p.~\pageref{real-depth34} gives
\begin{equation}\label{complex-deep36}
                   \mathcal M_j\le V T_1^{-s/2}\sqrt{\mathcal P_j}.
\end{equation}
Here one pivot uses the deep estimate and the other uses its mass
bound. More explicitly, the square of the first pivot is at most
\(T_1^{-s}\mathcal C B_j^1/h_j\). The positive-depth integral
on each intervening stage is at most
\((\rho^2)^{10000n}\), by the common-positive-plane calculation
already supplied; summing at most \(m\) first-deep pieces costs
\(m^2\Lambda^{10000nm}\le\mathcal C\).
The second pivot has square at most \(V B_j^\delta/h_j\).
Crossed separation gives \(T_1^{-s}V\mathcal P_j\), which is
at most \(T_1^{-s}V^2\mathcal P_j\). A nonzero second pivot
ensures the translated nearness conditions for both tuples along
the entire \(G_j\)-orbit of the first pivot. Indeed a contributing
translate gives \(w_j(p)^{-1}g\) and \(w_j(q)^{-1}gx\) near at
\(j\), and all these translates at that stage commute with the Weyl
elements. Thus the deep condition applies to every kernel
point used in the restriction to the first stage exceeding the depth threshold.

We verify that remote positions have this property after a tuple.
At an active \(y\), the minor estimate and the boxed inverse give
\[
 \|y^{-1}e_a^*\|,\ \|(yx)^{-1}e_a^*\|\le L^{10n+2}
                                      \qquad(a<j).
\]
Taking the identical dual lifts shows that their real depth costs
are less than \(L^{22n}\). If \(T\ge L^{11n}\) and all the
remaining real depth bounds are less than \(T^2\), every stage
has witnesses of cost less than \(T^2\). The explicit triangular
matrix calculation preceding \eqref{real-one-frame32} then gives
\(\|x-I\|\le T^{99n}\). For a least-dyadic shell \(S_H\), set
\[
 H_*=L^{2400n^2},\qquad \beta=s/(198n).
\]
If \(H>H_*\), use \(T=(H/4)^{1/(99n)}\).
Then \(T\ge L^{11n}\), but the shell has an entry of \(x-I\)
larger than \(H/2>T^{99n}\). Some remaining real depth is
therefore at least \(T^2\), and its inverse-area depth is at
least \(T^2/\pi\ge H^{1/(99n)}\).
This proves, including the case \(j=m\) when the remote active
support is empty,
\begin{equation}\label{complex-remote36}
       \mathcal M_j(x)\le V H^{-\beta}\sqrt{\mathcal P_j(x;L)}
                    \qquad(x\in S_H, H>H_*).
\end{equation}
\Slink{New/Spanning/Frames/Gains}{L234-L412}{first deep floor and two pivots},
\Slink{New/Spanning/Frames/RealShells}{L311-L394}{remote support and floor mass}.

\emph{A common shell summation for both gains.}
Write
\[
 u=|\nu|,\qquad g=(\pi/u)^D,\qquad
 a=\alpha/\beta=9900000n^3/s.
\]
We have \(0<a<1\), \(\alpha\ge1\), and \(\beta-\alpha\ge1\).
Equations \eqref{complex-shell36}, \eqref{complex-mass36}, and
\eqref{complex-remote36} imply the useful interpolation bound
\begin{equation}\label{complex-interpolate36}
 \kappa_j\int\phi(x)\,d\mu(x)
       \le4U_F L^{2A_0}H_*^\alpha
                             V^a\min(g,V)^{1-a}.
\end{equation}
To check it directly, first suppose \(g\le V\), and split the
dyadic shells at \(X=\max(H_*,(V/g)^{1/\beta})\).
Below \(X\) use \(\phi\le g\sqrt{\mathcal P_j}\);
the geometric sum is at most \(2gX^\alpha\).
Above \(X\) use \(\phi\le VH^{-\beta}\sqrt{\mathcal P_j}\);
the sum is at most \(2VX^{\alpha-\beta}\).
Since \(X^\alpha\le H_*^\alpha(V/g)^a\) and
\(X^{\alpha-\beta}\le(V/g)^{a-1}\), the claimed bound follows.
If \(g\ge V\), split at \(H_*\), use the absolute bound on
the first part and the remote bound on the second, obtaining
\(4VH_*^\alpha\). This is the same formula.

There is a large margin in the frequency exponent:
\[
 Da\le19800000n^3<2\cdot10^7n^3,\qquad
 E:=D(1-a)\ge k-n^7+6=K+6.
\]
Indeed \(D/s\le2\), and \(n^7\ge2\cdot10^7n^3+11\).
Moreover
\[
 V^a g^{1-a}
    =\pi^{ka+D(1-a)}\rho^{(24k+9999n)a}u^{-E},
 \qquad
 ka+D(1-a)\le k,\qquad
 (24k+9999n)a\le10^9n^3.
\]
The last inequalities use \(k/s\le2\) and \(9999n/s\le1\).
For \(u\ge1\), \eqref{complex-interpolate36} therefore gives
the factor \(u^{-K-6}\), with a remaining \(\rho\)-cost at
most \(\rho^{10^9n^3}\). For
\(\rho^{-24}\le u\le1\), one has \(g\le V\) and
\[
 u^{-E}\le u^{-D}\le u^{-K}\rho^{24(n^7-5)}.
\]
For \(0<u\le\rho^{-24}\), simply bound
\(V^a\min(g,V)^{1-a}\le V\); because \(K\ge0\),
\[
 \rho^{24k+9999n}
             \le u^{-K}\rho^{24n^7+9999n}.
\]
In all three cases the \(\pi\)-power is at most \(\pi^k\)
and is absorbed by \eqref{complex-normalization36}.

Finally choose
\[
 L=\max\bigl(\rho,\ |P_l|^{-1},\ |Q_l|^{-1}:0\le l\le j\bigr).
\]
The parameter-dependent exponent is
\[
 B_L=2A_0+2400n^2\alpha
     =120000000n^4+3000000n^3+50000n^2+2\le n^6.
\]
On the nonzero support, all indicators for the tuples equal one, and
\[
 L^{B_L}\le L^{n^6}\le\rho^{n^6}H_j(p)H_j(q).
\]
The latter follows by bounding a maximum by the product of the
factors \(\max(1,|P_l|^{-1})\),
\(\max(1,|Q_l|^{-1})\), times \(\rho\).
All remaining factors are bounded by
\[
 4\rho^{n^6+10^9n^3+24n^7+9999n}
             \le4\rho^{30n^7}\le b^{2000n^9}.
\]
Multiplying \eqref{complex-interpolate36} by \(d c_F\) proves
\eqref{complex-all-wave36} and \eqref{complex-all-heads36}, with
the parameter weights and the sixth-power damping. If an indicator in
a tuple weight vanishes, \eqref{complex-minors36} gives a zero stage
form. At \(j=0\) there are no prescribed entries, the earlier
density is the empty product, and \(H_0(p)=H_0(q)=1\).
The first estimate therefore gives \eqref{empty-wave35} with the same
constant and frequency exponent. In the formal proof the shell bound
also applies to every tuple length.
\leanref{\src{New/Spanning/Frames/RealShells}{662}{norm_floorForm_le}}

\paragraph{Removing the entries in the product over places.}\label{product-sieve32}
Fix a finite set \(A_0\subset E^\times\) of allowed entries, all
units off \(T\). Write \(J_i=\prod_v J_{v,i}\cdot J_{T,i}\) on the
scaled tuples used above. Use the real stage recursions and the decay estimates
\eqref{complex-all-wave36}--\eqref{complex-all-heads36} for the truncated vectors. Products preserve the common-entry
recursion by Fubini and positivity at the last entry by the Schur product
theorem. Recursion carries that positivity to each lower common-entry
matrix. For varying unit tuples the sum of all its entries is lower
semicontinuous: start with continuity at the top and use Fatou on the
nonnegative sums of the common extensions at each integration.

For \(i\ge1\) let \(S_i\) be the real sum of \(J_i\) over pairs
of \(i\)-entry tuples in \(A_0\) with equal last entry, and \(S_0\)
the real bottom mass. Put
\[
 c_i=\frac{\operatorname{vol}(\widehat{\mathcal O}_E)}
              {\prod_v s_{vi}^2},\qquad
 W_i=\sum_{p\in A_0^i}H_i^{\rm glob}(p),
 \qquad s_{vi}=M_v^{2(\varrho-i)}/N .
\]
Suppose \(\varepsilon\) bounds the sum of the decay factors for nonzero
rational frequencies integral off \(T\) at both sets of frequency
scales below. Suppose also \(W_i^2\le\Gamma\prod_{a<i}c_a\).
Then
\[
 S_n\le\Big(\prod_{a<n}c_a\Big)(S_0+2n\Gamma\varepsilon),
 \qquad n=\varrho+1.
\]
Indeed, sum over two \(i\)-entry tuples first, with a variable common
next entry. Extend that nonnegative density to the adeles by the
indicator of integrality off \(T\) and the changes \(z_v\mapsto s_{vi}z_v\).
Poisson summation bounds its sum on \(A_0\) by \(c_i\) times its
integral in the local variables plus \(c_i\varepsilon W_i^2\).
To justify the one-sided bound, periodize on \(\mathbb A_E/E\).
The hypothesis gives an absolutely convergent Fourier series for the
periodization, agreeing with it almost everywhere. A positive approximate
identity at zero bounds the finite rational subsum from below in the
limit by lower semicontinuity at its points. The determinant of the
complex dilations and the integral volume away from \(T\) give \(c_i\).
The dual index \(y/\delta_E\)
has archimedean coordinates \(2\pi i\Phi_v(y)/(\Phi_v(\delta_E)s_{vi})\)
in the local tests and coordinates \(y_T\) at \(T\).

At zero frequency the integral is the sum over all pairs of earlier
tuples by recursion. Their equal last entries give \(S_i\). For
distinct last entries \(u,u'\), the difference
\(y=(u^{-1}-{u'}^{-1})/M\) is a nonzero \(T\)-integer. Its finite
frequency is \(y_T\); its infinite frequencies are \(M\Phi_v(y)/s_{v,i-1}\).
The second decay estimate therefore bounds each cross term by
\(\varepsilon H_i^{\rm glob}(p)H_i^{\rm glob}(q)\).
Thus \(S_{i+1}\le c_i(S_i+2\varepsilon W_i^2)\), also for \(i=0\)
when there are no distinct last entries. Divide by \(\prod_{a\le i}c_a\)
and sum. Restricting the terminal entries to those occurring in the
energy can only decrease the answer.
\Slink{New/Spanning/MainTerm/GlobalSieve}{L414-L474}{One-sided Poisson},
\Slink{New/Spanning/MainTerm/GlobalSieve}{L607-L777}{two errors and iteration}.

\paragraph{The numerical frequency sum.}
Here and in the next two paragraphs all quantities belong to the same
admissible datum. Put \(n=\varrho+1\), \(f=[E:\mathbb Q]/2\),
\(K=k-n^7\), and
\[
 s_{va}=\frac{M_v^{2(\varrho-a)}}{N},\qquad
 x_v=\frac{|M_v|^{2\varrho+1}}{MN},\qquad
 \mathcal D=\Theta^f\prod_v x_v^K.
\]
Only indices \(0\le a\le\varrho\) occur. Thus \(\mathcal D\) is the
quantity denoted \(\mathrm{decayConst}\) above. The size hypotheses used
below are
\begin{gather}
 b\ge1000,\quad \varrho\ge10^5,\quad
 512000n^9\le k\le b,\quad f\le b/1000,\quad
 \operatorname{rd}_E\le b,\label{gb36-size-a}\\
 1\le|M_v|\le b^{23},\qquad
 1\le M\le b^{23},\qquad 1\le N\le b^{60n}.
 \label{gb36-size-b}
\end{gather}
These are properties of the datum, not estimates obtained by summing
frequencies.

For \(y\in E\), let
\(\mathfrak b(y)=\{a\in\mathcal O_E:ay\in\mathcal O_E\}\) and put
\[
 \mathcal H(y)=\operatorname N\mathfrak b(y)
                  \prod_v\max(1,|\Phi_v(y)|)^2.
\]
For every finite \(X\subset E\),
\begin{equation}
 \sum_{y\in X}\mathcal H(y)^{-3}
       \le (59/5)^f\zeta_E(2)<32^f.
 \label{gb36-height-sum}
\end{equation}
In any coset of \(\mathcal O_E\), the polydisks of radius \(1/2\)
about the images \((\Phi_v(y))_v\) have disjoint interiors. Otherwise
the difference of two centers would come from a nonzero algebraic
integer with all conjugates of modulus less than one. In the disk
\(|u-z|<1/2\), one has
\(\max(1,|z|)^{-6}\le\max(1,|u|-1/2)^{-6}\).
The integral of this majorant divided by the disk area is
\[
 8\left(\int_0^{3/2}r\,dr+
          \int_{3/2}^\infty r(r-1/2)^{-6}\,dr\right)=\frac{59}{5}.
\]
Integrating over the disjoint polydisks bounds the sum of the
archimedean weights in each coset by \((59/5)^f\).
The elements with denominator \(\mathfrak b\) lie in
\(\mathfrak b^{-1}\), which contains \(\operatorname N\mathfrak b\)
cosets of \(\mathcal O_E\). Multiplying by
\((\operatorname N\mathfrak b)^{-3}\) and summing gives the factor
\(\zeta_E(2)\). Its Euler product is bounded by
\(\zeta(2)^{2f}=(\pi^2/6)^{2f}\), proving \eqref{gb36-height-sum}.
Lean sums over square-grid corners in
\src{New/Spanning/MainTerm/Frequencies}{253}{sum_height_inv_cube_le}.

Let \(J_T(y)\) be the generalized index
\([\mathcal O_T:y\mathcal O_T]\), and let
\(D_T(y)=[\mathcal O_T:\mathcal O_T\cap y^{-1}\mathcal O_T]\).
For a nonzero \(T\)-integer \(y\), the product formula and the
denominator ideal give
\begin{equation}
 J_T(y)^{1/2}\le\prod_v|\Phi_v(y)|,
 \qquad \operatorname N\mathfrak b(y)\le D_T(y).
 \label{gb36-local-indices}
\end{equation}
Indeed the generalized index is the product of
\(\operatorname N\mathfrak p^{\operatorname{ord}_{\mathfrak p}y}\)
over \(\mathfrak p\in T\); the omitted factors are at least one.
The second assertion follows by restricting the denominator conditions
to the places in \(T\).

Suppose \(|c_v|^{-1}\le x_v\le B\) and \(B\ge1\). The elementary
inequality
\[
 \min(1,|c_v\Phi_v(y)|^{-1})
 \le B\max(1,|\Phi_v(y)|)^{-1}
\]
and \eqref{gb36-local-indices} imply
\begin{align}
 &\prod_v\left(
 |c_v\Phi_v(y)|^{-K}
 \min(1,|c_v\Phi_v(y)|^{-1})^6\right)
 \frac{J_T(y)^{K/2}}{D_T(y)^3}\notag\\
 &\hspace{35mm}\le
       \left(\prod_v x_v^K B^6\right)\mathcal H(y)^{-3}.
 \label{gb36-pointwise-frequency}
\end{align}
The powers \(|\Phi_v(y)|^K\) supplied by the product formula cancel
the inverse powers in the archimedean factors. Therefore, for every
finite set of nonzero \(T\)-integers, its sum in
\eqref{gb36-pointwise-frequency} is at most
\(\prod_v x_v^K(bB^2)^3\), by \eqref{gb36-height-sum} and \(32\le b^3\).

Apply this with frequency coefficient \(c_v/s_{va}\), where
\(|c_v|^{-1}\le|M_v|/M\). Since \(|M_v|\ge1\),
\[
 |c_v/s_{va}|^{-1}\le x_v,
 \qquad x_v\le B:=b^{23(2\varrho+1)}.
\]
Moreover
\[
 (bB^2)^3=b^{3+138(2\varrho+1)}\le b^{n^9}.
\]
The global frequency majorant contains the additional factors
\(\Theta^f b^{2000n^9f}\) from the complex places and
\(b^{n^9f}\) from the finite places. Its sum is consequently bounded by
\begin{equation}
             \varepsilon=b^{2002n^9f}\mathcal D.
 \label{gb36-frequency-budget}
\end{equation}
This holds at both frequency scales in the sieve. For Poisson summation,
\(c_v=2\pi i/\Phi_v(\delta_E)\) and
\(|c_v|^{-1}=|M_v|/M\); for the unequal-last-entry terms,
\(c_v=M\) and \(|c_v|^{-1}\le|M_v|/M\).
The bound is uniform in the finite set of frequencies and in the stage.
It sums the stated local decay majorants; it does not prove the local
oscillatory estimates which supply those majorants.

\paragraph{The weighted count of parameter tuples.}
Let \(\mathcal A\subset E^\times\) be finite, with all its elements
integral off \(T\), and let \(0\le i\le\varrho\). For
\(p=(p_0,\ldots,p_{i-1})\in\mathcal A^i\), put
\[
 \delta_j=p_0\cdots p_j,
 \qquad c_{jv}=\prod_{a=0}^j s_{va}\qquad(0\le j<i).
\]
Set \(R_0=b^{60n^2}\). The global parameter weight is the product, over
\(j<i\), of
\[
 \left\{\prod_v
   \mathbf1_{|c_{jv}\Phi_v(\delta_j)|\le R_0}
   \max(1,|c_{jv}\Phi_v(\delta_j)|^{-1})^{n^6}\right\}
   \mathbf1_{\delta_j\in\mathcal O_T}
   J_T(\delta_j)^{n^6/2}.
\]
This is the weight \(H_i^{\rm glob}(p)\) used in the preceding
recursion. Its support and size can both be bounded independently of
the number of elements of \(\mathcal A\).

First,
\[
 c_{jv}^{-1}\le N^{j+1}\le b^{60n^2}=R_0.
\]
If the weight is nonzero, every \(\delta_j\) is integral at \(T\)
and off \(T\), hence lies in \(\mathcal O_E\), and
\[
           |\Phi_v(\delta_j)|\le R_0^2=:R=b^{120n^2}.
\]
Using \eqref{gb36-local-indices}, one factor before its power \(n^6\)
is bounded by
\[
 J_T(\delta_j)^{1/2}
    \prod_v\max(1,|c_{jv}\Phi_v(\delta_j)|^{-1})
 \le\prod_v\max(|\Phi_v(\delta_j)|,c_{jv}^{-1})
 \le R^f.
\]
Thus every tuple has weight at most \(b^{120n^8fi}\).

Second, the map \(p\mapsto(\delta_0,\ldots,\delta_{i-1})\) is
injective: recover \(p_0=\delta_0\) and
\(p_j=\delta_j/\delta_{j-1}\). Distinct tuples of algebraic integers
are separated by at least one in the maximum of their complex embedding
norms, because some nonzero integral difference has an embedding of
modulus at least one. Balls of radius \(1/2\) in this norm are
disjoint and lie in the ball of radius \(R+1/2\). Volume comparison in
real dimension \(2fi\) bounds the number of possible tuples by
\((1+2R)^{2fi}\). Since \(1+2R\le bR\) and \(i\le n\),
\begin{align}
 W_i:=\sum_{p\in\mathcal A^i}H_i^{\rm glob}(p)
 &\le b^{120n^8fi}(1+2R)^{2fi}\notag\\
 &\le b^{(120n^9+240n^3+2n)f}
 \le b^{130n^9f}.
 \label{gb36-head-sum}
\end{align}
The empty tuple satisfies the same estimate.

Write \(V=\operatorname{vol}(\widehat{\mathcal O}_E)
=(2/\operatorname{rd}_E)^f\). Since \(V\ge b^{-f}\) and
\(s_{va}\le b^{46\varrho}\), the Poisson constants satisfy
\[
 \prod_{a<i}c_a
 =\prod_{a<i}\frac{V}{\prod_v s_{va}^2}
 \ge b^{-i(1+92\varrho)f}\ge b^{-100n^2f}.
\]
Combining this with \eqref{gb36-head-sum} gives precisely
\begin{equation}
 W_i^2\le b^{400n^9f}\prod_{a<i}c_a.
 \label{gb36-head-square}
\end{equation}
Indeed \(260n^9+100n^2\le400n^9\).
Taking \(\Gamma=b^{400n^9f}\) and using
\(2n\le k\le b\le b^{n^9f}\), the error in the sieve is
\begin{equation}
 2n\Gamma\varepsilon\le b^{2403n^9f}\mathcal D.
 \label{gb36-sieve-error}
\end{equation}

\paragraph{Comparison with the second-moment bound.}
Let \(d_{\mathrm B}\) be the number
of tensor-product Bessel coordinates, \(e_{\mathrm B}\) their product
formal degree, \(h=\#\mathcal C\), and \(R_{\mathrm B}=|\bar R_0|\).
Write \(C\) and \(I\) for the main and identity second moments, so
\(I=R_{\mathrm B}h d_{\mathrm B}\), and retain \(\nu\) for the
unipotent covolume. The scalar in Siegel's step is denoted \(a_*\).
Put
\begin{gather*}
 c_G=\frac{\operatorname{vol}U(k)^2}
 {\operatorname{vol}U(k+2\varrho+1)\operatorname{vol}U(k-1)},
 \qquad
 \Theta=\pi^{(2\varrho+1)k}
      \frac{\operatorname{vol}U(k)}{\operatorname{vol}U(k+2\varrho+1)},\\
 \Lambda=\prod_v\prod_{a=0}^{\varrho}s_{va}^{k+2(\varrho-a)},\qquad
 r_0=\frac1{d_{\mathrm B}}
       \prod_v\left(\sqrt{c_G}
          \prod_{a=0}^{\varrho}s_{va}^{k-1+2(\varrho-a)}\right),\\
 w=V^n(d_{\mathrm B}/\Lambda)^2/c_G^f.
\end{gather*}
Direct cancellation of one power of each \(s_{va}\) gives
\begin{equation}
                 \prod_{a<n}c_a=r_0^2w.
 \label{gb36-poisson-cancellation}
\end{equation}
The arithmetic normalization and the two size estimates needed here are
\begin{equation}
 a_*w\le(1+b^{-9})Ce_{\mathrm B}\nu^2,
 \qquad d_{\mathrm B}\le b^{2kf},\qquad b^{11kf}I\le C.
 \label{gb36-fitted-inputs}
\end{equation}
The first is the prescribed mass estimate; the second is the Bessel-coordinate
dimension estimate; the third is the prescribed main-to-identity moment
separation. The following calculation uses exactly these assertions.

We first prove the remaining scalar estimate
\begin{equation}
                  a_*w\mathcal D\le b^{n^9f}d_{\mathrm B}I\nu^2.
 \label{gb36-decay-cancellation}
\end{equation}
This follows from the definitions, not from the first inequality in
\eqref{gb36-fitted-inputs}. To display the cancellation, put
\(s=\sqrt{\operatorname{rd}_E}\ge1\),
\(Q_0=Ms^2/(2\pi)\), \(x=Q_0^{2\varrho+1}/(MN)\), and
\(D=\varrho(2k+2\varrho+1)\). The norm of the different gives
\(\prod_v|M_v|=Q_0^f\); in particular \(Q_0\ge1\).
In these terms the defining constants are
\[
 a_*=R_{\mathrm B}h
       \left[M^D\frac{\pi^k}{(k-1)!N^k}s(2/s^2)^k\right]^f,
 \qquad
 \nu=\frac1\Lambda
       \left[\frac{M^D}{N^k}(s^2/2)^{\varrho(k+\varrho)}s^{\varrho}\right]^f.
\]
Set \(c_*=R_{\mathrm B}h(d_{\mathrm B}/\Lambda)^2\). Then
\(a_*w\mathcal D=c_*A^f\) and
\(d_{\mathrm B}I\nu^2=c_*B^f\), where
\begin{align*}
 A&=M^D\frac{\pi^k}{(k-1)!N^k}s(2/s^2)^k
                   \frac{(2/s^2)^n}{c_G}\Theta x^{k-n^7},\\
 B&=\left[\frac{M^D}{N^k}(s^2/2)^{\varrho(k+\varrho)}s^{\varrho}\right]^2.
\end{align*}
The quotient formula
\(\operatorname{vol}U(k)/\operatorname{vol}U(k-1)
=2\pi^k/(k-1)!\), which is the sphere volume in the prescribed
normalization, gives
\(\Theta/c_G=(k-1)!\pi^{2\varrho k}/2\). Substitution yields the
exact identity
\[
 \frac AB=
 (2/s^2)^{n+2\varrho^2}
 \frac{s^{1-2\varrho}}{2M^{\varrho(2\varrho+1)}}x^{-n^7}.
\]
Here \(2/s^2\le b\), \(s^{1-2\varrho}\le1\), and
\(x^{-1}\le MN\le b^{23+60n}\). Therefore
\[
 \frac AB\le b^{n+2\varrho^2+(23+60n)n^7}\le b^{n^9}.
\]
The last elementary exponent comparison follows from
\(n\ge100001\). Raising it to the power \(f\) proves
\eqref{gb36-decay-cancellation}.

Let \(\ell\le f\) be the number of marked places and put
\(Y=b^{-6k\ell}C\nu^2\). The mass term in the sieve is bounded using
\eqref{gb36-fitted-inputs} by
\[
 a_*w\left(\prod_v\frac{1+b^{-10}}{e_v}\right)
          (1+b^{-6})b^{-6k\ell}
 \le(1+b^{-9})^2(1+b^{-6})Y.
\]
Indeed \(\prod_v e_v=e_{\mathrm B}\), and
\((1+b^{-10})^f\le\exp(b^{-9}/1000)\le1+b^{-9}\).
The error term satisfies
\begin{align*}
 a_*w\,b^{2403n^9f}\mathcal D
 &\le b^{(2404n^9+2k)f}I\nu^2\\
 &\le b^{(2404n^9-9k)f}C\nu^2
 \le b^{-10}Y.
\end{align*}
For the last inequality it is enough that
\(2404n^9f+2kf+10+6k\ell\le11kf\); this follows at once from
\(\ell\le f\), \(f\ge1\), and \(k\ge512000n^9\).

Finally, for \(u=b^{-1}\le1/1000\),
\[
 (1+u^6)\bigl((1+u^9)^2(1+u^6)+u^{10}\bigr)\le1+u^4.
\]
For example, set \(t=u^4/100\). Each of \(u^6,u^9,u^{10}\) is at
most \(t\), and the left side is at most
\(1+t(5+7t+4t^2+t^3)\le1+17t\le1+u^4\).
Multiplying by the outer Siegel factor \(1+b^{-6}\), and using
\eqref{gb36-poisson-cancellation}, therefore gives the required upper bound
\begin{align*}
 &(1+b^{-6})a_*\Bigl(\prod_{a<n}c_a\Bigr)
 \left\{\left(\prod_v\frac{1+b^{-10}}{e_v}\right)
                (1+b^{-6})b^{-6k\ell}
            +b^{2403n^9f}\mathcal D\right\}\\
 &\hspace{30mm}\le r_0^2(1+b^{-4})b^{-6k\ell}C\nu^2.
\end{align*}

The archimedean bounds in this estimate are
\eqref{complex-all-wave36} and \eqref{complex-all-heads36}.
It remains to verify the three inequalities in \eqref{gb36-fitted-inputs}
for the data of Section~\ref{full:data}.

{\raggedright\textit{Lean references.}
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/Frequencies.lean}{\texttt{Frequencies.lean}}
proves the denominator and height estimates;
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/GlobalSieve.lean}{\texttt{GlobalSieve.lean}}
contains \texttt{boundsDecay\_\allowbreak prod},
\texttt{sum\_\allowbreak globalWeight\_\allowbreak le}, and
\texttt{sq\_\allowbreak sum\_\allowbreak globalWeight\_\allowbreak le};
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/MainTerm/EnergyEstimate.lean}{\texttt{EnergyEstimate.lean}}
contains \texttt{prod\_\allowbreak poissonConst\_\allowbreak eq},
\texttt{scaledSiegelConst\_\allowbreak mul\_\allowbreak decayConst\_\allowbreak le}, and
\texttt{sieve\_\allowbreak constant\_\allowbreak le}.
The prescribed inputs are established for the constructed data in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/FillingAdmissible.lean}{\texttt{FillingAdmissible.lean}};
their scalar and representation-theoretic reconstruction follows below.\par}

\paragraph{Three inequalities for the chosen datum.}
We verify \eqref{gb36-fitted-inputs} for the field, source level,
compact type and Haar measures of the preceding mass and covolume
calculations. Here \(L=\log b\),
and \(m=2\varrho+2=2n\) denotes the number of arithmetic lifts;
thus \(r=k+m-1\). This local use of \(m\) differs from the
abbreviation \(m=n-1\) in the preceding complex-place proof.
This paragraph concerns dimensions
and scalar normalizations; it does not use a bound for a measured
Poincar\'e block.

\textit{The mass normalization is already available.}
The calculation in ``Cancellation with the unipotent covolume and the
real fibre'' gave
\[
 \frac{A_*V^n}{C e_B c_G^f(\nu L_*/d_B)^2}
 =\frac{F_*m_r}{Q_Nm_k}\frac{Q_N}{(N^k-1)^f}
 \le1+b^{-9}.
\]
In the notation of the numerical bound,
\(a_*=A_*\), \(\Lambda=L_*\), \(d_{\mathrm B}=d_B\),
\(e_{\mathrm B}=e_B\), and
\(w=V^n(d_B/L_*)^2/c_G^f\). Multiplying by the positive denominator
therefore gives, on this very datum,
\begin{equation}
                  a_*w\le(1+b^{-9})Ce_B\nu^2.
 \label{fit36-mass-interface}
\end{equation}
The source is
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/FillingAdmissible.lean}{\texttt{FillingAdmissible.lean}},
declaration \texttt{scaledSiegelConst\_\allowbreak le}.

\textit{The number of compact coordinates.}
At \(v\) the compact type is \(\operatorname{Sym}^{a_v}\mathbb C^k\),
where \(a_v=\mathrm{columnCount}(v,1)\le a=xb\). Its dimension
\(d_v=\binom{k+a_v-1}{k-1}\) gives a single product for both bounds:
\begin{gather}
 d_B=\prod_v d_v\le b^{2kf},
 \label{fit36-dimension}\\
 1\le d_B((k-1)!)^f
   =\prod_v\prod_{i=1}^{k-1}(a_v+i)\le b^{5kf/4}.
 \label{fit36-dimension-factorial}
\end{gather}
Indeed \(k+a\le2xb\le b^{5/4}\) eventually, since \(k\le3x^5\)
and \(b\ge x^{36}\). The factorials in the second line are the ones
left by the formal degree and the genus mass below.
\leanref{\src{New/Spanning/Unfolding/FillingAdmissible}{207}{card_besselCoord_mul_factorial_le}}

\textit{The formal degree on the chosen parameter.}
Write \(\kappa_v\) for the integral weight at the place \(v\) in this
paragraph, and put \(S=\sum_v\log\kappa_v\). Thus \(0\le S\le fL\).
The rank \(k\) is even. With \(\Delta=2r^8\), the ordered row parameter
is
\[
 \varsigma_{v,i}=k/2-1-i\quad(0\le i<k-1),\qquad
 \varsigma_{v,k-2+j}=-\kappa_v-j\Delta\quad(1\le j\le m).
\]
In the prescribed Haar normalization the Harish--Chandra degree formula
is
\begin{equation}
 e_v=\prod_{l=k-1}^{r-1}
       \frac{\prod_{0\le i<l}(\varsigma_{v,i}-\varsigma_{v,l})}{l!}.
 \label{fit36-degree-product}
\end{equation}
For \(l<k-1\), the differences in the full formula are \(l-i\),
whose product is \(l!\); those factors have cancelled. Thus no
additional compact dimension or volume factor is omitted in
\eqref{fit36-degree-product}.

In the last \(m\) rows, the differences between tail entries are
\((j-i)\Delta\) for \(1\le i<j\le m\). Their product at each place is
\(\Delta^{\binom m2}\prod_{j=1}^{m-1}j!\).
Each of the \(m(k-1)\) differences between a tail entry and an initial
entry lies in \([\kappa_v,\kappa_v+2m\Delta]\) and hence has logarithm
in \([\log\kappa_v,\log\kappa_v+1/x]\).
Indeed \(2m\Delta\le x^{42}\le\kappa_v/x\) eventually, by
\(m\le2\sqrt x,\ r\le3x^5,\ \kappa_v\ge xb/x_1\) and
\(b\ge x_1^{10^6}\), \(x_1\ge x^{10^6}\).
Thus \eqref{fit36-degree-product} gives
\begin{equation}
\begin{aligned}
 \log e_B+f\sum_{l=k-1}^{r-1}\log(l!)&=m(k-1)S+E_{\rm deg},\\
 0\le E_{\rm deg}-f\log\!\left(\Delta^{\binom m2}
            \prod_{j=1}^{m-1}j!\right)&\le fm(k-1)/x .
\end{aligned}
 \label{fit36-degree-error}
\end{equation}
\leanref{Lean bounds all the tail differences by the largest difference.
Here their product is a Vandermonde determinant.
\src{New/Spanning/Unfolding/FillingAdmissible}{278}{log_filling_besselDegree_mem_Icc}}

\textit{The ratio of the two moments.}
The free source-level count proved above is
\(n_X=H(N^k-1)^fm_k\), and \(|\bar R_0|=Hu_M\), where
\(u_M=M^{f\varrho(2k+2\varrho+1)}\). Thus the definitions
\(C=(n_Xd_B)^2/(e_Bm_r)\) and \(I=|\bar R_0|n_Xd_B\) give the
exact identity
\begin{equation}
 \frac CI=
 \frac{d_B(N^k-1)^f m_k}{e_Bm_r u_M}.
 \label{fit36-ratio-identity}
\end{equation}
All factors are positive. This is
\texttt{mainSecondMoment\_\allowbreak div\_\allowbreak identitySecondMoment\_\allowbreak eq}.

Let \(R_E=\operatorname{rd}_E\). The genus-mass calculation already
proved in the note gives
\begin{equation}
 \log\frac{m_r}{m_k}
 =f\sum_{j=k}^{r-1}
       \left((j+\tfrac12)\log R_E+\log(j!)-(j+1)\log(2\pi)\right)
       +E_{\rm mass},
 \quad |E_{\rm mass}|\le4f\,2^{-k}.
 \label{fit36-mass-error}
\end{equation}
Indeed its error at step \(j\) is
\(\log L_{E^+}(j+1,\eta^{j+1})\), of modulus at most
\(4f2^{-(j+1)}\); sum the geometric series. This uses the same
standard lattice and Haar normalization as \eqref{fit36-ratio-identity}.

Put
\[
 G=\log\frac{MR_E}{2\pi},\qquad
 h_0=\log\frac{\sqrt{R_E}}{2\pi}.
\]
Proposition~\ref{prop:scales} chooses the fine prime in a dyadic interval, so
\[
 \log N=mS/f+(m-1)G-\tfrac{15}{2}L+E_N,
 \qquad 0\le E_N\le\log 2 .
\]
Also write \(e_N=\log(1-N^{-k})\), so
\(-2/N\le e_N\le0\). Substituting these formulas,
\eqref{fit36-degree-error}, and \eqref{fit36-mass-error} into
\eqref{fit36-ratio-identity}, all factorials cancel except
\((k-1)!\). The result is
\begin{align}
 \log(C/I)
 &=fk\bigl(\log M-\tfrac{15}{2}L\bigr)
       +\log\bigl(d_B((k-1)!)^f\bigr)+T,\label{fit36-ratio-center}\\
 T&=mS-f(m-1)(\varrho G+h_0)
           +fkE_N-E_{\rm deg}-E_{\rm mass}+fe_N.
 \label{fit36-ratio-remainder}
\end{align}
Here \(\sum_{j=k}^{r-1}j=(m-1)(k+\varrho)\), since \(r=k+m-1\)
and \(m=2\varrho+2\). The power \(u_M\) cancels the remaining unipotent
factor. As \(S\le fL\), \(G,|h_0|\ll L\), and \(\log(m\Delta)\ll\log x\ll L\),
equations \eqref{fit36-degree-error}--\eqref{fit36-ratio-remainder} give
\begin{equation}
 \frac{T}{fk}=E_N+
 O\!\left(\frac{m^2L}{k}+\frac{m}{x}+\frac1k\right)
       =E_N+O(x^{-1/2}).
 \label{fit36-quarter-error}
\end{equation}
We used \(m\le2\sqrt{x}\), \(k\ge x^5/2\) and \(L^{100}\le x\).
In particular \(|T|\le fkL/4\) for sufficiently large \(x\).
Inserting this and \eqref{fit36-dimension-factorial} into
\eqref{fit36-ratio-center} gives
\begin{equation}
             b^{11kf}\le\frac CI\le(M/b^6)^{kf}.
 \label{fit36-ratio-range}
\end{equation}
For the lower bound use \(M\ge b^{20}\); for the upper bound the
exponent of \(b\) is \(-15/2+5/4+1/4=-6\).
\leanref{The formal comparison allows \(E_N\le\sqrt L\).
The dyadic interval and the product in \eqref{fit36-degree-error}
give the error in \eqref{fit36-quarter-error}.
\src{New/Spanning/Unfolding/FillingAdmissible}{692}{mainSecondMoment_div_identitySecondMoment_mem_Icc}}

Equations \eqref{fit36-mass-interface}, \eqref{fit36-dimension}, and
\eqref{fit36-ratio-range} discharge the three scalar hypotheses in
\eqref{gb36-fitted-inputs}. They use the compact type and formal degree
of the specified representation and the earlier genus-mass and source
lattice identities. They do not assert that an arbitrary chosen
Poincar\'e map has those coordinates, or prove any local oscillatory,
shortness, denominator, or height estimate for that map.

{\raggedright\textit{Further Lean references.}
The explicit weights, row parameter, and chosen level are in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Reduction/Data/LevelAndTwists.lean}{\texttt{LevelAndTwists.lean}},
declarations \texttt{targetParameter\_\allowbreak eq},
\texttt{log\_\allowbreak liftWeight\_\allowbreak le}, and
\texttt{log\_\allowbreak N\_\allowbreak mem\_\allowbreak Icc\_\allowbreak logLevelTarget}.
The sphere-product comparison is in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Spanning/Unfolding/FrameMass.lean}{\texttt{FrameMass.lean}},
declarations \texttt{log\_\allowbreak prod\_\allowbreak unitSphereMass},
\texttt{abs\_\allowbreak log\_\allowbreak prod\_\allowbreak unitSphereMass\_\allowbreak sub\_\allowbreak le}, and
\texttt{prod\_\allowbreak frameMass\_\allowbreak mul\_\allowbreak le}.\par}

There is a shorter summation once these normalized estimates are
available. At a fixed stage \(i<\varrho\), let \(t,u\) range over the
finite alphabet in \(E^\times\) and \(w_t\) be the sum of the actual
nonnegative global weights of prefixes ending in \(t\). For \(t\ne u\)
put \(y_{tu}=(t^{-1}-u^{-1})/M\) and form the matrix
\(B_{tu}=\beta(((M/r_v)\Phi_v(y_{tu}))_v,(y_{tu})_T)\), with zero
diagonal. Here \(r_v\) is the prescribed frame scale squared at \(i\) and
\(\beta\ge0\) is the global frequency majorant. The inverses of the
entries and of \(M\) are integral off \(T\). For fixed \(t\), the
nonzero \(y_{tu}\) are distinct, and the same holds for fixed \(u\).
The stated bound \(\sum_y\beta\le\varepsilon\) on finite sets of
such frequencies at this scale therefore bounds each row and each
column sum. Using \(2w_t w_u\le w_t^2+w_u^2\), the total absolute
unequal-entry contribution is at most \(\varepsilon\sum_t w_t^2\).
Equal last entries give precisely the original density sum.
\Slink{New/Spanning/MainTerm/GlobalSieve}{L508-L521}{Admissible scales and frequency budget},
\Slink{New/Spanning/MainTerm/GlobalSieve}{L649-L724}{reciprocal heads and the equal-entry sum},
\Slink{New/Spanning/MainTerm/GlobalSieve}{L921-L929}{global head weights}.

\subsection{The period map and its matrix coefficients}
\label{block36-identification}

We identify the operators in the moment estimates with the blocks of
the Poincar\'e map by using the normalized Bessel functions, the free
source level and the absolute convergence estimates proved above.
Write \(\mathcal G\) for the adelic unitary group of \(Y_0\) and \(G\)
for its finite residue group.

\paragraph{The finite frame and the two projectors.}
Let \(F=E^+\), let \(H=U(X_0)\), and write \(R=U\rtimes H\) for the
Bessel subgroup of the algebraic group of \(Y_0\).  Let
\(\Gamma=U(Y_0)(F)\), let \(K\) be the full integral finite level, and
let \(J\triangleleft K\) be the principal level at the chosen places.
Then \(K/J=G\).  The target before imposing its good types is the
space \(T\) of \(J\)-invariant automorphic forms of the prescribed
archimedean type.  Here a form means a bounded continuous
left \(\Gamma\)-invariant function fixed by right convolution with
the kernel \(e_\infty\) defined below.  Thus each \(y\in T\) has a
bound \(|y(g)|\le C_y\) on all of \(\mathcal G\); no bound uniform
in \(y\) is required.  This is the definition of the form space used
for the principal-level target.
\Slink{Lib/Adelic/AutomorphicForms/Basic}{L121-L129}{Bounded forms of a coefficient type}.
Its inner product is
\[
 \langle y,z\rangle_T
   =\int_{\Gamma\backslash\mathcal G}\overline{y(g)}z(g)\,dg.
\]
The quotient measure is induced by the specified product Haar measure
on \(\mathcal G=G_\infty G_{\mathrm{fin}}\).
Right translation by a lift \(k_s\in K\) defines
\(\rho(s)y(g)=y(gk_s)\).  It is independent of the lift and unitary.

There are two different projectors in this construction.  The
archimedean coefficient kernel is
\begin{equation}
 e_\infty(x)=\prod_{v\mid\infty}
      e_v\overline{c_v(\iota_{\infty,v}(x_v))},
 \qquad e_B=\prod_{v\mid\infty}e_v,
 \label{block36-infinite-kernel}
\end{equation}
where \(\iota_\infty\) is the product of the fixed sign-frame group
isomorphisms to the groups \(G_v\).
Right convolution with \(e_\infty\) selects the prescribed coefficient
type.  Schur orthogonality gives its self-adjoint idempotence, and the
large-gap estimates give \(e_\infty\in L^1(G_\infty)\).
The finite group projector \(e\) selecting the good residue types will
be identified below.  These projectors act in different variables.

The fit between the lattice coordinates used in the amplitudes and
the orthonormal finite coordinates of \(Y_0\) is exact.  Put
\(u=\mathrm{latticeScale}(0)\) and let \(\eta=u^{-1}\) act centrally
on \(X_0\).  Comparing the middle and string blocks of the displayed
graded lattice basis gives
\[
 L_{\mathrm{graded}}=u\,\iota(\eta)L_{\mathrm{filling}}.
 \tag{F}
\]
The finite frame of \(Y_0\) is \(L_{\mathrm{graded}}k_0\), where
\(k_0\in\mathrm{GL}_r(\widehat{\mathcal O}_E)\) reduces to \(1\) at
every chosen place.  Consequently the finite coordinate map
\(\Psi\) is conjugation by \(k_0\) on integral matrices.  Thus
\begin{equation}
 k\in K\Longleftrightarrow\Psi(k)\in K_{\mathrm{filling}},
 \quad
 k\in J\Longleftrightarrow\Psi(k)\in J_{\mathrm{filling}},
 \quad
 \operatorname{red}\Psi(k)=\operatorname{red}k.
 \label{block36-finite-fit}
\end{equation}
Indeed reduction commutes with multiplication, and
\(\operatorname{red}k_0=1\).  The scalar \(u\) in (F) disappears
under conjugation; its middle-block correction is precisely \(\eta\).

the frame \(k_0\) can be obtained by first
orthonormalizing the unimodular graded lattice at the finite places,
then multiplying this orthonormal frame by an integral unitary matrix
with inverse reductions at the chosen split places.  At a split place,
a matrix on the chosen factor lifts arbitrarily and determines the
inverse adjoint on the conjugate factor.  This proves the required
surjectivity of reduction.  The only classification used here is the
usual local classification of unimodular Hermitian lattices over the
split or unramified quadratic local extension present in this datum.
These are the only cases: for any finite rational prime \(p\), the
cyclotomic part of \(E\) contains a root of unity of odd order prime
to \(p\), on which complex conjugation is nontrivial.  Inertia at
\(p\) acts trivially on that root, so it cannot contain complex
conjugation.  Hence \(E/E^+\) is unramified at every finite place.

Let \(\chi:G_\infty\longrightarrow\prod_v G_v\) be the real coordinate
map to the groups used for the local Bessel functions.  More explicitly,
put \(q_\infty=\chi(1)\).  Then
\[
 \chi(x)=q_\infty\iota_\infty(x),\qquad
 \vartheta_\infty(s)
    =q_\infty\iota_\infty(s)q_\infty^{-1},\qquad
 \chi(sx)=\vartheta_\infty(s)\chi(x).
\]
The variable in the product of the local Bessel groups corresponding
to \(s\in R(F_\infty)\) is \(\vartheta_\infty(s)\).
Thus \(\chi\) need not be a homomorphism.  The exact identity needed
for coefficient arguments is
\begin{equation}
 \chi(g)^{-1}\vartheta_\infty(s)\chi(x)
       =\iota_\infty(g^{-1}sx).
 \label{block36-real-coefficient}
\end{equation}
Both factors \(q_\infty^{-1}q_\infty\) cancel upon substitution.
The sign-frame isomorphism carries the specified Haar measures to
each other, and left translation by \(q_\infty\) preserves Haar, so
\[
 \chi_*(dx)=\prod_v dg_v.
 \tag{M}
\]
For a rational point \(\gamma\), these coordinates satisfy
\(\chi(\gamma_\infty x)=\gamma_{\mathrm{fill},\infty}\chi(x)\).
They are the same coordinates that occur in the amplitude integrals.

\paragraph{Source coordinates and the central translation.}
Let \(J_H\) be the source level and
\(\mathcal C=H(F)\backslash H(\mathbb A_f)/J_H\).
The free-level proof above shows that every stabilizer is trivial.
Evaluation at representatives \(c\) therefore gives a linear
isomorphism between source forms at this level and arbitrary vectors
of their compact coefficient space, one for each \(c\in\mathcal C\).

Let \(V_H\) be that coefficient space, let \(I\) index the tensor
product of the Bessel value spaces, and write
\(\sigma=\bigotimes_v\sigma_v\) for the compact representation on
the Bessel values.  The equality of the prescribed compact types gives
an invertible map
\(A:V_H\longrightarrow\mathbb C^I\), with values interpreted as row
vectors, such that
\[
 A(\tau(h)\zeta)=(A\zeta)\sigma(h)^{-1}.
 \tag{D}
\]
Here \(\tau\) is the action on source values.  Take \(A\) to be the
fixed intertwiner used in \texttt{sourceFormCoords}, called
\texttt{weylBesselEquiv} in the source.  It is obtained by choosing
local intertwiners between the representations of the same highest
weight and taking their tensor product.  This is the dual-coordinate
convention; the inverse in (D) is essential.

For an original source form \(\phi\), set
\(\psi=T_{\eta^{-1}}\phi\), where \(T\) denotes the central finite
translation, and put
\begin{equation}
 C\phi(c,i)=(A\psi(c))_i,
 \qquad
 C:X_{\mathrm{alg}}\xrightarrow{\ \sim\ }
 X_{\mathrm{coord}}=\mathbb C^{\mathcal C\times I}.
 \label{block36-source-coordinates}
\end{equation}
For this datum \(T_{\eta^{-1}}\) is the translation by
\(\mathrm{latticeScale}(0)\).
This is precisely the source-coordinate map used by the filling
construction.  It is a linear equivalence.  The Hilbert space in the
second-moment argument is \(X_{\mathrm{coord}}\) with its ordinary
Euclidean inner product; equivalently one can transport that inner
product to \(X_{\mathrm{alg}}\) using \(C\).
No assertion that arbitrary algebraic coordinates are orthonormal is
needed.

Let \(h_c\) be the class representative in filling coordinates and set
\[
 \widetilde h_c=\Psi^{-1}\bigl(\iota(\eta)^{-1}h_c\bigr).
\]
In the Bessel group this is the finite point
\(\iota(c\eta^{-1})\).  A rational point has finite coordinate image
\[
 \Psi(\gamma_f)
   =\iota(\eta)^{-1}\gamma_{\mathrm{fill},f}\iota(\eta).
\]
The central factors therefore cancel in
\[
 \Psi(\widetilde h_c^{-1}\gamma_f\widetilde h_{c'})
    =h_c^{-1}\gamma_{\mathrm{fill},f}h_{c'}.
 \tag{R}
\]
It follows from (R) and the residue-preserving property of \(\Psi\)
that the rational-return set used below is exactly
\(\mathcal T(c,s,c')\) of the amplitude definition.

\paragraph{Convergence of the Poincar\'e series.}
Write \(W(y)=\bigotimes_vW_v(y_v)\) for the full normalized Bessel
function, and \(\beta_c\) for the class cutoff.  For \(a=(c,i)\) define
\begin{equation}
 f_{c,i}(x,k)
   =\beta_c(\chi(x))\,W_i(\chi(x))\,
       {\bf1}_{\widetilde h_cJ}(k),\qquad
 \mathcal P_{c,i}(g)=\sum_{\gamma\in\Gamma}f_{c,i}(\gamma g).
 \label{block36-seed-series}
\end{equation}
The cutoff here is the class cutoff.  The function \(W\) has not been
replaced by its archimedean truncation.

Here is a direct convergence check using the estimates already proved.
Let \(i_0=r^3f\), let \(U(y)\) be the product of the scaled Bessel
lengths, and let \(a_v\) be the finite constants in the local positive
majorants.  The weighted frame-packing argument gives, uniformly in
\(y,c,s\),
\[
 \sum_{c',\,\gamma\in\mathcal T(c,s,c')}
      \beta_{c'}(\gamma^{-1}y)U(\gamma^{-1}y)^{-i_0}
       \le 2b^{12n^3rf}.
\]
The local majorants give
\(\|W(z)\|\le(\prod_v a_v)U(z)^{-i_0}\).
Thus the corresponding sum with \(\|W(\gamma^{-1}y)\|\) is uniformly
bounded.  To apply this to an arbitrary point \(g\) in
\eqref{block36-seed-series}, either every finite-level indicator
vanishes, or choose one surviving rational translate \(\delta\).
Every other surviving translate is uniquely
\(\gamma^{-1}\delta\), with
\(\gamma\in\mathcal T(c,1,c)\).  The preceding bound at the real
point of \(\delta g\) proves
\[
 \sup_g\sum_{\delta\in\Gamma}|f_{c,i}(\delta g)|
   \le 2b^{12n^3rf}\prod_v a_v<\infty.
 \tag{C}
\]
The quotient \(\Gamma\backslash\mathcal G\) has finite volume.
Tonelli and (C) show that every seed is integrable and every series
is bounded and square integrable.  Multiplying by any bounded
automorphic form is consequently compatible with unfolding.

Let \(U_c\) be the rational unipotents satisfying
\(h_c^{-1}u_fh_c\in J_{\mathrm{filling}}\).
The class cutoff satisfies
\(\sum_{u\in U_c}\beta_c(u_\infty y)=1\).
The full Bessel vector is invariant under these rational translates:
its finite character is trivial on the principal level, and its
adelic character is trivial on rational points.  Hence grouping the
series first over \(U_c\) removes the class cutoff and leaves a
translate of \(W_i\), multiplied by its finite-level indicator.
The reproduction identity for \(W\) shows that each such grouped
term is fixed by right convolution with \(e_\infty\).
Bound (C) and \(e_\infty\in L^1\) allow convolution to pass through
the sum.  The result is therefore fixed by the prescribed kernel,
left \(\Gamma\)-invariant and right \(J\)-invariant.
Convolution with this continuous integrable kernel also gives its
continuous representative.  Thus it belongs to the same principal
target \(T\).  Define the linear map
\(\mathcal P:X_{\mathrm{coord}}\longrightarrow T\)
by the columns \(\mathcal P_{c,i}\).

Unfolding a single series and then integrating over
\(\widetilde h_cJ\) proves, for a bounded automorphic function \(z\)
of principal level,
\begin{equation}
 \int_{[\mathcal G]}z(g)\mathcal P(v)(g)\,dg
 =\operatorname{vol}(J)\sum_c
    \int_{G_\infty}\beta_c(\chi(x))
       \left(\sum_i v_{c,i}W_i(\chi(x))\right)
       z(x,\widetilde h_c)\,dx.
 \label{block36-single-unfold}
\end{equation}
In the finite integral \(z(x,\widetilde h_cj)\) is constant in \(j\).
The coefficient is therefore \(\operatorname{vol}(J)\).

\paragraph{Evaluation of the period at a single point.}
We next identify \(\mathcal P C\) with the map defined by the Bessel
period.  This step matters because the subsequent determinant
construction uses that period-defined map.

At each infinite place the local vector has the construction
already established in the local-period argument:
\[
 W_v(y)=a'_v\int_{R_v}
    c_v(x_v^{-1}sy)\,\chi_v(s)^{-1}
       \sigma_v(h_s)^{-1}u_v\,ds_v.
 \tag{A}
\]
Here \(a'_v\) is its fixed normalization, \(x_v\) its chosen stationary
point, and the integral is absolutely convergent.
Choose \(g_0\in G_\infty\) with \(\chi(g_0)=(x_v)_v\).
In (A), the local variable \(s_v\) corresponding to a real Bessel
point \(s\) is \(\vartheta_\infty(s)_v\).  In particular
\[
 \prod_v c_v\!\left(
      \chi(g_0)_v^{-1}\vartheta_\infty(s^{-1})_v\chi(x)_v
             \right)
     =e_B^{-1}\overline{e_\infty(g_0^{-1}s^{-1}x)}
\]
by \eqref{block36-real-coefficient}; this verifies the coefficient
argument without treating \(\chi\) as a group homomorphism.
The product of the local Haar measures on \(R_v\), transported to
\(R(F_\infty)\), is \(c_\infty\,ds\) for a fixed
\(c_\infty>0\).  This follows from uniqueness of Haar measure.
Put \(w=\bigotimes_vu_v\) and define the fixed functional
\begin{equation}
 t_0(\zeta)=
     \frac{c_\infty\prod_v a'_v}{e_B}\,(A\zeta)\cdot w.
 \label{block36-functional}
\end{equation}
Tensoring (A), applying Fubini, using (D), and then replacing
\(s\) by \(s^{-1}\) gives
\begin{equation}
 (A\psi(c))\cdot W(\chi(x))
  =\int_{R(F_\infty)}
      \overline{e_\infty(g_0^{-1}s^{-1}x)}
      \,\mathcal W_{t_0}(T_\eta\psi;s,\widetilde h_c)\,ds.
 \label{block36-bessel-integral}
\end{equation}
The inverse-variable substitution preserves measure because
\(R(F_\infty)\) is unimodular.  Explicitly its character becomes
\(\chi_R(s)\), and its coefficient becomes
\(t_0(\tau(h_s)^{-1}\psi(c))\), exactly the definition of
\(\mathcal W_{t_0}\) on this class.
The character agrees with the datum's generic character because
\[
 \jmath\,\mathrm{genericConst}=-(M\delta_E)^{-1}.
\]
This equality is part of the displayed grading; it checks the sign
and conductor of the period.  In particular \(g_0,t_0\) are fixed
before either \(\psi\) or a target test form is selected.

We record the quotient-measure computation.  Set
\(J'=R(\mathbb A_f)\cap J\).
The natural decomposition is
\[
 R(F)\backslash R(\mathbb A)/J'
     =\coprod_{c\in\mathcal C}U_c\backslash R(F_\infty).
 \tag{Q}
\]
To see surjectivity, decompose a point of \(R\) into its unipotent
and \(H\) parts, select the class of the latter, and approximate the
finite unipotent part by a rational unipotent.
Such approximation follows by applying the Chinese remainder theorem
successively in additive coordinates of the unipotent group.
For disjointness, a rational Bessel element connecting two class
cosets first identifies their \(H\)-classes.  Its remaining rational
\(H\)-component is a source-class stabilizer and is therefore \(1\).
The remaining element is precisely in \(U_c\).

The fixed Haar measure on \(R(\mathbb A)\) is a positive multiple
of the product of \(ds\) and a Haar measure on \(R(\mathbb A_f)\).
Integrating that finite factor over \(J'\) gives a number
\(v_{J'}>0\), independent of \(c\).  Thus (Q), or equivalently its
cutoff partition of unity, gives
\begin{equation}
 \int_{[R]}F(r)\,dr
    =v_{J'}\sum_c\int_{R(F_\infty)}
         \beta_c(\chi(s))F(s,\widetilde h_c)\,ds
 \label{block36-period-disintegration}
\end{equation}
for every integrable left rational-invariant, right \(J'\)-invariant
function \(F\).  This formula uses the Bessel measure \(dr\);
no normalization of it has been assumed.

Insert \eqref{block36-bessel-integral} into
\eqref{block36-single-unfold}, taking \(z=\overline y\) for \(y\in T\).
The class-cutoff quotient can be moved from the \(x\) variable to the
\(s\) variable.  Indeed the integrand is invariant under simultaneous
left multiplication of \((s,x)\) by \(U_c\); insert the sum of the
translates of either cutoff, which is \(1\), and change variables
term by term.  Absolute integrability follows from boundedness of
\(y\), \(e_\infty\in L^1\), and integrability of
\(\mathcal W_{t_0}\) on \(U_c\backslash R(F_\infty)\).
The last property follows also from (Q): the source period function
is continuous on the compact quotient \([R]\).
After moving the cutoff, the inner integral is
\[
 \int_{G_\infty}
   \overline{e_\infty(g_0^{-1}s^{-1}x)}
     \,\overline{y(x,\widetilde h_c)}\,dx
   =\overline{y(sg_0,\widetilde h_c)}.
\]
This is the conjugate coefficient-projector identity, with the
substitution \(x=sg_0z\).
Now apply \eqref{block36-period-disintegration} and put
\[
 t=\frac{\operatorname{vol}(J)}{v_{J'}}t_0.
\]
We obtain, simultaneously for every source form \(\phi\) and
every \(y\in T\),
\begin{equation}
 \langle y,\mathcal P C\phi\rangle_T
   =\int_{[R]}\mathcal W_t(\phi;r)\,
           \overline{y(rg_0)}\,dr.
 \label{block36-period-identity}
\end{equation}
Here the central translations cancel:
\(T_\eta\psi=T_\eta T_{\eta^{-1}}\phi=\phi\).
Both Haar ratios have been absorbed into the one fixed functional
\(t\).  No factor depending on a source vector, class, target vector,
or translate has been introduced.

By the defining property of the period map \(\Pi\), the right side of
\eqref{block36-period-identity} is \(\langle y,\Pi\phi\rangle_T\).
Nondegeneracy of the Petersson inner product gives
\begin{equation}
                    \Pi=\mathcal P C.
 \label{block36-map-identity}
\end{equation}

\paragraph{The Petersson block and its scale.}
For \(s\in G\), unfold the second factor of
\(\langle\rho(s)\mathcal P_{c',j},\mathcal P_{c,i}\rangle_T\)
by \eqref{block36-single-unfold}.  The translated first factor is
still right \(J\)-invariant because \(J\triangleleft K\).
At the point \((x,\widetilde h_ck_s)\), its series is
\[
 \mathcal P_{c',j}(x,\widetilde h_ck_s)
   =\sum_{\gamma\in\mathcal T(c,s,c')}
       \beta_{c'}(\gamma^{-1}\chi(x))
       W_j(\gamma^{-1}\chi(x)).
\]
To check the indexing, its \(\gamma^{-1}\)-term survives exactly when
\(\widetilde h_{c'}^{-1}\gamma_f^{-1}\widetilde h_ck_s\in J\),
or equivalently
\(\widetilde h_c^{-1}\gamma_f\widetilde h_{c'}\in k_sJ\).
Equation (R) turns this into the integral return with reduction \(s\).

Using (M) now proves the exact formula
\begin{equation}
 \langle\rho(s)\mathcal P_{c',j},\mathcal P_{c,i}\rangle_T
  =\operatorname{vol}(J)
      \sum_{\gamma\in\mathcal T(c,s,c')}
        \int \beta_c(y)\beta_{c'}(\gamma^{-1}y)
             W_i(y)\overline{W_j(\gamma^{-1}y)}\,dy.
 \label{block36-unscaled-block}
\end{equation}
The positive amplitude majorant proved above justifies exchanging
this sum and integral.  In particular these are the full amplitude
blocks, with both class cutoffs and the original unipotent measure.

The common unipotent covolume is the same \(\nu>0\) that appears in
the class-cutoff identity
\(\int_{U(F_\infty)}\beta_c(uy)\,du=\nu\).
Set
\[
 \alpha=(\operatorname{vol}(J)\nu)^{-1/2}>0,\qquad
 L=\alpha\,\Pi C^{-1}=\alpha\,\mathcal P.
\]
Since the inner product is conjugate linear in its first variable,
the scalar in its two arguments contributes \(\alpha^2\).
Equation \eqref{block36-unscaled-block} therefore becomes
\begin{equation}
 {\displaystyle
 \langle\rho(s)L e_{c',j},L e_{c,i}\rangle_T
   =\nu^{-1}A(c,s,c')_{ij}.}
 \label{block36-amplitude-blocks}
\end{equation}
With \(P_s=L^*\rho(s)L\), the matrix entry in this basis is
\[
 (P_s)_{(c,i),(c',j)}
   =\langle e_{c,i},P_se_{c',j}\rangle
   =\nu^{-1}\overline{A(c,s,c')_{ij}}.
\]
Thus
\(\|P_s\|_{\HS}^2=\nu^{-2}\sum_{c,c',i,j}|A(c,s,c')_{ij}|^2\),
exactly the second moment used throughout this section.

\paragraph{The same good projector and the same arithmetic maps.}
At a chosen place \(w\), let \(z_{w,\lambda}\) be the central
orthogonal idempotent for the finite type labelled by \(\lambda\).
These idempotents are pairwise orthogonal.
For \(i=0,1\), define in the group algebra above \(p_i\)
\[
 z_i=\sum_{\lambda\in\mathrm{Good}_i}
              \bigotimes_{w\mid p_i}z_{w,\lambda_w}.
\]
The families \(\mathrm{Good}_i\) are exactly the good tuples from the
finite character calculation.  Expanding the product shows
\begin{equation}
 z_0\otimes z_1
  =\sum_{\lambda_0\in\mathrm{Good}_0,\,
         \lambda_1\in\mathrm{Good}_1}
       \bigotimes_{i,w\mid p_i}z_{w,\lambda_{i,w}}
  =e_0,
 \label{block36-good-idempotent}
\end{equation}
where the last expression is the group-algebra idempotent defining
the target of prescribed finite type. The equality holds coefficient
by coefficient. Reindexing the product residue group introduces no
factor of \(|G|\).
Since \(\rho\) is unitary, the operator
\(e=\rho(e_0)=\rho(z_0)\rho(z_1)\) is precisely the central
orthogonal projector used in the lower-mass argument.

Finally, for the original ramified source \(X_{\rm ram}\), put
\(X'_{\rm ram}=C(X_{\rm ram})\).  The arithmetic maps of the next
section satisfy
\begin{equation}
 B_s=c_{\rm ss}^{-1}|G|\,
          e\rho(s)\Pi|_{X_{\rm ram}}
     =c_{\rm ss}^{-1}|G|\alpha^{-1}
          \bigl(e\rho(s)L|_{X'_{\rm ram}}\bigr)\,C|_{X_{\rm ram}}.
 \label{block36-arithmetic-map}
\end{equation}
The prefactor is nonzero and \(C|_{X_{\rm ram}}\) is an isomorphism
onto \(X'_{\rm ram}\).  Hence the individual ranges, the ranges of
every selected family of translates, and the source codimensions
are the ones used by the moment and spanning arguments.

\paragraph{Dimension of the image of the finite projector.}
Equations \eqref{block36-map-identity},
\eqref{block36-amplitude-blocks} and \eqref{block36-good-idempotent}
identify the period map, its matrix coefficients and the projector
onto the prescribed finite types. To normalize the second moment we
still need the bound
\[
                 d_0\le |G|\,e_B\,\operatorname{mass}_r.
\]
Each finite-type summand has a supercuspidal component above both split
primes. Section~\ref{full:traces} uses these components to identify the
finite Hecke modules at each \(W_j\) with those at \(W_m\).
Counting definite classes then gives the bound.

\smallskip
{\raggedright\small
\textit{Lean references.}
All declarations here refer to commit
\texttt{72fead102f663d5c7a407964a13dc0cf9d977207},
under \texttt{grh/\allowbreak src/\allowbreak }.
The finite-frame construction is in
\Slink{New/UpperBound/Objects/Rows}{L1}{\texttt{Rows.lean}},
\texttt{exists\_\allowbreak space\_\allowbreak isStd\_\allowbreak of\_\allowbreak le\_\allowbreak and\_\allowbreak gram\_\allowbreak eq\_\allowbreak of\_\allowbreak lt};
the fit and central coordinates are in
\Slink{New/Spanning/Unfolding/FillingAdmissible}{L1}{\texttt{FillingAdmissible.lean}},
\texttt{filling\_\allowbreak fits} and \texttt{sourceFormCoords}.
The seed, convergence, target membership and Petersson computation
are in
\Slink{New/Spanning/Unfolding/PoincareSeries}{L1}{\texttt{PoincareSeries.lean}},
\texttt{cutBessel},
\texttt{exists\_\allowbreak tsum\_\allowbreak enorm\_\allowbreak cutBessel\_\allowbreak le},
\texttt{exists\_\allowbreak levelSpace\_\allowbreak tsum\_\allowbreak cutBessel\_\allowbreak eq}, and
\texttt{petersson\_\allowbreak poincare}.
The local-to-global functional is
\Slink{New/Spanning/Unfolding/BesselFormula}{L1}{\texttt{BesselFormula.lean}},
\texttt{exists\_\allowbreak besselFn\_\allowbreak eq\_\allowbreak integral}.
The period disintegration and Riesz identification are
\Slink{New/Spanning/Unfolding/SeriesPeriod}{L1}{\texttt{SeriesPeriod.lean}},
\texttt{exists\_\allowbreak integral\_\allowbreak besselMeasure\_\allowbreak eq\_\allowbreak sum},
\texttt{exists\_\allowbreak integral\_\allowbreak poincareSeries\_\allowbreak eq\_\allowbreak period}, and
\texttt{poincare\_\allowbreak eq\_\allowbreak poincareMap\_\allowbreak comp}.
Finally,
\Slink{New/Spanning/SecondMoment/SpanningTheorem}{L1}{\texttt{SpanningTheorem.lean}},
\texttt{hasAmplitudeBlocks\_\allowbreak scaledPoincare} and
\texttt{levelRepresentation\_\allowbreak goodIdempotentAbove\_\allowbreak eq},
are precisely the two identities proved above.\par}

\clearpage
\section{Automorphic packets and the dimension of the target}\label{full:traces}
The dimension of the target normalizes the second moment. We compare the image of the finite projector on each unitary group with its image on the definite group, where a class count bounds the dimension.

\label{target-dimension26-section}

For a Hermitian space \(W\) in the sequence \(Y_0,W_1,\ldots,W_m\),
let \(\operatorname{goodForms}(W)\) denote the principal-level
automorphic forms of the prescribed archimedean type in the image of
the finite projector \(e\). Write \(e_B=\prod_{v\mid\infty}e_v\)
for the product of the archimedean formal degrees. We prove, for
every \(1\le j\le m\),
\begin{equation}
 \dim_{\mathbb C}\operatorname{goodForms}(W_j)
 =\dim_{\mathbb C}\operatorname{goodForms}(Y_0)=d_0,
 \qquad
 d_0\le |G|e_B\operatorname{mass}_r .
 \label{target-dimension26-result}
\end{equation}
The spaces \(Y_0,W_1,\ldots,W_m\) have the same finite local Hermitian
spaces over \(E/F\), where \(F=E^+\). Fix the specified finite isometries,
which identify their finite adelic group \(U_f\), maximal level \(K_f\),
and principal level \(J\). Their common rank \(r\) is a power of three
by Proposition~\ref{prop:scales}. At a real place \(v\) the chosen
discrete series has regular Harish--Chandra parameter \(\lambda_v\).
Its unordered entries are the same for every space, and its sign
pattern prescribes which entries are assigned to each part of the signature.

Let \(e_{v,s}\) be the minimal coefficient idempotent of the
chosen discrete series at \(v\), for the sign pattern \(s\).  Thus
\(e_{v,s}=d_{v,s}\overline{\beta_{v,s}}\) with the coefficient
convention of this note, \(e_{v,s}*e_{v,s}=e_{v,s}=e_{v,s}^*\), and
convolution by \(e_{v,s}\) selects one line in each copy of that
discrete series.  Haar measure is the compact-dual measure already
used for \(e_B\); the compact group \(U(r)\) and each compact Cartan
have probability measure.  Put \(e_{\infty,s}=\prod_v e_{v,s}\).

\paragraph{The two cuspidal factors.}
Write \(e_0=\sum_{c\in\mathcal C} A_c\), where
\(A_c=\bigotimes_w e_{c_w}\) runs over the orthogonal good-label
projectors. Each good family contains a primitive label above \(p_0\)
and a primitive label above \(p_1\). These give distinct split places
for each individual summand. At either place put
\(K=\mathrm{GL}_r(\mathcal O_w)\) and \(K_1=\ker(K\to
\mathrm{GL}_r(\kappa_w))\). Green's parametrization assigns the
primitive degree-\(r\) label a cuspidal representation \(\tau\) of
\(K/K_1\) \cite{green}. The isotypic projector of this finite group
\cite[\S2.6, Theorem~8(ii)]{serrefinite}, expressed in Haar measure with
\(\operatorname{vol}K_1=\operatorname{vol}K/|K/K_1|\), is
\begin{equation}
 \phi_\tau(k)=\frac{\dim\tau}{\operatorname{vol}K}
                   \overline{\chi_\tau(\bar k)}\,1_K(k).
 \label{target-dimension26-local-projector}
\end{equation}
The inflated \(\tau\) is a type for the unramified twists of a level-zero
supercuspidal representation of \(\mathrm{GL}_r(F_w)\)
\cite[Theorem~8.4.1]{bktypes}. Thus a constituent selected by \(A_c\)
is supercuspidal at the two indicated places. It is cuspidal globally:
a summand in the continuous or residual spectrum comes from induction
from a proper Levi, whose local subquotients at a split place cannot
be supercuspidal.

\paragraph{Changing the archimedean packet member.}
Let \(\pi=\pi_\infty\otimes\pi_f\) be such a constituent on one of
the spaces. Since \(r\) is odd, the two supercuspidal components give
a cuspidal weak base change \(\Pi\) to \(\mathrm{GL}_r(\mathbb A_E)\)
\cite[Theorem~2.2.2]{harrislabesse}. Use the same standard base-change
normalization for all the inner forms. Corollary~3.3.2 of
\cite{kmsw} assigns a parameter for the unitary group to the
nonzero discrete spectral summand containing \(\pi\). Its standard
transfer agrees with \(\Pi\) at almost all places. Strong multiplicity
one for isobaric representations of the general linear group
\cite{jsisobaric} therefore identifies its entire isobaric expansion
with the single cuspidal summand \(\Pi\). Thus the parameter is
\(\Pi[1]\), with trivial Arthur \(\mathrm{SL}_2\).

The isometries from the quasi-split Hermitian space over an
algebraic closure form a torsor under its unitary group. Hence the
groups under consideration are pure inner forms. For a generic
parameter on a pure inner form the multiplicity formula of
Kaletha, M\'inguez, Shin and White applies
\cite[Theorem~1.7.1 and the scope statement following it]{kmsw}.
The centralizer of the simple parameter consists of the invariant
central scalars \(\{\pm1\}\). Dividing by the invariant center
therefore gives the trivial global component group. The character
condition in the multiplicity formula is automatic: every product of
locally relevant packet members, unramified almost everywhere,
occurs with multiplicity one.

Transport \(\pi_f\) by the fixed finite isometries. At each real
place the discrete packet is determined by the unordered regular
parameter. The prescribed sign pattern gives its specified member
on the new signature \cite[Theorem~A.4]{atobereal}.
The product with this new archimedean part is automorphic by the
multiplicity formula. Reversing the change recovers \(\pi\).
The correspondence is independent of the summand \(A_c\) that
detects \(\pi\). Count each constituent hit by \(e_0\) once.
Since the real coefficient selects one line, a matched pair has
the same full space \(\pi_f^J\) with its Hecke action, and hence
the same projected space \(e_0(\pi_f^J)\). Every finite Hecke
operator at level \(J\) commuting with \(e_0\) acts identically
under this identification. The direct sum over the matched pairs
proves the dimension equality in \eqref{target-dimension26-result}.

\smallskip\noindent\emph{Comparison with Lean.}
The formal proof compares positive Hecke traces by orbital
integrals and recovers the spherical multiplicities from a parahoric
identity. The packet argument identifies the finite modules themselves.
\leanref{\rangeref{Lib/Adelic/TraceFormula/LineDeterminant}{L282-L348}{LineDeterminant},
\rangeref{New/Spanning/Multiplicities/EqualMultiplicities}{L232-L292}{EqualMultiplicities}}

\paragraph{Counting on the definite terminal form.}
On \(W_m\), the infinite group is compact.  Let
\(V_\lambda=\bigotimes_v V^c_{\lambda_v}\) be its algebraic weight.
A principal-level form is a choice of a vector of \(V_\lambda\) at
each finite double coset, invariant under its rational stabilizer.
Those stabilizers are trivial.  Indeed they are finite, since the
Hermitian space is definite.  Their elements reduce to \(1\) at a
chosen place over each of the distinct primes \(p_0,p_1\).
The kernel of reduction in \(\mathrm{GL}_r(\mathcal O_w)\) is pro-\(p_i\);
a finite-order element in it has \(p_i\)-power order.
Its order is therefore both a \(p_0\)-power and a \(p_1\)-power, hence
is \(1\).  This argument also works after conjugating the finite frame.

The mass at maximal level is
\(\operatorname{mass}_r=\sum_x |\operatorname{Aut}(x)|^{-1}\).
Over a maximal-level class with automorphism group \(\Gamma_x\),
the principal-level classes are its orbits on \(K_f/J\).
The action is free by the preceding argument, so their number is
\(|G|/|\Gamma_x|\).  Summing gives exactly
\[
 \#\,U(W_m)(F)\backslash U_f/J=|G|\operatorname{mass}_r.
\]
Thus
\[
 \dim\operatorname{forms}_{\lambda,W_m}^{J}
 =|G|\operatorname{mass}_r
          \prod_v\dim V^c_{\lambda_v}.
\]
Harish--Chandra's formal-degree formula in compact-dual measure is
\[
 d_{v,s}=\dim V^c_{\lambda_v}
 =\frac{\displaystyle\prod_{i<j}
             (\lambda^\downarrow_{v,i}-\lambda^\downarrow_{v,j})}
         {\displaystyle\prod_{j=1}^{r-1}j!}.
\]
It is independent of \(s\), so
\(\prod_v\dim V^c_{\lambda_v}=e_B\) for the Bessel systems used above.
The good forms are a subspace of these principal-level forms.
The first part of \eqref{target-dimension26-result}, applied to \(W_m\),
therefore proves \(d_0\le |G|e_B\operatorname{mass}_r\).

\leanref{\Slink{Lib/DiscreteSeries/Character/FormalDegree}{L1}{The compact-dual formal degree},
\Slink{New/Spanning/SecondMoment/SpanningTheorem}{L266-L303}{The definite mass and dimension estimate}.}

\paragraph{The second moment and the choice of translates.}
Set \(\beta(s)=\|P_s\|_{\HS}^2\) and let
\(C=v^2/(\deg_{\mathrm{Bess}}\operatorname{mass}_r)\), where
\(\deg_{\rm Bess}\) is the product of the local Bessel degrees and
\(\operatorname{mass}_r\) is the genus mass of the standard rank-\(r\) lattice.
Then \(\beta(a^{-1}b)\) is the Hilbert--Schmidt inner product of
\(\rho(a)LL^*\rho(a)^*\) and \(\rho(b)LL^*\rho(b)^*\).
For a stabilizer of frame vectors at \(j\) places, maximize its total
\(\beta\)-mass multiplied by \(b^{6kj}\) over the places and vectors.
Denote this maximum by \(M_0\). Apply the global and complex-place
estimates just proved to the open-stabilizer sum.
At the maximizing stabilizer the open
elements contribute at most \((1+4b^{-4})C\) after weighting. The
complement contributes at most \(b^{-4}M_0\) when another place is
available. For the full set of places the bound is \(C\).
Thus \(\sum_s\beta(s)\le M_0\le(1+9b^{-4})C\) since \(b\ge1000\).
Equation \eqref{target-dimension26-result} gives \(d_0\le |G|\deg_{\mathrm{Bess}}\operatorname{mass}_r\) on this datum. Combining it with this estimate gives the required second moment on the same \(L\):
\[
             d_0\,\mathbb E_{s\in G}\|L^*\rho(s)L\|_{\HS}^2
                         \le(1+9b^{-4})v^2 .
\]
\Slink{New/Spanning/Unfolding/MomentBounds}{L437-L513}{Maximal stabilizer argument};
\Slink{New/Spanning/SecondMoment/SpanningTheorem}{L266-L303}{dimension and moment}.

Together with the first moment, this is the input to Lemma~\ref{lem:span}
used in \eqref{eq:rank}. We use those translates throughout.
The formal proof chooses enough translates to leave codimension at most
\(4d_0/b^2\).
\Slink{New/Reduction/ShortAndEnough}{L405-L452}{Ramified rank and cost}.

\clearpage

\providecommand{\Lread}[3]{\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/#1.lean\##2}{#3}}

\clearpage
\section{Short forms and their integral index}\label{full:short}
We apply the norm and divisibility bounds to the same translates of
definite forms as in the dimension estimate. Let \(X\) denote the
full source space and \(V\subset X\) its ramified subspace. Retain
\(d_0\) for the dimension of the target. In the notation of the
datum \(D\), the archimedean term \(A\) and the remainder \(R\)
are the quantities \(\mathcal A\) of Section~\ref{sec:rank} and
\(S\) of \eqref{eq:S}, respectively. Thus
\begin{gather*}
 d_0=\dim_{\mathbb C}D.\mathrm{targetForms},\qquad
 A=D.\mathrm{mainAmount},\qquad R=D.\mathrm{totalRemainder}.
\end{gather*}
Here \(m\) is the number of lifts and \(a=xb\).
The map on the ramified source \(V\) is
\[
 B_s=\#G\,e_0\rho(s)c_{\rm ss}^{-1}\Pi ,
 \qquad c_{\rm ss}\ne0.
\]
The map \(\Theta_\xi\) is the chain of \(m\) lifts on the target
forms for an allowed \(m\)-fold twist \(\xi\); at a rational prime
\(\ell\), allowed means that its modulus has norm prime to \(\ell\).
The same normalization of \(B_s\) is used in the norm, index and rank
estimates.
\Slink{New/Reduction/ShortAndEnough}{L170-L193}{Normalized map}.

\subsection{Short integral source forms and the local index}

Put \(D_X=\dim_{\mathbb C}X\) and \(L=\log b\). We first construct short
integral vectors in \(V\). The local theta estimates then bound the
norms of their lifts and the index of the lattice they generate.

\paragraph{A uniform short frame in a definite adelic lattice.}
Let \(E\) be the CM field, with \(f\) infinite places, and put
\(C_{\rm diff}=q_1d\).  This positive integer belongs to the different
of \(E/\mathbb Q\).  For a finite adelic unitary matrix \(g\) of rank
\(k\), let
\[
 \Lambda_g=E^k\cap g\widehat{\mathcal O}_E^k,\qquad
 \|y\|_\infty^2=\sum_{\tau:E^+\hookrightarrow\mathbb R}
                       \sum_{i=1}^k|\tau(y_i)|^2 .
\]
Choose one complex extension at each infinite place in this formula.
There is a matrix \(Y_g\in\mathrm{GL}_k(E)\) such that
\begin{equation}
 g^{-1}Y_g\in M_k(\widehat{\mathcal O}_E),\qquad
 |\sigma((Y_g)_{ij})|\le C_0,\qquad
 C_0=6C_{\rm diff}(fk)^2
 \label{short37-frame}
\end{equation}
for every embedding \(\sigma:E\hookrightarrow\mathbb C\).
The columns need only be an \(E\)-basis contained in \(\Lambda_g\);
no assertion that they are an \(\mathcal O_E\)-basis is required.

Give the Minkowski space the real inner product
\(\tfrac12\operatorname{Tr}_{E/\Q}h\). Local Hermitian self-duality and
trace duality for the different give
\(\Lambda_g^*=2\mathfrak D_E^{-1}\Lambda_g\), so
\((C_{\rm diff}/2)\Lambda_g^*\subseteq\Lambda_g\).
For \(0\ne y\in\Lambda_g\), \(h(y,y)\) is a totally positive algebraic
integer. Its trace is at least \(f\) by the arithmetic--geometric mean
inequality. Writing \(\lambda_j\) for the Euclidean successive minima,
we obtain \(\lambda_1(\Lambda_g^*)\ge2\sqrt f/C_{\rm diff}\).
Banaszczyk's transference theorem \cite[Theorem~2.1]{banaszczyk} gives
\[
 \lambda_{2fk}(\Lambda_g)
 \le \frac{2fk}{\lambda_1(\Lambda_g^*)}
 \le R_k:=C_{\rm diff}k\sqrt f\le C_0 .
\]
The lattice vectors in this ball span the whole real space; a proper
\(E\)-subspace has smaller real dimension after Minkowski embedding.
Hence \(k\) of the vectors give the required \(E\)-basis.
\leanref{\rangeref{Lib/Adelic/Reduction/FirstMinimumShortBases}{L71-L211}{Weak transference},
\rangeref{Lib/Adelic/Reduction/FirstMinimumShortBases}{L673-L918}{Trace duality and short frames}.
The successive-minima bound gives the column norm \(R_k\) directly;
the formal proof uses the entry bound \(C_0\)}

\paragraph{The number of definite classes.}
For \(n\ge1\), set \(C_n=6C_{\rm diff}(fn)^2\) and let
\(h(K)=\#\,U(E^+)\backslash U(\mathbb A_f)/K\) for the standard
definite form of rank \(n\). If \(K\) lies between the principal
level \(K(Q)\) and the standard maximal compact \(K_{\max}\), then
\begin{equation}
 h(K)\le(3Q)^{2fn^2}M_n\le Q^{2fn^2}(1+2C_n^3)^{4fn^2}.
 \label{short37-class-count}
\end{equation}
Indeed \(K(3Q)\) has trivial class stabilizers. Each stabilizer is
finite and acts trivially modulo \(3\) on the underlying
\(\mathbb Z\)-lattice of rank \(2fn\). The kernel of reduction
modulo \(3\) in \(\mathrm{GL}_{2fn}(\mathbb Z)\) is torsion-free
\cite[Lecture~I, Lemma~1]{serretorsion}.
Above a maximal-level class with stabilizer \(\Gamma\) there are thus
\([K_{\max}:K(3Q)]/|\Gamma|\) classes at level \(K(3Q)\).
The reduction modulo \(3Q\) has at most \((3Q)^{2fn^2}\) possible
matrices. Summing over \(\Gamma\) proves the first inequality.

In rank one, Hilbert 90 maps the ideal class group of \(E\) onto the
classes of the norm-one torus via \(a\mapsto a/\bar a\) on finite
ideles. Local lifts may be taken to be units almost everywhere:
at an unramified place multiply a lift by a power of the base
uniformizer, and at a split place use the first factor. Hence
\(M_1\le h_E\). Put \(R=\operatorname{rd}_E\le C_{\rm diff}\).
The bound \(L_F(j,\eta^j)\le\zeta(j)^f\) holds for \(j\ge2\), and
\(\sum_{j\ge2}\log\zeta(j)\le\sum_{m\ge2}1/(m(m-1))=1\).
Multiplying \eqref{eq:unitary-genus-ratio} therefore gives
\(M_n\le h_E e^f(nR)^{fn^2/2}\).
Minkowski's bound represents each ideal class by an integral ideal of
norm at most \(R^f\). Summing their inverse squared norms gives
\(h_E\le R^{2f}\zeta_E(2)\le(R\zeta(2))^{2f}\).
Since \(9e(2C_{\rm diff})^2\sqrt{nC_{\rm diff}}\le C_n^4\),
these bounds give the second inequality in \eqref{short37-class-count}.
\leanref{\rangeref{New/UpperBound/Size/ClassCount}{L122-L190}{ClassCount}.
Lean counts integral matrices for short frames. Here the class number
at a torsion-free level is its genus mass}

For the upper-chain and untwisted final levels, take \(Q=MN\).
For every admissible record, \(x\ge10^4\),
\(f,C_{\rm diff}\le x^{13}\), \(n\le x^6\),
\(\log(MN)\le22L+25mL\), \(m\le2\sqrt x\), and
\(L\le x^{1/100}\). Thus \(C_n\le6x^{51}\),
\(\log(1+2C_n^3)\le160\log x\) and \(\log(MN)\le72x^{51/100}\).
Since \(\log x\le\sqrt x\), \eqref{short37-class-count} gives
\[
 \log h(K)\le x^{25}(640\log x+144x^{51/100})\le x^{30},
\]
also for maximal level \(Q=1\).

\paragraph{Integral evaluation vectors and delta forms.}
\begin{lemma}\label{short37-coefficient-forms}
On \(E^n\) take the standard Hermitian form
\(h(u,v)=\sum_i\bar u_i v_i\) and its self-dual lattice \(\mathcal O_E^n\).
Let \(K\) be a free compact open subgroup of
\(U(h)(\mathbb A_{E^+,f})\) stabilizing \(\widehat{\mathcal O}_E^n\).
Write the algebraic weight as polynomial diagrams with \(H\) boxes in
total and determinant powers \(e_\tau\), counting any columns assigned
to the latter only there. Put \(s=\#\{\tau:e_\tau\ne0\}\).
The level space is spanned by forms with integral transported values
at every finite embedding and squared Weyl norm at most
\[
                   R_n^{2ns}(nR_n)^{2H}
\]
at every point and every complex embedding.
\end{lemma}
\begin{proof}
Fix a class representative \(g\). For independent matrices of
indeterminates \(Z_\tau\), form the vector polynomial
\[
 P_g(Z)=
 \prod_{e_\tau\ne0}\det\!\bigl(\tau Y_{g^{e_\tau}}\bigr)
 \ \operatorname{ev}_{\kappa}\bigl((\tau(Y_g)Z_\tau)_\tau\bigr).
\]
In the tableau basis the evaluation coordinates are products of flag
minors \cite[\S3]{laxflag}. Their linear independence and the
invertibility of \(Y_g\) imply that the coefficient vectors of \(P_g\)
span, since a functional annihilating them annihilates the polynomial.
Their entries lie in the normal closure of \(E\). A finite embedding
composed with each \(\tau\) gives the corresponding finite embedding of
\(E\). In the gauge at \(g\), the polynomial part uses the integral matrix
\(g^{-1}Y_g\), and each determinant becomes
\(\det((g^{e_\tau})^{-1}Y_{g^{e_\tau}})\) at the corresponding place.
The minors have integer coefficients. Thus every coefficient vector
is integral in this gauge, including for negative \(e_\tau\).

At any complex embedding the conjugates of the labeled matrices are
again evaluated at embeddings of \(E\). Each determinant has modulus at most
\(R_n^n\) by Hadamard. On the unit torus in the variables, each
column of \(\tau(Y_g)Z_\tau\) has norm at most \(nR_n\).
In the exterior-tensor realization of the Weyl norm an evaluation
vector is the tensor of the column wedges prescribed by the diagrams.
Hadamard gives norm at most \((nR_n)^H\). Each coefficient of the
conjugated polynomial is a Fourier coefficient on this torus, hence
has norm at most \(R_n^{ns}(nR_n)^H\). At a free level each coefficient
defines a delta form \(\phi\) supported on the class of \(g\).
For \(g'=\gamma g k\), with \(\gamma\in U(h)(E^+)\) and \(k\in K\),
one has \(\phi(g')=\rho(\gamma)\phi(g)\) and, at each finite embedding,
\(\rho(g'^{-1})\phi(g')=\rho(k^{-1})\rho(g^{-1})\phi(g)\).
Here \(k^{-1}\) preserves the integral weight lattice. At infinity
every conjugate of \(\gamma\) is unitary for \(h\) and preserves
the Weyl norm. Taking the direct sum over the class set proves the claim.
\proofcode{}{\rangeref{New/UpperBound/Size/ShortColumns}{L217-L328}{ShortColumns},
\rangeref{New/UpperBound/Size/ShortColumns}{L339-L440}{ShortColumns},
\rangeref{Lib/GLn/SchurModule/WeylKernel}{L403}{WeylKernel}.
Lean spans by evaluations on roots of unity. Here the polynomial
coefficients give a finite family; integrality is checked on the
coefficients before applying the complex Fourier bound}
\end{proof}

For the source \(X_0\) all \(e_\tau=0\). Its diagrams have only columns
of height one, \(a_\tau=a\,1_{\tau\in\Phi_a}\) at \(\tau\), so
\(B_0=\sum_\tau a_\tau\le fa\). In degree \(q\) the evaluation
coordinates are the monomials \(z^\alpha\), \(|\alpha|=q\), with
squared Weyl norm \(\sum_\alpha\binom q\alpha|z^\alpha|^2=\|z\|_2^{2q}\).
This is the normalization in the lemma. The resulting bound is
\begin{equation}
       (kR_k)^{2B_0}\le (k^3C_0^2)^{B_0}
                    \le C_0^{6(kf+fa)}.
 \label{short37-evaluation}
\end{equation}
\leanref{\rangeref{New/UpperBound/Objects/Weights}{L48-L71}{Source columns and determinant exponent}}

To see that \(K_0\) is free, let a rational unitary element
\(\gamma\) stabilize \(gK_0\). Its characteristic coefficients are
integral at all finite primes. At each of the \(f\) chosen places
above \(p_0\), \(g^{-1}\gamma g\) reduces to the identity. Hence
\(\alpha=\operatorname{tr}\gamma-k\) is an algebraic integer
divisible by their product, of norm \(p_0^f\).  Every complex
conjugate of \(\alpha\) has absolute value at most \(2k\).
Since \(p_0>(2k)^2\), the norm inequality forces \(\alpha=0\).
A unitary matrix of rank \(k\) and trace \(k\) is the identity.
The same argument applies to every level between \(K_0\) and
the chosen level.
\Slink{New/UpperBound/Objects/LiftChains}{L514-L541}{Freeness of the chosen levels}.

Lemma~\ref{short37-coefficient-forms} now applies to \(X_0\).

For the present scales, \(C_{\rm diff},f,k\le b\), \(k\le a\), and
\(L\ge10\).  Thus \(\log C_0\le6L\) and
\begin{equation}
 \log C_0^{6(kf+fa)}\le72faL.
 \label{short37-source-budget}
\end{equation}
Thus \(X\) is spanned by integral delta forms whose values have
squared norm at most \(\exp(72faL)\) at every complex embedding.

\paragraph{Ramification without denominators.}
For each \(w\mid\pi_N\), choose a local unit whose residue generates
\(\mathbb F_N^\times\), put its conjugate inverse at \(\bar w\),
and put one at all other primes.  Let \(T_w\) be right translation
by the corresponding norm-one scalar idele.  Both that idele and
its inverse are integral.  The operators \(T_w\) commute and
satisfy \(T_w^{N-1}=1\) on \(X\).  There are \(f\) such places.
The source level imposes that the last row be
\((0,\ldots,0,1)\) modulo \(\pi_N\), so the order of this scalar
modulo \(K_0\) is exactly \(N-1\).

Put
\[
 P_{\rm ram}=\prod_{w\mid\pi_N}(1-T_w),\qquad
 V=\bigcap_{w\mid\pi_N}
       \ker(1+T_w+\cdots+T_w^{N-2}).
\]
The translations generate
\(H=\prod_{w\mid\pi_N}\mathbb F_N^\times\) modulo \(K_0\), since
their residue scalars occupy independent coordinates. Let \(K'\)
be the group generated by their representatives and \(K_0\). The
same trace argument at \(p_0\) proves that \(K'\) is free, since the
added representatives are the identity there. Each fibre over a
\(K'\)-class is consequently a free transitive \(H\)-set.

Choose one representative of each fibre and translate it by \(H\).
In these coordinates the forms on the fibre are the regular
representation with coefficients in the value space. The same
description holds for integral forms: the scalar representatives
and their inverses preserve the transported coefficient lattice.
For any coefficient ring \(A\), the kernel of the norm sum in
\(A[\mathbb F_N^\times]\) is the augmentation ideal
\(I_w=(1-T_w)A[\mathbb F_N^\times]\), since the norm sum replaces
each coefficient by their sum. Augmentation splits as an \(A\)-module
map by the identity basis vector. Tensoring these splittings shows
that the simultaneous kernel on \(A[H]\) is \(\bigotimes_w I_w\),
the image of \(P_{\rm ram}\). This calculation works with any value
module, including at primes dividing \(N-1\).

Apply \(P_{\rm ram}\) to the integral delta forms. Its \(2^f\)
translates of a given delta form have disjoint class supports because
\(N>2\). At a point with nonzero value the norm is the norm of one
translate. Thus
\begin{equation}
 V=\operatorname{span}_{\mathbb C}S,\qquad S\subseteq X_{\rm int},
 \qquad \|\sigma\phi(g)\|_{\rm Weyl}^2\le\exp(72faL)
 \quad(\phi\in S,\ \sigma,\ g).
 \label{short37-source}
\end{equation}
Each \(I_w\) is free of rank \(N-2\), so the same orbit calculation
gives
\begin{equation}
 \dim V=\left(\frac{N-2}{N-1}\right)^fD_X
 \ge\left(1-\frac f{N-1}\right)D_X\ge D_X/2 .
 \label{short37-dimension}
\end{equation}
The last inequality uses \(f\le b\) and \(N-1\ge b^9\).
\leanref{Lean bounds the kernels for one scalar at a time and uses a
triangle inequality for their differences. Freeness of their joint
action gives the exact dimension and disjoint supports.
\rangeref{New/UpperBound/Size/ShortColumns}{L597-L761}{Central scalings},
\rangeref{New/UpperBound/Size/ShortColumns}{L818-L1011}{Dimension and norm}}
 
\paragraph{The local assertion for theta lifts.}
For a prime \(p\), write
\[
 g_p=D.\mathrm{gain}(p),\qquad
 \lambda_p=\frac{16fa}{p}
       \begin{cases}m,&p\equiv1\text{ or }-1\pmod m,\\1,&\text{otherwise},\end{cases}
\]
and define
\begin{equation}
 \varepsilon_p=
 \begin{cases}
  2\lambda_p,&p<x_1,\ \chi_K(p)\ne1,\\
  2mfb,&p=N,\\
  0,&\text{otherwise}.
 \end{cases}
 \label{short37-local-errors}
\end{equation}
Here \(N\ge x_1\), so the two nonzero cases are disjoint.
These losses give the finite correction in the determinant
estimate of Section~\ref{sec:det}.
Normalize \(v_p(p)=1\).  For a chosen finite embedding over \(p\),
let \(\mathcal O\) be its valuation ring and
\(\mathcal M_p=X_{\rm int,p}\).
Write \(B_{\xi,\Psi}\) for the composite upper theta lift, followed
by restriction to \(Y_m\), with twist \(\xi\) and chain datum
\(\Psi\).  The required local theta statement is the existence of an integer
\(j_p'\ge0\) and an \(\mathcal O\)-submodule \(\mathcal S_p\subset X\)
such that
\begin{equation}
 \begin{gathered}
 j_p'\le \varepsilon_p D_X,\qquad
 \operatorname{ColengthDvd}(\mathcal M_p,\mathcal S_p,p^{j_p'}),\\
 v_p\bigl(B_{\xi,\Psi}\phi\bigr)\ge g_p-\varepsilon_p
 \quad\text{for every }\phi\in\mathcal S_p\cap V,
 \text{ every allowed }\xi,\text{ and every chain datum }\Psi .
 \end{gathered}
 \label{short37-local-input}
\end{equation}
The valuation inequality means the inequality for the integral
gauge at every finite adelic point.
The same \(\mathcal S_p\) must work for all the indicated twists and
chain data.  Merely constructing one module separately for each
twist would not establish this statement.
\Slink{New/UpperBound/Divisibility/LocalDivisibility}{L402-L526}{Exact simultaneous local statement}.

We use a definition valid even when \(\mathcal O\) is not a
discrete valuation ring:
\(\operatorname{ColengthDvd}(M,M',z)\) means that every finite
family \(\phi_1,\ldots,\phi_n\in M\) has an
\(n\)-by-\(n\) matrix \(u\) over \(\mathcal O\) with
\(\det u\mid z\) and
\(\sum_j u_{ij}\phi_j\in M'\) for every \(i\).
It neither requires a basis of \(M\) nor requires \(M'\subseteq M\).
Intersecting \(M'\) with \(M\) changes none of these conclusions.

These colength bounds multiply under composition of such changes
of family, by multiplying their matrices.  They pull back along
linear maps by applying the same matrix to a preimage family.
They push forward because a linear map commutes with the row
combinations.  They also add over disjoint lists of families:
use a block diagonal matrix after permuting the list.
These assertions prove the functorial operations needed below
directly over \(\mathcal O\).
\Slink{New/Reduction/Lattices/Colength}{L29-L123}{Colength and its functorial properties}.

\paragraph{The error sum is elementary.}
Put \(W=\log x_1\). For \(p=mc\pm1\) one has \(m/p\le2/c\).
For all other primes put \(c=p\). At most three primes receive the same
integer \(c\). Since \(\log p\le W\) for \(p<x_1\), summing over \(c\)
gives, for any finite set \(F\) of primes,
\begin{equation}
 \sum_{p\in F}\varepsilon_p\log p
 \le192faW(1+W)+2mfb\log N\ll faL .
 \label{short37-error-sum}
\end{equation}
Here \(W^6\le L\), \(\log N\le25mL\), \(m^2\le4x\) and \(a=xb\).
The formal estimate uses the larger nonsplit allowance \(faL^2/p\)
with the same congruence multiplier.
\Slink{New/UpperBound/Size/Estimates}{L314-L393}{Allowed-loss summation}.

\paragraph{Transport of the local valuation bounds.}
Let \(\mathcal P=\{p<x_1:\ p\text{ prime},\ \chi_K(p)\ne1\}\).
The gains and losses vanish off \(\mathcal P\cup\{N\}\), and \(g_N=0\).
In the notation \(\varepsilon_p=\epsilon_p\) of this section,
\begin{equation}
 h_p=g_p-\varepsilon_p,\qquad
 \sum_p(g_p-h_p)\log p\ll faL
 \label{short37-scalar}
\end{equation}
by \eqref{short37-error-sum}.
\Slink{New/Reduction/ShortAndEnough}{L85-L166}{The rational normalization in Lean}.

Let \(\mathcal L_\xi\) denote the lower chain on the unprojected
principal-form space; its restriction to the target is
\(\Theta_\xi\).  The seesaw identity, with its common nonzero constant
\(c_{\rm ss}\), says that for every allowed twist \(\xi\) there
is a chain datum \(\Psi_\xi\) with
\begin{equation}
 \mathcal L_\xi(c_{\rm ss}^{-1}\Pi\phi)
       =B_{\xi,\Psi_\xi}\phi
 \qquad(\phi\in V),
 \label{short37-seesaw-input}
\end{equation}
Theorem~\ref{assembly20-analytic} proves this identity with one
scalar for all \(\xi\), using the finite tensor of
p.~\pageref{seesaw20-section}.  Corollary~\ref{assembly20-seesaw}
supplies its exact original normalization and coefficient bound.
By \eqref{short37-local-input} the lower lift of each
\(\phi\in\mathcal S_p\cap V\) has valuation at least \(h_p\).
The operator \(\#G e_0\rho(s)\) preserves this bound.
To check it, a central idempotent is a sum of primitive central
idempotents, so
\[
 |G|e_0(t)=\sum_{\pi\ {\rm selected}}\dim(\pi)\chi_\pi(t^{-1})
\]
is an algebraic integer.  The lower lift intertwines the finite
action with integral right translations.  Its projected value is
therefore a sum of values of valuation at least \(h_p\) with integral coefficients.
\Slink{New/UpperBound/Size/ArchimedeanSize}{L475-L517}{Intertwining and integral projection}.

Now take any finite family \(y_i=B_s\phi_i\) with
\(\phi_i\in V\cap X_{\rm int}\), for one fixed \(s\).
Apply the matrix supplied by
\(\operatorname{ColengthDvd}(\mathcal M_p,\mathcal S_p,p^{j_p'})\)
to its preimage family.  The row combinations remain in \(V\);
their images have lifted valuation at least \(h_p\) for every twist allowed at \(p\).
Since \(\det u_p\mid p^{j_p'}\),
\[
 |\iota_p(\det u_p)|_p\ge p^{-j_p'},\qquad
 j_p'\le D_X\varepsilon_p .
\]
For the sharper index, only the colength of the module is charged.
At a split or ordinary nonsplit prime \(p\ne N\) the whole lattice
suffices. At an exceptional prime the construction below costs at
most \(15faD_X/p\). At \(N\), \eqref{short37-mean-degree} and
\eqref{short37-level-colength} give a block cost at most
\((m/2+1)faD_X/k\). Since \(\sum_{p<x_1}(\log p)/p\le2W\) and
\(\log N\le25mL\), one translate has logarithmic index
\(O(D_Xfa(W+m^2L/k))=O(D_Xfa(1+W))\).
Use a block for every translate selected in \eqref{eq:rank}. Their
block diagonal matrix has logarithmic index at most
\begin{equation}
 O\bigl(Dfa(1+W)\log x\bigr)=o(DfaL).
 \label{short37-index}
\end{equation}
Here \(D_X=v\), \(|T|v=O(D\log x)\), \(m^2L/k=o(1)\), and
\((1+W)\log x=o(L)\) by \eqref{data-rounded-scales26} and
\eqref{data-hierarchy26}. Each block works at every
embedding for all twists allowed at its prime.
\Slink{New/Reduction/ShortAndEnough}{L298-L379}{The source's index deduction}.

\paragraph{The colength at the level prime \(N\).}
At \(p=N\) we can prove the colength estimate in
\eqref{short37-local-input} directly. Let
\(\mathcal A_0,\mathcal A_L,\mathcal A_\vee\) be the modules of
source forms integral at \(1,\delta,\delta^\vee\), respectively,
where
\(\delta=D.\mathrm{diagPointN}(0)\) and
\(\delta^\vee=D.\mathrm{dualPointN}(0)\).
In the local matrix coordinates used below, put
\(D_N=D.\mathrm{diagPoint}(0,\Sigma_N)\); the defining relation is
\(\delta^\vee=\delta D_N^{-1}\).
For every value coordinate \(\alpha\), let \(d_\alpha\) be its
total degree in the last variable, summed over the infinite
places, and let
\[
 d_{\rm tot}=\sum_{c,\alpha}d_\alpha ,
\]
where \(c\) runs over source classes.  Then
\begin{equation}
 k\,d_{\rm tot}\le D_Xfa.
 \label{short37-mean-degree}
\end{equation}
For the present symmetric powers, permutation of the \(k\)
variables permutes the monomial basis and its degrees.  Thus
their summed degree is equal for every variable.  Summing over
the \(k\) variables gives the total degree \(B_0\le fa\) for
each coordinate and class, proving \eqref{short37-mean-degree}.
Equivalently this follows by conjugating the one-coordinate
diagonal action by permutation matrices and comparing determinants.

The explicit diagonal matrices defining these lattices give
\[
 \mathcal A_0\subseteq\mathcal A_\vee,\qquad
 \operatorname{ColengthDvd}
       (\mathcal A_\vee,\mathcal A_L,N^{d_{\rm tot}}).
 \tag{\(\ast\)}
\]
Here are the coordinate details of the second assertion.
At each source class choose a rationally adjusted representative
\(r_c\) for which \(r_c\delta^\vee\) is integral above \(N\) and
\(r_c\delta\) is
\(\operatorname{diag}(1,\ldots,1,N)\) at the relevant embeddings,
up to integral factors.  Such representatives exist by weak
approximation in the rational unitary group: its Cayley chart
is a dense open chart in a vector space of skew-hermitian matrices,
so ordinary weak approximation meets the required open local
conditions.  For simultaneous adaptation, choose the integral
factor in the intersection of the maximal compact and its
conjugate by that diagonal matrix.

Evaluation at these \(r_c\) makes the coordinates of
\(\mathcal A_\vee\) integral.  Requiring the coordinate
\((c,\alpha)\) to be divisible by \(N^{d_\alpha}\) suffices for
\(\mathcal A_L\).  This condition propagates from the representatives
to the class because \(\delta^{-1}K_0\delta\) is integral above
\(N\), the direct last-row congruence defining \(K_0\).
The required coordinate operator is the diagonal matrix with
entries \(N^{d_\alpha}\), whose determinant is \(N^{d_{\rm tot}}\).

To justify its colength interpretation over a nondiscrete
valuation ring, one may impose the coordinate congruences in
turn.  For a single linear coordinate \(f\) and a finite family,
choose a family member whose \(f\)-value divides all the others,
as is possible in a valuation ring.  Subtract its multiples to
zero the other \(f\)-values and multiply that member by the
required divisor \(q\).  The resulting change-of-family matrix
has determinant \(q\).  Iterating the coordinates multiplies the
determinants, proving \((\ast)\) without a freeness assumption on
the full integral-form module.
\Slink{New/UpperBound/Divisibility/ColengthAtLevel}{L75-L213}{Mean degree and the two lattices};
\Slink{New/Reduction/Lattices/Colength}{L127-L184}{Coordinate congruences over a valuation ring}.

For the finite Fourier operator \(U\) at \(N\),
Lemma~\ref{level20-up-source} proves directly from its residue-matrix
formula that \(U\) preserves the source space and
\(U\mathcal A_L\subseteq\mathcal A_\vee\). Starting with a finite family
in \(\mathcal A_0\), impose \((\ast)\) successively on its images under
\(1,U,\ldots,U^h\). At each step the image lies in \(\mathcal A_\vee\);
the new integral change of columns preserves the earlier congruences.
The composite has determinant \(N^{(h+1)d_{\rm tot}}\) and sends the
family into \((U^h)^{-1}\mathcal A_L\).
Taking \(h=m/2\), inequality \eqref{short37-mean-degree} gives
\begin{equation}
 (m/2+1)d_{\rm tot}\le mfbD_X,
 \label{short37-level-colength}
\end{equation}
since \(a=xb,\ k\ge x,\ m\ge2\). For this same preimage and the
original vacuum scalar, Corollary~\ref{level20-complete} gives the
valuation bound \(-2mfb\) for the final lift of every ramified form.
\Slink{New/UpperBound/Divisibility/ColengthAtLevel}{L217-L288}{Level-prime colength},
\Slink{New/UpperBound/Divisibility/ValuationAtLevel}{L304-L550}{Valuation after the lifts}.

\paragraph{Norms of the lifts of the short source forms.}
Here \(t=5r\), \(n_j=k+j(t+1)\) is the rank of \(X_j\), and
\(n_m=k+m(t+1)\le x^6\) eventually for the constructed data.
We use
\[
 \overline{\log\kappa}=\frac1f\sum_\tau\log\kappa_\tau,\qquad
 c_1=\operatorname{Re}G_{d,1}(1),\qquad
 s_{\rm main}=a(\log a-\overline{\log\kappa}+c_1).
\]
Thus \(s_{\rm main}=D.\mathrm{mainPrimeSum}\); \(G_{d,1}\) is the
corrected average of logarithmic derivatives defined in the
prime-sum section below.
The required archimedean estimate is the following; it is proved in
Theorem~\ref{analytic20-one-kernel}.  For the trivial
twist, a single translated normalized-vacuum kernel at stage \(j\)
has, after every \(\sigma\in\operatorname{Aut}(\mathbb C)\),
operator norm at most
\begin{equation}
 \exp(x^{50}+r_j/2),\qquad
 r_j=\sum_{\tau,i}s_\infty(\text{row length}_{j,\tau,i}).
 \label{short37-kernel-input}
\end{equation}
The expansion of a glued chain into translated kernels has
coefficient sum at most \(e^{x^{60}}\), proved in
Theorem~\ref{theta17-chain-expansion}; the class
bound gives at most \(e^{x^{30}}\) intermediate classes at each
stage.  Its restriction to
\(Y_m\) multiplies squared norms by at most
\[
 \exp\bigl(x^{70}-(|\Phi_a|a-fm\Delta_0)\log N\bigr),
 \qquad \Delta_0=r^8 .
\]
These are the exact normalized estimates used by the source.
The finite gluing expansion is now proved with its original
vacuum normalization.  The normalized one-kernel and restriction
bounds are proved separately in Theorems~\ref{analytic20-one-kernel}
and \ref{analytic20-restriction}, with the same vacuum normalization.
\Slink{New/UpperBound/Kernels/JetConjugatesAndBounds}{L731-L896}{Normalized-vacuum jet estimate};
\Slink{New/UpperBound/Size/ArchimedeanSize}{L217-L258}{Its one-kernel specialization};
\Slink{New/UpperBound/Size/ArchimedeanSize}{L345-L447}{Expansion and restriction}.

Here is the deduction, including its losses.  If the conjugate
values of \(\phi\) have squared norm at most \(e^B\), multiply the
operator norms, sum the coefficients and count the intermediate
classes.  Before restriction the norm is at most
\[
 \exp\left(mx^{30}+x^{60}+mx^{50}
                      +\frac12\sum_{j<m}r_j+\frac B2\right).
\]
The row lengths give
\[
 \sum_{j<m}r_j\le
 C_{\rm row}+O(faL),\qquad
 C_{\rm row}=m\left(|\Phi_a|s_\infty(a)
                         +k\sum_\tau s_\infty(\kappa_\tau)\right).
\]
Indeed the main rows have lengths \(a,0,\ldots\) at the
\(a\)-places and \(k-1\) further lengths \(\kappa_\tau\).
Their excess lengths sum, at each place and stage, to at most
\(b+a/x_1+n_m\Delta_0^2\).  Each excess box contributes at most \(25L\)
in \(s_\infty\), since
\(\log(2a+1)+\log(M/\Omega)\le25L\).
Thus the total excess is at most
\(25mfL(b+a/x_1+n_m\Delta_0^2)=O(faL)\), since \(m\ll\sqrt x\), \(m\le x_1\), and \(n_m\Delta_0^2\) is polynomial in \(x\).
Replacing \(k-1\) by \(k\) only increases the upper bound.

Put \(\Gamma=\sum_{p\in\mathcal P}g_p\log p\).
Grouping the von Mangoldt sums prime by prime gives the exact
identity
\[
 A-mR+2\Gamma
 =mk\sum_\tau s_\infty(\kappa_\tau)
                         +m|\Phi_a|s_{\rm main}.
\]
Stirling's elementary upper bound and the period normalization
\[
 \log(M/\Omega)=1+c_1+\log(M\operatorname{rd}_E/(2\pi))
\]
give
\[
 s_\infty(a)-s_{\rm main}
 \le a\bigl(\overline{\log\kappa}
              +\log(M\operatorname{rd}_E/(2\pi))\bigr)
                       +1+\tfrac12\log a.
\]
The defining lower bound for \(\log N\) cancels the mean term:
\[
 m(s_\infty(a)-s_{\rm main})-a\log N
 \le a\bigl(23L+\tfrac{15}2L\bigr)
                          +m(1+\tfrac12\log a)
 \le32aL.
\]
It follows that
\[
 C_{\rm row}-|\Phi_a|a\log N
 \le A-mR+2\Gamma+32faL.
\]
All these equalities and inequalities concern the displayed
parameters, not unknown zeros of an \(L\)-function.
\Slink{New/UpperBound/Size/ArchimedeanSize}{L67-L183}{Stirling, the level window and the gain identity}.

The remaining terms \(x^{70}+fm\Delta_0\log N+2(mx^{30}+x^{60}+mx^{50})\)
are polynomial in \(x\) and hence \(o(b)\) on the constructed scales.
Including the Stirling error \(32faL\) therefore gives
\begin{equation}
 \|\sigma B_{1,\Psi}\phi(g)\|_{\rm Weyl}^2
 \le \exp\bigl(B+A-mR+2\Gamma+O(faL)\bigr).
 \label{short37-chain-bound}
\end{equation}

For the good projection the integral-character formula above
also gives \(|\sigma e_0(t)|\le1\): the selected irreducible
dimensions have squared sum at most \(|G|\).
Thus \(|G|e_0\rho(s)\) multiplies the pointwise norm by at most
\(|G|^2\).  Passing to the squared class norm contributes at most
\[
e^{x^{30}}|G|^4\le e^{x^{99}}.
\]
Indeed \(\log|G|\le fr^2\log M\), by counting all matrices over
the chosen residue fields, and the same polynomial scale bounds
give \(x^{30}+4\log|G|\le x^{99}\).
Combining \eqref{short37-source}, \eqref{short37-seesaw-input} and
\eqref{short37-chain-bound}, and using \(x^{99}\le b\), gives
\[
 \|\Theta_1 B_s\phi\|_\sigma^2\le\exp(A-mR+2\Gamma+C_1faL)
\]
for the same spanning set at every \(s,\sigma\), as asserted in
Proposition~\ref{prop:short}.
\Slink{New/Reduction/ShortAndEnough}{L240-L286}{The short-lift deduction}.

\paragraph{The four local lattices.}
The module in \eqref{short37-local-input} is chosen separately at each
prime. At a prime \(p\ne N\) which splits in \(K\) or satisfies \(p\ge x_1\),
it uses the entire integral source and the integrality of the
single theta kernel.  At a nonexceptional nonsplit prime it again
uses the entire source, with a jet valuation and a collision
estimate.  At \(N\), the colength is
\eqref{short37-level-colength}; the finite gluing and operator
identities are proved in \S\ref{theta17-section}, and the
valuation follows from Corollary~\ref{theta17-level-reduction},
its stated source-form hypotheses, and the original integral-vacuum
clause.  The ordinary CM argument deriving $(J_N)$ from that clause
is supplied in Corollary~\ref{cm18-level-prime-jets}.

At an exceptional nonsplit prime, the decisive additional input
is particularly explicit.  A full mark \(\Lambda\) selects one
prime from each conjugate pair induced by the \(a\)-places.
For \(\mathfrak p\in\Lambda\), let
\[
 A_{\mathfrak p}
   =a\,|\{\tau\in\Phi_a:\tau\text{ induces }\mathfrak p\}|,\qquad
 Y_{\mathfrak p}=p^{A_{\mathfrak p}}T_{\mathfrak p},\qquad
 r_p=\lceil\log_p m\rceil ,
\]
where \(T_{\mathfrak p}\) is the Hecke operator of index \(r_p\).
The required elementary-divisor assertion is that
\(Y_{\mathfrak p}\mathcal M_p\subseteq\mathcal M_p\) and, for
every integer \(j\ge0\), there is an integer \(e\ge0\) with
\begin{equation}
 \begin{gathered}
 e\le\left(\frac{12A_{\mathfrak p}}{mp}
                      +\frac{j}{m^2f}\right)D_X,\\
 \operatorname{ColengthDvd}
 \bigl(\mathcal M_p,Y_{\mathfrak p}\mathcal M_p+
                         p^j\mathcal M_p,p^e\bigr).
 \end{gathered}
 \label{short37-exceptional-input}
\end{equation}
It is proved in the source by constructing the Frobenius cycle
of the embeddings inducing \(\mathfrak p\) or \(\bar{\mathfrak p}\),
identifying the Hecke action with its edge operator, and
applying the Frobenius-cycle elementary-divisor theorem.
That theorem is more specific than Smith normal form: it bounds
the elementary divisors of these particular large Hecke matrices.
Its proof is not supplied by the coordinate argument above.
\Slink{New/UpperBound/Divisibility/MarkOperator}{L336-L414}{Exact exceptional estimate};
\Slink{New/UpperBound/Divisibility/HeckeEdges}{L769-L868}{Actual Hecke action and the edge operator};
\Slink{New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem}{L1158-L1214}{Frobenius-cycle theorem}.

The passage from \eqref{short37-exceptional-input} to the local
colength is elementary.  Set
\(j=\lceil2mfa/p\rceil\) and \(Y=\prod_{\mathfrak p\in\Lambda}
Y_{\mathfrak p}\).  Colength bounds modulo \(p^j\) add under
products of integral endomorphisms, by the pullback and
composition argument above.  Since
\(\sum_{\mathfrak p}A_{\mathfrak p}\le af\) and
\(|\Lambda|\le f\), the cost for \(Y^m\) is at most
\[
 \left(\frac{12fa}{p}
       +\frac{2mfa/p+1}{m}\right)D_X
 =\frac{14fa+p/m}{p}D_X
 \le\lambda_pD_X.
\]
Indeed \(14fa+p/m\le15fa\), since \(p<x_1\le a\).
Thus one may take
\(\mathcal S_p=Y^m\mathcal M_p+p^j\mathcal M_p\).
The local theta valuation proves
\(v_p(B_{\xi,\Psi}\phi)\ge g_p-2\lambda_p\) on this module,
uniformly in the allowed twist and chain datum; it uses the
marked Hecke-transfer identity as well as the single-jet
divisibility estimate.
\Slink{New/UpperBound/Divisibility/LocalDivisibility}{L183-L355}{Valuation and product of marked operators}.

Take the basis \(y_1,\ldots,y_n\) selected in \eqref{eq:rank}
from the translates of the short integral source forms. The preceding
norm bound and Hadamard's inequality give
\begin{equation}
 \det\operatorname{Gram}\bigl(\sigma(\Theta_1y_i)\bigr)_{i=1}^n
 \le e^c,\qquad c=n(A-mR+2\Gamma+C_1faL),
 \label{arith-covolume-all-sigma}
\end{equation}
where \(\sigma\) acts on the value coordinates before the inner products
are taken.  These coordinates have a positive definite rational metric;
the final class stabilizers are trivial.
\Slink{New/Reduction/IntegralTargetForms}{L65-L108}{Rational metric};
\Slink{New/Reduction/MainInequality}{L95-L129}{The common family}.

For the same basis, \eqref{short37-index} gives the logarithmic index
bound \(\delta=d_0faL\) relative to \((h_p)_p\) in \eqref{eq:index}. Thus there are \(e_\ell\ge0\) with
\begin{equation}
 \sum_{\ell\in F}e_\ell\log\ell\le\delta
 \quad\hbox{for every finite set of primes }F,
 \label{arith-index-budget}
\end{equation}
and, for every \(\iota:\mathbb C\simeq\overline{\mathbb Q}_\ell\),
an \(\iota\)-integral matrix \(u_\iota\) such that
\begin{equation}
 |\iota(\det u_\iota)|_\ell\ge\ell^{-e_\ell}.
 \label{arith-index-det}
\end{equation}
Every row combination \(\sum_k(u_\iota)_{ik}y_k\) has lifted valuation
at least \(h_\ell\) under every twist allowed at \(\ell\).  In this readable edition the
matrix is chosen before the twist.  The compact edition permits dependence
on the allowed twist; it still permits one to use that same chosen twist
at each of the two conjugate embeddings below.
\Slink{New/Reduction/Lattices/TwistedLattice}{L155-L165}{Index definition}.

For the completed family, Proposition~\ref{prop:lower} applies the
exterior-power metric to \eqref{arith-covolume-all-sigma} and the
mixed integral pairing to the rows in \eqref{arith-index-det}.
The conjugate embedding in each pairing uses the same twist.
\leanref{The formal proof uses mixed Gram matrices and Hadamard's
inequality to adjoin columns. Here both estimates are applied to
exterior products. See
\src{New/Reduction/Lattices/TwistedLattice}{294}{CovolumeLe.norm_map_det_gram_le}
and \src{New/Reduction/Lattices/TwistedLattice}{330}{CovolumeLe.sumElim}}

\clearpage
\section{Unitary theta lifts and the exchange of adjacent lifts}\label{full:theta}
We prove injectivity for every allowed chain of lifts \(\Theta_\xi\),
as required for the determinant quotient. The return of a single
lift to its source gives an injective operator in the range considered
here. To deduce injectivity of a chain we move the return map past each
adjacent lift. The linear algebra is as follows.

\textbf{Lemma (chains in a triangle).} For \(i,n\ge0\) with
\(i+n\le m\), let \(F_{i,n}\) be vector spaces.  Let
\(j_i:V_0\to F_{i,0}\) be injective and let
\[
 A_{i,n}:F_{i,n}\to F_{i,n+1},\qquad
 D_{i,n}:F_{i,n+1}\to F_{i+1,n}
\]
be linear.  Suppose that, whenever the indicated vertices exist,
\[
 A_{i+1,n}D_{i,n}=c_{i,n}D_{i,n+1}A_{i,n+1}
\]
for some scalars \(c_{i,n}\).  Suppose also that
\[
 D_{i,0}A_{i,0}j_i=j_{i+1}K_i
\]
for an injective endomorphism \(K_i\) of \(V_0\).
Then every composite
\(P_{i,n}=A_{i,n-1}\cdots A_{i,0}j_i\) is injective.

\begin{proof} Commuting the descent through the successive arrows
gives
\[
 P_{i+1,n}K_i
 =\left(\prod_{a=0}^{n-1}c_{i,a}\right)D_{i,n}P_{i,n+1}.
\]
For \(n=0\) this is the assumed first-step identity; multiplication
by \(A_{i+1,n}\) and the square relation prove the next case.
Induct on the chain length.  The length-zero map is \(j_i\).
If \(P_{i,n+1}v=0\), the displayed identity gives
\(P_{i+1,n}K_iv=0\).  The induction hypothesis and injectivity of
\(K_i\) imply \(v=0\).  No division by a square scalar occurs.
\proofcode{, formal context}{\rangeref{New/Determinant/Chain/TriangleLifts}{L221-L380}{TriangleLifts},
\rangeref{New/Determinant/Chain/ChainNorms}{L794}{ChainNorms}}
\end{proof}

\paragraph{Theta lifts in the lower triangle.}
Fix an allowed \(m\)-fold twist \(\xi\). Let \(S_{i,n}\) denote the
Hermitian space at position \((i,n)\) of the lower triangle, denoted
by \(D.\mathrm{gridSpace}(i,\mathrm{false},0,n)\) in Lean.
Its rank is \(r_n=r+nt\), where \(t=5r\).
The \(S_{i,0}\) are successive opposites of \(Y_0\).
The identification \(U(S)=U(-S)\), with the same quotient measure,
gives isometries \(j_i\) from the space \(V_0\) of principal-level
forms on \(Y_0\) into the forms on \(S_{i,0}\).
The established cusp-kernel property of the selected archimedean
type at the fixed finite level makes these forms rapidly decreasing,
and hence bounded; it supplies the decay hypothesis in the doubling
identity below, for every allowed finite twist.
Let \(\mathfrak m=\mathfrak m(\xi)\) be the triangle modulus and put
\[
 R_\xi=\mathcal O_E/\mathfrak m,\qquad N_n=|\mathrm{GL}_{r_n}(R_\xi)|>0.
\]
For the prescribed splitting characters and joint harmonic \(v_{i,n}\),
let \(L_{i,n}\) be the theta lift with finite datum
\(\mathbf1_{X_0}\), \(X_0=(I_{r_n};0)\), at \(\mathfrak m\),
and the vacuum elsewhere.  The ascending arrow of the abstract lemma is
\(A_{i,n}=N_nL_{i,n}\).
This factor changes the measure giving the integral finite group
volume one to the measure giving its principal subgroup at
\(\mathfrak m\) volume one.
The first step has ranks \(r\) and \(6r\), independently of \(i\),
so \(2r<6r\).
The auxiliary triangle has first ranks \(r+1\) and \(6r\);
the parameter inequalities also give \(2(r+1)<6r\).
\Slink{New/Determinant/Chain/TriangleLifts}{L221-L380}{Nodes, arrows and point datum};
\Slink{New/Determinant/Chain/TriangleNorms}{L139-L192}{Weighted chains}.

\paragraph{Siegel--Weil and the Rallis inner-product identity.}
The convergent-range identities used below are
\src{Lib/SiegelWeil/Formula/WeilRange}{757}{siegel_weil} and
\src{Lib/SiegelWeil/RallisInner/Doubling}{527}{inner_product_formula}.
The hypotheses on support and ranks can be checked directly on the data for
the first arrow of the chain.

Let \(a,b\) be the ranks of \(S,T\) and \(w\) the Witt index of \(T\).
For a unitary pair the convergent range of the Rallis formula includes
\(b-w>a\) \cite[\S1.7]{gqt}. Here \(w\le b/2\), so \(2a<b\)
implies this inequality on both first arrows. Use the convergent
Siegel--Weil formula \cite{weilsiegel} with the doubled source
\(S\oplus(-S)\).
Suppose that \(S\) is anisotropic over \(F\), or that the
Schwartz datum \(f\) is \emph{clean} at a finite place, meaning that
its Schr\"odinger support consists of injective maps \(S\to T\).
For rapidly decreasing automorphic forms \(y,y'\) one obtains
\begin{equation}
 \langle\Theta_f y',\Theta_f y\rangle_T
 =
 \operatorname{vol}[U(T)]
 \int_{U(S)(\mathbb A)}
       \langle f,\omega(g)f\rangle
       \langle y',R(g)y\rangle_S\,dg .
 \label{theta-first-doubling}
\end{equation}
The volume is for the quotient and data conventions of this note.
One can equivalently normalize \([U(T)]\) to probability measure
and omit this factor.

Indeed, the product of the kernel and its conjugate is the theta kernel
of the doubled space. In the Siegel--Weil sum a maximal isotropic
space with noninjective projection contributes zero at a clean place.
If \(S\) is anisotropic, the kernel of either projection would be an
isotropic subspace of \(S\), so both projections are injective to
begin with. The contributing spaces have dimension \(a\) and are graphs of isometries
\(\gamma\in U(S)(F)\), with terms
\(\langle f,\omega(g'^{-1}\gamma g)f\rangle\).
Integrating against \(\overline{y'(g')}y(g)\) on \([U(S)]^2\)
unfolds the graph sum to \eqref{theta-first-doubling}. In the
convergent range the theta majorant grows at most polynomially in
the source heights, and rapid decay gives absolute integrability.
The finite support condition and the displayed volume fix the
normalization needed in \eqref{theta-first-rallis}.
\Slink{Lib/SiegelWeil/RallisInner/Doubling}{L527-L595}{Unfolding with the chosen measures}.
Second, we use the local joint-harmonic theorem for real unitary
groups with the prescribed, sufficiently separated discrete-series
parameters.
Index the discrete series \(\pi_l\) by the doubled Harish--Chandra
parameter \(l\), as in Lean. For the chosen unit vector \(u_l\) and
formal degree \(d_l\), the normalized coefficient is
\[
 e_l(g)=d_l\,\overline{\langle u_l,\pi_l(g)u_l\rangle}.
\]
At each real place \(\tau\), let \(l_\tau,l'_\tau\) be the row and
column parameters of the joint
harmonic \(v_\tau\). The lift has source parameter \(-l_\tau\) and
target parameter \(l'_\tau\). Its source coefficient is therefore
\(e(x)=\prod_\tau e_{-l_\tau}(x_\tau)\). The contragredient identity
\(\overline{e_{-l_\tau}(x_\tau)}=e_{l_\tau}(x_\tau)\) gives the
oscillator row coefficient. For \(v=\bigotimes_\tau v_\tau\) one has
\begin{equation}
 Z_\infty(v,e):=
 \int_{U(S)(F_\infty)}
   \langle v,\omega_\infty(x)v\rangle
       \frac{\overline{e(x)}}{e(1)}\,dx\ne0 .
 \label{theta-first-arch}
\end{equation}
Interchanging the groups and conjugating the types gives the
corresponding assertion in the other direction. The parameters in the
grid satisfy the local correspondence at every real place, and finite
twists leave them unchanged.

Indeed, integration over the product of the real groups gives
\[
 e(1)Z_\infty(v,e)=
 \prod_\tau\langle v_\tau,\omega_\tau(e_{l_\tau})v_\tau\rangle ,
\]
where \(\omega_\tau(e_{l_\tau})\) is the oscillator representation
integrated against \(e_{l_\tau}\). Each factor has positive real part.
The local proof averages the discrete-series kernel against the
highest-\(K\)-type coefficient on the left and right.
Polar decomposition and the Fock matrix-coefficient formula then
write the average as an integral of positive highest-weight minors
times
\(\langle v_\tau,\omega_\tau(z)v_\tau\rangle>0\)
for positive hermitian \(z\).
The parameter gaps justify the averaging.
Division by \(e(1)=\prod_\tau d_{-l_\tau}>0\) gives
\eqref{theta-first-arch}.
We use this local joint-harmonic result as a classical representation
theorem; see J.-S.~Li,
\emph{Theta lifting for unitary representations with nonzero cohomology},
Duke Math.\ J.\ \textbf{61} (1990), 913--937,
\href{https://doi.org/10.1215/S0012-7094-90-06135-6}{doi:10.1215/S0012-7094-90-06135-6}.
For the explicit lowest-\(K\)-type rule see also Ichino,
\emph{Theta lifting for discrete series representations of real unitary
groups}, \href{https://arxiv.org/abs/2002.09148}{arXiv:2002.09148},
Lemma~7.8 and the proof of Lemma~7.7.
The Lean calculation uses
\src{Lib/DiscreteSeries/Rigidity/KernelFixes}{65}{conj_dsKernel_neg},
\Slink{Lib/DiscreteSeries/Rigidity/KernelFixes}{L345-L434}{the polar positivity integral},
\Slink{Lib/DiscreteSeries/Theta/LocalCorrespondence}{L658-L673}{joint-harmonic positivity},
\Slink{Lib/Weil/Lift}{L589-L618}{the product over real places}, and
\Slink{Lib/Weil/Lift}{L620-L631}{the source and target types}.

\paragraph{Support and stabilizer of the finite theta datum.}
Let \(a=\dim S\), \(b=\dim T\), and
\[
 X_0=\binom{I_a}{0}\in\mathrm{Mat}_{b\times a}(R_\xi),\qquad
 F=\mathbf1_{X_0}\otimes\mathrm{vac}.
\]
Write \(K_0=U(S)(\mathbb A_f)\cap
\mathrm{GL}_a(\widehat{\mathcal O}_E)\), and \(J=J(\mathfrak m)\).
The splitting character is tame at \(\mathfrak m\) and unramified
elsewhere, so \(J\) fixes \(F\).
Every matrix \(X\) in its Schr\"odinger support has an integral left
inverse at the places of \(\mathfrak m\), since its top square
block is \(I_a\) modulo \(\mathfrak m\).

Suppose \(g\) is integral outside
\(\mathfrak m\overline{\mathfrak m}\) and the coefficient of \(F\)
at \(g\) is nonzero.
Then some \(X\) and \(Xg\) both belong to the support.
Their integral left inverses imply that \(g\) and \(g^{-1}\)
are integral at \(\mathfrak m\), and unitarity supplies its conjugate
places.  Reduction gives \(X_0\bar g=X_0\), whence \(\bar g=I_a\).
Thus \(g\in J\).
Conversely every \(g\in J\) fixes \(F\), so its coefficient is
\(\|F\|^2\).
Normalized counting measure on matrices modulo \(\mathfrak m\)
therefore gives
\begin{equation}
 \|F\|^2=\frac1{|\mathrm{Mat}_{b\times a}(R_\xi)|},\qquad
 c_f:=\|F\|^2\operatorname{vol}(J)
     =\frac1{|\mathrm{Mat}_{b\times a}(R_\xi)|\,|\mathrm{GL}_a(R_\xi)|}>0 .
 \label{theta-first-sharp-mass}
\end{equation}
The modulus contains a chosen place.  Injectivity of matrices on
the support supplies the clean place required in
\eqref{theta-first-doubling}.
This proves sharpness for the specified datum.
\Slink{Lib/SiegelWeil/RallisInner/SharpData}{L480-L655}{Sharpness from the left inverse}.

\paragraph{An injective unramified convolution.}
The required nonvanishing can be proved without invoking a global
automorphic \(L\)-value.
Let \(A\) be a conjugation-stable set of finite places away from
the level, let \(G_A\) be the finite adelic group supported there,
and let \(K_A\) be its integral subgroup.
On bounded \(K_A\)-fixed functions put
\[
 \mathcal R_A y
 =\sum_{g\in G_A/K_A}\omega_b(g)R(g)y,\qquad
 |\omega_b(g)|=I(g)^{-b/2},\qquad
 I(g)=[gL:gL\cap L],\quad L=\widehat{\mathcal O}_E^a .
\]
The coefficient is the inverse splitting-character value on
\(\det g\), times the inverse \(b\)-th power of the vacuum multiplier.
Its identity coefficient is one and it is bi-invariant under \(K_A\).

We give the lattice count proving convergence and injectivity.
A neighbour vector \(x\) at a prime \(w\), supported at \(w\), has
\(\varpi x\in L\), \(x\notin L\), and integral norm.
It determines
\[
 L_x=\{z\in L:\langle x,z\rangle\in\widehat{\mathcal O}_E\}
            +\widehat{\mathcal O}_E x .
\]
A neighbour is specified by the line of \(\varpi x\) in
\(\kappa_w^a\) and one polar residue.
To define the latter choose a reference vector \(x_0\) on the line,
rescale \(x\) by a unit so that \(x-x_0\in L\), and take the residue
of \(\varpi\langle x_0,x-x_0\rangle\).
The possible residues come from elements of pole order at most one
with integral trace.
At a split prime this residue is zero.
At an inert prime take \(\varpi\) from the base field; the residues
then form the trace-zero subspace of the quadratic
residue field, of size \(\sqrt q\), where \(q=|\kappa_w|\).
The Weil field is unramified over its maximal real subfield at
finite places; this feature of the fixed field is being used.
There are therefore at most
\[
 \frac{q^a-1}{q-1}\sqrt q
 \quad\hbox{steps at }w,\qquad
 \frac{q^a-1}{q-1}\quad\hbox{if }w\ne\bar w.
\]

We count paths of neighbours from \(L\) to a prescribed \(K=gL\).
Let \(J\ne K\) be the current self-dual lattice. Self-duality rules out
a strict inclusion \(K\subset J\), so at some \(w\) there is an
\(x\in K_w\) with a simple pole relative to \(J_w\). Extend \(x\)
by zero at the other places and put
\[
 H=\{z\in J:\langle x,z\rangle\in\widehat{\mathcal O}_E\},
 \qquad J'=H+\widehat{\mathcal O}_E x .
\]
Perfect duality gives \([J:H]=q_w\): pairing with the primitive
residue of \(\varpi_w x\) gives a nonzero residue-field functional
on \(J_{\bar w}\). Since \(K\) is integral, so is
\(\langle x,x\rangle\). Thus \(J'\) is integral and
\(\varpi_w x\in H\), whereas \(x\notin J\). It follows that
\([J':H]=q_w\). Hence \(J'\) has the same covolume as \(J\);
the inclusion of \(J'\) in its dual is an equality. This is the
one-prime neighbour construction of
\cite[Propositions~5.3--5.4]{gvneighbours}.

Since \(J\cap K\subset H\) and \(x\in K\), the intersection
\(J'\cap K\) contains \((J\cap K)+\widehat{\mathcal O}_E x\),
which has index \(q_w\) over \(J\cap K\). Consequently
\[
           [K:K\cap J']\le [K:K\cap J]/q_w .
\]
Iteration reaches \(K\), since an index of one gives \(K=J\)
by self-duality. The line and residue count above applies at every
step: locally a self-dual Hermitian lattice over the unramified
quadratic extension has an orthonormal basis, and at a split pair
its two components are dual. Choose one path for each endpoint.
Distinct cosets \(gK_A\) give distinct endpoints \(gL\), and the
product of \(q_w\) along a path is at most \(I(g)\). The product of
the step weights \(q_w^{-b/2}\) thus bounds \(\lvert\omega_b(g)\rvert\).

Define
\[
 s_w=\frac{q_w^a-1}{q_w-1}\,u_wq_w^{-b/2},\qquad
 u_w=\begin{cases}1,&w\ne\bar w,\\
                  \sqrt{q_w},&w=\bar w.
       \end{cases}
\]
Since \(b>2a\),
\[
 s_w\le(q_w-1)^{-1},\qquad
 s_w\le((q_w-1)\sqrt{q_w})^{-1}\quad(w\ne\bar w).
\]
The field contains primitive third and fourth roots of unity.
Thus \(q_w\ge4\), because \(X^2+X+1\) has no root over
\(\mathbb F_2\) and \(X^2+1\) has none over \(\mathbb F_3\).
The sum over one conjugate pair is at most \(1/3\).
Moreover \(\sum_w s_w<\infty\):
split terms are \(O(q_w^{-3/2})\); at inert places \(q_w\) is a
square, so the terms are \(O(p_w^{-2})\).
There are at most \([E:\mathbb Q]\) primes over each rational prime.

If \(s_A=\sum_{w\in A}s_w\le1/3\), the word count gives
\[
 \sum_{\substack{g\in G_A/K_A\\g\ne K_A}}|\omega_b(g)|
       \le\sum_{j\ge1}s_A^j\le\frac12 .
\]
Thus \(\mathcal R_A=1+T_A\), with
\(\|T_A\|_{\infty\to\infty}\le1/2\), and is injective.
For arbitrary \(A\), remove finitely many conjugate pairs so that
the remaining weight sum is at most \(1/3\).
Cosets and coefficients factor over disjoint place sets, so
\(\mathcal R_{A_1\cup A_2}=\mathcal R_{A_1}\mathcal R_{A_2}\).
Every removed pair and the remaining tail are injective.
Their finite product proves injectivity and absolute convergence
for all \(A\).
Only absolute values entered, so the conclusion holds for all
allowed twist phases.
Lean decreases the same index by explicit unitary transformations;
the lattice argument uses only duality and the two indices at a neighbour.
\Slink{Lib/SiegelWeil/NeighbourLattices}{L424-L696}{Neighbour construction and index decrease};
\Slink{Lib/SiegelWeil/UnramifiedSeries/VacuumCoefficients}{L409-L664}{Weights and word bound};
\Slink{Lib/SiegelWeil/UnramifiedSeries/RallisSeries}{L401-L508}{Injective convolution}.

\paragraph{Injectivity of the specified first lift.}
Apply \eqref{theta-first-doubling} with \(f=v_{i,0}\otimes F\).
Sharpness and right \(J\)-invariance reduce the finite integral
to \(c_f\mathcal R_A\), where
\(A=(\mathfrak m\overline{\mathfrak m})^c\).
For forms \(y',z\) of the selected archimedean type,
Schur orthogonality gives
\[
 \langle y',R(x)z\rangle
   =\frac{\overline{e(x)}}{e(1)}\langle y',z\rangle
       \qquad(x\in U(S)(F_\infty)).
\]
Finite translations commute with this type projector.
The series \(z=\mathcal R_Ay\) has the same type and fixed finite
level: its coefficient is bi-invariant at \(A\), and the operators
commute with the level outside \(A\).
To verify that it is a form, average each partial sum over the
fixed compact finite level.  These averages are forms in one
finite-dimensional space, and converge uniformly to \(z\), because
the full series is level invariant.  That space is closed in the
uniform norm, so \(z\) belongs to it.
We obtain
\begin{equation}
 \begin{split}
 \langle L_{i,0}y',L_{i,0}y\rangle
     &=C_{i,\xi}\langle y',\mathcal R_Ay\rangle,\\
 C_{i,\xi}
     &=\frac{\operatorname{vol}[U(S_{i,1})]\,
                    Z_\infty(v_{i,0},e)}
             {|\mathrm{Mat}_{6r\times r}(R_\xi)|\,|\mathrm{GL}_r(R_\xi)|}
       \ne0 .
 \end{split}
 \label{theta-first-rallis}
\end{equation}
If \(L_{i,0}y=0\), take \(y'=\mathcal R_Ay\).
The equality gives \(C_{i,\xi}\|\mathcal R_Ay\|^2=0\).
Thus \(\mathcal R_Ay=0\), and injectivity of \(\mathcal R_A\)
gives \(y=0\).
Hence \(a_i=L_{i,0}j_i\) is injective on \(V_0\) for every \(\xi\).
A sign assertion about the complex scalar \(C_{i,\xi}\) is unnecessary.
\Slink{Lib/SiegelWeil/RallisInner/SharpData}{L367-L422}{Specified first-step formula}.

\paragraph{The first return is an adjoint Gram operator.}
The descent at \(n=0\) can be chosen among the transposed
theta lifts.
Conjugating a theta kernel replaces its source by the opposite
space and replaces \(\alpha_M\) by
\(\alpha_M^{-1}\upsilon^{\dim M}\).
Its finite datum becomes
\[
 \Psi'_0(X)=c\,\overline\kappa\,
             \overline{\Psi_0(\varepsilon^{-1}X)},
\]
where \(\varepsilon\) is the fixed finite norm-\(-1\) unit,
\(c\) is the theta-conjugation scalar, and \(\kappa\) is the scalar
obtained by projecting the conjugated real polynomial onto the
prescribed partner highest-type line.
The local joint-harmonic theorem gives this scalar projection.
For this identity extend \(j_i\) to the full source-type space by
the same opposite-space isometry.  Kernel conjugation and Fubini
then prove, for all source-type forms \(y\) and target-type forms \(x\),
\begin{equation}
 \langle x,L_{i,0}j_i y\rangle
      =\langle D_{i,0}x,j_{i+1}y\rangle .
 \label{theta-first-adjoint}
\end{equation}
Thus a theta descent has the required adjointness.
\Slink{New/Determinant/Chain/TriangleLifts}{L168-L214}{Opposite-space adjoint datum}.

Its return preserves the chosen principal level.
For an integral source element \(u\), choose an integral target
element \(g\) reducing to \(\mathrm{diag}(\bar u,I)\) modulo
\(\mathfrak m\); reduction is surjective at the selected split primes.
This pair fixes \(X_0\).  Weil equivariance gives
\[
 R_T(g)a_i=c(u)a_iR_S(u),\qquad |c(u)|=1.
\]
Consequently the Gram pairing of \(a_i\) is invariant under
simultaneous \(R_S(u)\) on its two arguments.
The adjoint return commutes with these integral elements and
preserves the principal-level subspace \(V_0\).
Transporting \eqref{theta-first-adjoint} by \(j_{i+1}\) gives
\[
 D_{i,0}A_{i,0}j_i=j_{i+1}K_i,\qquad
 K_i=N_0a_i^*a_i\bigm|_{V_0}.
\]
For \(y\ne0\),
\(\langle K_iy,y\rangle=N_0\|a_iy\|^2>0\).
Thus \(K_i\) is injective for every allowed twist.
\Slink{New/Determinant/Chain/TriangleLifts}{L327-L348}{Integral covariance};
\Slink{New/Determinant/Chain/TriangleLifts}{L418-L452}{Level and injectivity}.

\paragraph{The terminal normalization is elementary and positive.}
Let \(J_{\rm last}(\xi)\subset K_0\) be the final finite level, and
let \(W_{\rm alg}\) be the final Weyl module of dimension \(d_W>0\).
The final unitary group is definite.
The scalar realization of a \(W_{\rm alg}\)-valued algebraic form is
its matrix coefficient against a fixed unit vector of \(W_{\rm alg}\).
Schur orthogonality for the compact real group, with Haar probability
measure, contributes \(1/d_W\).
A finite coset contributes
\(\operatorname{vol}(J_{\rm last})=[K_0:J_{\rm last}]^{-1}\).
Summing with the same stabilizer weights as the algebraic inner
product proves
\[
 \langle F_1,F_2\rangle_{\rm alg}
   =[K_0:J_{\rm last}(\xi)]\,d_W
       \langle\mathrm{ofAlg}(F_1),\mathrm{ofAlg}(F_2)\rangle_{\rm Pet}.
\]
The algebraic chain \(\Theta_\xi\), denoted by
\(\mathrm{lowerChainAtLevel}(\xi)\) in Lean, has scalar realization
\(P_{0,m}\).
Therefore
\begin{equation}
\|\Theta_\xi y\|_{\rm alg}^{\,2}
   =[K_0:J_{\rm last}(\xi)]\,d_W\,\|P_{0,m}y\|_{\rm Pet}^{\,2},
 \qquad [K_0:J_{\rm last}(\xi)]\,d_W>0 .
 \label{theta-terminal-normalization}
\end{equation}
The group orders in the ascending arrows are essential to this
identification; positivity itself requires no nonvanishing theorem.
\Slink{New/Determinant/Chain/ChainNorms}{L771-L790}{Terminal normalization}.

\paragraph{The complementary-rank square identity.}
We state the complementary-rank exchange for the chosen Hermitian spaces before
reconstructing its fixed-character proof.
For a square indexed by \(i,n\), set
\[
 V=S_{i,n+2},\quad V'=S_{i+1,n},\quad
 W=S_{i,n+1}\oplus S_{i+1,n+1}.
\]
Then
\[
 \dim V=\dim V'+2t,\qquad
 \dim W=\dim V+\dim V'=2(r+(n+1)t).
\]
Its negative signatures satisfy \(q_W=q_V+q_{V'}\), by comparing
the alternating base signs; added blocks are positive.
Also \(q_W\le2r<r+(n+1)t\), hence \(2q_W+2\le\dim W\).
For
\[
 \nu_{n,\xi}=(\nu_{\rm quot,n+1}\xi^{\,n+1})^{-1},\qquad
 \mu_\tau=(n+1)\,\mathrm{gap},
\]
the datum ensures tame ramification exactly at \(\mathfrak m(\xi)\)
with residue character \(\chi\).
Its weight is \(\mu_\tau\), and
\(r+(n+1)t\le\mu_\tau\), so
\(\dim W\le2\mu_\tau+2q_W\).
These hypotheses hold for every \(m\)-fold twist.

Here is the exact meaning of matched data.
Choose the index identification \(\sigma:V'\oplus V\simeq W\).
For \(k\in\mathrm{GL}_{\dim W}(R_\xi)\), let \(C(k)\) be its first
\(\dim V'\) columns and \(R(k)\) the last \(\dim V\) rows of
\(k^{-1}\), in this ordering.
Functions
\(\Phi:\mathrm{Mat}_{\dim V\times\dim W}(R_\xi)\to\mathbb C\) and
\(\Psi:\mathrm{Mat}_{\dim W\times\dim V'}(R_\xi)\to\mathbb C\)
are matched if they vanish off these sets and
\[
 \Phi(R(k))=\chi(\det k)\Psi(C(k))
       \quad(k\in\mathrm{GL}_{\dim W}(R_\xi)).
\]
For the real Schwartz vector \(v\) from the lower edges,
the required exchange is the existence of a real Schwartz vector
\(w\) and \(c\ne0\) such that every matched pair satisfies
\begin{equation}
 \int_{[U(V)]}\theta^{W,V}_{\gamma,\alpha}
                       (w\otimes\Phi)(g,h)\,dh
 =c\int_{[U(V')]}\theta^{V',W}_{\alpha',\gamma}
                       (v\otimes\Psi)(h,g)\,dh ,
 \label{theta-square-exchange-input}
\end{equation}
where
\(\gamma=\nu_{n,\xi}^{-1}\upsilon^{\dim W/2}\) and
\(\alpha\alpha'=\gamma\).
These are the rank-normalized norm-one splitting characters;
the latter equality is equivalent to the source's
dimension-dependent splitting-character product condition.
The assertion includes convergence of the indicated integrals.

The formal source proves the stronger statement that \(w\) is
chosen before the finite character and
\[
 |c|^2=C\left(\prod_{w\mid\mathfrak m}Nw\right)^{t^2}
                  \prod_{a=1}^t|L^{\mathfrak m}(a,\nu_{n,\xi})|^2,
 \qquad C>0.
\]
Neither this size formula nor the character-independent choice of
\(w\) is required for chain injectivity.
The nonzero scalar and the exchange identity are required.
They do not follow from the elementary seesaw interchange alone,
and the ordinary first-step Rallis formula does not supply them.
\Slink{New/Determinant/Exchange/TheoremForPartners}{L975-L1105}{Complementary-rank exchange};
\Slink{New/Determinant/Chain/ChainNorms}{L80-L199}{Its grid hypotheses}.

\subsection{Full-rank theta integrals and the top configuration}
\label{theta-top39-section}

We give the intermediate exchange from which hyperbolic-plane removal
starts.  In particular, the extension from a self-dual Fourier coefficient
to an identity of automorphic functions is proved here.  No multiplicity-one
statement for the theta lifts is being assumed.

Let \(Y\) be a Hermitian space of even rank \(2j\) with an adapted
hyperbolic plane, let \(B\) have rank \(b\), and put
\[
 X=H^b\oplus Y,\qquad A=B\oplus Y.
\]
All spaces carry the finite self-dual lattices and adelic frames used
elsewhere in this note.  We retain the hypothesis
\(\zeta_{5040}\in E\) of the Weil datum.  In particular
\(E/E^+\) is unramified at every finite place: at a rational prime
\(p\), choose \(\ell\in\{3,5\}\) with \(\ell\ne p\).
Inertia acts trivially on \(\mathbb Q(\zeta_\ell)\), whereas
complex conjugation acts nontrivially there, so conjugation cannot
be a nontrivial inertia element of the quadratic extension.
This hypothesis is used in the integral orthonormal-basis arguments.
Write \(D\) for the indicated splitting of
\(X\) over \(Y\), with isotropic frames \(K,L\), and \(D^{\rm op}\)
for the splitting with those frames exchanged.
Fix a character \(\nu\) with positive integral infinite weights
\(\mu_\tau\), tamely ramified on a nonempty set \(S\) of split places,
with \(S\cap\overline S=\varnothing\).  Put
\(F_S=\prod_{w\in S}E_w\), \(O_S=\prod_{w\in S}\mathcal O_w\),
and let \(\chi\) be its tame residue character, extended by zero
off the units when necessary.

For an integral \(b\)-by-\(\dim X\) matrix \(z\), use the standard
matched functions
\begin{align}
 R_z(x)&=\mathbf1_{\mathrm{GL}_{\dim X}(O_S)}
       \begin{pmatrix}z\\x\end{pmatrix}
       \chi^{-1}\!\left(\det\begin{pmatrix}z\\x\end{pmatrix}\right),
       & x&\in\operatorname{Mat}_{\dim A\times\dim X}(F_S),\label{theta-top39-row}\\
 C_z(y)&=\mathbf1_{\operatorname{Mat}(O_S)}(y)
       \chi^{-1}(\det zy),
       &y&\in\operatorname{Mat}_{\dim X\times b}(F_S).
       \label{theta-top39-col}
\end{align}
The chosen ordering of the rows is fixed throughout.  At the conjugate
places the small datum is read by transpose, as in the definition of
\(\thetaSmall\).  For real Schwartz vectors \(P,Q\), abbreviate
\[
 \mathcal T_+(P,R_z)=\thetaLarge(X,A,\nu;P,R_z),\qquad
 \mathcal T_-(Q,C_z)=\thetaSmall(X,B,\nu;Q,C_z).
\]
Thus the large kernel has both splitting characters
\(\nu^{-1}\upsilon^{\dim X/2}\); the small kernel has characters
\(\nu\upsilon^{\dim X/2}\) and \(\upsilon^b\).
The later adjoint flip converts this convention to the displayed
complementary-rank identity.

\begin{checkpointlemma}[Full-rank convergence and termwise unfolding]
\label{lem:theta-full-rank-convergence}
Let \(U,Z\) be Hermitian spaces and let a datum have a real Schwartz
vector and a compactly supported, locally constant component at a
nonempty collection of split places disjoint from its conjugate.
Suppose that this finite component is supported on surjective maps
\(U\longrightarrow Z\).  Its theta kernel, for the first group in a
fixed compact set, is bounded on \(U(Z)(\mathbb A)\), and in fact decays
faster than every inverse power of the first-minimum height of \(Z\).
The theta integral over \([U(Z)]\) is absolutely convergent and
continuous in the first variable.

For the mixed model, fix an isotropic frame with span \(K\) and a
first-group point \(g\). At a selected split place \(w\), write
\(K_w^\perp\) in the adapted coordinates at the identity. Suppose
that every \(y\) in the support of the finite datum satisfies
\[
                   y_w(g_w^{-1}K_w^\perp)=Z_w .
\]
Here it suffices to fix one such \(w\) for the support. Then the sum
of the absolute values of the rational-frame terms at \(g\) is bounded
in the second-group variable and integrable over \([U(Z)]\).
The sum may also be integrated term by term in a central Fourier
coefficient at \(g\).
Ordinary convergence applies to every standard pair
\eqref{theta-top39-row}--\eqref{theta-top39-col}, with the latter
read at \(\overline S\).  The assertion about the absolute sum of
mixed-model terms applies to the frame-adapted pair \(z=L^*\) at
the parabolic points used below.
\end{checkpointlemma}

\begin{proof}
Here are the decay argument and the support checks.  They are useful
because unrestricted theta integrals in these ranks need not converge.
Let \(H\ge1\) be the reciprocal of the shortest nonzero vector of the
moved lattice of \(Z\), cut off at one.  Ordinary lattice counting gives
a bound \(C H^a p_M(v)\) for the theta distribution on a fixed
Schwartz seminorm \(p_M\), with the finite datum fixed, for some
\(a,M\).  The same estimate holds for a finite sum of
mixed-model terms with arbitrary coefficients of absolute value one.
One can obtain it by counting vectors in successive balls:
\(\#(\Lambda\cap B_R)\le C(1+RH)^d\), followed by a convergent
sum against \((1+R)^{-d-2}\).  Reduction of the moved self-dual lattice
changes the relevant Schwartz seminorm by at most another power of
\(H\).  For the ordinary kernel the constants are uniform on a compact set
of first-group points. For the mixed estimate we fix \(g\).

For \(H>2\), choose a nonzero rational lattice vector \(d\) of length
at most \(2/H\).  It is isotropic: its Hermitian norm is integral at
every finite place and has absolute value less than one at every
infinite embedding, so its field norm is an integer of absolute value
less than one.  Choose a rational frame \(c\), with finite integral
coordinates and bounded infinite coordinates, spanning \(U\) for
the full kernel, or \(K^\perp\) for the mixed-model terms.
If \(x_{U,w}\) carries standard coordinates to the given local space,
then \(C_w=x_{U,w}^{-1}c\) is the frame at the identity. At \(g\)
its columns are \(C_{g,w}=g_w^{-1}C_w\).
A single integer clears their finite denominators. Multiplication by
this integer preserves their span over \(E_w\).
The rank-one maps
\[
       d\langle c_i,\,\cdot\,\rangle
\]
span an isotropic rational subspace of \(\operatorname{Hom}(U,Z)\),
and their moved infinite lengths are \(O(H^{-1})\).
The theta distribution is invariant under their rational Heisenberg
translations.  In the mixed model the same is true term by term,
because these translations kill the fixed isotropic frame and act on
the remaining theta distribution by rational translations.

We recall explicitly the elementary Fourier estimate used at this
point.  Let a continuous linear functional be invariant under the
rational translations of an isotropic space, and suppose its adelic
translation average annihilates a fixed finite Schwartz datum.
If this space is spanned by rational lattice vectors of infinite
length at most \(\delta\), then for every \(L\)
\begin{equation}
 |\ell(\omega(g,h)f)|
 \le C_L H^a\delta^L p_{M+L+d+2}(f_\infty).
 \label{theta-top39-short-period}
\end{equation}
Here the hypothesis on the functional is the preceding order-\(M\)
bound \(C H^a p_M\), including its differentiated versions;
\(d\) bounds the real dimension of the isotropic averaging space.
There is no norm on the whole Schwartz space in this assertion.
To see the estimate, multiply a fixed
integral basis of the coefficient field by the spanning vectors and
by one integer depending on the finite datum.  These give periods of
length \(O(\delta)\) for the translated functional at infinity.
Additive approximation identifies its adelic mean with its mean on
the resulting real torus.  That mean is zero.  Expand on this torus
and use integration by parts of order exceeding its dimension plus
\(L\).  Each derivative in a period direction contributes its length;
the nonzero Fourier modes have a summable reciprocal-power majorant.
This gives \eqref{theta-top39-short-period}, with a possibly larger
Schwartz seminorm.  Linear dependence in a spanning family causes no
problem: choose a basis from it.  The dimension is bounded by the
fixed dimension of \(\operatorname{Hom}(U,Z)\).

The required zero mean follows directly in the split Schr\"odinger
model. At a second-group point \(h\), let \(\lambda_{h,w}\) be the
\(w\)-component of the adjoint row of \(d\) in the moved target frame.
It is nonzero because \(d\) is rational and nonzero and the change of
frame at the conjugate place is invertible. The frequencies of the
translation characters are the entries of
\[
                         \lambda_{h,w}\,y_w C_{g,w}.
\]
In the ordinary model \(C_{g,w}\) spans the full source and \(y_w\)
is onto. In the mixed model its columns span \(g_w^{-1}K_w^\perp\),
so the stated support hypothesis gives a right inverse of \(y_w C_{g,w}\).
In either case a zero frequency row would, on multiplication by a
right inverse, give \(\lambda_{h,w}=0\). Character orthogonality
therefore kills the constant term on the finite support, so its
translation average is zero.  Applying
\eqref{theta-top39-short-period} with \(\delta=C/H\) and
\(L>a+N\) gives \(O(H^{-N})\).  For a finite sum of mixed terms the
initial polynomial bound and the derivative estimates are uniform
in their phases.  Choose their phases to turn the sum into a sum of
absolute values, and then let the finite set increase.

For the standard data with \(z=L^*\), take \(C_w=(K\mid I)_w\),
where \(I\) includes the complementary summand. On the large side
the stacked matrix of \eqref{theta-top39-row} in the basis \((L,K,I)\)
is block triangular with diagonal blocks \(I_b\) and \(y_w C_w\).
On the small side transposition at the conjugate places gives the
first \(b\) columns of \(y_w C_w\) in \eqref{theta-top39-col}.
Thus \(M_w=y_w C_w N\) has unit determinant on the relevant support:
take \(N\) to be the identity on the large side and
\(\binom{I_b}{0}\) on the small side. At a parabolic point \(p\)
stabilizing \(K\), unitarity gives \(p_wK_w^\perp=K_w^\perp\).
Consequently there is an invertible change of basis \(A_w\) with
\(C_{p,w}A_w=C_w\), and
\[
              (y_w C_{p,w})(A_w N M_w^{-1})=I_{\dim Z}.
\]
This verifies the mixed support hypothesis at every such \(p\).

For the ordinary integral, the compact-uniform bound and the finite
volume of \([U(Z)]\) give continuity by dominated convergence. In the
mixed model, at the fixed first point the bounded absolute sum is
integrable on the same quotient. Central translation multiplies each
rational-frame term by a character of modulus one. The same absolute
sum therefore controls the integral over the compact central quotient,
and Fubini gives the assertion about Fourier coefficients.
\proofcode{}{\rangeref{Lib/Weil/DualPair/KernelDecay}{L364-L410}{Ordinary kernel},
\rangeref{Lib/Weil/DualPair/ThetaIntegrals}{L222-L238}{Transported frame},
\src{Lib/Weil/DualPair/ThetaIntegrals}{314}{hasIntegrableTerms_integrated_schrodingerOp},
\src{New/Determinant/Exchange/LargeTriple}{149}{hasIntegrableTerms_localDatum_of_eq_stdDatum},
\src{Lib/Weil/Periods/DescentVanishing}{265}{centreCoeff_integral_eq_tsum}}
\end{proof}

\Slink{Lib/Weil/DualPair/KernelDecay}{L244-L410}{Short-period decay and surjective support};
\Slink{New/Determinant/Exchange/LargeTriple}{L107-L172}{The parabolic change of frame};
\Slink{New/Determinant/Exchange/LargeTriple}{L590-L609}{The small datum at the conjugate places}.

\subsection{Matched data and fixed-character normalization of the exchange}
\label{theta-exchange38-section}

We give the remaining finite representation argument and the nonvanishing
argument for the exchange scalar.  The character \(\nu\) is fixed
throughout.  The construction may depend on \(\nu\); the theta chain
requires neither a common real vector for different characters nor a
formula for the absolute value of the exchange scalar.

Put \(F_S=\prod_{w\in S}E_w\), \(O_S=\prod_{w\in S}\mathcal O_w\),
where \(S\) is the nonempty set of split ramified places, disjoint
from its conjugate.  Write \(\chi\) for the unitary character on
\(O_S^\times\) obtained from \(\nu\).  Its extension to \(F_S^\times\)
in the formulas below is the one specified by \(\nu\), not an
arbitrary extension.  For an even integer \(N=a+b\), set
\[
 \eta(t)=\nu(t/\overline t)|t|_S^{N/2}.
\]
Here \(t/\overline t\) denotes the norm-one idele supported at
\(S\cup\overline S\).  Thus \(\eta|_{O_S^\times}=\chi\).
Every general linear group over \(F_S\) has Haar measure giving
its integral subgroup volume one.

A column matrix is \emph{primitive} if it has an integral left
inverse and integral entries; a row matrix is primitive if it has
an integral right inverse and integral entries.  If \(k\in
\mathrm{GL}_N(F_S)\), let \(C(k)\) be its first \(b\) columns and
\(R(k)\) the last \(a\) rows of \(k^{-1}\).  The row order is fixed.
A matched pair \((\Phi,\Psi)\) consists of locally constant
functions supported on primitive \(a\)-by-\(N\) rows and
\(N\)-by-\(b\) columns, respectively, such that
\begin{equation}
 \Phi(R(k))=\chi(\det k)\Psi(C(k))
       \qquad(k\in\mathrm{GL}_N(O_S)).
 \label{exchange38-matched}
\end{equation}
The supports are compact.  Completing a primitive frame to an
integral basis in \eqref{exchange38-matched} gives
\begin{equation}
 \Phi(hX)=\chi(\det h)^{-1}\Phi(X),\qquad
 \Psi(Yj)=\chi(\det j)^{-1}\Psi(Y)
 \label{exchange38-unit-covariance}
\end{equation}
for \(h\in\mathrm{GL}_a(O_S)\) and \(j\in\mathrm{GL}_b(O_S)\).
For example, replacing \(k\) by \(k\operatorname{diag}(j,I_a)\)
proves the column identity; replacing it by
\(k\operatorname{diag}(I_b,h^{-1})\) proves the row identity.

\begin{checkpointlemma}[Generation by one standard column datum]
\label{exchange38-generator}
For \(s\in\operatorname{Mat}_{b\times N}(O_S)\), put
\[
 p_s(Y)=\mathbf1_{\operatorname{Mat}(O_S)}(Y)
        \mathbf1_{\mathrm{GL}_b(O_S)}(sY)\chi(\det(sY))^{-1}.
\]
Suppose \(sx=I_b\), with \(x\) integral, and
\(p=r\,p_s\) is a locally constant compactly supported function,
where \(r\ge0\) and \(r(x)>0\).  Every complex subspace \(P\)
of the full-rank Schwartz--Bruhat functions which contains \(p\)
and is stable under \(f(Y)\mapsto f(AY)\),
\(A\in\mathrm{GL}_N(F_S)\), contains every column member
\(\Psi\) of a matched pair.  No topological closure of \(P\)
is required.
\end{checkpointlemma}

\begin{proof}
Choose a uniformizer \(\varpi\) of the product \(O_S\).
Since \(\Psi\) is locally constant of compact support, there is
an integer \(c\ge1\) such that
\(\Psi(Y+\varpi^cZ)=\Psi(Y)\) for every integral \(Z\) and every
\(Y\).  Set
\[
 e=xs,\qquad d=e+\varpi^{-c}(I-e),\qquad K=\mathrm{GL}_N(O_S).
\]
The matrix \(e\) is idempotent, \(dx=x\), and \(d\) is invertible.
If \(z=dky\) lies in the support of \(p\), then
\(g=sz\in\mathrm{GL}_b(O_S)\).  Since \(sd=s\),
\[
 y=k^{-1}xg+\varpi^c k^{-1}(z-xg).
\]
The second coefficient is integral.  By translation invariance
and \eqref{exchange38-unit-covariance},
\(\Psi(y)=\chi(\det g)^{-1}\Psi(k^{-1}x)\).  It follows, including
the case \(p(dky)=0\), that
\[
 \Psi(k^{-1}x)p(dky)=|p(dky)|\Psi(y).
\]
Let \(I(y)=\int_K|p(dky)|\,dk\).  The group \(K\) acts transitively
on primitive column frames: complete each such frame to an
integral basis.  Thus \(I(y)=I(x)\) on the support of \(\Psi\).
Moreover \(I(x)>0\), since \(p(dx)=p(x)=r(x)>0\) and the
integrand is locally constant.  Hence
\[
 \int_K\Psi(k^{-1}x)p(dk\,\cdot)\,dk=I(x)\Psi .
\]
This integral is a finite linear combination in \(P\).
Indeed a compact group has a finite orbit on a smooth
Schwartz--Bruhat vector, and the coefficient is locally constant.
Dividing by \(I(x)\) proves the assertion.
\proofcode{}{\rangeref{New/Determinant/Exchange/StableSpacesStandardData}{L80-L236}{StableSpacesStandardData}}
\end{proof}

\paragraph{Sections on the full-rank locus.}
For arbitrary full-rank Schwartz--Bruhat functions define
\[
 S_a\Phi(X)=\int_{\mathrm{GL}_a(F_S)}\eta(\det h)\Phi(hX)\,dh,
 \qquad
 S_b\Psi(Y)=\int_{\mathrm{GL}_b(F_S)}\eta(\det j)\Psi(Yj)\,dj.
\]
For each fixed full-rank matrix the integrating variable lies
in a compact set: a left or right inverse bounds its entries,
and the full-rank compact support bounds its determinant away
from zero.  Call \((\Phi,\Psi)\) a same-section pair if
\begin{equation}
 S_a\Phi(R(k))=\eta(\det k)S_b\Psi(C(k))
                 \qquad(k\in\mathrm{GL}_N(F_S)).
 \label{exchange38-same-section}
\end{equation}
This Haar-integral definition works for arbitrary full-rank
Schwartz--Bruhat functions.  On the unit-covariant functions
\eqref{exchange38-unit-covariance} it is the usual finite coset
sum definition of the section.

Every matched pair is a same-section pair.  To check this, choose
\(h,j\) such that \(X_0=hR(k)\) and \(Y_0=C(k)j\) are primitive.
Then \(X_0Y_0=0\), and primitivity implies
\(\ker X_0=\operatorname{im}Y_0\) over \(O_S\).  Choose an integral
right inverse \(Z_0\) of \(X_0\); the matrix
\(k_0=(Y_0,Z_0)\) is integral invertible and
\(R(k_0)=X_0\).  Comparing with \(k\), its determinant is
\(\det k_0=\det k\,\det j/\det h\).
In each section exactly one coset of the integral general linear
group contributes.  Unit covariance makes the integrand constant
on that coset, so the sections are
\(\eta(\det h)\Phi(X_0)\) and
\(\eta(\det j)\Psi(Y_0)\).  Equation
\eqref{exchange38-matched} at \(k_0\) is precisely
\eqref{exchange38-same-section}.

\begin{checkpointlemma}[The large theta map factors through its column section]
\label{exchange38-section-factor}
Fix real Schwartz data and the rank-normalized splitting
characters of the exchange.  The large theta integral of a
same-section pair depends linearly only on its column member
\(\Psi\).  In particular, if \((\Phi,0)\) is a same-section pair,
then its large theta integral is zero.
\end{checkpointlemma}

\begin{proof}
Fix an adelic point \(g\) of the first unitary group and let
\(\Lambda(\Phi)\) be the large theta integral at \(g\).
Full-rank convergence makes this a linear functional.
The split Schr\"odinger action on the target group and right
translation of its integration variable give
\begin{equation}
 \eta(\det h)\Lambda\bigl(\Phi(h\,\cdot)\bigr)=\Lambda(\Phi)
                  \qquad(h\in\mathrm{GL}_a(F_S)).
 \label{exchange38-target-covariance}
\end{equation}
Indeed, the target point with component \(h^{-1}\) acts by
\[
  \Phi(X)\longmapsto \nu(\det h/\overline{\det h})\,
        |\det h|_S^{N/2}\Phi(hX).
\]
The scalar is \(\eta(\det h)\), and the Haar measure on the unitary
quotient is right invariant.

Let \(u(X)\) be the indicator of the primitive row matrices and put
\[
 \Pi\Phi(X)=u(X)\int_{\mathrm{GL}_a(F_S)}
                              \eta(\det h)\Phi(hX)\,dh .
\]
This is a full-rank Schwartz--Bruhat function.  For a fixed
full-rank \(X\), the set of \(h\) for which \(h^{-1}X\) is
primitive is a single coset of \(\mathrm{GL}_a(O_S)\), and
therefore has volume one.  Apply
\eqref{exchange38-target-covariance} to
\(X\mapsto u(h^{-1}X)\Phi(X)\), then integrate in \(h\).
It gives
\[
 \Lambda(\Pi\Phi)
   =\Lambda\left(\Phi(X)\int u(h^{-1}X)\,dh\right)
   =\Lambda(\Phi).
\]
These exchanges need no completion of a vector space.  On the
compact full-rank support of \(\Phi\), the possible lattices
\(hO_S^a\) lie between two fixed scalar lattices.  There are only
finitely many such lattices, and local constancy refines each
compact coset into finitely many pieces on which the
Schwartz--Bruhat function being averaged is constant.

For primitive \(X\), choose \(k\in\mathrm{GL}_N(O_S)\) with
\(R(k)=X\).  The same-section relation identifies
\(\Pi\Phi(X)=S_a\Phi(X)\) with
\(\eta(\det k)S_b\Psi(C(k))\).  Thus \(\Pi\Phi\), and hence
\(\Lambda(\Phi)\), is determined by \(\Psi\).  This holds at every
\(g\), and all constructions are linear.
\proofcode{}{\rangeref{New/Determinant/Exchange/MatchingPartners}{L428-L502}{MatchingPartners},
\rangeref{New/Determinant/Exchange/EquivariantDifference}{L235-L268}{EquivariantDifference}}
\end{proof}

\begin{checkpointlemma}[Equivariance of the difference]
\label{exchange38-equivariance}
Let \(M\) be the column projection of the space of same-section
pairs.  For fixed real large and small data and any \(c\in\mathbb C\),
let
\[
 \mathcal D(\Psi)=T_{\rm large}(\Psi)-c\,T_{\rm small}(\Psi),
                       \qquad \Psi\in M,
\]
where \(T_{\rm large}\) is the map of
Lemma~\ref{exchange38-section-factor}.
Then \(M\) and \(\ker\mathcal D\) are stable under
\(\Psi(Y)\mapsto\Psi(AY)\), \(A\in\mathrm{GL}_N(F_S)\).
More precisely, if \(\widehat A\) is the unitary adelic point
supported at \(S\cup\overline S\) with \(S\)-component \(A\), then
\begin{equation}
 \mathcal D\bigl(\Psi(A\,\cdot)\bigr)(g\widehat A)
   =\kappa(A)^{-1}\mathcal D(\Psi)(g),\qquad
 \kappa(A)=
       \bigl(\upsilon_S(\det A)|\det A|_S^{1/2}\bigr)^b\ne0 .
 \label{exchange38-difference-action}
\end{equation}
The functions are right invariant under the standard integral
level away from \(S\cup\overline S\).
\end{checkpointlemma}

\begin{proof}
The same-section relation at \(Ak\) says that
\[
 \Phi_A(X)=\eta(\det A^{-1})\Phi(XA^{-1}),\qquad
 \Psi_A(Y)=\Psi(AY)
\]
is again a same-section pair.  This proves stability of \(M\).
The split Weil formula on \(\operatorname{Hom}(W,V)\) is the
change of variables \(X\mapsto h^{-1}Xg\), multiplied by
\[
 \frac{\alpha_W(\det h)}{\beta_V(\det g)}
       \frac{|\det g|_S^{a/2}}{|\det h|_S^{N/2}},
\]
where \(\alpha_W,\beta_V\) are the derived Hecke characters on
\(\mathbb A_E^\times\) of the two spaces.  For the large kernel
\(\beta_V=\widetilde\nu^{-1}\upsilon^b\), with
\(\widetilde\nu(t)=\nu(t/\overline t)\); the original two
norm-one splitting characters are both
\(\nu^{-1}\upsilon_{U(1)}^{N/2}\).
Combining this formula with the scalar in \(\Phi_A\) cancels
\(\nu\) and leaves
\((\upsilon_S(\det A)|\det A|_S^{1/2})^{-b}\).
For the small kernel the datum is read at \(\overline S\)
by transpose; the determinant there is
\(\overline{\det A}^{-1}\).  The identities
\(\upsilon(\overline t)=\upsilon(t)^{-1}\) and
\(|\overline t^{-1}|=|t|^{-1}\) give exactly the same scalar.
Right translation of \(g\) now proves
\eqref{exchange38-difference-action}.
The level invariance away from these places is the integral
invariance of the vacuum; the characters are unramified there.
\proofcode{}{\rangeref{New/Determinant/Exchange/EquivariantDifference}{L81-L220}{EquivariantDifference}}
\end{proof}

\subsection{The ramified line calculation and removal of planes}
\label{theta-plane-reconstruction}
The following argument supplies the descent part of
\eqref{theta-square-exchange-input}. Throughout this subsection the
character is fixed. No choice uniform over finite characters is needed.
Let \(E/F\) be the CM extension already used in the datum, let \(S\)
be the nonempty set of split ramified places, with
\(S\cap\overline S=\varnothing\), and let \(\nu\) be the unitary
norm-one character of positive integral weights \(\mu_\tau\).
Write \(\widetilde\nu(a)=\nu(a/\overline a)\),
\(Q_S=\prod_{w\in S}q_w\), and \(\chi\) for its tame character on
\(\prod_{w\in S}\mathcal O_{E,w}^{\times}\).
At every \(w\in S\), the residue character is nontrivial.
Here \(L^S(s,\nu)\) means the finite Hecke \(L\)-function of
\(\widetilde\nu\), with the ramified factors omitted, as in the
preceding exchange statement.

Take adapted splittings
\[
 \begin{gathered}
 W^+=W\perp H,\qquad V^+=V\perp H,\\
 n=\dim W\in2\mathbb Z,\quad r=\dim V\le n,
 \quad b=n-r,\quad e=r-n/2.
 \end{gathered}
\]
An adapted frame is integral with integral inverse at the finite
places and orthonormal in the chosen positive majorant at infinity.
For an integral \(b\times n\) matrix \(y\), the standard row datum is
\[
 \Phi_y(X)=\mathbf1_{\binom yX\in\mathrm{GL}_n(\mathcal O_S)}
                  \chi\left(\det\binom yX\right)^{-1},
 \qquad \mathcal O_S=\prod_{w\in S}\mathcal O_{E,w}.
\]
The fixed ordering of rows is understood. Let
\(I_{W,V}(v,y)(g)\) denote its theta integral over \([U(V)]\),
with real Schwartz vector \(v\), the vacuum away from \(S\), and
the rank-normalized splitting characters of the exchange statement.
The column datum paired with \(\Phi_y\) is
\[
 \Psi_y(Y)=\mathbf1_{Y\text{ integral},\ yY\in\mathrm{GL}_b(\mathcal O_S)}
                    \chi(\det(yY))^{-1}.
\]
Write \(J_{W,U}(w,y)\) for its small-side theta integral, using the
transpose at the conjugate places and \(\dim U=b\).
Lemma~\ref{lem:theta-full-rank-convergence} applies
to these data. In particular these are ordinary, absolutely
convergent theta integrals, and their dependence on a real Schwartz
vector is continuous.

\paragraph{Real cone operators and their convergence.}
Let \(A\) and \(B\) be the isotropic lines in the two added planes,
and choose \(x_B\ne0\) spanning \(B\). In the mixed model for \(A\),
let \(\operatorname{slice}_x\) denote evaluation at the vector \(x\)
of \(V^+_\infty\). Let \(Z_B\) be the target zero term along \(B\):
in a Schr\"odinger model it is obtained by a partial Fourier transform
and evaluation at zero in the corresponding isotropic variables.
Put
\[
 \ell_+(a,v^+)=Z_B(\operatorname{slice}_{x_Ba}v^+).
\]
The operator \(\ell_-\) is obtained from the other mixed model of
the same hyperbolic plane; one-dimensional Poisson summation
interchanges the two line terms. For
\(a=(a_\tau)\in(E\otimes\mathbb R)^\times\), use
\(|a|_\infty=\prod_\tau|a_\tau|^2\). Define, for \(x>0\),
\begin{equation}
 \mathcal C_x^{\pm}v^+
 =\int_{K(V^+)\times(E\otimes\mathbb R)^\times}
   \left(\prod_\tau(a_\tau/|a_\tau|)^{2\mu_\tau}\right)
   |a|_\infty^x\,
   \ell_\pm\bigl(a,\omega(1,\kappa)v^+\bigr)
                      \,d\kappa\,d^\times a .
 \label{theta-plane-cone-definition}
\end{equation}
The Weil action in this formula has target weight
\((n+2)/2-\mu_\tau\); after taking a slice, the weight is
\(n/2-\mu_\tau\).

These integrals converge in the Schwartz topology. Indeed restriction,
partial Fourier transform and integration in an isotropic variable
are continuous maps of Schwartz spaces. Consequently, for every
Schwartz seminorm \(p_N\) and every \(M\), there are \(M'\) and \(C\)
such that, uniformly for \(\kappa\) in the compact group,
\[
 p_N\bigl(\ell_\pm(a,\omega(1,\kappa)v^+)\bigr)
       \le C(1+\|a\|)^{-M}p_{M'}(v^+).
\]
For every \(x>0\) a suitable \(M\) also gives
\[
 \prod_\tau|a_\tau|^{2x}
 \le C_x(1+\|a\|)^M
       \prod_\tau\bigl(1+\log^2|a_\tau|\bigr)^{-1}.
\]
To see this, bound \(t^{2x}(1+\log^2t)\) by a polynomial in
\(1+t\): it tends to zero as \(t\downarrow0\), and has polynomial
growth as \(t\to\infty\). Multiply this bound over the places.
The displayed logarithmic majorant is integrable for
\(d^\times a\), by \(u_\tau=\log|a_\tau|\).
It also controls all Schwartz seminorms of the integral.
Combining it with the uniform target bound for full-rank data
justifies interchanging the cone integral and \(I_{W,V}\).
\Slink{Lib/SiegelWeil/Tower/RealConeIntegral}{L129-L253}{The real cone estimate}.

\begin{checkpointtheorem}[The one-plane constant terms]
\label{thm:theta-plane-constant-term}
For every real Schwartz vector \(v^+\), integral \(y\), and
\(g\in U(W)(\mathbb A)\), there is a real-analytic function
\(\mathcal Z_{v^+,y,g}\) on \(\mathbb R\) such that
\begin{align}
 \operatorname{CT}_A I_{W^+,V^+}(v^+,y\circ\operatorname{pr}_W)(1,g)
       &=\mathcal Z_{v^+,y,g}(e+1),
                                      \label{theta-plane-tate-ct}\\
 \mathcal Z_{v^+,y,g}(x)
       &=\epsilon_+ A^xQ_S^{x-1/2}L^S(x,\nu)
                      I_{W,V}(\mathcal C_x^+v^+,y)(g),
                                      \label{theta-plane-tate-plus}\\
 \mathcal Z_{v^+,y,g}(1-x)
       &=\epsilon_- A^xQ_S^{x-1/2}L^S(x,\nu)
                      I_{W,V}(\mathcal C_x^-v^+,y)(g)
                                      \label{theta-plane-tate-minus}
\end{align}
for every real \(x\ge1\). Here \(A>0\) is the absolute value of
the fixed scale idele, and \(\epsilon_+,\epsilon_-\ne0\) depend
on the fixed character, frames and measures, but not on \(v^+,y,g,x\).
If \(r=n\), the constant term at \((u,g)\) is the same as at
\((1,g)\) for every \(u\in\mathbb A_E^\times\).

On the small side, for a real Schwartz vector \(w^+\),
\begin{equation}
 \operatorname{CT}_A J_{W^+,U}(w^+,y\circ\operatorname{pr}_W)(1,g)
   =\kappa_0 J_{W,U}(\operatorname{slice}_0w^+,y)(g),
 \qquad \kappa_0\ne0.
 \label{theta-plane-small-ct}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
We give the local calculation, the global unfolding, and the
convergence justification separately.

At one ramified place choose an additive character of conductor
\(\mathcal O\) and give \(\mathcal O\) additive volume one.
For \(f(t)=\mathbf1_{\mathcal O^\times}(t)\chi(t)^{-1}\),
\begin{equation}
 \widehat f(a)=
 \begin{cases}
  \gamma_w\chi(\varpi a),&\operatorname{ord}(a)=-1,\\
  0,&\operatorname{ord}(a)\ne-1,
 \end{cases}
 \qquad |\gamma_w|^2=q_w^{-1}.
 \label{theta-plane-local-gauss}
\end{equation}
For \(\operatorname{ord}(a)\ge0\), the integral is zero because
the nontrivial residue character sums to zero. For
\(\operatorname{ord}(a)<-1\), integration on a coset of
\(1+\varpi\mathcal O\) gives zero. For valuation \(-1\), it is
\(q_w^{-1}\) times a residue-field Gauss sum.
The identity \(|\sum_{u\ne0}\chi(u)\psi(u)|^2=q_w\) follows
by writing the square as a sum over \(u/v\) and summing first
over \(v\). This proves the stated modulus and its nonvanishing.

Here is why the matrix datum produces this one-dimensional factor.
In the adapted frames its matrix, after integral invertible changes
of coordinates, has the block triangular form
\[
 \begin{pmatrix}
  a&*&*\\0&\binom yX&*\\0&0&z
 \end{pmatrix}.
\]
The other mixed model reverses the two outside blocks. Its determinant
is a fixed unit times \(az\det\binom yX\). The off-diagonal
coordinates have the factor \(\mathbf1_{\mathcal O}\), whose
normalized integral is one. The last coordinate has
\(\mathbf1_{\mathcal O^\times}(z)\chi(z)^{-1}\), and its
partial Fourier transform is \eqref{theta-plane-local-gauss}.
All integral frame determinants contribute nonzero unit phases.
Thus the finite part of the line term, apart from nonzero vacuum
constants, is
\[
 \gamma\,
 \mathbf1_{a\text{ integral off }S\cup\overline S}
 \mathbf1_{a_S\in\mathcal O_S^\times}
 \mathbf1_{\varpi\overline a_S\in\mathcal O_S^\times}
       \chi(a_S)^{-1}\chi(\varpi\overline a_S),
 \qquad |\gamma|=Q_S^{-1/2}.
\]
It multiplies precisely the lower datum \(\Phi_y\).
Choose a finite idele \(c\), supported at \(\overline S\),
whose conjugate component at \(S\) is \(\varpi\).
Then \(|c^{-1}|_f=Q_S\), and the change
\(a_{\rm old}=c^{-1}a_{\rm new}\)
removes the \(\varpi\) in the indicator and character.
The resulting finite Tate integral, for \(x>1\), is
\(L^S(x,\nu)\) times the positive volume of finite integral units.
This follows directly by partitioning the finite ideles into their
valuation classes: at an unramified prime the sum is
\(\sum_{j\ge0}\widetilde\nu(\varpi)^jq_w^{-jx}\), and at
the ramified primes the unit characters cancel against
\(\widetilde\nu\). The translate contributes \(Q_S^x\),
the Gauss sum contributes \(Q_S^{-1/2}\), and the fixed scale
idele contributes \(A^x\). This proves the exact power
\(A^xQ_S^{x-1/2}\); every remaining scalar is nonzero.
\Slink{Lib/SiegelWeil/Tower/LineGaussSums}{L353-L503}{Block determinant and Gauss calculation};
\Slink{Lib/SiegelWeil/Tower/FiniteTateIntegral}{L216-L322}{The finite Tate factor}.

For the global calculation, expand the theta kernel in the mixed
model for \(A\) and integrate over its unipotent radical modulo
rational points. Fourier orthogonality leaves rational isotropic
vectors of \(V^+\). The vector zero contributes nothing: on that
slice the rows \(y\circ\operatorname{pr}_W\) and the remaining
rows all annihilate the nonzero line \(A\), whereas their stacked
matrix must be invertible on the support of the standard datum.
The nonzero isotropic vectors form one rational unitary orbit,
by Witt's extension theorem. Group them first by their rational
isotropic lines, leaving a sum over the nonzero scalar on each
line. Unfold the line orbit to the stabilizer of \(B\), and use
its Levi coordinates \((a,h)\), with
\(a\in\mathbb A_E^\times\), \(h\in U(V)(\mathbb A)\),
and a maximal compact variable \(\kappa\).
The quotient measure has the factor \(|a|^{r+1}\), and the
Weil line term contributes \(|a|^{-n/2}\). The remaining
exponent is exactly \(e+1=r+1-n/2\).

More explicitly, up to a fixed nonzero measure scalar, the
unfolded expression at a general exponent \(s\) is
\[
 \int_{E^\times\backslash\mathbb A_E^\times}
 \int_{[U(V)]}\int_{K(V^+)}
    \widetilde\nu(a)|a|^s
       \sum_{\xi\in E^\times}
       \theta^{W,V}\!\left(\ell_+(\xi a,\omega(\kappa)v^+)
                    \otimes\Phi_{y,\mathrm{line}}(\xi a)\right)(g,h)
                       \,d\kappa\,dh\,d^\times a .
\]
Here \(\Phi_{y,\mathrm{line}}\) is the finite line factor just
computed, including the vacuum off the specified places.
Equivalently this is the Tate integral of the full adelic line
term; writing the factors separately only displays its real and
finite parts. At \(s=e+1\) it is the constant term.
For \(s>1\), unfold the sum over \(E^\times\), use the finite
calculation, and integrate the real line term. This gives
\eqref{theta-plane-tate-plus}.

Poisson summation on the line has no zero term on either side:
\(f(0)=\widehat f(0)=0\) at a ramified place by
\eqref{theta-plane-local-gauss}. With the fixed self-dual
normalization, its exact form is
\[
 |a|\sum_{\xi\in E}F_+(\xi a)
        =\sum_{\xi\in E}F_-(\xi\overline a^{-1}),
\]
where \(F_\pm\) are the two full adelic line functions; their
zero summands both vanish. Changing \(a\) to
\(\overline a^{-1}\) in the dual expression preserves
\(\widetilde\nu\), since
\(\widetilde\nu(\overline a^{-1})=\widetilde\nu(a)\),
and changes the exponent to \(1-s\). It gives
\eqref{theta-plane-tate-minus} for \(x>1\).
The real cone estimate and the full-rank theta bound justify
absolute convergence on each of these two half-lines. For any
bounded interval of exponents, choose \(R>1\) with the interval
inside \((1-R,R)\). The inequality
\(t^s\le t^{1-R}+t^R\), and its version with powers of
\(|\log t|\) using slightly wider endpoints, gives an integrable
majorant for the Mellin integral and its derivatives.
Thus \(\mathcal Z\) is real analytic on all of \(\mathbb R\),
and the unfolding at \(e+1\) is valid. Continuity extends the
two factorizations to \(x=1\); Hecke's theorem supplies
continuity of \(L^S(x,\nu)\) there.
When \(r=n\), the source Levi factor involving \(u\) cancels
the corresponding Weil factor, and the only occurrence of \(u\)
in the unfolded integral is through \(au\). Translation in the
idele-class variable removes it. This proves the stated
independence of \(u\). It is an equal-rank statement
\(r=n\), not the condition \(e=0\).
\Slink{Lib/SiegelWeil/Tower/ConstantTerm}{L589-L721}{Isotropic-orbit unfolding};
\Slink{Lib/SiegelWeil/Tower/LargeSideConstantTerm}{L685-L817}{The exponent and two factorizations}.

For \eqref{theta-plane-small-ct}, expand the same source constant
term on the small side. A rational nonisotropic vector is killed
by central Fourier orthogonality. For a nonzero isotropic vector
\(x\in U\), take the target zero term along \(Ex\). The resulting
linear functional on Schwartz data is invariant under every
Heisenberg translation along \(x\). In the Schr\"odinger model
at a conjugate ramified place these translations multiply the
datum by the additive characters of \(X^*x\). On its support,
\(X^*\) is injective, so \(X^*x\ne0\).
An invariant functional therefore kills this datum: average over
a sufficiently large compact additive subgroup to annihilate all
these characters. Such a subgroup exists uniformly because the
support is compact and avoids \(X^*x=0\).
This argument works after every adelic translate of the rational
vector; invertibility preserves its nonzero local component.
Only the vector zero remains. Its mixed slice is the lower
column datum times the slice \(\operatorname{slice}_0w^+\),
with the nonzero vacuum normalization \(\kappa_0\).
This proves \eqref{theta-plane-small-ct}.
\proofcode{}{\rangeref{Lib/SiegelWeil/Tower/LineGaussSums}{L353-L503}{LineGaussSums},
\rangeref{Lib/SiegelWeil/Tower/FiniteTateIntegral}{L216-L322}{FiniteTateIntegral},
\rangeref{New/Determinant/Exchange/RemovingPlanes}{L306-L475}{RemovingPlanes}}
\end{proof}

\begin{checkpointlemma}[The image of a cone operator]
\label{lem:theta-cone-image}
There is a function \(B:\mathbb R\to\mathbb R_{>0}\), real analytic
on the whole real line, such that for every real Schwartz vector
\(v\) on \((W,V)\) there is one real Schwartz vector \(v^+\)
on \((W^+,V^+)\) satisfying
\begin{equation}
 I_{W,V}(\mathcal C_x^+v^+,y)(g)
          =B(x)I_{W,V}(v,y)(g)\qquad(x>0)
 \label{theta-plane-cone-image}
\end{equation}
for every standard datum and every \(g\). In particular, after
rescaling \(v^+\), the cone operator at any prescribed \(x>0\)
has the same theta-integral image as all real Schwartz vectors.
\end{checkpointlemma}

\begin{proof}
Choose \(v_B\) with target zero term \(Z_Bv_B=v\). This is a
surjective Schwartz-space map: in the mixed model tensor \(v\)
with a Schwartz function whose required value or integral is one.
Near the nonzero isotropic vector \(x_B\), the orbit map
\(U(V^+)_\infty\to U(V^+)_\infty x_B\) is a submersion.
It has a smooth local section \(k(x)\) with \(k(x)x_B=x\)
on the isotropic cone. Composing with a smooth local retraction
onto that cone extends the section to a neighborhood in the
ambient real vector space. Choose
\(\beta\ge0\) smooth of compact support there, with
\(\beta(x_B)>0\). Shrink its support so that at each real place
\[
 \tfrac12\|x_B\|_\tau^2\le\|x\|_\tau^2
                         \le2\|x_B\|_\tau^2.
\]
Prescribe the slices of \(v^+\) by
\[
 \operatorname{slice}_xv^+
    =\beta(x)\,\omega_{n/2-\mu,0}(1,k(x))v_B.
\]
A compactly supported smooth family of Schwartz vectors is a
Schwartz function in the mixed model, so these slices define
the required \(v^+\).

For \(x=\kappa^{-1}x_Ba\) in this support,
\(\kappa k(x)\) preserves \(B\) and scales its chosen vector
by \(a\). The target zero-term formula for the Levi action is
\[
 Z_B\omega_{n/2-\mu,0}(1,\kappa k(x))v_B
  =\left(\prod_\tau(a_\tau/|a_\tau|)^{-2\mu_\tau}\right)
       |a|_\infty^{n/2}\,
             \omega_{n/2-\mu,0}(1,h_{\kappa,a})v
\]
for some \(h_{\kappa,a}\in U(V)_\infty\).
The power \(|a|_\infty^{n/2}\) is the half-density of the
\(n\) complex isotropic variables; the determinant twist gives
the displayed phase. Substitution in
\eqref{theta-plane-cone-definition} cancels that phase exactly.
The theta integral over \([U(V)]\) is invariant under the remaining
action of \(h_{\kappa,a}\), by right translation of its integration
variable. Hence the scalar in \eqref{theta-plane-cone-image} is
\[
 B(x)=\int\beta(\kappa^{-1}x_Ba)
                    |a|_\infty^{n/2+x}\,d\kappa\,d^\times a.
\]
Since the compact group preserves the chosen Euclidean lengths,
the support lies in \(1/2\le|a_\tau|^2\le2\) at every place.
It is a compact annulus. The integrand is nonnegative and positive
on a neighborhood of \((1,1)\). Thus \(B(x)>0\) for every real
\(x\). Compactness of the annulus proves analyticity for all real
\(x\), indeed an entire Mellin extension. The previously proved
seminorm bound justifies the interchange with the theta integral.
\proofcode{}{\rangeref{New/Determinant/Exchange/ConeImage}{L221-L449}{ConeImage}}
\end{proof}

\begin{checkpointlemma}[Integer nonvanishing and vanishing descent]
\label{lem:theta-vanishing-descent}
Let \(k\ge0\) be an integer with \(k\le\mu_\tau\) at every
real place. The function \(L^S(x,\nu)\), initially for \(x\ge1\),
has a real-analytic continuation \(\mathcal L_\nu(x)\) to
\(x>-k\), and
\begin{equation}
 \mathcal L_\nu(j)\ne0\qquad(j\in\mathbb Z,\ j>-k).
 \label{theta-plane-integer-nonvanishing}
\end{equation}
If \(e=r-n/2\ge-k\) and \(I_{W^+,V^+}\) vanishes on every
real Schwartz vector and every standard datum, then so does
\(I_{W,V}\).
\end{checkpointlemma}

\begin{proof}
The nontrivial positive infinity type makes \(\widetilde\nu\)
nontrivial. Tate's functional equation gives its analytic
continuation. Its archimedean gamma factors, in the current
normalization and up to nonzero elementary factors, are
\(\prod_\tau\Gamma(x+\mu_\tau)\). They are finite and
nonzero on \(x>-k\). For an integer \(j\ge1\), nonvanishing
follows from the Euler product when \(j>1\), and from the
classical Hecke nonvanishing theorem at \(j=1\). If
\(-k<j\le0\), the functional equation relates the completed
value at \(j\) to the completed value of the inverse character
at \(1-j\ge1\). The epsilon factor, conductor powers, and both
gamma factors are nonzero, so the value at \(j\) is nonzero.
All omitted finite factors are genuinely ramified factors, equal
to one; there are no extra omitted unramified factors that could
introduce trivial zeros here. This proves
\eqref{theta-plane-integer-nonvanishing}. It asserts nonvanishing
at these integers only, not on an interval inside the critical strip.

For descent fix \(v,y,g\), and set \(I=I_{W,V}(v,y)(g)\).
Use Lemma~\ref{lem:theta-cone-image} to choose \(v^+\) that
works for every \(x>0\). Equations
\eqref{theta-plane-tate-plus} and \eqref{theta-plane-cone-image}
give, for \(x>1\),
\[
 \mathcal Z_{v^+,y,g}(x)
      =\epsilon_+ A^xQ_S^{x-1/2}\mathcal L_\nu(x)B(x)I.
\]
Both sides are real analytic on the connected interval
\((-k,\infty)\); therefore they agree throughout that interval.
Universal vanishing upstairs makes the constant term zero, so at
\(x=e+1\) the left side is zero. But \(e+1\) is an integer
strictly greater than \(-k\), and every displayed factor other
than \(I\) is nonzero. Thus \(I=0\). Since \(v,y,g\) were
arbitrary, universal vanishing descends. Adding one plane raises
\(e\) by one. Consequently the same proof removes any finite
number of planes if the inequality \(e\ge-k\) holds at the
bottom of the tower.
\Slink{Lib/SiegelWeil/Tower/FunctionalEquation}{L355-L440}{The required integer values of Tate's functional equation};
\Slink{New/Determinant/Exchange/VanishingDescends}{L93-L185}{One-plane and iterated vanishing descent}.
For a classical account of the analytic theorem used here see
S.~S.~Kudla, \emph{Tate's thesis}, in \emph{An Introduction to the
Langlands Program}, Birkh\"auser (2004), 109--131,
\href{https://u.cs.biu.ac.il/~reznikov/courses/kudla-1.pdf}{author's lecture notes}.
\proofcode{}{\rangeref{Lib/SiegelWeil/Tower/FunctionalEquation}{L355-L440}{FunctionalEquation},
\rangeref{New/Determinant/Exchange/VanishingDescends}{L93-L185}{VanishingDescends}}
\end{proof}

\begin{checkpointcorollary}[Descent of an exchange on standard data]
\label{cor:theta-standard-exchange-descent}
Suppose \(\dim W=\dim V+\dim U\), \(\dim W\) is even, and
for real Schwartz vectors \(v^+,w^+\) one has
\[
 I_{W^+,V^+}(v^+,y^+)=c^+J_{W^+,U}(w^+,y^+)
\]
on all standard data \(y^+\). Then there is a real Schwartz
vector \(v\) with
\begin{equation}
 I_{W,V}(v,y)=c\,J_{W,U}(\operatorname{slice}_0w^+,y),
 \qquad c=c^+\kappa_0/\gamma_e,
 \quad \gamma_e\ne0.
 \label{theta-plane-exchange-descent}
\end{equation}
In particular \(c\ne0\) whenever \(c^+\ne0\).
The statement iterates along any adapted sequence of planes.
\end{checkpointcorollary}

\begin{proof}
Apply the same source constant term to the assumed identity on
\(y^+=y\circ\operatorname{pr}_W\). If \(e\ge0\), use
\(v=\mathcal C_{e+1}^+v^+\) and
\[
 \gamma_e=\epsilon_+A^{e+1}Q_S^{e+1/2}L^S(e+1,\nu).
\]
If \(e<0\), then \(-e\ge1\) and \(e+1=1-(-e)\);
use \(v=\mathcal C_{-e}^-v^+\) and
\[
 \gamma_e=\epsilon_-A^{-e}Q_S^{-e-1/2}L^S(-e,\nu).
\]
In both cases the exponent of the cone operator is positive and
the Hecke value occurs at an integer at least one. Thus
\(\gamma_e\ne0\). The small constant term is
\eqref{theta-plane-small-ct}; dividing gives
\eqref{theta-plane-exchange-descent}. Successive zero slices
compose to the zero slice for the direct sum of the removed
planes. No division by a theta value occurs in this descent.
\proofcode{}{\rangeref{New/Determinant/Exchange/RemovingPlanes}{L508-L684}{RemovingPlanes}}
\end{proof}

\begin{checkpointlemma}[Constancy in equal ranks]
\label{exchange38-equalrank-constant}
Let \(Y\) have even rank and contain a hyperbolic plane.
For every real Schwartz vector \(z\), the equal-rank integral
\[
 F_z(g)=\thetaLarge(Y,Y,\nu;z,p_{\varnothing})(g),
 \qquad
 p_{\varnothing}(X)=
       \mathbf1_{\mathrm{GL}_{\dim Y}(O_S)}(X)\chi(\det X)^{-1},
\]
is constant on \(U(Y)(\mathbb A)\).  Denote its value by \(I_Y(z)\).
\end{checkpointlemma}

\begin{proof}
Choose a split place \(v_0\) below \(S\). In Lemma~\ref{exchange38-equivariance}
take \(b=0\) and the small map zero. The column space is a point and
\(\kappa(A)=1\). Thus \(F_z\) is right invariant under \(U(Y)(F_{v_0})\).
It is continuous and left \(U(Y)(F)\)-invariant by full-rank convergence
and rational invariance of the theta kernel.

Put \(G=\mathrm{SU}(Y)\). It is simply connected and absolutely almost
simple, and \(G(F_{v_0})\simeq\mathrm{SL}_{\dim Y}(F_{v_0})\) is noncompact.
Strong approximation makes \(G(F)G(F_{v_0})\) dense in \(G(\mathbb A)\)
\cite[Theorem~2.3]{rapinchuk}. For fixed \(g\), the function
\(s\mapsto F_z(sg)\) equals \(F_z(g)\) on this dense set, since \(g\)
normalizes the subgroup supported at \(v_0\). Hence \(F_z(g)\) depends
only on \(\det g\).

The unipotent radical of the parabolic stabilizing the hyperbolic line
has determinant one. The constant term at its Levi point \(m(u,1)\)
is therefore \(F_z(m(u,1))\), with quotient volume one.
The equal-rank formula of Theorem~\ref{thm:theta-plane-constant-term}
makes this value independent of \(u\). The determinants \(u/\bar u\)
run through the norm-one ideles by local Hilbert~90
\cite{milnecft}: at almost all places a solution can be chosen to be
a unit, since the extension is unramified there. This proves constancy.
\proofcode{, comparison}{Strong approximation gives invariance on each
determinant fiber directly. Lean proves the adelic invariance through
its strong-approximation lemmas.
\rangeref{New/Determinant/Exchange/LargeTriple}{L383-L425}{LargeTriple}}
\end{proof}

\subsection{Fourier recognition and the top exchange}

\paragraph{The precise Fourier recognition statement.}
For the following lemma, an equivariant map means a linear map
\(\mathcal D\) from a \(\mathrm{GL}_{\dim X}(F_S)\)-stable space
\(M\) of Schwartz functions on full-column-rank matrices to continuous
automorphic functions on \(U(X)\), with the transformation law
\begin{equation}
 \mathcal D(\Psi(k\,\cdot))(gk)
   =\zeta(\det k)^{-b}\mathcal D(\Psi)(g),
 \qquad \zeta=\upsilon|\,\cdot\,|^{1/2},
 \label{theta-top39-equivariance}
\end{equation}
at the split places \(S\), and invariance under the standard integral
level away from \(S\cup\overline S\).  Such a map is supplied by the
difference of the two theta integrals, by
\ref{exchange38-section-factor} and \ref{exchange38-equivariance},
using Lemma~\ref{lem:theta-full-rank-convergence}.
In particular, its kernel is stable under all these local general
linear transformations.

Write \(f_T(g)\) for the central Fourier coefficient of an automorphic
function along \(D\), with rational skew-Hermitian index \(T\).
Equivalently, write \(T=\mathfrak j\beta\) with \(\beta\) Hermitian,
where \(\mathfrak j=-\overline{\mathfrak j}\) is the fixed Weil scalar.
A \emph{self-dual test} consists of \(\beta=J_B\) and a parabolic
point whose Levi frame, after division by the fixed scale idele,
spans a self-dual lattice for \(J_B\) at every finite place.  We also
test every invertible \(\beta\) whose infinite signatures differ from
those of \(B\), at every parabolic point.

\begin{checkpointlemma}[Recognition from self-dual tests]
\label{lem:theta-selfdual-recognition}
Let \(\mathcal D\) satisfy \eqref{theta-top39-equivariance}, and
suppose \(C_{L^*}\in M\), where \(L^*\) is the dual row block of the
adapted frame of \(D\).  If
\(f=\mathcal D(C_{L^*})\) has zero central Fourier coefficients on
both classes of tests just specified, then \(\mathcal D\) vanishes
on every locally constant datum admitting a matched partner.
\end{checkpointlemma}

\begin{proof}
We separate the global lattice argument from its finite Fourier
selector.  All Fourier means used below are integrals of continuous
functions over compact additive adelic quotients, so their linearity,
continuity and Fourier uniqueness require no convergence assumption
beyond those already stated.

First consider an extra hyperbolic plane in \(Y\), with dual
isotropic vectors \(u,u'\).  Let \(n_+(a)\) and \(n_-(b)\) be the
elementary shifts of these vectors along the frame \(K\) of \(D\),
for adelic rows \(a,b\).  Matrix multiplication gives
\[
 n_+(a)n_-(b)=z(-a^*b)n_-(b)n_+(a),
\]
where \(z\) is the central subgroup for \(D\).  Define
\[
 f^+(g)=\int_{E^b\backslash\mathbb A_E^b}f_T(n_-(b)g)\,db,
 \qquad \phi_g^+(a)=f^+(n_+(a)g),
\]
and define the minus versions by interchanging the two lines.
For rational \(a_0\), the value \(\phi_g^+(a+a_0)\) is the
Fourier coefficient with index \(-Ta_0^*\) of
\(b\mapsto f_T(n_-(b)n_+(a)g)\).
When \(T\) is invertible these are all its Fourier coefficients.
Consequently \(\phi_g^+\) determines \(f_T(g)\) and
\(\phi_g^-\), and a scalar relation between two plus functions is
equivalent to the same relation between the corresponding minus
functions.  Also
\begin{equation}
 \phi_{n_+(a)g}^+(y)=\phi_g^+(y+a),\qquad
 \phi_{n_+(a)g}^-(b)
       =\psi(-\operatorname{tr}Ta^*b)\phi_g^-(b).
 \label{theta-top39-fourier-pair}
\end{equation}

The partial means of the standard datum are invariant under the
local shears along either extra line.  Here is the finite argument,
including why the standard datum is needed.  Write
\(S_s(y)=\mathbf1_{\operatorname{Mat}(O_S)}(y)
\chi^{-1}(\det sy)\).  If a linear functional \(\Lambda\) is
invariant under \(y\mapsto y+u zsy\), and \(su=ru=0\), then
\[
 \Lambda(S_s(y+ury))=\Lambda(S_s(y)).
\]
Indeed average both functions under
\(y\mapsto y+urtsy\), with \(t\) ranging over integral matrices.
On any nonzero slice choose an integral left inverse \(g\) of
\(sy\) and an integral point \(y+u\rho\) in that slice.
The change of variables
\(t\mapsto t+(y+u\rho)g\) identifies the two averages; otherwise
both averages are zero.  Each locally constant compactly supported datum has a finite
orbit under this compact integral shear group.  Its average is
therefore a finite linear combination, with which an arbitrary
linear functional commutes.  Apply this observation to the partial-mean
functional.  Its invariance under \(uzs\) is the defining average
over \(n_-\), transported by
\eqref{theta-top39-equivariance}; its other shears have determinant
one.  The frame condition in this application must be retained.
Let \(H_K\) be the subgroup fixing every vector of \(K\) at
\(S\cup\overline S\).  If \(x\in H_K\), unitarity
\(x^*Jx=J\), together with the frame equality at the conjugate
place, gives
\[
                         K^*Jx=K^*J
\]
at the place where the determinant datum is read.  Up to the
fixed form normalization, this is exactly its dual row.
A local shear \(v\) has matrix \(1+uc\) on the read half,
with \(cu=0\); this dual row kills \(u\), so it is also
unchanged by \(v\).  Thus the transported partial-mean
functional at \(vx\) reads the same dual row as the original
standard datum.  The finite averaging calculation applies at
every \(x\in H_K\).  It proves
\[
                         f^+(vx)=f^+(x)
                 \qquad(x\in H_K)
\]
for the split-supported radical shears.  No condition on
\(vx\in H_K\) is needed here.  The same argument applies to
the other extra line.

We now justify the passage from these shears to the full
adelic radical.  Let \(R_u\) be the unipotent radical of the
stabilizer of the line spanned by \(u\), and write \(z_u(s)\) for its one-line
central subgroup in the matrix parametrization
\(\operatorname{radicalCentre}(s)\).  This parametrization
may have a kernel.  All means below use probability Haar
measure on the additive parameter quotients.  Put
\[
             B_0=\begin{pmatrix}0&0\\0&T\end{pmatrix}
\]
and let \(F_{B_0}\) be the central Fourier coefficient for
the composite frame \((u,K)\) at \(B_0\).  We will prove
\begin{equation}
 \begin{aligned}
 F_{B_0}(hg)&=F_{B_0}(g)
          &&(g\in H_K,\ h\in R_u(\mathbb A)),\\
 f^+(hg)&=f^+(g)
          &&(h\in R_u(\mathbb A),\ g,hg\in H_K).
 \end{aligned}
 \label{fourier22-radical-invariance}
\end{equation}
The second assertion requires the frame condition at both
endpoints.

First, at every argument \(x\), including those outside \(H_K\),
\begin{equation}
 F_{B_0}(x)
       =\int_{E\backslash\mathbb A_E}f^+(z_u(s)x)\,ds.
 \label{fourier22-bordered-average}
\end{equation}
Indeed, write the Fourier variable for \((u,K)\) in blocks
\[
                   M=\begin{pmatrix}s&a\\c&N\end{pmatrix}.
\]
Matrix multiplication factors its central element, in order,
as the center along \(K\) at \(N\), the shift
\(n_-(a-c^*)\), and \(z_u(s)\).  The Fourier character at
\(B_0\) reads only \(N\).  Integrating first in \(N\) gives
\(f_T\).  The map \((a,c)\mapsto a-c^*\) is a surjective
homomorphism of compact additive quotients, since \(c=0\)
gives a right inverse.  It therefore carries probability
Haar measure to probability Haar measure.  The two remaining
off-diagonal means give \(f^+\), and the \(s\)-mean proves
\eqref{fourier22-bordered-average}.  No index or volume factor
is introduced.

For rational \(s_0\), the element \(z_u(s_0)\) commutes with
\(n_-(b)\) and fixes \(K\).  Move it through the shift and the
Fourier center of \(K\), then remove it by rational left
invariance of \(f\).  This proves
\[
                 f^+(z_u(s_0)x)=f^+(x)
\]
at every \(x\).  Set \(e=\mathbf1_{\overline S}\).
The element \(z_u(es_1)\) is one of the allowed local shears;
its unitary matrix can have components on both conjugate
halves.  Therefore, for \(x\in H_K\), the same equality holds
for \(s=s_0+es_1\).  Such parameters are dense by additive
strong approximation away from any one place of the
nonempty set \(\overline S\).  Continuity extends the equality
to all \(s\), and \eqref{fourier22-bordered-average} yields
\[
                         F_{B_0}(x)=f^+(x)
                              \qquad(x\in H_K).
\]

The local shear identity holds at every
central translate of the base point: \(z_u(s)\) fixes \(K\)
pointwise, so \(z_u(s)g\in H_K\) whenever \(g\in H_K\).
Every radical shear commutes with this center.  Hence
\[
 \begin{split}
 F_{B_0}(vg)
  &=\int f^+(z_u(s)vg)\,ds\\
  &=\int f^+(v z_u(s)g)\,ds
    =\int f^+(z_u(s)g)\,ds
    =F_{B_0}(g).
 \end{split}
\]
Here \eqref{fourier22-bordered-average} is used at \(vg\);
the argument does not assume \(vg\in H_K\).

For the rational part of the radical, use the rational
splitting with basis consisting of \(u\), the middle
Hermitian space, and the opposite vector.  Write
\(r(q,d)\) for the radical element with middle column \(q\)
and scalar parameter \(d\), and let \(J_0\) be the rational
middle form.  It fixes \(u\) and sends a middle vector \(w\)
to \(w+u q^*J_0w\).  Thus a rational \(r(q_0,0)\) acts on
the composite frame by
\[
 U=\begin{pmatrix}
       1&q_0^*J_0K\\0&I_b
    \end{pmatrix},
 \qquad
                         U^*B_0U=B_0.
\]
In this display \(K\) denotes its middle-space coordinates.
In the defining mean for \(F_{B_0}(r(q_0,0)x)\), substitute
\(M=UNU^*\).  This is an automorphism of the compact
additive quotient preserving probability Haar measure.
It moves the rational radical element to the left of the
Fourier element, where automorphy removes it; the character
has index \(U^*B_0U=B_0\).  Consequently
\[
                 F_{B_0}(r(q_0,0)x)=F_{B_0}(x)
\]
at every \(x\).  Likewise \(F_{B_0}(z_u(s)x)=F_{B_0}(x)\)
at every \(x\), since a translation in the upper-left
Fourier block pairs trivially with \(B_0\).

The radical group law in these coordinates is
\[
 r(q,d)r(q',d')
       =r(q+q',d+d'+\mathfrak j q^*J_0q').
\]
For the dense set of columns \(q=q_0+e q_1\), with \(q_0\)
rational, it gives
\[
 r(q,d)=r(q_0,0)\,
        r(0,d-\mathfrak j q_0^*J_0e q_1)\,
        r(e q_1,0).
\]
The middle factor is central; in these parametrizations,
\(r(0,d')=z_u(-d'/(2\mathfrak j))\).
The last is an allowed
local shear: its quadratic term vanishes because
\(e\overline e=0\), and on the read half its matrix is
\(1+uc\), with \(cu=0\).  The rational and central
invariances just proved hold at every argument, so they
remove the first two factors.  The local shear identity
for \(F_{B_0}\) removes the last at \(g\in H_K\).
Additive strong approximation in \(q\) and continuity,
with \(d\) fixed, prove the first assertion of
\eqref{fourier22-radical-invariance}.  For the second,
identify \(F_{B_0}\) with \(f^+\) at both endpoints in
\(H_K\).  Interchanging \(u,u'\) proves the minus version.

\Slink{New/Determinant/Exchange/StableSpacesStandardData}{L686-L751}
{The transported dual row and the pointwise frame condition};
\Slink{Lib/SiegelWeil/SingularForms/CentreCoefficients}{L623-L839}
{The bordered mean, central translates and full radical};
\Slink{Lib/Weil/MixedModel/IsotropicSplitting}{L668-L719}
{The radical coordinates and group law}.

We now show that nonzero coefficients at invertible indices can be
detected on self-dual lattices.  Let \(Q\) denote the finite places
outside \(S\cup\overline S\).  Put
\(\delta=\mathfrak j\kappa\overline\kappa\), with \(\kappa\) the
fixed scale idele.  At a point acting on the frame \(K\) by
\(\gamma\), its normalized Gram matrix is
\[
              C=\delta^{-1}\gamma^*T\gamma.
\]
Standard integral-level invariance implies that \(C\) is integral
on \(Q\) whenever the coefficient is nonzero: translate by an
integral central element and cancel the nonzero coefficient; the
resulting character must be trivial, and the integral lattice is
self-dual for the normalized additive character.

The endpoint conditions in
\eqref{fourier22-radical-invariance} are preserved in the
straightening step as follows.  For a unitary adelic point
\(a\), let \(c_Q(a)\) keep its finite components on \(Q\)
and replace all other components by the identity.
The set \(Q\) is conjugation-stable, so this operation
is a group homomorphism.  Keep a point \(X\in H_K\)
distinct from an auxiliary point \(g\), with \(X_Q=g_Q\).
Adelic Iwasawa decomposition for the flag \((u,K)\)
gives a right factor \(\kappa\), integral at every finite
place and chosen at infinity by real Iwasawa decomposition, such that
\(g\kappa\) acts by a block upper-triangular matrix on
that flag.  Its radical--Levi decomposition is
\[
                       g\kappa=h g_0,
                  \qquad h\in R_u(\mathbb A),
\]
where \(g_0\) scales \(u,u'\) by \(t,t'\),
\(\overline{t'}t=1\), and acts on \(K\) by \(\gamma\).
Define the modified points in the original group
\begin{equation}
       X_\kappa=Xc_Q(\kappa),
       \qquad X'=c_Q(h^{-1})X_\kappa .
       \label{fourier22-straightening}
\end{equation}
Both points lie in \(H_K\), since all modifications are
supported on \(Q\).  The level of \(f\) gives
\(f^+(X_\kappa)=f^+(X)\).  The point \(c_Q(h^{-1})\)
is still in \(R_u(\mathbb A)\), so the two-endpoint
assertion in \eqref{fourier22-radical-invariance} gives
\(f^+(X')=f^+(X_\kappa)\).
Moreover \(X'_Q=(g_0)_Q\).  Thus a nonzero partial mean
gives a nonzero shifted mean at the straight point
consisting of the shifted point \(X'\) and the auxiliary
block point \(g_0\). On \(S\cup\overline S\), the original
point fixes every vector of \(K\); no agreement with
\(g_0\) there is asserted.

If the starting shifted mean is nonzero, choose \(a\)
for which the partial mean at \(n_+(a)X\) is nonzero.
Every line shift \(n_\pm(a)\) fixes \(K\) pointwise.
Consequently the same construction applies after each
shift used below: the shifted point remains
in \(H_K\), its \(Q\)-components agree with those of
the correspondingly shifted auxiliary point, and both
endpoints of each radical removal satisfy the required
frame condition.
\Slink{Lib/Adelic/Witt/IwasawaDecomposition}{L521-L559}
{The compact right factor at all places};
\Slink{Lib/SiegelWeil/SingularForms/UnimodularCoefficients}{L350-L374}
{Frame preservation under line shifts};
\Slink{Lib/SiegelWeil/SingularForms/UnimodularCoefficients}{L628-L668}
{Straightening the original and auxiliary points}. Among straight points with
\(\phi^+\ne0\), choose one minimizing the positive integer
\[
       d(C)=\prod_{w\in Q}q_w^{v_w(\det C)}.
\]
The product is finite and its exponents are nonnegative by
integrality.  Fourier uniqueness in
\eqref{theta-top39-fourier-pair} gives the corresponding minimality
for the opposite straight point, with the two line scalars exchanged
and the same \(\gamma\).  Indeed any opposite straight point with
nonzero minus function, viewed with its two lines interchanged, has
a nonzero plus function and exactly the same denominator.  Thus the
minimum value applies to both families without making a new choice.

At this minimum, the supports satisfy
\begin{align}
 \phi^+(a)\ne0&\ \Longrightarrow\ \gamma^{-1}a^*t
                         \text{ is integral on }Q,\label{theta-top39-plus-support}\\
 \phi^-(b)\ne0&\ \Longrightarrow\ \gamma^{-1}b^*t'
                         \text{ is integral on }Q.\label{theta-top39-minus-support}
\end{align}
To verify the first assertion, apply finite Iwasawa decomposition to
\(n_+(a)\) times the straight point.  Before decomposition its flag
matrix has lower blocks \((-a^*t,\gamma)\); afterwards it is upper
triangular with last block \(\gamma'\).  The inverse integral
change-of-basis matrix has blocks \(a_{21},a_{22}\) satisfying
\[
       -a^*t=\gamma'a_{21},\qquad \gamma=\gamma'a_{22}.
\]
If \(\gamma^{-1}a^*t\) is not integral, \(\det a_{22}\) is not a
unit at some place of \(Q\), since otherwise its inverse is integral.
The new Gram matrix \(C'\) is integral, and
\(C=a_{22}^*C'a_{22}\).  Hence \(d(C')<d(C)\), contrary to
minimality.  This proves \eqref{theta-top39-plus-support}; exchanging
the lines proves \eqref{theta-top39-minus-support}.

If \(Cx\) is integral on \(Q\),
\eqref{theta-top39-minus-support} makes the character in
\eqref{theta-top39-fourier-pair} trivial on the support of \(\phi^-\)
for the shift
\(a=\mathbf1_Q(\gamma x\overline{t'})^*\).
Fourier uniqueness therefore makes \(a\) a period of \(\phi^+\).
Choose a point of its nonempty support and subtract
\eqref{theta-top39-plus-support} for this point and its translate
by \(a\).  Since \(\overline{t'}t=1\), this says that \(x\) is
integral on \(Q\).  Apply it to every column of \(C^{-1}\):
\(C^{-1}\) is integral on \(Q\).  Thus a nonzero coefficient occurs
at a point with a unimodular normalized Gram matrix there.

Now suppose that \(\delta^{-1}T\) is unimodular at \(S\), and
start at a finite point trivial at \(S\cup\overline S\).
The preceding procedure leaves that frame unchanged.  The normalized
Gram matrix is then unimodular at every finite place, by gluing its
\(Q\)-part with \(\delta^{-1}T\) at \(S\cup\overline S\).
A self-dual Hermitian lattice over an unramified or split quadratic
local algebra has an integral orthonormal basis.  If its infinite
signatures are those of \(B\), Landherr's theorem \cite{landherr} gives a rational
isometry to \(B\); moving this isometry from the Fourier index to
the argument turns it into the first self-dual test.  If its
signatures differ, it is the second test.  The assumed vanishing
therefore contradicts the nonzero coefficient.  We have proved
\begin{equation}
 f_T(1,g_f)=0\quad\text{if }g_f\text{ is trivial at }S\cup\overline S
 \text{ and }(\delta^{-1}T)_S\in\mathrm{GL}_b(O_S).
 \label{theta-top39-primitive-coefficients}
\end{equation}

It remains to recover all data from these primitive indices.
Use the opposite integral frame, so that its standard datum
\(S_0=C_{K^*}\) is the original \(C_{L^*}\), and write
\[
 S_z(y)=S_0(y+LzK^*y).
\]
For every Fourier-coefficient functional \(\Lambda\) of
\(\mathcal D\), at a point \((1,g_f)\) with \(g_f\) trivial at
\(S\), equivariance gives
\(\Lambda(S_z)=\psi_S(\operatorname{tr}\tau z)\Lambda(S_0)\),
where \(\tau=(\delta^{-1}T)_S\).
If \(\Lambda(S_0)\ne0\), invariance under integral \(z\) forces
\(\tau\) to be integral.  Let \(R=O_S/\varpi O_S\), let
\(\eta\) be the residue character giving \(\chi^{-1}\), and choose
lifts \(\widetilde r\) of its matrices with \(\widetilde I=I\).
Form the finite sum
\[
        P=\sum_{r\in\operatorname{Mat}_b(R)}
             \eta(\det r)S_{\varpi^{-1}\widetilde r}.
\]
Every such \(\Lambda\) kills \(P\).  For unit \(\det\tau\) this
is \eqref{theta-top39-primitive-coefficients}; otherwise the finite
matrix Gauss sum is zero.  The latter fact follows by choosing, at a
residue-field factor where \(\tau\) is singular, an invertible
matrix fixing \(\tau\) and having determinant on which \(\eta\)
is nontrivial, and changing the summation variable by that matrix.
Primitivity of the tame character means nontriviality at each such
factor.  If \(\Lambda(S_0)=0\), the conclusion is immediate.

Fourier uniqueness along the compact center gives
\(\mathcal D(P)(1,g_f)=0\) when \(g_f\) is trivial at \(S\).
Here is the precise use of weak approximation to obtain all points.
Put \(F=\mathcal D(P)\). Local constancy of \(P\) and the local
equivariance give a compact open subgroup \(K_P\) at \(S\) under
which \(F\) is right invariant; shrink it so that the determinant
multiplier is one. Fix \((g_\infty,g_f)\). By weak approximation
choose rational unitary points \(\gamma_i\) with
\(\gamma_{i,\infty}\to g_\infty\) and
\(\gamma_{i,S}^{-1}g_S\in K_P\). Rational invariance gives
\[
 F(\gamma_{i,\infty},g_f)
   =F(1,\gamma_{i,f}^{-1}g_f)=0,
\]
because the finite component at \(S\) can be removed by \(K_P\).
Continuity, with \(g_f\) fixed, proves \(F(g_\infty,g_f)=0\).
Weak approximation for the unitary group here follows from its
Cayley parametrization by skew-Hermitian matrices on a dense open
set and ordinary approximation in the number field.
Translate \(P\) by
\(y\mapsto-\varpi^{-1}y\).  Direct substitution in the two standard
data shows that each nonzero summand has value \(C_{L^*}(y)\).
Their number is an integer-valued function \(r(y)\ge0\), and the
summand indexed by \(I\) is nonzero at
\(y=L-\varpi K\), where \(L^*y=I\).  Thus the stable kernel of
\(\mathcal D\) contains \(rC_{L^*}\), with
\(r(L-\varpi K)>0\).  The positive compact-average generator
\ref{exchange38-generator} implies that this kernel contains every
locally constant matched datum.  This proves the lemma.
\proofcode{}{\rangeref{New/Determinant/Exchange/StableSpacesStandardData}{L686-L751}{StableSpacesStandardData},
\rangeref{Lib/SiegelWeil/SingularForms/CentreCoefficients}{L623-L839}{CentreCoefficients},
\rangeref{Lib/SiegelWeil/SingularForms/UnimodularCoefficients}{L628-L668}{UnimodularCoefficients}}
\end{proof}

The lattice-minimum argument above is the adelic version of the
singular-form argument underlying the source; it is not being cited
as a holomorphic theorem in a nonholomorphic situation.
\Slink{Lib/SiegelWeil/SingularForms/CentreCoefficients}{L365-L580}{Fourier pairs of partial means};
\Slink{Lib/SiegelWeil/SingularForms/CentreCoefficients}{L592-L840}{Local shears and singularity};
\Slink{Lib/SiegelWeil/SingularForms/UnimodularCoefficients}{L415-L862}{The minimal denominator argument};
\Slink{New/Determinant/Exchange/StableSpacesStandardData}{L293-L401}{The primitive-index Gauss selector};
\Slink{New/Determinant/Exchange/StableSpacesStandardData}{L754-L848}{Self-dual recognition}.

\paragraph{A real section with a prescribed opposite slice.}
Use adapted real sign coordinates, so \(J_B^2=J_Y^2=I\), at an
infinite place and put
\[
 J=J_B\oplus J_Y,\qquad x_0=\begin{pmatrix}I_b\\0\end{pmatrix}.
\]
We use the mixed Schr\"odinger--Fock realization attached to \(D\).
Its slices are Schwartz functions of a frame, with values in the
smaller Fock space.  Interchanging the two isotropic frames Fourier
transforms this variable; in particular the opposite slice at zero
is its integral, up to the fixed nonzero vacuum normalization.

There is a smooth local choice of unitary matrices \(k(y)\) with
\(y=k(y)x_0c(y)\) for frames \(y\) near \(x_0\).  Here is a
direct construction, so that no global smooth choice in Witt's
theorem is required.  Put \(w=(x_0^*Jx_0)^{-1}x_0^*\), and for
a square matrix \(a\) set
\[
 L(a)=(ax_0w-x_0wa^*)J,\qquad
 T(a)=\exp(L(a))(a-L(a)).
\]
The matrix \(L(a)\) is in the unitary Lie algebra,
\(L(I)=0\), and
\((a-L(a))x_0=x_0wa^*Jx_0\).  The derivative of \(T\) at \(I\)
is the identity.  By the inverse function theorem, \(T\) has a
smooth local inverse near \(I\).  Apply it to
\(I-(x_0-y)wJ\), whose product with \(x_0\) is \(y\), and take
the exponential factor.  Extending its Lie-algebra argument with a
bump gives a smooth \(k\) on all frames that has the asserted
property near \(x_0\).

Choose also a globally smooth function \(\gamma\) agreeing with
matrix inversion near \(J_B\), and a nonnegative smooth bump
\(\sigma\), on families of frames at all infinite places, equal to
one at \(x_0\).  Its compact support is sufficiently small that
\(y^*Jy\) is invertible, \(\gamma(y^*Jy)=(y^*Jy)^{-1}\), and
\(y\) lies in \(k(y)\operatorname{span}x_0\) wherever
\(\sigma(y)\ne0\).  Define the smooth, globally defined projection
expression
\[
             p(x)=x\gamma(x^*Jx)x^*Jx_0.
\]
Where the relevant bump factors are nonzero this is the orthogonal
projection of \(x_0\) onto \(\operatorname{span}x\), and is unchanged
by replacing \(x\) with \(xC\), \(C\) invertible.  More explicitly,
if a bump factor forces \(\gamma\) to equal the inverse Gram matrix,
then
\[
 xC((xC)^*JxC)^{-1}(xC)^*Jx_0
       =x(x^*Jx)^{-1}x^*Jx_0.
\]
If it does not, the section constructed next is zero.  This is why a
global inverse of every Gram matrix is not needed.

\begin{checkpointlemma}[The real bump and its period]
\label{lem:theta-real-bump-period}
Let \(v\) be any real Schwartz vector for \((Y,B)\), and \(z\)
one for \((Y,Y)\).  Suppose that the equal-rank theta integral of
\(z\) with finite datum \(\chi^{-1}\circ\det\) is the constant
\(I_0\) on \(U(Y)\).  Then there are real Schwartz vectors \(P\)
for \((X,A)\), \(Q\) for \((X,B)\), and a nonnegative function
\(\rho\), positive near the identity on
\((U(B)\times U(Y))\backslash U(A)\) at infinity, with these
properties:

\(Q\) has opposite zero slice \(v\); the real slices of \(P\)
vanish unless their Gram matrices have the signatures of \(B\);
and their theta periods satisfy
\begin{equation}
 \text{large slice period at }h,B_0
 =\frac{\rho(h)I_0}
 {\nu^{\rm bc}(\det B_{0,\infty})
       |\det B_{0,\infty}|_{\mathbb A}^{j}}
       \text{small slice functional at }B_0 .
 \label{theta-top39-period}
\end{equation}
In this formula the large slice is translated by a suitable
\(p_h\in U(B)\times U(Y)\) before integration over \([U(Y)]\).
The same \(p_h\) works for every invertible adelic \(B_0\), every
remaining Heisenberg translation, and every remaining group argument.
\end{checkpointlemma}

\begin{proof}
We specify both slices.  All formulas below are products over the
infinite places, and \(x'_1\) denotes the upper square block of a
frame \(x'\).  Choose a nonzero scalar \(\kappa_0\) so that
\begin{equation}
 Q[B_0]=\kappa_0\sigma(x_0B_0)
       \left|\prod_\tau(\det B_{0,\tau})^{j+\mu_\tau}\right|^2v
 \label{theta-top39-small-slice}
\end{equation}
has opposite zero slice \(v\).  Such a scalar exists because the
integral of its real scalar weight is strictly positive: the weight
is nonnegative, compactly supported, and positive near \(B_0=I\).
Multiply the reciprocal of that integral by the fixed nonzero
Fourier/vacuum normalization.  The mixed-model Fourier inversion
then gives exactly the claimed opposite slice.

For \(x\in\operatorname{Mat}_{(b+2j)\times b}(\mathbb C)\), put
\(y=p(x)\), \(x'=k(y)^{-1}x\), and prescribe
\begin{equation}
 P[x]=\kappa_0\sigma(y)\sigma(x')
      \prod_\tau\overline{\det x'_{1,\tau}}^{2\mu_\tau}
      \omega_{\infty,j-\mu}(1,k(y))(v\boxtimes z).
 \label{theta-top39-large-slice}
\end{equation}
The subscript means that the real Weil operator includes the
determinant power \(j-\mu_\tau\), exactly as dictated by
\(\nu^{-1}\upsilon^j\).  This section is smooth.  Its support is
compact: both \(y\) and \(x'\) lie in the compact support of
\(\sigma\), and \(x=k(y)x'\).  Every Schwartz seminorm is bounded
there, since the Weil action on Schwartz vectors is smooth and the
group parameters range in a compact set.  Thus the inverse mixed-model
map gives Schwartz vectors \(P,Q\).  On the support of
\eqref{theta-top39-large-slice}, the frame \(x\) is
\(k(y)x_0c\) for an invertible \(c\); hence
\(x^*Jx=c^*J_Bc\), which proves the asserted signature support.

For a real point \(h\), set
\[
 x_1=h^{-1}x_0,\quad y=p(x_1),\quad \rho(h)=\sigma(y).
\]
If \(\rho(h)\ne0\), local Witt decomposition gives unitary
\(u\in U(B)\), \(q\in U(Y)\) with
\[
       k(y)x_0u=h^{-1}x_0,
       \qquad \operatorname{diag}(u,q^{-1})h k(y)=I.
\]
Take \(p_h=\operatorname{diag}(u,q^{-1})\).
The frame at which the large slice is evaluated is
\(h^{-1}x_0u^{-1}B_0\).  Its span agrees with that of \(x_1\), so
the projection factor is \(y\); after multiplication by
\(k(y)^{-1}\) it is \(x_0B_0\).  The Weil operators for
\(p_hh\) and \(k(y)\) cancel.  If \(\rho(h)=0\), the projection
identity and the second bump factor show directly that both sides
of the asserted period identity vanish; choose \(p_h=I\).

We are therefore left with
\[
 \kappa_0\rho(h)\sigma(x_0B_0)
        \prod_\tau\overline{\det B_{0,\tau}}^{2\mu_\tau}
        (v\boxtimes z).
\]
The theta functional factors across \(A=B\oplus Y\).  Its second
factor integrates to \(I_0\), independently of the remaining group
argument by the assumed equal-rank constancy.  Finally, for the idele
\(d\) having infinite components \(\det B_{0,\tau}\) and finite
components one,
\[
 \prod_\tau\overline{\det B_{0,\tau}}^{2\mu_\tau}
 =\frac{\left|\prod_\tau
             (\det B_{0,\tau})^{j+\mu_\tau}\right|^2}
        {\nu^{\rm bc}(d)|d|_{\mathbb A}^{j}}.
\]
This follows from
\(\nu^{\rm bc}(d)=\prod_\tau(d_\tau/\overline d_\tau)^{\mu_\tau}\)
and \(|d|_{\mathbb A}=\prod_\tau|d_\tau|^2\).
Comparison with \eqref{theta-top39-small-slice} proves
\eqref{theta-top39-period}, including its uniformity in all the
remaining variables.  The projection of \(x_0\) onto its own span
is \(x_0\), so \(\rho=1\) at the identity and is positive near it.
Its support in the quotient is compact: if \(\rho(h)\ne0\), the
coset of \(h\) has the representative \(k(y)^{-1}\) with
\(y\in\operatorname{supp}\sigma\).
\proofcode{}{\rangeref{New/Determinant/Exchange/RealVectors}{L50-L177}{RealVectors},
\rangeref{New/Determinant/Exchange/RealVectors}{L237-L460}{RealVectors},
\rangeref{New/Determinant/Exchange/RealVectors}{L524-L734}{RealVectors}}
\end{proof}

\Slink{New/Determinant/Exchange/RealVectors}{L50-L177}{Opposite slices and smooth Witt decomposition};
\Slink{New/Determinant/Exchange/RealVectors}{L237-L460}{The bump and the compact section};
\Slink{New/Determinant/Exchange/RealVectors}{L524-L734}{The determinant factor and period identity}.

\begin{checkpointtheorem}[Top exchange on the standard finite data]
\label{thm:theta-top-standard-exchange}
In the setting above, fix real Schwartz vectors \(v\) for \((Y,B)\)
and \(z\) for \((Y,Y)\), and suppose the latter equal-rank theta
integral is the constant \(I_0\).  There are real Schwartz vectors
\(P,Q\), with \(Q[D^{\rm op},0]=v\), and a scalar \(c_{\rm top}\)
such that, for every integral \(z_0\),
\begin{equation}
 \mathcal T_+(P,R_{z_0})
       =c_{\rm top}\mathcal T_-(Q,C_{z_0}),
 \qquad |c_{\rm top}|=K|I_0|,
 \qquad K>0.
 \label{theta-top39-exchange}
\end{equation}
The construction works when \(I_0=0\); then \(c_{\rm top}=0\).
The factor \(K\) depends on the spaces, their measures and the
chosen real bump, and is independent of the finite part of a tame
character having the specified infinite weights.
\end{checkpointtheorem}

\begin{proof}
Take \(P,Q\) from Lemma~\ref{lem:theta-real-bump-period} and first
use \(z_0=L^*\), the dual row block of \(D\).
Expand the two theta kernels along the center of the parabolic of
\(D\).  The central coefficient at \(\mathfrak jJ_B\) is the
sum of terms whose rational frame has Gram matrix \(J_B\).
Witt's theorem makes these frames one rational orbit.  On the large
side use the representative \(x_0=(I_b;0)\), with stabilizer
\(U(Y)\); on the small side use \(I_b\), with trivial stabilizer.
At each parabolic test point \(p\), the frame stabilizer preserves
\(K^\perp\). For \(R_{L^*}\) and the transpose of \(C_{L^*}\) at the
conjugate places, the right inverse in Lemma~\ref{lem:theta-full-rank-convergence}
therefore applies to the transported frame. The integrable absolute
sum at this \(p\) justifies the central Fourier average and the
unfolding of the frame orbit.

the scalar computation can be made before the last
quotient integral.  Write a parabolic point as \(n(c,Z)m(q,g)\),
where \(e_B\) is the fixed square adelic frame carrying the rational
Gram matrix of \(B\) to the adapted standard forms,
\(q=\kappa e_BB_0\), and \(B_{0,f}\) spans a self-dual lattice.
The term of a rational frame \(x\) is
\begin{equation}
 \psi\!\left(\tfrac12\operatorname{tr}Zx^*J_Ax\right)
 \chi_A(\det q)^{-1}|\det q|_{\mathbb A}^{\dim A/2}
 \times \text{finite slice}\times\text{real theta slice}.
 \label{theta-top39-mixed-term}
\end{equation}
The corresponding formula with \(B\) in place of \(A\) holds
on the small side.  It follows directly from the Schr\"odinger
action of the parabolic: its center multiplies by the displayed
quadratic character, its Levi changes variables and supplies the
square-root modulus, and its remaining unipotent coordinates act
by the indicated Heisenberg translation.

Multiplying the stacked row matrix by the adapted integral basis
\((L,K,I)\) gives a block triangular matrix with diagonal blocks
\(I_b\) and \(x(K,I)\).  Thus \(R_{L^*}\) is the adapted
standard determinant datum times a scalar \(\varepsilon\) with
\(|\varepsilon|=1\).  At a self-dual finite frame, the integral
Witt theorem says that a nonzero term lies in
\((U(B)\times U(Y))K_f\).  Otherwise both finite integrands
vanish.  Inside this set, integral-level invariance removes \(K_f\),
and the finite slices in \eqref{theta-top39-mixed-term} are
\[
 \varepsilon\chi^{-1}(\det x_S)
       (\mathrm{vac}_B\boxtimes(\chi^{-1}\circ\det))
 \quad\text{and}\quad
 \chi^{-1}(\det\overline{x}_S)\mathrm{vac}_B,
\]
respectively.  Here \(x\) is the finite frame in \(B\), integral
with unit determinant.  The relation between them is
\[
 \chi^{-1}(\det x_S)\nu^{\rm bc}_f(\det x)
           =\chi^{-1}(\det\overline{x}_S).
\]
This uses precisely the prescribed tame character at \(S\), its
inverse at \(\overline S\), and unramifiedness elsewhere.

Apply \eqref{theta-top39-period} to the real slices.  The powers of
\(|\det B_0|\), the infinite character of its determinant and the
finite character just displayed cancel against the quotient of the
two parabolic factors in \eqref{theta-top39-mixed-term}.
The remaining multiplier is
\[
       \kappa_1\varepsilon\nu^{\rm bc}(d_0)I_0,
 \qquad d_0=\det(\kappa e_B),\qquad
 \kappa_1=\frac{\text{vacuum factor for }(X,A)}
                  {\text{vacuum factor for }(X,B)}
                       |d_0|_{\mathbb A}^{j}.
\]
Both vacuum factors are fixed nonzero Gaussian normalization
constants; in particular \(\kappa_1\ne0\).

Disintegrate \(U(Y)(F)\backslash U(A)(\mathbb A)\) through
\(U(B)(\mathbb A)\times U(Y)(\mathbb A)\).
The remaining quotient weight is \(\rho\) at infinity and the
indicator of \((U(B)_f\times U(Y)_f)K_f\) at the finite places.
Its integral, including the positive Haar-disintegration constant,
is a finite positive real number \(R\): its support in the quotient
is compact and it is positive on a neighborhood of the identity.
We obtain equality of the two self-dual Fourier coefficients with
\[
 c_{\rm top}=R\kappa_1\varepsilon\nu^{\rm bc}(d_0)I_0,
 \qquad K=R|\kappa_1|>0.
\]
All these calculations remain valid if the period \(I_0\) is zero.
At an invertible index outside the real signature class of \(B\),
both Fourier coefficients vanish: for \(P\) this is its slice
support, and for \(Q\) it follows because a frame in \(B\) cannot
have that Gram matrix.

The difference of the two theta maps is an equivariant map
\(\mathcal D\), by the same-section factorization and
\eqref{theta-top39-equivariance}.  We have proved that its value at
\(C_{L^*}\) vanishes on all self-dual tests, with the same scalar
\(c_{\rm top}\) for every test point.  Apply
Lemma~\ref{lem:theta-selfdual-recognition}.  It gives the identity
for every matched datum in its domain, in particular for every
standard pair \((R_{z_0},C_{z_0})\).  The opposite slice was fixed
in the construction of \(Q\), and the absolute-value formula follows
because the remaining two character factors have modulus one.
\proofcode{}{\rangeref{New/Determinant/Exchange/LargeTriple}{L149-L172}{Transported right inverse},
\rangeref{New/Determinant/Exchange/LargeTriple}{L953-L995}{Integrability at the parabolic tests},
\rangeref{New/Determinant/Exchange/LargeTriple}{L517-L741}{LargeTriple},
\rangeref{New/Determinant/Exchange/RealVectors}{L736-L786}{RealVectors}}
\end{proof}

\Slink{New/Determinant/Exchange/LargeTriple}{L107-L271}{Parabolic terms and convergence};
\Slink{New/Determinant/Exchange/LargeTriple}{L517-L741}{The two finite slices};
\Slink{New/Determinant/Exchange/LargeTriple}{L826-L944}{Comparison of the unfolded terms};
\Slink{New/Determinant/Exchange/LargeTriple}{L998-L1182}{Fourier comparison and the top identity};
\Slink{New/Determinant/Exchange/RealVectors}{L736-L786}{The prescribed opposite slice}.

\paragraph{The zero-period argument for arbitrary real data.}
The preceding bump construction alone does not show that every real
datum vanishes when an equal-rank period is zero.  We now prove the
additional sign argument needed for that assertion.  It is a statement
about the compact stabilizer of a Fourier frame, and applies to all
Schwartz vectors.

\begin{checkpointlemma}[Vanishing outside the negative cone]
\label{lem:theta-negative-index-vanishing}
Suppose that \(B\) is negative definite at every infinite place,
and that \(q_\tau(Y)\le j\), where \(q_\tau\) denotes the negative
index and \(\dim Y=2j\).  Let \(P\) be any real Schwartz vector
for \((X,A)\).  For every invertible Hermitian matrix \(\beta\)
which is not negative definite at some infinite place, the central
Fourier coefficient of
\(\mathcal T_+(P,R_{L^*})\) at \(\mathfrak j\beta\) vanishes at
every parabolic point of \(D\).
\end{checkpointlemma}

\begin{proof}
If no rational \(b\)-frame in \(A\) has Gram matrix \(\beta\),
the unfolded coefficient is an empty sum.  Otherwise Witt's theorem
makes its frames one rational orbit, and unfolding gives the integral
of one mixed-model term over its rational stabilizer quotient.
The test point \(p\) belongs to the stabilizer of \(K\), so
\(p_w^{-1}K_w^\perp=K_w^\perp\). The unit determinant on the support
of \(R_{L^*}\) gives surjectivity there, and
Lemma~\ref{lem:theta-full-rank-convergence} gives absolute integrability.  Fix a place \(\tau\)
where \(\beta_\tau\) is not negative definite.  Since \(\beta\)
is invertible, it has a positive vector at this place.  An isometry
of \(A_\tau\) takes this vector to a positive coordinate vector
\(e_i\).  After that change of coordinates write \(x\) for the
Fourier frame, so that \(xv=e_i\) for some \(v\ne0\).

Put \(q=q_\tau(Y)\), \(p=2j-q\), and
\(\lambda_\tau=j-\mu_\tau\).  The smaller Weil representation
on the slice is the one for \((Y,A)\), with character
\(\nu^{-1}\upsilon^j\) acting on \(U(A)\); hence its real weight
is \(\lambda_\tau\).  The positive and negative dimensions of
\(A_\tau\) are \(p\) and \(b+q\), respectively, and
\begin{equation}
       N=p-\lambda_\tau=j-q+\mu_\tau>0.
       \label{theta-top39-rotation-weight}
\end{equation}
The identity relating the large and slice characters is
\(\nu^{-1}\upsilon^{b+j}
   =(\nu^{-1}\upsilon^j)\upsilon^b\).
It is precisely the determinant correction in the mixed-model
slice formula.  Thus an element fixing \(x\) acts on the slice by
this smaller Weil representation.

Let \(C\) be the subgroup of the maximal compact group
\(U(p)\times U(b+q)\) fixing \(x\).  We show that its only fixed
polynomial Fock vector is zero.  Let \(F\) be its polynomial and
fix an arbitrary value \(\xi=(\xi_{kj})\) for the polynomial
variables at all infinite places.  A row \(r\) supported on the
negative coordinates of \(A_\tau\) can be chosen so that
\[
 rx=0,\qquad
 \sum_k\overline r_k\xi_{kj}=0
       \quad(j\text{ a negative coordinate of }Y_\tau),\qquad
 \sum_k|r_k|^2=1.
\]
Here is the dimension count.  The negative projection of \(x\)
has rank at most \(b-1\), because it annihilates the nonzero vector
\(v\) with \(xv=e_i\).  The first constraint therefore imposes at
most \(b-1\) equations on a space of dimension \(b+q\).  After
complex conjugation the other constraints are \(q\) linear
equations in \(r\).  Their common kernel has dimension at least
one; normalize any nonzero vector in it.

For \(|\eta|=1\), set
\[
       c_\eta=I+(\overline\eta-1)r^*r .
\]
Since \(rr^*=1\), the matrix \(r^*r\), with entries
\(\bar r_i r_j\), is the orthogonal projection onto \(\mathbb C r^*\).
Thus \(c_\eta\) acts by \(\bar\eta\) on this negative line and fixes
its orthogonal complement. The identity \(rx=0\) gives \(c_\eta x=x\), so \(c_\eta\in C\).  The polynomial Fock
formula for its action is a linear substitution times \(\eta^N\).
Indeed its positive determinant is one and its negative determinant
is \(\overline\eta\).  The vacuum contributes
\(\eta^p\) and the character contributes \(\eta^{-\lambda_\tau}\),
which gives \eqref{theta-top39-rotation-weight}.  For a column
belonging to a negative coordinate of \(Y_\tau\), the substitution is
\[
 \xi_{kj}\longmapsto
 \xi_{kj}+(\overline\eta-1)r_k
                   \sum_i\overline r_i\xi_{ij};
\]
for a positive column it is
\[
 \xi_{kj}\longmapsto
 \xi_{kj}+(\eta-1)\overline r_k\sum_i r_i\xi_{ij}.
\]
Other places and all remaining combinations of variables are fixed.
The negative-column correction vanishes at the chosen \(\xi\).
Consequently invariance of \(F\) says on the unit circle that
\[
          F(\xi)=\eta^N F\bigl(\xi+(\eta-1)\xi'\bigr),
\]
where \(\xi'\) is independent of \(\eta\), supported in the
positive columns at \(\tau\).  The right side is a polynomial in
\(\eta\) with zero constant coefficient, since \(N>0\).
Its circle average is zero.  Therefore \(F(\xi)=0\).
Since \(\xi\) was arbitrary, \(F=0\).

Each fixed homogeneous degree in the polynomial Fock model is a
finite-dimensional \(C\)-stable space.  Averaging over the probability
Haar measure of \(C\) projects it onto its fixed vectors, which we
have just shown to be zero.  Polynomial Gaussian vectors span a
dense subspace in the Schwartz topology: the Hermite expansion of
a Schwartz function converges with every Schwartz seminorm.
The Weil action is continuous on this topology and uniformly
continuous as a family of operators over the compact group \(C\).
It follows that compact averaging annihilates every Schwartz vector.
In particular every continuous \(C\)-invariant linear functional
on the real Schwartz space is zero.  This last conclusion concerns
the Schwartz topology, and does not assert that the theta distribution
is bounded on an \(L^2\) completion.

To apply this to the unfolded integral, let \(S_x\) be the adelic
stabilizer of the original frame, let \(\Gamma_x\) be its rational
stabilizer, and undo the isometry above, replacing \(C\) by its
compact conjugate inside \(S_x\).  Disintegrate
\(\Gamma_x\backslash U(A)(\mathbb A)\) through \(S_x\):
fix \(h\) in the outer quotient
\(S_x\backslash U(A)(\mathbb A)\) and integrate \(k\) over
\(\Gamma_x\backslash S_x\).  The average to insert is the
one with argument \(kch\), \(c\in C\), rather than a right
translate of \(h\) in the larger quotient.  The slice formula is
\[
 \operatorname{slice}_x\omega(g,kch)f
   =\omega_{\rm smaller}(1,kc)
          \bigl(\operatorname{slice}_x\omega(g,h)f\bigr).
\]
The compact \(c\)-average of the real Schwartz vector on the
right is zero by the preceding argument.  Theta evaluation is
continuous on the real Schwartz space by lattice counting, so its
average is zero as well.  Finite adelic Schwartz data are finite
sums of tensors after their compact support and open stabilizer
have been fixed; hence this applies to every finite part.
Right translation by \(C\) preserves Haar measure on \(S_x\):
its modular character is trivial on a compact group.  Thus insertion
of the average does not change the inner stabilizer integral.
Absolute integrability justifies this disintegration and Fubini.
The Fourier coefficient is consequently zero.
\proofcode{}{\rangeref{New/Determinant/Exchange/NegativeIndices}{L50-L142}{NegativeIndices},
\rangeref{New/Determinant/Exchange/NegativeIndices}{L146-L329}{NegativeIndices},
\rangeref{New/Determinant/Exchange/NegativeIndices}{L369-L512}{NegativeIndices}}
\end{proof}

\Slink{New/Determinant/Exchange/NegativeIndices}{L50-L142}{The frame and the stabilizing circle};
\Slink{New/Determinant/Exchange/NegativeIndices}{L146-L329}{The positive rotation weight and absence of invariant functionals};
\Slink{New/Determinant/Exchange/NegativeIndices}{L369-L512}{Compact averaging in the unfolded coefficient}.

To state the required zero-period hypothesis without a hidden
restriction on the real datum, put
\(\alpha=\nu^{-1}\upsilon^j\).  Let \(d_Y\) be the equal-rank
finite determinant datum \( \chi^{-1}\circ\det\), with the fixed
vacuum elsewhere.  For a Schwartz datum \(f\) on
\(\operatorname{Hom}(Y,B)(\mathbb A)\), a matrix
\(a\in\operatorname{Hom}(Y,B)(\mathbb A)\), an auxiliary splitting
character \(\beta_0\), and \(g\in U(Y)(\mathbb A)\),
\(y\in U(B)(\mathbb A)\), denote by
\[
 \mathcal H_{\alpha,\alpha\beta_0}
   \bigl(f\boxtimes d_Y;(a,0);(g,y\oplus u);w\bigr)
\]
the theta distribution of the pair \((Y,B\oplus Y)\), with those
finite data, Heisenberg argument \((a,0)\), group argument
\((g,y\oplus u)\), and real Schwartz vector \(w\).
Equivalently one may fix the finite part of \(f\) and absorb its
real factor into \(w\).  This is the ordinary theta functional in
the mixed-model expansion, with no period integral in its definition.

\begin{checkpointcorollary}[Zero periods force all top data to vanish]
\label{cor:theta-top-zero-period}
Assume the signs of Lemma~\ref{lem:theta-negative-index-vanishing}.
Let \(P\) be any real Schwartz vector for \((X,A)\).
Suppose that for every \(h\in U(A)_\infty\) there is a
\(p_h\in U(B)_\infty\times U(Y)_\infty\) such that
\begin{equation}
 \int_{[U(Y)]}
 \mathcal H_{\alpha,\alpha\beta_0}
 \left(f\boxtimes d_Y;(a,0);(g,y\oplus u);
       \omega_{\infty,j-\mu}(1,p_hh)
          P[(p_hh)^{-1}x_0B_0]\right)\,du=0
 \label{theta-top39-zero-period}
\end{equation}
for every invertible adelic \(B_0\), every auxiliary character
\(\beta_0\), every \(f,a,g,y\) just specified.  Then
\[
                 \mathcal T_+(P,R_z)=0
       \qquad\text{for every integral }z.
\]
In particular, if \eqref{theta-top39-zero-period} holds for every
real Schwartz vector \(P\), all such large theta integrals vanish.
\end{checkpointcorollary}

\begin{proof}
At a self-dual Fourier test use the same rational frame \(x_0\)
and the same finite slice calculation as in the proof of
Theorem~\ref{thm:theta-top-standard-exchange}.  Outside
\((U(B)_f\times U(Y)_f)K_f\) the integrand is zero.  Inside it,
its integral over the stabilizer quotient \([U(Y)]\), after the
permitted translate \(p_h\), is a fixed scalar times the left
side of \eqref{theta-top39-zero-period}.  It is therefore zero.
The full-rank integrability lemma justifies disintegration through
\(U(B)\times U(Y)\) and Fubini, so the entire self-dual coefficient
is zero.  No integrable auxiliary weight on this quotient is
needed: the original unfolded integrand is absolutely integrable
and its inner integral itself is zero.

At the other invertible indices the coefficient vanishes by
Lemma~\ref{lem:theta-negative-index-vanishing}.  The same-section
factorization of the large theta map gives the equivariant map
\(\mathcal D\) on column data, with the small map identically zero.
Lemma~\ref{lem:theta-selfdual-recognition} now proves
\(\mathcal D(C_z)=\mathcal T_+(P,R_z)=0\) for all standard data.
All quantifiers in \eqref{theta-top39-zero-period} precede this
argument, so the conclusion applies independently to every \(P\)
for which the zero periods have been established.
\proofcode{}{\rangeref{New/Determinant/Exchange/LargeTriple}{L762-L792}{LargeTriple},
\rangeref{New/Determinant/Exchange/LargeTriple}{L1077-L1147}{LargeTriple}}
\end{proof}

\Slink{New/Determinant/Exchange/LargeTriple}{L762-L792}{The full period identity};
\Slink{New/Determinant/Exchange/LargeTriple}{L1077-L1147}{The negative-sign alternative for arbitrary real data}.

\paragraph{Application to equal-rank periods.}
The period identity just proved assumes that the equal-rank integral
is a constant \(I_0\) and includes the case \(I_0=0\).
The equal-rank argument below proves its constancy and constructs a
real Schwartz vector for which \(I_0\ne0\). To prove nonvanishing
one needs Corollary~\ref{cor:theta-top-zero-period} for an arbitrary
real Schwartz vector. Its sign hypotheses hold
for \(B=J^-\) and \(Y=H\oplus J\) with \(J\) positive definite:
if \(\dim J=2k\), then \(j=k+1\), \(q(Y)=1\), and the positive
rotation weight is \(k+\mu_\tau\).
The plane constants and the construction of the image on the cone
then permit descent to the ranks of the exchange identity by
Corollary~\ref{cor:theta-standard-exchange-descent}.

\subsection{Nonvanishing of equal-rank periods and the exchange identity}

\begin{checkpointlemma}[Vanishing of every equal-rank period]
\label{exchange38-period-null}
Suppose \(I_Y(z)=0\) for every real Schwartz vector \(z\).
Let \(B\) be any Hermitian space.  In the theta kernel for
\((Y,B\perp Y)\), use the determinant datum
\(p_{\varnothing}\) in the \(Y\)-factor and any fixed finite
datum in the \(B\)-factor.  The integral over the second
\([U(Y)]\) is zero for every real Schwartz vector, every fixed
point of the other groups, and every Heisenberg translation
whose \(Y\)-component is zero.  The assertion also holds after
taking a real slice and applying a real Weil operator.
\end{checkpointlemma}

\begin{proof}
Fix the other variables and let \(T\) be the theta distribution
on the real Schwartz space for \((Y,B)\), including its finite
datum, splitting characters and Heisenberg translation.
It is a continuous linear functional on that Schwartz space.
On product real vectors the orthogonal-sum formula for the
Weil representation and the theta sum gives the product of
this value and the equal-rank theta kernel for \((Y,Y)\).
The extra splitting character, if present, enters only the
first factor and is already included in \(T\).

This factorization extends to every Schwartz vector \(w\).
Here is an explicit way to take the partial distribution.
In Schr\"odinger coordinates choose Hermite bases
\((h_p)\), \((h_q')\) on the two real vector spaces and write
\[
 w=\sum_{p,q}a_{pq}h_p\otimes h_q'.
\]
The coefficients decrease faster than every power of
\((1+|p|+|q|)\); each Schwartz seminorm of a Hermite function
grows at most polynomially in its index.  Continuity of \(T\)
therefore gives polynomial growth of \(T(h_p)\), and
\[
 z_w=\sum_{p,q}a_{pq}T(h_p)h_q'
\]
converges in every Schwartz seminorm.  The corresponding
statement in the Fock realization follows by the real model
isomorphism.  At every point \(\ell\in U(Y)(\mathbb A)\) the
product formula, extended by continuity, identifies the
original kernel with the equal-rank kernel of \(z_w\).
Its \(\ell\)-integral is consequently \(I_Y(z_w)=0\).
This proves the identity before integrating: no exchange with
an unbounded sum of period integrals is being assumed.
Real slices, partial Fourier transforms and real Weil operators
preserve the Schwartz space, so the same argument applies to
the slices occurring in the top Fourier calculation.
\proofcode{}{\rangeref{New/Determinant/Exchange/TheoremForPartners}{L410-L484}{TheoremForPartners}}
\end{proof}

\paragraph{The arbitrary-period implication used for nonvanishing.}
The constructed-vector statement
Theorem~\ref{thm:theta-top-standard-exchange} at \(I_0=0\)
does not by itself imply universal vanishing.  The following
application uses Corollary~\ref{cor:theta-top-zero-period}: if \(J\)
is positive definite of rank \(2k\), \(Y_0=H\perp J\), and
every \(U(Y_0)\)-period of a real Schwartz vector \(P\) for
\[
       (X,A)=(H^{2k}\perp Y_0,\ J^{-}\perp Y_0)
\]
is zero, then the large theta integral of \(P\) vanishes on
every standard finite datum.  Its proof includes the
wrong-sign invertible Fourier indices for an arbitrary \(P\),
using Lemma~\ref{lem:theta-negative-index-vanishing}, with
\(q(Y_0)=1\), \(\dim Y_0=2k+2\), and positive character weights.
The period-nullness lemma supplies the complete hypothesis
\eqref{theta-top39-zero-period}, with \(p_h=1\): every sliced
and translated real vector occurring there is Schwartz.
This verifies the universal quantifier required below.

\begin{checkpointlemma}[Fixed-character equal-rank nonvanishing]
\label{exchange38-equalrank-nonzero}
Let \(W\) have even rank \(N=2k+2q\), with \(q\) negative signs
and \(k\ge1\).  Suppose \(k\le\mu_\tau\) at every infinite
place.  Then there is a real Schwartz vector \(z\) on
\((H\perp W,H\perp W)\) such that
\[
                         I_{H\perp W}(z)\ne0.
\]
\end{checkpointlemma}

\begin{proof}
First let \(J\) be the standard positive definite space of
rank \(2k\) and \(Y_0=H\perp J\).  Suppose, to the contrary,
that \(I_{Y_0}\) vanishes on every real Schwartz vector.
Lemma~\ref{exchange38-period-null} makes every \(U(Y_0)\)-period
in the top pair \((X,A)\) zero, for every real vector \(P\).
Corollary~\ref{cor:theta-top-zero-period} therefore makes
\(I_{X,A}\) identically zero for every real Schwartz vector
and every standard finite datum.

Both \(X\) and \(A\) have \(2k+1\) hyperbolic planes to remove;
their ranks are \(6k+2\) and \(4k+2\), respectively.  After
removing those planes they become \((J,0)\).
At the top the parameter
\(e=\dim A-\dim X/2\) is \(k+1\); at the bottom it is \(-k\).
Lemma~\ref{lem:theta-vanishing-descent} therefore applies at
every step, because \(k\le\mu_\tau\).  In particular it gives
universal vanishing for \((J,0)\).  But its vacuum at \(g=1\),
with the standard datum \(s=I_{2k}\), has value
\(\operatorname{vol}[U(0)]>0\): the only theta summand and the
finite determinant datum both equal one.  This contradiction
proves \(I_{Y_0}(z_0)\ne0\) for some \(z_0\).

We can add a hyperbolic plane while keeping this value nonzero.
If \(Y\) has rank \(2h\) and \(I_Y(z)\ne0\), use
Lemma~\ref{lem:theta-cone-image} at exponent \(h+1\) to choose
\(z^+\) on \(Y^+=Y\perp H\) with
\[
 I_Y(\mathcal C_{h+1}^+z^+)=B(h+1)I_Y(z)\ne0.
\]
By equal-rank constancy, the value of the upper integral
equals its constant term.  The plane formula consequently gives
\[
 I_{Y^+}(z^+)=
  \epsilon_+ A^{h+1}Q_S^{h+1/2}L^S(h+1,\nu)
                   B(h+1)I_Y(z)\ne0 .
\]
All scalar factors are nonzero.  Notice that in this application
the lower plane parameter is \(e=h\), because the ranks are
equal; it is not \(e=0\).

Adding \(q\) planes to \(Y_0\) gives \(J\perp H^{q+1}\), with the
same signatures as \(H\perp W\). At each finite place the two spaces
have self-dual lattices by the hypotheses of
Section~\ref{theta-top39-section}. The local quadratic algebra is
unramified or split, so these lattices admit orthonormal bases of the
same size, as in the proof of Lemma~\ref{lem:theta-selfdual-recognition}.
Thus the spaces are isometric at every place. The Hasse principle for
Hermitian forms gives a rational isometry between them.  Under such an isometry the
rational theta lattice is unchanged; comparing the chosen
adelic frames translates the group variable, transforms the
real Schwartz vector by a real Weil operator, and multiplies
the kernel by nonzero unitary splitting factors.
The theta integral is constant in its group variable by
Lemma~\ref{exchange38-equalrank-constant}, so its nonzero value
is preserved.  This gives the asserted vector on the actual
space \(H\perp W\).
\proofcode{}{\rangeref{New/Determinant/Exchange/TheoremForPartners}{L504-L578}{TheoremForPartners},
\rangeref{New/Determinant/Exchange/TheoremForPartners}{L736-L846}{TheoremForPartners}}
\end{proof}

\begin{checkpointtheorem}[Complementary ranks for a fixed character]
\label{exchange38-identity}
Let \(V,V',W\) have ranks \(a,b,N=a+b\), with
\[
 a=b+2e,\quad e\ge0,\qquad
 q_W=q_V+q_{V'},\qquad 2q_W+2\le N.
\]
Suppose \(N/2-q_W\le\mu_\tau\) for every infinite place.
For each prescribed real Schwartz vector \(v\) for \((V',W)\),
there exist a real
Schwartz vector \(w\) for \((W,V)\) and \(c\ne0\) such that
every matched finite pair \((\Phi,\Psi)\) satisfies
\begin{equation}
 \int_{[U(V)]}
    \theta_{\gamma,\alpha}^{W,V}(w\otimes\Phi)(g,h)\,dh
   =c\int_{[U(V')]}
    \theta_{\alpha',\gamma}^{V',W}(v\otimes\Psi)(h,g)\,dh ,
 \qquad
 \gamma=\nu^{-1}\upsilon_{U(1)}^{N/2},\quad
 \alpha\alpha'=\gamma .
 \label{exchange38-final}
\end{equation}
The real vector and scalar may depend on the fixed \(\nu\).
They work for all matched pairs, all indicated splitting
characters, and all \(g\); the integrals converge absolutely.
\end{checkpointtheorem}

\begin{proof}
Put \(B=(V')^{-}\), the Hermitian space with the opposite form,
and let \(y\) be the adjoint real datum associated with \(v\).
This is a real linear change of oscillator coordinates and
preserves the Schwartz space.  Set \(Y=H\perp W\).
The preceding lemma provides \(z\) with \(I_Y(z)\ne0\).
Choose a Schwartz vector \(y^+\) for \((Y,B)\) with zero slice
\(y\) along the added plane.  Such a choice is elementary in
the mixed model: tensor \(y\) with a Schwartz function whose
required value, or partial Fourier integral, equals one.

Apply Theorem~\ref{thm:theta-top-standard-exchange} to
\[
       X=H^b\perp Y,\qquad A=B\perp Y .
\]
It gives real vectors \(P,Q\), with the prescribed opposite
zero slice of \(Q\) equal to \(y^+\), and an exchange on all
standard finite data with scalar \(c_{\rm top}\ne0\).
The nonvanishing follows directly from
\(|c_{\rm top}|=K|I_Y(z)|\), \(K>0\); no normalization formula
for a product of \(L\)-values is needed here.

Remove \(b+1\) hyperbolic planes on the source and the large
target, using
Corollary~\ref{cor:theta-standard-exchange-descent}.
The source becomes \(W\), and the large target has rank
\[
       (b+N+2)-2(b+1)=a
\]
and negative count
\[
       (b-q_{V'}+q_W+1)-(b+1)=q_V .
\]
The fixed finite local forms also agree with those of \(V\).
Thus the adapted splittings, followed by the same rational
isometry and adelic-frame change as above, identify the result
with the pair \((W,V)\).
The small real vector becomes \(y\), since successive zero
slices compose to the zero slice along the direct sum of the
removed planes.
The plane parameter decreases from \(N/2+1\) to \(e\ge0\).
Each descent divides by a nonzero factor and multiplies by the
nonzero small vacuum factor, so the resulting standard-data
identity has a scalar \(c_{\rm std}\ne0\).

This identity extends from standard data to every matched pair.
Form the difference map of Lemma~\ref{exchange38-equivariance}.
Its kernel is stable under \(\mathrm{GL}_N(F_S)\) and contains,
for example, \(p_s\) with
\(s=(I_b,0)\) and \(x=(I_b,0)^t\).  Apply
Lemma~\ref{exchange38-generator} with \(r=1\).
The kernel contains every matched \(\Psi\), and section
factorization identifies the corresponding large value with
the original \(\Phi\).  We have proved
\[
       \thetaLarge(W,V;w,\Phi)
            =c_{\rm std}\thetaSmall(W,B;y,\Psi)
\]
for every matched pair.

We spell out the final adjoint and character changes.
In the finite model the adjoint coordinate map is
\(X\mapsto\varepsilon\overline X^{\,t}\), where the fixed
finite adelic unit \(\varepsilon\in\widehat{\mathcal O}_E^\times\) satisfies
\(\varepsilon\overline\varepsilon=-1\).
The accompanying change of the framed opposite space ensures
that the rational adjoint is
\(X\mapsto J_{V'}^{-1}X^*J_W\).
It carries rational theta coordinates bijectively.
The real coordinate map is the signed adjoint and is unitary.
Change of variables in the Schr\"odinger theta distribution
(or Poisson summation when the polarization is changed)
therefore intertwines the theta functionals with a nonzero
unitary scalar.  Its compatibility with the Weil action is
obtained by the identity
\((hXg^{-1})^*=(g^{-1})^*X^*h^*\).
The characters of a flipped kernel with original characters
\((a',b')\) are
\[
       ((b')^{-1}\upsilon_{U(1)}^N,\,
                      (a')^{-1}\upsilon_{U(1)}^b).
\]

By unit covariance, \(\Psi(\varepsilon X)=
\chi(\varepsilon)^{-b}\Psi(X)\).
Thus the adjoint moves its datum from \(S\) to \(\overline S\),
exactly as required in \(\thetaSmall\), with another unitary
scalar independent of the matched pair.  Identifying
\(U((V')^-)\) with \(U(V')\), the quotient measures agree.
Consequently there is one \(d\), \(|d|=1\), such that
\[
 \gamma(\det g)\thetaSmall(W,(V')^-;y,\Psi)(g)
    =d\int_{[U(V')]}
          \theta_{\gamma,\gamma}^{V',W}
                         (v\otimes\Psi)(h,g)\,dh .
\]
Also, directly from the determinant character in the kernel,
\[
 \int_{[U(V)]}\theta_{\gamma,1}^{W,V}
                     (w\otimes\Phi)(g,h)\,dh
       =\gamma(\det g)\thetaLarge(W,V;w,\Phi)(g).
\]
These two formulas prove \eqref{exchange38-final} for
\(\alpha=1,\alpha'=\gamma\), with
\(c=c_{\rm std}d\ne0\).
If \(\alpha\alpha'=\gamma\), both sides acquire the same
factor \(\alpha(\det g)^{-1}\), so the same \(w,c\) work.
\proofcode{}{\rangeref{Lib/Weil/DualPair/Flip}{L195-L290}{Flip},
\rangeref{New/Determinant/Exchange/TheoremForPartners}{L85-L232}{TheoremForPartners},
\rangeref{New/Determinant/Exchange/TheoremForPartners}{L1048-L1105}{TheoremForPartners}}
\end{proof}

\paragraph{Reduction modulo the twist modulus and the exchange identity.}
Let \(R_\xi=\mathcal O_E/\mathfrak m(\xi)\), and let
\(\pi:O_S\to R_\xi\) be reduction.  It is onto and detects units.
In particular \(\mathrm{GL}_N(O_S)\to\mathrm{GL}_N(R_\xi)\)
is onto: lift the entries and use the invertibility of the
reduced determinant in each local factor.  Primitive frames
over \(R_\xi\) lift to primitive frames over \(O_S\).
Extend the pullbacks of \(\Phi,\Psi\) by zero off the integral
matrices.  Unit detection and the equality of the tame unit
characters show directly that these are matched semilocal
functions.  Their finite adelic data are exactly the original
data modulo \(\mathfrak m(\xi)\), pointwise, so no volume factor
is inserted in this passage.  This remains true if the modulus
has higher prime powers; no assumption that \(R_\xi\) is a
product of fields is used.
\Slink{New/Determinant/Exchange/TheoremForPartners}{L861-L970}{Reduction and equality of the two finite data}.

For the square of \eqref{theta-square-exchange-input}, take
\[
 V=S_{i,n+2},\qquad V'=S_{i+1,n},\qquad
 W=S_{i,n+1}\perp S_{i+1,n+1}.
\]
The ranks give \(a=b+2t\) and
\(N=2(r+(n+1)t)\).  The alternating base signs give
\(q_W=q_V+q_{V'}\le2r\), and \(t=5r\) ensures
\(2q_W+2\le N\).  The allowed character has
\(\mu_\tau=(n+1)\,\mathrm{gap}\ge N/2\), hence certainly
\(N/2-q_W\le\mu_\tau\).  Its tame conductor is the required
nonempty split modulus at every allowed \(m\)-fold twist.
Thus all rank, signature, finite-datum and weight hypotheses
of Theorem~\ref{exchange38-identity} hold.
This proves \eqref{theta-square-exchange-input}
for every allowed twist.  The already proved finite square
calculation, first returns and positive terminal normalization
then apply without any uniform-in-character choice of \(w\).

\subsection{The square law on the grid}
The finite algebra connecting the exchange to the square law is explicit.
Start with the adjoint datum \(\Psi_{i,0}\) and put
\[
 \Psi_{i,n+1}
   \begin{pmatrix}\eta&s\\0&I_t\end{pmatrix}
       =\frac{\Psi_{i,n}(-\eta)}
               {|\mathrm{Mat}_{r_{n+1}\times t}(R_\xi)|},
 \qquad
 \Psi_{i,n+1}=0\quad\hbox{on other blocks}.
\]
Let \(D_{i,n}\) be the transposed lift with this datum and a
prescribed partner joint harmonic.
Seesaw expresses both square compositions as pairings of a theta
integral on \(W\) with the exterior forms.
Insert \eqref{theta-square-exchange-input} and project \(w\) onto
the prescribed highest-type line with scalar \(\kappa_{i,n}\).
The resulting finite functions obey the matched-data identity
with coefficient \(\eta_{i,n}=\kappa_{i,n}/c\).

Summing over bases of the complementary column and row subspaces
gives group orders \(N_n\) and \(N_{n+2}\) on the two sides.
Averaging the determinant-one shear
\(\left(\begin{smallmatrix}I&s\\0&I\end{smallmatrix}\right)\)
over \(s\) gives the denominator in \(\Psi_{i,n+1}\).
Multiplying by \(\Psi_{i,n}(-\eta)\) and summing over \(\eta\)
therefore gives
\[
 N_nL_{i+1,n}D_{i,n}
   =\eta_{i,n}N_{n+2}D_{i,n+1}L_{i,n+1}.
\]
In terms of \(A_{i,n}=N_nL_{i,n}\), this is
\begin{equation}
 A_{i+1,n}D_{i,n}
   =\left(\eta_{i,n}\frac{N_{n+2}}{N_{n+1}}\right)
                          D_{i,n+1}A_{i,n+1}.
 \label{theta-actual-square-reduction}
\end{equation}
The coefficient may vanish: the abstract triangle lemma does not
divide by it.
\Slink{New/Determinant/Chain/SquareLaw}{L78-L81}{Recursive datum};
\Slink{New/Determinant/Chain/SquareLaw}{L185-L226}{Finite shear calculation};
\Slink{New/Determinant/Exchange/OneSquare}{L740-L869}{Seesaw and exchange};
\Slink{New/Determinant/Chain/ChainNorms}{L204-L249}{Weighted square}.

With \eqref{theta-square-exchange-input} proved above, the abstract triangle lemma,
the first returns above, and
\eqref{theta-terminal-normalization} imply injectivity of
\(\mathrm{lowerChainAtLevel}(\xi)\) for every allowed \(\xi\).
Its restriction \(\Theta_\xi\) to the good target is injective, so
\begin{equation}
 Z(\xi)=\det(\Theta_\xi^*\Theta_\xi)>0 .
 \label{arith-all-twist-nonzero}
\end{equation}

\clearpage

\part{Congruences and integral Galois representations}\label{part:galois}
A congruence between Hecke eigensystems can enlarge the
denominator of an integral spectral projector. We bound this denominator
by passing to Galois extensions with prescribed local conditions. At
the coefficient prime the bound involves the length of a quotient of
lattices, so the rational dimension of the corresponding Selmer group
alone would lose the term needed in \eqref{eq:index}.
\medskip

\section{Congruences, auxiliary primes and common twists}\label{full:selmer}

\label{selmer38-section}

At each coefficient prime the Gram determinant requires a single twisting
character whose first \(m\) powers satisfy the Selmer and special-value
bounds simultaneously. Theorem~\ref{selmer4-interface-proved}
constructs auxiliary primes and polynomials whose valuations bound these
quantities. We first show how to specialize all the polynomials at one
tuple of roots of unity, with arbitrarily small error for every power.

Fix a rational prime \(\ell\). On \(K=\overline{\mathbb Q}_\ell\)
write \(v\) for the valuation normalized by \(v(\ell)=1\), with
\(v(0)=+\infty\). Its valuation ring is \(\mathcal O=\{x\in K:v(x)\ge0\}\).
The polynomials below have coefficients in \(\mathcal O\).
For a nonzero polynomial \(g(T)=\sum_i a_iT^i\) and rational
\(\rho\ge0\), set
\[
 w_\rho(g)=\min_i\{v(a_i)+i\rho\}.
\]

\paragraph{Gauss valuations and roots.}
For \(g,h\in\mathcal O[T]\setminus\{0\}\), let \(R(g)\) be the multiset
of roots of \(g\) in \(\mathcal O\), counted with multiplicity. Then
\begin{align}
 w_\rho(gh)&=w_\rho(g)+w_\rho(h),&
 w_\rho(g)&\le v(g(y))\quad\hbox{if }v(y)\ge\rho,
 \label{selmer38-gauss}\\
 w_\rho(g)&=w_0(g)+\sum_{\alpha\in R(g)}
                         \min\{v(\alpha),\rho\},&
 v(g(y))&=w_0(g)+\sum_{\alpha\in R(g)}v(y-\alpha)
                         \quad(y\in\mathcal O),
 \label{selmer38-root-formulas}
\end{align}
Here \(w_0(g)\ge0\) by integrality of the coefficients.
For multiplicativity, choose \(\pi\in K\) with \(v(\pi)=\rho\),
replace \(T\) by \(\pi T\), and divide each polynomial by a coefficient
of smallest valuation.  The two resulting reductions modulo the
maximal ideal are nonzero polynomials over a field; their product is
nonzero.  This proves the first identity.  The evaluation inequality
is the ultrametric inequality applied to the monomials.
Factoring over \(K\) gives
\[
 w_\rho(g)=v(a_{\deg g})+
                  \sum_{\alpha:\,g(\alpha)=0}\min\{v(\alpha),\rho\}.
\]
The terms with \(v(\alpha)<0\) are independent of \(\rho\).
For integral \(y\) they also satisfy \(v(y-\alpha)=v(\alpha)\).
Removing these terms proves \eqref{selmer38-root-formulas}.
The root \(0\), if present, contributes \(\rho\) in the first formula.

For \(h\ge1\), put
\[
 \rho_h=\frac1{\varphi(\ell^h)}.
\]
If \(\zeta\) has exact order \(\ell^h\), then
\begin{equation}
 v(\zeta-1)=\rho_h.
 \label{selmer38-root-radius}
\end{equation}
Indeed \(\Phi_{\ell^h}(1)=\ell\), and the primitive roots are conjugate
over \(\mathbb Q_\ell\), so the valuations of their differences from
\(1\) are equal and add to \(1\).
The positive numbers \(\rho_h\) are distinct and tend to zero.
Consequently, for every \(\rho>0\), \(B\ge0\) and \(\delta>0\), there is
an \(H\ge1\) such that
\begin{equation}
 B<\delta\sum_{\substack{1\le h\le H\\\rho_h\le\rho}}\frac1{h+1}.
 \label{selmer38-harmonic}
\end{equation}
This follows from divergence of the harmonic series: the condition
\(\rho_h\le\rho\) omits only finitely many positive integers.

\paragraph{A uniform one-variable specialization.}
Suppose \(0<\delta<1\), and choose \(H\) satisfying
\eqref{selmer38-harmonic}.  For every \(g\in\mathcal O[T]\) with
\(w_\rho(g)\le B\), there are \(1\le h\le H\), \(\rho_h\le\rho\),
and a primitive \(\ell^h\)-th root \(\zeta\) such that
\begin{equation}
 v(g(\zeta-1))\le w_{\rho_h}(g)+\delta.
 \label{selmer38-one-variable}
\end{equation}
In particular \(H\) is chosen before \(g\), with no restriction on
its degree.

Let \(R_h\) be the multiset of roots of \(g\) of
valuation exactly \(\rho_h\), and put \(n_h=|R_h|\).
Each root belongs to at most one such multiset, and
\eqref{selmer38-root-formulas} gives
\[
 \sum_{\substack{1\le h\le H\\\rho_h\le\rho}} n_h\rho_h
 \le w_\rho(g)\le B.
\]
Thus \eqref{selmer38-harmonic} supplies an \(h\) in this sum with
\begin{equation}
 n_h\rho_h(h+1)\le\delta.
 \label{selmer38-few-roots}
\end{equation}

For any \(\alpha\) with \(v(\alpha)>0\), consider the monic integral
polynomial
\[
 F_\alpha(T)=(T+1+\alpha)^{\ell^h}-1.
\]
Its coefficient of \(T\) has valuation \(h\), since \(1+\alpha\)
is a unit.  Its roots include \(\zeta-1-\alpha\) for every primitive
\(\ell^h\)-th root \(\zeta\).  All its roots are integral.  Therefore
\eqref{selmer38-root-formulas}, with radius \(1\), gives
\begin{equation}
 \sum_{\zeta\ {\rm primitive\ of\ order}\ \ell^h}
       \min\{v(\zeta-1-\alpha),1\}
 \le w_1(F_\alpha)\le h+1 .
 \label{selmer38-root-average}
\end{equation}
Sum over \(\alpha\in R_h\) and average over the
\(\varphi(\ell^h)=1/\rho_h\) primitive roots.  For some \(\zeta\),
\[
 \sum_{\alpha\in R_h}\min\{v(\zeta-1-\alpha),1\}
       \le n_h\rho_h(h+1)\le\delta.
\]
Because \(\delta<1\), none of these summands can equal \(1\).
The minima can therefore be removed.  For the other integral roots
\(\alpha\) of \(g\), the unequal-valuation rule gives
\[
 v(\zeta-1-\alpha)=\min\{\rho_h,v(\alpha)\}.
\]
The two identities in \eqref{selmer38-root-formulas} now yield
\[
 v(g(\zeta-1))
 =w_{\rho_h}(g)+
            \sum_{\alpha\in R_h}
                   \bigl(v(\zeta-1-\alpha)-\rho_h\bigr)
 \le w_{\rho_h}(g)+\delta,
\]
as required.  This also covers \(R_h=\varnothing\).

\paragraph{Several polynomials and several variables.}
Fix an integer \(s_0\ge0\), a rational \(\rho>0\), and numbers
\(B\ge0\), \(\varepsilon>0\).
There is an \(H=H(\ell,s_0,\rho,B,\varepsilon)\) with the following
property.  Let \(P_i\), \(i\in I\), be any finite family of integral
polynomials in \(d\le s_0\) variables.  Suppose that points
\(x_i\in\mathcal O^d\) satisfy
\[
 v(x_{i,u})\ge\rho,\qquad
 \sum_{i\in I}v(P_i(x_i))\le B.
\]
Then there are roots of unity \(\zeta_1,\ldots,\zeta_d\) such that
\begin{align}
 \zeta_u^{\ell^H}&=1,&v(\zeta_u-1)&\le\rho, \notag\\
 v(P_i(\zeta_1-1,\ldots,\zeta_d-1))
       &\le v(P_i(x_i))+\varepsilon
                    &&(i\in I).
 \label{selmer38-multiple}
\end{align}
Neither \(H\) nor its choice uses the degrees or coefficients of
the polynomials, their individual points, or \(|I|\) beyond the
displayed bound on the sum of valuations.

To prove this, take
\[
 \delta=\frac{\min\{\varepsilon,1\}}{s_0+2}
\]
and choose \(H\) in \eqref{selmer38-harmonic} with \(B+1\) in place
of \(B\).  Move the coordinates one at a time.  At a given step,
write \(y_i\) for the current points, and replace the next coordinate
by a common variable \(T\), obtaining \(g_i(T)\in\mathcal O[T]\).
The coordinate being replaced is still an original coordinate,
so its valuation is at least \(\rho\).  Hence
\[
 w_\rho\Bigl(\prod_i g_i\Bigr)
   =\sum_i w_\rho(g_i)
   \le\sum_i v(P_i(y_i))\le B+1.
\]
Apply \eqref{selmer38-one-variable} to \(\prod_i g_i\).
It gives one root \(\zeta\) with \(v(\zeta-1)=\rho_h\le\rho\) and
\[
 \sum_i\bigl(v(g_i(\zeta-1))-w_{\rho_h}(g_i)\bigr)\le\delta.
\]
Every difference in this sum is nonnegative by
\eqref{selmer38-gauss}.  Thus each difference is at most \(\delta\).
Also
\[
 w_{\rho_h}(g_i)\le w_\rho(g_i)\le v(P_i(y_i)).
\]
It follows both that each individual valuation increases by at
most \(\delta\), and that their total increases by at most
\(\delta\).  After \(d\) steps the total increase is at most
\(d\delta\le\min\{\varepsilon,1\}\); this proves the induction bound
\(B+1\) and \eqref{selmer38-multiple}.
When \(d=0\) the assertion is immediate.

\paragraph{The same tuple for every power \(1,\ldots,m\).}
Fix \(m\ge1\), a rational \(\rho>0\), finitely many finite bounds
\(\beta_i\ge0\), and \(\varepsilon>0\).
There is an \(H\), chosen before \(P_i\) and \(x_i\), such that
\[
 v(x_{i,u})\ge\rho,\qquad v(P_i(x_i))\le\beta_i
\]
imply the existence of \(\zeta_u^{\ell^H}=1\) satisfying
\begin{align}
 v(\zeta_u-1)&\le\rho/m, \notag\\
 v(P_i((\zeta_u^j-1)_u))
       &\le v(P_i(x_i))+\varepsilon
          \qquad(i\in I,\ 1\le j\le m).
 \label{selmer38-all-powers}
\end{align}
The number of variables is again at most \(s_0\).

For the proof, introduce the integral polynomials
\[
 P_{i,j}((X_u)_u)
       =P_i(((1+X_u)^j-1)_u).
\]
For each integral \(x\) with \(v(x)\ge\rho\), the monic polynomial
\((1+Y)^j-(1+x)\) has \(j\) integral roots with product \(\pm x\).
If \(x\ne0\), the sum of their valuations is \(v(x)\); one root
has valuation at least \(\rho/j\ge\rho/m\).
If \(x=0\), take the root \(0\).
Thus there is a point \(x'_{i,j}\) with all coordinates of valuation
at least \(\rho/m\) and
\[
 P_{i,j}(x'_{i,j})=P_i(x_i).
\]
Apply \eqref{selmer38-multiple} to the family indexed by
\((i,j)\), radius \(\rho/m\), and sum bound
\(m\sum_i\beta_i\).  This proves \eqref{selmer38-all-powers}.

If additionally \(0<\rho<1\), all these powers are nontrivial and
\begin{equation}
 v(\zeta_u^j-1)\le\rho\qquad(1\le j\le m).
 \label{selmer38-powered-radius}
\end{equation}
Indeed let \(\zeta_u\) have exact order \(\ell^h\), \(h\ge1\).
The initial radius bound says
\(m/\varphi(\ell^h)\le\rho<1\), so
\(j\le m<\varphi(\ell^h)\le\ell^h\).
Writing \(a=v_\ell(j)<h\), formula
\eqref{selmer38-root-radius} applied to \(\zeta_u^j\) gives
\[
 v(\zeta_u^j-1)
   =\frac{\ell^a}{\varphi(\ell^h)}
   \le\frac{m}{\varphi(\ell^h)}\le\rho.
\]

The corresponding Lean proofs are in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/RootsOfUnity.lean}
{\texttt{RootsOfUnity}},
in particular \texttt{exists\_\allowbreak rootsOfUnity\_\allowbreak ellVal\_\allowbreak eval\_\allowbreak le\_\allowbreak add},
and the all-powers specialization in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/GeneralTheorem.lean}
{\texttt{GeneralTheorem}},
\texttt{exists\_\allowbreak rootsOfUnity\_\allowbreak ellVal\_\allowbreak eval\_\allowbreak le}.
Only elementary polynomial algebra, the ultrametric inequality and
divergence of the harmonic series have been used.

\paragraph{From a finite torsion level to divisible coefficients.}
The strict threshold in the Selmer application has an elementary
explanation.  Let \(A\) be a discrete valuation ring with uniformizer
\(\pi\), fraction field \(F_A\), and let \(\mathcal M\) be any torsion
\(A\)-module.  If
\begin{equation}
 \operatorname{length}_A\mathcal M[\pi^e]<e,
 \label{selmer38-torsion-threshold}
\end{equation}
then \(\mathcal M=\mathcal M[\pi^e]\).
Indeed, otherwise some element has exact order \(\pi^a\) with
\(a>e\).  Multiplying it by \(\pi^{a-e}\) produces an element of
exact order \(\pi^e\) in \(\mathcal M[\pi^e]\), generating a
submodule of length \(e\), a contradiction.
In particular the length of the whole module then equals the
length of its \(\pi^e\)-torsion.

For the application, take a continuous integral representation
\(\rho:G_E\to\mathrm{GL}_n(A)\).
The module of continuous cocycles with values in
\((F_A/A)^n\), subject to the specified homogeneous linear
relations and unramified conditions, is torsion.
Each cocycle has finite image, since \(G_E\) is compact and the
target is discrete; a common denominator of its finitely many
coordinate values kills it.
For \(a\ne0\), the coefficient injection
\[
 A/aA\longrightarrow(F_A/A)[a],\qquad x\longmapsto x/a\bmod A,
\]
is an isomorphism.  Applied to cocycles, it identifies the module
with coefficients in \((A/aA)^n\) with the \(a\)-torsion of the
divisible-coefficient module.  The cocycle equation, the
homogeneous relations and vanishing on the designated inertia
groups are preserved and reflected by this injection.

We use normalized cocycles to represent cohomology classes.
If a distinguished element \(\gamma\) acts as a scalar
\(\lambda\) with \(\lambda-1\in A^\times\), each cohomology class
has exactly one representative \(z\) with \(z(\gamma)=0\):
subtract the coboundary of
\((\lambda-1)^{-1}z(\gamma)\).
Two such representatives differing by the coboundary of \(b\)
give \((\lambda-1)b=0\), hence \(b=0\).
The same argument applies to finite and divisible coefficients. Thus
the coefficient injection compares the normalized Selmer modules
without an additional \(H^0\) term.
The local Selmer conditions are the fixed homogeneous relations
on these representatives.

Write \(e_\ell=v_A(\ell)\), so the normalized length is
\(\operatorname{length}_A/e_\ell\) and \(v=v_A/e_\ell\).
Suppose a polynomial value \(P(x)\) bounds the finite-level kernel
by
\[
 \operatorname{length}_A
      \operatorname{Sel}(T\chi\bmod\ell^{M_{\rm tor}})
       \le v_A(P(x)).
\]
If \(v(P(x))<M_{\rm tor}\), the right side is less than
\(v_A(\ell^{M_{\rm tor}})=e_\ell M_{\rm tor}\).
Applying \eqref{selmer38-torsion-threshold} proves
\begin{equation}
 \operatorname{length}_{\rm norm}
       \operatorname{Sel}(T\chi\otimes F_A/A)
       \le v(P(x)).
 \label{selmer38-divisible-bound}
\end{equation}
The argument applies to every finite coefficient ring containing
the original data and the character values.  The value \(v(P(x))\)
and the threshold \(M_{\rm tor}\) do not change under enlarging that
ring. The bound therefore holds over every sufficiently large coefficient
ring. The corresponding Lean theorems are
\texttt{length\_\allowbreak selmerModule\_\allowbreak divisibleQuot\_\allowbreak le},
\texttt{divisibleLength\_\allowbreak pointChar\_\allowbreak le}, and
\texttt{twistedLengthLe\_\allowbreak pointChar} in \texttt{Selmer/Line}, once
the finite-level polynomial inequality is supplied.

\paragraph{Auxiliary primes and specialization polynomials.}
\label{selmer38-interface}
Let \(G_E=\operatorname{Gal}(\overline{\mathbb Q}/E)\), let \(c\)
be complex conjugation, and write \(g^{-c}=cg^{-1}c^{-1}\).
Fix a finite set \(S_0\) of places of the CM field \(E\) containing
the places above \(\ell\). Take finitely many Selmer data \(T_i\)
as in \S\ref{selmer4-descent-section} and Stickelberger systems
\(Y_k\) as in \S\ref{stick4-section}. Assume that all these data
have a common distinguished element \(g_0\in G_E\) in an inertia
group above a place in \(S_0\) of residue characteristic different
from \(\ell\).
Let \(A\) be the initial coefficient ring, \(\pi_A\) a uniformizer
and \(k_A=A/\pi_A A\). Let \(\beta(T_i)\) denote the integer length
bound of the Selmer datum and \(\beta(Y_k)\) the bound of the
Stickelberger system. Set
\[
 b_i=v(\pi_A)\,\beta(T_i),\qquad c_k=\beta(Y_k)<\infty .
\]
For \(T_i\), this bound includes its global and original-place
terms and its determinant terms at \(g_0\) and \(g_0^{-c}\).
For \(Y_k\), it includes the valuation of the untwisted system
value and its prescribed contribution at \(g_0\).
For the ring of integers \(\mathcal O'\) of a finite extension of
\(\mathbb Q_\ell\), module lengths are normalized by
\(\operatorname{length}(\mathcal O'/\ell)=1\).
Fix an integer \(M_{\rm tor}>b_i+1\) for every \(i\).
The initial coefficient ring \(A\) for the \(T_i\) is also required
to have residue field satisfying
\[
 |k_A|>
 \max_i\left\{
 2\operatorname{rank}(T_i)
       \operatorname{length}_A(A/\ell^{M_{\rm tor}}A)+1
 \right\}.
\]
It can be enlarged by a finite unramified extension to satisfy
this inequality: the residue-field cardinality grows without
bound, while \(\operatorname{length}_A(A/\ell^{M_{\rm tor}}A)\)
and the normalized bounds are unchanged under unramified extension.
Under the hypotheses of Theorem~\ref{selmer4-interface-proved},
the following primes and polynomials exist.

There is an integer \(s_0\ge1\) such that, for every positive rational
\(\rho\) with \(s_0\rho<1\), and every sufficiently large \(N\), there
are a set \(Q\) of auxiliary primes, characters
\(\lambda_u:G_E\to\mathbb Z/\ell^N\mathbb Z\), and integral
polynomials \(P_i,V_k\) in variables indexed by \(Q\), with these
properties:
\begin{enumerate}
 \item The primes in \(Q\) have rational prime norm,
 \(Q,\bar Q,S_0\) are pairwise disjoint, and
 \(2|Q|\le s_0\).
 Each \(\lambda_u\) is continuous, comes from the norm-one torus,
 is trivial on
 decomposition groups above \(\ell\), is unramified outside
 \(\{u,\bar u\}\), and maps inertia at \(u\) onto
 \(\mathbb Z/\ell^N\mathbb Z\).
 \item There are points \(x_i,y_k\), with every coordinate of
 valuation at least \(\rho\), such that
 \[
  v(P_i(x_i))\le b_i+s_0\rho,\qquad
  v(V_k(y_k))\le c_k+s_0\rho.
 \]
 \item For any tuple \(\zeta_u^{\ell^N}=1\), put
 \[
  \chi(g)=\prod_{u\in Q}\zeta_u^{\lambda_u(g)}.
 \]
 Then
 \[
  \chi(\Theta_{k,Q})=V_k((\zeta_u-1)_u).
 \]
 The finite-level Selmer kernel of \(T_i\chi\bmod\ell^{M_{\rm tor}}\),
 with the specified normalized cocycles and local relations,
 has normalized length at most \(v(P_i((\zeta_u-1)_u))\).
 This assertion holds over every sufficiently large finite
 coefficient ring containing the data and the character values.
\end{enumerate}
In the third assertion the Selmer conditions are unramifiedness outside
the original places and \(Q\cup\bar Q\), the crystalline relations
at the places above \(\ell\), and the relation at the distinguished
element acting by a scalar. The Lean declarations are
\texttt{TwistPolynomials} and
\texttt{exists\_\allowbreak twistPolynomials} in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/Line.lean}
{\texttt{Selmer/Line}}.

\paragraph{A common twisting character.}
Fix \(m\ge1\) and \(0<\epsilon<1\).
Choose a positive rational \(\rho\) with \(s_0\rho\le\epsilon/2\).
Apply \eqref{selmer38-all-powers}, with error \(\epsilon/2\), to
the combined finite list of bounds \(b_i+1,c_k+1\).
This chooses an \(H\) before any auxiliary-prime polynomials are
selected.  Only now choose \(N\ge H\) large enough for the construction,
and obtain \(Q,\lambda_u,P_i,V_k,x_i,y_k\).
The specialization produces roots \(\zeta_u^{\ell^H}=1\), which
also satisfy \(\zeta_u^{\ell^N}=1\), with
\begin{align*}
 v(P_i((\zeta_u^j-1)_u))&\le b_i+\epsilon<b_i+1,\\
 v(V_k((\zeta_u^j-1)_u))&\le c_k+\epsilon
                \qquad(1\le j\le m).
\end{align*}
Put
\[
 \psi(g)=\prod_{u\in Q}\zeta_u^{\lambda_u(g)}.
\]
This is one continuous character of \(\ell\)-power order.  Its
\(j\)-th power is obtained from the same \(\lambda_u\) by replacing
\(\zeta_u\) with \(\zeta_u^j\).
Clause 3 and \eqref{selmer38-divisible-bound}, using
\(b_i+\epsilon<b_i+1<M_{\rm tor}\), therefore bound every
divisible-coefficient Selmer length by \(b_i+\epsilon\)
and every system value by
\(c_k+\epsilon\), simultaneously for all \(i,k,j\).
The construction does not choose a new character when \(j\) changes.

We also check ramification, which is needed for an \(m\)-fold twist.
At \(u\in Q\), every \(\lambda_v\), \(v\ne u\), vanishes on inertia:
the auxiliary primes and their conjugates are disjoint.
Since \(\lambda_u\) is onto on inertia, the image of \(\psi^j\)
there contains \(\zeta_u^j\ne1\).
Thus every power \(1\le j\le m\) is ramified at every \(u\in Q\).
The norm-one property gives the same assertion at \(\bar u\).
For a generator \(\gamma_w\) of tame inertia at \(w=u\) or \(\bar u\),
the finite character has prime-to-residue-characteristic order, so
its inertial image is generated by \(\psi^j(\gamma_w)\).
Some power of that value is \(\zeta_u^j\).
The factorization \(z^a-1=(z-1)(1+\cdots+z^{a-1})\), with \(z\)
a unit, gives
\[
 v(\psi^j(\gamma_w)-1)\le v(\zeta_u^j-1)\le\rho.
\]
Consequently
\begin{equation}
 \sum_{w\in Q\cup\bar Q}v(\psi^j(\gamma_w)-1)
          \le2|Q|\rho\le s_0\rho\le\epsilon/2.
 \label{selmer38-tame-sum}
\end{equation}
The characters are trivial on the decomposition groups above
\(\ell\), and remain unramified outside \(Q\cup\bar Q\).

For completeness, write the norm-one condition explicitly.
For each \(u\), take the character \(\eta_u\) of
\(\mathrm U(1)(\mathbb A_{E^+})/\mathrm U(1)(E^+)\) supplied by that
condition, so that
\(\lambda_u(\operatorname{Art}a)=\eta_u(a/\bar a)\).
If it is initially presented as a character of the finite idele
class group of \(E\), \(\eta_u\) here denotes its restriction to
this norm-one quotient.
Then
\[
 \eta=\prod_{u\in Q}\zeta_u^{\eta_u},\qquad
 \psi(\operatorname{Art}a)=\eta(a/\bar a)
\]
is a character of the same quotient, trivial on its rational
points and with the required tame level.
For the fixed field isomorphism
\(\iota:\mathbb C\simeq\overline{\mathbb Q}_\ell\), set
\(\tau=\iota^{-1}\circ\eta^{-1}\), using the inverse-avatar
convention.  Its inverse avatar is precisely \(\psi\).
The ramification just proved says that the local tame part of
\(\tau^j\) is nontrivial at every \(u\in Q\), for \(1\le j\le m\).
The conductor is prime to \(\ell\) because \(Q\) avoids \(S_0\).

This proves the conclusion of the general simultaneous twisting
argument using the auxiliary primes and polynomials,
whose construction is proved in Theorem~\ref{selmer4-interface-proved}.
For an arbitrary \(\epsilon>0\), applying the result with
\(\min\{\epsilon/2,1/2\}\) gives the same conclusion with allowance
\(\epsilon\).  Applying it to the union of all main representations,
all lift indices, and all rank-one main-pair representations gives
simultaneity across those finite families as well.
Their finiteness, lattices, local relations and bounds \(b_i\)
are arithmetic requirements separate from polynomial specialization.
For the families used here these hypotheses follow from
Theorems~\ref{assembly15-main-selmer}, \ref{rankone16-selmer}
and \ref{assembly16-ambient-family}, together with
Corollary~\ref{assembly16-local-allowance}.  The
Stickelberger interpretation of the critical-value ratios is
supplied at every coefficient prime for \(z\ge2\) by Corollary~\ref{measure18-positive-point-systems}.
Theorem~\ref{ep19-endpoint} proves the endpoint comparison (EP),
and Corollary~\ref{ep19-all-prime-measures} supplies $z=1$
at every prime as well.

\paragraph{A finite algebraic step in the Selmer descent.}
The following finite-module lemma is used in the auxiliary-prime
descent below.  Let \(A\) be a discrete valuation ring with
residue field \(k\), let \(I\ne0\) be an ideal, and let \(C\) be a
finite-length \(A\)-module.  Suppose
\[
 f,g:C\longrightarrow (A/I)^d
\]
are \(A\)-linear.  Outside at most \(d\) residue classes of \(a\in A\),
\begin{equation}
 \operatorname{length}\ker(af-g)
 \le
 \operatorname{length}
       \bigl(\ker f\cap g^{-1}(f(C))\bigr).
 \label{selmer38-tilting}
\end{equation}

To prove this, put \(C'=\sum_{a\in A}\ker(af-g)\subset C\).
For a generator \(z\in\ker(af-g)\), one has \(g(z)=f(az)\);
thus \(g(C')\subset f(C')\).
Let
\[
 \Lambda=\{x\in A^d:x\bmod I\in f(C')\}.
\]
This is free of rank at most \(d\), and its reduction
\(\pi:\Lambda\to f(C')\) is onto.
Projectivity of \(\Lambda\) gives an \(A\)-linear map
\(\sigma:\Lambda\to C'\) with \(f\sigma=\pi\), and then an
endomorphism \(U\) of \(\Lambda\) with
\(\pi U=g\sigma\).
The characteristic polynomial of \(U\bmod\mathfrak m\) has degree
at most \(d\); exclude its roots in \(k\).
For every remaining \(a\), the map \(a-U\) is invertible over \(A\).
The identity
\[
 (af-g)\sigma=\pi(a-U)
\]
then implies \(f(C')\subset(af-g)(C')\).
Comparing image and kernel lengths on \(C'\) yields
\[
 \operatorname{length}\ker((af-g)|_{C'})
       \le\operatorname{length}\ker(f|_{C'}).
\]
The left kernel is \(\ker(af-g)\), by the definition of \(C'\);
the right kernel is contained in
\(\ker f\cap g^{-1}(f(C))\).
This proves \eqref{selmer38-tilting}.
For finitely many pairs \((f,g)\), the union of exceptional residue
classes has size at most the sum of their target ranks.
If \(|k|\) exceeds this sum by more than \(1\), a common slope
can be chosen outside this union and outside the residue \(0\),
so it is a unit.  For a rank-\(n\) datum at \(e\) torsion levels,
evaluation at a Frobenius element and its conjugate inverse has
target rank \(2n\); thus \(|k|>2ne+1\) suffices.

This proves the finite-length version of \texttt{tilting} used in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/Descent.lean}
{\texttt{Selmer/Descent}}.
It explains the large-residue-field hypothesis in that construction.
The next subsection supplies primes realizing the evaluation maps
and proves the stopping bound using the stated classical duality,
reciprocity and Chebotarev theorems.

\subsection{Descent with local conditions at auxiliary primes}
\label{selmer4-descent-section}

Global duality bounds the number of auxiliary primes. Lean expresses
duality through a module of relations at split primes. Here we apply
the finite-module Poitou--Tate formula to the dual Selmer groups for
the local conditions in \eqref{selmer4-descent-ties}.

Let \(E\) be the CM field, \(G=G_E\), and write \(g^c=cgc^{-1}\) and
\(g^{-c}=(g^c)^{-1}\).  In this subsection \(A\) is the ring of integers
of a finite extension of \(\mathbb Q_\ell\), with uniformizer \(\pi\),
residue field \(k_A\), and integer valuation \(v_A(\pi)=1\).
Write \(\lambda_A\) for length over \(A\).
Let \(\rho:G\to\operatorname{GL}_n(A)\) be the continuous action on
the datum \(T=A^n\), and let \(\chi_\ell\) be the \(\ell\)-adic cyclotomic
character. For \(a\in A\setminus\{0\}\), put \(V_a=T/aT\). Its Cartier
dual \(V_a^*\) has underlying group
\(\operatorname{Hom}(V_a,\mathbb Q/\mathbb Z)\) and actions
\[
 (g y)(u)=y\bigl(\chi_\ell(g)\rho(g)^{-1}u\bigr),
 \qquad (t y)(u)=y(tu)\quad(t\in A).
\]
The superscript \(*c\) means that this action is composed with \(g\mapsto g^c\).

\(\rho\) is unramified outside a finite set \(S\subset S_0\)
containing the places above \(\ell\). We assume that
\[
 \operatorname{span}_A\rho(G)=\operatorname{Mat}_n(A).
\]
At each \(w\mid\ell\), a finite free module \(Z_w\) of integral local
cocycles contains every coboundary and satisfies
\begin{equation}
 \sum_{w\mid\ell}\operatorname{rank}_A Z_w
 \le \bigl(\#\{w\mid\ell\}+f\bigr)n,
 \qquad f=[E:\mathbb Q]/2.
 \label{selmer4-descent-local-ranks}
\end{equation}
The finite-coefficient local condition is to obey every finite linear
relation among evaluations which holds on \(Z_w\).  Finally there is an
element \(\gamma_*\), inertial at a place of \(S\) prime to \(\ell\), with
\begin{equation}
 \rho(\gamma_*)=\rho(\gamma_*^{-c})=\zeta_* I_n,
 \qquad \zeta_*^2-1\in A^\times.
 \label{selmer4-descent-scalar}
\end{equation}
In particular \(\chi_\ell(\gamma_*)=1\), and both \(\zeta_*-1\) and
\(\zeta_*^{-1}-1\) are units.  Each cohomology class, for either \(V_a\)
or \(V_a^*\), therefore has a unique cocycle representative vanishing at
\(\gamma_*\).

The two terms to be preserved are
\begin{align}
 G_T&=\sup_{a\ne0}\lambda_A
        \operatorname{Hom}_{A[G]}(V_a,V_a^{*c}),\notag\\
 L_T&=\sum_{v\in S,\ v\nmid\ell}\sup_{a\ne0}
 \max\bigl\{\lambda_A C_v(a)-\lambda_A V_a,0\bigr\}.
 \label{selmer4-descent-original-terms}
\end{align}
Here \(C_v(a)\) is the image, under restriction to the chosen decomposition
group at \(v\), of all continuous global cocycles with values in \(V_a\).
These are exactly \texttt{globalTerm} and \texttt{placesTerm} in the source.
Their finiteness is part of the datum, and their quantitative estimates
remain the estimates specified for that datum.

\paragraph{The Greenberg--Wiles formula.}
For a finite Galois module \(V\) and local cohomology conditions
\(\mathcal L_v\subset H^1(E_v,V)\), unramified at almost every place,
write \(\mathcal L_v^\perp\) for their annihilators under local Tate
duality.  We use the finite-module Greenberg--Wiles formula
\begin{equation}
 \frac{\#H^1_{\mathcal L}(E,V)}
      {\#H^1_{\mathcal L^\perp}(E,V^*)}
 =\frac{\#H^0(E,V)}{\#H^0(E,V^*)}
   \prod_v\frac{\#\mathcal L_v}{\#H^0(E_v,V)}.
 \label{selmer4-descent-gw}
\end{equation}
The product includes infinity. Taking orders in Poitou--Tate and using
the global Euler characteristic formula gives \eqref{selmer4-descent-gw}
for finite \(\ell\)-primary modules \cite[Ch.~I, Corollary~2.3 and
Theorems~4.10, 5.1]{milneduality}. The local cup products of two
global classes have sum of invariants zero by global reciprocity.
\paragraph{Local conditions at the auxiliary primes.}
Fix integers \(N>M\ge0\).  An auxiliary set \(J\) consists of primes
of prime absolute norm, disjoint from their conjugates and from
\(S_0\cup\overline{S_0}\), with a distinguished prime \(P_0\in J\).
At \(v\in J\), fix a tame generator \(\gamma_v\), an arithmetic Frobenius
\(\phi_v\), and a continuous character
\(h_v:G\to\mathbb Z/\ell^N\mathbb Z\).
The character comes from a finite idele class character by
\(a\mapsto a/\bar a\), is tamely ramified precisely at \(v,\bar v\),
is trivial on decomposition groups above \(\ell\), and satisfies
\begin{align}
 h_w(\gamma_v)&=\delta_{wv},\notag\\
 h_w(\phi_v)&=\delta_{wP_0}
                    \quad(v\ne P_0),& h_v(\phi_v)&=0.
 \label{selmer4-descent-character-values}
\end{align}
All these values are in \(\mathbb Z/\ell^N\mathbb Z\).
The character is anticyclotomic, so its values at \(g\) and \(g^{-c}\)
are equal.  No prime in \(S_0\) or \(J\setminus\{P_0\}\) divides the
rational prime \(\operatorname N P_0\).

For each datum \(T_i\), choose slopes \(s_{v,i}\in A\), with
\(s_{P_0,i}=0\).  Whenever \(s_{v,i}\ne0\), require \(\phi_v\) and
\(\phi_v^{-c}\) to act trivially on \(T_i/\ell^M T_i\).
For \(a\mid\ell^M\), define \(\mathcal S_i(J;a)\) to be the module of
continuous cocycles with values in \(T_i/aT_i\), normalized by
\(z(\gamma_{*,i})=0\), unramified outside \(S_i\cup J\cup\bar J\),
obeying the specified local relations, and satisfying
\begin{equation}
 z(\gamma_v)=s_{v,i}z(\phi_v),\qquad
 z(\gamma_v^{-c})=s_{v,i}z(\phi_v^{-c})
 \quad(v\in J).
 \label{selmer4-descent-ties}
\end{equation}
Write \(\mathcal S_i^P(J;a)\) when ramification is additionally allowed
at \(P,\bar P\), without imposing \eqref{selmer4-descent-ties} at
either place. The Lean definition is \texttt{tiedSelmer}.

\begin{checkpointlemma}[Auxiliary characters with prescribed Frobenius]
\label{selmer4-descent-auxiliary}
Let \(B\) and \(R\) be finite sets of places of \(E\), and let
\(z\in G\) lie in the normal subgroup generated by inertia at the places
of \(R\setminus(B\cup\bar B\cup\{v\mid\ell\})\).
For every neighborhood \(X\) of \(z\) and every \(N\ge0\), there is a
prime \(P\) of prime norm, with \(P,\bar P\notin R\), \(P\ne\bar P\),
and data \((\gamma_P,\phi_P,h_P)\) such that \(\phi_P\in X\),
\(h_P(\gamma_P)=1\), \(h_P(\phi_P)=0\), and \(h_P\) comes from the
norm-one torus with tame level \(P\).  It is trivial on the decomposition
groups at \(B\cup\bar B\cup\{v\mid\ell\}\).
\end{checkpointlemma}

\begin{proof}
Choose a conjugation-stable set \(T\) containing
\(B\cup\bar B\cup\{v\mid\ell\}\) whose ideal classes generate
\(\mathrm{Cl}(E)\). The additional representatives can be chosen outside
\(R\cup\bar R\) by Chebotarev in the Hilbert class field
\cite[Ch.~VII, Theorem~13.4]{neukirch}. The ideles which are units
off \(T\) therefore map onto \(\mathbb A_{E,f}^{\times}/E^\times\).

Set \(n=\ell^N\). Adjoin \(\mu_n\) and the \(n\)-th roots of a finite
generating set of \(T\)-units. This finite Galois extension is unramified
off \(T\), since the defining Kummer equations are \'etale there.
Hence \(z\) fixes it. Choose a finite Galois extension containing this
field such that the coset at \(z\) modulo its absolute Galois group
lies in \(X\). Chebotarev gives primes \(P\) with arithmetic Frobenius
conjugate to the image of \(z\) in this finite quotient. Choosing a
place above \(P\) selects a Frobenius lift \(\sigma\) with that image.
We may exclude
\(T\cup R\cup\bar R\) and the ramified primes of \(E/E^+\), and take
\(P\) of residue degree one over \(\mathbb Q\), since primes of higher
residue degree have Dirichlet density zero. Thus \(P\ne\bar P\).
Splitting in the Kummer extension gives \(\mathrm NP\equiv1\bmod n\)
and makes each \(T\)-unit an \(n\)-th power in the residue field.

The residue logarithm at \(P\), normalized to be \(1\bmod n\) on the
chosen tame generator under local reciprocity, now kills the \(T\)-units.
It descends from the ideles which are units off \(T\) to a continuous
idele class character \(\theta\), since their intersection with
\(E^\times\) is precisely the \(T\)-units. By global reciprocity
\cite[Ch.~VI, \S\S5--6]{neukirch}, \(a\mapsto\theta(a/\bar a)\)
gives \(h_P\) with the required norm-one origin. It is trivial on
the multiplicative groups at \(T\) and on the units away from
\(P,\bar P\), and has \(h_P(\gamma_P)=1\bmod n\).
Finally \(\phi_P=\sigma\gamma_P^{-h_P(\sigma)}\) is a Frobenius with
\(h_P(\phi_P)=0\). Inertia fixes the finite quotient at the chosen
unramified prime, so this correction preserves \(\phi_P\in X\).
\proofcode{}{\src{New/Congruences/Selmer/AuxiliaryPrimes}{317}{New.Selmer.exists_isAuxPrimeDataAt}}
\end{proof}

For \(N=0\), the character is trivial and the generator condition means
\(1=0\) in \(\mathbb Z/1\mathbb Z\); the applications have \(N>M\),
so \(N>0\).  The lemma gives existence and the stated character
conditions, with no bound on the norms of the new primes.

\paragraph{The first prime and subsequent choices.}
Apply Lemma~\ref{selmer4-descent-auxiliary} with \(B=\varnothing\) and
the prescribed \(g_0\), which is inertial at a place of \(S_0\) prime to
\(\ell\).  Include in \(R\) every prime dividing the norm of a member of
\(S_0\).  This gives \(P_0\) with \(\phi_{P_0}\) in any prescribed
neighborhood of \(g_0\), and with the required avoidance of its rational
norm.  Give it slope zero for every datum.

For a fixed datum \(T\), let \(H\) be the subgroup generated by
\([g,\gamma_*]\) and \([g,\gamma_*^c]\), for \(g\in G\).  It is normal
and stable under \(c\).  It acts trivially on \(T\), and every abelian
character of \(G\) is trivial on it.  Set
\[
 U=\ker\bigl(G\to\operatorname{GL}(T/\ell^M T)\bigr)
       \cap\ker\chi_{\ell^N},\qquad
 \gamma_0=\gamma_{P_0}.
\]
Both \(H\) and \(\gamma_0\) lie in \(U\cap U^c\).
For every \(h\in H\) and every neighborhood of \(\gamma_0h\),
Lemma~\ref{selmer4-descent-auxiliary}, applied with
\(B=J\setminus\{P_0\}\), supplies a new prime whose Frobenius lies in
that neighborhood and in \(U\cap U^c\).  To verify its hypothesis,
enlarge \(R\) by \(S_0,\bar S_0,J\), the desired finite avoidance set,
and the primes dividing \(\operatorname N P_0\).  The element
\(\gamma_0\) is inertial at \(P_0\), and \(H\) lies in the normal
subgroup generated by inertia at \(S\cup\bar S\), away from \(\ell\).
These places are outside \(B\cup\bar B\).

Shrink the neighborhood so that each old character is constant there.
Its value at \(\gamma_0h\) is \(\delta_{wP_0}\), since it kills \(H\).
The new character is trivial on the decomposition groups at the old
later primes; hence all compatibilities in
\eqref{selmer4-descent-character-values} are preserved.  The resulting
prime can be added with any slope for this datum and with slope zero
for all other data. Thus every neighborhood in \(G_E\) of every
element of \(\gamma_0H\) contains the Frobenius of such a prime.
\leanref{\src{New/Congruences/Selmer/Mirror}{175}{exists_isNewAuxiliaryPrime}}

\begin{checkpointlemma}[The local count with its coboundary terms]
\label{selmer4-descent-count}
Fix a datum \(T\), a tied set \(J\), and \(a\mid\ell^M\).
There is an ordinary dual Selmer group \(\mathcal D(J;a)\) such that
\begin{equation}
 \lambda_A\mathcal S(J;a)
 \le \lambda_A\mathcal D(J;a)+L_T.
 \label{selmer4-descent-count-bound}
\end{equation}
Every member of \(\mathcal D(J;a)\), restricted to \(U\), is a
\(G\)-equivariant homomorphism \(U\to V_a^*\), and vanishes on inertia
at \(P_0,\bar P_0\).  If \(P\) is a new auxiliary prime with
\(\phi_P,\phi_P^c\in U\), then for \(z'\in\mathcal S^P(J;a)\),
\(y\in\mathcal D(J;a)\), and \(t\in A\), reciprocity gives
\begin{equation}
 y(\phi_P)\bigl(tz'(\gamma_P)\bigr)
 +y(\phi_P^c)\bigl(tz'(\gamma_P^{-c})\bigr)=0.
 \label{selmer4-descent-reciprocity}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Put \(S'=S\cup(J\setminus\{P_0\})\cup
\overline{J\setminus\{P_0\}}\).
For \(v\in S'\), let \(L_v^Z\) be the module of restrictions to a
chosen decomposition group of global cocycles obeying the local
relations and ties, allowing arbitrary ramification and omitting
the normalization at \(\gamma_*\).  This module contains all local
coboundaries: each is the restriction of a global coboundary, and
the ties are obeyed because inertia is trivial on \(V_a\) and a
nonzero slope occurs only at a Frobenius acting trivially on \(V_a\).
Let \(\mathcal L_v\) be its image in \(H^1(E_v,V_a)\), and impose the
unramified condition outside \(S'\).  Define
\(\mathcal D(J;a)=H^1_{\mathcal L^\perp}(E,V_a^*)\).

The slope at \(P_0\) is zero.  A cocycle satisfying its two ties is
unramified at \(P_0,\bar P_0\): at a prime away from \(\ell\), inertia
acts trivially, its wild part has no nontrivial continuous homomorphism
to the finite \(\ell\)-group \(V_a\), and its remaining \(\ell\)-part
is detected by the chosen tame generator.  Thus the normalized tied
module injects into \(H^1_{\mathcal L}(E,V_a)\).
The uniqueness of normalization uses \(\zeta_*-1\in A^\times\).
Both global invariant groups in \eqref{selmer4-descent-gw} vanish,
because \(\gamma_*\) acts on \(V_a\) by \(\zeta_*\) and on its
Cartier dual by \(\zeta_*^{-1}\).

At a finite place, the exact sequence of coboundaries gives
\[
 \lambda_A\mathcal L_v-\lambda_A H^0(E_v,V_a)
   =\lambda_A L_v^Z-\lambda_A V_a.
\]
Each of the \(f\) complex places contributes \(-\lambda_A V_a\).
Taking logarithms to base \(\#k_A\) in
\eqref{selmer4-descent-gw}, we obtain
\begin{equation}
 \lambda_A\mathcal S(J;a)
 \le \lambda_A\mathcal D(J;a)
    +\sum_{v\in S'}\lambda_A L_v^Z
    -(\#S'+f)\lambda_A V_a.
 \label{selmer4-descent-count-exact}
\end{equation}

At \(w\mid\ell\), the equations defining the local condition imply
\(\lambda_A L_w^Z\le\operatorname{rank}_A Z_w\,v_A(a)\).
Here is the finite linear algebra even when the decomposition group is
infinite.  Let \(F\) be the free module on all coordinate-evaluation
symbols, and map it to \(Z_w^*\) by evaluation.  Its image \(\Lambda\)
is a submodule of the finite free module \(Z_w^*\), hence is free of
rank at most \(\operatorname{rank}_A Z_w\).  A function obeying every
relation in the kernel is exactly a member of
\(\operatorname{Hom}_A(\Lambda,A/a)\).  Its length is at most the
asserted bound.  Matrix-valued relations give the same scalar relations
by selecting one output coordinate at a time.
Equation~\eqref{selmer4-descent-local-ranks} consequently accounts for
the extra \(f\lambda_A V_a\) in
\eqref{selmer4-descent-count-exact}.

At \(v\in S\), \(v\nmid\ell\), the definition of \(L_T\) gives the
allowance beyond \(\lambda_A V_a\).  At a tied prime outside \(S\),
evaluation at its Frobenius injects \(L_v^Z\) into \(V_a\): if that
value is zero, the tie makes the tame value zero, and these two values
determine the local cocycle.  At the conjugate prime use the inverse
conjugate pair of generators.  Therefore every new local term is at
most \(\lambda_A V_a\).  Substitution proves
\eqref{selmer4-descent-count-bound} with exactly the original \(L_T\).

Represent a dual class by its unique cocycle vanishing at \(\gamma_*\).
Its restriction to \(U\) is a homomorphism, since \(U\) acts trivially
on the Cartier dual; it is equivariant by the cocycle conjugation
identity.  The dual unramified condition outside \(S'\) implies that
it is zero on inertia at \(P_0,\bar P_0\).
For \(z'\in\mathcal S^P(J;a)\), all local pairings with this dual
class vanish except possibly at \(P,\bar P\): at the old places this
is the annihilator condition, and elsewhere both classes are unramified.
At a split auxiliary prime, fix compatible \(\ell\)-power roots of
unity and write \(t_\ell\) for the tame character in these coordinates.
Let \(u=t_\ell(\gamma_P)\in\mathbb Z_\ell^\times\).
The fact that \(u\) is a unit follows either from the tame-generator
choice or already from \(h_P(\gamma_P)=1\) modulo \(\ell^N\).
Transport the local uniformizer by complex conjugation when defining
the tame character at \(\bar P\).  Because
\(\chi_\ell(c)=-1\), conjugation changes its value by a minus sign,
and inversion changes it back.  Thus
\[
 t_\ell(\gamma_P^{-c})=u
\]
at \(\bar P\), in the same root-of-unity coordinates.
The local cup-product formula for an unramified dual class consequently
gives the two remaining invariants as
\[
 \epsilon u^{-1}y(\phi_P)\bigl(tz'(\gamma_P)\bigr),
 \qquad
 \epsilon u^{-1}y(\phi_P^c)\bigl(tz'(\gamma_P^{-c})\bigr),
\]
where \(\epsilon\in\{1,-1\}\) is the one common sign fixed by the
cup-product and Artin conventions.  Both dual Frobenius values are
well-defined independently of the inertial lifts, and the Frobenius
actions are trivial on both finite coefficient modules here.
Multiplication of the sum-of-invariants equality by \(\epsilon u\),
acting through its residue modulo \(\ell^M\), gives exactly
\eqref{selmer4-descent-reciprocity}.  There is no division by a
possibly nonunit integer.  This proves all assertions.
\proofcode{}{\src{New/Congruences/Selmer/Count}{526}{exists_length_tiedSelmer_le},
\src{New/Congruences/Selmer/Mirror}{299}{apply_first_tameGenerator_eq_zero_of_mem_dualSelmer},
\src{New/Congruences/Selmer/Mirror}{351}{dualSelmer_frob_add_conj_frob_eq_zero}}
\end{proof}

\begin{checkpointlemma}[A conjugate pairing and the global length bound]
\label{selmer4-mirror-bound}
Suppose \(z\in\mathcal S(J;a)\) has a value with a unit coordinate.
Assume that for every new auxiliary prime \(P\) admissible for this
datum, there is \(z'\in\mathcal S^P(J;a)\) with
\[
 \bigl(z'(\gamma_P),z'(\gamma_P^{-c})\bigr)
   =\bigl(z(\phi_P),z(\phi_P^{-c})\bigr).
\]
Then \(\lambda_A\mathcal D(J;a)\le G_T\), and consequently
\(\lambda_A\mathcal S(J;a)\le G_T+L_T\).
\end{checkpointlemma}

\begin{proof}
First \(z(H)\) spans \(V_a\).  Indeed the cocycle identity and
\(z(\gamma_*)=0\) give Sah's identity
\[
 z([g,\gamma_*])=(1-\zeta_*)z(g).
\]
Thus some value on \(H\) has a unit coordinate.  Its span is stable
under \(\rho(G)\), since \(H\) is normal and acts trivially, so
\(z(ghg^{-1})=\rho(g)z(h)\).  It is stable under every matrix because
\(\rho(G)\) spans \(\operatorname{Mat}_n(A)\).  Elementary matrices
then carry the vector with a unit coordinate to every vector of \(V_a\).

Fix \(y\in\mathcal D(J;a)\), restricted to \(U\), and define
\[
 \Psi_t(u,v)=y(v)\bigl(tz(u)\bigr)
             -y(u^c)\bigl(tz(v^c)\bigr)
 \qquad(u,v\in U\cap U^c,\ t\in A).
\]
We first prove \(\Psi_t(h,h)=0\) for \(h\in H\). Both \(z\) and \(y\) vanish at
\(\gamma_0\) and at \(\gamma_0^c\), so replacing \(h\) by
\(g=\gamma_0h\) leaves this diagonal value unchanged. The function
\(u\mapsto\Psi_t(u,u)\) is locally constant on the open subgroup
\(U\cap U^c\), since the cocycles have finite values and conjugation
is continuous. The preceding approximation gives an admissible
Frobenius \(\phi\in U\cap U^c\) with
\(\Psi_t(\phi,\phi)=\Psi_t(g,g)\). By hypothesis there is \(z'\)
with tame values \(z(\phi)\) and
\(z(\phi^{-c})=-z(\phi^c)\).  Equation
\eqref{selmer4-descent-reciprocity} says precisely that
\(\Psi_t(\phi,\phi)=0\), proving the assertion.

The restrictions of \(z\) and \(y\) to \(H\) are homomorphisms.
Expanding the diagonal identity at \(hh'\) therefore gives
\begin{equation}
 \Psi_t(h,h')+\Psi_t(h',h)=0.
 \label{selmer4-mirror-skew}
\end{equation}
Conjugation by \(\gamma_*\), together with
\eqref{selmer4-descent-scalar} and \(\chi_\ell(\gamma_*)=1\), gives
\begin{align*}
 \Psi_t(\gamma_*h\gamma_*^{-1},h')
       &=\Psi_{\zeta_*t}(h,h'),\\
 \Psi_{\zeta_*t}(h',\gamma_*h\gamma_*^{-1})
       &=\Psi_t(h',h).
\end{align*}
For example, \(z(\gamma_*h\gamma_*^{-1})=\zeta_*z(h)\), whereas
\(y(\gamma_*h\gamma_*^{-1})\) is \(y(h)\) precomposed with
multiplication by \(\zeta_*^{-1}\); the conjugate terms transform
with the reciprocal factors.  Apply
\eqref{selmer4-mirror-skew} to the conjugated pair with parameter
\(\zeta_*t\), and subtract it for the original pair with parameter
\(t\).  The result is
\(\Psi_{(\zeta_*^2-1)t}(h,h')=0\).  Since \(\zeta_*^2-1\) is a
unit, \(\Psi_t(h,h')=0\) for all parameters.  This argument does not
divide by \(2\).

There is consequently a unique \(A\)-linear map
\[
 \eta_y:V_a\longrightarrow V_a^*,\qquad
 \eta_y(z(h))=y(h^c)\quad(h\in H).
\]
To check that it is well defined, take a relation
\(\sum_r a_r z(h_r)=0\).  The vanishing of \(\Psi\), with parameters
\(ta_r\), shows that the character
\(\sum_r a_r y(h_r^c)\) kills every vector \(t z(h'^c)\).
These vectors span \(V_a\), so that character is zero.
Equivariance follows on the spanning vectors from
\[
 z(ghg^{-1})=\rho(g)z(h),\qquad
 y(g^ch^c(g^c)^{-1})=\rho_{V_a^*}(g^c)y(h^c).
\]
Thus \(\eta_y\in\operatorname{Hom}_{A[G]}(V_a,V_a^{*c})\).

The assignment \(y\mapsto\eta_y\) is linear and injective on the
dual cohomology classes.  Indeed if \(\eta_y=0\), then the normalized
global cocycle representing \(y\) vanishes on \(H\).  Sah's identity
for that cocycle is
\[
 y([g,\gamma_*])=(1-\zeta_*^{-1})y(g).
\]
Its scalar is a unit, so the cocycle is zero.  Therefore
\[
 \lambda_A\mathcal D(J;a)
 \le\lambda_A\operatorname{Hom}_{A[G]}(V_a,V_a^{*c})
 \le G_T.
\]
Lemma~\ref{selmer4-descent-count} completes the proof.
\proofcode{, formal context}{\src{New/Congruences/Selmer/Mirror}{401}{mirrorForm_self_eq_zero},
\src{New/Congruences/Selmer/Mirror}{667}{length_dualSelmer_le}, 
\src{New/Congruences/Selmer/Descent}{454}{length_tiedSelmer_le_of_isUnit}. The code bounds the dual module defined by its relations at the auxiliary primes. The proof here applies Poitou--Tate to ordinary dual Selmer classes and uses the mirror pairing to obtain the same bound \(G_T\)}
\end{proof}

\paragraph{Passing to the exponent.}
The unit-coordinate hypothesis is removed by using every torsion level.
Let \(e=v_A(\ell^M)\), and let \(\pi^k\), \(0\le k\le e\), be the
exponent of \(\mathcal S(J;\pi^e)\).  Multiplication by
\(\pi^{e-k}\) identifies \(A/\pi^k\) with the \(\pi^k\)-torsion of
\(A/\pi^e\).  Applied pointwise to cocycles, it preserves and reflects
every homogeneous local relation, tie and unramified condition.
Consequently
\[
 \mathcal S(J;\pi^k)\simeq
 \mathcal S(J;\pi^e)[\pi^k]
 =\mathcal S(J;\pi^e).
\]
If \(k=0\), this group is zero.  If \(k>0\), it has an element of
exact order \(\pi^k\); some value of that element has a unit coordinate,
since otherwise \(\pi^{k-1}\) would kill it.
Hence if the hypothesis about Frobenius values in
Lemma~\ref{selmer4-mirror-bound} holds for every member at every level
\(1\le k\le e\), then
\begin{equation}
 \lambda_A\mathcal S(J;\ell^M)\le G_T+L_T.
 \label{selmer4-descent-stopping}
\end{equation}
The ideals \((\ell^M)\) and \((\pi^e)\) are equal.

\begin{checkpointtheorem}[A uniform bound for the number of tied primes]
\label{selmer4-descent-finite-primes}
Let \(T_i\), \(i\in I\), be finitely many of the above data, of ranks
\(n_i\), and let \(g_0\) be inertial at a place of \(S_0\) prime to
\(\ell\).  Fix \(M\ge0\), a neighborhood \(W\) of \(g_0\), and put
\(e=v_A(\ell^M)\).  Suppose
\[
 \#k_A>2n_i e+1\qquad(i\in I).
\]
There is an integer \(s\), independent of \(N\), such that for every
\(N>M\) there are tied primes and characters satisfying
\eqref{selmer4-descent-character-values}, with \(\phi_{P_0}\in W\),
\(\#J\le s\), and
\begin{equation}
 \lambda_A\mathcal S_i(J;\ell^M)\le G_{T_i}+L_{T_i}
 \qquad(i\in I).
 \label{selmer4-descent-conclusion}
\end{equation}
One may take
\begin{equation}
 s=1+\sum_{i\in I}\sum_{k=1}^{e}
       \lambda_A\mathcal S_i(\varnothing;\pi^k).
 \label{selmer4-descent-prime-budget}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
The groups in \eqref{selmer4-descent-prime-budget} are finite.
A continuous cocycle into a finite module defines a homomorphism into
the semidirect product of that module with the finite image of the
representation.  Its kernel therefore gives an extension of bounded
degree, unramified outside the fixed finite set.  Hermite--Minkowski
finiteness supplies one finite quotient through which all such
cocycles factor.  This also proves finiteness at every later finite
set of primes.

For a tied configuration define the integer potential
\[
 F(J)=\sum_{i\in I}\sum_{k=1}^{e}
                  \lambda_A\mathcal S_i(J;\pi^k).
\]
Start with the first prime \(P_0\) and all slopes zero.  Killing the
tame values removes its allowed ramification, so these initial groups
are contained in \(\mathcal S_i(\varnothing;\pi^k)\).
Thus \(1+F(\{P_0\})\le s\).

Suppose that for a datum \(i\), a level \(k\le e\), and an admissible
new prime \(P\), some member of \(\mathcal S_i(J;\pi^k)\) has
Frobenius pair outside the tame image of
\(\mathcal S_i^P(J;\pi^k)\).  For each level \(r=1,\ldots,e\), apply
the finite tilting lemma \eqref{selmer38-tilting} to
\[
 C_r=\mathcal S_i^P(J;\pi^r),\quad
 f_r(z)=\bigl(z(\gamma_P),z(\gamma_P^{-c})\bigr),\quad
 g_r(z)=\bigl(z(\phi_P),z(\phi_P^{-c})\bigr).
\]
The target has rank \(2n_i\) over \(A/\pi^r\).
For each level at most \(2n_i\) residue classes of a coefficient
\(u\) are excluded.  The displayed residue-field hypothesis permits
one unit \(u\in A^\times\) avoiding all exclusions for all \(e\)
levels.  Set the new slope for datum \(i\) equal to \(u^{-1}\), and
set the slopes for every other datum equal to zero.

The old group at level \(r\) is \(C_r\cap\ker f_r\): zero tame values
remove the additional ramification at both primes.  The new group is
\(C_r\cap\ker(uf_r-g_r)\).  Tilting therefore gives
\[
 \lambda_A\mathcal S_i(J\cup\{P\};\pi^r)
 \le \lambda_A\bigl(\mathcal S_i(J;\pi^r)
                   \cap g_r^{-1}(f_r(C_r))\bigr).
\]
No level grows, and the assumed failure makes the inequality strict
against the old length at level \(k\).  For all other data the zero
slope removes the newly allowed ramification, so their groups do not
grow either.  Thus \(F\) decreases by at least one.  All character
compatibilities are preserved by the auxiliary-prime construction,
and \(\#J+F(J)\) does not increase.

Repeat while such a failure exists.  This process terminates because
\(F\) is a nonnegative integer.  At termination every datum, every
level and every admissible new prime satisfies the inclusion required
for \eqref{selmer4-descent-stopping}.  That equation proves
\eqref{selmer4-descent-conclusion}, and the invariant
\(\#J+F(J)\le s\) proves the cardinal bound.
The initial groups in \eqref{selmer4-descent-prime-budget} use only
\(T_i,M\) and their fixed conditions; they do not use \(N\),
\(P_0\), or the later characters.
\proofcode{}{\src{New/Congruences/Selmer/Descent}{672}{exists_isTiedPrimes_card_le_and_length_le}}
\end{proof}

The tied length is bounded by \(G_T+L_T\). The two determinant
terms at \(g_0\) and \(g_0^{-c}\) enter when the first prime is released.

\subsection{Polynomial bounds for the lengths of Selmer modules}
\label{selmer4-polynomial-section}

We construct the polynomials that bound the Selmer lengths.
There are three steps: place every specialization in one finite space
of functions, express its length by augmented maximal minors, and find
a small value of one such minor by restricting to a line.
The line argument also gives the exact cost of removing the auxiliary
local relations.  The required tied-prime bound is
Theorem~\ref{selmer4-descent-finite-primes}.

Throughout this subsection, \(\ell\) is a rational prime,
\(O\) is the integer ring of a finite extension of \(\mathbb Q_\ell\),
\(\varpi\) is a uniformizer, \(v_O=\operatorname{ord}_{\varpi}\), and
\[
 v(\ell)=1,\qquad
 \operatorname{len}_v C
   =v(\varpi)\operatorname{length}_O C.
\]
For a finite coefficient extension \(O'/O\), normalized lengths use
its own uniformizer and the same valuation \(v\).
Write \(G_E=\operatorname{Gal}(\overline{\mathbb Q}/E)\).
All cocycles below are locally constant, and all extra relations are
homogeneous linear equations with finite support in \(G_E\).
These include the prescribed local relations and the scalar-element
normalization of the Selmer datum; they are never replaced by a
dimension condition.

\paragraph{One finite quotient for every specialization.}
The following ray class quotient works simultaneously for all
coefficient groups of a given exponent. For cyclic coefficients it
also gives finiteness of the characters unramified outside the specified places.

\begin{checkpointlemma}[A quotient independent of the coefficient module]
\label{selmer4-common-quotient}
Let \(H\) be an open subgroup of \(G_E\), let \(S\) be a finite set
of places of \(E\), and let \(m\ge1\).
There is an open normal subgroup \(K\) of \(G_E\), contained in \(H\),
with the following property.  For every abelian group \(B\) killed
by \(m\), every locally constant function \(z:G_E\to B\) that is
additive on \(H\) and zero on inertia above every place outside \(S\)
vanishes on \(K\).
\end{checkpointlemma}

\begin{proof}
Let \(F\) be the fixed field of \(H\). Form a modulus \(\mathfrak m\)
of \(F\) containing all real places and each finite \(w\) over \(S\)
with exponent \(2v_w(m)+1\), where \(v_w\) is the normalized valuation.
For \(u\in1+\mathfrak p_w^{2v_w(m)+1}\), Hensel's lemma at \(1\)
applied to \(X^m-u\) gives \(u\in(F_w^\times)^m\).
The restriction of \(z\) to \(H=G_F\) is a continuous homomorphism
with finite image. Under local reciprocity it kills the units away
from \(S\) and the \(m\)-th powers at each \(w\) over \(S\).
Global reciprocity therefore factors \(z|_H\)
through the finite ray class quotient
\(\operatorname{Cl}_{\mathfrak m}(F)/m\operatorname{Cl}_{\mathfrak m}(F)\)
\cite[Ch.~V, \S3]{milnecft}. The kernel of the map from \(H\) to
this quotient is open. Intersecting its finitely many \(G_E\)-conjugates
gives the required \(K\).
\proofcode{}{Lean separates the finite images by characters in
\src{New/Congruences/Selmer/OneSystem}{261}{exists_openNormalSubgroup_forall_eq_zero}.
The modulus here works for all the images at once}
\end{proof}

Fix a continuous representation
\(\rho:G_E\to\operatorname{GL}_n(O)\), a positive integer \(q\),
a finite family of continuous characters
\((\lambda_u:G_E\to\mathbb Z/q\mathbb Z)_{u\in J}\), and a torsion level \(M\ge1\).
Fix also a finite set \(S\) of finite places of \(E\) and a set of
the homogeneous local relations described above.
For the representative \([\lambda_u(g)]\in\{0,\ldots,q-1\}\), put
\[
 \Psi_X(g)=\prod_u(1+X_u)^{[\lambda_u(g)]},\qquad
 R_X(g)=\Psi_X(g)\rho(g).
\]
The polynomial function \(\Psi_X\) need not be a character.
For every coefficient map \(e:O\to O'\) and point \(x=(x_u)\in(O')^J\),
define \(\mathcal S(x)\) by the equations
\[
 \begin{split}
 z(gh)&=z(g)+R_x(g)z(h),\\
 z(g)&=0 \quad\text{on inertia outside }S,\\
 \sum_g e(L_g)z(g)&=0
       \quad\text{for each prescribed relation }L,
 \end{split}
 \qquad
 z:G_E\longrightarrow (O'/\ell^M)^n .
\]
The symbol \(R_x(g)\) means the evaluated matrix acting modulo
\(\ell^M\).  These equations define a module even at a point where
\(R_x\) is not a representation.
At \(x_u=\zeta_u-1\) with \(\zeta_u^q=1\), they are exactly the
cocycle equations for the character twist
\(\prod_u\zeta_u^{\lambda_u}\).

\begin{checkpointlemma}[One polynomial matrix and its sharp minors]
\label{selmer4-sharp-minor}
There is a finite matrix \(A(X)\) over \(O[X_u:u\in J]\), with \(d\)
columns, such that for every \(O'\) and \(x\) as above,
\[
 \mathcal S(x)\simeq
 \ker\!\left(A(x):(O'/\ell^M)^d
                   \longrightarrow (O'/\ell^M)^a\right).
\]
Let \(\mathcal M\) be the finite family of \(d\)-row minors of
\[
 \begin{pmatrix}A(X)\\ \ell^M I_d\end{pmatrix}.
\]
For every discrete valuation ring \(O'\) of characteristic zero over
\(O\), with integer-valued valuation \(v_{O'}\), one has
\begin{equation}
 \operatorname{length}_{O'}\mathcal S(x)
       =\min_{P\in\mathcal M}v_{O'}(P(x)).
 \label{selmer4-length-minors}
\end{equation}
Consequently, at any one such point \(x_0\), one can choose
\(P\in O[X_u]\) such that its valuation equals the length at \(x_0\),
while its valuation bounds the length from above at every other
point over every such coefficient ring.
\end{checkpointlemma}

\begin{proof}
Put \(H=\ker(\rho\bmod\ell^M)\cap\bigcap_u\ker\lambda_u\).
Since \(R_x|_H=1\) for every \(x\), each cocycle restricts to an
additive map on \(H\). Lemma~\ref{selmer4-common-quotient} gives one
open normal subgroup \(K\subset H\) on which all these maps vanish.
Then \(z(gk)=z(g)\), so all the cocycles are functions on \(G_E/K\).
Use their \(d=n|G_E/K|\) coordinates as unknowns. Summing coefficients
over each fibre of \(G_E\to G_E/K\) writes every defining equation as
a row over \(\Lambda=O[X_u:u\in J]\). These rows generate a submodule
of the noetherian module \(\Lambda^d\), so finitely many of them generate
it. Take these as \(A\). Their specializations imply every original
equation, and every solution on the finite quotient pulls back to a
locally constant solution on \(G_E\).

Put \(b=\ell^M\) and \(Q=\Lambda^d/(\operatorname{rows}(A)+b\Lambda^d)\).
At \(x\), evaluation on the standard basis identifies \(\mathcal S(x)\)
with \(\operatorname{Hom}_{O'}(Q_x,O'/b)\), where
\(Q_x=Q\otimes_{\Lambda,x}O'\). Every cyclic summand \(O'/c\) of \(Q_x\)
has \(c\mid b\), and its dual \((O'/b)[c]\) has the same length.
The elementary divisors thus give
\(\operatorname{length}_{O'}\mathcal S(x)=
v_{O'}(\operatorname{Fitt}_0 Q_x)\).
Zeroth Fitting ideals commute with arbitrary base change
\cite[Corollary~20.5]{eisenbud}, since maximal presentation minors
specialize entrywise. Here those minors are precisely \(\mathcal M\).
Their least valuation gives \eqref{selmer4-length-minors}.
A minor attaining the minimum at \(x_0\) bounds the length everywhere.
For \(d=0\) take the empty minor \(1\).
\proofcode{}{The simultaneous matrix and sharp polynomial appear in
\src{New/Congruences/Selmer/OneSystem}{407}{exists_matrix_selmerAtPoint_equiv}
and \src{New/Congruences/Selmer/OneSystem}{459}{exists_sharp_polynomial}.
Lean obtains the minimum by its elementary-divisor and row-lattice
argument in \src{Lib/General/Algebra/SharpMinors}{263}{isLeast_length_matrixKernel}}
\end{proof}

This reconstructs
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/OneSystem.lean}
{\texttt{OneSystem}},
including \texttt{exists\_\allowbreak matrix\_\allowbreak selmerAtPoint\_\allowbreak equiv} and
\texttt{exists\_\allowbreak sharp\_\allowbreak polynomial}, and the augmented-minor argument in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/General/Algebra/SharpMinors.lean}
{\texttt{SharpMinors}}.
The finite-row reduction uses that the present coefficient ring is
noetherian; the source also treats arbitrary coefficient rings by
allowing an infinite row family.

\paragraph{The geometric sum and the tame cocycle identity.}
For \(0<r\le1\) and \(N\ge0\), the Gauss valuation of the cyclic sum is
\begin{equation}
 w_r\!\left(\frac{(1+X)^{\ell^N}-1}{X}\right)
   =\sum_{j=1}^N\min\{1,\varphi(\ell^j)r\}=:D_N(r).
 \label{selmer4-geometric-sum}
\end{equation}
Indeed there are \(\varphi(\ell^j)\) roots \(\zeta-1\) with
\(\zeta\) of order \(\ell^j\). Each has valuation \(1/\varphi(\ell^j)\)
by \eqref{selmer38-root-radius}, so \eqref{selmer38-root-formulas}
gives the identity. Hence \(Nr\le D_N(r)\le N\), and
\(v(\sum_{i<\ell^N}\alpha^i)\ge D_N(r)\) whenever \(v(\alpha-1)\ge r\),
the sum starting at \(i=0\). In particular \(D_N(r)\ge M\) kills the
sum modulo \(\ell^M\) and gives \(\alpha^{\ell^N}\equiv1\bmod\ell^M\).
It suffices to take
\[
 N\ge M+\max\!\left(0,\left\lceil
          \log_\ell\frac{1}{(\ell-1)r}\right\rceil\right),
\]
since all summands after the indicated number of initial terms equal one.

Here is the exact local consequence.
Suppose a finite coefficient module carries a continuous representation \(R\)
and a locally constant cocycle \(z\).  At a place of residue
characteristic different from \(\ell\), suppose inertia acts by
scalars \(\alpha\), and
\(\sum_{j<q}\alpha^j=0\) on the module, where \(q=\ell^N\).
The affine action
\[
 u\longmapsto z(g)+R(g)u
\]
then has \(q\)-th power equal to the identity for every inertial
element \(g\): its linear part is \(\alpha^q=1\), and its translation
part is \(\sum_{j<q}\alpha^jz(g)=0\).
The affine action on inertia is continuous with finite image.
It kills wild inertia, since its image has exponent a power of
\(\ell\), whereas wild inertia is a pro-\(p\) group with \(p\ne\ell\).
In the tame quotient, conjugation by Frobenius is the norm-power
map.  If the residue norm is \(1\pmod q\), the affine maps of a
Frobenius \(\phi\) and an inertial element \(\gamma\) commute.
Evaluation at \(u=0\) gives
\begin{equation}
 (R(\phi)-I)z(\gamma)
       =(R(\gamma)-I)z(\phi).
 \label{selmer4-tame-relation}
\end{equation}
The same identity holds if \(\phi^{-1}\) is Frobenius:
multiply the identity for \(\phi^{-1}\) by \(-R(\phi)\), use
\(z(\phi^{-1})=-R(\phi^{-1})z(\phi)\), and use the scalar
inertia action to commute the matrices.
This is the only local Galois-group fact used below, namely the
classical description of tame inertia and its Frobenius action.

\paragraph{Local hypotheses at the auxiliary primes.}
Let \(J\) be a finite set of auxiliary primes and \(v_0\in J\).
The primes in \(J\) and their conjugates are distinct, lie outside
\(S_0\), and have norms \(1\pmod{\ell^N}\).
At each \(w\in J\) choose a Frobenius \(\phi_w\), a tame generator
\(\gamma_w\), and an integral slope \(s_w\), with \(s_{v_0}=0\).
For \(b=+\) use these elements; for \(b=-\) use their conjugate
inverses:
\[
 \phi_{w,-}=(c\phi_wc)^{-1},\qquad
 \gamma_{w,-}=(c\gamma_wc)^{-1}.
\]
Here \(c\) is the chosen complex conjugation.

The characters \(\lambda_u:G_E\to\mathbb Z/\ell^N\mathbb Z\)
are anticyclotomic, unramified outside \(u,\bar u\), and satisfy
\[
 \lambda_u(\gamma_{w,b})=\delta_{u,w},\qquad
 \lambda_u(\phi_{w,b})=\delta_{u,v_0}\quad(w\ne v_0).
\]
For the application, these characters come from the prescribed norm-one
torus construction and are trivial on the decomposition groups above
\(\ell\).  Take
\(S=S_T\cup J\cup\bar J\), where \(S_T\subset S_0\) is the datum's
own ramification set, and retain exactly its relation set
\(\mathcal L_T\).  Since the normalizing scalar element lies in inertia
above \(S_T\) away from \(\ell\), each \(\lambda_u\) is trivial on it.
The prescribed local relations and scalar-element normalization therefore
apply to the twists in question.
Assume that \(\rho\) is unramified outside \(S_0\), and that
\[
 s_w\ne0\ \Longrightarrow\
       \rho(\phi_{w,b})=I\pmod{\ell^M}
       \quad(b=+,-).
\]
The extra relations defining the datum are fixed throughout.
For a function \(z\), its tie at \((w,b)\) is the equation
\(z(\gamma_{w,b})=s_wz(\phi_{w,b})\).
The adjective \emph{tied} below means imposing these displayed
equations in addition to the original local relations.

Put \(a_{v_0}=1\), \(a_w=s_w\) for \(w\ne v_0\), and specialize
on the line
\[
 x_w=a_wy.
\]
Take \(y\) in the integer ring \(O'\) of a finite coefficient
extension, with \(v(y)\ge r\), \(0<r\le1\), and \(D_N(r)\ge M\).
For every \(g\), the scalar \(\Psi_x(g)-1\) is divisible by \(y\).
Equation~\eqref{selmer4-geometric-sum} therefore applies to
\(\Psi_x(g)\).  In particular, all \(1+x_w\) are
\(\ell^N\)-th roots of unity modulo \(\ell^M\), so the evaluated
twist does act through a representation on \((O'/\ell^M)^n\).
This justifies applying \eqref{selmer4-tame-relation}; no
multiplicativity over \(O'\) itself is asserted.

At \(w\ne v_0\), the prescribed character values give
\[
 R_x(\phi_{w,b})=(1+y)\rho(\phi_{w,b}),\qquad
 R_x(\gamma_{w,b})=(1+s_wy)I
       \quad\text{on }(O'/\ell^M)^n .
\]
Thus \eqref{selmer4-tame-relation} and the slope hypothesis imply
\begin{equation}
 \big((1+y)\rho(\phi_{w,b})-I\big)
   \big(z(\gamma_{w,b})-s_wz(\phi_{w,b})\big)=0 .
 \label{selmer4-tie-image}
\end{equation}
Indeed the tame identity makes the first term
\(s_wy\,z(\phi_{w,b})\).  If \(s_w=0\), this is already zero;
otherwise \(\rho(\phi_{w,b})=I\pmod{\ell^M}\), so subtracting
the second term cancels it.

Let \(\mathcal S_{\rm tied}(x)\) denote the submodule obtained
by adding the ties at \(J\setminus\{v_0\}\).
The joint tie map embeds
\(\mathcal S(x)/\mathcal S_{\rm tied}(x)\) into the product of
the kernels in \eqref{selmer4-tie-image}.
For any integral \(n\)-by-\(n\) matrix \(D\),
Smith normal form gives
\[
 \operatorname{length}_{O'}\ker(D\bmod\ell^M)
       \le v_{O'}(\det D);
\]
the right side is \(+\infty\) if the determinant is zero.
Consequently, if
\begin{equation}
 P_1(Y)=
  \prod_{\substack{w\in J\setminus\{v_0\}\\b\in\{+,-\}}}
       \det\big((1+Y)\rho(\phi_{w,b})-I\big)\in O[Y],
 \label{selmer4-tie-polynomial}
\end{equation}
then
\begin{equation}
 \operatorname{len}_v\mathcal S(x)
 \le
 \operatorname{len}_v\mathcal S_{\rm tied}(x)+v(P_1(y)).
 \label{selmer4-untie}
\end{equation}
Every factor in \(P_1\) has degree \(n\) and unit leading
coefficient \(\det\rho(\phi_{w,b})\).
Thus, with the Gauss valuation already used above,
\begin{equation}
 w_r(P_1)\le 2n(|J|-1)r\le 2n|J|r.
 \label{selmer4-tie-gauss}
\end{equation}
Equations~\eqref{selmer4-tame-relation}--\eqref{selmer4-untie}
reconstruct the argument in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/Selmer/Untied.lean}
{\texttt{Untied}}, including the needed control of inertia for
specializations that are characters only modulo \(\ell^M\).

\paragraph{Releasing the first prime.}
At \(y=0\), the evaluated twist is the original representation.
The same tame argument applies at \(v_0\), because
\(s_{v_0}=0\), \(M\le N\), and
\(\sum_{j<\ell^N}1=\ell^N=0\pmod{\ell^M}\).
Suppose the two Frobenius actions at \(v_0\) agree modulo
\(\ell^M\) with those of \(g_0\) and \(g_0^{-c}=(cg_0c)^{-1}\).
Then the two tie values at \(v_0\) lie in the kernels of
\(\rho(g_0)-I\) and \(\rho(g_0^{-c})-I\).
Dropping the first-prime ties therefore costs at most
\begin{equation}
 \delta_0=
 v_O\det(\rho(g_0)-I)+v_O\det(\rho(g_0^{-c})-I).
 \label{selmer4-first-prime-cost}
\end{equation}
In particular, a bound
\[
 \operatorname{length}_O\mathcal S_{\rm all\ ties}(0)
       \le b_{\rm glob}+b_{\rm loc}
\]
implies
\begin{equation}
 \operatorname{length}_O\mathcal S_{\rm tied}(0)
       \le \beta_{\rm int}:=
          b_{\rm glob}+b_{\rm loc}+\delta_0 .
 \label{selmer4-zero-tied-bound}
\end{equation}
These are the three terms defining \(\beta_T\).
The datum hypotheses make \(\delta_0\) finite.
The cost is derived from the two evaluation maps, rather than
introduced as an unspecified loss.

\begin{checkpointtheorem}[A polynomial with a small value]
\label{selmer4-small-polynomial}
Assume the tied-prime hypotheses above and
\eqref{selmer4-zero-tied-bound}.
Let \(r\) be a positive rational number with \(r\le1\) and
\(D_N(r)\ge M\), and let \(s_0\ge2n|J|\).
There exist a polynomial \(P\in O[X_w:w\in J]\) and a point
\(x^0\) in the integers of a finite extension of \(\mathbb Q_\ell\)
such that
\begin{align}
 v(x^0_w)&\ge r \quad(w\in J),\notag\\
 v(P(x^0))&\le v(\varpi)\beta_{\rm int}+s_0r,
 \label{selmer4-small-polynomial-value}
\end{align}
and, for every finite coefficient extension and every integral
point \(x\),
\begin{equation}
 \operatorname{len}_v\mathcal S(x)\le v(P(x)).
 \label{selmer4-polynomial-bounds-all}
\end{equation}
Here \(\mathcal S(x)\) is the module with the original local
relations and without any auxiliary ties.
\end{checkpointtheorem}

\begin{proof}
Apply Lemma~\ref{selmer4-sharp-minor} to the module with the ties
at \(J\setminus\{v_0\}\), and select a polynomial \(G(X)\) sharp
at the point \(0\).  Thus
\[
 v_O(G(0))
 =\operatorname{length}_O\mathcal S_{\rm tied}(0)
 \le\beta_{\rm int}.
\]
Restrict it to the specified line:
\[
 P_0(Y)=G((a_wY)_w)\in O[Y].
\]
Then
\(v(P_0(0))\le v(\varpi)\beta_{\rm int}\), and
\(P_0\) is nonzero.
It remains a length bound for the tied module at every point
of this line.

There is a \(y\in\overline{\mathbb Q}_\ell\) with \(v(y)=r\)
such that both \(P_0\) and \(P_1\) attain their Gauss valuations:
\[
 v(P_i(y))=w_r(P_i)\quad(i=0,1).
\]
For completeness, choose \(t\) with \(v(t)=r\), substitute
\(Y=tU\), and divide each polynomial by a coefficient of least
valuation.  Its reduction is a nonzero polynomial over
\(\overline{\mathbb F}_\ell\).
Choose a nonzero residue \(u\) outside the finite union of their
root sets and lift it to a unit.  Then \(y=tu\) has the asserted
property.  All coefficients and the chosen algebraic elements lie
in one finite coefficient extension.

Put \(x^0_w=a_wy\).
Choose, again by Lemma~\ref{selmer4-sharp-minor},
a polynomial \(P\) sharp for the untied module
\(\mathcal S(x^0)\).
This \(P\) has coefficients in the original ring \(O\) and gives
\eqref{selmer4-polynomial-bounds-all} at every specialization.
Using \eqref{selmer4-untie}, the bound furnished by \(G\), and
\eqref{selmer4-tie-gauss}, we obtain
\[
 \begin{split}
 v(P(x^0))
 &=\operatorname{len}_v\mathcal S(x^0)\\
 &\le v(P_0(y))+v(P_1(y))\\
 &=w_r(P_0)+w_r(P_1)\\
 &\le v(P_0(0))+s_0r\\
 &\le v(\varpi)\beta_{\rm int}+s_0r .
 \end{split}
\]
Finally \(a_w\in O\), so every coordinate of \(x^0\) has
valuation at least \(r\).
\proofcode{, comparison}{Lean uses \(Nr\ge M\). The exact Gauss valuation
in \eqref{selmer4-geometric-sum} gives the same tame relations at smaller depth.
\src{New/Congruences/Selmer/Line}{387}{exists_boundsSelmer_ellVal_eval_le}}
\end{proof}

At a tuple of \(\ell^N\)-th roots of unity, the matrix module
is exactly the normalized Selmer module of the corresponding
character twist.  Equation~\eqref{selmer4-polynomial-bounds-all}
therefore supplies the finite-level polynomial inequality used
in \eqref{selmer38-divisible-bound}.
The strict threshold in that equation then passes the bound
to the divisible coefficients.

\paragraph{Dependence on the auxiliary exponent.}
The common quotient and the matrix may depend on the characters, on
\(N\), and on the auxiliary primes. Specialization at roots of unity is
uniform in the sizes of the matrices and the degrees of their minors.

For finitely many data, suppose a preceding construction gives,
for every sufficiently large \(N\), a common tied-prime set with
\(|J|\le s\), the short tied-length bounds, and the first
Frobenius congruences used in
\eqref{selmer4-first-prime-cost}.
Choose \(c\ge1\) bounding all ranks and set
\(s_0=2c(1+s)\).
This choice is independent of \(N\) and of the radius \(r\).
For each \(0<r\le1\), choose \(N\) large enough that \(D_N(r)\ge M\).
Theorem~\ref{selmer4-small-polynomial} then gives the polynomials
and the small-value points for all these data, with that same
\(s_0\), and with exactly the original local relations.

This proves the polynomial bound for Selmer lengths from
Theorem~\ref{selmer4-descent-finite-primes}. To control the special
values we use the norm relations of a Stickelberger system.

\subsection{The special-value polynomial from its norm relations}
\label{stick4-section}

The norm relations of a Stickelberger system give a polynomial bound
for its special values.  The existence of the systems, their integrality, and
their identification with the required special values are hypotheses
of this argument; they are not consequences of polynomial
specialization.

Continue to write \(\mathcal O\) for the valuation ring of
\(K=\overline{\mathbb Q}_\ell\), with \(v(\ell)=1\).
For each auxiliary set \(Q\), let \(\mathrm{Cl}_Q^1\) be the group
of norm-one finite ideles modulo principal norm-one ideles and the
integral units congruent to \(1\) at the places in \(Q\).
The only group-ring properties used below are finite support and
evaluation under characters factoring through this quotient.
Suppose that
\[
 \Theta_Q\in\mathcal O[\mathrm{Cl}_Q^1]
\]
are given, together with a continuous unit-valued character
\(\vartheta:G_E\longrightarrow\mathcal O^\times\) and a list
\(e_1,\ldots,e_r\in\mathbb Z\).  For an auxiliary prime \(u\)
of norm \(q_u\), choose a Frobenius element \(\phi_u\), and define
\[
 E_u(a)=\prod_{k=1}^{r}
       (1-aq_u^{-e_k})(1-a^{-1}q_u^{-e_k}).
\]
The required norm relation is
\begin{equation}
 \psi(\Theta_{Q\cup\{u\}})
   =\psi(\Theta_Q)E_u\bigl(\vartheta(\phi_u)\psi(\phi_u)\bigr),
 \label{stick4-norm}
\end{equation}
whenever \(u\notin Q\), the enlarged set is auxiliary, and
\(\psi\) comes from the norm-one torus with modulus \(Q\) and
is trivial above \(\ell\).  This is the exact relation in
\Slink{New/Congruences/Selmer/StickelbergerSystems}{L222-L249}
{the definition of a Stickelberger system}.
Put
\[
 b=\vartheta(g_0),\qquad
 A_0=1(\Theta_\varnothing),\qquad
 \beta=v(A_0)+2r\,v(b-1),
\]
and assume \(b\ne1\) and \(A_0\ne0\).  Thus \(\beta<\infty\).

\paragraph{Specializing the group-ring element.}
Let \(J\) be a nonempty tied auxiliary set, with first prime
\(u_0\), and let
\(h_u:G_E\longrightarrow\mathbb Z/\ell^N\mathbb Z\) be its
characters.  For each class \(c\) occurring in \(\Theta_J\), choose a
finite idele \(a_c'\) such that \(a_c'/\bar a_c'\) represents \(c\),
using Hilbert 90 for finite ideles, and choose a Galois lift
\(g_c\) of \(\operatorname{Art}(a_c')\).
Write \([h_u(g_c)]\) for its representative in
\(\{0,\ldots,\ell^N-1\}\).  If
\(\Theta_J=\sum_c a_c[c]\), define
\begin{equation}
 V_J((X_u)_u)
   =\sum_c a_c\prod_{u\in J}(1+X_u)^{[h_u(g_c)]}.
 \label{stick4-universal}
\end{equation}
This is an integral polynomial.  Before specialization the expression
\(\prod_u(1+X_u)^{[h_u(g)]}\) need not be a character of \(G_E\).
At every tuple \(\zeta_u^{\ell^N}=1\), however, it is exactly
the character \(\psi(g)=\prod_u\zeta_u^{h_u(g)}\).  Consequently
\begin{equation}
 V_J((\zeta_u-1)_u)=\psi(\Theta_J).
 \label{stick4-evaluation}
\end{equation}
The right side is independent of the chosen representatives, since
\(\psi\) factors through \(\mathrm{Cl}_J^1\).  This proves the
specialization formula for the group-ring element.

\begin{checkpointlemma}[A cyclic congruence gives a small-value point]
\label{stick4-congruence-lemma}
Let \(0<\rho\le1\) be rational, and let \(P,R\in\mathcal O[X]\).
Suppose \(j,N\) are nonnegative integers and
\[
 (1+X)^{\ell^N}-1\ \mid\ (1+X)^jP-R,
 \qquad w_\rho(R)<\rho+D_N(\rho).
\]
Then there is \(y\in\mathcal O\), with \(v(y)=\rho\), for which
\[
 v(P(y))=w_\rho(R).
\]
\end{checkpointlemma}

\begin{proof}
Take \(t\) with \(v(t)=\rho\). Divide \(R(tX)\) by a coefficient of
least valuation and choose a unit \(z\) whose residue avoids the roots
of this nonzero reduction in \(\overline{\mathbb F}_\ell\). Then \(y=tz\)
satisfies \(v(R(y))=w_\rho(R)\). By \eqref{selmer4-geometric-sum},
\(v((1+y)^{\ell^N}-1)\ge\rho+D_N(\rho)>v(R(y))\).
The congruence and the fact that \(1+y\) is a unit give
\(v(P(y))=v(R(y))\).
\proofcode{, comparison}{The cyclic Gauss valuation replaces the iterated
lower bound in \rangeref{New/Congruences/Selmer/StickelbergerLine}{L240-L270}{StickelbergerLine}}
\end{proof}

\paragraph{The first-prime value.}
Assume that \(q_{u_0}\equiv1\pmod{\ell^N}\) and that an integer
\(M\) satisfies
\begin{equation}
 \beta+1<M\le N,\qquad
 v(\vartheta(\phi_{u_0})-b)\ge M.
 \label{stick4-first-prime}
\end{equation}
For every integer \(e\), one has
\(v(q_{u_0}^{-e}-1)\ge N\).  If \(r>0\), then
\(v(b-1)<M\), and the ultrametric equality gives
\[
 v(1-\vartheta(\phi_{u_0})q_{u_0}^{-e})=v(b-1),
 \qquad
 v(1-\vartheta(\phi_{u_0})^{-1}q_{u_0}^{-e})=v(b-1).
\]
For the inverse use
\(v(\vartheta(\phi_{u_0})^{-1}-b^{-1})
 =v(\vartheta(\phi_{u_0})-b)\) and
\(v(b^{-1}-1)=v(b-1)\), since both numbers are units.
Relation \eqref{stick4-norm}, at the trivial character, now gives
\begin{equation}
 v(1(\Theta_{\{u_0\}}))\le\beta.
 \label{stick4-singleton}
\end{equation}
The assertion is also immediate when \(r=0\), as the Euler
product is then \(1\).

\paragraph{The one-variable norm relation.}
Assume the tied-prime identities
\[
 h_{u_0}(\phi_u)=1\quad(u\in J\setminus\{u_0\}),
 \qquad q_u\equiv1\pmod{\ell^N}\quad(u\in J).
\]
Let \(P(X)\) be the restriction of \(V_J\) to the coordinate
line \(X_{u_0}=X\), with all other coordinates zero.
Let \(R_0(X)\) be the analogous polynomial for
\(\Theta_{\{u_0\}}\) and the character \(h_{u_0}\).  Then
\(R_0(0)=1(\Theta_{\{u_0\}})\).
For \(u\ne u_0\), put \(\alpha_u=\vartheta(\phi_u)\) and
\[
 R_u(X)=\prod_{a=1}^r
 \bigl(1-\alpha_u q_u^{-e_a}(1+X)\bigr)
 \bigl(1+X-\alpha_u^{-1}q_u^{-e_a}\bigr).
\]
Both coefficients of \(X\) in the paired linear factors are
units.  Multiplicativity of the Gauss valuation gives
\[
 w_\rho(R_u)\le2r\rho.
\]
Moreover, for every nonzero integral \(\zeta\),
\[
 R_u(\zeta-1)=\zeta^r E_u(\alpha_u\zeta).
\]
Set \(R_1=\prod_{u\in J\setminus\{u_0\}}R_u\) and
\(j=r(|J|-1)\).  For any \(\ell^N\)-th root \(\zeta\),
the character \(\zeta^{h_{u_0}}\) is supported at \(u_0\)
and its conjugate.  Applying \eqref{stick4-norm} successively
at the other primes, where its Frobenius value is \(\zeta\),
gives
\[
 \zeta^jP(\zeta-1)=R_0(\zeta-1)R_1(\zeta-1).
\]
The \(\ell^N\) numbers \(\zeta-1\) are the distinct roots of
the monic polynomial \((1+X)^{\ell^N}-1\).  Monic polynomial
division over \(\mathcal O\), followed by the root bound over
\(K\) for the remainder, proves
\begin{equation}
 (1+X)^{\ell^N}-1\ \mid\ (1+X)^jP-R_0R_1.
 \label{stick4-cyclic-congruence}
\end{equation}
This argument is valid over the valuation ring
\(\mathcal O\), although it is not Noetherian; only division
by a monic polynomial has been used.

\begin{checkpointtheorem}[A valuation bound for the special-value polynomial]
\label{stick4-system-bound}
Suppose the preceding system and tied-prime data are given.
Let \(s_0\ge1\), \(\rho>0\) rational, and \(M,N\) be integers
such that
\[
 2r|J|\le s_0,\qquad s_0\rho<1,\qquad
 \beta+1<M\le D_N(\rho),
 \qquad v(\vartheta(\phi_{u_0})-b)\ge M.
\]
There is a point \(y=(y_u)_{u\in J}\) satisfying
\begin{equation}
 v(y_u)\ge\rho\quad(u\in J),\qquad
 v(V_J(y))\le\beta+s_0\rho.
 \label{stick4-small-point}
\end{equation}
At every tuple of \(\ell^N\)-th roots of unity,
\eqref{stick4-evaluation} gives the exact value of the same
Stickelberger element under the specialized character.
\end{checkpointtheorem}

\begin{proof}
The assumptions imply \(0<\rho<1\) and \(M\le N\), so
\eqref{stick4-singleton} applies.  Thus
\[
 w_\rho(R_0)\le v(R_0(0))\le\beta,
 \qquad
 w_\rho(R_1)\le2r(|J|-1)\rho\le s_0\rho.
\]
Consequently
\[
 w_\rho(R_0R_1)\le\beta+s_0\rho
       <\beta+1<M\le D_N(\rho).
\]
Apply Lemma~\ref{stick4-congruence-lemma} to
\eqref{stick4-cyclic-congruence}.  Take the resulting scalar as
the \(u_0\)-coordinate of \(y\), and put every other coordinate
equal to zero.  Their valuations are \(+\infty\), and evaluation
on this line is exactly evaluation of \(P\).  This proves
\eqref{stick4-small-point}.
\proofcode{, formal context}{\rangeref{New/Congruences/Selmer/StickelbergerLine}{L372-L535}{StickelbergerLine},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

For a finite family of systems the same set of tied primes works.
Choose \(M>\max_k(\beta(Y_k)+1)\) first.  Continuity of the
finitely many characters gives one neighborhood of \(g_0\)
on which all the required congruences modulo valuation \(M\)
hold.  Choose \(s_0\) using the uniform bound for \(|J|\) and
the finitely many lengths \(r_k\), then take \(N\) large enough
that \(M\le D_N(\rho)\le N\).  The points \(y_k\) may differ from one
system to another; the subsequent simultaneous specialization
theorem already allows this.  No common small-value point is
assumed at this intermediate stage.

This proves the system-polynomial construction in
\Slink{New/Congruences/Selmer/StickelbergerLine}{L372-L535}
{\texttt{StickelbergerLine}}, including its norm congruence,
the point of small valuation, and evaluation at every torsion
character.  The remaining application-specific input is the
construction of the integral systems \(\Theta_Q\) with
\eqref{stick4-norm} and the prescribed special-value interpretation.

\subsection{The finite primes and their common polynomial}
\label{selmer4-interface-section}

\begin{checkpointtheorem}[Simultaneous twists for finitely many Selmer data]
\label{selmer4-interface-proved}
Fix the finite families and the common element \(g_0\) of the
construction on p.~\pageref{selmer38-interface}.
Assume all the Selmer-datum hypotheses stated at the start of the
subsection on p.~\pageref{selmer4-descent-section}, including
\eqref{selmer4-descent-local-ranks}--\eqref{selmer4-descent-original-terms},
the finiteness of the two determinants in
\eqref{selmer4-first-prime-cost}, and the integral system hypotheses
in \eqref{stick4-norm}, with their stated nonzero base values.
Assume also the displayed residue-field hypothesis at the fixed
torsion level \(M_{\rm tor}\).
Then the three assertions about the auxiliary primes and polynomials
hold.  Consequently the simultaneous character construction above
gives, for every \(m\ge1\) and every \(\epsilon>0\), one twist whose
first \(m\) powers satisfy all the stated Selmer, system-value and
tame-ramification bounds.
\end{checkpointtheorem}

\begin{proof}
Keep \(M_{\rm tor}>b_i+1\) and the initial coefficient ring fixed.
Choose a second integer \(M_1\ge M_{\rm tor}\), with
\(M_1>c_k+1\) for every system.
Only \(M_{\rm tor}\) enters the residue-field condition and the
Selmer descent potential; \(M_1\) is an additional precision for
the system values.
By continuity, choose one neighborhood \(W\) of \(g_0\) such that
for every \(g\in W\), every datum \(i\), and every system \(k\),
\[
 \begin{gathered}
 \rho_i(g)\equiv\rho_i(g_0)\pmod{\ell^{M_{\rm tor}}},\qquad
 \rho_i(g^{-c})\equiv\rho_i(g_0^{-c})
                          \pmod{\ell^{M_{\rm tor}}},\\
 v\bigl(\vartheta_k(g)-\vartheta_k(g_0)\bigr)\ge M_1.
 \end{gathered}
\]
Neither \(M_1\) nor \(W\) depends on the later radius or character depth.

Apply Theorem~\ref{selmer4-descent-finite-primes} at level
\(M_{\rm tor}\).  It gives an integer \(s\), independent of
\(N\), and for every \(N>M_{\rm tor}\) a common tied-prime set
\(J\) with \(|J|\le s\), first Frobenius in \(W\), and
\[
 \operatorname{length}_A\mathcal S_i(J;\ell^{M_{\rm tor}})
       \le G_{T_i}+L_{T_i}.
\]
The two first-Frobenius congruences and
\eqref{selmer4-first-prime-cost} show that the module with ties only
at \(J\setminus\{P_0\}\) has length at most
\[
 \beta(T_i)=G_{T_i}+L_{T_i}
      +v_A\det(\rho_i(g_0)-I)
      +v_A\det(\rho_i(g_0^{-c})-I).
\]
Thus its normalized bound is exactly \(b_i\).

Choose an integer \(c\ge1\) at least every representation rank
and every number of Euler-factor exponents in a system, and put
\[
                    s_0=2c(1+s).
\]
This integer is fixed before the radius \(\rho\) and before \(N\).
For any positive rational \(\rho\) with \(s_0\rho<1\), and every
integer \(N>M_{\rm tor}\) satisfying \(D_N(\rho)\ge M_1\), proceed as follows.
Construct the tied primes at this depth.  The preceding inequalities
give
\[
 2|J|\le s_0,\qquad 2n_i|J|\le s_0,
 \qquad 2r_k|J|\le s_0.
\]
Theorem~\ref{selmer4-small-polynomial}, applied to each datum,
therefore gives \(P_i\) and a point \(x_i\) with
\[
 v(P_i(x_i))\le b_i+s_0\rho,
 \qquad v((x_i)_u)\ge\rho,
\]
and bounds the length of the finite Selmer module at every specialization.
Theorem~\ref{stick4-system-bound}, using \(M=M_1\), gives the
corresponding \(V_k,y_k\), with
\[
 v(V_k(y_k))\le c_k+s_0\rho,
 \qquad v((y_k)_u)\ge\rho.
\]
Equation~\eqref{stick4-evaluation} identifies every torsion evaluation
with the value of the system at that character.  The auxiliary-character construction
supplies all the ramification and norm-one conditions of clause~1.

Finally fix \(m\ge1\) and choose
\(0<\epsilon'<\min\{\epsilon,1\}\).
Choose a positive rational \(\rho\) with
\(s_0\rho\le\epsilon'/2\).
Apply \eqref{selmer38-all-powers} with error \(\epsilon'/2\)
and the fixed finite list of upper bounds \(b_i+1,c_k+1\).
This chooses the character-order exponent \(H\) before \(N\), without
using matrix sizes or polynomial degrees.
Now choose \(N\ge H\), \(N>M_{\rm tor}\), and \(D_N(\rho)\ge M_1\),
and take the primes and polynomials constructed above.
The specialized bounds are at most \(b_i+\epsilon'\) and
\(c_k+\epsilon'\), hence at most the requested bounds with \(\epsilon\).
The strict inequality \(b_i+\epsilon'<M_{\rm tor}\)
permits the torsion-to-divisible comparison
\eqref{selmer38-divisible-bound}.  The ramification calculation
\eqref{selmer38-tame-sum} applies to this same character and all its
first \(m\) powers.
\proofcode{}{\src{New/Congruences/Selmer/Line}{646}{exists_twistPolynomials},
\src{New/Congruences/Selmer/GeneralTheorem}{392}{exists_anticyclotomic_twist}}
\end{proof}

To apply the theorem we need Galois lattices satisfying the stated
local conditions and integral measures interpolating the special
values. We turn first to the measures.

\subsection{Integral measures and special values of twists}
\label{measure4-section}

We construct the systems of Theorem~\ref{stick4-system-bound} from twist
measures. The construction assumes
integrality, a nonzero trivial-character value and special-value
interpolation, and proves the integral group-ring relations and ratio bound.
Corollary~\ref{measure18-positive-point-systems} constructs the systems
at every coefficient prime for \(z\ge2\), and
Corollary~\ref{ep19-all-prime-measures} proves the endpoint case
$z=1$ at every prime.  The geometric families also admit one common
complex normalization integral at all embeddings, by
Corollaries~\ref{measure18-common-scaling} and
\ref{ep19-all-prime-measures}.  These normalizations do not change
the vacuum scalar in the theta-chain height argument.

\paragraph{Interpolation at a fixed modulus.}
Let \(E\) be the CM field, put \(F=E^+\), and write \(c\) for complex conjugation.  The norm-one torus
has adelic points
\[
 T(\mathbb A)=\{u\in\mathbb A_E^\times:u\bar u=1\}.
\]
Fix the isomorphism \(\iota:\mathbb C\xrightarrow{\sim}K=\overline{\mathbb Q}_\ell\) used to define the
avatars.  It is a field isomorphism; no compatibility with the complex absolute value is asserted. Write
\(\mathcal O\) for the valuation ring of \(K\), normalize \(v(\ell)=1\), and put
\[
 v_+(a)=\max\{0,v(a)\},\qquad v(0)=v_+(0)=+\infty.
\]
Thus \(v_+\) is the source's \texttt{ellVal}; on integral elements it agrees with \(v\).

Let \(S_{\mathrm{ch}}\) be the chosen finite places, disjoint from their
conjugates. A \emph{critical pair} \(p=(\nu,z)\) consists of an integer
\(1\le z\le t=5r\) and an automorphic character \(\nu\) of
\(T(\mathbb A)/T(F)\). Its weight at each infinite place \(\sigma\)
is \(-c_\sigma\), with \(c_\sigma\) an integer in \([z,4b]\), and its tame residue
characters are trivial off \(S_{\mathrm{ch}}\). The pair is
\emph{ramified} if its tame character is nontrivial at every chosen
place. In this subsection fix a ramified critical pair.
\leanref{\rangeref{New/Derivatives/Field/ChosenPlaces}{L268-L290}{CriticalPair},
\rangeref{New/Determinant/Twist/FitTwists}{L112-L116}{ramification at the chosen places}}

The finite bad set \(S_0\)
contains the chosen places, their conjugates, the places above \(\ell\), and the other fixed level
places.  A set \(Q\) is auxiliary if its places have prime norm, \(Q\cap\bar Q=\varnothing\), and
\((Q\cup\bar Q)\cap S_0=\varnothing\). Let \(\mathcal T(Q)\) denote the weight-zero tame characters of
\(T(\mathbb A)/T(F)\) with residue characters supported on \(Q\). The modulus \(Q\) is part of the datum:
it need not be the minimal conductor.  Write \(\mathcal T^{\mathrm{prim}}(Q)\) for those with nontrivial
residue character at every place of \(Q\), and put \(NQ=\prod_{u\in Q}q_u\).

For \(\xi\in\mathcal T^{\mathrm{prim}}(Q)\) and \(\delta\in\{1,-1\}\), let
\begin{equation}
 R_{p,\delta}(\xi)=
 \frac{\left|L^{S_{\mathrm{ch}}\cup Q}
             (z,(\nu\xi^\delta)^{-1})\right|}
      {\left|L^{S_{\mathrm{ch}}}(z,\nu^{-1})\right|}.
 \label{measure4-ratio}
\end{equation}
Here \(L\) is the Hecke \(L\)-function after base change to \(E\), and superscript \(S\) means omission
at \(S\cup\bar S\). The untwisted denominator is nonzero.  In the source's totalized division convention,
this nonvanishing also follows by applying the interpolation identity below to the trivial twist and
using \(F_\varnothing(1)\ne0\). The absolute values in \eqref{measure4-ratio} are complex absolute
values; their nonnegative real ratio is subsequently viewed as a complex number and mapped by \(\iota\).

The hypothesis \Slink{New/Congruences/Selmer/ClassSums}{L56-L80} {\texttt{CriticalPair.IsTwistMeasure}}
supplies a finite set \(\mathcal I\subset\mathbb Z_{\ge0}\), an integer \(m\ge0\), and values
\(F_Q(\tau)\) for modulus-labelled tame characters, with the following four properties:
\begin{enumerate}
\item \(F_\varnothing(1)\ne0\).
\item For each \(Q\), there are finitely many points
\(u_{Q,j}\in T(\mathbb A)\) and complex coefficients \(\alpha_{Q,j}\), independent of \(\tau\), such that
 \begin{equation}
 F_Q(\tau)=\sum_j\alpha_{Q,j}\tau(u_{Q,j})
       \qquad(\tau\in\mathcal T(Q)).
 \label{measure4-integral-measure}
 \end{equation}
The coefficients are integral at every prime away from \(NQ\).  In particular, at an auxiliary \(Q\),
\(\iota(\alpha_{Q,j})\in\mathcal O\).
\item If \(u\notin Q\) and \(Q\cup\{u\}\) is auxiliary, then,
for the same underlying character \(\tau\) at the two labelled moduli,
 \begin{equation}
 F_{Q\cup\{u\}}(\tau)
 =F_Q(\tau)\prod_{e\in\mathcal I}
       (1-aq_u^{-e})(1-a^{-1}q_u^{-e}),
 \qquad
 a=(\nu\tau)^E(\varpi_u).
 \label{measure4-complex-norm}
 \end{equation}
Here \(\chi^E(y)=\chi(y/\bar y)\) denotes base change, and \(\varpi_u\) is an idele supported at \(u\)
with uniformizer component there.
\item At every primitive twist,
 \begin{equation}
 F_Q(\xi)=F_\varnothing(1)(NQ)^m
                         R_{p,1}(\xi)^{m+1}.
 \label{measure4-interpolation}
 \end{equation}
\end{enumerate}
It is essential that \eqref{measure4-integral-measure} holds for all characters at one modulus using the
same coefficients and points.  Separate integral expressions depending on the character would not give
the required group-ring element. For the critical pairs in the application the supplied parameters are
\begin{equation}
 (\mathcal I,m,i):=
 \begin{cases}
  (\{0,1\},1,2),&z=1,\\
  (\{z\},0,1),&z\ge2,
 \end{cases}
 \qquad i=m+1.
 \label{measure4-exponents}
\end{equation}
The two constructions are given in \Slink{New/Congruences/Selmer/ClassSums}{L137-L150} {the case
\(z\ge2\)} and \Slink{New/Congruences/Selmer/ClassSums}{L305-L379} {the case \(z=1\) and the combined
existence theorem}.

\paragraph{Avatars and the characters quantified in the norm relation.}
Fix \(\delta\in\{1,-1\}\).  Let \(\vartheta_\delta\) be the \(\ell\)-adic avatar of the algebraic Hecke
character \((\nu^{-\delta})^E\). It is continuous and unramified outside \(S_0\). Its values are units:
the norm of its compact image is a compact subgroup of \(\mathbb R_{>0}\), hence is trivial. For a
weight-zero character \(\tau\), write \(\psi_\tau\) for the avatar of \((\tau^{-1})^E\). Use the
reciprocity convention in which a local uniformizer maps to geometric Frobenius.  The zero infinity type
gives the exact formula, for every finite idele \(y\),
\begin{equation}
 \psi_\tau(\operatorname{Art}(y))
           =\iota\bigl(\tau^E(y)\bigr)^{-1}.
 \label{measure4-inverse-avatar}
\end{equation}
Characters of \(G_E\) in this formula are read on its abelianization.  The usual avatar correction at the
places above \(\ell\) is \(1\) because the infinity type is zero. For \(\vartheta_\delta\), whose
infinity type need not be zero, the corresponding uncorrected formula is used only on local ideles away
from \(\ell\).

A Galois character \(\psi\) comes from \(T\) with modulus \(Q\) and is
trivial above \(\ell\) in the following sense. The character \(\psi\) is locally constant
and there is a finite-idele character \(\eta\), trivial on \(E^\times\), such that
\[
 \psi(\operatorname{Art}(y))=\eta(y/\bar y).
\]
Moreover \(\eta(a)=1\) whenever \(a\) is a unit at all places away from \(\ell\) and \(a_u\equiv1\pmod
u\) for \(u\in Q\); the components above \(\ell\) are unrestricted.  This is the \texttt{IsFromU1}
condition used in the source. In particular the restriction of \(\eta\) to norm-one finite ideles factors
through \(\mathrm{Cl}_Q^1\).
Local constancy on the compact group \(G_E\) gives finite image, so these character values are roots
of unity.  Consequently their evaluations on integral group-ring elements are integral, and \(v_+=v\)
on every system value used in the polynomial construction.

\begin{checkpointlemma}[Realizing the auxiliary character by a tame avatar]
\label{measure4-realize-avatar}
Every \(\psi\) satisfying these conditions is \(\psi_\tau\) for a character \(\tau\in\mathcal T(Q)\).
\end{checkpointlemma}

\begin{proof}
Define \(\mu(u)=\iota^{-1}(\eta(u_f))\) for \(u\in T(\mathbb A)\), where \(u_f\) is its finite component.
This is trivial on \(T(F)\), on the infinite torus, and on the integral norm-one ideles congruent to
\(1\) at \(Q\). It therefore defines a weight-zero tame automorphic character with modulus dividing
\(Q\). Its kernel contains the open tame-level subgroup, so it is continuous.
Finite-idelic Hilbert 90 writes every \(u_f\) as \(y/\bar y\);
thus \(\mu(u)=\iota^{-1}(\psi(\operatorname{Art}(y)))\), and \(\mu\) has finite image because
\(\psi\) does.  Put \(\tau=\mu^{-1}\), retaining the labelled modulus \(Q\).  For every finite idele \(y\),
\[
 \iota\bigl(\tau^E(y)\bigr)^{-1}
   =\eta(y/\bar y)=\psi(\operatorname{Art}(y)).
\]
Formula \eqref{measure4-inverse-avatar} identifies these two Galois characters on Artin images; density
and continuity identify them on \(G_E\). This is the ordinary reciprocity argument in
\Slink{New/Congruences/Selmer/ClassSums}{L420-L476} {the inverse-avatar formula and its converse}.
\proofcode{}{\rangeref{New/Congruences/Selmer/ClassSums}{L420-L476}{ClassSums}}
\end{proof}

\begin{checkpointlemma}[The integral group-ring elements]
\label{measure4-group-ring}
The integral-measure property gives elements \(\Theta_Q\in\mathcal O[\mathrm{Cl}_Q^1]\) such that
\begin{equation}
 A_0:=1(\Theta_\varnothing)=\iota(F_\varnothing(1))\ne0,
 \qquad
 \psi_\tau(\Theta_Q)=\iota(F_Q(\tau^\delta))
 \label{measure4-exact-evaluation}
\end{equation}
whenever \(Q\) is auxiliary and \(\psi_\tau\) satisfies the preceding conditions at modulus \(Q\).
\end{checkpointlemma}

\begin{proof}
For each \(u\in T(\mathbb A)\), finite-idelic Hilbert 90 gives \(y\in\mathbb A_{E,f}^\times\) with
\(y/\bar y=u_f\). One may use local Hilbert 90, choosing unit solutions at almost all places, to obtain
this restricted-product idele. Then \(u/\operatorname{divStar}(y)\) has finite component \(1\), so every
weight-zero tame character satisfies
\[
 \tau(u)=\tau^E(y).
\]
The choice of \(y\) works simultaneously for all such characters, since they are trivial on the infinite
torus. Choose \(y_{Q,j}\) in this way for the points in \eqref{measure4-integral-measure}.  Define
\begin{equation}
 \Theta_Q=\sum_j\iota(\alpha_{Q,j})
      \bigl[\operatorname{divStarClass}_Q
                       (y_{Q,j}^{-\delta})\bigr].
 \label{measure4-theta-definition}
\end{equation}
All coefficients are integral, and the sum is finite. For nonauxiliary \(Q\) set \(\Theta_Q=0\), since
neither the asserted evaluation nor the norm relations concern those moduli.

To evaluate a class represented by \(y/\bar y\), choose any Galois lift of \(\operatorname{Art}(y)\). The
\texttt{IsFromU1} condition proves independence of that choice and of the representative: the value is
precisely the induced character of \(\mathrm{Cl}_Q^1\). Using \eqref{measure4-inverse-avatar} gives
\[
 \begin{split}
 \psi_\tau\!\left(
       \operatorname{divStarClass}_Q(y_{Q,j}^{-\delta})
                   \right)
   &=\iota\bigl(\tau^E(y_{Q,j}^{-\delta})\bigr)^{-1}\\
   &=\iota\bigl(\tau(u_{Q,j})^\delta\bigr).
 \end{split}
\]
Thus evaluation of \eqref{measure4-theta-definition} is \(\iota(F_Q(\tau^\delta))\).  The minus sign in
\(y_{Q,j}^{-\delta}\) is forced by the inverse in the avatar formula.  At the trivial character the same
calculation gives \(A_0=\iota(F_\varnothing(1))\); the measure's nonvanishing property proves
\(A_0\ne0\). In particular \(A_0\) is integral. This reconstructs
\Slink{New/Congruences/Selmer/LValueSystems}{L155-L230} {the finite-idele and group-ring construction}.
\proofcode{}{\rangeref{New/Congruences/Selmer/LValueSystems}{L155-L230}{LValueSystems}}
\end{proof}

\begin{checkpointlemma}[Euler relations and the first inertia element]
\label{measure4-norm-and-inertia}
The data \(\vartheta_\delta,\mathcal I,\Theta_Q\) satisfy the norm relation \eqref{stick4-norm}.  If
\(w\) is a chosen place away from \(\ell\) and \(g_0\) is its tame generator, then
\begin{equation}
 b:=\vartheta_\delta(g_0)\ne1,\qquad
 b^{q_w-1}=1,\qquad v(b-1)\le v(q_w-1).
 \label{measure4-inertia-bound}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Let \(u\notin Q\) with \(Q\cup\{u\}\) auxiliary, and let \(\phi_u\) be arithmetic Frobenius.  For a
character \(\psi\) in the norm relation, use Lemma~\ref{measure4-realize-avatar} to write
\(\psi=\psi_\tau\) with \(\tau\in\mathcal T(Q)\). Both base-change characters are unramified at \(u\),
and \(u\nmid\ell\).  Since arithmetic Frobenius is the inverse of the geometric Artin image of a
uniformizer,
\[
 \vartheta_\delta(\phi_u)
       =\iota(\nu^E(\varpi_u))^\delta,
 \qquad
 \psi_\tau(\phi_u)=\iota(\tau^E(\varpi_u)).
 \]
Consequently, with \(a=(\nu\tau^\delta)^E(\varpi_u)\),
\[
 \vartheta_\delta(\phi_u)\psi_\tau(\phi_u)=\iota(a)^\delta.
 \]
The paired Euler factor \(\prod_{e\in\mathcal I}(1-tq_u^{-e})(1-t^{-1}q_u^{-e})\) is unchanged by
\(t\mapsto t^{-1}\). Applying \(\iota\) to \eqref{measure4-complex-norm} for \(\tau^\delta\), and then
\eqref{measure4-exact-evaluation}, therefore gives exactly \eqref{stick4-norm}. Enlarging the labelled
modulus preserves \texttt{IsFromU1}, so both evaluations are legitimate.

At \(w\), take a local unit whose residue \(\gamma\) generates \(\mathbb F_{q_w}^{\times}\) and whose
local Artin image agrees with \(g_0\) in the abelianization, in the convention used for the tame
generator.  If \(\kappa_w\) is the tame residue character of \(\nu\), then
\[
 b=\iota(\kappa_w(\gamma))^{-\delta}.
 \]
There is no \(\ell\)-adic infinity-type correction because \(w\nmid\ell\), and no contribution from a
chosen conjugate place because \(S_{\mathrm{ch}}\cap\bar S_{\mathrm{ch}}=\varnothing\). The character
\(\kappa_w\) is nontrivial. As \(\gamma\) generates the residue units, its image is nontrivial and its
order divides \(q_w-1\). This proves the first two assertions of \eqref{measure4-inertia-bound}.

For completeness, if \(b\ne1\) and \(b^n=1\), then \(\sum_{k=0}^{n-1}b^k=0\), whence
\[
 n=\sum_{k=0}^{n-1}(1-b^k)
   =(1-b)\sum_{k=1}^{n-1}\sum_{h=0}^{k-1}b^h.
 \]
The second factor is integral since \(b\) is a root of unity.  Therefore \(v(b-1)\le v(n)\). Apply this
with \(n=q_w-1\). The source counterparts are \Slink{New/Congruences/Selmer/LValueSystems}{L93-L153} {the
tame-generator and Frobenius identities} and \Slink{New/Congruences/Selmer/LValueSystems}{L232-L273} {the
root-of-unity bound and the norm relation}.
\proofcode{}{\rangeref{New/Congruences/Selmer/LValueSystems}{L93-L153}{LValueSystems},
\rangeref{New/Congruences/Selmer/LValueSystems}{L232-L273}{LValueSystems}}
\end{proof}

\paragraph{Specialization and cancellation of the base value.}
For a primitive \(\xi\), the character \(\xi^\delta\) remains primitive with the same modulus.  Combining
\eqref{measure4-exact-evaluation} with \eqref{measure4-interpolation} gives the exact identity
\begin{equation}
 \psi_\xi(\Theta_Q)
    =A_0(NQ)^m\iota(R_{p,\delta}(\xi))^i,
 \qquad i=m+1.
 \label{measure4-actual-value}
\end{equation}
Since \(Q\) is auxiliary, \(NQ\) is an \(\ell\)-adic unit.  It follows that
\begin{equation}
 |\psi_\xi(\Theta_Q)|_\ell
       =|A_0|_\ell\,|\iota(R_{p,\delta}(\xi))|_\ell^i.
 \label{measure4-actual-norm}
\end{equation}
For \(z=1\) the exponent is \(2\), and the factor \(NQ\) is removed only from this norm identity; it is
present in the exact identity \eqref{measure4-actual-value}. This is
\Slink{New/Congruences/Selmer/LValueSystems}{L275-L363} {the interpolation and construction of the
system}.

\begin{checkpointlemma}[Cancellation with the truncated valuation]
\label{measure4-cancel}
Suppose \(A\ne0\) is integral, \(i\ge1\), \(C\ge0\), and \( |x|_\ell=|A|_\ell|r|_\ell^i\). If
\[
 v_+(x)\le v(A)+C,
\]
then \(i\,v_+(r)\le C\), and hence \(v_+(r)\le C\).
\end{checkpointlemma}

\begin{proof}
If \(C=+\infty\) the assertion is immediate, so suppose it is finite.  The hypothesis forces \(x\ne0\)
and then \(r\ne0\).  If \(v(r)<0\), the conclusion is immediate because \(v_+(r)=0\). If \(v(r)\ge0\),
the norm identity and integrality of \(A\) give
\[
 v_+(x)=v(x)=v(A)+i\,v(r)=v(A)+i\,v_+(r).
 \]
Subtract the finite number \(v(A)\) from the given bound.  Finally \(i\ge1\). Thus no assumption that the
normalized ratio itself is integral is needed.
\proofcode{, formal context}{\rangeref{New/Congruences/Selmer/LValueSystems}{L275-L363}{LValueSystems},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The special-value bound from the interpolation formula]
\label{measure4-system-ratio}
Assume the twist-measure hypotheses above with the parameters \eqref{measure4-exponents}, and let \(w\) be
a chosen place away from \(\ell\). For each sign \(\delta\), the construction gives an integral
Stickelberger system with first element \(g_0\), base value \(A_0\ne0\), and
\[
 \beta=v(A_0)+2|\mathcal I|\,v(b-1)
       \le v(A_0)+4v(q_w-1).
 \]
For every primitive auxiliary twist \(\xi\) whose inverse avatar satisfies \texttt{IsFromU1}, and every
\(c\ge0\), one has
\begin{equation}
 v_+(\psi_\xi(\Theta_Q))\le\beta+c
 \quad\Longrightarrow\quad
 v_+\bigl(\iota(R_{p,\delta}(\xi))\bigr)
                   \le2v(1-b)+c/i\le4v(q_w-1)+c.
 \label{measure4-ratio-bound}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
The preceding lemmas give each defining property of the system: integrality, continuity and
unramifiedness of \(\vartheta_\delta\), \(b\ne1\), nonzero \(A_0\), and the norm relation for every
quantified character. By \eqref{measure4-exponents}, \(i=|\mathcal I|\) is \(1\)
or \(2\). The local norm identity \eqref{measure4-actual-norm} and
Lemma~\ref{measure4-cancel} give
\(i\,v_+(\iota R_{p,\delta}(\xi))\le2i\,v(1-b)+c\):
the factor \(A_0\) contributes the same valuation on both sides.
Now use \eqref{measure4-inertia-bound}.
\proofcode{}{\rangeref{New/Congruences/Selmer/LValueSystems}{L365-L407}{LValueSystems}.
The code bounds \(v(1-b)\) by \(v(q_w-1)\) and drops the divisor \(i\).
Keeping them gives the first inequality in \eqref{measure4-ratio-bound}}
\end{proof}

Theorem~\ref{measure4-system-ratio}, followed by
Theorem~\ref{stick4-system-bound} and simultaneous specialization,
gives the special-value bound for this measure.
Theorem~\ref{measure17-uniform-criterion} identifies the exact
condition at a fixed coefficient embedding: a Fourier-coefficient lower
bound uniform in the auxiliary modulus.
Corollary~\ref{measure18-positive-point-systems} supplies this
condition at every prime for $z\ge2$, using the theta-lift
distribution and its convergent norm identity.
Corollary~\ref{ep19-all-prime-measures} supplies $z=1$ at every prime,
using the determinant-period comparison proved in
Theorem~\ref{ep19-endpoint}.

\paragraph{The ramified critical values used in the determinant.}
\label{ramified-critical-family}
Write \(N=q_2(s_0)\) for the order of the tame character
\(\chi_{M,w}\) at a chosen old place \(w\)
(Lemma~\ref{rankone16-old-type}). The parameters of
Theorem~\ref{matrix13-selected-types} satisfy \(2^{s_0}5^{s_0}\mid N\)
and \(2m<2^{s_0}\). For \(1\le |D|\le 2m\), the order of
\(\chi_{M,w}^D\) is \(N/\gcd(N,|D|)\), still divisible by both \(2\)
and \(5\). For each \(\ell\), choose \(w\) over an old prime different
from \(\ell\). If the tame character at \(w\) is \(\chi_{M,w}^D\),
then \(b=\iota(\chi_{M,w}^D(\gamma))^{-\delta}\) has this same order
for a generator \(\gamma\) of the residue units, since \(\delta=\pm1\). Hence
\(v_\ell(1-b)=0\) for every coefficient prime by the cyclotomic
unit formula \cite[Ch.~2]{washingtoncyclo}, proved in
Lemma~\ref{selmer13-type-determinants}.

The powers \(D\) in the chain are \(j-i\) for \(1\le i<j\le m\);
the squares of the comparison grid have \(D=i+j+2\) for
\(0\le i,j<m\) by Proposition~\ref{auxturn20-square}.
The three characters in \eqref{eq:local-g20-47} have \(D=j,j,-j\),
respectively, for \(1\le j\le m\), since the carrier and the powers of
\(\upsilon\) are trivial on old residue units, and the twisting
modulus is disjoint from the old level. In that exchange product we
use this estimate for the \(5m\) ramified pairs counted in
\eqref{lift37-hecke-height}. The \(k/2\) main pairs use
\eqref{lift37-main-pair-height}. Include also the endpoint-\(2\) pair
\((\chi_M\upsilon^{-2},2)\) used in testing that estimate. It has old
power \(D=1\), so the same mixed-order argument applies.

In Theorem~\ref{selmer4-interface-proved} include all these ramified
critical pairs in the same finite list as the Selmer data and use error
\(2^{-\ell}\) at \(\iota:\mathbb C\simeq\overline{\mathbb Q}_\ell\).
The resulting one twist \(\theta_\iota\) meets each system's own
threshold \(\beta\) with that error at all its required powers.
Equation~\eqref{measure4-ratio-bound} therefore gives
\(v_+(\iota R_{p,\delta}(\theta_\iota^j))\le 2^{-\ell}/i\), where
\(i=|\mathcal I|\). With global multiplier \(1\), the inverse of each
such ratio family has height at most
\begin{equation}
 C_{\rm crit}=\sum_{\ell\ {\rm prime}}2^{-\ell}\log\ell<1 .
 \label{ramified-critical-height}
\end{equation}
Indeed \(\log n<n-1\) for \(n\ge2\), and
\(\sum_{n\ge2}(n-1)2^{-n}=1\).

For any fixed critical pair ramified at all the chosen old places,
the same specialization gives height at most \(4\log 2+C_{\rm crit}<4\)
when the pair is included in its finite list. Fix \(w_0\mid p_0\)
and \(w_1\mid p_1\) among these places. Use \(w_0\) when
\(\ell\ne p_0\), and \(w_1\) when \(\ell=p_0\). The order of the
tame character at \(w_0\) is independent of the embedding, so it can be
a power of at most one coefficient prime. The use of \(w_1\) contributes
at most one more. At either exception of order \(\ell^a\), the local
term \(2v_\ell(1-b)\log\ell\) equals
\(2\log\ell/\varphi(\ell^a)\le2\log 2\), since
\(\log x/(x-1)\) decreases for \(x>1\).
\leanref{\rangeref{New/Congruences/Selmer/LValueSystems}{L385-L407}{LValueSystems},
\rangeref{New/Congruences/FitTwistsExist}{L377-L399}{FitTwistsExist}.
The mixed order of the old tame character makes its first inertia factor
a unit before the simultaneous specialization}

\subsection{From relation-preserving cocycles to bounded determinants}
\label{fit5-section}

We bound the determinants used to construct the common Ribet polynomial.  Throughout this subsection, $O$ is a discrete valuation
ring, $K$ its fraction field, $\varpi$ a uniformizer, and
$v_O(\varpi)=1$.  Length always means $O$-module length.  In particular,
the length bounds below are not dimensions after reduction modulo
$\varpi$.  The proofs apply to the modules of relations and
cocycles, including their torsion.

\paragraph{A block determinant from its divisible annihilator.}

\begin{checkpointlemma}[The divisible block determinant bound]
\label{fit5-block-det}
Let $A$ be an associative unital $O$-algebra, let
$\psi:A\twoheadrightarrow\operatorname{Mat}_r(O)$ be a surjective
$O$-algebra homomorphism, and let $N\subseteq A^d$ be a left
$A$-submodule.  Define
\[
 Z_N=\left\{(w_j)_{j=1}^d\in((K/O)^r)^d:
       \sum_j\psi(t_j)w_j=0\quad(t\in N)\right\}.
\]
If $\lambda_O(Z_N)<\infty$, there is a matrix $B\in\operatorname{Mat}_d(A)$
whose rows belong to $N$ such that its $dr$ by $dr$ block image satisfies
\[
          v_O\det\psi(B)=\lambda_O(Z_N).
\]
The empty block case has determinant $1$ and length zero.
\end{checkpointlemma}

\begin{proof}
Let $L\subseteq O^{dr}$ be the span of all individual rows of the
horizontal block matrices $(\psi(t_1)\ \cdots\ \psi(t_d))$, for $t\in N$.
Every matrix with $r$ rows in $L$ is the image of an element of $N$.
Indeed, to place a particular row of such an image in row position
$a$, with all other rows zero, multiply $t$ on the left by a lift under
$\psi$ of a suitable matrix unit.  Linear combinations produce any
chosen row of $L$, and summing these constructions produces any
ordered $r$-tuple of rows of $L$.

The ordinary dot product identifies
\[
       Z_N=\operatorname{Hom}_O(O^{dr}/L,K/O).
\]
By the elementary-divisor theorem, a free summand of $O^{dr}/L$
would give a copy of $K/O$ in this dual, of infinite length.  Thus
$L$ has full rank.  If its elementary divisors are
$\varpi^{a_1},\ldots,\varpi^{a_{dr}}$, the quotient and its dual both
have length $\sum_i a_i$.  Choose an $O$-basis of $L$, and group its
$dr$ rows into $d$ groups of $r$.  The preceding matrix-unit argument
lifts each group to a row of a matrix $B$ with rows in $N$.
Its block determinant has valuation $\sum_i a_i$, as required.
\proofcode{, formal context}{\rangeref{Lib/General/Algebra/BlockFittingBound}{L157}{BlockFittingBound},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

This proves the required specialization of
\Slink{Lib/General/Algebra/BlockFittingBound}{L157}
{\texttt{exists\_\allowbreak rows\_\allowbreak addVal\_\allowbreak det\_\allowbreak le\_\allowbreak of\_\allowbreak divisible}}
directly by lattice duality.  In particular there is no extra factor
of $r$ in the bound.

\paragraph{The cocycle module as an annihilator.}
Let $G$ be a group and let $u_x:G\to\operatorname{GL}_n(O)$ be a
finite family.  Write $U(g)=(u_x(g)-1)_x$.  Choose elements
$\gamma_1,\ldots,\gamma_d$ such that the $U(\gamma_i)$ generate
the $O$-span of all $U(g)$, and choose coordinates
\[
             U(g)=\sum_i z_i(g)U(\gamma_i),\qquad z_i(g)\in O.
\]
Such a finite generating subfamily exists because the ambient module
of matrix families is finite over the noetherian ring $O$.
For a finite set $J$, put $R=O[X_j:j\in J]$ and $A=R[G]$.
For $t\in A^d$ write
\[
           \operatorname{rv}(t)=\sum_i t_i(\gamma_i-1).
\]
Let $\mathcal I$ be a left ideal containing the common kernel of the
actions $u_x$, the elements $p(g-1)$, the prescribed ties
\[
 \tau_j-1-X_j\epsilon_j(\phi_j)(\phi_j-1)
\]
(and any second family of such ties), and every
$(g-1)\rho_0$.  Here $p\ne0$, and the $\epsilon_j$ have coefficients
in $O$.  Define the tied-row module
$N=\operatorname{rv}^{-1}(\mathcal I)$.
All assertions in the following lemma concern this module itself.

\begin{checkpointlemma}[Main tied rows and normalized Ribet cocycles]
\label{fit5-main-rows}
Let $\rho:G\to\operatorname{GL}_r(O)$ have full matrix span, and suppose
\[
 \rho(\gamma_*)=\zeta\,1,
       \qquad c_1(\zeta-1)=1\quad(c_1\in O).
\]
For any $a\in G$, take
\[
 n_*=c_1(\gamma_*-1),\qquad
 \rho_0=n_*+(1-n_*)(a-1).
\]
Let $\psi:A\to\operatorname{Mat}_r(O)$ act by $\rho$ and set all
$X_j$ to zero.  The annihilator $Z_N$ in
Lemma~\ref{fit5-block-det} embeds into the module of $\rho$-cocycles
$f:G\to(K/O)^r$ that preserve all $O$-linear relations among the
$U(g)$ and vanish at $\gamma_*$ and all the tied $\tau_j$.
Consequently a length bound $b_0$ for that actual cocycle module gives
a square matrix of tied rows with
\[
                  v_O\det\psi(B_0)\le b_0.
\]
\end{checkpointlemma}

\begin{proof}
Let \(I\) be the augmentation ideal of \(A=R[G]\), the kernel of
\(\sum a_g g\mapsto\sum a_g\). Modulo \(\mathcal I\), the coordinate
identity gives \(g-1=\sum_i z_i(g)(\gamma_i-1)\), since the difference
acts by zero under every \(u_x\). The \(g-1\) generate \(I\) over \(R\),
so the row map induces \(A^d/N\simeq I/(I\cap\mathcal I)\).
Equip \(W=(K/O)^r\) with the \(A\)-action through \(\psi\).
By definition \(Z_N=\operatorname{Hom}_A(A^d/N,W)\).
For such a homomorphism \(\lambda\) put \(f(g)=\lambda(g-1)\), using
the quotient just identified. The identity
\(gh-1=(g-1)+g(h-1)\) proves the cocycle law, and the values at
\(\gamma_i\) recover the original row coordinates. This is the
augmentation-ideal description of derivations
\cite[Ch.~IV, \S2, Exercise~2]{browncohomology}.

Each relation \(\sum_g a_g U(g)=0\) gives
\(\sum_g a_g(g-1)\in I\cap\mathcal I\). The ties give
\(f(\tau_j)=0\) since \(\psi(X_j)=0\). Also
\(\lambda(\rho_0)=c_1 f(\gamma_*)\) since \(\psi(n_*)=1\).
Applying \(\lambda\) to \((\gamma_*-1)\rho_0\in\mathcal I\)
gives \((\zeta-1)c_1f(\gamma_*)=0\), so \(f(\gamma_*)=0\).
The same unit \(\zeta-1\) makes normalized cocycles inject into
cohomology. Finally \(\psi\) is onto by the full matrix span,
and Lemma~\ref{fit5-block-det} gives the determinant bound.
\proofcode{}{\src{New/Congruences/FirstOrder/RibetMatrices}{539}{exists_tiedRows_addVal_det_le}.
The code checks the coordinate rows separately. The augmentation
quotient imposes the same relations on \(g\mapsto g-1\)}
\end{proof}

These are the ordinary algebraic arguments in
\Slink{New/Congruences/FirstOrder/RibetMatrices}{L539}
{\texttt{exists\_\allowbreak tiedRows\_\allowbreak addVal\_\allowbreak det\_\allowbreak le}}.
Theorem~\ref{matrix13-selected-types} verifies the scalar and
full-matrix-span hypotheses for every stable lattice whose rational
representation has the selected tame type at a level prime different
from the coefficient prime.  The representation on the main summand and these structural
properties are supplied in Theorem~\ref{assembly15-main-selmer}.
The rank-one rows and full ambient family are supplied in
Theorems~\ref{rankone16-selmer} and \ref{assembly16-ambient-family}.

\paragraph{The lattice generated by the matrix differences.}
\begin{checkpointlemma}[Ribet cocycles as equivariant maps]
\label{fit5-graph}
Let \(M=\prod_x\operatorname{Mat}_n(O)\) with the action by left
multiplication by the \(u_x\), and let \(I=\sum_{g\in G}O\,U(g)\).
For any \(O[G]\)-module \(A\), evaluation on \(U(g)\) identifies
\(\operatorname{Hom}_{O[G]}(I,A)\) with the cocycles \(G\to A\)
preserving the \(O\)-linear relations among the \(U(g)\).
If \(O\) is the ring of integers of a finite extension of
\(\mathbb Q_\ell\), \(G\) is profinite and the \(u_x\) are continuous,
then every such cocycle with values in \((K/O)^r\) has finite image
and is continuous. It vanishes wherever all \(u_x(g)=1\).
\end{checkpointlemma}

\begin{proof}
Since \(hU(g)=U(hg)-U(h)\), the lattice \(I\) is \(G\)-stable.
Preservation of relations says precisely that the assignment
\(U(g)\mapsto f(g)\) defines an \(O\)-linear map on \(I\). The same
identity makes equivariance equivalent to the cocycle identity.
For \(A=(K/O)^r\) the image of the finitely generated \(I\) is finite
and killed by a power of the uniformizer. The lattice topology on \(I\)
is induced from \(M\), by elementary divisors. Thus the linear map
is continuous on \(I\), and its composite with \(U\) is continuous
and zero on \(U^{-1}(0)\).
\proofcode{, comparison}{Lean extends the map to a graph at each depth in
\src{New/Congruences/LocalLoss/Basic}{394}{ribetCocycles.exists_graph_subrepresentation}.
Here equivariant maps on \(I\) describe the cocycles at every depth}
\end{proof}

At an auxiliary place of residue characteristic different
from $\ell$, if $\rho$ is unramified, the restriction of $f$ to inertia
is a homomorphism to a finite $\ell$-group.  It kills wild inertia and
the prime-to-$\ell$ tame factors.  Vanishing at a generator of the tame
pro-$\ell$ factor therefore makes it unramified at that place.
The same argument applies at the conjugate place.  Thus the tied tame
conditions remove the auxiliary ramification from these actual
continuous cocycles.

\begin{checkpointlemma}[The main cocycle length from local defects]
\label{fit5-main-selmer-bound}
Let $O$ be the ring of integers of a finite extension of
$\mathbb Q_\ell$, and use the preceding normalization and tame
conditions for continuous $u_x$ on the profinite Galois group.
Use the crystalline local conditions defined by the fixed homogeneous
matrix relations in \eqref{local8-crystalline-relations}, as in
\hyperref[selmer38-interface]{the Selmer conditions}.
For each
$m\ge1$ let $Z_m$ be the resulting relation-preserving cocycles
with values in $(O/\ell^m)^r$.  Suppose the local conditions above
$\ell$ give a map
\[
              Z_m\longrightarrow\bigoplus_{v\mid\ell}D_{v,m},
\]
whose kernel consists of cocycles satisfying the original crystalline
Selmer condition, and suppose
\[
 \lambda_O(D_{v,m})\le\Delta_v,
       \qquad \sum_{v\mid\ell}\Delta_v<\infty,
\]
uniformly in $m$.  Suppose that normalized crystalline Selmer classes
in $(K/O)^r$ have length at most $s_T<\infty$.
For tied rows with \(p=\ell^\nu\), \(\nu\ge1\), it suffices to assume
the finite-level local hypotheses at \(m=\nu\) to bound \(\lambda_O(Z_N)\).
Under the uniform hypotheses the whole divisible-coefficient cocycle
module of Lemma~\ref{fit5-main-rows} has the same upper bound
\[
                      b_0=\sum_{v\mid\ell}\Delta_v+s_T.
\]
\end{checkpointlemma}

\begin{proof}
Lemma~\ref{fit5-graph} gives continuous cocycles, and the tame
vanishing conditions remove the added primes.  The kernel of the
displayed local map therefore lies in the original finite-level
Selmer module.  Its map to the divisible Selmer group is injective
on normalized cocycles: if the image is a coboundary, evaluating at
$\gamma_*$ and using the unit $\zeta-1$ makes that coboundary zero.
Corollary~\ref{local8-coefficient-compatibility} proves that these
finite and divisible local relation conditions are preserved and
reflected by the natural coefficient inclusions.  Hence
\[
        \lambda_O(Z_m)\le\sum_{v\mid\ell}\Delta_v+s_T.
\]
For each standard row vector \(e_i\),
\(\operatorname{rv}(pe_i)=p(\gamma_i-1)\in\mathcal I\), hence
\(pe_i\in N\). When \(p=\ell^\nu\), every coordinate of \(Z_N\)
lies in \((K/O)^r[\ell^\nu]\). The injection of
Lemma~\ref{fit5-main-rows} thus factors through \(Z_\nu\), using
\(O/\ell^\nu\simeq(K/O)[\ell^\nu]\). Its bound at this single level
suffices for the determinant. For the general divisible module,
Lemma~\ref{fit5-graph} puts each finite set of cocycles in some
\(Z_m\); the same uniform length bound passes to their union.
\proofcode{}{\rangeref{New/Congruences/FirstOrder/RibetElement}{L200-L223}{RibetElement},
\rangeref{New/Congruences/FirstOrder/RibetMatrices}{L471-L486}{RibetMatrices}.
The divisible bound treats every depth. In the determinant calculation
the tied ideal annihilates the row coordinates at the prescribed depth}
\end{proof}

This is the length comparison in
\Slink{New/Congruences/FirstOrder/RibetElement}{L214}
{\texttt{exists\_\allowbreak length\_\allowbreak le\_\allowbreak loss\_\allowbreak add\_\allowbreak crystallineSelmerLength}}.
For specified local classes containing the restrictions of the
actual representations, Theorem~\ref{local8-local-comparison} supplies
these comparison maps by taking the quotients by the local relation
conditions.  Corollary~\ref{local8-global-comparison} bounds their
total colength by the sum of the dual cup-product defects.
Theorem~\ref{assembly13-local-budgets} verifies the chart, window,
sign and sparsity conditions for the constructed data and proves
the one-place bounds from the supplied rational representations
and their Hodge--Tate and local type compatibilities.
Corollary~\ref{assembly15-main-local-budgets} applies these
estimates to the rows from the main summand.  Corollary
\ref{assembly16-local-allowance} supplies the required class
membership and the same allowance for the full ambient family.
Continuity and unramifiedness away from $\ell$ alone do not imply
the crystalline local condition.

\subsection{The triangular Fitting argument for the character blocks}
\label{fit5-triangle-section}

Here $R=O[X_j:j\in J]$, where $J$ is finite and ordered, and $S$ is
a finite set of elements of $G$.  Fix an $O$-linear map
$\Phi:O^n\to R^S$ and vectors $z(g)\in O^n$ for $g\in G$.
For an $R$-submodule $N\subseteq R^S$ with
$\Phi(pO^n)\subseteq N$, $p\ne0$, put
\[
 \mathcal Z_N=\{\Psi\circ z:\Psi\in\operatorname{Hom}_O(O^n,O/p),
                                      \ \Psi(\Phi^{-1}N)=0\}.
\]
This is a finite-length module of functions even when $G$ is
infinite: it is an image of a submodule of $(O/p)^n$.
Write $\operatorname{Fit}(N)$ for the ideal generated by determinants
of square matrices whose rows belong to $N$, equivalently
$\operatorname{Fitt}_0(R^S/N)$.

\paragraph{The change in length on adding a relation.}
If $qv\in N$ for $q\in R$ and $v\in R^S$, then
\begin{equation}
 q\operatorname{Fit}(N+Rv)\subseteq\operatorname{Fit}(N).
 \label{fit5-one-row-cost}
\end{equation}
Indeed, expand a determinant of rows $n_i+a_iv$ multilinearly.
Terms with two rows proportional to $v$ vanish.  In a term with one
such row, multiplying by $q$ puts that row into $N$; in a term with
none, multiplying any row by $q$ does the same.  When $S$ is empty
both Fitting ideals are $R$, and the assertion is immediate.

\begin{checkpointlemma}[Relative duality and the Fitting ideal]
\label{fit5-relative-duality}
For any $O$-submodule $V$ of the functions $G\to O/p$, there are
$e\in O\setminus\{0\}$ and an $R$-submodule $K\supseteq N$ such that
\begin{align*}
 v_O(e)&\le\lambda_O\bigl(\mathcal Z_N/(\mathcal Z_N\cap V)\bigr),\\
 e\operatorname{Fit}(K)&\subseteq\operatorname{Fit}(N),
\end{align*}
and $K$ contains $\Phi(v)$ whenever every linear
$\Psi:O^n\to O/p$ with $\Psi\circ z\in V$ kills $v$.
The last condition ranges over all such $\Psi$, not just those
annihilating $\Phi^{-1}N$.
\end{checkpointlemma}

\begin{proof}
Write \(D=O^n/\Phi^{-1}N\) and \(D^*=\operatorname{Hom}_O(D,O/p)\).
Evaluation identifies \(D=(D^*)^*\), and this dual preserves length.
On a cyclic summand \(O/\varpi^a\) the dual is
\((O/p)[\varpi^a]\simeq O/\varpi^a\), with a generator pairing of
annihilator \((\varpi^a)\). Take direct sums of these pairings.
The map \(D^*\to\mathcal Z_N/(\mathcal Z_N\cap V)\),
\(\Psi\mapsto[\Psi\circ z]\), is onto. Write \(J\) for its kernel.
The annihilator \(H\subseteq D\) of \(J\) is then the dual of
\(D^*/J\), so the sum of the valuations equals its length.

Choose lifts \(x_i\in O^n\) of generators of the cyclic summands
\(O/\varpi^{a_i}\) of \(H\) and set \(K=N+\sum_iR\Phi(x_i)\).
Every \(v\) in the assertion is killed by all the functionals in \(J\),
so its class belongs to \(H\) and \(\Phi(v)\in K\).
Since \(\varpi^{a_i}\Phi(x_i)\in N\), successive applications of
\eqref{fit5-one-row-cost} give
\(\varpi^{\sum_i a_i}\operatorname{Fit}(K)\subseteq\operatorname{Fit}(N)\).
The scalar has valuation \(\sum_i a_i=\lambda_O(H)\). An empty sum
gives \(K=N\) and the scalar \(1\).
\proofcode{}{The determinant inclusion is
\src{Lib/General/Algebra/FittingIdealsAndLengths}{516}{fittingIdeal.mul_mem_of_smul_mem}.
The formal proof of
\src{Lib/General/Algebra/FittingIdealsAndLengths}{680}{fittingIdeal.exists_addVal_le_relLength}
adjoins one row at a time by Noetherian induction}
\end{proof}

The proof also explains why no independence assumption on the
functions $z(g)$ is required.  It is the relative length of their
image, not the length of the entire space of linear forms, that bounds
the contribution of the extra relations.  This reconstructs
\Slink{Lib/General/Algebra/FittingIdealsAndLengths}{L680}
{\texttt{fittingIdeal.exists\_\allowbreak addVal\_\allowbreak le\_\allowbreak relLength}}.

\begin{checkpointlemma}[Constant term of a Fitting element]
\label{fit5-constant-term}
Let $T\subseteq R^S$ contain $\Phi(pO^n)$ and satisfy
\[
                       \Phi(z(g))-e_g\in T\quad(g\in S).
\]
Put $\mathfrak m_X=(X_j:j\in J)$ and $T_0=T+\mathfrak m_XR^S$.
For $C\in O\setminus\{0\}$ there is $d\in\operatorname{Fit}(T)$ with
\[
 v_O(d(0))\le
 \lambda_O(\mathcal Z_{T_0}/\mathcal Z_{T_0}[C])+|S|v_O(C).
\]
\end{checkpointlemma}

\begin{proof}
At \(X=0\) let \(A=(R^S/T)\otimes_R O\). The map
\(O^n\to A\) induced by \(\Phi\) sends \(z(g)\) to \(e_g\) for
\(g\in S\), so it is onto with kernel \(\Phi^{-1}T_0\). In particular
\(pA=0\). Composition with \(g\mapsto\Phi(z(g))\bmod T_0\)
identifies \(\operatorname{Hom}_O(A,O/p)\) with \(\mathcal Z_{T_0}\).
Surjectivity follows from the definition of \(\mathcal Z_{T_0}\),
and the values on \(S\) determine the functional.

As in Lemma~\ref{selmer4-sharp-minor}, specializing the presentation
minors gives the zeroth Fitting ideal of \(A\)
\cite[Lemma~15.8.4]{stacksfit}. Over the discrete valuation ring \(O\)
its valuation is \(\lambda_O(A)=\lambda_O(\mathcal Z_{T_0})\), by
the elementary divisors and \(pA=0\). Evaluation at zero is surjective
on the coefficient ring, so a generator of this ideal is \(d(0)\) for
some \(d\in\operatorname{Fit}(T)\).
There are at most \(|S|\) cyclic summands. Each contributes at most
\(v_O(C)\) to the length of \(\mathcal Z_{T_0}[C]\), giving the inequality.
\proofcode{}{Lean adjoins the relations \(Ce_g\) before taking constant
terms in \src{New/Congruences/FirstOrder/FittingBlock}{65}{exists_mem_fittingIdeal_addVal_constantCoeff_le}.
Here specialization gives the least possible valuation directly}
\end{proof}

\paragraph{Triangular relations on the character summands.}
Fix maps $\tau,\tau',\phi,\phi':J\to G$, a subset $I\subseteq J$,
$C\ne0$, and a nonnegative integer $b$.  Say that $\mathcal Z_N$
has triangular cost $(I,C,b)$ if there is a set $L\subseteq G$
such that, for
$Z_0=\{f\in\mathcal Z_N:f|_L=0\}$, the following hold.
For $j\in I$, if $f\in Z_0$ satisfies
\[
 f(\tau_i)=f(\tau'_i)\ (i<j),\qquad
 f(\phi_i)=f(\phi'_i)\ (i<j,\ i\in I),
\]
then $C(f(\tau_j)-f(\tau'_j))=0$.
Moreover, for every submodule $Z_1\subseteq Z_0$ whose functions
vanish at every $\tau_j,\tau'_j$ and agree at $\phi_j,\phi'_j$
for $j\in I$, one has
\begin{equation}
 \lambda_O(\mathcal Z_N/Z_0)+\lambda_O(Z_1/Z_1[C])\le b.
 \label{fit5-triangle-cost}
\end{equation}
This is the condition \texttt{HasTriangleCost} in
Lean. Theorem~\ref{triangle5-uniform-triangle} chooses auxiliary primes
and inertia and Frobenius elements successively. Together with the
local and odd-class bounds, they give the length inequality above.

\begin{checkpointtheorem}[The triangular Fitting bound]
\label{fit5-triangle-fitting}
Suppose $\Phi(pO^n)\subseteq N$, $p\ne0$, and
\[
 \Phi(z(g))-e_g\in N\quad(g\in S),
\]
and suppose the two ties hold for every $j\in J$:
\[
 \Phi(z(\tau_j))-X_j\Phi(z(\phi_j))\in N,
 \qquad
 \Phi(z(\tau'_j))-X_j\Phi(z(\phi'_j))\in N.
\]
Assume that for every $j\in I$ and $i<j$, either $i\in I$ or
$X_iR^S\subseteq N$.  If $\mathcal Z_N$ has triangular cost
$(I,C,b)$, then there is $F\in R$ with
\begin{equation}
 F\prod_{j\in I}X_j\in\operatorname{Fit}(N),
       \qquad v_O(F(0))\le b+(|I|+|S|)v_O(C).
 \label{fit5-triangle-conclusion}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Apply Lemma~\ref{fit5-relative-duality} with $V$ the functions
vanishing on $L$.  It gives $K\supseteq N$ and $e$ with
\[
 e\operatorname{Fit}(K)\subseteq\operatorname{Fit}(N),
       \qquad v_O(e)\le\lambda_O(\mathcal Z_N/Z_0).
\]
For $g\in L$, the membership conclusion gives $\Phi(z(g))\in K$.
Consequently every $\mathcal Z_{K'}$, for $K'\supseteq K$, lies in
$Z_0$.

For $j\in I$ in increasing order, adjoin the vector
$v_j=\Phi(z(\phi_j)-z(\phi'_j))$.  Let $T'$ be the module before
the $j$th addition.  For each $i<j$, either $v_i$ has already been
adjoined, or $X_iR^S\subseteq N$.  Hence $X_iv_i\in T'$ in both
cases.  Subtracting the two ties gives
$\Phi(z(\tau_i)-z(\tau'_i))\in T'$.
Every linear form killing $\Phi^{-1}T'$ therefore gives a function
in $Z_0$ satisfying all the preceding equalities in the triangular
hypothesis.  That hypothesis and finite-module duality imply
\[
             C\Phi(z(\tau_j)-z(\tau'_j))\in T'.
\]
Subtracting $C$ times the difference of the ties shows
$CX_jv_j\in T'$.  Equation~\eqref{fit5-one-row-cost} proves that
adjoining $v_j$ costs exactly the factor $CX_j$.
After all additions, the resulting module $T\supseteq K$ satisfies
\[
 C^{|I|}\left(\prod_{j\in I}X_j\right)
                 \operatorname{Fit}(T)\subseteq\operatorname{Fit}(K).
\]

Set $T_0=T+\mathfrak m_XR^S$.  The ties imply that every function in
$\mathcal Z_{T_0}$ vanishes at every $\tau_j,\tau'_j$, and the
adjoined $v_j$ imply agreement at $\phi_j,\phi'_j$ for $j\in I$.
This module is contained in $Z_0$, so
\eqref{fit5-triangle-cost} applies to $Z_1=\mathcal Z_{T_0}$.
Lemma~\ref{fit5-constant-term} gives $d\in\operatorname{Fit}(T)$ with
\[
 v_O(d(0))\le\lambda_O(Z_1/Z_1[C])+|S|v_O(C).
\]
Take $F=eC^{|I|}d$.  The two Fitting inclusions give the first
assertion of \eqref{fit5-triangle-conclusion}, and the two relative
lengths add to at most $b$, giving the second.  This proves the
theorem without changing the finite coefficient module $O/p$.
\proofcode{, formal context}{\rangeref{New/Congruences/FirstOrder/FittingBlock}{L137}{FittingBlock},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

This proves
\Slink{New/Congruences/FirstOrder/FittingBlock}{L137}
{\texttt{exists\_\allowbreak mul\_\allowbreak prod\_\allowbreak X\_\allowbreak mem\_\allowbreak fittingIdeal}}.
The factors $|I|v_O(C)$ and $|S|v_O(C)$ have different origins:
the first bounds the loss from the triangular relations, and the second
bounds the loss from the final constant-term determinant.  They will both be retained in the
common Ribet valuation bound below.

\subsection{Constructing the local first-order operator}
\label{first5-section}

We now construct the operator in \eqref{ribet4-oneplace-relations}.
The spherical chain pairing follows from the classification of the
spherical unitary dual and the Jacquet module at the line parahoric.
The other local input, parahoric local--global compatibility for the
automorphic representations in this construction, is supplied by
Theorem~\ref{assembly16-ambient-family}.

Fix one auxiliary place, of residue field \(k\) and order \(q\), and let
\(n\ge1\) be the representation rank.  Put
\[
 M=\ell^\nu,\qquad M\mid q-1.
\]
Here \(\mathcal O\) is the ring of integers in
\(\overline{\mathbb Q}_\ell\), viewed through \(\iota^{-1}\) as
scalars on the complex automorphic forms.  Let \(\mathcal E\) be their
ring of integral endomorphisms at the fixed principal auxiliary level.
Congruences in this subsection are modulo \(M\mathcal E\).  The ring \(\mathcal E\) is torsion
free as an abelian group, since it is a subring of a complex
endomorphism algebra.

Write \(\Gamma=\operatorname{GL}_n(k)\), let \(P\) be the stabilizer
of the first coordinate line, and write \(\rho\) for its action by
integral operators.  Choose a generator \(z\) of \(k^\times\) and the
homomorphism \(\log_z:k^\times\to\mathbb Z/M\mathbb Z\) taking
\(z\) to \(1\).  It exists because \(M\mid q-1\).  Put
\[
 \alpha(p)=\log_z(p_{11}),\qquad
 \beta(g)=\log_z\det g,
 \qquad d=\operatorname{diag}(z,1,\ldots,1).
\]
Then \(\beta(d)=1\).  Fix representatives \(r\) for the left cosets
\(\Gamma/P\), and put
\[
 C=\sum_r\rho(r),\quad C^\vee=\sum_r\rho(r^{-1}),\quad
 N_P=\sum_{p\in P}\rho(p),\quad N_\Gamma=\sum_{g\in\Gamma}\rho(g).
\]
For an integral weight \(f:\mathbb Z/M\mathbb Z\to\mathbb Z\), define
\[
 L_P(f)=\sum_{p\in P}f(\alpha(p))\rho(p),\qquad
 L_\Gamma(f)=\sum_{g\in\Gamma}f(\beta(g))\rho(g).
\]
Let \(\lambda:\mathbb Z/M\mathbb Z\to\mathbb Z\) be any lift of
residue classes.  Taking representatives of least absolute value gives
the source's \texttt{valMinAbs}; no special property of that choice is
needed in the congruences below.

\begin{checkpointlemma}[Transfer of the first entry]
\label{first5-transfer}
The transfer to \(\Gamma\) of the character
\(p\mapsto p_{11}\) of \(P\) is \(\det\).  Consequently the transfer
of \(\alpha\) is \(\beta\).
\end{checkpointlemma}

\begin{proof}
Identify \(\Gamma/P\) with the lines in \(k^n\). The transfer formula
\cite[Ch.~VI, \S7, proof of Lemma~7.7]{neukirch} groups its factors by
orbits of \(g\) on these lines. An orbit of length \(a\) contributes the
eigenvalue of \(g^a\) on its representative line. For
\(g=\operatorname{diag}(x,1,\ldots,1)\) the first line contributes \(x\).
Every other line has a nonzero fixed coordinate outside the first, so
its orbit contributes \(1\). Conjugacy gives the answer at every
one-entry diagonal matrix. Both characters kill the transvections,
whose orders are powers of the residue characteristic whereas
\(|k^\times|=q-1\). Diagonals and transvections generate \(\Gamma\) by
row reduction, proving the equality. Compose with \(\log_z\) to obtain
the assertion for \(\alpha\).
\proofcode{}{\rangeref{New/Congruences/FirstOrder/TiedTraces}{L130}{TiedTraces}, 
\src{New/Congruences/FirstOrder/OnePrime}{532}{transfer_comp_firstEntry}. The specialization to the tame character follows from the transfer of the first entry. Here the orbit formula computes that transfer on the lines of \(k^n\)}
\end{proof}

\begin{checkpointlemma}[Logarithms of finite-group norms]
\label{first5-log-norm}
The following congruences hold modulo \(M\mathcal E\):
\begin{equation}
 C L_P(\lambda)C^\vee\equiv L_\Gamma(\lambda),\qquad
 (\rho(d)-1)L_\Gamma(\lambda)\equiv-N_\Gamma.
 \label{first5-log-identities}
\end{equation}
If an additive map \(B:\mathbb Z^{\mathbb Z/M\mathbb Z}\to\mathcal E\)
satisfies
\begin{equation}
 B(f)\rho(p)=B\bigl(f(\,\cdot-\alpha(p))\bigr)\qquad(p\in P),
 \label{first5-B-shift}
\end{equation}
then for each \(g\in\Gamma\) there is \(R_g\in\mathcal E\) such that
\begin{equation}
 B(\lambda)C^\vee(\rho(g)-1)\equiv B(1)R_g
                         \pmod{M\mathcal E}.
 \label{first5-right-difference}
\end{equation}
\end{checkpointlemma}

\begin{proof}
For each representative \(r\), write \(gr=r' p_{g,r}\) with
\(p_{g,r}\in P\).  In the formal group-algebra expansion of
\(C L_P(\lambda)C^\vee\), the coefficient of \(g\) is
\(\sum_r\lambda(\alpha(p_{g,r}))\).  Modulo \(M\) this is the
transfer of \(\alpha\) at \(g\), hence \(\beta(g)\), by
Lemma~\ref{first5-transfer}.  This proves the first congruence.
Multiplication of a weighted norm by \(\rho(g)\), on either side,
replaces its weight \(f(x)\) by \(f(x-\beta(g))\).
Since \(\lambda(x-1)-\lambda(x)\equiv-1\pmod M\), the second
congruence follows.

Right multiplication of \(C^\vee\) by \(\rho(g)\) gives
\[
 C^\vee\rho(g)=\sum_r\rho(p_{g,r})\rho(r^{-1}),
\]
because \(r'\) runs through the same representatives.  The shift
identity and
\(\lambda(x-y)-\lambda(x)\equiv-\lambda(y)\pmod M\)
therefore give \eqref{first5-right-difference} with
\[
              R_g=-\sum_r\lambda(\alpha(p_{g,r}))\rho(r^{-1}).
\]
All coefficients are integers.  For every additive map on integral
weights, weights congruent modulo \(M\) have images congruent modulo
\(M\mathcal E\), since their difference is \(M\) times an integral
weight.  This justifies each reduction used above.
\proofcode{, formal context}{\rangeref{New/Congruences/FirstOrder/TiedTraces}{L70-L112}{TiedTraces},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\paragraph{Local compatibility and the resulting matrix relation.}
Let \(\phi,\gamma\) be the geometric Frobenius and tame-inertia
elements at this place, with the chosen local Artin convention.
Use the matching local choice: a uniformizer \(\varpi\) and a unit
\(u\) whose reciprocity symbols are the classes of \(\phi\) and
\(\gamma\) in the abelianized decomposition group, with residue
\(z\) and \(\log_z(z)=1\).  The residue is primitive for a tame
generator; the logarithm then exists because \(M\mid q-1\).
The uniformizer can be adjusted by a unit to match the chosen
Frobenius class.  These are precisely the local reciprocity choices
in \Slink{New/Congruences/FirstOrder/TiedTraces}{L70-L112}
{\texttt{LocalChoice}}.  This fixes the sign of both the tame
character and the Hecke normalization.  On a Hecke
system \(x\), write \(F_x=N_x(\phi)\), \(T_x=N_x(\gamma)\), and
\(M_x(g)=N_x(g)\); in formulas on forms these matrices and scalars
are transported by \(\iota^{-1}\).  The representation \(N_x\) is
the prescribed twist of the attached representation, by a character
trivial at \(\gamma\).  Write \(F=E_v\) for the local field, and
also write \(\rho\) for the full local translation representation on
the ambient forms.  Let \(U\) be the pro-unipotent Iwahori Hecke
operator of \(\operatorname{diag}(\varpi,1,\ldots,1)\), with counting
normalization, and let \(\widetilde U=a(\phi)U\) be its prescribed
scalar normalization.

We use two local compatibility statements on the actual projections.
If the system \(x\) contains a determinant type \(\psi\circ\beta\),
then \(T_x=\psi(1)I\), including the trivial character. If
\(\psi\ne1\) and its line type \(\psi\circ\alpha\) occurs, decompose
that projection into automorphic constituents over characteristic zero.
On each such constituent there is a scalar \(u\) with
\begin{equation}
       \widetilde U y=u y,\qquad (F_x-uI)(T_x-I)=0 .
 \label{first5-compatibility-input}
\end{equation}
Indeed, after transport by \(\iota\), the unique ramified inertia
line has the same normalized Frobenius eigenvalue as the Hecke
operator on the line type (Lemmas~\ref{parahoric15-line-hecke}
and~\ref{parahoric15-normalizer}). The twist is unramified there.
For each constituent of the projection, Theorem~\ref{assembly16-ambient-family}
identifies its semisimple attached representation with \(N_x\)
after the prescribed normalization. This uses local compatibility
only on a nonzero projection. The actual ranks are at least two;
in rank one the line and determinant types coincide and local
reciprocity gives the same identity.

For \(p\in\mathcal O[X]\), regard the following scalar functions
as integral Hecke operators, as in the existing Hecke--Galois setup:
\[
 s_{p,g}(x)=\operatorname{tr}(p(F_x)M_x(g)),\qquad
 t_{p,g}(x)=\operatorname{tr}(p(F_x)(T_x-I)M_x(g)),
 \qquad t_g=t_{1,g}.
\]
The membership in the integral Hecke algebra follows by expanding
the polynomials into traces of group elements.  Theorem
\ref{hecke14-global-coefficients} and Corollary
\ref{hecke14-operators} prove the required characteristic-coefficient
and tied-trace membership from the finite integral Hecke lattice
and rational Frobenius attachment.  No matrix representation over
the Hecke algebra is inferred from those traces.

\begin{checkpointlemma}[The trace identities on the two types]
\label{first5-trace-dictionary}
On the line-type space for \(\psi\circ\alpha\), if \(\psi\ne1\), then
\begin{equation}
                 t_{p,g}(x)y=t_g(x)p(\widetilde U)y.
 \label{first5-line-dictionary}
\end{equation}
For every integral weight \(f\), on the full level space one has
\begin{equation}
 L_\Gamma(f)t_{p,g}
       =(\rho(d)-1)L_\Gamma(f)s_{p,g},
 \qquad N_\Gamma t_g=0.
 \label{first5-det-dictionary}
\end{equation}
\end{checkpointlemma}

\begin{proof}
On each constituent in the line-type projection,
\eqref{first5-compatibility-input} gives
\(p(F_x)(T_x-I)=p(u)(T_x-I)\), and
\(p(\widetilde U)\) acts by \(p(u)\).
Multiplying the matrix identity on the right by \(M_x(g)\) and
taking traces gives \eqref{first5-line-dictionary}.

For the determinant-type assertion, finite Fourier expansion of
weights on \(\mathbb Z/M\mathbb Z\) suffices.  If a weight is a
character \(\chi\), then \(L_\Gamma(\chi)y\) has determinant type
\(\chi^{-1}\circ\beta\).  On such vectors the compatibility input
gives \(T_x=\chi^{-1}(1)I\); the operator \(\rho(d)\) acts by the
same scalar.  This proves the first identity in
\eqref{first5-det-dictionary} for character weights.  Characters
span all complex weights, so it holds for integral weights as well.
Take \(f=1\) and \(p=1\); the norm is fixed by \(\rho(d)\), giving
the second identity.
\proofcode{, formal context}{\rangeref{New/Congruences/FirstOrder/TiedTraces}{L638-L675}{TiedTraces},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\paragraph{The integral weighted Hecke operator.}
For every polynomial \(p\in\mathcal O[X]\), define
\[
                     B(f)=p(\widetilde U)L_P(f).
\]
This is an additive map from integral weights to \(\mathcal E\).
Indeed the image of \(L_P(f)\) is fixed by the inverse image of
\(\ker\alpha\), which contains the pro-unipotent Iwahori subgroup
\(I_1\).  On \(I_1\)-fixed vectors the counting-normalized Hecke
operator is a finite sum of translations.  Its powers preserve the
\(I_1\)-fixed space, hence the principal-level condition; all other
local level and type conditions commute with these translations.
The coefficients of \(p\) and the powers of the prescribed integral
twist value \(a(\phi)\) are integral.  Thus \(B(f)\) is an integral operator supported at the
chosen place and its conjugate.  Its integral realization on the
finite level space does not require dividing by \(|P|\).

Reindexing the weighted sum gives \eqref{first5-B-shift}.
Moreover \(P\) fixes \(B(1)\) from the left.  Here \(L_P(1)=N_P\)
has values fixed by the line parahoric.  The operator \(U\) preserves
that fixed space: the double cosets of
\(\operatorname{diag}(\varpi,1,\ldots,1)\) for the line parahoric
and for \(I_1\) have the same left representatives
\(1+\sum_{j>1}\widetilde z_jE_{1j}\), \(z_j\in k\), when applied
to parahoric-fixed vectors.  Thus both give the same finite coset sum,
which is parahoric invariant.  For the first-entry character, write
\(h u(z)b=u(z')b h'\), with \(h,h'\) in the line parahoric.
Conjugation by \(b\) preserves the top left entry, and multiplication
by these upper row unipotents changes it only by an element of
\(\varpi\mathcal O_F\).  Hence \(h'_{11}\equiv h_{11}\pmod\varpi\).
Reindexing the coset sum therefore preserves that character type.
This is the explicit operator realization in
\Slink{New/Congruences/FirstOrder/TiedTraces}{L638-L675}
{\texttt{exists\_\allowbreak aevalHecke\_\allowbreak weightedSum}}.

\begin{checkpointlemma}[The weighted trace identity after transfer]
\label{first5-log-trace}
For every integral weight \(f\) on \(\mathbb Z/M\mathbb Z\),
\begin{equation}
             C B(f)t_g=C L_P(f)t_{p,g}.
 \label{first5-log-trace-eq}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Work first over \(\mathbb C\) on one Hecke system. For a nontrivial
character weight \(\chi\), \(L_P(\chi)\) takes values in the
\(\chi^{-1}\circ\alpha\) type. Thus \eqref{first5-line-dictionary}
already gives \(B(\chi)t_g=L_P(\chi)t_{p,g}\).

For the constant character both \(B(1)\) and \(L_P(1)\) take values
in the \(P\)-invariants. The coset sum \(C\) takes these to the
\(\Gamma\)-invariants. If either output after applying \(C\) is
nonzero, the system has trivial determinant type. Then \(T_x=I\)
and both trace scalars vanish. This proves the identity for the
constant character as well. Fourier expansion gives the claim for
all weights, and the equality holds on the integral lattice since
both sides preserve it.
\proofcode{, comparison}{Lean uses the line identity only for
characters nontrivial on \(n!\), with a resulting divisor \(2n!\) in the
modulus. Here the ramified-line identity applies to every nontrivial
character, and the trivial character is killed after the coset sum.
See \rangeref{New/Congruences/FirstOrder/TiedTraces}{L638-L675}{TiedTraces}}
\end{proof}

\paragraph{The spherical Hecke polynomial and the line parahoric.}
Write \(F\) for the local
field, \(\mathcal O_F\) for its integers, \(\varpi\) for a uniformizer,
and \(K=\operatorname{GL}_n(\mathcal O_F)\).  Let \(\rho\) be a smooth
complex representation with a positive definite invariant Hermitian
form \(\langle\ ,\ \rangle\), conjugate linear in its first variable.
Let \(w\ne0\) be fixed by \(K\) and satisfy
\[
 \mathcal H_jw=\eta_jw,\qquad
 P_w(X)=\sum_{j=0}^n(-1)^j q^{\binom j2}\eta_jX^{n-j},
\]
where \(\mathcal H_j\) is the counting-normalized spherical Hecke
operator for lattices of colength \(j\) between
\(\varpi\mathcal O_F^n\) and \(\mathcal O_F^n\).
In particular \(\eta_0=1\), and \(\eta_n\ne0\), since
\(\mathcal H_nw=\rho(\varpi I)w\).

Let \(A\) be averaging over \(I_1\).  Smoothness makes this a finite
average on each vector; unitarity makes it an orthogonal projection.
Put \(b=\operatorname{diag}(\varpi,1,\ldots,1)\) and define operators
on the whole representation by
\[
 \mathcal U=q^{n-1}A\rho(b)A,\qquad
 \mathcal U^*=q^{n-1}A\rho(b^{-1})A.
\]
They are adjoint.  The matrices
\(u(z)=I+\sum_{j>1}\widetilde z_jE_{1j}\), \(z\in k^{n-1}\),
give the cosets \(u(z)bI_1\) of \(I_1bI_1\).  Indeed conjugation
by \(b\) makes the first-row entries above the diagonal divisible by
\(\varpi\); these are the only extra conditions in
\(I_1\cap bI_1b^{-1}\).  Thus this intersection has index
\(q^{n-1}\), and on \(I_1\)-fixed vectors \(\mathcal U\) is exactly
the operator \(U\) used above.

Let \(J\subset K\) be the inverse image of the stabilizer of the
first coordinate line modulo \(\varpi\), and let
\(V_w=\operatorname{span}\{\rho(g)w:g\in\mathrm{GL}_n(F)\}\).
Both \(\mathcal U\) and \(\mathcal U^*\) preserve \(V_w^J\).
Indeed the forward cosets for \(J\) have the same upper-row
representatives as for \(I_1\). For \(b^{-1}\), both groups have the
lower-column representatives \(1+\varpi\sum_{i>1}\widetilde z_iE_{i1}\),
\(z\in k^{n-1}\): the extra condition on that column in the
intersection with its \(b^{-1}\)-conjugate is divisibility by \(\varpi^2\).
On \(J\)-fixed vectors the two operators are therefore the
counting operators for \(JbJ\) and \(Jb^{-1}J\), respectively.

\begin{checkpointlemma}[The polynomial on line-parahoric invariants]
\label{first5-partial-hecke}
The roots of \(P_w\), with multiplicity, are a union of blocks
\[
 q^{(n-1)/2}z\,q^{-(d-1)/2+i}\quad(0\le i<d),
 \qquad -\tfrac12<\log_q|z|<\tfrac12 .
\]
For each block let \(\beta\) be its last member (\(i=d-1\)).
The product of \(X-\beta\), one factor for each block, annihilates
\(\mathcal U\) on \(V_w^J\).
\end{checkpointlemma}

\begin{proof}
The spherical Hecke algebra is generated by the \(\mathcal H_j\)
and \(\mathcal H_n^{-1}\) by the Satake isomorphism \cite{satake}.
The \(K\)-average of every translate of \(w\) is consequently a
multiple of \(w\): it is the normalized double-coset average at \(w\).
Thus \(V_w^K=\C w\). For each nonzero \(v\in V_w\) some translate
\(\rho(g)w\) pairs nontrivially with \(v\). The \(K\)-average of
\(\rho(g^{-1})v\) is then a nonzero multiple of \(w\). This finite
average belongs to the subrepresentation generated by \(v\), proving
that \(V_w\) is irreducible. Its Hermitian form is positive definite.

By Tadi\'c's classification \cite[Theorem~3.2]{tadicspherical},
this spherical representation is an irreducible normalized parabolic
induction of unramified determinant characters \(\chi\circ\det\)
on blocks \(\mathrm{GL}_d\). Unitary characters and complementary pairs
give \(z=\chi(\varpi)\) with the stated strict bounds. The normalized
Satake parameters of such a block are \(zq^{-(d-1)/2+i}\), \(0\le i<d\).
If \(e_j\) denotes the elementary symmetric function on the full
parameter, Tamagawa's formula for the Satake transform of the
\(j\)-th double coset gives \(\eta_j=q^{j(n-j)/2}e_j\)
\cite[(3.14)]{grosssatake}. Since
\(\binom j2+j(n-j)/2=j(n-1)/2\), the roots in the counting
normalization are exactly those displayed.

Let \(P=MN\) be the upper \((1,n-1)\) parabolic, with the evident
interpretation \(P=G=\mathrm{GL}_1\) for \(n=1\). The parahoric \(J\)
contains the standard Iwahori and has an Iwahori decomposition for \(P\)
by block elimination. The projection to \(N\)-coinvariants identifies
\(V_w^J\) with \(r_P(V_w)^{J\cap M}\), where \(r_P\) is the normalized
Jacquet module \cite[Theorem~2.1 and Proposition~2.3]{miyauchiyamauchi}.
The \(q^{n-1}\) upper-row cosets have the same image there, so
\(\mathcal U\) acts as \(q^{n-1}\delta_P(b)^{1/2}r_P(b)
=q^{(n-1)/2}r_P(b)\), with \(\delta_P(b)=q^{-(n-1)}\).

The geometric lemma \cite[Lemma~2.12]{bernsteinzelevinsky} filters
this Jacquet module by the block from which the first coordinate is
taken: the permutation double cosets are indexed by that choice.
On the corresponding graded piece the first
\(\mathrm{GL}_1\) acts by \(\chi|\cdot|^{-(d-1)/2}\):
restricting \(\chi\circ\det\) to the upper \((1,d-1)\) Levi gives
\(\chi\) on that coordinate, and normalized coinvariants multiply
it by the inverse square root of the modulus character. Consequently
\(q^{(n-1)/2}r_P(b)\) is the scalar
\(q^{(n-1)/2}zq^{(d-1)/2}=\beta\) on this piece. Multiplying the
linear annihilators of the successive quotients proves the assertion,
including the factors for repeated values of \(\beta\).
\proofcode{, comparison}{Lean derives forward and adjoint recurrences
for finite lattice sums. The Jacquet filtration supplies the annihilator
on the parahoric invariants directly.
\rangeref{Lib/LocalGL/Iwahori/HeckeDegrees}{L433-L580}{HeckeDegrees},
\rangeref{Lib/LocalGL/SphericalChainLemma}{L97-L207}{SphericalChainLemma}}
\end{proof}

\begin{checkpointlemma}[A root and its next multiple]
\label{first5-root-cofactor}
If \(P_w(c)=0\) and \(P_w(qc)\ne0\), then \(|c|^2>q^{n-2}\).
If \(c\) and \(qc\) are both roots, then \(P_w/(X-c)\) annihilates
\(\mathcal U\) on \(V_w^J\).
\end{checkpointlemma}

\begin{proof}
The logarithms to base \(q\) of the moduli of the block centers
\(q^{(n-1)/2}z\) all lie in the open interval
\(((n-2)/2,n/2)\). If \(qc\) is absent, \(c\) ends every block
containing it, hence \(\log_q|c|>(n-2)/2\).
If \(qc\) is present and every occurrence of \(c\) were last, every
occurrence of \(qc\) would be first. A block ending at \(c\) has
center of modulus at most \(|c|\), and one starting at \(qc\) has
center of modulus at least \(q|c|\). Their logarithms cannot both
lie in that open interval of length one. Thus at least one occurrence
of \(c\) is not last. Removing it leaves every last-member factor of
Lemma~\ref{first5-partial-hecke}, with its multiplicity.
\proofcode{, comparison}{The block centers replace the adjoint
identities and the positivity calculation in
\rangeref{Lib/LocalGL/SphericalChainLemma}{L209-L261}{SphericalChainLemma}
and \rangeref{Lib/LocalGL/SphericalChainLemma}{L523-L536}{SphericalChainLemma}}
\end{proof}

\begin{checkpointtheorem}[Spherical chain pairing]
\label{first5-chain-pairing}
Suppose \(a\ne0\), \(t\ge1\), and
\begin{equation}
 P_w(X/a)=\prod_{i=0}^{t-1}(X-q^i)S(X),\qquad S\mid H.
 \label{first5-root-chain}
\end{equation}
Then, for every \(I_1\)-fixed vector \(y\),
\begin{equation}
       \langle w,((X-q^{t-1})H)(aU)y\rangle=0.
 \label{first5-chain-pairing-input}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
For \(0\le i<t-1\), both \(c_i=q^i/a\) and \(qc_i\) are roots.
The proof of Lemma~\ref{first5-root-cofactor} removes one occurrence
of each \(c_i\) without removing a last member. The \(c_i\) are
distinct, so we can make all these removals at once. What remains is,
up to scalar, \((aX-q^{t-1})S(aX)\) by \eqref{first5-root-chain}.
This includes \(t=1\), when no factor is removed.
Lemma~\ref{first5-partial-hecke} and \(S\mid H\) now give
\((a\mathcal U-q^{t-1}I)H(a\mathcal U)=0\) on \(V_w^J\).
That space contains \(w\) and is invariant under \(\mathcal U\) and
\(\mathcal U^*\), so the adjoint of this polynomial operator kills
\(w\). Pairing with \(y\) gives \eqref{first5-chain-pairing-input},
as \(U=\mathcal U\) on \(I_1\)-fixed vectors.
\leanproof{Lean cancels successive roots using the adjoint lattice
sums. Here the final member of each inducing block is retained.
\rangeref{Lib/LocalGL/SphericalChainLemma}{L207-L261}{SphericalChainLemma},
\rangeref{Lib/LocalGL/SphericalChainLemma}{L619-L627}{SphericalChainLemma}}
\end{proof}

\begin{checkpointlemma}[The unitary root string]
\label{first5-root-string}
If \(P_w(c)=0\) and
\(\lvert c\rvert^2q^t=q^n\) for an integer \(t\ge1\), then
\[
                   P_w(cq^i)=0\qquad(0\le i<t).
\]
\end{checkpointlemma}

\begin{proof}
Take a block containing \(c\), and write \(s=\log_q|z|\). At its
index \(i\) the norm condition reads
\[
 s-\tfrac{d-1}{2}+i=-\tfrac{t-1}{2}.
\]
Thus \(s\) is a half-integer. Since \(|s|<1/2\), \(s=0\) and
\(2i=d-t\). The same block therefore contains the entries from
index \(i\) through \(i+t-1=d-1-i\), as asserted.
\proofcode{, comparison}{Lean proves symmetry of the roots and uses
the endpoint inequality. The classification gives the entire string
inside one block.
\rangeref{Lib/LocalGL/SphericalChainLemma}{L537-L613}{SphericalChainLemma}}
\end{proof}

\paragraph{The global norm vanishing.}

Let \(N\) be the sum over the product of all auxiliary residue groups.
For \(\delta'\in\mathbb T\), assume \eqref{first5-root-chain} with
\(a=a(\phi)\) for every Hecke system \(x\) that occurs at base level
and satisfies \(\delta'(x)\ne0\). Put \(p=(X-q^{t-1})H\) in \(B\). Then
\begin{equation}
                       \delta' N B(1)=0.
 \label{first5-norm-B-zero}
\end{equation}
Indeed, take \(y\) in the auxiliary-level space of a single system \(x\).
The local operators preserve \(x\), and \(z=NB(1)y\) is fixed by
every auxiliary residue group. Thus \(z\) lies in the base-level
space of \(x\). If this space is zero, then \(z=0\); if
\(\delta'(x)=0\), then \(\delta'z=0\). In the remaining case the
root-chain hypothesis applies. For each spherical Hecke eigenvector
\(w\) in this base-level space, \eqref{first5-chain-pairing-input}
gives \(\langle w,B(1)y\rangle=0\), since \(B(1)y=p(\widetilde U)N_Py\)
and \(N_Py\) is \(I_1\)-fixed. Each summand of \(N\) is unitary and
fixes \(w\), so \(\langle w,z\rangle=0\). Such vectors span the
base-level space of \(x\). Hence \(z=0\), proving \eqref{first5-norm-B-zero}
on every system.
\leanref{\rangeref{New/Congruences/FirstOrder/TiedTraces}{L756-L789}{full norm and base-level invariance}}

\begin{checkpointtheorem}[The explicit one-place operator]
\label{first5-local-operator}
Assume the determinant-type identity \(T_x=\psi(1)I\) and
\eqref{first5-compatibility-input} on each nontrivial line type,
together with the integral automorphic realization above. For each Hecke
system \(x\) with a nonzero base-level subspace and \(\delta'(x)\ne0\),
assume the root-chain factorization \eqref{first5-root-chain} at the
chosen place, with \(a=a(\phi)\) and the same polynomial \(H\) for
all such \(x\).  Suppose the common
stabilizer multiple \(c\) supplies an integral operator \(\Psi_P\)
such that
\[
              \sum_{p\in P}\rho(p^{-1})\Psi_P\rho(p)=c\,\mathrm{id}.
\]
Then
\begin{equation}
                  \partial=-C B(\lambda)C^\vee\in\mathcal E
 \label{first5-derivative}
\end{equation}
is supported at the chosen place and its conjugate, and satisfies
\begin{equation}
 \begin{gathered}
 N_\Gamma t_g=0,\qquad
 \partial t_g\equiv N_\Gamma s_{(X-1)H,g},\\
 \text{for each }h\in\Gamma\text{ there is }Z_h\in\mathcal E
 \text{ with}\quad
 c\partial(\rho(h)-1)\equiv N_\Gamma Z_h,
 \qquad \delta'NZ_h=0.
 \end{gathered}
 \label{first5-oneplace-proved}
\end{equation}
Both congruences hold modulo \(\ell^\nu\mathcal E\).
If the line trace identity \eqref{first5-line-dictionary} is known
only for \(\psi(n!)\ne1\), the conclusions still hold modulo
\((M/(2n!))\mathcal E\) whenever \(M/(2n!)\) is integral.
\end{checkpointtheorem}

\begin{proof}
Integrality and support follow directly from the construction.
The norm identity is \eqref{first5-det-dictionary}.  Integral Hecke
operators commute with the local operators, since the latter preserve
each Hecke system.  Therefore \eqref{first5-log-trace-eq},
\eqref{first5-log-identities} and \eqref{first5-det-dictionary} give
\[
 \begin{split}
 \partial t_g
 &=-C L_P(\lambda)C^\vee t_{p,g}
 \equiv-L_\Gamma(\lambda)t_{p,g}\\
 &=-(\rho(d)-1)L_\Gamma(\lambda)s_{p,g}
 \equiv N_\Gamma s_{p,g}.
 \end{split}
\]
Since \(M\mid q-1\), the polynomials \(p=(X-q^{t-1})H\) and
\((X-1)H\) differ by a multiple of \(M\).  Their trace elements
are consequently congruent modulo \(M\), proving the first line of
\eqref{first5-oneplace-proved}.

For the second line take \(R_h\) from
\eqref{first5-right-difference} and put
\[
                       Z_h=-\Psi_P B(1)R_h.
\]
Because \(P\) fixes \(B(1)\) from the left, the norm-section identity
implies \(cB(1)=N_P\Psi_PB(1)\).  As \(CN_P=N_\Gamma\),
\[
 c\partial(\rho(h)-1)
    \equiv-C\,cB(1)R_h
    =N_\Gamma Z_h.
\]
Put \(L=\delta'N\).  It is fixed by right multiplication by
\(\rho(h)\) for every \(h\in\Gamma\), and \(LB(1)=0\) by
\eqref{first5-norm-B-zero}.  Hence
\[
 |P|\,L\Psi_PB(1)=LN_P\Psi_PB(1)=cLB(1)=0.
\]
Torsion freeness of \(\mathcal E\) gives \(L\Psi_PB(1)=0\), so
\(LZ_h=0\) exactly.  This cancellation proves an equality of
operators; the constructed \(Z_h\) was already integral, and no
division by \(|P|\) is used to construct it.

For the weaker hypothesis put \(k=n!\) and
\(D(f)=B(f)t_g-L_P(f)t_{p,g}\). The weight \(f(\cdot-k)-f\)
has Fourier coefficient zero at all characters trivial on \(k\),
so its image under \(D\) is zero. Taking
\(f(x)=\lambda(x)(\lambda(x)+k)\) gives
\(f(\cdot-k)-f+2k\lambda=M h\) for some integral weight \(h\).
Thus \(2kD(\lambda)=M D(h)\), whence
\(D(\lambda)\in(M/(2k))\mathcal E\) by torsion-freeness.
Substituting this congruence for the weighted trace identity in the
first line of the proof gives the asserted weaker modulus.
\proofcode{, comparison}{\rangeref{New/Congruences/FirstOrder/AuxiliaryPrimeTie}{L115-L210}{AuxiliaryPrimeTie},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

The required \(\Psi_P\) follows from the orbit-stabilizer construction
of Lemma~\ref{ribet4-norm-stabilizers}: stabilizers for the subgroup
\(P\) have orders dividing the corresponding full-group stabilizer
orders, hence divide \(c\).  Different auxiliary places have disjoint
supports, so their local operators commute.  Theorem~\ref{first5-local-operator}
therefore supplies precisely \eqref{ribet4-oneplace-relations}, and
Lemma~\ref{ribet4-family-from-oneplace} supplies the deformed norm family.
The source counterpart is
\Slink{New/Congruences/FirstOrder/AuxiliaryPrimeTie}{L115-L210}
{\texttt{exists\_\allowbreak mul\_\allowbreak traceElement\_\allowbreak tameGenerator\_\allowbreak eq\_\allowbreak frob}}.

The line-parahoric identity is supplied by Lemmas
\ref{parahoric15-line-hecke} and \ref{parahoric15-normalizer}
for the projections identified by Theorem~\ref{assembly16-ambient-family}.
For \(\delta'=A\Delta\), the common polynomial in
\eqref{triangle5-common-factor} supplies the root-chain hypothesis;
the verification at the base level is given after
Lemma~\ref{ribet4-family-from-oneplace}.

\subsection{Relations over the real subfield and the Kummer maps}
\label{kummer6-section}

We construct the maps of \hyperref[triangle5-kummer-input]{the auxiliary-prime
argument} by comparing dual Selmer cocycles at consecutive powers of \(\ell\).
Their local conditions give the reciprocity identity over the real field.
Transfer to the CM field contributes a factor of two.

\subsubsection*{The real character and its local conditions}

Let $E$ be a CM number field containing $\mu_{5040}$, let $F=E^+$,
and fix an algebraic closure $\Omega$.  Put
\[
 \Gamma=G_F,\qquad G=G_E,\qquad
 c\in\Gamma,\quad c^2=1,
\]
where $c$ is the chosen complex conjugation.  The group $G$ is an
open normal subgroup of index two, and each $\sigma\in\Gamma$
has a unique expression $g c^\epsilon$, $g\in G$ and
$\epsilon\in\{0,1\}$.  Write
\[
 r(g c^\epsilon)=g,\qquad
 \varepsilon(g c^\epsilon)=(-1)^\epsilon,
 \qquad
 \kappa=\chi_\ell\varepsilon:\Gamma\longrightarrow
                                      \mathbb Z_\ell^\times.
\]
Here $\chi_\ell$ denotes the ordinary cyclotomic character on
$\Gamma$, and its restriction to $G$ will also be denoted by
$\chi_\ell$.  Then
\begin{equation}
 \kappa(\sigma)=\chi_\ell(r(\sigma)),\qquad
 \kappa|_G=\chi_\ell|_G,\qquad \kappa(c)=1.
 \label{kummer6-plus-character}
\end{equation}
Both cosets of $G$ are clopen, so $r$ is continuous.  Its
multiplication rule is
\begin{equation}
 r((g c^\epsilon)(h c^\eta))=g(c^\epsilon h c^{-\epsilon}).
 \label{kummer6-coset-multiplication}
\end{equation}
The character $\kappa$ is the source's \texttt{cyclotomicPlus}.

\begin{checkpointlemma}[Finite inertia and the real cyclotomic character]
\label{kummer6-unramified}
The extension $E/F$ is unramified at every finite place.  In
particular every finite inertia group in $\Gamma$ lies in $G$.
The character $\kappa$ is continuous, is unramified outside
$\ell$, is $1$ at every complex conjugation in $\Gamma$, and
satisfies $4\mid\kappa(\sigma)-1$ in $\mathbb Z_\ell$ for every
$\sigma$.  Also $[F:\mathbb Q]\ge4$.
\end{checkpointlemma}

\begin{proof}
Since $12\mid5040$, choose a primitive twelfth root of unity
$\zeta\in E$.  It satisfies
\[
                  \zeta-\bar\zeta=\zeta-\zeta^{-1}=\zeta^3,
\]
a unit of $O_E$.  If a finite inertia element of $\Gamma$ acted
nontrivially on $E$, it would act as the nontrivial automorphism
of the quadratic extension $E/F$, namely complex conjugation.
Its action on the residue of the integral element $\zeta$ would
then force $\zeta-\bar\zeta$ to lie in the corresponding prime,
contradicting its being a unit.  This proves the inertia assertion
and finite unramifiedness.

Continuity follows from the definitions.  Outside $\ell$ the
cyclotomic character is trivial on inertia, and the quadratic
character $\varepsilon$ is trivial there by the preceding
paragraph.  Thus $\kappa$ is unramified outside $\ell$.
Every complex conjugation in $G_F$ acts nontrivially on $E$,
since $E$ is totally imaginary, and has cyclotomic value $-1$.
Both factors in $\kappa=\chi_\ell\varepsilon$ are therefore $-1$
at such an element.  Formula~\eqref{kummer6-plus-character}
shows that $\kappa(\sigma)$ is a cyclotomic value of an element
fixing $\mu_4$.  For $\ell=2$ this is congruent to $1$ modulo
$4$, and for odd $\ell$ the asserted divisibility by $4$ is
automatic because $4$ is a unit.  Finally $16\mid5040$, so
$F$ contains the degree-four real field
$\mathbb Q(\mu_{16})^+$.  Hence $[F:\mathbb Q]\ge4$.
\proofcode{}{\src{New/Congruences/FirstOrder/KummerMaps}{184}{inertiaGroup_le_range_toGalPlus},
\src{New/Congruences/FirstOrder/KummerMaps}{225}{continuous_cyclotomicPlus},
\src{New/Congruences/FirstOrder/KummerMaps}{231}{cyclotomicPlus_eq_one_of_mem_inertiaAbove},
\src{New/Congruences/FirstOrder/KummerMaps}{239}{cyclotomicPlus_eq_one_of_isComplexConj}}
\end{proof}

Fix $\nu>0$, $m=\ell^\nu$, $R=\mathbb Z/m\mathbb Z$, and an
exponent $e\ge0$.  Reduction modulo $m$ is denoted by a subscript
$m$.  Define
\begin{equation}
 U=G\cap\ker\chi_m\subset\Gamma,
 \qquad M=R(\kappa_m^{-e}).
 \label{kummer6-module-subgroup}
\end{equation}
Thus $M$ has underlying additive group $R$, with
$\sigma a=\kappa_m(\sigma)^{-e}a$.  The subgroup $U$ is open
and normal in $\Gamma$, and its fixed field is $E(\mu_m)$.

Let $x_1,\ldots,x_k$ be the earlier $\nu$-split Frobenius data:
each consists of a place $w_i$ of $E$ of prime rational norm
$q_i\ne\ell$, a place $A_i$ of $\Omega$ above it, and a geometric
Frobenius $\phi_i\in G$ with $\chi_m(\phi_i)=1$.  Assume their
underlying primes $v_i$ of $F$ are distinct.  Put
\begin{equation}
 S=\{v\text{ of }F:v\mid\ell\}\cup\{v_1,\ldots,v_k\}.
 \label{kummer6-local-primes}
\end{equation}
Choose the place $A_v$ above $v$ to be $A_i$ when $v=v_i$, and
choose it arbitrarily otherwise.  Write $D_v\subset\Gamma$ for
its decomposition group.  Define local conditions on actual
functions $D_v\to M$ by
\begin{equation}
 \mathcal L_v=
 \begin{cases}
 \{f:f|_{D_v\cap\ker\kappa}=0\},&v\mid\ell,\\
 \{0\},&v\nmid\ell.
 \end{cases}
 \label{kummer6-local-functions}
\end{equation}
We impose these conditions at the places in \(S\).

\begin{checkpointlemma}[Verification of the relation setting]
\label{kummer6-setting}
The data \eqref{kummer6-module-subgroup}--\eqref{kummer6-local-functions}
satisfy the following properties. We have $mM=0$,
$U$ fixes $M$ and $\mu_m$, no complex conjugation belongs to $U$,
every complex conjugation acts trivially on $M$, and $M$ is
unramified outside $S$.  The extension $E(\mu_m)/F$ fixed by
$U$ is unramified outside $\ell$.  Every local coboundary belongs to
$\mathcal L_v$ for $v\in S$.  The further count hypotheses are
\begin{equation}
 \begin{gathered}
 |M[\ell]|=\ell,\qquad
 \ker\kappa\subset U\cup Uc,\qquad
 4\mid\kappa(\sigma)-1,\\
 |S\setminus\{v:v\mid\ell\}|=k,\qquad [F:\mathbb Q]\ge4.
 \end{gathered}
 \label{kummer6-count-hypotheses}
\end{equation}
\end{checkpointlemma}

\begin{proof}
The assertions about $m$, $U$, and its action follow immediately
from the definitions.  A complex conjugation acts on $E$ by its
nontrivial CM involution, so it is outside $G$ and hence outside
$U$; its $\kappa$-value is $1$ by
Lemma~\ref{kummer6-unramified}.  The same lemma proves that
$M$ is unramified away from $\ell$, hence away from $S$.
In fact every inertia group away from $\ell$ lies in $G$ and
has cyclotomic value $1$, so it lies in $U$.  This proves the
stronger unramifiedness assertion for the field of $U$; in
particular \(E(\mu_m)/F\) is unramified at the primes outside \(S\)
in the reciprocity identity below.

At a prime $v\mid\ell$, the action on $M$ is trivial on
$D_v\cap\ker\kappa$.  Thus a coboundary
$\sigma\mapsto\sigma a-a$ vanishes there, exactly as required.
At $v=v_i$, the residue field of $F$ embeds in the prime field
of the degree-one place $w_i$, so its norm is also $q_i$.
The element $\phi_i^{-1}$ is consequently an arithmetic
Frobenius for $F$ at $A_i$.  It belongs to $U$.  Inertia at $v_i$
lies in $G$ by Lemma~\ref{kummer6-unramified}, and its
cyclotomic value is $1$ since $q_i\ne\ell$; thus it too lies in
$U$.  Inertia together with arithmetic Frobenius topologically
generates $D_{v_i}$, giving $D_{v_i}\subset U$.  Hence the
action of the entire decomposition group on $M$ is trivial.
Its coboundaries are zero functions and belong to
$\mathcal L_{v_i}=0$.

As $\nu>0$, the subgroup $R[\ell]=\ell^{\nu-1}R$ has order
$\ell$.  If $\sigma=g c^\epsilon$ satisfies $\kappa(\sigma)=1$,
then $\chi_\ell(g)=1$, so $g\in U$.  Thus either $\sigma\in U$
or $\sigma c\in U$, proving the kernel inclusion.  The remaining
conditions follow from Lemma~\ref{kummer6-unramified}, distinctness
of the $v_i$, and $q_i\ne\ell$.  This checks all hypotheses,
including the containment of local coboundaries as actual
functions, rather than only a condition on their classes.
\proofcode{}{\src{New/Congruences/FirstOrder/KummerMaps}{372}{kummerSetting},
\src{New/Congruences/FirstOrder/KummerMaps}{825}{exists_card_lt_finrank_kummerReductions}}
\end{proof}

For a finite set $P$ of primes of $F$ disjoint from $S$, let
$\mathcal Z(P)$ be the module of continuous cocycles
$Z^1(\Gamma,M)$ unramified outside $S\cup P$, whose restrictions
at $v\in S$ belong to $\mathcal L_v$, and which vanish at
\emph{every} complex conjugation in $\Gamma$.  This is the source's
\texttt{kummerSetting.cocycles}; the last condition concerns
actual values, including at the different real places of $F$.

\subsubsection*{The relation module and its reduction}

Let
\[
 D=\operatorname{Hom}_{\mathbb Z}(M,\mathbb Q/\mathbb Z).
\]
Its Cartier-dual action is
\begin{equation}
 (\sigma f)(a)=\chi_m(\sigma)
                     f(\kappa_m(\sigma)^e a).
 \label{kummer6-dual-action}
\end{equation}
Multiplication by an element of $R$ on a character is well defined,
since its values are killed by $m$.  This describes explicitly
the cyclotomic factor in the dual action.

For a finite $T\supset S$, the relation module
$\mathcal R(T)$ consists of locally constant functions
$Y:\Gamma\to D$ with the following properties:
\begin{enumerate}
\item $Y(\sigma)=0$ for $\sigma\notin U$, and $Y|_U$ is an
additive homomorphism.
\item For $\sigma\in\Gamma$ and $u\in U$,
\begin{equation}
 Y(\sigma u\sigma^{-1})(a)=\chi_m(\sigma)
                           Y(u)(\kappa_m(\sigma)^e a).
 \label{kummer6-relation-equivariance}
\end{equation}
\item $Y$ vanishes on inertia outside $T$.
\item Suppose $p_j$ are finitely many distinct primes of $F$
outside $T$, with chosen places above them, arithmetic Frobenii
$\sigma_j\in U$, and tame generators $t_j$ normalized modulo
$m$ using the fixed primitive $m$-th root of unity.  Then
\begin{equation}
       \sum_jY(\sigma_j)(Z(t_j))=0\quad\hbox{in }\mathbb Q/\mathbb Z
                 \qquad\bigl(Z\in\mathcal Z(\{p_j\})\bigr).
 \label{kummer6-relation-reciprocity}
\end{equation}
\end{enumerate}
These functions form an \(R\)-module. Its pointwise reduction is
\begin{equation}
 \operatorname{Red}_\ell\mathcal R(T)=
 \operatorname{im}\bigl(\mathcal R(T)\longrightarrow
                    \operatorname{Fun}(\Gamma,D/\ell D)\bigr).
 \label{kummer6-reduction-definition}
\end{equation}

\begin{checkpointtheorem}[The count at two consecutive depths]
\label{rel6-relations-mod-ell}
For the data \eqref{kummer6-module-subgroup}--\eqref{kummer6-local-functions},
put \(\delta=1\) if \(\ell=2\) and \(\delta=0\) otherwise. Then
\begin{equation}
 \dim_{\mathbb F_\ell}\operatorname{Red}_\ell\mathcal R(S)
       \ge k+[F:\mathbb Q]-1-\delta\ge k+1 .
 \label{kummer6-relation-count}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Keep \(F,S,U\) fixed. For \(1\le i\le\nu\), write \(M_i\) for
\((\mathbb Z/\ell^i)(\kappa^{-e})\) and \(D_i\) for its Cartier dual.
Let \(Z_i\) be the primal Selmer cocycles at depth \(i\): they satisfy
\eqref{kummer6-local-functions} at \(S\), are unramified at the other
finite places and vanish at every real conjugation. Let \(Y_i\) consist
of all cocycles in \(D_i\) whose local classes annihilate these primal
conditions under local Tate duality. At depth zero take both groups
trivial. These groups are finite by finiteness of Selmer groups for finite
modules and of the coboundary groups.

Apply the Greenberg--Wiles formula \eqref{selmer4-descent-gw} over \(F\);
at real places its denominator is ordinary \(H^0\), also for \(\ell=2\)
\cite[Theorem~3.4]{morganpaterson}. At each old place \(v_j\) the action
is trivial by Lemma~\ref{kummer6-setting}. Thus each old or real place
contributes \(\ell^{-i}\). The unramified factor away from \(S\) is one,
by equality of the kernel and cokernel orders of Frobenius minus one.
At \(v\mid\ell\) an admissible cocycle factors through
\(\kappa(D_v)\). This group contains \(\chi_\ell(G_{E_w})\) for
\(w\mid v\), an open subgroup of \(\mathbb Z_\ell^\times\).
It is procyclic, including at \(2\), where it lies in \(1+4\mathbb Z_2\).
Every value at a topological generator gives a continuous cocycle:
if the generator acts on \(M_i\) with order \(r\), take its cyclic
quotient of order \(r\ell^i\). The norm of that quotient on \(M_i\)
is zero. Thus there are \(\ell^i\) local cocycles; dividing by the
local coboundary order \(\ell^i/|H^0(F_v,M_i)|\) gives factor one.
Multiplying the two global Selmer orders by the respective coboundary
orders cancels the global invariant factors. We obtain
\[
                |Y_i|=|Z_i|\,\ell^{i(k+[F:\mathbb Q])}.
\]

All primal local conditions reduce onto those at depth \(i-1\).
At \(v\mid\ell\) lift the generator value, and at any other unramified
place lift the Frobenius value. At the old and real places both
conditions are zero. Dual to \(M_i\to M_{i-1}\) is the inclusion
\(D_{i-1}\simeq\ell D_i\hookrightarrow D_i\). By functoriality of the
local pairing and the surjectivity just proved, a cocycle taking values
in \(\ell D_i\) lies in \(Y_i\) precisely when its preimage belongs
to \(Y_{i-1}\). This assertion concerns cocycles as functions, so the
preimage is unique. Multiplication by \(\ell\) embeds \(Z_{i-1}\)
in \(Z_i\). Consequently the pointwise image of \(Y_\nu\) in
\(\operatorname{Fun}(\Gamma,D_\nu/\ell D_\nu)\) has order
\[
       |Y_\nu|/|Y_{\nu-1}|\ \ge\ \ell^{k+[F:\mathbb Q]} .
\]

A residual cocycle zero on \(U\) factors through
\(\Gamma/U\simeq C_2\times\chi_m(G)\), by
\eqref{kummer6-coset-multiplication}. For odd \(\ell\), the generator
\(c\) of \(C_2\) acts by \(-1\) on \(D_\nu/\ell D_\nu\).
Commuting \(c\) past \(g\) gives
\((c-1)b(g)=(g-1)b(c)\), so \(b\) is determined by \(b(c)\).
There are at most \(\ell\) such cocycles. For \(\ell=2\) the action
is trivial and the quotient is generated by at most two elements,
giving at most four cocycles. Restriction to \(U\) therefore loses
at most \(1+\delta\) dimensions.

For \(b\in Y_\nu\), let \(Y=b\) on \(U\) and \(Y=0\) elsewhere.
The cocycle identity gives additivity and \eqref{kummer6-relation-equivariance}
because \(U\) fixes \(D\). At finite places outside \(S\) the dual
class is unramified: the two unramified conditions are mutual
annihilators, and coboundaries vanish on inertia
\cite[Ch.~I, \S2]{milneduality}. For \(Z\) in
\eqref{kummer6-relation-reciprocity} the local invariants of
\([Z]\cup[b]\) sum to zero. Orthogonality kills the terms at \(S\),
the primal class at infinity is zero, and at the other places off
the \(p_j\) both classes are unramified. At \(p_j\) both modules
are trivial locally, because inertia acts trivially and
\(\sigma_j\in U\). The unramified--tame local pairing with the
specified normalized generator is \(b(\sigma_j)(Z(t_j))\), up to
the common Frobenius sign. This proves \eqref{kummer6-relation-reciprocity}
with \(T=S\). These relations realize all the residual restrictions
just counted. Finally \([F:\mathbb Q]\ge4\) by Lemma~\ref{kummer6-unramified}.
\proofcode{, comparison}{Lean chooses auxiliary primes detecting roots of units in
\src{Lib/ClassField/GreenbergWiles/Relations}{522}{exists_splitPlaces_forall_exists_mem_relations}
and estimates the reduction space in
\src{Lib/ClassField/GreenbergWiles/RelationsModL}{444}{exists_pow_le_card_reductions}.
For these scalar modules the count at consecutive depths suffices with \(T=S\)}
\end{proof}

\subsubsection*{Relations as scalar Kummer maps}

Let $\iota_m:R\hookrightarrow\mathbb Q/\mathbb Z$ be the
injection $\bar a\mapsto a/m\bmod\mathbb Z$.  The map
\begin{equation}
 R\xrightarrow{\sim}D,
 \qquad \beta\longmapsto\lambda_\beta,
 \qquad \lambda_\beta(a)=\iota_m(a\beta)
 \label{kummer6-dual-identification}
\end{equation}
is an $R$-linear isomorphism.  Indeed an additive character of
$R$ is determined by its value at $1$, that value is killed by
$m$, and every such value has a unique form $\iota_m(\beta)$.
For $Y\in\mathcal R(T)$ define $\psi_Y:G\to R$ by
\begin{equation}
             Y(g)(a)=\iota_m(a\psi_Y(g))\qquad(g\in G, a\in R).
 \label{kummer6-map-definition}
\end{equation}
This is a unique function; no choice of a division in $R$ is used.

\begin{checkpointlemma}[The Kummer type of a relation]
\label{kummer6-map-type}
The function $\psi_Y$ is locally constant and vanishes outside
$U\subset G$.  On $U$ it is additive, and
\begin{equation}
 \psi_Y(u^c)=-\psi_Y(u),\qquad
 \psi_Y(gug^{-1})=\chi_m(g)^{e+1}\psi_Y(u)
                         \quad(u\in U, g\in G).
 \label{kummer6-kummer-type}
\end{equation}
It vanishes on inertia at the primes of $E$ whose underlying
primes of $F$ lie outside $T$.
\end{checkpointlemma}

\begin{proof}
Local constancy, support, additivity and inertia vanishing follow
by applying the inverse of
\eqref{kummer6-dual-identification} to the corresponding
properties of $Y$.  Equivariance gives, for $\sigma\in\Gamma$
and $u\in U$,
\[
 Y(\sigma u\sigma^{-1})(a)
   =\iota_m\bigl(a\chi_m(\sigma)\kappa_m(\sigma)^e\psi_Y(u)\bigr).
\]
At $\sigma=c$ the multiplier is $-1$, because
$\chi_m(c)=-1$ and $\kappa_m(c)=1$.  At $\sigma=g\in G$ it is
$\chi_m(g)^{e+1}$, because $\kappa_m(g)=\chi_m(g)$.
Injectivity of $\iota_m$ proves both identities in
\eqref{kummer6-kummer-type}, including when $\ell=2$.
\proofcode{}{\src{New/Congruences/FirstOrder/KummerMaps}{460}{IsKummerMap.hasKummerType}}
\end{proof}

\subsubsection*{Transfer of even cocycles}

\begin{checkpointlemma}[Extension of an even cocycle]
\label{kummer6-even-extension}
Let $z:G\to R(\chi_m^{-e})$ be a continuous cocycle satisfying
$z(g^c)=z(g)$ for all $g\in G$.  Then
\begin{equation}
                X(g c^\epsilon)=z(g)
 \label{kummer6-extension-formula}
\end{equation}
defines a continuous cocycle $X:\Gamma\to M$.  It restricts
to $z$ on $G$ and satisfies $X(c)=0$.
\end{checkpointlemma}

\begin{proof}
Continuity follows from continuity of $r$ and $z$.  If
$\sigma=g c^\epsilon$ and $\tau=h c^\eta$, then
\eqref{kummer6-coset-multiplication}, evenness, and the cocycle
identity for $z$ give
\[
 \begin{split}
 X(\sigma\tau)
 &=z(g)+\chi_m(g)^{-e}z(c^\epsilon h c^{-\epsilon})\\
 &=X(\sigma)+\kappa_m(\sigma)^{-e}X(\tau).
 \end{split}
\]
This proves the cocycle identity without averaging or division
by two.  The remaining assertions follow from the definition.
\proofcode{}{\src{New/Congruences/FirstOrder/KummerMaps}{496}{comp_ofGalPlus_mem_Z1}}
\end{proof}

\begin{checkpointlemma}[The doubled extension satisfies all real local conditions]
\label{kummer6-double-transfer}
Let $P$ be a finite set of primes of $F$ disjoint from $S$.
In addition to the hypotheses of Lemma~\ref{kummer6-even-extension},
assume $z$ is unramified away from the primes of $E$ above
$\ell\cup P$, vanishes on $D_w\cap\ker\chi_\ell$ at every
$w\mid\ell$, and satisfies $z(\phi_i)=0$ for the earlier
Frobenii.  Then $2X\in\mathcal Z(P)$.
\end{checkpointlemma}

\begin{proof}
For $\sigma\in\ker\kappa$, the action on $M$ is trivial, so
\begin{equation}
                         X(\sigma^2)=2X(\sigma).
 \label{kummer6-square-identity}
\end{equation}
If $d\in\Gamma$ is any complex conjugation, then
$\kappa(d)=1$ and $d^2=1$.  Hence $2X(d)=X(1)=0$.
Thus the vanishing holds at every real place.

Let $v\mid\ell$ and $\sigma\in D_v\cap\ker\kappa$.
Since $G$ has index two, $\sigma^2\in G$.  It is still in the
decomposition group of the chosen place above $v$, and
\[
 \chi_\ell(\sigma^2)=\kappa(\sigma^2)=1.
\]
It therefore lies in the local subgroup on which $z$ vanishes.
By restriction, $X(\sigma^2)=z(\sigma^2)=0$, so
\eqref{kummer6-square-identity} gives $2X(\sigma)=0$.
This is exactly the local condition above $\ell$.  No assumption
that $v$ splits in $E/F$ is needed.

At inertia outside $\ell\cup P$, the inertia group of $F$
lies in $G$ by Lemma~\ref{kummer6-unramified}; thus $X$ equals
$z$ there and vanishes by the unramified hypothesis.  In
particular $2X$ is unramified outside $S\cup P$.
At $v=v_i$, this gives zero on inertia, because $v_i$ lies in
neither $\ell$ nor $P$.  Also
$X(\phi_i^{-1})=z(\phi_i^{-1})=0$, by the cocycle inverse
formula and the assumed value at $\phi_i$.  The zero set of a
continuous cocycle is a closed subgroup.  Inertia and the
arithmetic Frobenius $\phi_i^{-1}$ topologically generate
$D_{v_i}$, so $X$ vanishes on all of $D_{v_i}$; in particular
$2X$ belongs to $\mathcal L_{v_i}=0$.

One and the same multiplication by $2$ has imposed the
conditions both at infinity and above $\ell$.  No further
factor is introduced by these two checks.  At $\ell=2$ we
retain $2X$ throughout; the proof does not infer $X=0$ from a
doubled vanishing statement.
\proofcode{}{\src{New/Congruences/FirstOrder/KummerMaps}{514}{two_nsmul_comp_ofGalPlus_mem_cocycles}}
\end{proof}

\begin{checkpointtheorem}[Exact reciprocity for the Kummer maps]
\label{kummer6-reciprocity}
Let $Y\in\mathcal R(T)$ and $\psi=\psi_Y$.  Let $w_j$ be
finitely many $\nu$-split Frobenius data of $E$ above distinct
primes $p_j$ of $F$ outside $T$, with geometric Frobenii
$\phi_j$.  Choose $t_j\in G$ in inertia at the corresponding
place of $\Omega$, normalized modulo $m$ using a uniformizer
of $F$. For every commutative $\mathbb Z_\ell$-algebra $O$ finite
as a $\mathbb Z_\ell$-module and every continuous even cocycle
\[
 z:G\longrightarrow(O/\ell^\nu O)(\chi_m^{-e})
\]
unramified outside $\ell,w_j,\bar w_j$, vanishing on
$D_w\cap\ker\chi_\ell$ above $\ell$, and satisfying
$z(\phi_i)=0$ for the earlier data $x_i$, one has
\begin{equation}
                          \sum_j2\psi(\phi_j)z(t_j)=0
                                 \quad\hbox{in }O/\ell^\nu O.
 \label{kummer6-even-reciprocity}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Normalized $t_j$ exist in the inertia group of $F$: choose an
element multiplying an $m$-th root of a local uniformizer by
the fixed primitive $m$-th root of unity.  They belong to $G$
by Lemma~\ref{kummer6-unramified}.  As the place $w_j$ has prime
norm, the underlying place $p_j$ of $F$ has the same norm, so
$\phi_j^{-1}$ is an arithmetic Frobenius at that place and
belongs to $U$.  Thus these are precisely split-prime data to
which \eqref{kummer6-relation-reciprocity} applies.

First suppose $O/\ell^\nu O=R$.  Set $P=\{p_j\}$.
Its inverse image in $E$ consists of the chosen places and
their conjugates: finite unramifiedness and degree one make
each $p_j$ split in the quadratic extension $E/F$.
Lemma~\ref{kummer6-double-transfer} therefore gives
$2X\in\mathcal Z(P)$ for the extension of $z$.  Applying
\eqref{kummer6-relation-reciprocity} with arithmetic Frobenii
$\phi_j^{-1}$ yields
\[
 0=\sum_jY(\phi_j^{-1})(2X(t_j))
   =\iota_m\left(\sum_j2\psi(\phi_j^{-1})z(t_j)\right).
\]
On $U$, $\psi$ is additive and hence
$\psi(\phi_j^{-1})=-\psi(\phi_j)$.  Injectivity of $\iota_m$
and multiplication by $-1$ give
\eqref{kummer6-even-reciprocity}.  This explains the Frobenius
sign as well as the factor $2$.

For general $O$, its quotient $O/\ell^\nu O$ is a finite
$R$-module. Each $R$-linear map $f:O/\ell^\nu O\to R$ is
continuous for the discrete topologies and commutes with the scalar
Galois action. Thus $f\circ z$ satisfies the same local conditions
and is even. By the scalar case, $f$ kills the sum in
\eqref{kummer6-even-reciprocity}. To see that these maps separate
points, write the finite abelian group $O/\ell^\nu O$ as a direct sum of
cyclic groups $\mathbb Z/\ell^j\mathbb Z$ with $1\le j\le\nu$.
On each summand $1\mapsto\ell^{\nu-j}$ defines an $R$-linear
injection into $R$. Composing with the projections proves that
the sum is zero.
\proofcode{}{\src{New/Congruences/FirstOrder/KummerMaps}{593}{IsKummerMap.sum_eq_zero}
uses the same separation by additive maps for the rings of integers
in \src{Lib/General/NumberTheory/CoefficientRings}{125}{CoeffRing.exists_mem_iff}}
\end{proof}

\begin{checkpointcorollary}[The one-term annihilator for the chosen tame generator]
\label{kummer6-one-term}
In Theorem~\ref{kummer6-reciprocity}, suppose
$\psi(\phi_i)=0$ for $i\ne j$.  If $n\in\mathbb Z$ satisfies
$2\psi(\phi_j)\mid n$ in $R$, then
\begin{equation}
                              nz(\tau_j)=0
 \label{kummer6-tame-annihilator}
\end{equation}
for the chosen tame generator $\tau_j$, or indeed for any
element $\tau_j$ of the same inertia group.
\end{checkpointcorollary}

\begin{proof}
The reciprocity identity gives $2\psi(\phi_j)z(t_j)=0$.
At this prime the cyclotomic action is unramified, so the
restriction of $z$ to inertia is a continuous homomorphism
to an $\ell$-primary group.  The pro-$p_j$ wild-inertia image
is zero.  The remaining $\ell$-primary tame quotient, modulo
$\ell^\nu$, is cyclic of order $\ell^\nu$, generated by the
image of the normalized $t_j$.  Consequently
$z(\tau_j)=a z(t_j)$ for some $a\in R$.  Write
$n=2\psi(\phi_j)b$ in $R$ and multiply the vanishing identity
by $ab$.  No unit comparison between the two tame generators,
and no division by $2$, is required.
\proofcode{}{\src{New/Congruences/FirstOrder/KummerMaps}{692}{IsKummerMap.nsmul_apply_tameGenerator_eq_zero}}
\end{proof}

\subsubsection*{The dimension of the space of reductions}

Let $\mathcal K(T)=\{\psi_Y:Y\in\mathcal R(T)\}$, an
$R$-submodule of the functions $G\to R$.  Define
\[
 \overline{\mathcal K}(T)
     =\{\psi|_U\bmod\ell:\psi\in\mathcal K(T)\}
                  \subset\operatorname{Fun}(U,\mathbb F_\ell).
\]
This image is already an $\mathbb F_\ell$-subspace: scalar
multiplication by a residue class is induced by any lift of
that scalar to $R$.  Thus it equals the span called
\texttt{kummerReductions} in the source.

\begin{checkpointlemma}[The reductions are canonically identified]
\label{kummer6-reductions}
There is a canonical $\mathbb F_\ell$-linear isomorphism
\begin{equation}
 \operatorname{Red}_\ell\mathcal R(T)
           \xrightarrow{\sim}\overline{\mathcal K}(T).
 \label{kummer6-reduction-isomorphism}
\end{equation}
Both spaces are finite.  In particular this identification
loses no factor at $\ell=2$ and does not require lifting a
modulo-$\ell$ function to a cocycle modulo $\ell^\nu$.
\end{checkpointlemma}

\begin{proof}
The identification \eqref{kummer6-dual-identification} induces
\[
                   D/\ell D\simeq R/\ell R=\mathbb F_\ell.
\]
Restrict a function in
$\operatorname{Red}_\ell\mathcal R(T)$ to $U$ and apply this
identification pointwise.  For a representative $Y$ the result
is precisely $\psi_Y|_U\bmod\ell$, so the map is well defined
and surjective.  Every relation is zero outside $U$.
Consequently its pointwise reduction on the whole of $\Gamma$
is determined by its reduction on $U$.  The pointwise
identification is injective, proving injectivity and linearity
of \eqref{kummer6-reduction-isomorphism}.

For finiteness, put \(L=E(\mu_m)\), so \(U=G_L\).
The restrictions of the relations to \(U\) are homomorphisms
to the finite group \(D\), killed by \(m\) and unramified away
from the primes over \(T\). By the ray class quotient in the proof
of Lemma~\ref{selmer4-common-quotient}, all factor through one
finite group. There are finitely many such homomorphisms. The relations
are determined by their restrictions, so both reduction spaces are finite.
\proofcode{, formal context}{Lean proves finiteness in \src{New/Congruences/FirstOrder/KummerMaps}{764}{finite_kummerReductions} and the cardinal inequality in \src{New/Congruences/FirstOrder/KummerMaps}{785}{card_reductions_le}. Here the identification of the two pointwise images also gives the inverse linear map}
\end{proof}

\begin{checkpointtheorem}[Abundance of the admissible Kummer maps]
\label{kummer6-abundance}
For every $\nu>0$, every $e\ge0$, and every finite family
$x_1,\ldots,x_k$ of $\nu$-split data above distinct primes
of $F$, take \(T=S\). Then
\begin{equation}
                  \dim_{\mathbb F_\ell}
                     \overline{\mathcal K}(T)\ge k+1.
 \label{kummer6-abundance-dimension}
\end{equation}
Every map in $\mathcal K(T)$ has the Kummer type
\eqref{kummer6-kummer-type} and the even-class reciprocity
\eqref{kummer6-even-reciprocity}, for every finite coefficient
ring $O$ as above.  In particular, given any $k$ functions
$v_i:U\to\mathbb F_\ell$, some such map $\psi$ has reduction
outside their span.
\end{checkpointtheorem}

\begin{proof}
By Theorem~\ref{rel6-relations-mod-ell} and
Lemma~\ref{kummer6-reductions},
\[
 \ell^{\dim_{\mathbb F_\ell}\overline{\mathcal K}(T)}
       =|\operatorname{Red}_\ell\mathcal R(T)|\ge\ell^{k+1}.
\]
Since $\ell>1$, this proves \eqref{kummer6-abundance-dimension}.
The type and reciprocity statements were proved in
Lemma~\ref{kummer6-map-type} and
Theorem~\ref{kummer6-reciprocity}.  Finally the span of $k$
functions has dimension at most $k$, so it cannot contain
$\overline{\mathcal K}(T)$.  By its definition as an image,
a point outside that span is the reduction of an actual
map $\psi\in\mathcal K(T)$.
\proofcode{}{\src{New/Congruences/FirstOrder/KummerMaps}{825}{exists_card_lt_finrank_kummerReductions}}
\end{proof}

Theorem~\ref{kummer6-abundance} proves the existence assertion
previously stated in
\hyperref[triangle5-kummer-input]{the Kummer-abundance paragraph}.
The corresponding admissible map carries the avoidance set $T$,
the precise factor $2$ in reciprocity, and the chosen-tame-generator
annihilator of Corollary~\ref{kummer6-one-term}.  Its definition
and proof distinguish cocycles, cohomology classes and pointwise
reductions. These Kummer maps will be used in the induction of
Theorem~\ref{triangle5-uniform-triangle}.

\subsection{Uniform auxiliary-prime triangles and the Tate-twist cost}
\label{triangle5-section}

Theorem~\ref{kummer6-abundance} now supplies the arithmetic existence
assertion for the prime triangle.  The uniform index set, the triangular
induction, the passage to the even and odd parts, and the construction
of common integral root-chain factors are proved below.  The relation
count is a separate argument from the earlier ordinary dual-Selmer
descent. The local conditions and reciprocity were proved in
\S\ref{kummer6-section}.  The numerical odd-cocycle bound is
proved in Theorem~\ref{odd6-uniform-bound}.

The source locations are
\Slink{New/Congruences/FirstOrder/TrianglePrimes}{L119-L706}{TrianglePrimes},
\Slink{New/Congruences/FirstOrder/TateTwistCocycles}{L154-L298}{TateTwistCocycles},
and
\Slink{New/Congruences/FirstOrder/DenominatorBound}{L205-L387}{the simultaneous
root-chain application}.  Their real-subfield relation dependency is
now supplied by Theorems~\ref{rel6-relations-mod-ell} and
\ref{kummer6-abundance}, including the precise reduction space.

\subsubsection*{A finite set of evaluations independent of the exponent}
\label{triangle5-detection-subsection}

Let $E\subset\mathbb Q(\mu_N)$ be a CM field containing $\mu_{5040}$,
with $N>0$, and put $G=G_E$ and $\chi=\chi_\ell$.  Conjugation by the
fixed complex conjugation is denoted by $g\mapsto g^c$. Choose $a\in G$
whose image generates $\chi(G)$ topologically.  The coefficient
ring $O$ is the ring of integers of a finite extension of
$\mathbb Q_\ell$; replacing it by a finite Galois extension when needed
does not change the following assertions.  Write
\[
 A_\nu=O/\ell^\nu O,
 \qquad
 Z_e(S)=Z^1_{S,\mathrm{cont}}(G,A_\nu(\chi^{-e})),
\]
where $S$ is the allowed set of finite ramified places.  These are
modules of cocycles, not cohomology classes modulo coboundaries.

\begin{checkpointlemma}[Uniform detecting points]
\label{triangle5-detector}
There is a finite set $s\subset\ker\chi$, depending on $E,N,\ell,a$
but independent of $O,\nu,e$, with the following property:
\begin{equation}
 z\in Z_e(\{v:v\mid\ell\}),\quad z(a)=0,\quad
 z(g)=0\ (g\in s)
 \quad\Longrightarrow\quad z=0.
 \label{triangle5-detect-equation}
\end{equation}
Whenever $N\le y$ and $\ell\le y^2$, one may take $|s|\le6y^3$.
\end{checkpointlemma}

\begin{proof}
Put \(m=N\ell\), \(L=\mathbb Q(\mu_m)\), \(d=[L:\mathbb Q]\), and let
\(S\) be the places of \(L\) above \(\ell\). The last nonzero
\(\ell\)-multiple of a cocycle restricts to a homomorphism on \(G_L\):
the cyclotomic twist acts trivially on \(A_\nu[\ell]\) there.
Representatives of \(G/G_L\) and lifts of a basis of the maximal elementary
abelian \(\ell\)-quotient of \(G_L\) unramified outside \(S\) therefore
give a detecting set \(s_0\) in \(G\).

Since \(\mu_\ell\subset L\), Kummer theory represents the dual of this
quotient by classes in \(L^\times/L^{\times\ell}\) with valuations
divisible by \(\ell\) off \(S\). Dividing the divisor there by \(\ell\)
maps these classes to \(\operatorname{Cl}(\mathcal O_{L,S})[\ell]\).
The kernel is contained in the \(S\)-units modulo powers, of dimension
at most \(r_1(L)+r_2(L)+|S|\) by the unit theorem. By Minkowski each
ideal class has a representative of norm at most
\(B=2^d|\operatorname{disc}L|^{1/2}\) \cite[Ch.~I, \S\S5--7]{neukirch}.
At most \(B^2\zeta_L(2)\le B^2\zeta(2)^d\) ideals have this norm or
less, and \(|\operatorname{disc}L|\le m^d\). Thus \(h_L\le(8m)^d\).
Including at most \(d\) coset representatives gives
\(|s_0|\le d(3+\log_\ell(8m))\), with \(d\le N\ell\).
Let \(C=\overline{\langle a\rangle}\). Since \(\chi(C)=\chi(G)\),
each \(g\in s_0\) can be written \(g=h_g c_g\) with
\(h_g\in\ker\chi\) and \(c_g\in C\). If \(z(a)=0\), its closed
zero subgroup contains \(C\). Thus \(s=\{h_g:g\in s_0\}\) has the
required property.

Here \(N\ge[\mathbb Q(\mu_{35}):\mathbb Q]=24\) because
\(\mu_{35}\subset E\). If \(y\le\ell\le y^2\), then \(8N\le\ell^2\)
and the bound is at most \(6N\ell\le6y^3\).
If \(\ell<y\), it is at most
\(y^2(7+\log_2 y)\le y^3\) for \(y\ge24\).
\proofcode{}{\src{Lib/Cyclotomic/OddSha}{264}{New.OddPart.exists_detecting_points_mem_ker}.
Lean projects detectors for the exponent-\(N\ell^2\) class-field quotient
into \(\ker\chi\). The same projection here reuses the mod-\(\ell\)
Kummer detector}
\end{proof}

\subsubsection*{Reciprocity for the auxiliary Kummer maps}
\label{triangle5-kummer-subsection}

Put $F=E^+$, $G_\nu=\ker(\chi\bmod\ell^\nu)$ and
$R_\nu=\mathbb Z/\ell^\nu\mathbb Z$.  A Frobenius datum $x$ consists
of a degree-one finite place $w_x$ of $E$, a place of the algebraic
closure above it, and a geometric Frobenius $\phi_x$.  It is
$\nu$-split if $w_x\nmid\ell$ and $\phi_x\in G_\nu$.
Its chosen tame generator is $\tau_x$.  We exclude the finitely many
places ramified over $F$ whenever required; a degree-one unramified
place of $E$ then lies over a split place of $F$.

For $e>0$, define $\mathcal E_e(S)$ to consist of those cocycles in
$Z_e(\{v:v\mid\ell\}\cup S\cup\bar S)$ which satisfy
\begin{equation}
 z(g^c)=z(g),\qquad
 z(g)=0\quad
 \bigl(g\in D_v\cap\ker\chi,\ v\mid\ell\bigr).
 \label{triangle5-even-definition}
\end{equation}
This is exactly the even-class condition used below, uniformly for
all $O$.

An admissible Kummer map of exponent $e$, attached to a finite family
$x_1,\ldots,x_k$ of $\nu$-split data above distinct primes of $F$,
is a locally constant map $\psi:G\to R_\nu$, together with a finite
set $T$ of primes of $F$ containing those above $\ell$ and below the
$x_i$, with the following properties.  Its restriction to $G_\nu$ is
additive, and on that subgroup
\begin{equation}
 \psi(g^c)=-\psi(g),\qquad
 \psi(bgb^{-1})=\chi(b)^{e+1}\psi(g)
 \quad(b\in G).
 \label{triangle5-kummer-type}
\end{equation}
It also has the following reciprocity property.  Suppose $w_j$ is a
finite family of $\nu$-split data above distinct primes of $F$
outside $T$, and $z\in\mathcal E_e(\{w_j\})$ satisfies
$z(\phi_{x_i})=0$ for all $i$.  For tame generators $\gamma_j$
normalized using uniformizers over $F$,
\begin{equation}
              \sum_j 2\psi(\phi_{w_j})z(\gamma_j)=0.
 \label{triangle5-reciprocity}
\end{equation}
In particular, if $\psi(\phi_{w_i})=0$ for $i\ne j$, then
\begin{equation}
 2\psi(\phi_{w_j})\mid n\text{ in }R_\nu
 \quad\Longrightarrow\quad n z(\tau_{w_j})=0.
 \label{triangle5-one-term}
\end{equation}
Indeed, inertia acts trivially on the Tate twist away from $\ell$.
Its pro-$p$ wild subgroup has zero image in an $\ell$-primary module
when $p\ne\ell$, and the remaining image is generated by the value
on $\gamma_j$.  Thus $z(\tau_{w_j})$ is an integer multiple of
$z(\gamma_j)$, and \eqref{triangle5-one-term} follows from
\eqref{triangle5-reciprocity}.  No division by $2$ or by a tame
generator comparison factor is involved.

\paragraph{A lower bound for the dimension of the relations.}
\label{triangle5-kummer-input}
For every $\nu>0$, every $e>0$, and every family $x_1,\ldots,x_k$
as above, there is a finite $T$ for which the restrictions
$\psi|_{G_\nu}\bmod\ell$ of admissible Kummer maps span an
$\mathbb F_\ell$-space of dimension at least $k+1$.
This is Theorem~\ref{kummer6-abundance}: its subgroup $U$ is the
present $G_\nu$, and its maps have exactly the type and reciprocity
\eqref{triangle5-kummer-type}--\eqref{triangle5-reciprocity}.
The condition of at least four real places of $F$ is automatic
from $\mu_{16}\subset E$, by Lemma~\ref{kummer6-unramified}.

Theorem~\ref{rel6-relations-mod-ell} counts the restrictions of
dual Selmer cocycles and proves reciprocity off \(S\).
Theorem~\ref{kummer6-reciprocity} transfers the identity to \(E\)
with a factor of two. The corresponding formal statements are
\Slink{New/Congruences/FirstOrder/KummerMaps}{L813-L866}
{\texttt{exists\_\allowbreak card\_\allowbreak lt\_\allowbreak finrank\_\allowbreak kummerReductions}}
and its
\Slink{Lib/ClassField/GreenbergWiles/RelationsModL}{L429-L467}
{relation count}.

\subsubsection*{The finite construction of the triangle}
\label{triangle5-construction-subsection}

Let $\gamma=a^{-1}$, put $u=\chi(\gamma)$, and suppose
\begin{equation}
 N+t<y,\qquad
 u^j-1\mid\ell^h\quad(0<j<t),\qquad
 \ell\le y^2\text{ or }h=0.
 \label{triangle5-parameters}
\end{equation}
Let $W$ be a set of allowed Frobenius data.  We use the following
precise approximation condition on $W$: for every $\nu>0$ and
$g\in G$, some $\delta\in\ker\chi$ has the property that, in every
neighborhood of $\delta^{\ell^\nu}g$, one can choose a datum in $W$
avoiding any prescribed finite set of places.  The places can be
required to have degree one.  The source's condition
$W\in\operatorname{mostFrobeniiAt}(\delta^{\ell^\nu}g)$ is stronger
than this formulation and implies it by Chebotarev.

\begin{checkpointlemma}[Separation without dividing by a determinant]
\label{triangle5-separation}
Let $\psi_i:G_\nu\to R_\nu$ be additive maps.  If their reductions
are linearly independent as $\mathbb F_\ell$-valued functions,
their joint map to $R_\nu^r$ is surjective.  Suppose moreover that
each $\psi_i$ has Kummer type $e_i<t$ and $\psi_0$ has type $e<t$,
with the reduction of $\psi_0$ independent of the earlier maps of
type $e$.  There is $v\in G_\nu$ such that
\begin{equation}
 \psi_i(v)=0\quad\hbox{for all earlier }i,
 \qquad
 \psi_0(v)=D_e:=\prod_{\substack{0\le k<t\\k\ne e}}(u^e-u^k)
                    \pmod{\ell^\nu}.
 \label{triangle5-separating-values}
\end{equation}
\end{checkpointlemma}

\begin{proof}
The reduction of the joint image is all of $\mathbb F_\ell^r$:
otherwise a nonzero linear functional annihilating that image would
give a relation among the reduced functions.  The image is an
$R_\nu$-submodule.  If $M$ is the quotient of $R_\nu^r$ by this
image, then $M=\ell M$, hence $M=\ell^\nu M=0$.  This proves
surjectivity, including when the domain group is noncommutative.

Choose $v_0\in G_\nu$ with $\psi_0(v_0)=1$ and all earlier
type-$e$ values zero.  For an exponent $k\ne e$, replace any
$b\in G_\nu$ by
\[
 b'=(\gamma b\gamma^{-1})^A b^B,
 \qquad A\equiv u^{-1},\quad B\equiv-u^k\pmod{\ell^\nu},
\]
using integer representatives for $A,B$.  A map of type $d$ takes
at $b'$ the value $(u^d-u^k)\psi(b)$, by
\eqref{triangle5-kummer-type}.  Apply this operation once for every
$k<t$, $k\ne e$.  Maps of type different from $e$ acquire a zero
factor; the type-$e$ maps preserve their zero values and $\psi_0$
acquires the product $D_e$.  This proves
\eqref{triangle5-separating-values}.
\proofcode{}{\src{New/Congruences/FirstOrder/TrianglePrimes}{112}{New.Selmer.surjective_of_linearIndependent_cast},
\src{New/Congruences/FirstOrder/TrianglePrimes}{206}{New.Selmer.exists_separating_element}}
\end{proof}

\begin{checkpointtheorem}[A fixed finite index set at every depth]
\label{triangle5-uniform-triangle}
Assume the approximation condition on $W$ and
\eqref{triangle5-parameters}, in the CM setting stated above.  There is a finite linearly
ordered index set
\begin{equation}
 J=\{1,\ldots,t-1\}\times s,
 \qquad m=|J|=\max(t-1,0)|s|,
 \label{triangle5-index}
\end{equation}
ordered first by the exponent, with an increasing type map
$j\mapsto e_j$, such that for every $\nu>0$ one can choose
$\nu$-split data $(w_j,\tau_j,\phi_j)\in W$, indexed by this same
$J$, with distinct underlying primes of $F$. Set \(C=6y^5h\).
If \(t\le1\) put \(b=0\); otherwise take
\[
                b=v_\ell\!\left(4\prod_{j=1}^{t-1}(1-u^j)\right).
\]
The following assertions hold for all coefficient rings $O$:
\begin{enumerate}
\item $q_{w_j}\equiv1\pmod{\ell^\nu}$; the places and their
conjugates are pairwise distinct and avoid the prescribed fixed bad
places.
\item For every $0<e<t$ and $g\in s$, the index $j=(e,g)$ satisfies
$z(\phi_j)=2z(g)$ for every $z\in\mathcal E_e(\varnothing)$.
\item $D_e\mid\ell^b$ for every $0\le e<t$, and
$4(u^e-1)\mid\ell^b$ for $0<e<t$.
\item If $z\in\mathcal E_{e_j}(\{w_i:i\in J\})$ satisfies
$z(\tau_i)=0$ for $i<j$ and $z(\phi_i)=0$ for $i<j$ of type $e_j$,
then $\ell^b z(\tau_j)=0$.
\item $(|J|+|s|+1)b\le C$, and $a,s$ detect the cocycles
unramified away from $\ell$ as in
\eqref{triangle5-detect-equation}.
\end{enumerate}
The choices of \(s,J,m,b\) precede the choice of \(\nu\).
\end{checkpointtheorem}

\begin{proof}
Use Lemma~\ref{triangle5-detector} for $a=\gamma^{-1}$.
Fix a depth $\nu>0$ only after $s,J$ have been chosen.  At an index
$j=(e,g)$ suppose all earlier data and their Kummer maps $\psi_i$
have been chosen.  Apply Theorem~\ref{kummer6-abundance} to the
earlier data of type $e$.  It gives a map $\psi_j$, with avoidance set $T_j$,
whose reduction is outside the span of the preceding type-$e$
maps.  The earlier maps of each fixed type are linearly independent
by induction.  Lemma~\ref{triangle5-separation} supplies $v\in G_\nu$
for which all earlier maps vanish and $\psi_j(v)=D_e$.

Apply the approximation hypothesis for $W$ to
$g g^c v(v^c)^{-1}$.  For the resulting $\delta\in\ker\chi$, put
\begin{equation}
             \sigma=\delta^{\ell^\nu}g g^c v(v^c)^{-1}.
 \label{triangle5-frobenius-target}
\end{equation}
This element lies in $G_\nu$.  Additivity and oddness give, for
every earlier map and the new map,
\begin{equation}
                         \psi(\sigma)=2\psi(v).
 \label{triangle5-kummer-target}
\end{equation}
The $\delta^{\ell^\nu}$ contribution vanishes, the $g,g^c$
contributions cancel, and the $v,(v^c)^{-1}$ contributions add.
For an even cocycle $z\in\mathcal E_e(\varnothing)$ the same
calculation gives
\begin{equation}
                              z(\sigma)=2z(g).
 \label{triangle5-even-target}
\end{equation}
All factors act trivially on $A_\nu$ whenever this is needed in the
cocycle identity.  Alternatively, $v(v^c)^{-1}$ already lies in
$\ker\chi$, and comparison with its product with $v^c$ gives the
same cancellation directly.

There is one open neighborhood on which
\eqref{triangle5-kummer-target}, \eqref{triangle5-even-target},
and $\chi\equiv1\pmod{\ell^\nu}$ hold, uniformly over $O$ in the
even-cocycle assertion.  To justify this last uniformity, fix
$\nu,e$ and first use $R_\nu$ coefficients.  Evaluation on
$s\cup\{a\}$ is injective on all cocycles unramified outside
$\ell$, since the difference of two with the same evaluations
vanishes by Lemma~\ref{triangle5-detector}.  There are consequently
at most $|R_\nu|^{|s|+1}$ such cocycles.  Intersect their
neighborhoods of constancy.
Every additive homomorphism $O/\ell^\nu O\to R_\nu$ is
$R_\nu$-linear and preserves the scalar Tate-twist action.  These
homomorphisms separate points, since $O/\ell^\nu O$ is finite free
over $R_\nu$.  The same neighborhood therefore works for all $O$.

Now choose a datum in $W$ with Frobenius in this neighborhood,
excluding $T_j$, every earlier $T_i$, and the primes below all
earlier places.  The result satisfies
\begin{equation}
 \psi_i(\phi_j)=0\quad(i<j),\qquad
 \psi_j(\phi_j)=2D_{e_j}\pmod{\ell^\nu},\qquad
 z(\phi_j)=2z(g).
 \label{triangle5-inductive-values}
\end{equation}
This completes the finite induction.  At every later step, the
avoidance set $T_j$ remains excluded.

For \(t\ge2\), put \(\Pi_n(X)=\prod_{j=1}^n(1-X^j)\), with
\(\Pi_0=1\). Up to a unit, \(D_e=\Pi_e(u)\Pi_{t-1-e}(u)\).
The quotient \(\Pi_{t-1}(X)/(\Pi_e(X)\Pi_{t-1-e}(X))\) is the
Gaussian binomial polynomial in \(\mathbb Z[X]\), by its Pascal recurrence
\cite[(17.2.29), (17.2.32)]{dlmf}. Thus every \(D_e\) divides
\(\Pi_{t-1}(u)=D_0\). For \(0<e<t\), \(u^e-1\) also divides this
product. This proves assertion~3, and \eqref{triangle5-inductive-values}
gives \(2\psi_j(\phi_j)=4D_{e_j}\mid\ell^b\) in \(R_\nu\).
By \eqref{triangle5-parameters}, each factor of \(\Pi_{t-1}(u)\)
divides \(\ell^h\); also \(4\mid u-1\) since \(E\) contains \(\mu_4\).
Hence \(b\le th\le yh\). For \(t\le1\) the empty products give
assertion~3 directly.

Let $z$ be as in assertion 4.  Its vanishing on an earlier tame
generator, and its evenness, remove ramification at the earlier
place and its conjugate: on inertia the cocycle is a homomorphism
and its $\ell$-primary image is generated by that tame value.
Apply the reciprocity condition for $\psi_j$ to the remaining
places $w_i$, $i\ge j$.  They lie outside $T_j$; the required local
conditions at the earlier type-$e_j$ places hold by the assumed
Frobenius vanishing.  Moreover $\psi_j(\phi_i)=0$ for $i>j$, by
\eqref{triangle5-inductive-values}.  The one-term implication
\eqref{triangle5-one-term} now gives $\ell^b z(\tau_j)=0$.

Geometric Frobenius has cyclotomic value $q_{w_j}^{-1}$, so
$\phi_j\in G_\nu$ gives $q_{w_j}\equiv1\pmod{\ell^\nu}$.
Distinct underlying primes of $F$ give all the required pairwise
distinctness, including the conjugates.  Finally, when
$\ell\le y^2$, Lemma~\ref{triangle5-detector} gives \(|s|\le6y^3\).
Since \(t+2\le y\), the construction has
\(|J|+|s|+1\le (t+2)6y^3\le6y^4\).
Since \(b\le yh\), this gives the asserted cost. When \(h=0\)
the cost is zero for every finite detecting set.
\proofcode{}{\src{New/Congruences/FirstOrder/TrianglePrimes}{643}{New.Selmer.exists_isPrimeTriangle}.
Lean takes \(b=yh\) and requires \(4(u^e-1)^2\mid\ell^b\).
Here the common Gaussian-binomial denominator suffices because
Lemma~\ref{triangle5-even-kernel} uses only one power of \(u^e-1\)}
\end{proof}

\subsubsection*{The length bound from the even and odd parts}
\label{triangle5-cost-subsection}

This part assumes only the conclusions defining a prime triangle;
it does not assume or reprove the abundance input.
For $e\ge0$ let
\[
 L_e=\begin{cases}
 \displaystyle\bigcup_{v\mid\ell} I_v,&e=0,\\[2pt]
 \displaystyle\bigcup_{v\mid\ell}(D_v\cap\ker\chi),&e>0.
 \end{cases}
\]
Include all conjugate decomposition and inertia groups in these
unions, so the definitions do not depend on a choice of places
above $v$.  Let $\operatorname{Sha}^-_e(A_\nu)$ denote the cocycles unramified
outside $\ell$ which vanish on $L_e$, with the additional condition
$z(g^c)=-z(g)$ when $e>0$.  For $e=0$ impose no sign condition:
this module consists of everywhere-unramified homomorphisms.
This module is \texttt{shaOdd} in Lean.

Let $Z_f$ be the module of functions obeying the integral linear
relations annihilating all characteristic-zero crystalline
cocycles at the places above $\ell$.  The usual local crystalline
calculation gives
\begin{equation}
 z\in Z_f\cap Z^1(G,A_\nu(\chi^{-e}))
       \quad\Longrightarrow\quad z|_{L_e}=0.
 \label{triangle5-crystalline-vanishing}
\end{equation}
Here is the precise characteristic-zero fact used.  For $e>0$,
$H_f^1(K,V(-e))=0$ for a finite extension $K/\mathbb Q_\ell$ and
trivial coefficient space $V$; hence each crystalline cocycle is
a coboundary and vanishes where $\chi=1$.  For $e=0$ the crystalline
classes are unramified and the cocycles vanish on inertia.  The
first assertion follows from the crystalline local exact sequence:
the de Rham tangent quotient is zero and $1-\varphi$ is invertible
on $D_{\rm cris}(V(-e))$.  The exponent-zero case gives the usual
unramified one-dimensional factor.  Evaluation at any specified
element of $L_e$ is therefore one of the integral annihilating
linear relations.  It also annihilates every function obeying
those relations modulo $\ell^\nu$.  If the specified element is
conjugated into the chosen local decomposition group, the cocycle
formula transports its zero value back, because the element acts
trivially on the twist.  This proves
\eqref{triangle5-crystalline-vanishing}; it uses the characteristic-zero
local calculation, not a claim that arbitrary torsion crystalline
classes are torsion coboundaries.  Compare
\Slink{New/Congruences/FirstOrder/TateTwistCocycles}{L116-L152}{the
integral-relation argument in the source}.

\begin{checkpointlemma}[Residual even kernel]
\label{triangle5-even-kernel}
Let the data form a prime triangle with step exponent $b$.  Fix
$0<e<t$ and let $S\subset Z_e(\{v:v\mid\ell\})$ be an $O$-submodule
whose members vanish on $L_e$.  Set $d=u^e-1$ and assume
\begin{equation}
 d z(a)=0,\qquad
 (z+z\circ c)(\phi_j)=0\quad(e_j=e),
 \qquad z\in S.
 \label{triangle5-even-kernel-assumptions}
\end{equation}
Then
\begin{equation}
 \operatorname{length}_O(S/S[\ell^b])
        \le\operatorname{length}_O\operatorname{Sha}^-_e(A_\nu).
 \label{triangle5-even-kernel-length}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Conjugation preserves the cyclotomic character, the set of allowed
ramified places, and $L_e$.  Thus
\[
 \mathcal A:S\longrightarrow\operatorname{Sha}^-_e(A_\nu),
 \qquad\mathcal A(z)=z\circ c-z,
\]
is an $O$-linear map.  Its kernel consists of even $z$.  For such
$z$, put $w=z+z\circ c=2z$.  This is an even class unramified
outside $\ell$.  For each $g\in s$, the triangle provides an index
$j$ of type $e$ with
\[
                    4z(g)=2w(g)=w(\phi_j)=0.
\]
The cocycle $4dz$ vanishes on $s$ and at $a$, by
\eqref{triangle5-even-kernel-assumptions}.  Detection gives
$4dz=0$. Since \(4d\mid\ell^b\), it follows that \(\ell^bz=0\).
Thus $\ker\mathcal A\subset S[\ell^b]$.  The quotient
$S/S[\ell^b]$ is a quotient of $S/\ker\mathcal A$, and the latter
embeds in $\operatorname{Sha}^-_e(A_\nu)$.  Taking lengths proves the result.
In particular this proof remains valid at $\ell=2$.
\proofcode{, comparison}{\src{New/Congruences/FirstOrder/TateTwistCocycles}{166}{relLength_torsionBy_le_length_shaOdd}.
The detector above already kills \(4dz\), so a single factor \(d\) suffices}
\end{proof}

\begin{checkpointtheorem}[Tate-twist triangle cost]
\label{triangle5-triangle-cost}
Assume a prime triangle as in Theorem~\ref{triangle5-uniform-triangle},
fix $0\le e<t$, and let
\[
 Z\subset Z_e(\{v:v\mid\ell\}\cup\{w_j,\bar w_j:j\in J\})
\]
be an $O$-submodule.  Suppose every member of $Z$ unramified
outside $\ell$ satisfies $(u^e-1)z(a)=0$.  Define
\[
 \tau'_j=(\tau_j^c)^{-1},\quad
 \phi'_j=(\phi_j^c)^{-1},\quad
 I_e=\{j:e_j=e\},\quad
 Z_0=\{z\in Z:z|_{L_e}=0\},
\]
and let
\begin{equation}
 B_e=\operatorname{length}_O\bigl(Z/(Z\cap Z_f)\bigr)
       +\operatorname{length}_O\operatorname{Sha}^-_e(A_\nu).
 \label{triangle5-cost-number}
\end{equation}
Then $Z,\tau,\tau',\phi,\phi',I_e$ have
$\operatorname{HasTriangleCost}$ with multiplier $\ell^b$ and
cost $B_e$.  Explicitly:
\begin{enumerate}
\item If $j\in I_e$, $z\in Z_0$, and
\[
 z(\tau_i)=z(\tau'_i)\quad(i<j),\qquad
 z(\phi_i)=z(\phi'_i)\quad(i<j,\ i\in I_e),
\]
then $\ell^bz(\tau_j)=\ell^bz(\tau'_j)$.
\item If $S\subset Z_0$ and every $z\in S$ vanishes on all
$\tau_j,\tau'_j$ and satisfies $z(\phi_j)=z(\phi'_j)$ for
$j\in I_e$, then
\begin{equation}
 \operatorname{length}_O(Z/Z_0)
   +\operatorname{length}_O(S/S[\ell^b])\le B_e.
 \label{triangle5-cost-bound}
\end{equation}
\end{enumerate}
\end{checkpointtheorem}

\begin{proof}
Because $\chi(\tau_j)=1$ and $\chi(\phi_j)\equiv1$ modulo
$\ell^\nu$, the cocycle formula for inverses gives
\[
 z(\tau'_j)=-z(\tau_j^c),\qquad
 z(\phi'_j)=-z(\phi_j^c).
\]
For $e>0$ the even part $z+z\circ c$ lies in
$\mathcal E_e(\{w_j\})$.  Agreement of the paired values in
assertion 1 says exactly that this even part vanishes on the
earlier tame generators and the earlier same-type Frobenii.
The triangular vanishing assertion therefore proves assertion 1.
For $e=0$, $I_e$ is empty and assertion 1 has no instances.

By \eqref{triangle5-crystalline-vanishing},
$Z\cap Z_f\subset Z_0$, so
\[
 \operatorname{length}_O(Z/Z_0)
       \le\operatorname{length}_O\bigl(Z/(Z\cap Z_f)\bigr).
\]
For $S$ as in assertion 2, vanishing at both tame generators
removes ramification at every $w_j$ and $\bar w_j$.  Thus its
members are unramified away from $\ell$.  If $e=0$, they belong
directly to $\operatorname{Sha}^-_0(A_\nu)$, giving the desired second length
bound.  If $e>0$, paired Frobenius agreement is equivalent to
$(z+z\circ c)(\phi_j)=0$ for $j\in I_e$.  The other hypotheses
of Lemma~\ref{triangle5-even-kernel} follow from the assumptions
on $Z$ and $Z_0$.  Apply that lemma and add the two length bounds.
\proofcode{, formal context}{\rangeref{Lib/Cyclotomic/OddSha}{L645-L679}{OddSha},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

No cardinality of an even Selmer group appears in
\eqref{triangle5-cost-number}.  The odd-cocycle term is essential.
The next subsections construct the integer and prove the finite
length estimates used in
\Slink{Lib/Cyclotomic/OddSha}{L645-L679}{OddSha}:
for all $e<t$ and all depths its length is bounded by $v_O(X_-)$
for \(X_-=\mathcal X\) of \eqref{odd6-global-integer}, with
\(\mathcal X\le h_E T^{24T^5}\) and \(T=N+t+3\).
The coefficient ring must contain the values of all Dirichlet
characters modulo \(N\). Theorem~\ref{odd6-uniform-bound} proves the
bound by the refined Coates--Sinnott theorem at odd primes and by
Stickelberger's theorem and Kummer theory at \(2\).

\begin{checkpointcorollary}[Application to the tied character cocycles]
\label{triangle5-character-bridge}
In the finite common-Ribet construction, take
$\chi_e=\chi^{-e}$ and $p=\ell^\nu$.  Assume the family $u_x$ is
continuous and unramified outside $\ell$, a fixed finite set of old
places away from $\ell$, and the new places $w_j,\bar w_j$.
The old elements $\delta_w$ are tame generators covering all those
old places, including their conjugates.  Assume the scalar
normalizing element $\gamma_*$ of
\eqref{ribet5-normalizer} belongs to an inertia group at a place
away from $\ell$.  This $\gamma_*$ is the element denoted by
$\gamma=\gamma_\pi$ in that equation; it is distinct in role from
the cyclotomic generator $a^{-1}$ used above.

Let $Z$ be any $O$-submodule of the character cocycles read from
the tied rows, so that its members preserve the $O$-linear
relations among $u_x(g)-1$, vanish at the $\delta_w$, and obey
\eqref{ribet5-character-fixed}.  Then evaluation on
\begin{equation}
 s'=\{a\}\cup s\cup\{\tau_j,\tau'_j:j\in J\}
 \quad\hbox{is injective on }Z,
 \qquad |s'|\le2(|J|+|s|+1).
 \label{triangle5-full-detecting-set}
\end{equation}
Moreover $Z$ has the triangle cost of
Theorem~\ref{triangle5-triangle-cost}.  Its local term is bounded
by the crystalline colength of the ambient module of
relation-preserving character cocycles.  These are precisely the
character detection and cost hypotheses in
\eqref{ribet5-triangle-cost}.
\end{checkpointcorollary}

\begin{proof}
Lemma~\ref{fit5-graph} makes each relation-preserving cocycle
continuous and zero wherever all $u_x(g)$ equal $1$; apply its
finite-coefficient version, or embed $O/\ell^\nu O$ into $K/O$
by $x\mapsto\ell^{-\nu}x$.  Thus the cocycle is initially
unramified outside the indicated old and new places and $\ell$.
On inertia away from $\ell$, $\chi_e=1$, so the restriction is a
homomorphism to an $\ell$-primary group.  Its wild-inertia image
is zero, and its tame image is generated by the value at a tame
generator.  The equalities $z(\delta_w)=0$ therefore remove all
old ramification.  We have obtained the ramification hypothesis
of Theorem~\ref{triangle5-triangle-cost}.

Whenever such a $z$ is unramified outside $\ell$, the stated
inertial hypothesis implies $z(\gamma_*)=0$.  The tied-normalizer
row gives
\[
 (\chi_e(g)-1)\bigl(c_1z(\gamma_*)+z(a)\bigr)=0
                         \qquad(g\in G),
\]
as proved in Lemma~\ref{ribet5-read-character}.  Taking $g=a$
now gives $(u^e-1)z(a)=0$, exactly the prerequisite of
Theorem~\ref{triangle5-triangle-cost}.  In the application the
scalar normalizer is chosen in inertia at the original level,
away from $\ell$, so the inertial hypothesis is the one actually
available.

If $z$ vanishes on $s'$, the two new tame values remove all new
ramification.  Lemma~\ref{triangle5-detector} then gives $z=0$
from its values at $a,s$.  Applying this to differences proves
injectivity.  The displayed cardinality bound follows from
$|s'|\le |s|+1+2|J|$.  If $\mathcal R_e$ denotes the ambient
module of relation-preserving character cocycles, the inclusion
\[
 Z/(Z\cap Z_f)\lhook\joinrel\longrightarrow
                  \mathcal R_e/(\mathcal R_e\cap Z_f)
\]
bounds its local length by
$\operatorname{crystallineColength}(\chi_e,u,\nu)$.
Finally the polynomials $H_j$ constructed below satisfy
$H_j(1)=1$, and $\chi_e(\phi_j),\chi_e(\phi'_j)\equiv1$ modulo
$\ell^\nu$.  Their evaluations therefore satisfy the congruence
\eqref{ribet5-epsilon-mod-p}.  The character separation required
in \eqref{ribet5-character-separation} is exactly $D_e\mid\ell^b$
from the prime triangle.  This checks the remaining character
hypotheses with the stated uniform bound on the number of
detecting elements.
\proofcode{, formal context}{\rangeref{Lib/Cyclotomic/OddSha}{L645-L679}{OddSha},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

In the notation of the numerical allowance, one may consequently
take $k=|J|$, $n_{\rm test}=|s|+1$, $n_{\rm det}=|s'|$, and
step exponent \(b\le yh\). Assertion~5 of
Theorem~\ref{triangle5-uniform-triangle} and
\eqref{triangle5-full-detecting-set} give exactly
\eqref{budget5-counts}.  The factor two for the conjugate tame
generators is already included in that allowance.

\subsubsection*{Common integral root-chain factors at the chosen primes}
\label{triangle5-root-chain-subsection}

We record the finite algebra which turns a root chain for each weak
system into a single integral polynomial for each auxiliary place.
All integrality in this subsection is $\ell$-adic, transported
through the fixed isomorphism $\iota:\mathbb C\simeq
\overline{\mathbb Q}_\ell$ when a complex polynomial occurs.

\begin{checkpointlemma}[An integral multiple with value one]
\label{triangle5-integral-multiple}
Let $A,A',B,C\in\overline{\mathbb Q}_\ell[X]$, with $B$ monic and
$C$ integral.  Suppose coefficientwise modulo the maximal ideal
\[
                          AB\equiv C\equiv A'B,
 \qquad |A'(1)|_\ell\ge1.
\]
Then $A$ is integral, $A(1)$ is a unit, and
$H=A/A(1)$ is integral with $H(1)=1$ and $A\mid H$.
\end{checkpointlemma}

\begin{proof}
The Gauss norm on polynomials is multiplicative, and a monic
polynomial has Gauss norm at least one.  From $AB\equiv C$ and
the integrality of $C$ one obtains $\|AB\|_{\rm G}\le1$, hence
$\|A\|_{\rm G}\le1$.  Also
$\|(A-A')B\|_{\rm G}<1$, so $\|A-A'\|_{\rm G}<1$ and
$|A(1)-A'(1)|_\ell<1$.  If $|A(1)|_\ell<1$, the ultrametric
inequality contradicts $|A'(1)|_\ell\ge1$.  Thus $|A(1)|_\ell=1$,
and the asserted formula for $H$ proves everything.
The strict Gauss bounds are legitimate because each polynomial
has only finitely many coefficients.  Compare
\Slink{New/Congruences/FirstOrder/HeckeStrings}{L155-L211}{the
monic-cancellation calculation}.
\proofcode{}{\rangeref{New/Congruences/FirstOrder/HeckeStrings}{L155-L211}{HeckeStrings}}
\end{proof}

Let $\mathcal X$ be the finite set of systems at the fixed base
level.  Write $\rho_x$ for their Galois representations, $\alpha$
for the normalizing character, and $N_x=\alpha\rho_x$.  The
representation-theoretic inputs needed here are the following
ones from the preceding local discussion:
\begin{enumerate}
\item The characteristic polynomials of $N_x(g)$ are integral.
A weak lift means that $1$ is a root of those polynomials for
every $g\in G$.
\item At a good split place $w\nmid\ell$, spherical compatibility
makes the Hecke polynomial annihilate $\rho_x(\phi_w)$.  The
normalizing scalar $z_0=\iota^{-1}(\alpha(\phi_w))^{-1}$ satisfies
$|z_0|^2q_w^t=q_w^n$ in the complex absolute value.
\item The spherical unitary root-string implication proved in
Lemma~\ref{first5-root-string} says that this root $z_0$ yields all
roots $z_0q_w^i$, $0\le i<t$.  Thus, for a weak lift,
\begin{equation}
 P_{x,w}(z_0X)=T_{x,w}(X)\prod_{0\le i<t}(X-q_w^i).
 \label{triangle5-complex-chain}
\end{equation}
The factors are distinct because $q_w>1$.
\item For most Frobenius data, the attached-representation
condition gives coefficientwise congruence of the Hecke
polynomial and $\operatorname{char}(\rho_x(\phi_w))$ modulo the
$\ell$-adic maximal ideal.  This can be imposed simultaneously
for the finitely many $x\in\mathcal X$.
\end{enumerate}
The step from item 2 to the initial root is elementary: an
annihilating polynomial vanishes at every eigenvalue of the
matrix, and $N_x(\phi_w)$ has eigenvalue $1$.  Items 2 and 4
state the precise compatibility input; the present argument
does not deduce them from a characteristic-polynomial congruence.

For such a datum put
\[
 B_\phi(X)=\prod_{0\le i<t}(X-\chi(\phi)^{-i}),\qquad
 C_{x,\phi}(X)=\operatorname{char}(N_x(\phi)).
\]
Transporting \eqref{triangle5-complex-chain} through $\iota$ and
normalizing a degree-$n$ characteristic polynomial gives
\begin{equation}
 \bigl(\alpha(\phi)^n\iota(T_{x,w})\bigr)B_\phi
                    \equiv C_{x,\phi}.
 \label{triangle5-chain-congruence}
\end{equation}
The scalar $\alpha(\phi)$ has $\ell$-adic norm one, since it is
the value of a continuous character of the compact group $G$.
If $C_{x,\phi}\equiv S B_\phi$ with $|S(1)|_\ell\ge1$, apply
Lemma~\ref{triangle5-integral-multiple} to
$A=\alpha(\phi)^n\iota(T_{x,w})$ and $A'=S$.  It gives an
integral polynomial $H_{x,w}$ with $H_{x,w}(1)=1$, divisible by
$\iota(T_{x,w})$.  Thus
\eqref{triangle5-complex-chain} is precisely the required
$\operatorname{HasRootChain}(P_{x,w},H_{x,w},q_w,z_0,t)$.
This proves the finite algebra in
\Slink{New/Congruences/FirstOrder/HeckeStrings}{L345-L416}{eventually\_\allowbreak exists\_\allowbreak hasRootChain}
from the listed representation inputs and the local root-string
lemma.

\begin{checkpointlemma}[The scalar shift preserves all triangle tests]
\label{triangle5-scalar-shift}
Let $T:G\to\operatorname{GL}_r(\overline{\mathbb Q}_\ell)$ be the
continuous main representation after the auxiliary character twist.  Suppose
there is $\eta\in\ker\chi$ with $T(\eta)=zI_r$ and
\[
 |(z^{\ell^\nu})^j-1|_\ell=1
 \quad(\nu\ge0,\ 1\le j\le4r+2).
\]
For every $\nu$ and $g\in G$ some $\delta=\eta^i$ has
$\chi(\delta)=1$ and
\[
       \det(1-T(\phi))\text{ is a unit}
       \quad\hbox{for all }\phi\hbox{ sufficiently near }
                            \delta^{\ell^\nu}g.
\]
Consequently the condition $|\operatorname{char}(T(\phi))(1)|_\ell
\ge1$ can be included in $W$ in
Theorem~\ref{triangle5-uniform-triangle}, together with the finitely
many root-chain conditions just described.
\end{checkpointlemma}

\begin{proof}
The characteristic coefficients of $T(g)$ are integral.  One can
see this directly from compactness: the powers of $T(g)$ and their
inverses lie in a bounded set, so each eigenvalue has absolute
value one.  Consider the integral polynomial
$P(Z)=\det(1-ZT(g))$, of degree at most $r$ and constant term $1$.
The $r+1$ residue classes
$1,z^{\ell^\nu},\ldots,(z^{\ell^\nu})^r$ are distinct.  Its
nonzero reduction cannot vanish at all of them, so
$P((z^{\ell^\nu})^i)$ is a unit for some $0\le i\le r$.
Since
$T((\eta^i)^{\ell^\nu}g)=(z^{\ell^\nu})^iT(g)$,
this is the desired unit determinant at the center point.
Continuity gives the neighborhood assertion.

Intersect this open condition with the root-chain conditions for
the finite family $\mathcal X$ and the cofinite conditions
excluding bad places and the base level.  The most-Frobenii
condition and Chebotarev allow a datum in every sufficiently
restricted neighborhood, after any further finite exclusions.
This is the approximation property required of $W$.  In the
application $\eta$ comes from scalar inertia at the original
level, where the auxiliary twist is trivial; hence the scalar
identity for the twisted $T$ is indeed the displayed one.
The use of $\delta^{\ell^\nu}$ is essential: it contributes zero
to all $R_\nu$-valued triangle tests in
\eqref{triangle5-frobenius-target}.
\proofcode{, formal context}{\rangeref{New/Congruences/FirstOrder/HeckeStrings}{L345-L416}{HeckeStrings},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

Finally, suppose a fixed base system $x_0$ has the lift trace
\begin{equation}
 \operatorname{tr}N_{x_0}(g)
       =\operatorname{tr}T(g)+\sum_{0\le i<t}\chi(g)^{-i}
                         \quad(g\in G).
 \label{triangle5-lift-trace}
\end{equation}
Apply this identity to $g^k$ for all $k\ge1$.  Newton identities
in characteristic zero give
\begin{equation}
 C_{x_0,g}(X)=\operatorname{char}(T(g))(X)B_g(X).
 \label{triangle5-lift-polynomial}
\end{equation}
There are only finitely many weak base systems $x$ whose
characteristic coefficients are congruent to those of $x_0$ at
every $g$.  Call this set $\mathcal X_{\rm near}$.  For the primes
supplied by Theorem~\ref{triangle5-uniform-triangle} with the $W$
of Lemma~\ref{triangle5-scalar-shift}, the preceding polynomial
argument applies to every $x\in\mathcal X_{\rm near}$ with
$S=\operatorname{char}(T(\phi_j))$.  Define
\begin{equation}
                  H_j=\prod_{x\in\mathcal X_{\rm near}}H_{x,w_j}.
 \label{triangle5-common-factor}
\end{equation}
Then $H_j$ is integral and $H_j(1)=1$.  Each $T_{x,w_j}$ divides
its corresponding factor and hence divides $H_j$, so the same
$H_j$ gives \eqref{first5-root-chain} at \(w_j\) for
every nearby weak base-level system.  All these finitely many polynomials lie in one finite
coefficient extension if such an extension is needed for the
subsequent integral algebra.

\subsubsection*{Choice of the exponent \(\nu\)}
\label{triangle5-order-subsection}

The separator $n_0$ of the earlier denominator argument depends
only on the finite base-level systems.  The fixed stabilizer
integer $c_*$ is also base data. In the denominator application, the
\hyperref[budget5-triangle-choice]{choice of \(u,h\) for the denominator estimate}
verifies \eqref{triangle5-parameters} before this step.
Equation~\eqref{triangle5-index}
determines $m$ independently of \(\nu\). We may therefore choose
$\nu>0$ large enough that
\begin{equation}
                (n_0c_*^2)^{m+1}\mid\ell^\nu
 \label{triangle5-depth-choice}
\end{equation}
in the coefficient valuation ring, and only then choose the
auxiliary primes, the larger-level systems, and their common
polynomials $H_j$.  For example it suffices that
\[
 \nu\ge(m+1)v_\ell(n_0c_*^2),
\]
where $v_\ell(\ell)=1$; take an integer ceiling and increase it to
at least one.  The divisibility is in the local coefficient
ring, not an assertion that a general integer has no prime
factors other than $\ell$.

Theorem~\ref{kummer6-abundance} bounds the number of auxiliary primes
in the construction leading to \eqref{triangle5-cost-number}. The
congruences between roots and the compatibility of the spherical Hecke
operators give the common factors \(H_j\). Equation~\eqref{triangle5-depth-choice}
specifies the modulus for polynomial cancellation. The uniform length
bound of Theorem~\ref{odd6-uniform-bound} follows from
Lemma~\ref{odd-large-fitting} at odd coefficient primes and
Lemma~\ref{odd6-length-from-detection} at \(2\).
The scalar-inertia property for the chosen main rows is supplied
by Theorems~\ref{assembly15-main-selmer} and \ref{rankone16-selmer};
Theorem~\ref{assembly16-ambient-family} supplies the two stated
compatibility properties.  Together with the preceding
prime-triangle construction, these give the required arithmetic
and local representation setup, with the stipulated lift trace
\eqref{triangle5-lift-trace} retained.  These dependencies remain
separate from the finite induction and the even/odd length estimate.

\clearpage
\section{Cyclotomic cocycles and the common congruence polynomial}\label{full:cyclotomic}
Theorem~\ref{odd6-uniform-bound} bounds the length of the odd part of a
module of cyclotomic cocycles. This bound enters the construction of the
common congruence polynomial in Theorem~\ref{ribet5-common-polynomial}.

\label{odd6-section}

A common multiple of generalized Bernoulli values controls the length.
For odd coefficient primes the refined Coates--Sinnott theorem bounds
the length of a Galois cohomology group. For the prime \(2\),
Stickelberger's theorem gives an annihilator and Kummer theory bounds
the number of evaluations needed to detect a cocycle. The formal finite-level estimate is
\Slink{Lib/Cyclotomic/OddSha}{L645-L679}
{\nolinkurl{exists_length_shaOdd_le}}.

Let \(\ell\) be a prime and \(N\ge1\) an integer. Let \(\mu_N\) denote
the group of \(N\)-th roots of unity, \(E\subseteq\mathbb Q(\mu_N)\)
a CM field, \(G_E=\operatorname{Gal}(\overline{\mathbb Q}/E)\), and
\(D_v\subset G_E\) a decomposition group at \(v\). Let \(\mathcal O\)
be the ring of integers of a finite extension of \(\mathbb Q_\ell\),
with normalized valuation \(v_{\mathcal O}\). Assume that \(\mathcal O\)
contains the values of all characters of \(A=(\mathbb Z/N\mathbb Z)^\times\).
For an integer \(\nu\ge0\), put \(R_\nu=\mathcal O/\ell^\nu\mathcal O\).
Write \(\epsilon\) for the \(\ell\)-adic cyclotomic character and \(c\)
for complex conjugation. For \(e>0\), the module \(S_{e,\nu}\) consists
of locally constant functions \(x:G_E\to R_\nu\) such that
\[
 x(gh)=x(g)+\epsilon(g)^{-e}x(h),\qquad
 x(cgc)=-x(g),
\]
which vanish on inertia away from \(\ell\), and on
\(D_v\cap\ker\epsilon\) for every place above \(\ell\).
For \(e=0\), let \(S_{0,\nu}\) be the everywhere unramified
continuous homomorphisms \(G_E\to R_\nu\), with no parity restriction.
In both cases the elements are cocycles themselves, including those
that are coboundaries. This is the Lean definition of
\Slink{Lib/GaloisRep/Main/SelmerModules}{L170-L208}{\texttt{shaOdd}}.

\paragraph{Generalized Bernoulli values.}
Fix an integer \(t\ge0\). For \(0<e<t\) put \(n=e+1\),
\(C_e=(e+2)!(e+1)N\), and
\[
 v_\psi=-2C_e L(-e,\psi),\qquad
 d_e=\left|\prod_{\psi(-1)=(-1)^n}v_\psi\right|,\qquad
 X_e=d_e\prod_{a\in\{N+1,2N+1\}}(a^e-1)(a^n-1).
\]
Here \(\psi\) runs over Dirichlet characters modulo \(N\) satisfying
\(\psi(-1)=(-1)^n\), including imprimitive characters of this parity.
Write \(T=N+t+3\).

\begin{checkpointlemma}[A common multiple of generalized Bernoulli values]
\label{odd6-bounded-integer}
The \(v_\psi\) are nonzero algebraic integers and \(d_e,X_e\) are positive
integers, with \(X_e\le T^{T^2}\). For \(a\equiv1\bmod N\), \(a>0\),
and \(m\ge1\) prime to \(a\),
\begin{equation}\label{odd6-voronoi}
 (a^n-1)v_\psi\equiv
 2C_ea^e\sum_{j=0}^{Nm-1}\left\lfloor\frac{aj}{Nm}\right\rfloor
                j^e\psi(j)\pmod {m\mathbb Z[\psi]} .
\end{equation}
Here \(\mathbb Z[\psi]\) is the ring generated by the values of \(\psi\).
\end{checkpointlemma}

\begin{proof}
Write \(B_n(X)\) for the Bernoulli polynomial with \(B_1(X)=X-\tfrac12\).
For each \(0\le j<N\), the difference formula for Bernoulli polynomials gives
\[
 F_j(X)=\frac{N^n}{n+1}
 \left(B_{n+1}\left(X+\frac jN\right)-B_{n+1}\left(\frac jN\right)\right),
 \qquad F_j(m)=\sum_{i=0}^{m-1}(j+iN)^n\quad(m\ge0).
\]
The polynomial \(F_j\) is integer-valued on nonnegative integers. Its
Newton expansion in \(\binom Xk\), \(0\le k\le n+1\), has integral
coefficients \cite[Remark~3(i)--(ii)]{frisch13}. Indeed, successive
evaluation at \(X=0,1,\ldots,n+1\) gives a unit lower triangular
integer matrix \((\binom ik)\). Thus
\((n+1)!F_j\in\mathbb Z[X]\). Its constant term is zero and its
linear coefficient is \(\beta_j=(n+1)!N^nB_n(j/N)\), by
\(B_{n+1}'=(n+1)B_n\). Evaluating modulo \(m^2\) gives
\begin{equation}
 (n+1)!\sum_{i=0}^{m-1}(j+iN)^n\equiv m\beta_j\pmod{m^2\mathbb Z}.
 \label{odd6-progression}
\end{equation}

Set \(f=Nm\), and assume \((a,m)=1\), \(a\equiv1\pmod N\).
Multiplication by \(a\) permutes residues modulo \(f\).
For \(k_j=\lfloor aj/f\rfloor\), expand
\((aj-fk_j)^{e+1}\) modulo \(f^2\); its character value is
\(\psi(j)\).  Summing gives
\[
 (a^{e+1}-1)\sum_{j<f}\psi(j)j^{e+1}
 \equiv(e+1)a^ef\sum_{j<f}k_jj^e\psi(j)\pmod {f^2\mathbb Z[\psi]}.
\]
Multiply by \((e+2)!\), partition the first sum into residue
classes modulo \(N\), apply \eqref{odd6-progression}, and cancel
the integer \(m\) in \(\mathbb Z[\psi]\). The resulting
congruence is \eqref{odd6-voronoi}, since
\[
       v_\chi=2\sum_{j=0}^{N-1}\chi(j)\beta_j=-2C_eL(-e,\chi).
\]
The equality follows by grouping \(L(s,\chi)\) into residue classes
and using \(\zeta(1-k,u)=-B_k(u)/k\) at \(k=e+1\)
\cite[p.~255, (8), and p.~264, (17)]{apostol76}.
For \(N=1\) use \(B_{e+1}(1)=B_{e+1}(0)\).
If \(\chi^*\) induces \(\chi\) primitively, the parity condition
makes the gamma factor at \(-e\) finite; the functional equation
and the Euler product at \(e+1>1\) give \(L(-e,\chi^*)\ne0\).
To recover \(L(-e,\chi)\), multiply by \(1-\chi^*(p)p^e\) for each
\(p\mid N\) with \(p\nmid\operatorname{cond}(\chi^*)\).
These factors are nonzero since \(p^e>1\). Thus every
\(v_\chi\) is a nonzero algebraic integer.

Galois conjugation permutes these nonzero algebraic integers, so their
product is a nonzero rational integer. In particular each \(v_\chi\)
divides \(d_e\) in the ring of integers containing the character values.
The two choices \(N+1,2N+1\) are relatively prime, so at least one
is an \(\ell\)-adic unit for each \(\ell\).

For \(k\ge1\), integrating \(B_k=B_{k+1}'/(k+1)\) on \([0,1]\)
gives zero since \(B_{k+1}(1)=B_{k+1}(0)\). Thus \(B_k\) has
a zero there. Now \(B_k'=kB_{k-1}\) and \(B_0=1\) give
\(\|B_k\|_{\infty,[0,1]}\le k!\) by induction.
Thus
\(\lvert v_\chi\rvert\le 2\varphi(N)(e+2)!N^{e+1}(e+1)!\le T^{3e+6}\).
There are at most \(N\) factors in \(d_e\). The four extra factors in
\(X_e\) have product at most \(T^{8e+4}\), since \(2N+1\le T^2\).
Hence
\[
 \log_T X_e\le N(3e+6)+8e+4
 \le4(N+2)(e+2)\le(N+e+4)^2\le T^2 .
\]
\proofcode{}{The special-value identity, parity test and finite congruence
are \src{Lib/Cyclotomic/Voronoi}{167}{sum_mul_bernoulli_eq_neg_mul_LFunction},
\src{Lib/Cyclotomic/Voronoi}{195}{sum_mul_bernoulli_ne_zero} and
\src{Lib/Cyclotomic/Voronoi}{250}{voronoi_congruence_bernoulli}.
The code constructs its multiple by a parity-corrected determinant in
\src{Lib/Cyclotomic/Voronoi}{393}{exists_isStickelbergerBound}.
The Newton expansion gives the progression congruence directly,
and \(d_e\) is the product over the characters of the required parity}
\end{proof}

\subsection{The length bound at finite cyclotomic level}
\label{odd7-uniform-section}

\begin{checkpointlemma}[Odd coefficient primes]\label{odd-large-fitting}
Let \(0<e<t\) and \(\ell\) be odd. Then
\[
 \operatorname{length}_{\mathcal O}S_{e,\nu}
       \le [E:\mathbb Q]\,v_{\mathcal O}(X_e).
\]
If \(\ell>T\), the right hand side may be replaced by \(v_{\mathcal O}(d_e)\).
\end{checkpointlemma}

\begin{proof}
First take coefficients \(\mathbb Z/\ell^\nu\). A coboundary for the
twist \(-e\) takes the same value at \(g\) and \(cgc\). Since \(2\)
is a unit, the odd cocycles inject into cohomology. Their classes lie
in the image of \(P=(1+(-1)^nc)/2\), since \(c\) acts on the
coefficients by \((-1)^e\).

Choose \(a\in\{N+1,2N+1\}\) prime to \(\ell\). At each \(v\mid\ell\)
the cyclotomic image of inertia contains \(a\). Indeed, local inertia
surjects onto the Galois group of the totally ramified extension
\(\mathbb Q_\ell(\mu_{\ell^\infty})/\mathbb Q_\ell\). A lift of \(a\)
fixes the prime-to-\(\ell\) roots of unity, and fixes the \(\ell\)-part of
\(\mu_N\) since \(a\equiv1\bmod N\). It therefore fixes \(E\).
By the local condition every cocycle on \(D_v\) descends to
\(\epsilon(D_v)\). This closed subgroup of \(\mathbb Z_\ell^\times\)
is procyclic. Evaluation at a topological generator \(\gamma\) embeds
its first cohomology in
\((\mathbb Z/\ell^\nu)/(\gamma^{-e}-1)\): a continuous cocycle is
determined by its value there, and those of coboundaries form the
displayed ideal. Since \(a\) is a limit of powers of \(\gamma\),
the length is at most \(v_\ell(a^e-1)\) at each such place.

Put \(U=\operatorname{Spec}\mathcal O_E[1/\ell]\) and
\(V=\operatorname{Spec}\mathcal O_E[1/N\ell]\). The classes with zero
local images belong to the kernel of localization in
\(H^1(U,\mathbb Z/\ell^\nu(-e))\). The archimedean local groups vanish.
Poitou--Tate duality pairs this kernel perfectly with the corresponding
kernel in \(H^2(U,\mathbb Z/\ell^\nu(n))\)
\cite[Ch.~I, Theorem~4.10 and Ch.~II, \S2]{milneduality}.
The pairing is invariant under \(c\), so it respects \(P\).
Integral \(H^2\) surjects onto finite-coefficient \(H^2\) here:
the Galois group unramified outside \(\ell\) has \(\ell\)-cohomological
dimension at most two, and finiteness at finite levels gives vanishing
of integral \(H^3\) \cite[\S6.2]{greitherpopescu}.
Localization embeds \(H^2(U,\mathbb Z_\ell(n))\) into
\(H^2(V,\mathbb Z_\ell(n))\): its kernel comes from the
\(H^0(k_w,\mathbb Z_\ell(e))\) at \(w\mid N,\ w\nmid\ell\), which
vanish because \(|k_w|^e\ne1\).

Write \(G=\operatorname{Gal}(E/\mathbb Q)\). Apply the refined
Coates--Sinnott theorem \cite[Theorem~6.11]{greitherpopescu} with
Euler factors removed at the primes dividing \(N\). The required
Iwasawa \(\mu\)-invariant vanishes by Ferrero--Washington since
\(E(\mu_\ell)/\mathbb Q\) is abelian \cite{ferrwash}. The torsion in
\(H^1(V,\mathbb Z_\ell(n))\) is \(H^0(E,\mathbb Q_\ell/\mathbb Z_\ell(n))\)
\cite[Lemma~6.9]{greitherpopescu} and is killed by \(a^n-1\).
Consequently \( (a^n-1)\Theta(1-n)\) belongs to the zeroth Fitting
ideal of \(PH^2(V,\mathbb Z_\ell(n))\) over \(P\mathbb Z_\ell[G]\),
where \(\Theta\) is the equivariant incomplete \(L\)-function.

Extend scalars to \(\mathcal O\). The cocycle conditions extend by
flatness, or directly by expanding their values in a \(\mathbb Z_\ell\)-basis
of \(\mathcal O\). Set \(A=P\mathcal O[G]\) and
\(M=PH^2(V,\mathbb Z_\ell(n))\otimes\mathcal O\).
The fraction field of \(\mathcal O\) contains the character values.
Intersecting \(A\) with successive sums of its character lines over
that field gives a filtration of \(A\) by ideals. Each quotient is
a torsion-free rank-one \(\mathcal O\)-lattice on which \(G\) acts
by one character \(\psi\) with \(\psi(c)=(-1)^n\). Denote this
module by \(\mathcal O_\psi\). By right exactness of tensor product,
\[
    \operatorname{length}_{\mathcal O} M
      \le\sum_\psi\operatorname{length}_{\mathcal O}
                        (\mathcal O_\psi\otimes_A M).
\]
Fitting ideals commute with specialization \cite[Lemma~15.8.4]{stacksfit}.
Over \(\mathcal O\) each term is bounded by
\(v_{\mathcal O}((a^n-1)L(-e,\psi^{-1}))\). Here the characters of
\(G\) are inflated to modulus \(N\), so their Euler factors are those
of Lemma~\ref{odd6-bounded-integer}. Inversion permutes the characters
of this parity. Since the \(v_\psi=-2C_eL(-e,\psi)\) are integral
and their product over all characters of this parity has absolute
value \(d_e\), the sum is at most
\([E:\mathbb Q]v_{\mathcal O}(a^n-1)+v_{\mathcal O}(d_e)\).
There are at most \([E:\mathbb Q]\) places above \(\ell\). Adding the
local contributions proves the first bound by the definition of \(X_e\).

If \(\ell>T\), \(E_v/\mathbb Q_\ell\) is unramified, and
\(\epsilon(D_v)\) surjects onto \(\mathbb F_\ell^\times\).
For a topological generator \(\gamma\) of this image, both
\(\gamma^{-e}-1\) and \(\gamma^n-1\) are units since \(0<e,n<\ell-1\).
The first gives \(H^1(\epsilon(D_v),(\mathbb Z/\ell^\nu)(-e))=0\)
by evaluation at \(\gamma\). The second gives
\(H^0(E,\mathbb Q_\ell/\mathbb Z_\ell(n))=0\), so the integral
\(H^1(V,\mathbb Z_\ell(n))\) has no torsion. Thus \(\Theta(1-n)\) itself
belongs to the Fitting ideal. The same sum gives the bound
\(v_{\mathcal O}(d_e)\).
\proofcode{, comparison}{The finite-level proof uses character
reconstruction and Jacobi-sum derivatives in
\src{Lib/Cyclotomic/Kolyvagin/ReciprocityComponentBounds}{1104}{exists_detecting_points_component}.
Here the refined Coates--Sinnott theorem and the integral character
filtration also cover primes dividing \([E:\mathbb Q]\)}
\end{proof}

\begin{checkpointlemma}[The dyadic annihilator]\label{odd6-dyadic-annihilator}
For \(0<e<t\) and \(\ell=2\), the integer \(2\varphi(N)X_e\)
annihilates \(S_{e,\nu}\).
\end{checkpointlemma}

\begin{proof}
For \(\nu\le1\), \(2R_\nu=0\). Suppose \(\nu\ge2\), put
\(f=N2^\nu\), \(F=\mathbb Q(\mu_f)\), and choose an odd
\(a\in\{N+1,2N+1\}\). For \(x\in S_{e,\nu}\), its restriction
to \(G_F\) is additive, since the twist is trivial there modulo \(2^\nu\).
As in the preceding proof, \(a\in\epsilon(D_v)\) for \(v\mid2\).
The restriction of \(x\) to \(D_v\) descends to the abelian image
\(\epsilon(D_v)\). Commuting a lift of \(a\) past \(h\in D_v\cap G_F\)
in the cocycle identity gives \((a^e-1)x(h)=0\). Thus
\(w=(a^e-1)x|_{G_F}\) is unramified at \(2\) and, by the defining
conditions, at all other finite places. By global reciprocity \(w\)
is a character of \(\operatorname{Cl}(F)\) \cite[Ch.~V, \S3]{milnecft}.

For \(u\in(\mathbb Z/f)^\times\), lift \(\sigma_u:\zeta\mapsto\zeta^u\)
to \(s_u\in G_{\mathbb Q}\) and put
\((T_uw)(h)=u^{-e}w(s_u^{-1}hs_u)\). This is independent of the lift,
since \(w\) is a homomorphism. These operators give a group action.
If \(u\equiv1\bmod N\), then \(s_u\) fixes \(E\), so the cocycle rule
gives \(w(s_u^{-1}hs_u)=u^e w(h)\). Thus the action on the translates
of \(w\) factors through \(A=(\mathbb Z/N)^\times\). Moreover
\(T_{-1}w=(-1)^nw\) by raw oddness.

The classical Stickelberger element is
\(\theta_F=\sum_u\{u/f\}\sigma_u^{-1}\), where braces denote fractional
part. The integral element \((1-c)(a-\sigma_a)\theta_F\) annihilates
\(\operatorname{Cl}(F)\) \cite[Theorem~6.10]{washingtoncyclo};
its coefficient at \(\sigma_u^{-1}\) is
\(F_a(u/f)\), where \(F_a(y)=\lfloor a\{y\}\rfloor-\lfloor a\{-y\}\rfloor\).
Applying \(w\) to its action on an ideal class gives
\(\sum_u F_a(u/f)u^eT_uw=0\).

For each character of \(A\) with \(\psi(-1)=(-1)^n\), put
\(B_\psi=\sum_{v\in A}\psi(v)^{-1}T_v\).
Since \(B_\psi T_u=\psi(u)B_\psi\), the last equality gives
\(\Sigma B_\psi w=0\), where \(\Sigma=\sum_uF_a(u/f)u^e\psi(u)\).
To compare this scalar with \(v_\psi\), let \(S_r\) be the floor sum
in \eqref{odd6-voronoi} at \(m=2^r\). Removing the even terms from
\(S_\nu\) leaves \(S_\nu-2^e\psi(2)S_{\nu-1}\); the remaining
nonunits contribute zero. The change \(u\mapsto-u\) and the character
parity therefore give
\[
 \Sigma=2(S_\nu-2^e\psi(2)S_{\nu-1})\quad\text{in }R_\nu .
\]
Use \eqref{odd6-voronoi} at the two depths. Since \(e\ge1\), the
lower-depth congruence multiplied by \(2^e\) holds modulo \(2^\nu\).
It follows that \(C_ea^e\Sigma=(1-2^e\psi(2))(a^n-1)v_\psi\).
The Euler factor is a unit in \(R_\nu\), and \(v_\psi\mid d_e\).
Hence \((a^n-1)d_eB_\psi w=0\).

The sum of these \(B_\psi\) acts on \(w\) as \(\varphi(N)\).
Indeed the characters of \(A/\langle-1\rangle\) have sum zero off
\(\{1,-1\}\) by orthogonality. In the specified parity the coefficients
at \(1,-1\) are \(\varphi(N)/2,(-1)^n\varphi(N)/2\), respectively.
These are integer identities before reduction, and \(-1\ne1\) in
\(A\) since \(E\) is CM. Thus \(\varphi(N)X_e x\) vanishes on \(G_F\)
and descends to \(\operatorname{Gal}(F/E)\). Complex conjugation acts
trivially on this abelian quotient. Oddness gives
\(2\varphi(N)X_e x=0\).
\proofcode{, comparison}{Lean constructs Jacobi quotients and
reconstructs the cocycle from character components in
\src{Lib/Cyclotomic/Stickelberger}{336}{exists_isJacobiFamily} and
\rangeref{Lib/Cyclotomic/Kolyvagin/ReciprocityComponentBounds}{L281-L390}{ReciprocityComponentBounds}.
Here Stickelberger's theorem is applied to the restricted cocycle
before taking character sums}
\end{proof}

\begin{checkpointlemma}[Dyadic square classes and length]
\label{odd6-length-from-detection}
For \(0<e<t\), let \(K=\lceil N(5+\log_2 N)\rceil\).
At \(\ell=2\) one has
\[
 \operatorname{length}_{\mathcal O}S_{e,\nu}
       \le K v_{\mathcal O}\bigl(2\varphi(N)X_e\bigr).
\]
\end{checkpointlemma}

\begin{proof}
The last nonzero power-of-two multiple of any nonzero \(x\) is a
homomorphism to \(R_\nu[2]\), since the cyclotomic twist acts trivially
there. It factors through the maximal elementary abelian \(2\)-quotient
of \(G_E\) unramified outside the set \(S\) of dyadic places.
Lifts of a basis of this quotient detect every \(x\).

The Kummer count in the proof of Lemma~\ref{triangle5-detector},
now with \(\ell=2\) and \(L=E\), bounds this dimension by
\(r_2(E)+|S|+\log_2 h_E\). No coset representatives are needed,
since \(\mu_2\subset E\). Put \(D=[E:\mathbb Q]\). The tower
discriminant formula gives
\(|\operatorname{disc}E|^{1/D}\le
|\operatorname{disc}\mathbb Q(\mu_N)|^{1/\varphi(N)}\le N\).
The same ideal count therefore gives \(h_E\le(8N)^D\).
At most \(D(5+\log_2 N)\le K\) evaluations suffice.
By Lemma~\ref{odd6-dyadic-annihilator} each evaluation belongs to
\(R_\nu[2\varphi(N)X_e]\), whose length is at most
\(v_{\mathcal O}(2\varphi(N)X_e)\). The evaluation map is injective,
giving the claim.
\proofcode{, comparison}{Lean passes to a larger cyclotomic field in
\src{Lib/Cyclotomic/OddSha}{182}{New.OddPart.exists_detecting_points_cocycles}
and bounds length in
\src{Lib/General/Algebra/FittingIdealsAndLengths}{281}{OddPart.length_le_of_detecting_points}.
For the last nonzero dyadic multiple, Kummer theory over \(E\) suffices}
\end{proof}

\begin{checkpointtheorem}[A uniform bound at finite cyclotomic level]
\label{odd6-uniform-bound}
Let the CM field \(E\subseteq\mathbb Q(\mu_N)\), the coefficient ring
\(\mathcal O\), and the odd cocycle modules \(S_{e,\nu}\) be as in
\hyperref[odd6-section]{the definition of the odd local conditions}.
Let \(h_E\) be the class number of \(E\). For \(t\ge0\), put \(T=N+t+3\),
let \(K=\lceil N(5+\log_2 N)\rceil\), and use the integers \(X_e\) of
Lemma~\ref{odd6-bounded-integer}. Then
\begin{equation}
 \mathcal X=h_E\left(\prod_{0<e<t}2\varphi(N)X_e\right)^{K}
 \label{odd6-global-integer}
\end{equation}
satisfies
\[
 1\le\mathcal X\le h_E T^{2KT^3}\le h_E T^{24T^5},\qquad
 \operatorname{length}_{\mathcal O}S_{e,\nu}
                 \le v_{\mathcal O}(\mathcal X)\quad(0\le e<t)
\]
simultaneously for every coefficient prime \(\ell\), every allowed
\(\mathcal O\), and every \(\nu\).
\end{checkpointtheorem}
\begin{proof}
For \(e=0\), class field theory identifies the group with
\(\operatorname{Hom}(\operatorname{Cl}(E),R_\nu)\).
Decomposition of the \(\ell\)-part of the class group into cyclic
factors bounds its length by \(v_{\mathcal O}(h_E)\). This includes
the only twist that occurs when \(t=1\).

For \(0<e<t\), Lemmas~\ref{odd-large-fitting} and
\ref{odd6-length-from-detection} give the length bound, since
\([E:\mathbb Q]\le N\le K\). By Lemma~\ref{odd6-bounded-integer},
\(X_e\le T^{T^2}\), and \(2\varphi(N)\le T^2\).
There are fewer than \(T\) factors. This gives the first size bound
in the statement, including the empty product; the second follows
from \(K\le 6T^2\).
\proofcode{, comparison}{\src{Lib/Cyclotomic/OddSha}{645}{New.exists_length_shaOdd_le}
gives \(h_E2^{4T^{27}}\). The two prime estimates above give the
smaller common integer in \eqref{odd6-global-integer}}
\end{proof}

\subsection{Constructing one common Ribet polynomial}
\label{ribet5-section}

We now prove the finite algebra behind the common polynomial in
\eqref{ribet4-common-input}.  The construction uses one matrix for the
main summand, character cocycles satisfying a stated triangular length
bound, and the trace relations defining the tied Hecke ideal.  The
same polynomial works for every determinant $\beta_g$. For the corresponding
Lean constructions see
\Slink{New/Congruences/FirstOrder/RibetMethod}{L97-L563}
{\texttt{RibetMethod}},
\Slink{New/Congruences/FirstOrder/RibetMatrices}{L568-L1017}
{the character rows}, and
\Slink{New/Congruences/FirstOrder/RibetLemma}{L519-L685}
{the common-element theorem}.

\paragraph{Coefficient rings and trace relations.}
Let $O$ be a discrete valuation ring, with fraction field $K$ and
additive valuation $v_O$, normalized to give a uniformizer value $1$.
Let \(G\) be a group. Let $Y$ and $J$ be finite sets, with $J$ linearly ordered, and put
\[
 R=O[X_j:j\in J],\qquad
 \mathcal L=\prod_{x\in Y}K[X_j:j\in J],\qquad
 \mathcal A=R[G].
\]
Fix a common rank \(n\) and representations
\(u_x:G\longrightarrow\mathrm{GL}_n(O)\) for \(x\in Y\).
Their extensions to $\mathcal A$ are also denoted $u_x$.
Let $\mathbb S\subseteq\mathcal L$ be an $O$-subalgebra containing
the constant families $X_j$ and every family of characteristic
coefficients of $u_x(g)$, for $g\in G$.  In particular the natural
map $R\longrightarrow\mathcal L$ factors through $\mathbb S$.
Let $\mathcal J\subseteq\mathcal L$ be an $\mathbb S$-submodule and
write
\[
             \mathfrak a=\mathcal J\cap\mathbb S.
\]
This is an ideal of $\mathbb S$.  In the application it is the tied
Hecke ideal.  Fix $p\in O\setminus\{0\}$, group elements
$\tau_{j,\pm},\phi_{j,\pm}$, and polynomials $\varepsilon_j(T)\in O[T]$.
Put
\begin{equation}
 t_{j,\pm}=\tau_{j,\pm}-1-
       X_j\varepsilon_j(\phi_{j,\pm})(\phi_{j,\pm}-1)
       \quad\text{in }\mathcal A.
 \label{ribet5-ties}
\end{equation}
The required trace assumptions are, for every $g\in G$,
\begin{equation}
 \bigl(x\mapsto p\operatorname{tr}u_x(g)\bigr)\in\mathcal J,
 \qquad
 \bigl(x\mapsto\operatorname{tr}u_x(t_{j,\pm}g)\bigr)
                         \in\mathcal J.
 \label{ribet5-trace-input}
\end{equation}
No trace identity beyond these and characteristic-coefficient
membership is implicit in the argument.

Let $\mathcal X\subseteq Y$ be nonempty, with a distinguished
$\pi\in\mathcal X$.  Suppose there are integral decompositions
\begin{equation}
 u_x=\rho_x\oplus\chi_0\oplus\cdots\oplus\chi_{t-1}
 \quad(x\in\mathcal X),\qquad t\ge1,\quad\chi_0=1.
 \label{ribet5-blocks}
\end{equation}
The main summands have a common rank $r=n-t$.  Integral changes of
basis in \eqref{ribet5-blocks} do not affect any determinant or trace
below.  For every $x\in\mathcal X$, assume an element $\gamma_x\in G$
and $z_x\in O$ satisfy
\begin{equation}
 \rho_x(\gamma_x)=z_xI_r,
 \qquad z_x-1\in O^\times,
 \qquad\chi_e(\gamma_x)=1\quad(0\le e<t).
 \label{ribet5-scalar-input}
\end{equation}
Choose $a\in G$ and $C\in O\setminus\{0\}$ such that
\begin{equation}
        \prod_{f\ne e}\bigl(\chi_e(a)-\chi_f(a)\bigr)\mid C
                       \quad(0\le e<t).
 \label{ribet5-character-separation}
\end{equation}

\paragraph{Integral characteristic coefficients and adjugates.}
The coefficient extension in the next argument matters.  The
characteristic coefficients belong to $\mathbb S$, but need not
belong to $R$.  Accordingly the Cayley--Hamilton construction is
performed over $\mathbb S[G]$, after extending $R[G]$ to this algebra.

\begin{checkpointlemma}[Characteristic coefficients of sums and blocks]
\label{ribet5-amitsur}
Let $S$ be a commutative subring of a commutative ring $L$, and let
$\varrho:\Lambda\longrightarrow M_n(L)$ be a representation of an
$S$-algebra.  If the characteristic coefficients of all
$\varrho(w)$ lie in $S$, then the characteristic coefficients of
every flattened block matrix with entries $\varrho(w_{ij})$ lie
in $S$.  This remains true over $S[T]$ for matrices with entries
in $\Lambda[T]$, where $T$ is central.  For a group algebra $S[G]$,
it suffices to check the characteristic coefficients on $G$.

Consequently, for a square matrix $D(T)$ over $\Lambda[T]$, there
are $P(T)\in S[T]$ and a matrix $D'(T)$ over $\Lambda[T]$ such that
\begin{equation}
 \varrho_{\mathrm{block}}(D'D)=P(T)I,
 \qquad
 P(0)=\det\varrho_{\mathrm{block}}(D(0)).
 \label{ribet5-adjugate}
\end{equation}
Here a scalar in $S[T]$ is read inside $L[T]$ in the first identity.
\end{checkpointlemma}

\begin{proof}
Amitsur's integral identity \cite{amitsur} gives
\begin{equation}
 \det\left(1-T\sum_i s_iA_i\right)
  =\prod_{[w]\ {\rm primitive}}
       \det\left(1-T^{|w|}s_wA_w\right).
 \label{ribet5-amitsur-product}
\end{equation}
Here \(w\) runs through primitive cyclic words, \(A_w\) is the product
of the matrices in that order, and \(s_w\) is the product of their scalar
weights. The identity holds over every commutative ring. Only words of
length at most \(d\) contribute in degree \(d\), so each coefficient
belongs to the ring generated by the characteristic coefficients of the
words and the \(s_i\).

For a group algebra, words in the group elements are group elements.
For a block matrix take \(A_{ij}=E_{ij}\otimes\varrho(w_{ij})\).
A nonzero word in these elementary blocks has a single block. An
off-diagonal block contributes determinant \(1\) to the product, while
a diagonal block contributes the determinant for
\(\varrho(w_1\cdots w_h)\). This proves the coefficient assertions over
\(S\), and over \(S[T]\) by taking the powers of \(T\) as scalar weights.
The characteristic polynomial of the flattened \(D(T)\) therefore has
coefficients in \(S[T]\). Evaluate its adjugate polynomial at \(D(T)\)
in the block algebra to obtain \(D'(T)\). Cayley--Hamilton gives
\eqref{ribet5-adjugate} with \(P(T)=\det\varrho_{\rm block}(D(T))\).
For the empty matrix \(P=1\).
\proofcode{, formal context}{\rangeref{New/Congruences/FirstOrder/RibetLemma}{L519-L685}{RibetLemma},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}, 
\src{Lib/General/LinearAlgebra/Eigenvalues}{650}{amitsur_charpoly_mem_of_span}, 
\src{New/Congruences/FirstOrder/RibetMethod}{51}{amitsur_charpoly_comp_coeff_mem_range}. Lean proves coefficient descent by induction in a truncated polynomial ring. The primitive-word product gives the same descent coefficient by coefficient here}
\end{proof}

\begin{checkpointlemma}[The noncommutative multiplier]
\label{ribet5-multiplier}
In Lemma~\ref{ribet5-amitsur}, suppose $\mathcal M\subseteq L$ is
an $S$-submodule and put
\[
 \mathfrak n=\{w\in\Lambda:
       \operatorname{tr}\varrho(wb)\in\mathcal M
                              \text{ for every }b\in\Lambda\}.
\]
Let $y=(y_1,\ldots,y_d)^{\mathsf T}$, let
$I=\sum_i\Lambda y_i$, and suppose a square matrix $B$ over
$\Lambda$ and $\rho_0\in\Lambda$ satisfy
\[
              (By)_i\in\mathfrak n+I\rho_0\quad\text{for every }i.
\]
There exists $P\in S[T]$ with
\begin{equation}
 P(0)=\det\varrho_{\mathrm{block}}(B),\qquad
                         IP(\rho_0)\subseteq\mathfrak n.
 \label{ribet5-ribet-polynomial}
\end{equation}
For any $\rho_1\in\Lambda$, the element
$f=\operatorname{tr}\varrho(\rho_1P(\rho_0))$ belongs to $S$ and
satisfies
\begin{equation}
                 \det\varrho(w)\,f\in\mathcal M\quad(w\in I).
 \label{ribet5-all-multipliers}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Cyclicity of trace makes $\mathfrak n$ a two-sided ideal containing
$\ker\varrho$.  Write $By=b+B_1y\rho_0$ with $b_i\in\mathfrak n$
and $B_1$ a matrix over $\Lambda$.  Apply
Lemma~\ref{ribet5-amitsur} to $D(T)=B-TB_1$.  On
$Q=\Lambda/\mathfrak n$, let $\Lambda$ act by left multiplication
and let $T$ act by right multiplication by $\overline{\rho_0}$.
These actions commute, even though $\rho_0$ need not be central.
The image of $D(T)$ kills $\overline y$.  The coefficientwise
identity \eqref{ribet5-adjugate} also holds in $Q$, since its
error lies in $\ker\varrho\subseteq\mathfrak n$.  It follows
that every $y_iP(\rho_0)$ lies in $\mathfrak n$, proving
\eqref{ribet5-ribet-polynomial}.

The trace defining $f$ is a characteristic coefficient, so is in
$S$.  For $w\in I$, the same adjugate construction gives
$v\in\Lambda$ with
$\varrho(vw)=\det(\varrho(w))I_n$.  Since $vw\in I$, the
element $\rho_1vwP(\rho_0)$ lies in $\mathfrak n$.  Its trace is
$\det(\varrho(w))f$, and the definition of $\mathfrak n$ with
$b=1$ gives \eqref{ribet5-all-multipliers}.
\proofcode{, formal context}{\rangeref{New/Congruences/FirstOrder/RibetLemma}{L519-L685}{RibetLemma},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\paragraph{Coordinates and tied rows.}
Fix a finite list of old elements $\delta_w$, indexed by $W$, and
a finite detecting set $S\subseteq G$.  There is a finite list of
additional generators indexed by $I_0$ such that, on
$\Omega=W\sqcup I_0\sqcup S$, the elements $g_\alpha$ are the
$\delta_w$, these additional generators, and the members of $S$,
and there exist $z_\alpha(g)\in O$ satisfying
\begin{equation}
 u_x(g)-1=\sum_{\alpha\in\Omega}
                z_\alpha(g)(u_x(g_\alpha)-1)
                       \quad(g\in G,\ x\in Y).
 \label{ribet5-coordinates}
\end{equation}
Indeed the $O$-span of the families $(u_x(g)-1)_{x\in Y}$ is a
submodule of the finite free module $\prod_xM_n(O)$, hence is
finitely generated.  Choose a finite subset of the given families
that spans it and append the prescribed elements.  Redundant
coordinates cause no problem.

Put $\gamma=\gamma_\pi$, choose $c_1\in O$ with
$c_1(z_\pi-1)=1$, and define
\begin{equation}
 e_0=c_1(\gamma-1),\qquad
 \rho_0=e_0+(1-e_0)(a-1)\quad\text{in }\mathcal A.
 \label{ribet5-normalizer}
\end{equation}
Then $\rho_\pi(\rho_0)=I_r$ and $\chi_0(\rho_0)=0$.
Let $I_{\mathrm{aug}}$ be the augmentation ideal of $\mathcal A$,
and let $K_u=\bigcap_{x\in Y}\ker u_x$.  The tie module is the
left ideal
\[
 \mathcal T=K_u+pI_{\mathrm{aug}}+
       \sum_{j,\pm}\mathcal A t_{j,\pm}+I_{\mathrm{aug}}\rho_0.
\]
For a row $r\in\mathcal A^\Omega$ put
$V(r)=\sum_\alpha r_\alpha(g_\alpha-1)$ and define the left
$\mathcal A$-module of tied rows by
\begin{equation}
                         N=V^{-1}(\mathcal T).
 \label{ribet5-tied-rows}
\end{equation}
Here \(pI_{\rm aug}\subseteq\mathcal T\), so \(p\) kills the row
annihilator. At \(p=\ell^\nu\), Lemma~\ref{fit5-main-selmer-bound}
bounds the main determinant using the local quotient lengths at
depth \(\nu\) alone.
If $\widehat{\mathcal A}=\mathbb S[G]$ and
$\mathcal U:\widehat{\mathcal A}\to M_n(\mathcal L)$ is the
family representation, the two-sided trace ideal
\[
 \mathfrak n=\{w:\operatorname{tr}\mathcal U(wb)\in\mathcal J
                              \text{ for every }b\in\widehat{\mathcal A}\}
\]
contains the images of $K_u$, $pI_{\mathrm{aug}}$, and every
$t_{j,\pm}$.  For the latter assertions expand in group elements
and use \eqref{ribet5-trace-input}, $\mathbb S$-linearity, and
cyclicity of trace.  Thus every tied row satisfies the hypothesis
of Lemma~\ref{ribet5-multiplier} after extension to $\mathbb S[G]$.
To check this last point with the finite ideal
$I=\sum_\alpha\mathcal A(g_\alpha-1)$, replace every $g-1$ in
an augmentation element by
$\sum_\alpha z_\alpha(g)(g_\alpha-1)$.  The error lies in $K_u$
by \eqref{ribet5-coordinates}, and its product with $\rho_0$
also lies in $K_u$.  Hence $I_{\mathrm{aug}}\rho_0$ can be
replaced by $I\rho_0$ modulo the trace ideal.

\paragraph{The character hypotheses.}
Write $\eta_e:\mathcal A\to R$ for extension by $\chi_e$.
Assume $\chi_e(\delta_w)=1$ and choose $o_w(T)\in O[T]$ with
\begin{equation}
 o_w(u_x(\delta_w))(u_x(\delta_w)-1)=0\quad(x\in Y),
 \qquad o_w(1)\ne0.
 \label{ribet5-old-relations}
\end{equation}
Also assume
\begin{equation}
 \varepsilon_j(\chi_e(\phi_{j,\pm}))\equiv1\pmod p.
 \label{ribet5-epsilon-mod-p}
\end{equation}
A character cocycle for $\chi_e$ means a function
$c:G\to O/pO$ satisfying all of the following conditions:
\begin{align}
 c(gh)&=c(g)+\chi_e(g)c(h),
 \label{ribet5-character-cocycle}\\
 \sum_g\theta_g(u_x(g)-1)=0\ (\text{all }x)
    &\ \Longrightarrow\ \sum_g\theta_gc(g)=0,
 \label{ribet5-character-relations}\\
 c(\delta_w)&=0,\qquad
 c(\gamma)=0\ \Longrightarrow\
                 (\chi_e(g)-1)c(a)=0\ (\text{all }g).
 \label{ribet5-character-fixed}
\end{align}
The sums in \eqref{ribet5-character-relations} have finite support
and $\theta_g\in O$.
The implication in \eqref{ribet5-character-fixed} is imposed on
each cocycle under consideration; we do not assert that this
implication by itself defines a submodule.

Let $\operatorname{ty}:J\to\{0,\ldots,t-1\}$ be increasing,
and put $J_e=\operatorname{ty}^{-1}(e)$.  For every $O$-submodule
$Z$ consisting of these character cocycles, suppose that evaluation
on $S$ is injective and that $Z$ has triangle cost $b_e$ with
factor $C$ along $J_e$.  Explicitly, there is a set $A\subseteq G$
such that, for $Z_0=\{c\in Z:c|_A=0\}$, the following hold.
For $j\in J_e$ and $c\in Z_0$, the conditions
\[
 c(\tau_{i,+})=c(\tau_{i,-})\quad(i<j),\qquad
 c(\phi_{i,+})=c(\phi_{i,-})\quad(i<j,\ i\in J_e)
\]
imply $C(c(\tau_{j,+})-c(\tau_{j,-}))=0$.
For every submodule $Z_1\subseteq Z_0$ whose elements vanish at
all $\tau_{j,\pm}$ and agree at $\phi_{j,+},\phi_{j,-}$ for
$j\in J_e$, one has
\begin{equation}
       \operatorname{length}_O(Z/Z_0)+
       \operatorname{length}_O(Z_1/Z_1[C])\le b_e,
 \label{ribet5-triangle-cost}
\end{equation}
where $Z_1[C]=\{c\in Z_1:Cc=0\}$.
These are explicit inputs; their arithmetic verification is a
separate step.

\begin{checkpointlemma}[Reading tied rows on a character]
\label{ribet5-read-character}
Let $F:R^{I_0\sqcup S}\to R^d$ be an $R$-linear map.  Read a
row on $\chi_e$, forget its $W$ coordinates, and apply $F$.
Suppose $H\subseteq R^d$ contains the images of all tied rows.
Let $\Phi:O^\Omega\to R^d$ be the resulting map on constant
coordinate rows.  Every $O$-linear map $\lambda:O^\Omega\to O/pO$
vanishing on $\Phi^{-1}(H)$ gives a character cocycle
$c(g)=\lambda(z(g))$ satisfying
\eqref{ribet5-character-cocycle}--\eqref{ribet5-character-fixed}.
\end{checkpointlemma}

\begin{proof}
Write $[v]$ for the row in $\mathcal A^\Omega$ obtained from
$v\in O^\Omega$.  The following rows have value in $K_u$, by
\eqref{ribet5-coordinates}:
\[
 [z(gh)]-[z(g)]-g[z(h)],\qquad
 [z(g_\alpha)]-\mathbf e_\alpha,
 \qquad
 \left[\sum_g\theta_gz(g)\right]
\]
in the last case whenever the family relation in
\eqref{ribet5-character-relations} holds.  They therefore belong
to $N$.  Reading the first and third rows proves the cocycle and
family-relation conditions.  Reading the second for a $W$
coordinate proves $c(\delta_w)=0$, since the $W$ coordinates
are forgotten.

The row
\[
 r_0=c_1[z(\gamma)]+(1-c_1(\gamma-1))[z(a)]
\]
has $V(r_0)-\rho_0\in K_u$.  Hence $(g-1)r_0\in N$.
Since $\chi_e(\gamma)=1$, its reading on $\chi_e$ is
$(\chi_e(g)-1)(c_1z(\gamma)+z(a))$.  Applying $\lambda$ gives
$(\chi_e(g)-1)(c_1c(\gamma)+c(a))=0$; this proves the last
condition when $c(\gamma)=0$.
\proofcode{, formal context}{\rangeref{New/Congruences/FirstOrder/RibetLemma}{L519-L685}{RibetLemma},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[Character determinants and the valuation of the constant term]
\label{ribet5-character-determinants}
Under the character hypotheses, put
\[
 X_{<e}=\prod_{\operatorname{ty}(j)<e}X_j,\quad
 X_e=\prod_{j\in J_e}X_j,\quad
 \mathfrak q=(X_j^2:j\in J),\quad
 \mathfrak q_e=(\mathfrak q:X_{<e}).
\]
There exist polynomials $d_e,\zeta_e,\Gamma_e\in R$ such that
\begin{equation}
 d_e+\zeta_e=\Gamma_eX_e,\quad
 \zeta_e\in\mathfrak q_e,\quad
 v_O(\Gamma_e(0))\le b_e+(|J_e|+|S|)v_O(C).
 \label{ribet5-character-output}
\end{equation}
For each $e$, there are finitely many matrices $B_{e,h}$ of size
$|S|$ over $R$ and weights $w_{e,h}\in R$ with
$d_e=\sum_hw_{e,h}\det B_{e,h}$.  For every choice
$h=(h_e)_{e<t}$ there is a square matrix $M_h$ indexed by
$\Omega$, with every row in $N$, such that
\begin{equation}
 \det\eta_e(M_h)=c_0\det B_{e,h_e},\qquad
 c_0=\left(\prod_{w\in W}o_w(1)\right)C^{|S|}.
 \label{ribet5-simultaneous-character-matrix}
\end{equation}
\end{checkpointlemma}

\begin{proof}
First we construct rows $\nu_i\in N$, for $i\in I_0$, whose
$I_0$ part is the $i$th unit row under every $\eta_e$.
Fix $e$, and let $H\subseteq R^{I_0}$ be the image of $N$
under character evaluation followed by projection to $I_0$.
The associated $\Phi$ in Lemma~\ref{ribet5-read-character}
sends $pO^\Omega$ into $H$, since every row $p[v]$ is tied.
For each $s\in S$, the generator relation in that lemma gives
$\Phi(z(s))\in H$.  Thus all resulting cocycles vanish on
$S$ and are zero by detection.  In particular every form
annihilating $\Phi^{-1}(H)$ vanishes on $z(g_i)$ for $i\in I_0$.

Forms with values in $O/pO$ separate the elements of a finitely
generated $O$-module killed by $p$: by the structure theorem it
is a sum of modules $O/(\varpi^a)$ with $a\le v_O(p)$, each
of which embeds in $O/pO$.  Apply this to
$O^\Omega/\Phi^{-1}(H)$.  We obtain $\Phi(z(g_i))\in H$.
The generator relation then puts the $i$th unit row in $H$.
This gives rows $m_{e,i}\in N$ with the required unit row
on this one character.

Form the matrix \(M_e\) with rows \(m_{e,i}\) and let \(U_e\)
be its square \(I_0\)-column block. Take \(\nu_i\) as the rows of
\[
             \sum_e\left(\prod_{f<e}(I-U_f)\right)M_e ,
\]
with products ordered by increasing index. The rows belong to the left
module \(N\). Their \(I_0\)-block telescopes to
\(I-\prod_e(I-U_e)\). Under \(\eta_e\) its \(e\)-th factor in the
product vanishes, since \(\eta_e(U_e)=I\). This provides the
simultaneous unit rows integrally.

For each $e$, eliminate the $I_0$ coordinates by defining
\[
 F_e(r)_s=\eta_e(r_s)-\sum_{i\in I_0}
                   \eta_e(r_i)\eta_e((\nu_i)_s),
       \qquad K_e=F_e(N)\subseteq R^S.
\]
The $W$ coordinates are omitted.  Put
$H_e=K_e+\mathfrak q_eR^S$ and let $\Phi_e:O^\Omega\to R^S$
be $F_e$ on constant rows.  We have
\begin{align*}
 \Phi_e(pO^\Omega)&\subseteq K_e,\\
 \Phi_e(z(s))-\mathbf e_s&\in K_e\quad(s\in S),\\
 \Phi_e(z(\tau_{j,\pm}))-
          X_j\Phi_e(z(\phi_{j,\pm}))&\in K_e.
\end{align*}
The first two assertions follow from $p[v]\in N$ and the
generator relations.  For the last, the row
$[z(\tau_{j,\pm})]-X_j\varepsilon_j(\phi_{j,\pm})
[z(\phi_{j,\pm})]$ has value $t_{j,\pm}$ modulo $K_u$.
Its character reading gives the assertion using
\eqref{ribet5-epsilon-mod-p} and the first assertion.

Every form defining the function module for $H_e$ is a character
cocycle by Lemma~\ref{ribet5-read-character}.  It therefore has
the triangle cost \eqref{ribet5-triangle-cost}.  Moreover, if
$i<j$ and $j\in J_e$, monotonicity of the type implies either
$i\in J_e$ or $X_i\in\mathfrak q_e$: in the latter case
$X_iX_{<e}$ has the square factor $X_i^2$.  All the hypotheses
of the finite triangle--Fitting theorem
\ref{fit5-triangle-fitting} are now verified.  It gives
\begin{equation}
 \Gamma_eX_e\in\operatorname{Fitt}_0(R^S/H_e),\qquad
 v_O(\Gamma_e(0))\le b_e+(|J_e|+|S|)v_O(C).
 \label{ribet5-fitting-certificate}
\end{equation}

The modules \(R^S/H_e\) and \(R^S/K_e\) have the same reduction
modulo \(\mathfrak q_e\). By base change for Fitting ideals
\cite[Corollary~20.5]{eisenbud}, their zeroth Fitting ideals have the
same image in \(R/\mathfrak q_e\). Lifting
\eqref{ribet5-fitting-certificate} gives \(d_e,\zeta_e\) in
\eqref{ribet5-character-output}.
The determinant definition of the Fitting ideal expresses $d_e$
as a finite sum $\sum_hw_{e,h}\det B_{e,h}$ with every row of
$B_{e,h}$ in $K_e$.  Lift each such row to $r\in N$ and replace
it by $r-\sum_{i\in I_0}r_i\nu_i$.  Its $I_0$ part under
$\eta_e$ is zero, and its $S$ part is the original row of
$B_{e,h}$.  Denote these lifted rows by $\widetilde B_{e,h,s}$.

Write $a_e=\chi_e(a)$, choose $u_e\in O$ with
$u_e\prod_{f\ne e}(a_e-a_f)=C$, and set
\begin{equation}
                  q_e=u_e\prod_{f\ne e}(a-a_f)\in O[G].
 \label{ribet5-character-selectors}
\end{equation}
Then \(\eta_f(q_e)=C\delta_{ef}\). In the order generated by
\((a_f)_f\), the ideal of possible values at \(e\) of elements
vanishing at every \(f\ne e\) is exactly
\(\prod_{f\ne e}(a_e-a_f)O\). Indeed, their representing
polynomials are divisible by each \(X-a_f\) in succession, since
the \(a_f\) are distinct and \(O\) is a domain. The product itself
attains the generator, also for the empty product. Thus only indices
in the residual class of \(a_e\) contribute positive valuation. For
a general comparison of congruence ideals and differentials in local
complete intersections, see \cite[\S8]{hidatilouine}.

For \(M_h\) take the \(W\)-rows with single entries \(o_w(\delta_w)\),
the \(I_0\)-rows \(\nu_i\), and the \(S\)-rows
\(\sum_e q_e\widetilde B_{e,h_e,s}\). They are tied by
\eqref{ribet5-old-relations} and left linearity. After evaluation
at \(e\), expand along the \(W\)-rows. The remaining matrix is block
upper triangular with diagonal blocks \(I\) and \(CB_{e,h_e}\).
This gives \eqref{ribet5-simultaneous-character-matrix}.
\proofcode{}{The formal unit rows, determinant decomposition, and common
character matrices are
\src{New/Congruences/FirstOrder/RibetMatrices}{855}{exists_unit_rows_mem_tiedRows},
\src{New/Congruences/FirstOrder/RibetMatrices}{890}{exists_sum_mul_det_of_mem_fittingIdeal_evalRowAtChar},
and \src{New/Congruences/FirstOrder/RibetMatrices}{933}{nonempty_characterRows}.
The product formula for the simultaneous unit rows and the optimality
in the order generated by \(a\) are the arguments given here}
\end{proof}

\begin{checkpointlemma}[The coefficient that survives all characters]
\label{ribet5-squarefree}
For the polynomials in \eqref{ribet5-character-output}, one has
\begin{equation}
                    \prod_ed_e\equiv X_J\prod_e\Gamma_e
                   \pmod{\mathfrak q},\qquad
                    X_J=\prod_{j\in J}X_j.
 \label{ribet5-squarefree-product}
\end{equation}
Consequently, for every $F\in R$, all coefficients of
$F\prod_ed_e$ at proper divisors of $X_J$ are zero, and its
coefficient at $X_J$ is $F(0)\prod_e\Gamma_e(0)$.
\end{checkpointlemma}

\begin{proof}
Use the ordered telescoping expansion
\[
 \prod_e(d_e+\zeta_e)-\prod_ed_e
 =\sum_e\zeta_e
          \prod_{f<e}(d_f+\zeta_f)\prod_{f>e}d_f.
\]
The product of earlier factors is
$X_{<e}\prod_{f<e}\Gamma_f$.  Thus the $e$th term lies in
$\mathfrak q$ because $\zeta_eX_{<e}\in\mathfrak q$.
This proves \eqref{ribet5-squarefree-product}.  The ideal
$\mathfrak q$ is spanned by monomials having some exponent at
least $2$, so none contributes to a monomial dividing $X_J$.
In $FX_J\prod_e\Gamma_e$, the coefficient of $X_J$ is the
constant coefficient of $F\prod_e\Gamma_e$, and every proper
divisor has coefficient zero.
\proofcode{, formal context}{\rangeref{New/Congruences/FirstOrder/RibetLemma}{L519-L685}{RibetLemma},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[One common polynomial and the full algebraic valuation bound]
\label{ribet5-common-polynomial}
Assume the preceding coefficient, trace, decomposition, scalar,
separation, old-element, and character hypotheses.  Suppose there
is a square matrix $B_0$ indexed by $\Omega$, all of whose rows
are tied, for which
\begin{equation}
 D_x=\det\rho_{x,\mathrm{block}}(B_0)\in R,
                  \qquad v_O(D_\pi(0))\le b_0.
 \label{ribet5-main-determinant}
\end{equation}
Here $b_0$ and all $b_e$ are finite.  Then there are
$f\in\mathbb S$ and $d\in O\setminus\{0\}$ such that, for
every finitely supported $\omega:G\to O$,
\begin{align}
 \beta_\omega&=\left(x\mapsto
       \det\left(\sum_g\omega(g)(u_x(g)-1)\right)\right)
           \in\mathbb S,\qquad
              \beta_\omega|_{\mathcal X}=0,
 \label{ribet5-beta-families}\\
 \beta_\omega f&\in\mathfrak a,
 \label{ribet5-beta-times-f}\\
 [X_A]f(x)&=0\quad(x\in\mathcal X,\ A\subsetneq J),
       \qquad [X_J]f(\pi)=d,
 \label{ribet5-coefficients}\\
 v_O(d)&\le b_0+\sum_{e<t}b_e+
       t\left(\sum_{w\in W}v_O(o_w(1))+2|S|v_O(C)\right)
                          +( |J|+1 )v_O(C).
 \label{ribet5-exact-raw-bound}
\end{align}
In \eqref{ribet5-beta-families}, membership means the family of
constant polynomials.  In particular the conclusion holds for
$\beta_g(x)=\det(1-u_x(g))$, by taking $\omega=-\mathbf1_{\{g\}}$.
\end{checkpointtheorem}

\begin{proof}
For every $x\in\mathcal X$ define
\[
 k_x=1-(z_x-1)^{-1}(\gamma_x-1)\in O[G],
                       \qquad k=\prod_{x\in\mathcal X}k_x,
\]
in any fixed order.  Each $k_x$ is $1$ on every character and
is zero on the main block $\rho_x$.  Therefore $k$ is $1$
on all characters and zero on every main block: in the latter
evaluation its product has a zero factor.  No commutativity of
the factors is needed.

For a choice $h=(h_e)$ from Lemma~\ref{ribet5-character-determinants},
form, by left multiplication of entries,
\[
                     B_h=(1-k)B_0+kM_h.
\]
Its rows are tied.  Its main block at every lift is $B_0$,
and its character matrices are those of $M_h$.  Use
$\rho_1=kq_0$, where $q_0$ is \eqref{ribet5-character-selectors}.
At every lift, $\rho_1$ acts by $C$ on the trivial character
and by zero on every other summand.  Since
$\chi_0(\rho_0)=0$, the matrix $u_x(\rho_1\rho_0)$ is zero.

Apply Lemma~\ref{ribet5-multiplier} over $\mathbb S[G]$ to
$B_h$, the coordinate vector $(g_\alpha-1)_\alpha$, and the
trace ideal defined above.  It gives $f_h\in\mathbb S$ which
multiplies every determinant from the coordinate ideal into
$\mathcal J$.  At a lift $x$, write
$P(T)=P(0)+TQ(T)$.  Since $u_x(\rho_1\rho_0)=0$,
\[
 f_h(x)=P(0)(x)\operatorname{tr}u_x(\rho_1)
       =C\det u_{x,\mathrm{block}}(B_h)
       =C D_x\prod_e\det\eta_e(M_h).
\]
The final determinant factorization follows by reordering the
rows and columns of the flattened block matrix together, so
there is no permutation sign.

For arbitrary $\omega$, the element
\[
             w_\omega=\sum_g\omega(g)
                          \sum_\alpha z_\alpha(g)(g_\alpha-1)
\]
lies in the coordinate ideal and has image
$\sum_g\omega(g)(u_x(g)-1)$.  Thus every $f_h$ serves every
$\beta_\omega$.  Lemma~\ref{ribet5-amitsur} places these
determinants in $\mathbb S$.  Their trivial-character block
is zero on $\mathcal X$, proving their vanishing there.

Set
\begin{equation}
             f=\sum_h\left(\prod_ew_{e,h_e}\right)f_h.
 \label{ribet5-common-sum}
\end{equation}
All the weights are in $R\subseteq\mathbb S$, so $f\in\mathbb S$
and all $\beta_\omega f$ lie in $\mathcal J\cap\mathbb S$.
Expanding the independent finite sums and using
\eqref{ribet5-simultaneous-character-matrix} gives, at every lift,
\begin{equation}
                    f(x)=C c_0^tD_x\prod_ed_e.
 \label{ribet5-common-value}
\end{equation}
Lemma~\ref{ribet5-squarefree} now proves the proper-coefficient
vanishing and gives the integral leading coefficient
\begin{equation}
 d=C\left(\left(\prod_wo_w(1)\right)C^{|S|}\right)^t
                          D_\pi(0)\prod_e\Gamma_e(0).
 \label{ribet5-leading-coefficient}
\end{equation}
All its factors are nonzero by the finite valuation bounds and
the stated nonvanishing assumptions.  Taking valuations, the
selector $q_0$ contributes one $v_O(C)$, $c_0^t$ contributes
$t\sum_wv_O(o_w(1))+t|S|v_O(C)$, and the $\Gamma_e$ contribute
at most $\sum_eb_e+(|J|+t|S|)v_O(C)$.  Adding the main bound
$b_0$ gives exactly \eqref{ribet5-exact-raw-bound}.
\proofcode{, formal context}{\rangeref{New/Congruences/FirstOrder/RibetLemma}{L519-L685}{RibetLemma},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\paragraph{The determinant hypothesis and the factor $c^2$.}
The matrix hypothesis \eqref{ribet5-main-determinant} follows from
Lemmas~\ref{fit5-main-rows} and~\ref{fit5-block-det} when
the image of \(\rho_\pi\) spans \(M_r(O)\) over \(O\) and the
row annihilator has length at most \(b_0\). For \(p=\ell^\nu\),
the local-condition map at depth \(\nu\) gives this bound by
Lemma~\ref{fit5-main-selmer-bound}.  Thus the present theorem does
not assume a common polynomial, a small determinant on the
characters, or any cancellation of valuation losses.

For the arithmetic application, let $v_\ell=v_O/v_O(\ell)$ on
$K$.  Rename the number $t$ of character blocks in this subsection
as $q_0$; it is bounded by the ambient parameter denoted $t$ in
the denominator theorem.  Let $c\ne0$ be the level coefficient
from the local operator construction.  The exact numerical
condition needed after \eqref{ribet5-exact-raw-bound} is
\begin{equation}
 \frac{b_0+\sum_eb_e}{v_O(\ell)}
 +q_0\sum_wv_\ell(o_w(1))
 +(2q_0|S|+|J|+1)v_\ell(C)+2v_\ell(c)
 \le \mathrm{sel}+2q_0\mathrm{ram}+r_0(4fD_\ell)+E_\ell.
 \label{ribet5-normalized-budget}
\end{equation}
Corollary~\ref{budget5-exact} proves this conversion from the
stated local, odd-class, tame, and prime-count estimates.  With
those arithmetic inputs, the theorem gives
\[
 v_\ell(c^2f_J(\pi))\le
       \mathrm{sel}+2q_0\mathrm{ram}+r_0(4fD_\ell)+E_\ell,
\]
together with the other two assertions of
\eqref{ribet4-common-input}.  The two powers of $c$ are exactly
the two added valuation terms in this last normalization; the
common-polynomial construction itself introduces no additional
power of $c$.  Its separation cost is the explicit
$(2q_0|S|+|J|+1)v_\ell(C)$ already displayed.

Section~\ref{full:representations} verifies the trace relations for the
Hecke systems under consideration. Corollary~\ref{budget5-exact} bounds
the valuation of the resulting normalized polynomial.

\subsection{Old-inertia polynomials and the tame valuation allowance}
\label{inertia8-section}

We now supply the old-inertia polynomials in
\eqref{ribet5-old-relations} and the tame estimate in
\eqref{budget5-odd-tame}, from explicit local hypotheses on the
representations.  The integer used below is the same group-order
integer that clears the type projections; no larger integer is
introduced.  The source statements are
\Slink{New/Congruences/FirstOrder/TraceRelations}{L864-L890}
{the power relation on old inertia} and
\Slink{New/Congruences/FirstOrder/TraceRelations}{L903-L979}
{\nolinkurl{exists_tame_relations}}.

Let $E$ be a CM field with $[E:\mathbb Q]=2f$, and let $j$ be
a fixed complex conjugation on $\overline{\mathbb Q}$.  Write
$\bar v$ for the conjugate of a finite place $v$ of $E$.
Fix a prime $\ell$, the integers $\mathcal O$ of a finite
extension of $\mathbb Q_\ell$, and an embedding
$\mathcal O\hookrightarrow\overline{\mathbb Q}_\ell$.
Normalize $v_{\mathcal O}$ by its value $1$ on a uniformizer,
and set
\[
             v_\ell(z)=\frac{v_{\mathcal O}(z)}
                                  {v_{\mathcal O}(\ell)}
                 \quad(z\in\operatorname{Frac}(\mathcal O)^\times),
             \qquad v_{\mathcal O}(0)=v_\ell(0)=+\infty.
\]
On rational integers this is the usual $\ell$-adic valuation.
The two old level primes are denoted by $p_0,p_1$.

\subsubsection*{The chosen integer and the matrix power relation}

Let $h\ge1$, and let $\mathcal P$ be a finite family of chosen
places above $p_0$ and $p_1$, containing a place above each.
For $w\in\mathcal P$, write $k_w$ for its residue field.  Put
\begin{equation}
                 c=\prod_{w\in\mathcal P}
                                  |\operatorname{GL}_h(k_w)|.
 \label{inertia8-group-order-definition}
\end{equation}
This is a positive integer.  In the source application
$h=D.r\,D.t$ and \eqref{inertia8-group-order-definition} is
exactly $D.\mathrm{chosenGroupOrder}$; see
\Slink{New/UpperBound/Objects/LiftChains}{L418-L425}
{its definition}.

\begin{checkpointlemma}[The required orders divide the chosen group order]
\label{inertia8-group-order}
For $i\in\{0,1\}$ and $1\le d\le h$, one has
\begin{equation}
                         \prod_{j=1}^d(p_i^j-1)\mid c.
 \label{inertia8-order-divisibility}
\end{equation}
In particular \(p_i^d-1\mid c\) and \(v_\ell(p_i^d-1)\le v_\ell(c)\).
\end{checkpointlemma}

\begin{proof}
Choose \(w\in\mathcal P\) above \(p_i\) and put \(q=|k_w|\).
Counting ordered bases gives
\[
 |\mathrm{GL}_h(k_w)|=\prod_{a=0}^{h-1}(q^h-q^a)
     =q^{h(h-1)/2}\prod_{j=1}^h(q^j-1).
\]
Since \(q\) is a power of \(p_i\), each \(p_i^j-1\) divides
\(q^j-1\). The group order is a factor of \(c\)
by \eqref{inertia8-group-order-definition}.
\proofcode{}{\rangeref{New/Congruences/GaloisRepresentations/AttachedRepresentations}{L198-L220}{AttachedRepresentations}, 
\src{New/Congruences/GaloisRepresentations/AttachedRepresentations}{200}{levelPrime_pow_sub_one_dvd_chosenGroupOrder}. The code extracts a single factor from the group order. The full
product enters the \hyperref[budget5-triangle-choice]{choice of auxiliary levels}}
\end{proof}

\begin{checkpointlemma}[Finite inertia and the prescribed spectrum]
\label{inertia8-power}
Let $T$ be an invertible matrix over
$\overline{\mathbb Q}_\ell$ of finite order.  Suppose that, for
some $i\in\{0,1\}$, each eigenvalue $\alpha$ of $T$ satisfies
$\alpha^{p_i^d-1}=1$ for an integer $d$ with $1\le d\le h$.
Then
\begin{equation}
                             T^c=1.
 \label{inertia8-matrix-power}
\end{equation}
Consequently, if a characteristic-zero representation has finite
inertia image at a place above $p_i$ and has this spectrum on
each inertia element, \eqref{inertia8-matrix-power} holds on
its entire inertia group.
\end{checkpointlemma}

\begin{proof}
A finite-order matrix over a field of characteristic zero is semisimple,
since its minimal polynomial divides a separable \(X^b-1\).
By Lemma~\ref{inertia8-group-order} each eigenvalue of \(T\) is a
\(c\)-th root of unity. Thus \(T^c=1\), elementwise also on the finite
inertia image.
\proofcode{, formal context}{\rangeref{New/Congruences/GaloisRepresentations/AttachedRepresentations}{L198-L220}{AttachedRepresentations},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}, 
\src{New/Congruences/GaloisRepresentations/AttachedRepresentations}{200}{levelPrime_pow_sub_one_dvd_chosenGroupOrder}. The cited formal divisibility controls each eigenvalue order. In the present finite-image case the minimal polynomial divides a separable cyclotomic product, which gives the matrix identity before reduction}
\end{proof}

The spectral condition is the exact information extracted from the
scaled type polynomials in the source.  The elementary origin of
the exponent is that a nonzero root of degree $d$ over
$\mathbb F_{p_i}$ lies in $\mathbb F_{p_i^d}^{\times}$, so its
order divides $p_i^d-1$.  Theorem~\ref{green15-main-local}
and Corollary~\ref{green15-normalized-local} identify these spectra
for the good rows of the main summand.  The mixed type theorem and
Theorem~\ref{assembly16-ambient-family} supply the corresponding
assertion for every required ambient system.

The finite-image hypothesis is also needed.  For example, the
matrix $T=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$
has only the eigenvalue $1$, but
$T^c=\left(\begin{smallmatrix}1&c\\0&1\end{smallmatrix}\right)\ne1$
for every positive integer $c$ in characteristic zero.
The argument uses semisimplicity before applying the spectral
orders, and does not divide by the size of the inertia image.

\begin{checkpointlemma}[Polynomial identities on the integral models]
\label{inertia8-integral}
Let $L$ be a finite free $\mathcal O$-module, let
$u:G_E\to\operatorname{GL}_{\mathcal O}(L)$ be an integral model
of a representation $\rho$ on a vector space $V$ over
$\overline{\mathbb Q}_\ell$,
and let $P\in\mathcal O[X]$.  If $P(\rho(g))=0$, then
$P(u(g))=0$.
\end{checkpointlemma}

\begin{proof}
An identification of
$L\otimes_{\mathcal O}\overline{\mathbb Q}_\ell$ with the space
of $\rho$ gives an injective $\mathcal O$-algebra map
\[
 F:\operatorname{End}_{\mathcal O}(L)
              \longrightarrow
                 \operatorname{End}_{\overline{\mathbb Q}_\ell}(V),
 \qquad F(u(g))=\rho(g).
\]
In matrices, $F$ is scalar extension followed by one change of
basis, so it is injective.  Polynomial evaluation commutes with
an algebra map; hence $F(P(u(g)))=P(\rho(g))=0$.
Injectivity proves the assertion.  There is no denominator in
this descent, even if the chosen change of basis is not integral.
This is the relevant consequence of
\Slink{New/Congruences/GaloisRepresentations/AttachedRepresentations}{L268-L287}{\nolinkurl{IsLatticeIn.exists_algHom}}.
\proofcode{}{\rangeref{New/Congruences/GaloisRepresentations/AttachedRepresentations}{L268-L287}{AttachedRepresentations}}
\end{proof}

\subsubsection*{The two conjugate copies have the same scalar cost}

For $g\in G_E$ write $g^*=jg^{-1}j^{-1}$.  If $g$ is in
inertia above $v$, then $g^*$ is in inertia above $\bar v$.
We use the auxiliary character $\psi:G_E\to\mathcal O^\times$
from the twisting argument.  Its norm-one-idele property is the
condition imposed before
Lemma~\ref{measure4-realize-avatar}: there is an idele character
$\eta$ such that
\begin{equation}
                   \psi(\operatorname{Art}(y))
                                  =\eta(y/\bar y)
 \label{inertia8-norm-one-character}
\end{equation}
for finite ideles $y$.  The choice of arithmetic or geometric
Artin convention does not affect the calculation below, provided
the same convention is used throughout.

\begin{checkpointlemma}[The conjugate-inverse values coincide]
\label{inertia8-conjugation}
The character in \eqref{inertia8-norm-one-character} satisfies
\begin{equation}
                          \psi(g^*)=\psi(g)
                              \qquad(g\in G_E).
 \label{inertia8-conjugate-value}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Functoriality of Artin reciprocity under conjugation sends
$\operatorname{Art}(y)^*$ to
$\operatorname{Art}(\bar y^{-1})$ in the abelianization.
But
\[
       \frac{\bar y^{-1}}{\overline{\bar y^{-1}}}
                           =\frac{\bar y^{-1}}{y^{-1}}
                           =\frac{y}{\bar y}.
\]
Formula~\eqref{inertia8-norm-one-character} gives equal
$\psi$-values on these two Artin images.  Artin images are dense
in the abelianized Galois group, and $\psi$ is continuous and
abelian, so equality holds on all of $G_E$.
\proofcode{}{\src{Lib/ClassField/Global/CMSplittingCharacters}{853}{IsFromU1.apply_idOrConjInv}}
\end{proof}

\subsubsection*{The polynomials, covering, and exact valuation sum}

Let $Q$ be the support of the auxiliary twist, before the new
triangle primes are introduced.  Its places are away from
$\ell,p_0,p_1$; write $\bar Q=\{\bar v:v\in Q\}$.
For each $v\in Q$, retain the tame generator
$\tau_v$ supplied by the twist construction, and assume its
finite ramification allowance is
\begin{equation}
       \sum_{v\in Q}v_\ell(\psi(\tau_v)-1)
                            \le\mathrm{ram}<\infty.
 \label{inertia8-auxiliary-allowance}
\end{equation}
This is the same scalar sum as in \eqref{selmer38-tame-sum}.
In particular $\psi(\tau_v)\ne1$ for every $v\in Q$.

Put
\[
 M=\{v:v\mid p_0p_1,\ v\nmid\ell\},\qquad W=Q\sqcup M.
\]
The set $M$ is stable under conjugation.  The symbol $\sqcup$
records a disjoint union of index sets.  For $w\in W$, let
$q_w$ be its underlying place.  On the $Q$-part put
$\delta_w=\tau_w$; on the $M$-part choose a place of
$\overline{\mathbb Q}$ above $w$ and take its fixed tame
generator $\delta_w$.
Finally put
\begin{equation}
                \delta_{w,0}=\delta_w,\qquad
                \delta_{w,1}=\delta_w^*.
 \label{inertia8-doubled-generators}
\end{equation}

\begin{checkpointtheorem}[Old-inertia relations with their full cost]
\label{inertia8-tame-relations}
Let $u_x$ be integral models of a finite family of
characteristic-zero representations $\rho_x$ of $G_E$.
Assume the following two local properties for every $x$:
\begin{enumerate}
\item At every $v\in M$ above $p_i$, the image of inertia is
finite, and every eigenvalue of every inertia element has order
dividing $p_i^d-1$ for some $1\le d\le h$.
\item For every inertia element $g$ above a place in
$Q\cup\bar Q$, one has
\begin{equation}
          (\rho_x(g)-\psi(g)\,1)(\rho_x(g)-1)=0.
 \label{inertia8-auxiliary-quadratic}
\end{equation}
\end{enumerate}
Use the character, generators and allowance just specified.
For \(w\in M\), let \(A_{w,b}\) be the set of distinct eigenvalues
different from \(1\) of the operators \(\rho_x(\delta_{w,b})\) for all \(x\).
Then the polynomials
\begin{equation}
 o_{w,b}(X)=
 \begin{cases}
       \psi(\delta_{w,b})-X,&w\in Q,\\
       \prod_{\xi\in A_{w,b}}(X-\xi),&w\in M
 \end{cases}
 \qquad(b=0,1)
 \label{inertia8-polynomials}
\end{equation}
belong to $\mathcal O[X]$ and satisfy
\begin{equation}
 o_{w,b}(u_x(\delta_{w,b}))
                (u_x(\delta_{w,b})-1)=0,
                 \qquad o_{w,b}(1)\ne0
 \label{inertia8-old-relations}
\end{equation}
for all $w,b,x$.  The underlying places are prime to $\ell$ and
cover all required old and auxiliary places up to conjugation:
\begin{equation}
 \{v:v\mid p_0p_1\}\cup Q\cup\bar Q
   \subseteq\{v:v\mid\ell\}
             \cup\{q_w:w\in W\}\cup\{\bar q_w:w\in W\}.
 \label{inertia8-covering}
\end{equation}
The exact normalized cost is
\begin{align}
 T_{\rm tame}&:=\sum_{w\in W}\sum_{b=0}^1
                                  v_{\mathcal O}(o_{w,b}(1)),
 \label{inertia8-cost-definition}\\
 \frac{T_{\rm tame}}{v_{\mathcal O}(\ell)}
   &=2\sum_{v\in Q}v_\ell(\psi(\tau_v)-1)
     +\sum_{w\in M}\sum_{b=0}^1 v_\ell(o_{w,b}(1))\notag\\
   &
     \le2\,\mathrm{ram}+8f\,v_\ell(c).
 \label{inertia8-cost-bound}
\end{align}
The polynomials are common to the whole family of representations.
\end{checkpointtheorem}

\begin{proof}
The tame quotient is procyclic, and conjugation and inversion preserve
its generators. The old places omitted from \(M\) lie above \(\ell\),
which gives \eqref{inertia8-covering}. For \(w\in Q\), \eqref{inertia8-auxiliary-quadratic} gives the
annihilator, and Lemma~\ref{inertia8-conjugation} gives its value
\(\psi(\tau_w)-1\ne0\) at \(1\) for either generator.
For \(w\in M\), Lemma~\ref{inertia8-power} gives
\(\rho_x(\delta_{w,b})^c=1\). The operator is therefore semisimple.
Its nontrivial eigenvalues must be roots of every polynomial satisfying
\eqref{inertia8-old-relations}, and their product of linear factors
suffices. The set of these roots is Galois stable over the coefficient
field, so its monic polynomial has integral coefficients there.
It divides \((X^c-1)/(X-1)\) over the same ring. All the annihilating
identities restrict to the stable lattices.

At \(1\) the divisor relation gives \(v_\ell(o_{w,b}(1))\le v_\ell(c)\).
More precisely,
\[
 v_\ell(o_{w,b}(1))=
 \sum_{j\ge1}\frac{\#\{\xi\in A_{w,b}:\operatorname{ord}(\xi)=\ell^j\}}
                        {\varphi(\ell^j)}.
\]
A root with nontrivial prime-to-\(\ell\) part differs from \(1\) by a
unit, and \eqref{selmer38-root-radius} applies to the remaining roots.
Now \(|M|\le 2[E:\Q]=4f\), so \eqref{inertia8-auxiliary-allowance}
gives \eqref{inertia8-cost-bound}.
\proofcode{, comparison}{Lean uses \((X^c-1)/(X-1)\) at every old place.
Here only the distinct eigenvalues that occur contribute.
\src{New/Congruences/FirstOrder/TraceRelations}{903}{exists_tame_relations}}
\end{proof}

\begin{checkpointcorollary}[The tame contribution to the common congruence polynomial]
\label{inertia8-budget}
For character summands $\chi_e=\epsilon_\ell^{-e}$, the doubled
family \eqref{inertia8-doubled-generators} and polynomials
\eqref{inertia8-polynomials} supply the old-element hypotheses
\eqref{ribet5-old-relations} and the tame inequality in
\eqref{budget5-odd-tame}, under the two representation hypotheses
of Theorem~\ref{inertia8-tame-relations} and the auxiliary twist
allowance \eqref{inertia8-auxiliary-allowance}.
\end{checkpointcorollary}

\begin{proof}
At a place of residue characteristic different from $\ell$,
inertia fixes all $\ell$-power roots of unity.  Therefore
$\chi_e(\delta_{w,b})=1$ for every $e,w,b$.
Theorem~\ref{inertia8-tame-relations} supplies the polynomial
relations, their nonzero values at $1$, the required covering,
and exactly
$T_{\rm tame}/v_{\mathcal O}(\ell)\le
2\,\mathrm{ram}+8f\,v_\ell(c)$.
Reindexing $(w,b)$ as the old-element index set in the Ribet
construction proves every asserted input.  No further valuation
factor is incurred by the integral models or the conjugate copies.
\proofcode{}{The cost used in the congruence polynomial is the last assertion of \src{New/Congruences/FirstOrder/TraceRelations}{903}{exists_tame_relations}. The uniform old-place bound and the auxiliary evaluations are computed in \rangeref{New/Congruences/FirstOrder/TraceRelations}{L969-L978}{TraceRelations}}
\end{proof}

The ordinary polynomial construction and its valuation bound are
thus proved from the specified representation data.  Finite old
inertia and the precise main-row spectra are supplied in
\S\ref{green15-section}.  The auxiliary quadratic follows from
the determinant-block type and a supplied attached representation
with the stated compatibility by Lemma~\ref{parahoric15-actual-inertia}.
Theorem~\ref{assembly16-ambient-family} supplies this attachment
and compatibility for the full ambient family.
The crystalline-defect problem at places above $\ell$, including
the case $\ell=p_0$ or $p_1$, is separate from this argument.

\section{Local duality and crystalline period lattices}\label{full:periods}
At places above the coefficient prime, the local condition on extensions is defined by crystalline periods. Passing to integral lattices introduces a cokernel. We compute its normalized length, keeping track of the coefficient functional in the cup pairing.

\label{budget8-section}

We first compute the rank of the module of crystalline cocycles. An exponent bound for a quotient of this module then gives a bound for its length. The corresponding Lean calculations are
\Slink{New/Congruences/LocalLoss/CrystallineCocycles}{L67-L175}
{the crystalline-cocycle rank and exponent bounds} and
\Slink{New/Congruences/FirstOrder/TraceRelations}{L717-L755}
{the sum over places and summands}.

Let $K/\mathbb Q_\ell$ be a finite extension of degree $d$, let
$\mathcal O$ be the integers of a finite coefficient extension
$F/\mathbb Q_\ell$, and normalize $v_{\mathcal O}$ by assigning
value $1$ to a uniformizer.  Write
\[
 e_{\mathcal O}=v_{\mathcal O}(\ell),\qquad
 \widehat\lambda_{\mathcal O}(M)
       =\frac{\operatorname{length}_{\mathcal O}M}{e_{\mathcal O}}.
\]
Thus $\widehat\lambda_{\mathcal O}(\mathcal O/\ell^n\mathcal O)=n$.
This is $\mathcal O.\texttt{normLength}$ applied to the module length: Lean uses the valuation $v_\ell(\ell)=1$, for which a uniformizer of $\mathcal O$ has value $1/e_{\mathcal O}$ \Slink{Lib/General/NumberTheory/PadicLimitsValuation}{L302-L315}{(definition of normalized length)}.
Write $G_K=\operatorname{Gal}(\overline K/K)$ and $(1)$ for the cyclotomic Tate twist.
We use Fontaine's period rings $B_{\mathrm{cris}}$ and $B_{\mathrm{dR}}$.
The module $D_{\mathrm{dR}}(V)=(B_{\mathrm{dR}}\otimes_{\mathbb Q_\ell}V)^{G_K}$
has the filtration induced by that on $B_{\mathrm{dR}}$.
For a continuous $G_K$-stable free $\mathcal O$-lattice $L$ of
rank $r$, put $V=L\otimes_{\mathcal O}F$ and
\[
 Z_f(L)=\{z\in Z^1_{
 \mathrm{cont}}(G_K,L):[z]\in H_f^1(K,V)\},\qquad
 L^\dagger=\operatorname{Hom}_{\mathcal O}(L,\mathcal O)(1).
\]
Here $H_f^1(K,V)$ is the kernel of
$H^1(K,V)\to H^1(K,B_{\mathrm{cris}}\otimes_{\mathbb Q_\ell}V)$.
Thus $Z_f(L)$ consists of the integral cocycles that become coboundaries over $B_{\mathrm{cris}}$.

For a de Rham representation, Bloch and Kato identify the dimension
of the finite local condition and its annihilator under Tate duality
\cite[Proposition~3.8 and Corollary~3.8.4]{blochkato}. We first pass
from their cohomology group to the lattice of cocycles that occurs
in the determinant estimate.

\begin{checkpointlemma}[The rank of the module of crystalline cocycles]
\label{budget8-cocycle-rank}
Suppose $V$ is de Rham.  Then $Z_f(L)$ is a finite free
$\mathcal O$-module and
\begin{equation}
 \begin{split}
 \operatorname{rank}_{\mathcal O} Z_f(L)
   &=r+\dim_F\bigl(D_{\mathrm{dR}}(V)/
                                  \operatorname{Fil}^0D_{\mathrm{dR}}(V)\bigr),\\
 r&\le\operatorname{rank}_{\mathcal O}Z_f(L)
                             \le(d+1)r\le2dr.
 \end{split}
 \label{budget8-rank-formula}
\end{equation}
Moreover,
\begin{equation}
 \operatorname{rank}_{\mathcal O}Z_f(L)
       +\operatorname{rank}_{\mathcal O}Z_f(L^\dagger)=(d+2)r.
 \label{budget8-dual-rank-sum}
\end{equation}
The submodule $Z_f(L)$ is saturated in $Z^1_{\mathrm{cont}}(G_K,L)$.
\end{checkpointlemma}

\begin{proof}
Put \(t_V=D_{\mathrm{dR}}(V)/\operatorname{Fil}^0\).
Bloch--Kato's dimension formula gives
\(\dim_F H_f^1(K,V)=\dim_F H^0(K,V)+\dim_F t_V\)
\cite[Corollary~3.8.4]{blochkato}. The kernel of
\(Z_f(V)\to H_f^1(K,V)\) is \(V/H^0(K,V)\), hence
\(\dim_F Z_f(V)=r+\dim_F t_V\).

Evaluation at finitely many elements of \(G_K\) embeds this
finite-dimensional space in a finite product of copies of \(V\).
Indeed, as long as the common kernel is nonzero, choose a cocycle in
it and an element where that cocycle is nonzero. The next evaluation
strictly lowers the dimension of the kernel. Thus \(Z_f(L)\) embeds
in a finite product of copies of \(L\) and is finite free over
\(\mathcal O\). Every continuous cocycle has compact image, which
lies in \(\varpi^{-a}L\) for some \(a\). Clearing this denominator
shows that \(Z_f(L)\) spans \(Z_f(V)\). It is saturated among
integral cocycles since \(H_f^1(K,V)\) is an \(F\)-subspace.

Finally \(0\le\dim_F t_V\le dr\). For the Tate dual each filtration
jump \(u\) is paired with \(-1-u\), with the same multiplicity.
Exactly one of the two is negative, so
\(\dim_F t_V+\dim_F t_{V^\dagger}=dr\).
Both displayed formulas follow.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L76-L131}{CrystallineCocycles},
\rangeref{New/Congruences/FirstOrder/TraceRelations}{L717-L755}{TraceRelations}, 
\src{New/Congruences/LocalLoss/CrystallineCocycles}{76}{finrank_crysCocycles_eq_add_neg_jumps}. The formal rank formula counts the negative jumps over the coefficient embeddings. The Bloch--Kato dimension formula and the coboundary space \(V/H^0(K,V)\) give the same integer here}
\end{proof}

\begin{checkpointlemma}[An exponent bounds the normalized defect]
\label{budget8-exponent-defect}
Keep the preceding hypotheses, and let $B\subseteq Z_f(L)$ be
an $\mathcal O$-submodule.  If $k\in\mathbb N$ and
\[
                         \ell^k Z_f(L)\subseteq B,
\]
then $Z_f(L)/B$ has finite length and
\begin{equation}
 \widehat\lambda_{\mathcal O}\bigl(Z_f(L)/B\bigr)
       \le k\operatorname{rank}_{\mathcal O}Z_f(L)
       \le(d+1)rk\le2drk.
 \label{budget8-exponent-length}
\end{equation}
For a family \(\mathcal Q\) of test lattices, let
\(\operatorname{Ann}_{\smile}(\mathcal Q,L)\) consist of the functions
\(c:G_K\to L\) such that, for each \(Y\in\mathcal Q\), each
\(a\in Z_f(Y)\), and each admissible pairing of the form
\eqref{local8-admissible-pairing} with second argument in \(L\), the
cup product of \(a\) and \(c\) is a coboundary. This is
\src{Lib/ClassField/LocalDuality/CrystallineDuality}{186}{cupOrthogonal}
in Lean. Write
\(H_{\mathcal Q}(L)=Z_f(L)\cap\operatorname{Ann}_{\smile}(\mathcal Q,L)\).
The bound applies to \(B=H_{\mathcal Q}(L)\) when
\(\ell^k Z_f(L)\subseteq H_{\mathcal Q}(L)\).
\end{checkpointlemma}

\begin{proof}
The inclusion gives a surjection
\[
 Z_f(L)/\ell^k Z_f(L)\longrightarrow Z_f(L)/B.
\]
The module on the left has length $k e_{\mathcal O}\operatorname{rank}_{\mathcal O} Z_f(L)$.
Length decreases under a quotient. Divide by $e_{\mathcal O}$ and apply Lemma~\ref{budget8-cocycle-rank}.
For $k=0$ the inclusion says $B=Z_f(L)$ and both sides are zero.
\proofcode{, formal context}{\rangeref{New/Congruences/FirstOrder/TraceRelations}{L717-L755}{TraceRelations},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[Coefficient extension preserves normalized length]
\label{budget8-base-change}
Let $\mathcal O\subseteq\mathcal O'$ be the rings of integers
in a finite extension of coefficient fields, and let $M$ be a
finite-length $\mathcal O$-module.  Then
\begin{equation}
 \widehat\lambda_{\mathcal O'}(M\otimes_{\mathcal O}\mathcal O')
                      =\widehat\lambda_{\mathcal O}(M).
 \label{budget8-normalized-base-change}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Write $e'=v_{\mathcal O'}(\pi)$ for a uniformizer $\pi$ of
$\mathcal O$.  The structure theorem over a DVR expresses $M$
as a direct sum of modules $\mathcal O/\pi^{a_j}\mathcal O$.
After tensoring, the corresponding lengths are $e'a_j$.
Thus
\[
 \operatorname{length}_{\mathcal O'}(M\otimes\mathcal O')
      =e'\operatorname{length}_{\mathcal O}(M),\qquad
 v_{\mathcal O'}(\ell)=e'v_{\mathcal O}(\ell).
\]
Dividing proves the assertion.  This statement concerns extension
of a fixed module; it does not identify different classes of
allowed local lattices after extending coefficients.
\proofcode{, formal context}{\rangeref{New/Congruences/FirstOrder/TraceRelations}{L717-L755}{TraceRelations},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

The use of the rational prime $\ell$ in
\eqref{budget8-exponent-length} is essential to its normalization:
the length of $\mathcal O/\ell\mathcal O$ is
$e_{\mathcal O}$, while the length of the residue field is $1$.
The preceding division accounts for all coefficient ramification.

\subsection{From local cup-product defects to crystalline relation colength}
\label{local8-section}

We prove the structural comparison that turns a local cup-product
defect into the crystalline colength used by the determinant argument.
The local relations cut out exactly the reductions of integral
crystalline cocycles. The defect bounds the excess contributed by
the other lattices in the local class.
The source statements are
\Slink{New/Congruences/LocalLoss/TateDualBound}{L112-L180}
{\nolinkurl{relLength_le_of_comesFromClass}},
\Slink{New/Congruences/LocalLoss/TateDualBound}{L192-L272}
{the graph construction and its local comparison}, and
\Slink{New/Congruences/FirstOrder/TraceRelations}{L673-L690}
{\nolinkurl{crystallineColength_le_sum_dualDefect}}.

Let $K/\mathbb Q_\ell$ be finite, $\Gamma=G_K$ and
$d=[K:\mathbb Q_\ell]$.  Let $O$ be the integers of a finite
extension of $\mathbb Q_\ell$, with fraction field $F$.
A lattice means a finite free $O$-module with a continuous
$O$-linear $\Gamma$-action.  Write
\[
 L^\dagger=\operatorname{Hom}_O(L,O)(1),\qquad
 M_m=L/\ell^mL.
\]
All cocycles below are continuous.  Write $Z_f(L)$ for the
crystalline cocycles: the functions $z:\Gamma\to L$
such that
\[
 z(gh)=z(g)+g z(h),\qquad
 1\otimes z(g)=g b-b
 \quad\text{for some }b\in B_{\max}\otimes_{\mathbb Z_\ell}L.
\]
Here $B_{\max}$ is the crystalline period ring used in the source.
Its primitive condition agrees with the $B_{\mathrm{cris}}$
condition in Lemma~\ref{budget8-cocycle-rank}.  Indeed the
classical period rings satisfy
\[
             \varphi(B_{\max})\subseteq
                      B_{\mathrm{cris}}\subseteq B_{\max},
\]
and $\varphi$ fixes $\mathbb Q_\ell$ and commutes with the
Galois action; see
\href{https://webusers.imj-prg.fr/~pierre.colmez/iwasawa-deRham.pdf}
{Colmez, \emph{Th\'eorie d'Iwasawa des repr\'esentations de de Rham
d'un corps local}, \S III.2, p.~24}.
If $1\otimes z(g)=gb-b$ with $b$ in $B_{\max}\otimes L$,
applying $\varphi\otimes1$ supplies the
$B_{\mathrm{cris}}$ primitive $(\varphi\otimes1)b$.
The converse follows from the second inclusion.
Thus the two definitions give the same actual cocycles.
There is also no continuity condition lost in passing from the
source's primitive definition to this one.  Give $B_{\max}$
its usual Hausdorff period topology, for which the Galois
action and the inclusion $\mathbb Q_\ell\hookrightarrow B_{\max}$
are continuous.  In a $\mathbb Z_\ell$-basis of $L$, the map
$L\hookrightarrow B_{\max}\otimes_{\mathbb Z_\ell}L$
is a continuous injection from a compact space into a
Hausdorff space, and hence a topological embedding.
Thus $g\mapsto gb-b$, when it takes values in $L$, is
continuous as an $L$-valued map.
Bloch--Kato gives that $Z_f(L)$ is finite free over $O$
when $L$ is potentially crystalline, with the rank in
Lemma~\ref{budget8-cocycle-rank}.

Fix a class $\mathcal Q$ of potentially crystalline lattices,
closed under finite direct sums and under equivariant
isomorphisms of rational representations.
In the application it is exactly
$\operatorname{InClass}(\mathcal F,\mathcal C,\mathcal U)$:
the prescribed period admissibility along the given filter,
the allowed Hodge--Tate jumps $\mathcal U$, and the
inertia-polynomial identities $\mathcal C$ on periods.
These conditions are unchanged by an equivariant isomorphism
after tensoring with $F$, and are preserved by finite direct
sums.  For the first property the period spaces are identified
by the rational isomorphism; for the second they are direct
sums.  The jump multisets are correspondingly unchanged or
added, and the operator identities hold on each summand.
We will use only these two elementary stability properties of
the class.

\paragraph{The exact cup-product defect.}
The pairings tested in the source have a finite modulus
$\ell^n$, an $O$-linear form
\[
 \Phi:Y\otimes_O L^\dagger\longrightarrow O(1),
\]
and a $\mathbb Z_\ell$-linear map $\lambda:O\to\mathbb Z_\ell$.
The form is required to satisfy
\begin{equation}
             g\Phi-\Phi=\ell^n b_\Phi(g),
 \qquad
 b_\Phi\in Z_f\bigl((Y\otimes_O L^\dagger)^\dagger\bigr).
 \label{local8-admissible-pairing}
\end{equation}
Thus $\lambda\Phi$ modulo $\ell^n$ is an equivariant pairing
into $\mathbb Z/\ell^n\mathbb Z(1)$.
For \(z\in Z_f(L^\dagger)\), the condition \(z\in H_{\mathcal Q}(L^\dagger)\)
of Lemma~\ref{budget8-exponent-defect} means that its cup pairing with
every \(a\in Z_f(Y)\) vanishes in cohomology, for all \(Y\in\mathcal Q\)
and all the pairings just described.
The test can be made either in
$H^2(K,\mu_{\ell^n})$ or in
$H^2(K,\overline K^\times)$: the map between these groups
is injective by Hilbert~90 and the Kummer sequence.
Set
\begin{equation}
 \Delta_{\mathcal Q}(L^\dagger)
   =\operatorname{length}_O
       \bigl(Z_f(L^\dagger)/H_{\mathcal Q}(L^\dagger)\bigr)
       \in\mathbb N\cup\{\infty\}.
 \label{local8-defect}
\end{equation}
This is precisely the source's unnormalized
$\operatorname{dualDefect}(\mathcal Q,L^\dagger)$.
It is an $O$-module quotient: a scalar in a dual cup product
can be moved to the crystalline test cocycle of $Y$.

\subsubsection*{Finite local duality for actual cocycles}

\begin{checkpointlemma}[An integral coefficient functional with no valuation loss]
\label{local8-coefficient-pairing}
There is a $\mathbb Z_\ell$-linear map
$\lambda:O\to\mathbb Z_\ell$ such that
\[
 \operatorname{Hom}_O(L,O)\longrightarrow
 \operatorname{Hom}_{\mathbb Z_\ell}(L,\mathbb Z_\ell),
 \qquad \varphi\longmapsto\lambda\circ\varphi
\]
is an isomorphism.  Consequently it identifies
$L^\dagger/\ell^mL^\dagger$ with the Cartier dual
$M_m^D=\operatorname{Hom}(M_m,\mu_{\ell^m})$.
\end{checkpointlemma}

\begin{proof}
The module $D=\operatorname{Hom}_{\mathbb Z_\ell}
(O,\mathbb Z_\ell)$ is a finite torsion-free $O$-module under
$(a\lambda)(x)=\lambda(ax)$.  To see torsion-freeness, for
$a\ne0$ choose $c\in O$ and $0\ne b\in\mathbb Z_\ell$ with
$ac=b$, by clearing the denominator of $a^{-1}$ in $F$.
If $a\lambda=0$, then $b\lambda=0$, and
$\mathbb Z_\ell$-torsion-freeness gives $\lambda=0$.
Comparing ranks over $\mathbb Z_\ell$ shows that $D$ has
rank one over $O$.  It is free because $O$ is a DVR.
Choose an $O$-generator $\lambda$ of $D$.
The assertion for a free lattice $L$ follows coordinate by
coordinate from $O\simeq D$.
The induced pairing is equivariant into $\mathbb Z_\ell(1)$,
since the coefficient ring has trivial Galois action.
Reducing a perfect integral pairing modulo $\ell^m$ remains
perfect.  No discriminant or different factor is introduced.
\proofcode{}{\src{Lib/ClassField/LocalDuality/CrystallineDuality}{419}{exists_perfect_pairing},
\rangeref{New/Congruences/LocalLoss/TateDualBound}{L122-L140}{TateDualBound}}
\end{proof}

\begin{checkpointlemma}[Orthogonal subgroups of finite cocycles]
\label{local8-cocycle-cardinality}
Let \(M\) be a finite \(\ell\)-primary \(\Gamma\)-module with Cartier dual
\(M^D=\operatorname{Hom}(M,\overline K^\times)\).
For \(Y\subseteq Z^1(K,M^D)\) a subgroup, let \(Y^\perp\subseteq Z^1(K,M)\)
be its annihilator under the cup product. Then
\begin{equation}
 |Y^\perp|\,|Y|\le |M|^{d+2},
 \label{local8-orthogonal-cardinality}
\end{equation}
with equality if \(Y\) contains \(B^1(K,M^D)\).
\end{checkpointlemma}
\begin{proof}
Local Tate duality gives a perfect pairing on \(H^1\).
Passing from classes to cocycles gives
\[
 |Y^\perp|\,|Y|=|B^1(K,M)|\,|H^1(K,M)|\,|Y\cap B^1(K,M^D)|.
\]
The local Euler characteristic formula and duality in degrees zero and two give
\(|H^1(K,M)|=|H^0(K,M)|\,|H^0(K,M^D)|\,|M|^d\)
\cite[I, Corollary~2.3 and Theorem~2.8]{milneduality}.
Now \(|B^1(K,M)|=|M|/|H^0(K,M)|\), and the same identity holds for
\(M^D\), which has order \(|M|\). Substitution proves the assertion.
\proofcode{, comparison}{The formal bound uses a prime-to-\(\ell\) index subgroup.
Finite local duality also gives the equality case above.
See \rangeref{Lib/ClassField/LocalDuality/DualityInequality}{L304-L335}{DualityInequality}}
\end{proof}

\begin{checkpointlemma}[Equivariant lifts and the local cup product]
\label{local8-pairing-lift}
Put \(W=\operatorname{Hom}_O(Y,L)\). An equivariant map
\(t:Y\to L/\ell^mL\) and any \(O\)-linear lift \(q:Y\to L\) give the
admissible pairing \(\Phi(y,\varphi)=\varphi(qy)\) of
\eqref{local8-admissible-pairing}. The obstruction to lifting
\(\ell^j t\) equivariantly is \(\ell^j[b_\Phi]\in H^1(K,W)[\ell^m]\).
If it vanishes, \(\ell^j\) kills every test cup for this pairing.
In particular, if \(\ell^j H^1(K,\operatorname{Hom}_O(Y,L))_{\rm tors}=0\)
for every \(Y\in\mathcal Q\), then
\[
 \widehat\lambda_O\bigl(Z_f(L^\dagger)/H_{\mathcal Q}(L^\dagger)\bigr)
       \le j\operatorname{rank}_O Z_f(L^\dagger).
\]
\end{checkpointlemma}

\begin{proof}
Freeness of \(Y\) gives \(q\) and identifies
\(W/\ell^mW=\operatorname{Hom}_O(Y,L/\ell^mL)\).
Under \(W=(Y\otimes_O L^\dagger)^\dagger\), the connecting homomorphism
for multiplication by \(\ell^m\) sends \(t\) to the class of
\(b_\Phi(g)=(gq-q)/\ell^m\). This cocycle is the coboundary of
\(q/\ell^m\) over \(F\), so it belongs to \(Z_f(W)\).
Exactness gives the asserted lifting obstruction. If \(q_j\) is an
equivariant lift of \(\ell^j t\), the finite pairing multiplied by
\(\ell^j\) is the reduction of \((y,\varphi)\mapsto\lambda(\varphi(q_j y))\).
For \(a\in Z_f(Y)\) and \(z\in Z_f(L^\dagger)\), the integral cup under
this pairing maps to zero over \(\mathbb Q_\ell\). Indeed, the pairing
induces an equivariant map to the rational Tate dual of \(L^\dagger\)
over \(\mathbb Q_\ell\), the finite local condition is functorial,
and the two finite local conditions are orthogonal
\cite[Proposition~3.8]{blochkato}.
Passing to the inverse limit in finite local Tate duality and
inverting \(\ell\), the local invariant identifies
\(H^2(K,\mathbb Z_\ell(1))\to H^2(K,\mathbb Q_\ell(1))\)
with \(\mathbb Z_\ell\hookrightarrow\mathbb Q_\ell\)
\cite[I, Corollary~2.3]{milneduality}. Thus the integral cup and its
reduction both vanish. Every admissible form reduces to such a map
\(t\). The uniform hypothesis gives
\(\ell^j Z_f(L^\dagger)\subseteq H_{\mathcal Q}(L^\dagger)\), and
Lemma~\ref{budget8-exponent-defect} gives the length bound.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/TateDualBound}{L147-L173}{TateDualBound},
\src{Lib/ClassField/LocalDuality/CrystallineDuality}{152}{Pairing},
\src{Lib/ClassField/LocalDuality/CrystallineDuality}{208}{HasCupExponent},
\src{New/Congruences/LocalLoss/CrystallineCocycles}{135}{normLength_dualDefect_le_of_hasCupExponent}.
The connecting class and Bloch--Kato duality verify the formal exponent hypothesis for the pairings with the stated lifts}
\end{proof}

Suppose \(W^{G_K}\to(W/\varpi W)^{G_K}\) is surjective, where
\(\varpi\) is a uniformizer of \(O\). The invariants sequence gives \(H^1(K,W)[\varpi]=0\), hence
\(H^1(K,W)_{\rm tors}=0\). This applies in particular when the residual
representations of \(Y\) and \(L\) admit no nonzero equivariant map.

\begin{checkpointcorollary}[The lifting exponent for two Tate twists]
\label{local8-tate-lifting-exponent}
Suppose \(K/\mathbb Q_\ell\) is unramified,
\(Y=\mathbb Z_\ell(u)\), \(L=\mathbb Z_\ell(v)\), and \(r=v-u\).
The least \(j\ge 0\) for which every \(\ell^jt\) in
Lemma~\ref{local8-pairing-lift} lifts equivariantly at every modulus is
\[
 \begin{cases}
 0 & r=0\text{ or }(\ell>2\text{ and }\ell-1\nmid r),\\
 1+v_\ell(r) & \ell>2,\ r\ne0,\ \ell-1\mid r,\\
 1 & \ell=2,\ r\text{ odd},\\
 2+v_2(r) & \ell=2,\ r\ne0\text{ even}.
 \end{cases}
\]
\end{checkpointcorollary}

\begin{proof}
For \(r=0\) every map lifts. Otherwise \(W=\mathbb Z_\ell(r)\) has
no integral invariants. The cyclotomic character has image
\(\mathbb Z_\ell^\times\) on \(G_K\), since the shifted cyclotomic
polynomial \(\Phi_{\ell^m}(1+T)\) is Eisenstein over the unramified base for every
\(m\ge1\). An invariant scalar modulo \(\ell^m\) is therefore killed
by the ideal generated by \(x^r-1\) for all \(x\in\mathbb Z_\ell^\times\).
If this ideal is \((\ell^j)\), then \(j\) suffices and, for \(j>0\),
the invariant scalar \(1\bmod\ell^j\) attains it.
For odd \(\ell\), cyclicity of \(\mathbb F_\ell^\times\) gives \(j=0\)
unless \(\ell-1\mid r\). In the latter case Fermat's theorem gives
\(v_\ell(x^r-1)\ge1+v_\ell(r)\), with equality for \(x=1+\ell\).
For \(\ell=2\) and odd \(r\) take \(x=-1\). For even \(r\), every odd
square is \(1\bmod8\), and \(x=5\) gives equality in
\(v_2(x^r-1)\ge2+v_2(r)\). These valuations follow by the binomial
expansion. Whenever \(v_\ell(y-1)>1/(\ell-1)\), raising \(y\) to
the \(\ell\)-th power increases this valuation by one and raising it
to an integer prime to \(\ell\) preserves it, including after inversion.
\proofcode{, formal context}{\src{Lib/ClassField/LocalDuality/CrystallineDuality}{270}{InClass.of_cyclotomic_pow}.
Lean places each Tate power in its one-jump period class. The valuation computation here gives a test-specific lifting exponent}
\end{proof}

\begin{checkpointcorollary}[The unramified local test]
\label{local8-unramified-test}
Let \(O\) be the integers of a finite extension of \(\mathbb Q_\ell\).
Suppose \(Y\) and \(L\) become unramified over a finite extension
\(K'/K\) of degree \(d'\). Then \(\ell^{v_\ell(d')}\) kills every test
cup for this pair. In particular \(\Delta_{\mathcal Q}(L^\dagger)=0\)
if, for every \(Y\in\mathcal Q\), one can take \(d'\) prime to \(\ell\).
This includes crystalline representations of arbitrary rank with
all filtration jumps zero on \(Y\) and \(L\), with \(K'=K\).
\end{checkpointcorollary}

\begin{proof}
First work over \(K'\). Unramified rational representations are
precisely the crystalline representations with trivial filtration
\cite[Proposition~7.14]{fontaineouyang}.
A finite cocycle \(a\in Z_f(Y)\) defines a crystalline extension of
the trivial representation by \(Y_F\). Its jumps are zero by strict
exactness of the de Rham filtration, so it is unramified. Thus
\(a\) itself vanishes on inertia, as does \(s=t\circ a\).
Choose \(x\in L\) lifting the value of \(s\) at arithmetic Frobenius.
Writing \(A\) for its action on \(L\), the powers of
\(\left(\begin{smallmatrix}A&x\\0&1\end{smallmatrix}\right)\)
extend continuously from \(\mathbb Z\) to \(\widehat{\mathbb Z}\),
since \(\mathrm{GL}_{1+\operatorname{rank}L}(O)\) is the inverse
limit of its finite congruence quotients.
The upper-right entry gives an unramified cocycle in \(L\) reducing
to \(s\), since the two reductions agree at a topological generator.
Its extension is unramified and hence crystalline. Its evaluation
cup with \(z\in Z_f(L^\dagger)\) is zero by the integral duality
argument in Lemma~\ref{local8-pairing-lift}, proving vanishing over
\(K'\). Restriction preserves the finite local condition. Applying
corestriction to a restricted cup multiplies the original class
by \(d'\). It is \(\ell\)-primary, giving the asserted power.
\proofcode{, formal context}{\src{Lib/ClassField/LocalDuality/CrystallineDuality}{202}{dualDefect_eq_zero_iff},
\src{New/Congruences/Lifting/CupProductBound}{212}{Pairing.isCupCoboundary_of_eq_coboundary}.
The general formal argument descends cup vanishing from a chart subgroup. Here lifting a Frobenius value proves it over the unramified representation field}
\end{proof}

Lifting the cocycle can be much easier than lifting the morphism.
Over \(\mathbb Q_\ell\),
take \(Y=\mathbb Z_\ell\) and let \(L\) have unramified character sending
Frobenius to \(1+\ell^h\), for any \(h\ge1\) and odd \(\ell\).
Then \(W^{G_K}=0\), while \(1\bmod\ell^h\) is invariant, so its
connecting class has order \(\ell^h\), although the cup vanishes
by Corollary~\ref{local8-unramified-test}.
Fontaine--Laffaille full faithfulness in the small-weight interval
\([0,\ell-2]\) identifies morphisms between torsion objects
\cite[Theorem~6.1]{fontainelaffaille}.
The Bhatt--Morrow--Scholze comparison bounds torsion in the geometric
\'etale cohomology of a proper smooth formal scheme by torsion in
the crystalline cohomology of its special fibre \cite[Theorem~1.1(ii)]{bms}.
Here the obstruction lies in the local Galois cohomology of \(W\).
For tests without controlled equivariant lifts, Corollary~\ref{close10-tame-exponent}
gives the uniform cup-product estimate for the crystalline extensions
specified there, under its common tame chart, opposite jump window and
size hypotheses.

In the automorphic application, Corollary~\ref{assembly15-main-local-budgets}
uses the characters \(C_c=\chi_\ell^{-c}\) for \(0\le c<t\).
All maps on a diagonal pair \(Y=L=C_c\) lift, since the action on its
endomorphisms is trivial. For two distinct Tate characters over an
unramified base, Corollary~\ref{local8-tate-lifting-exponent} gives the
exponent over \(\mathbb Z_\ell\) with \(r=a-c\) for \(Y=C_a,L=C_c\).
In particular, if \(\ell>t\) and the local base is unramified, every
test between two characters in the string has zero loss, also over an
extended coefficient ring. Indeed for \(a\ne c\) one has
\(0<|a-c|<\ell-1\), so some cyclotomic unit separates the characters
already in the residue field.
The same local condition also tests the main Galois representation.
Its nonzero Hodge--Tate weights persist under finite extension.
Corollary~\ref{tame13-common-chart} gives crystallinity over a common
extension, and the integral estimate is still needed for this family.

\begin{checkpointtheorem}[Finite tests for the local cup-product defect]
\label{local8-class-comparison}
Assume \(L\in\mathcal Q\). For \(m\ge1\), let \(A_m\) be the reduction
of \(Z_f(L)\) in \(Z^1(K,M_m)\), and let \(C_m\) be generated by the
cocycles
\begin{equation}
 s=t\circ a,\quad a\in Z_f(Y),\quad Y\in\mathcal Q,\quad
 t:Y\longrightarrow M_m\quad\text{equivariant and \(O\)-linear}.
 \label{local8-comes-from-class}
\end{equation}
Taking \(Y=L\) gives \(A_m\subseteq C_m\). Put \(A_0=C_0=0\).
Then
\[
 \Delta_{\mathcal Q}(L^\dagger)
     =\sup_{m\ge1}\operatorname{length}_O(C_m/A_m).
\]
If the defect is finite, some modulus and finitely many maps
\eqref{local8-comes-from-class} attain it. In particular every
\(O\)-submodule \(N\subseteq C_m\) satisfies
\begin{equation}
 \operatorname{length}_O\bigl(N/(N\cap A_m)\bigr)
                     \le\Delta_{\mathcal Q}(L^\dagger).
 \label{local8-class-colength}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Use the coefficient functional from Lemma~\ref{local8-coefficient-pairing}
to identify \(L^\dagger/\ell^m L^\dagger=M_m^D\), and let \(B_m\) be
the reduction of \(Z_f(L^\dagger)\). Bloch--Kato orthogonality
\cite[Proposition~3.8]{blochkato} gives \(B_m\subseteq A_m^\perp\):
the integral cup vanishes over \(\mathbb Q_\ell\), hence integrally
by the injection of local invariant groups used in
Lemma~\ref{local8-pairing-lift}. Every finite coboundary lifts to
an integral coboundary by lifting its defining vector. In particular
\(A_m,B_m\) contain all coboundaries on their respective sides.
The kernel of reduction on \(Z_f(L)\) is \(\ell^m Z_f(L)\), since a
period primitive for a divisible cocycle can be divided by \(\ell^m\).
The same holds on the dual. Thus \eqref{budget8-dual-rank-sum} gives
\begin{equation}
 |A_m|\,|B_m|=|M_m|^{d+2}.
 \label{local8-complementary-sizes}
\end{equation}
The equality case of Lemma~\ref{local8-cocycle-cardinality}, applied
with \(M\) and \(M^D\) interchanged, now gives \(B_m=A_m^\perp\).
Finite local duality on cohomology therefore induces a perfect pairing
\begin{equation}
 C_m/A_m\ \times\ B_m/C_m^\perp\ \longrightarrow\ \mathbb Q_\ell/\mathbb Z_\ell.
 \label{local8-orthogonal-inclusion}
\end{equation}
These two finite \(O\)-modules have equal cardinality and hence equal length.

Let \(U_m\) be the inverse image of \(C_m^\perp\) in \(Z_f(L^\dagger)\).
Then \(Z_f(L^\dagger)/U_m=B_m/C_m^\perp\).
By Lemma~\ref{local8-pairing-lift}, the maps \eqref{local8-comes-from-class}
give exactly the admissible forms modulo \(\ell^m\). Every coefficient
functional is an \(O\)-multiple of the one chosen above, and that scalar
can be absorbed into the test cocycle. Consequently
\(\bigcap_m U_m=H_{\mathcal Q}(L^\dagger)\).
To see \(U_{m+1}\subseteq U_m\), compose a test with
\(M_m\hookrightarrow M_{m+1}\), \(v\mapsto\ell v\). The new cup is
the image of the old one under \(\mu_{\ell^m}\hookrightarrow\mu_{\ell^{m+1}}\).
Both have the same local invariant in \(\mathbb Q/\mathbb Z\).

The lengths of \(Z_f(L^\dagger)/U_m\) thus increase. If they are
bounded, they stabilize and the \(U_m\) then equal their intersection.
If they are unbounded, the quotient by the intersection has infinite
length. This proves the formula. At each \(m\) the group \(C_m\) is
finite, so finitely many maps generate it. They can be combined into
one map from their direct sum, which belongs to \(\mathcal Q\).
Finally \(N/(N\cap A_m)\) embeds in \(C_m/A_m\).
\proofcode{, comparison}{Lean proves the colength inequality by a cardinality bound.
The perfect pairing identifies the quotient that attains the defect.
See \src{New/Congruences/LocalLoss/TateDualBound}{112}{relLength_le_of_comesFromClass}}
\end{proof}

\subsubsection*{A lattice realizing the local Ribet cocycles}

Let $G$ be the profinite global group, $\eta:\Gamma\to G$
the continuous local restriction homomorphism, and let
$u_x:G\to\operatorname{GL}_n(O)$, $x\in X$, be a finite
family of continuous representations.  Let
$\rho:G\to\operatorname{GL}_r(O)$ be continuous and denote the local
lattice of $\rho\circ\eta$ by $L$.
Write $\mathcal R_m$ for the actual $\rho$-cocycles
$w:G\to(O/\ell^mO)^r$ satisfying
\begin{equation}
 \sum_g\theta_g\bigl(u_x(g)-1\bigr)=0\quad\text{for every }x
 \quad\Longrightarrow\quad
 \sum_g\theta_g w(g)=0
 \label{local8-ribet-relations}
\end{equation}
for every finitely supported $\theta:G\to O$.
This is the source's $\operatorname{ribetCocycles}$.

\begin{checkpointlemma}[A Ribet cocycle comes from a crystalline cocycle of the class]
\label{local8-graph-class}
Suppose the local lattices of all \(u_x\circ\eta\) belong
to \(\mathcal Q\). Then the restriction of each \(w\in\mathcal R_m\)
satisfies \eqref{local8-comes-from-class}. If the \(u_x\) are
semisimple over \(F\), one may use the same lattice and integral
cocycle at every depth.
\end{checkpointlemma}

\begin{proof}
Use \(M,I,U\) from Lemma~\ref{fit5-graph}. The cocycle \(w\) is given by
an equivariant map \(I\to M_m\). Suppose first that the \(u_x\)
are semisimple over \(F\), as in Theorem~\ref{assembly16-ambient-family}.
The columns of \(M_F=M\otimes_O F\) are copies of these representations,
so \(I_F\) admits an equivariant projection \(P:M_F\to I_F\).
Use the full lattice
\[
                  Y=I\oplus(M\cap\ker P).
\]
Extend the map for \(w\) by zero on the second summand. With
\(\mathbf 1\) the tuple of identity matrices, \(U(g)=(g-1)\mathbf 1\)
lies in \(I\), so \(U(g)=(g-1)P(\mathbf 1)\).
Thus \(U\circ\eta\) is an integral cocycle in \(Y\) that becomes a
coboundary over \(F\), hence belongs to \(Z_f(Y)\). Its image is
\(w\circ\eta\). Since \(Y_F=M_F\), closure under direct sums and
rational isomorphism puts the local lattice \(Y\) in \(\mathcal Q\).

For a general family, elementary divisors give \(k\) such that
\(I\cap\ell^k M\subseteq\ell^m I\). Take \(Y=I+\ell^k M\) and
extend the map for \(w\) by zero on \(\ell^kM\); the displayed inclusion
makes this well-defined. Again \(Y_F=M_F\), and \(U\circ\eta\) is
the rational coboundary of \(\mathbf 1\). Both lattices carry the
induced \(\ell\)-adic topology, so the cocycles are continuous.
\proofcode{, comparison}{Lean uses a graph lattice depending on the
depth in \src{New/Congruences/LocalLoss/Basic}{394}{exists_graph_subrepresentation}
and \src{New/Congruences/LocalLoss/TateDualBound}{192}{comesFromClass_of_mem_ribetCocycles}.
The semisimple family admits a fixed rational complement}
\end{proof}

\subsubsection*{The relation-defined local and global conditions}

For the local lattice $L=O^r$, define $\mathcal B_m(L)$
to be the module of functions $s:\Gamma\to M_m$ obeying
every matrix-valued finite relation of $Z_f(L)$.
Explicitly, for every finitely supported
$A:\Gamma\to\operatorname{End}_O(L)$,
\begin{equation}
 \left(\sum_g A(g)z(g)=0\quad\text{for all }z\in Z_f(L)\right)
 \quad\Longrightarrow\quad
                   \sum_g A(g)s(g)=0.
 \label{local8-crystalline-relations}
\end{equation}
This is precisely
$\operatorname{obeying}(\operatorname{relationsOn}(Z_f(L)),
O/\ell^mO)$ in the source.
For an arbitrary \(O\)-module \(A\), use the same relations for
functions \(\Gamma\to L\otimes_O A\).

\begin{checkpointtheorem}[The local crystalline colength comparison]
\label{local8-local-comparison}
The functions with coefficients in \(A\) obeying
\eqref{local8-crystalline-relations} are precisely the image of
\(Z_f(L)\otimes_O A\), and its evaluation map is injective. In particular
\(\mathcal B_m(L)=A_m\), the reduction of \(Z_f(L)\).
If the local lattices of \(\rho\circ\eta\) and all
\(u_x\circ\eta\) belong to \(\mathcal Q\), then
\begin{equation}
 \operatorname{length}_O\!
 \left(
   \mathcal R_m/
   \{w\in\mathcal R_m:w\circ\eta\in\mathcal B_m(L)\}
 \right)
                 \le\Delta_{\mathcal Q}(L^\dagger).
 \label{local8-local-colength}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Put \(U=Z_f(L)\) and choose an \(O\)-basis of \(L\). By
Lemma~\ref{budget8-cocycle-rank}, \(U\) is finite free. If all the
values of \(z\in U\) are divisible by a uniformizer \(\varpi\), then
\(z/\varpi\) is a continuous integral cocycle and its rational class
is still crystalline. Thus the coordinate evaluations separate
\(U/\varpi U\). Choose evaluations whose reductions form a basis of
its dual. By Nakayama's lemma they form a basis of \(U^\vee\).
Every other coordinate evaluation is an \(O\)-linear combination
of these. Each such identity is a relation in
\eqref{local8-crystalline-relations}, by placing its coefficients in one
matrix row. Consequently any solution over \(A\) is determined by
the selected values. Those values are arbitrary: the dual basis in
\(U\) tensored with them gives the unique solution. For
\(A=O/\ell^mO\) this gives the asserted equality.

Let \(N\) be the restricted image of \(\mathcal R_m\).
Lemma~\ref{local8-graph-class} supplies its presentations
\eqref{local8-comes-from-class}. The quotient in
\eqref{local8-local-colength} is \(N/(N\cap A_m)\), which
Theorem~\ref{local8-class-comparison} bounds by the dual defect.
\proofcode{, comparison}{The proof of
\src{New/Congruences/LocalLoss/TateDualBound}{245}{relLength_ribetCocycles_le}
uses the inclusion of the reduction in the solution module.
Coordinate evaluations give equality for the integral lattice \(Z_f(L)\)}
\end{proof}

\begin{checkpointcorollary}[The sum of the local defects bounds the global colength]
\label{local8-global-comparison}
Let $E$ be the global field and, at every $v\mid\ell$,
let $\mathcal Q_v$ be the specified local class containing
the restrictions of $\rho$ and all $u_x$.
Let $L_v$ be the local lattice of $\rho$.
For every $m\ge0$,
\begin{equation}
 \operatorname{crystallineColength}(\rho,u,m)
       \le
       \sum_{v\mid\ell}\Delta_{\mathcal Q_v}(L_v^\dagger).
 \label{local8-global-colength}
\end{equation}
The right side is independent of $m$.
\end{checkpointcorollary}

\begin{proof}
Let $\mathcal B_{v,m}$ be the inverse image in
$\mathcal R_m$ of the relation module
$\mathcal B_m(L_v)$ under restriction at $v$.
By the definition of the global crystalline relations,
their solution module in $\mathcal R_m$ is
$\bigcap_{v\mid\ell}\mathcal B_{v,m}$.
There is an injective diagonal map
\[
 \mathcal R_m/\bigcap_{v\mid\ell}\mathcal B_{v,m}
       \longrightarrow
       \bigoplus_{v\mid\ell}\mathcal R_m/\mathcal B_{v,m}.
\]
Length is monotone under injection and additive on a
finite direct sum.  Theorem~\ref{local8-local-comparison}
bounds the summand at $v$ by
$\Delta_{\mathcal Q_v}(L_v^\dagger)$.
This proves \eqref{local8-global-colength} for the exact
source definition of crystalline colength.
\proofcode{}{\src{New/Congruences/FirstOrder/TraceRelations}{673}{crystallineColength_le_sum_dualDefect}}
\end{proof}

\begin{checkpointcorollary}[Compatibility with finite and divisible coefficients]
\label{local8-coefficient-compatibility}
The local conditions defined by
\eqref{local8-crystalline-relations}, and the Ribet
cocycle relations \eqref{local8-ribet-relations}, are
preserved and reflected by injective $O$-linear
coefficient maps.  In particular, the inclusions
\[
 O/\ell^mO\longrightarrow F/O,\qquad
                   x\longmapsto\ell^{-m}x
\]
give the finite-to-divisible compatibility used in
Lemma~\ref{fit5-main-selmer-bound}, for the original local
conditions specified in \hyperref[selmer38-interface]{the
definition of the Selmer group}.
\end{checkpointcorollary}

\begin{proof}
Under a coefficient injection a finite matrix sum vanishes precisely
when its image vanishes. This applies to both sets of relations and
to the cocycle identities. The same holds for vanishing on inertia
or at the normalizing element. The indicated map to \(F/O\) is injective,
which gives the asserted compatibility.
\proofcode{}{\src{Lib/General/Algebra/FittingIdealsAndLengths}{148}{comp_mem_obeying_iff},
\src{New/Congruences/Selmer/SelmerData}{196}{mem_obeying_localRelations_iff}}
\end{proof}

The comparison \eqref{local8-global-colength} is now proved
from the specified local classes, finite local Tate duality,
the local Euler characteristic and the crystalline cocycle
rank formula.  Theorem~\ref{assembly13-local-budgets} applies the
quantitative estimates to the constructed data, and
Corollary~\ref{assembly13-summed-local} gives the original
summed allowance.  The actual main-row application, including its local types,
is Corollary~\ref{assembly15-main-local-budgets}; the full
ambient-family application is Corollary~\ref{assembly16-local-allowance}.
No such construction is included as a premise
under the name \emph{crystalline colength} in the proof above.

\subsection{Polynomial degree and the tame local period loss}
\label{cryst8-section}

The tame branch of the crystalline-defect estimate concerns a place
whose residue characteristic is the coefficient prime.  It is separate
from the old-inertia relations at places away from that prime.
Here we prove the polynomial and ideal calculations that account for
the tame exponent.  The three period statements required to apply
them are then reconstructed in the following subsections, with the
integral frame constructed in Theorem~\ref{close10-matrices}.
The relevant source files are
\Slink{New/Congruences/Lifting/TameCharts}{L187-L448}{TameCharts}
and
\Slink{New/Congruences/Lifting/CupOrthogonalityBounds}{L532-L600}
{the tame cup exponent}.

Throughout this subsection $p$ is the coefficient prime.  Thus the
local field has residue characteristic $p$, whereas the old-inertia
calculation uses places of residue characteristic different from the
coefficient prime.

\begin{checkpointlemma}[A monic polynomial for a tensor operator]
\label{cryst8-tensor-polynomial}
Let $R$ be a commutative ring, let $A$ and $B$ be endomorphisms of
$R$-modules $V$ and $W$, and suppose that monic polynomials
$P,Q\in R[X]$ of degrees $d,d'$ satisfy $P(A)=0$ and $Q(B)=0$.
There is a monic $H\in R[X]$ of degree $dd'$ such that
\[
                         H(A\otimes B)=0.
\]
If the modules are finite free, the same polynomial annihilates the
transpose of $A\otimes B$.
\end{checkpointlemma}

\begin{proof}
For $d,d'>0$, the algebra
\[
                    C=R[X,Y]/(P(X),Q(Y))
\]
is free over $R$ with basis $X^iY^j$, $0\le i<d$ and
$0\le j<d'$.  Let $H$ be the characteristic polynomial of
multiplication by $XY$ on this free module.  It is monic of degree
$dd'$.  The adjugate identity, hence Cayley--Hamilton over a
commutative ring, gives $H(XY)=0$ in $C$.

The commuting operators $A\otimes1$ and $1\otimes B$ make
$V\otimes_R W$ a $C$-module.  Applying the last identity to that
module proves the assertion.  Transposing a polynomial identity
preserves it.  If one degree is zero, its monic polynomial is $1$;
the corresponding module is zero, and $H=1$ proves the statement.
No diagonalizability or splitting of $P$ and $Q$ is used.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/CupOrthogonalityBounds}{L532-L600}{CupOrthogonalityBounds},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

One other elementary fact will be used below.  If an endomorphism
$\beta$ preserves an exact sequence $0\to V\to E\to C\to0$,
acts as $1$ on $C$, and is killed by $q$ on $V$, then
\begin{equation}
                       q(\beta)(\beta-1)=0\quad\text{on }E.
 \label{cryst8-extension-polynomial}
\end{equation}
Indeed $(\beta-1)E\subseteq V$, where $q(\beta)$ is zero.
Consequently a polynomial of degree $d$ for the original lattice
gives one of degree $d+1$ for its extension by a trivial parameter
lattice.  This is the origin of the extra $1$ in the tame cost.

\subsubsection*{A polynomial makes most coordinate-lowering steps free}

Let $\Lambda$ be the ring of integers of a finite unramified extension
of $\mathbb Q_p$, with residue field $k$.  Suppose that a commutative
$\Lambda$-algebra $A$ contains $R=\Lambda[[z]]$, and that an
automorphism $s$ of $A$ fixes $\Lambda$ and satisfies
$s(z)=\xi z$, for $\xi\in\Lambda^\times$.
Let $C_A$ be a finite free $A$-submodule of a semilinear
$A$-module $T_A$, with a basis fixed by $s$.
Let $E_A$ be another semilinear module and let
$\pi:E_A\to T_A$ be an equivariant $A$-linear map.
Assume multiplication by $z$ is injective on $T_A$.
For an $A$-submodule $M_A\subseteq E_A$, put
\[
             J=\{u\in A:uC_A\subseteq\pi(M_A)\}.
\]
This is an ideal of $A$.

\begin{checkpointlemma}[The polynomial lowering identity]
\label{cryst8-free-step}
Let $M\subseteq E_A$, and let
$Q(X)=\sum_{a=0}^D q_aX^a\in\Lambda[X]$ satisfy
\begin{equation}
                  Q(1)=0,\qquad Q(s)M\subseteq zM_A.
 \label{cryst8-polynomial-period-relation}
\end{equation}
Fix $r\in\Lambda$, $t\ge0$ and $j\ge1$.  Suppose there is one
$u\in R$ such that, for every vector $c$ in the fixed basis of
$C_A$, an element $x_c\in M$ satisfies
\[
                     \pi(x_c)=(p^t z^j-r u)c.
\]
Then
\begin{equation}
                   Q(\xi^j)p^t z^{j-1}\in J+(r).
 \label{cryst8-free-lowering}
\end{equation}
If $\overline Q(\overline\xi^j)\ne0$ in $k$, then
$p^t z^{j-1}\in J+(r)$.
\end{checkpointlemma}

\begin{proof}
Write $u=u_0+zv$, with $u_0\in\Lambda$ and $v\in R$.
Since $Q(1)=0$ and $s$ fixes $\Lambda$,
\[
 Q(s)u
   =\sum_a q_a\bigl(u_0+\xi^a z\,s^a(v)\bigr)
   =zv',\qquad v'=\sum_aq_a\xi^a s^a(v)\in A.
\]
Also $Q(s)(p^t z^j)=Q(\xi^j)p^t z^j$.
By \eqref{cryst8-polynomial-period-relation}, write
$Q(s)x_c=zy_c$, with $y_c\in M_A$.  Equivariance of $\pi$
and invariance of $c$ give
\[
 z\pi(y_c)
     =z\bigl(Q(\xi^j)p^t z^{j-1}-rv'\bigr)c.
\]
Cancel $z$ on $T_A$.  The resulting identity holds for every basis
vector, with the same $v'$, so its scalar belongs to $J$.
This proves \eqref{cryst8-free-lowering}.  In the last assertion,
$Q(\xi^j)$ is a unit of the discrete valuation ring $\Lambda$,
hence of $A$, and can be removed from ideal membership.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/CupProductBound}{L994-L1022}{CupProductBound},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

In the intended period construction, $M$ is the integral Kisin
module, $M_A$ its $A_{\rm inf}$ version, and $\pi$ is the
projection from the extension associated with a crystalline
cocycle to its trivial parameter lattice.  The strong lifting
condition and \eqref{cryst8-polynomial-period-relation} are
specific period-module assertions; the lemma proves their exact
algebraic consequence.  It does not assume that $s$ acts as a
scalar on the Galois lattice.

\begin{checkpointtheorem}[Tame ideal descent controlled by polynomial degree]
\label{cryst8-tame-descent}
Let $A$ be a commutative $\Lambda$-algebra with
$p\in\operatorname{Jac}(A)$, let $z\in A$, and suppose
$\overline\xi\in k^\times$ has order $e\ge1$.
Let $J_i\subseteq A$ be a family of ideals.  Fix nonnegative
integers $n,\kappa,\rho$ and a monic polynomial
$Q\in\Lambda[X]$ of degree $D$, with
\begin{equation}
                  e\le p^\rho,\qquad
                  \rho D\le\kappa,\qquad n+\kappa+2<p.
 \label{cryst8-descent-sizes}
\end{equation}
Write $J_i^{(\kappa)}=J_i+(p^{\kappa+1})$ and assume:
\begin{enumerate}
\item The set
$\mathcal A=\{a\ge0:z^a\in J_i^{(\kappa)}\text{ for every }i\}$
is nonempty, and if $a\in\mathcal A$, then
\[
             \left\lfloor\frac{a+e(n+\kappa)}p\right\rfloor
                                                     \in\mathcal A.
\]
\item For $j\ge1$ and $t\ge0$, membership
$p^tz^j\in J_i^{(\kappa)}$ implies
\[
                  p^{t+v_p(j)+1}z^{j-1}\in J_i^{(\kappa)}.
\]
\item The same membership also implies
\[
                   Q(\xi^j)p^tz^{j-1}\in J_i^{(\kappa)}.
\]
\end{enumerate}
Then $p^\kappa\in J_i$ for every $i$.
\end{checkpointtheorem}

\begin{proof}
Take the least $\nu\in\mathcal A$.  The recurrence and minimality
give
\[
 \nu\le\left\lfloor\frac{\nu+e(n+\kappa)}p\right\rfloor,
 \qquad (p-1)\nu\le e(n+\kappa).
\]
Since $n+\kappa<p-1$, we obtain $\nu<e$.

Call a step $j$, $1\le j\le\nu$, exceptional if
$\overline Q(\overline\xi^j)=0$.  The elements
$\overline\xi^j$ in this range are pairwise distinct.
Reduction preserves the degree of a monic polynomial, so the
elementary root bound over $k$ shows that there are at most $D$
exceptional steps.

Start from $z^\nu\in J_i^{(\kappa)}$ and descend in $j$.
At a nonexceptional step, condition 3 and the unit
$Q(\xi^j)$ lower the power of $z$ without increasing the
power of $p$.  At an exceptional step, condition 2 costs
$v_p(j)+1$.  Because $0<j<e\le p^\rho$,
\[
                            v_p(j)+1\le\rho.
\]
Thus, after all the steps, $p^t\in J_i^{(\kappa)}$ for some
$t\le\rho D\le\kappa$.  Multiplying by $p^{\kappa-t}$ gives
\[
                         p^\kappa\in J_i+(p^{\kappa+1}).
\]
Write $p^\kappa=y+p^{\kappa+1}b$, $y\in J_i$.  Then
$p^\kappa(1-pb)=y$.  Since $p$ is in the Jacobson radical,
$1-pb$ is a unit, proving $p^\kappa\in J_i$.
This last step needs no finite-generation assumption on $J_i$.
If $\nu=0$, the same argument starts directly with $1$ in the
ideal modulo $p^{\kappa+1}$.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/CupProductBound}{L994-L1022}{CupProductBound},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

For a monic annihilator $q$ of degree $d$ on the original lattice,
\eqref{cryst8-extension-polynomial} supplies $Q=q(X)(X-1)$ of
degree $d+1$.  The theorem therefore gives the precise loss
\begin{equation}
                         \kappa=\rho(d+1),\qquad e\le p^\rho,
 \label{cryst8-degree-loss}
\end{equation}
provided the displayed height condition holds.  The number of
coordinate steps can be close to $e$, but only at most $d+1$
of them cost a power of $p$.

The first two ideal hypotheses are the precise specializations of
\Slink{New/Congruences/Lifting/CupProductBound}{L994-L1022}
{ordinary coordinate lowering} and
\Slink{New/Congruences/Lifting/CupProductBound}{L1067-L1127}
{the frame and Frobenius height estimates}.
The third follows from Lemma~\ref{cryst8-free-step} once the
period-module lifting and divisibility statements in
\Slink{New/Congruences/Lifting/TameCharts}{L187-L221}
{the tame polynomial relation} and
\Slink{New/Congruences/Lifting/TameCharts}{L298-L363}
{its application to lifting ideals} are supplied.

\subsubsection*{Removing tame inertial action and assembling the exponent}

\begin{checkpointlemma}[A common tame extension for the inertial periods]
\label{cryst8-tame-extension}
Let $1\le r<p$, and put
\[
 e=\operatorname{lcm}_{1\le j\le r}(p^j-1),\qquad f=r!.
\]
Then $p\nmid ef$, $e\mid p^f-1$, and $e\le p^{r^2}$.
There is a finite Galois extension
\[
                K=\mathbb Q_{p^f}(p^{1/e})/\mathbb Q_p
\]
of degree $ef$ whose absolute inertia subgroup
$I_K\subseteq I_{\mathbb Q_p}$ is the kernel of the tame
character modulo $e$.
If $\beta$ is a continuous representation of inertia with open
kernel and $\beta(g)^e=1$ for every inertia element $g$, then
$\beta$ is trivial on the inertia of $K$.
\end{checkpointlemma}

\begin{proof}
Each $p^j-1$ is prime to $p$, and $r<p$ makes $r!$ prime to
$p$.  Since $j\mid r!$, each $p^j-1$ divides $p^f-1$.
Also
\[
 e\le\prod_{j=1}^r(p^j-1)
       \le p^{r(r+1)/2}\le p^{r^2}.
\]
The unramified degree-$f$ extension contains $\mu_e$.
The polynomial $X^e-p$ is Eisenstein, so adjoining a root gives
a totally ramified extension of degree $e$; its roots are all
present.  The resulting extension of $\mathbb Q_p$ is Galois,
and its inertia quotient is the usual tame cyclic quotient of
order $e$.

The image of $\beta$ is finite because inertia is compact and the
kernel is open.  Wild inertia has a finite $p$-group image.  Every
element of that image has order dividing $e$, which is prime to
$p$, so the wild image is trivial.  The remaining representation
factors through the procyclic tame inertia group.  Its image has
exponent dividing $e$, hence it factors through the tame quotient
of order $e$.  This quotient is trivial on inertia over $K$.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/DeepPoints}{L378-L409}{DeepPoints},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

Applied to the inertial action on potentially crystalline periods,
this lemma gives the common tame extension used in the source.
The usual descent criterion for potentially crystalline periods
then makes the lattices crystalline over its Galois group: trivial
inertial action on the period space permits descent across the
remaining unramified extension.  The quantitative integral
comparison below is an additional assertion.

\paragraph{Three integral period estimates.}
\label{cryst8-period-inputs}
For two factors that become unramified over an extension of degree
prime to \(\ell\), Corollary~\ref{local8-unramified-test} already gives
zero cup loss. For the general case we use the following estimates for
the modules defined by crystalline forms.
The integral frame is constructed in Theorem~\ref{close10-matrices}.
Corollary~\ref{close10-tame-exponent} combines the three estimates under
the comparison and representation hypotheses below.

\begin{enumerate}
\item For the extension attached to each crystalline cocycle, its
standard-exponent $A_{\rm inf}$ period module has lifting ideals
with the nonempty set of initial exponents, Frobenius height recurrence and ordinary
coordinate-lowering relation in Theorem~\ref{cryst8-tame-descent}.
Here $n\ge0$ is an upper bound for the Hodge--Tate jumps and $e$
is the ramification index of the tame chart.  These assertions
are required for the actual standard-exponent modules when the
jump sets contain negative integers as well: no positivity of
the jumps and no unrecorded Tate shift is allowed.  In the source,
the standard exponents at level zero prescribe order $-u$ for a
jump $u$, so negative jumps are included in the module definition.
\item If $q\in\mathbb Z_p[X]$ annihilates the linear inertial
operator on the potentially crystalline period space, the
semilinear sum $q(s)$ on the integral Kisin module has image
in $zM_A$.  If the multiplier $f$ belongs to the chart ring
$S=\Lambda[[z]]$ and to a lifting ideal modulo $p^{\kappa+1}$,
it admits the common $S$-valued correction required by
Lemma~\ref{cryst8-free-step}.
The restriction $f\in S$ is essential: it is false for general
$f\in A_{\inf}$, as the counterexample following
Theorem~\ref{tame9-strong-lift} shows.
\item For an admissible finite-coefficient pairing as in
\eqref{local8-admissible-pairing}, take the two crystalline cocycle
extensions and the extension of the Tate dual tensor associated
with the pairing's crystalline error cocycle.  Suppose
$p^\kappa$ kills the three standard-exponent period cokernels.
Suppose their first two jump sets lie in
\[
 [-\eta,\eta]\cup-\varepsilon[b,b+W],\qquad
 [-\eta,\eta]\cup\varepsilon[b,b+W],
 \qquad \varepsilon\in\{1,-1\},
\]
and $p>b+6(\eta+W)$.  Then the cup product of the two cocycles,
after multiplication by $p^H$, is a continuous coboundary for
\begin{equation}
                  H\ge3\bigl(\kappa+(48(\eta+W)+4)d\bigr),
 \label{cryst8-three-cokernel-input}
\end{equation}
where $d=0$ for an unramified chart and $d=1$ for a nontrivial
tame chart.
\end{enumerate}

The first statement is proved in
Lemmas~\ref{ideals9-standard-identification} and
\ref{ideals9-seed-transport} and
Theorems~\ref{ideals9-ordinary-lowering} and
\ref{ideals9-height-recurrence}.
The second is Theorems~\ref{tame9-polynomial-divisibility} and
\ref{tame9-strong-lift}.
Theorem~\ref{deep9-three-cokernel} proves the third, including
the stronger sufficient exponent
$3\kappa+2(48(\eta+W)+4)d$.

The third statement is the $a=0$ specialization of
\Slink{New/Congruences/Lifting/DeepPoints}{L378-L409}
{\nolinkurl{isScaledCupCoboundary_of_killsCokernel}}.
In that specialization the excluded interval $[-a,0)$ is empty.
The condition on $p$ makes every nonzero integer within distance
$6(\eta+W)$ of $0$ or $\pm b$ prime to $p$, which is the
source's exact gap hypothesis.  Its proof uses integral period
points, their allowed changes, and a continuous cup-coboundary
construction; no assertion of this strength is being inferred
solely from the eigenvalues of an inertia matrix.

\begin{checkpointtheorem}[The tame cup exponent from the period estimates]
\label{cryst8-tame-exponent}
Assume the three period estimates just stated, and let
$r\ge1$ and $N,b,W,\eta\ge0$ be integers.  Let a class of
potentially crystalline $\mathcal O$-lattices over $G_{\mathbb Q_p}$
have the following type data.  At every inertia element, its
period operator is annihilated by $X^e-1$, with
$e=\operatorname{lcm}_{1\le j\le r}(p^j-1)$, and by a monic
polynomial over $\mathbb Z_p$ of degree at most $N$.
Let the paired lattice $L$ also be potentially crystalline and
have these two annihilator bounds at every inertia element,
including inverses.  In the source it belongs to the class with
inverse inertial type; that hypothesis supplies these bounds.
Suppose the jump sets of the class and of $L$ lie in the opposite windows in
\hyperref[cryst8-period-inputs]{the period estimates}.  If
\begin{equation}
                 b+6(W+\eta)+r^2(N+1)^2+2<p,
 \label{cryst8-tame-size}
\end{equation}
then the class has cup exponent
\begin{equation}
                       H=3r^2(N+1)^2+150(\eta+W+1).
 \label{cryst8-tame-exponent-value}
\end{equation}
In other words, multiplying any crystalline cocycle of the paired
lattice by $p^H$ makes its cup product with every crystalline
cocycle of every lattice of the class a continuous coboundary,
for every allowed finite-coefficient pairing.
\end{checkpointtheorem}

\begin{proof}
Set $\kappa=r^2(N+1)^2$ and $n=b+6(W+\eta)$.
The size hypothesis implies $r<p$ when $r\ge1$.
Lemma~\ref{cryst8-tame-extension} gives a common tame chart with
ramification index $e\le p^{r^2}$, so take $\rho=r^2$ in
Theorem~\ref{cryst8-tame-descent}.

Choose the degree-at-most-$N$ inertial polynomials for each
lattice at the generator and its inverse.
Lemma~\ref{cryst8-tensor-polynomial} gives a monic
polynomial of degree at most $N^2$ for the operator on the Tate
dual of their tensor product.  Concretely one applies the lemma
to the two inverse operators and transposes; the Tate factor has
trivial inertial type on the crystalline period space.

Each of the three extensions by its trivial parameter lattice
therefore has a polynomial of degree at most $N^2+1$ or $N+1$,
by \eqref{cryst8-extension-polynomial}.  In either case
\[
                   \rho\deg Q\le r^2(N+1)^2=\kappa.
\]
Every jump of either original lattice is at most $b+W+\eta$.
A jump of the Tate dual tensor is $-u-u'-1$, where $u,u'$ lie
in opposite windows.  At most one of $u,u'$ can lie below
$-\eta$, so $-u-u'-1\le b+W+2\eta$.
The parameter extensions add only the jump $0$.
Thus all jumps relevant to the three lifting ideals are at most
$n$.  The first two period estimates, Lemma~\ref{cryst8-free-step}
and Theorem~\ref{cryst8-tame-descent} show that $p^\kappa$
kills all three period cokernels.

The third period estimate now applies.  For a tame chart $d\le1$,
and
\[
 3\bigl(\kappa+(48(\eta+W)+4)d\bigr)
       \le3\kappa+144(\eta+W)+12
       \le3\kappa+150(\eta+W+1)=H.
\]
Thus the required cup class vanishes after multiplication by
$p^H$ on the Galois group on which the period construction is
performed.  If the third period estimate is formulated on $G_K$,
descend this conclusion to $G_{\mathbb Q_p}$ by restriction and
corestriction.  For every finite $p$-primary coefficient module,
their composite is multiplication by $[K:\mathbb Q_p]=ef$.
This integer is prime to $p$ by Lemma~\ref{cryst8-tame-extension},
so it acts invertibly on the cohomology group.  The original
cup class multiplied by $p^H$ is therefore zero as well.
Vanishing in continuous cohomology means that the continuous
two-cocycle is the coboundary of a continuous one-cochain.
No additional power of $p$ is used in this descent.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/DeepPoints}{L378-L409}{DeepPoints},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

The normalization of the resulting defect is supplied by
Lemma~\ref{budget8-exponent-defect}.  Theorem~\ref{cryst8-tame-exponent}
explains the polynomial-degree contribution and its precise numerical
constant.  Corollary~\ref{close10-tame-exponent} now supplies its
three period statements, including the construction of the
explicit frame matrices, and gives a smaller sufficient exponent.
The following sections prove the nonzero-pole bridge and the
few-low-jump estimate.  Corollary~\ref{loss11-one-place} supplies
the small-loss one-place allowance.  The quantitative frame,
long-gap and cut arguments culminate in
Corollary~\ref{loss12-one-place}, which covers the other prime
ranges under their stated local hypotheses.

\subsection{Summing the local crystalline defects}
\label{budget8-aggregate-section}

The structural comparison in Corollary~\ref{local8-global-comparison}
reduces the crystalline colengths to defects of the actual Tate-dual
lattices.  We record the exact arithmetic needed to combine the
local estimates.  It proves the factor $4f$ and the character
normalization appearing in \eqref{budget5-local}.

\begin{checkpointtheorem}[Summing the local crystalline defects]
\label{budget8-aggregate}
Let $E$ be a CM field of degree $2f$, let $r_0\ge1$, and let
$0\le q_0\le t_*$ with $t_*>0$.  At every $v\mid\ell$ let
$L_{v,0}$ have rank $r_0$, and let $L_{v,j}$ have rank $1$
for $1\le j\le q_0$.  Let $\mathcal Q_v$ be a local lattice
class containing the restrictions of the representations used in
the relation construction and the indicated summands.  Write
\[
 d_v=[E_v:\mathbb Q_\ell],\qquad
 \delta_{v,j}=\widehat\lambda_{\mathcal O}
 \left(
 \frac{Z_f(L_{v,j}^\dagger)}
 {H_{\mathcal Q_v}(L_{v,j}^\dagger)}
 \right).
\]
Suppose $D_\ell\ge0$ and the local estimates are
\begin{equation}
 \delta_{v,0}\le d_vr_0D_\ell,\qquad
 \delta_{v,j}\le d_vD_\ell/t_*
                \quad(1\le j\le q_0).
 \label{budget8-one-place-input}
\end{equation}
Let $L_T,L_1,\ldots,L_{q_0}$ be the crystalline colengths of
the main and character summands.  Under the hypotheses of
Corollary~\ref{local8-global-comparison},
\begin{equation}
 \frac{L_T+\sum_{j=1}^{q_0}L_j}{v_{\mathcal O}(\ell)}
 \le 2f\left(r_0+\frac{q_0}{t_*}\right)D_\ell
 \le4fr_0D_\ell.
 \label{budget8-aggregate-bound}
\end{equation}
The coefficient ring and congruence depth introduce no additional
factor.
\end{checkpointtheorem}

\begin{proof}
The decomposition of the finite $\mathbb Q_\ell$-algebra
\[
                  E\otimes_{\mathbb Q}\mathbb Q_\ell
                         \simeq\prod_{v\mid\ell}E_v
\]
gives $\sum_{v\mid\ell}d_v=[E:\mathbb Q]=2f$ by taking
dimensions.  The structural comparison for each summand gives
\[
 \frac{L_T+\sum_jL_j}{v_{\mathcal O}(\ell)}
                    \le\sum_{v\mid\ell}\sum_{j=0}^{q_0}\delta_{v,j}.
\]
Apply \eqref{budget8-one-place-input} and then sum the local
degrees to obtain the first inequality in
\eqref{budget8-aggregate-bound}.  Finally
$q_0/t_*\le1\le r_0$, so
$r_0+q_0/t_*\le2r_0$.  This proves the second inequality.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineDefect}{L344-L377}{CrystallineDefect},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

For the source application, $t_*=D.t$, $q_0\le D.t$, and
$D_\ell=\operatorname{defectBound}(D,\ell)$.  Its definition is
\begin{equation}
 D_\ell=10^6\frac{m}{k}
       \left(b\,v_\ell(M)+\lambda_\ell\right),\qquad
 \lambda_\ell=v_\ell\!\left(
       (2b)!\left(\prod_{\substack{b-30h^3<n\le b+30h^3\\n>0}}n\right)^{h^3}
                         \right),
 \label{budget8-defect-number}
\end{equation}
where $m=D.m$, $k=D.k$, $b=D.\mathrm{natB}$,
$M=D.M$ and $h=D.\mathrm{halfGap}$ are the data parameters.
Here the lower bound of the product is interpreted in the integers,
with only positive $n$ included; this agrees with the source's
truncated natural-number interval.

\begin{checkpointlemma}[The sum of the bounds involving integer parts]
\label{budget8-floor-budget}
Let $m,k,t_*,x$ be positive integers with $x\le t_*$,
let $\rho,\lambda\in\mathbb N$, and let $b,v\ge0$.
Put $D=10^6(m/k)(bv+\lambda)$.  Then
\begin{equation}
 10^5\left(
     \rho m\left\lfloor\frac{2\lambda}{kt_*}\right\rfloor
     +\lambda\left\lfloor\frac{\rho m}{kx}\right\rfloor
       \right)\le\frac{\rho D}{x}.
 \label{budget8-floor-allowance}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Since $x\le t_*$, the two floor terms satisfy
\[
 \left\lfloor\frac{2\lambda}{kt_*}\right\rfloor
       \le\frac{2\lambda}{kx},\qquad
 \left\lfloor\frac{\rho m}{kx}\right\rfloor
       \le\frac{\rho m}{kx}.
\]
The left side of \eqref{budget8-floor-allowance} is therefore
at most $3\cdot10^5\rho m\lambda/(kx)$.
As $bv\ge0$ and $3\cdot10^5\le10^6$, this is at most
$10^6\rho m(bv+\lambda)/(kx)=\rho D/x$.
This proves the assertion, including $\rho=0$ or $\lambda=0$.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineDefect}{L344-L377}{CrystallineDefect},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

This is the finite numerical calculation in
\Slink{New/Congruences/LocalLoss/CrystallineDefect}{L344-L377}
{\nolinkurl{crystalline_bound_le_defectBound}}.  With
$\lambda=\lambda_\ell$ and $v=v_\ell(M)$, it converts the
source's floor-valued crystalline estimate to $\rho D_\ell/x$.
Theorem~\ref{loss12-full-defect} proves the preceding estimate of
the actual local defect by those floor terms under its displayed
chart, window, coefficient and sparsity hypotheses.

Theorem~\ref{budget8-aggregate} proves the summation and
normalization.  Corollary~\ref{loss12-one-place} supplies the
crystalline local estimates \eqref{budget8-one-place-input}
when the specified local classes satisfy its hypotheses;
Corollary~\ref{close10-tame-exponent} supplies the tame cup
exponent under its type and window hypotheses.
Theorem~\ref{assembly13-local-budgets} verifies the numerical,
field and window requirements for the constructed data and gives
both applications from the stated rational representation and
local compatibility inputs.
In the source the one-place application is
\Slink{New/Congruences/LocalLoss/CrystallineDefect}{L647-L669}
{\nolinkurl{summand_defect_le_at_place}}.  Its crystalline branch
uses the window and small-jump estimates of
\Slink{New/Congruences/LocalLoss/CrystallineCocycles}{L547-L648}
{\nolinkurl{normLength_dualDefect_le_of_crystallineSizes}};
its potentially crystalline branch at a level prime uses a tame
period-module comparison and a quantitative cup exponent.
The old-inertia polynomials away from $\ell$ do not establish
either local assertion at the coefficient prime.

\subsection{Scalar periods, coefficient retractions, and integral period matrices}
\label{frame9-section}

The \hyperref[cryst8-period-inputs]{tame cup-product estimate} uses the intersection of two scalar period lattices, the lattice for the Tate twist, and coefficient retractions that preserve the de Rham filtration. We prove these facts here. The matrix identities needed to detect denominators follow from crystalline comparison in Theorem~\ref{close10-matrices}.

Let $C=\widehat{\overline{\mathbb Q}_p}$ and let $C^\flat$ denote its tilt.
Let $A=W(\mathcal O_{C^\flat})$ be the ring of $p$-typical Witt vectors, with Frobenius $\varphi$ and Fontaine's surjection $\theta:A\to\mathcal O_C$.
Choose a compatible system $\epsilon=(1,\zeta_p,\zeta_{p^2},\ldots)$ of primitive $p$-power roots of unity, regarded as an element of $\mathcal O_{C^\flat}$. Writing $[\,\cdot\,]$ for the Teichm\"uller lift, put
\[
 \mu=[\epsilon]-1,\qquad
 \tau=[\epsilon^{1/p}]-1,\qquad
 \xi=\sum_{j=0}^{p-1}[\epsilon^{1/p}]^j.
\]
Thus $\varphi\tau=\mu=\xi\tau$ and $\ker\theta=(\xi)$. In Lean, $\epsilon$ and $\epsilon^{1/p}$ are \texttt{epsTilt} and \texttt{epsRoot}, and $\tau,\mu,\xi$ are \texttt{tau}, \texttt{mu}, and \texttt{xi} \Slink{Lib/PadicHodge/PeriodRings/Ainf}{L158-L181}{(cyclotomic periods)}.
These basic period-ring constructions and the definition of
$B_{\mathrm{dR}}^+$ as the $\ker\theta$-adic completion of
$A[1/p]$ are classical; see
\href{https://people.mpim-bonn.mpg.de/scholze/integralpadicHodge.pdf}
{Bhatt--Morrow--Scholze, \S3.3}.
We use the same conventions as
\Slink{Lib/PadicHodge/PeriodRings/Ainf}{L836-L895}
{the scalar intersection lemmas}.

\begin{checkpointlemma}[The intersection of all Frobenius kernels]
\label{frame9-tau-intersection}
In $A$ one has
\begin{equation}
 \bigcap_{j\ge0}\ker(\theta\varphi^j)=\mu A,
 \qquad
 \bigcap_{j\ge1}\ker(\theta\varphi^j)=\tau A.
 \label{frame9-kernel-intersections}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Let $I$ denote the first intersection.  It contains $\mu$, and it
is saturated for multiplication by $p$, since $\mathcal O_C$ is
$p$-torsion-free.  Write a bar for reduction modulo $p$, and let
$v$ be the rank-one valuation on $\mathcal O_{C^\flat}$.
Set $\alpha=v(\bar\xi)>0$.  The identities above give
\[
 v(\bar\mu)=p\,v(\bar\tau),\qquad
 \alpha=(p-1)v(\bar\tau),\qquad
 v(\bar\mu)=\frac{p\alpha}{p-1}.
\]

If $x\in I$, then $x=\xi b$.  For $j\ge1$ the cyclotomic
sum gives $\theta(\varphi^j\xi)=p$.  Consequently
$\varphi b\in I$.  Suppose $\bar x\ne0$ and put
$s=v(\bar x)$.  Repeating $x\mapsto\varphi(x/\xi)$ gives
elements of $I$ with nonzero reductions and valuations
\[
 s_r=p^r\left(s-\frac{p\alpha}{p-1}\right)
                  +\frac{p\alpha}{p-1}\quad(r\ge0).
\]
All these valuations are nonnegative.  Since $p>1$, this forces
$s\ge p\alpha/(p-1)=v(\bar\mu)$.  The valuation ring property
therefore gives $\bar\mu\mid\bar x$.  The conclusion also holds
when $\bar x=0$.

Choose $b_0\in A$ lifting $\bar x/\bar\mu$; if $\bar x=0$
take $b_0=0$.  Then $x-\mu b_0=p x_1$ with $x_1\in I$.
Repeat this construction.  For every $N$,
\[
 x=\mu\sum_{r=0}^{N-1}p^r b_r+p^N x_N,
 \qquad b_r\in A,\quad x_N\in I.
\]
The $p$-adic completeness and separation of $A$ give
$x=\mu\sum_{r\ge0}p^r b_r$.  Hence $I=\mu A$.
For the second intersection, apply the first assertion to
$\varphi x$ and then use the automorphism $\varphi^{-1}$ and
$\varphi^{-1}\mu=\tau$.
\proofcode{}{\rangeref{Lib/PadicHodge/PeriodRings/Ainf}{L862}{Ainf},
\rangeref{Lib/PadicHodge/PeriodRings/Ainf}{L891}{Ainf}}
\end{proof}

For a crystalline $\mathbb Z_p$-lattice $T$, write
$N_A(T)$ for the following module in $W(C^\flat)\otimes T$:
\begin{equation}
 \left\{x\in A[1/\tau]\otimes T:
       \lambda(\varphi^j x)\in B_{\mathrm{dR}}^+
       \text{ for every }j\ge1
       \text{ and every invariant de Rham form }\lambda\right\}.
 \label{frame9-NA-definition}
\end{equation}
Here a form is linear in the period coefficient and is equivariant
on $1\otimes T$.  Its restriction to the displayed localization
is determined by its values on $T$.  This is the actual
\Slink{Lib/PadicHodge/Kisin/Modules}{L232-L246}
{filtered definition of the source module}.

\begin{checkpointlemma}[The exact rank-one Tate lattice]
\label{frame9-tate-integrality}
Let $e_c$ generate $\mathbb Z_p(c)$, where $g e_c=\chi(g)^c e_c$,
for any integer $c$.  Then
\begin{equation}
       N_A(\mathbb Z_p(c))=\tau^{-c}A e_c.
 \label{frame9-tate-equality}
\end{equation}
In particular $\tau N_A(\mathbb Z_p(1))=A e_1$, and
$N_A(\mathbb Z_p)=A$.
\end{checkpointlemma}

\begin{proof}
The invariant forms are the constant-field multiples of
$e_c\mapsto t^c$.  For every $j\ge1$, $\varphi^j\tau$
has de Rham order exactly one: it is
$[\epsilon]^{p^{j-1}}-1$, whose expansion in
$t=\log[\epsilon]$ has nonzero linear coefficient $p^{j-1}$.
Thus $\tau^{-c}A e_c$ satisfies
\eqref{frame9-NA-definition} for every integer $c$.

Conversely write $x=\tau^{-N}a e_c$, with $a\in A$ and
$N\ge0$.  Its membership implies
$\varphi^j a\in\operatorname{Fil}^{N-c}B_{\mathrm{dR}}$
for every $j\ge1$.  If $N-c>0$, then
$\theta(\varphi^j a)=0$ for all such $j$, so
Lemma~\ref{frame9-tau-intersection} gives $a=\tau a_1$.
The same condition for $a_1$ has exponent $N-c-1$.
After $N-c$ iterations $a=\tau^{N-c}b$ with $b\in A$.
If $N-c\le0$, simply put $b=\tau^{c-N}a$.
In both cases $x=\tau^{-c}b e_c$ as required.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/Modules}{L232-L246}{Modules},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\subsubsection*{Extending a coefficient retraction through de Rham orders}

Fix a Kummer chart
\[
 S=\Lambda[[z]]\subset A,\qquad
 E=p+z^e V\in S,\quad V\in S^\times,
 \qquad (E)=(\xi)\text{ in }A,
\]
where $\Lambda=W(\mathbb F_{p^f})$, $\varphi S\subset S$,
and the chart field is $K=\operatorname{Frac}(\Lambda)(\theta z)$.
Use the embedded rings
\[
 A_{\max}=\widehat{A[E/p]}_{\,p},\qquad
 B^+=A_{\max}[1/p],\qquad
 S_B=\widehat{S[E/p]}_{\,p}[1/p]\subset B^+.
\]
The completion notation for $S_B$ means its image in $B^+$.
At an integer $a\ge0$ put
\[
 \iota_a(r)=\iota_0(\varphi^{-a}r),\qquad
 \mathcal K_a=\operatorname{Frac}
       \bigl(K[S_B,\iota_a(S)]\bigr)\subset B_{\mathrm{dR}}.
\]
In particular $\mathcal K_0=\operatorname{Frac}(K[S_B])$.
These are the value fields in
\Slink{Lib/PadicHodge/Kisin/KummerChartDeRham}{L252-L355}
{the Kummer chart construction}.

\begin{checkpointlemma}[Scalar maps preserve every de Rham order]
\label{frame9-scalar-orders}
Let $f:A\to A$ be $S$-linear.  For $a\ge0$, $r_1,\ldots,r_q\in A$
and $v_1,\ldots,v_q\in\mathcal K_a$, one has
\begin{equation}
 \sum_i\iota_a(r_i)v_i\in\operatorname{Fil}^n B_{\mathrm{dR}}
 \quad\Longrightarrow\quad
 \sum_i\iota_a(f(r_i))v_i\in\operatorname{Fil}^n B_{\mathrm{dR}}
 \qquad(n\in\mathbb Z).
 \label{frame9-scalar-order-preservation}
\end{equation}
The same assertion holds with $\{0\}$ in place of
$\operatorname{Fil}^n$.  If $f(1)=1$, it also preserves congruences
of these sums to any fixed element of $\mathcal K_a$ modulo
$\operatorname{Fil}^n$.
\end{checkpointlemma}

\begin{proof}
First take $a=0$.  The map $f$ is $p$-adically bounded, since
$f(p^r A)\subset p^r A$.  Extend it to $A[1/p]$.  Its $S$-linearity
shows that it preserves $A[E/p]$ and on this ring satisfies
\[
 f\left(\sum_i a_i(E/p)^i\right)
                  =\sum_i f(a_i)(E/p)^i.
\]
This is well-defined by the extension to $A[1/p]$, rather than by
a choice of polynomial expression.  It therefore extends to an
$S_B$-linear map $F:B^+\to B^+$ carrying $A_{\max}$ into itself.

Here is the necessary completion check.  Every element of
$A_{\max}$ has a presentation
$\sum_{i\ge0}a_i(E/p)^i$ with $a_i\to0$ $p$-adically.
Indeed, lift it successively by polynomials modulo $p^r$ and
collect their coefficients.  The map $\theta$ on $A[E/p]$
takes integral values and is $p$-adically continuous, so it
extends to $A_{\max}\to\mathcal O_C$.  On the displayed series
its value is $\theta(a_0)$.  If this is zero, write $a_0=E b_0$;
then division of the series by $E$ gives
\[
 b_0+\sum_{i\ge1}(a_i/p)(E/p)^{i-1}\in B^+.
\]
Thus $\ker(\theta:B^+\to C)=E B^+$.
By induction, an element of $A[1/p]$ which lies in $E^r B^+$
already lies in $E^r A[1/p]$: cancel one $E$ using
$\ker(\theta:A[1/p]\to C)=E A[1/p]$, and repeat.
Truncating the series gives surjectivity, so
\begin{equation}
 A[1/p]/E^r A[1/p]\ \simeq\ B^+/E^r B^+
                    \qquad(r\ge1).
 \label{frame9-E-completion}
\end{equation}
The $E$-adic completion of $B^+$ is consequently
$B_{\mathrm{dR}}^+$.  Since $F$ is $E$-linear, it extends to
this completion and, after inverting $E$, to $B_{\mathrm{dR}}$.
This extension preserves $E^nB_{\mathrm{dR}}^+
=\operatorname{Fil}^n B_{\mathrm{dR}}$ for every integer $n$.
Only the $E$-adic topology is needed in this step; no assertion
about a bounded inverse for the de Rham period $t$ is being used.

We next verify linearity over $K$.  Let $P$ be the separable
minimal polynomial of $\theta z$ over
$K_0=\operatorname{Frac}(\Lambda)$.  Its coefficients belong to
$S[1/p]$, $P(z)\in E B_{\mathrm{dR}}^+$ and
$P'(z)$ is a unit of $B_{\mathrm{dR}}^+$.
Newton iteration starting at $z$ gives elements of
$\operatorname{Frac}(S)\cap B_{\mathrm{dR}}^+$ converging
$E$-adically to the embedded constant $\theta z\in K$.
The limit is that constant because it is the unique root of $P$
with residue $\theta z$.  Thus $K$ lies in the $E$-adic closure
of $\operatorname{Frac}(S)$ in $B_{\mathrm{dR}}$.
The extension of $F$ commutes with multiplication by
$\operatorname{Frac}(S)$: it commutes with nonzero elements of
$S$, and those elements are invertible in $B_{\mathrm{dR}}$.
Continuity gives commutation with $K$.  It already commutes with
$S_B$.  Commuting with multiplication by a nonzero element also
implies commuting with its inverse, so $F$ is
$\mathcal K_0$-linear.  Applying $F$ to the sum proves
\eqref{frame9-scalar-order-preservation} at $a=0$.

For general $a$ apply this construction to
$f_a=\varphi^{-a}f\varphi^a:A\to A$.
This map is $S$-linear because $\varphi^a S\subset S$;
it is also linear over $\varphi^{-a}S$.
Its extension therefore commutes with $K$, $S_B$, and
$\iota_a(S)$, and hence is $\mathcal K_a$-linear.
Since $f_a(\varphi^{-a}r)=\varphi^{-a}f(r)$, it gives the
stated formula.  A linear map carries zero to zero.  If $f(1)=1$,
the extension fixes $\mathcal K_a$ pointwise, which proves
the congruence assertion.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/KummerChartDeRham}{L252-L355}{KummerChartDeRham},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointcorollary}[Integral intersection with the value field]
\label{frame9-value-field-intersection}
Suppose $\lambda_0:A\to S$ is $S$-linear and $\lambda_0(1)=1$.
Then, inside $B_{\mathrm{dR}}$,
\begin{equation}
                 A\cap\mathcal K_0=S.
 \label{frame9-scalar-intersection}
\end{equation}
For a trivial finite free lattice $C$, its module defined by
\eqref{frame9-NA-definition} is $A\otimes C$, and its value-field
submodule is $S\otimes C$.
\end{checkpointcorollary}

\begin{proof}
If $x\in A\cap\mathcal K_0$, apply
Lemma~\ref{frame9-scalar-orders} to the zero relation
$x\cdot1-1\cdot x=0$.  It gives $\lambda_0(x)=x$, so $x\in S$.
The converse inclusion is part of the definition of
$\mathcal K_0$.  The final assertion follows coordinatewise
from Lemma~\ref{frame9-tate-integrality} with $c=0$.
The scalar retraction itself is constructed in
Lemma~\ref{tame9-scalar-retraction} below.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/KummerChartDeRham}{L252-L355}{KummerChartDeRham},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[Vector retraction by descent of relations]
\label{frame9-vector-retraction}
Let $M$ be an $S$-module in a period vector space and suppose a
family of linear forms separating its $A$-span takes every
element of $M$ into $\mathcal K_0$.  For an $S$-linear
$\lambda_0:A\to S$ with $\lambda_0(1)=1$, the rule
\begin{equation}
 r\left(\sum_i a_i v_i\right)=\sum_i\lambda_0(a_i)v_i,
                       \qquad a_i\in A, v_i\in M,
 \label{frame9-vector-retract}
\end{equation}
defines an $S$-linear retraction $AM\to M$.
It commutes with $S$-linear maps of such modules induced by
maps on their generators, in particular projections onto the parameters and onto the eigenspaces of the coefficient root of unity. In the notation of \Slink{Lib/PadicHodge/Kisin/Modules}{L295-L306}{the eigenspace decomposition}, $i$ ranges over the units of the finite field used in the Kummer chart ($\texttt{Letter}$). Its Teichm\"uller lift $[i]$ is the eigenvalue, and \texttt{letterProj} is the projection onto that eigenspace. At every de Rham level $a$, the retraction preserves
any order or fixed-value congruence defined by forms whose values
on $M$ lie in $\mathcal K_a$.
The same statements hold after localizing at finitely many
nonzero elements of $S$.
\end{checkpointlemma}

\begin{proof}
If $\sum_i a_i v_i=0$, apply a separating form.  The zero
case of Lemma~\ref{frame9-scalar-orders} gives
$\sum_i\lambda_0(a_i)\lambda(v_i)=0$ for every such form;
separation gives $\sum_i\lambda_0(a_i)v_i=0$.
Thus \eqref{frame9-vector-retract} is independent of the expression.
It is $S$-linear and fixes $M$ because $\lambda_0(1)=1$.
Naturality follows by applying the formula to the images of
the same generators.

At level $a$, the value of a form on $\sum_i a_i v_i$ is
$\sum_i\iota_a(a_i)v_i'$ with $v_i'\in\mathcal K_a$.
Its value on the retracted vector replaces $a_i$ by
$\lambda_0(a_i)$.  Lemma~\ref{frame9-scalar-orders}, including
its congruence assertion, proves exactly the required preservation.
For a localization, clear a common scalar denominator in $S$.
Its image belongs to $\mathcal K_a$; the extended scalar map
commutes with that image and its inverse.  The same calculation
therefore applies without changing the asserted de Rham order.
No freeness of $M$ or exactness of a Kisin functor is used here.
\proofcode{}{\rangeref{New/Congruences/Lifting/ExponentLattices}{L725}{ExponentLattices},
\rangeref{New/Congruences/Lifting/ExponentLattices}{L792}{ExponentLattices}}
\end{proof}

\subsubsection*{Integral period matrices and divisibility}

\paragraph{Matrix identities.}
\label{frame9-preframe}
Use the period rings $B_{\max}$, $B^+$ and $S_B$ and the generator $E$ specified in \hyperref[tame9-frame-interface]{the definition of the Kummer chart} below; here $B_{\max}=B^+[1/\mu]$. Let $T$ be a lattice of rank $d$ whose filtration jumps lie in $[-h,h]$. Choose a crystalline period matrix $P\in\mathrm{GL}_d(B_{\max})$ invariant under the chart subgroup, so $\rho(g)g(P)=P$ for every element $g$ of that subgroup. Theorem~\ref{close10-matrices} constructs matrices
\[
 Q,Q'\in\operatorname{Mat}_d(A),\quad
 Z,Y\in\operatorname{Mat}_d(B^+),\quad Z\in\operatorname{Mat}_d(S_B),
\]
and $U=(E\tau)^hP\in\operatorname{Mat}_d(B^+)$, satisfying
\begin{equation}
 QQ'=\tau^{2h}I_d,\qquad
 UZ=E^{2h}Q,\qquad YZ=E^{2h}I_d.
 \label{frame9-matrix-input}
\end{equation}
No Frobenius matrix or quantitative radius estimate is needed
as an additional hypothesis on the matrices.  The
quantitative annihilators in Theorems~\ref{poles11-unramified-trade}
and \ref{poles11-sparse-killer} are proved from the actual lifting
ideals below; no additional radius estimate is used in those proofs.
We do not assume the module spanning,
common denominator, or divisibility conclusions below as part of
this input.  The specific construction is
\Slink{Lib/PadicHodge/Kisin/PeriodMatrixFrame}{L452-L508}
{the integral period-matrix frame};
\Slink{Lib/PadicHodge/Kisin/FrameTheorem}{L169-L233}
{the construction of the lattice frame from these matrices}.
For a \(G_K\)-stable lattice in a crystalline representation,
the Breuil--Kisin functor produces a finite free module over
\(W(k)[[u]]\) and identifies its positive crystalline realization
with that of the rational representation
\cite[Theorem~4.4 and Proposition~4.34]{bms}.
The bounds used below concern the powers of \(E\) in the entries of
particular matrices. Theorem~\ref{close10-matrices} constructs these
matrices and checks their denominators.

Put $n_j=\tau^{-h}Qe_j$ in the period ambient module and
$M=A\langle n_1,\ldots,n_d\rangle$.
Let $N(T)$ denote the submodule of $N_A(T)$ on which every
invariant form takes values in $\mathcal K_0$.

\begin{checkpointlemma}[Coefficients detected by the frame forms]
\label{frame9-coefficients}
Under \eqref{frame9-matrix-input}, write
$x=\sum_j a_j n_j$ with $a_j\in A$.
For an invariant form $\lambda$, let $b_\lambda$ be the row
of its values on the chosen basis of $T$, multiplied by $P$.
Then
\begin{equation}
 E^h\lambda(x)=b_\lambda Za.
 \label{frame9-coordinate-identity}
\end{equation}
There are crystalline forms $\sigma_1,\ldots,\sigma_d$
for which $b_{\sigma_i}$ are the coordinate rows.  Consequently,
for any $B^+$-submodule $W\subset B_{\mathrm{dR}}$,
\begin{equation}
 \bigl[\lambda(x)\in W\text{ for every crystalline }\lambda\bigr]
       \quad\Longrightarrow\quad E^{2h}a_j\in W\quad(1\le j\le d).
 \label{frame9-coefficient-detection}
\end{equation}
All these statements hold after applying $\varphi^m$ to the
frame, with $E$ replaced by $\varphi^m E$.
\end{checkpointlemma}

\begin{proof}
Cancel $E^h\tau^h$ in
$(E\tau)^hPZ=E^{2h}Q$ inside $B_{\mathrm{dR}}$.
This gives $PZ=E^h\tau^{-h}Q$, hence
\eqref{frame9-coordinate-identity}.  Take the forms
$\sigma_i$ to have rows equal to the rows of $P^{-1}$.
They are equivariant because $\rho(g)g(P)=P$, and their
values come from $B_{\max}$, so they are crystalline.
The coordinate identities and $YZ=E^{2h}I$ give
\[
                  E^{2h}a=Y\bigl(E^h\sigma_i(x)\bigr)_i.
\]
Multiplication by $E^h$ and by the entries of $Y$ preserves $W$.
This proves \eqref{frame9-coefficient-detection}.
Applying $\varphi^m$ gives the last assertion; the rows of
$(\varphi^m P)^{-1}$ are again equivariant crystalline forms.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/FrameTheorem}{L295}{FrameTheorem},
\rangeref{Lib/PadicHodge/Kisin/FrameTheorem}{L371}{FrameTheorem}}
\end{proof}

\begin{checkpointtheorem}[Identification of the filtered modules]
\label{frame9-module-identification}
Assume \eqref{frame9-matrix-input} and a scalar retraction
$\lambda_0:A\to S$ as above.  Then
\begin{equation}
 N_A(T)=\bigoplus_{j=1}^d A n_j,
 \qquad N(T)=\bigoplus_{j=1}^d S n_j.
 \label{frame9-module-identities}
\end{equation}
The value-field part of $\varphi^lN_A(T)$ is
$\bigoplus_j S\varphi^l n_j$ for every $l\ge0$.
\end{checkpointtheorem}

\begin{proof}
For an invariant form $\lambda$, the entries of
$b_{\lambda,m}=\lambda(e)\varphi^mP$ are fixed in
$B_{\mathrm{dR}}$, hence belong to the finite chart field $K$.
For $m\ge1$, $\varphi^mE$ is a unit of
$B_{\mathrm{dR}}^+$: $E$ is associated to $\xi$, while
$\theta(\varphi^m\xi)=p\ne0$.
The Frobenius version of \eqref{frame9-coordinate-identity}
therefore shows that every $n_j$ satisfies
\eqref{frame9-NA-definition}.  Here $\varphi$ preserves $B^+$
and $S_B$.  Indeed $E=p+z^eV$ gives
\[
 \varphi(E)/p=1+z^{e(p-1)}V^{-1}\varphi(V)(E/p-1),
\]
so $\varphi$ preserves $S[E/p]$ and its $p$-adic completion;
the same argument applies to $A[E/p]$.
At $m=0$ and at every
nonnegative Frobenius level the same identity shows that the
values of all invariant forms on $\varphi^m n_j$ belong to
$\mathcal K_0$.

The matrix $Q$ is invertible after inverting $\tau$ by
$QQ'=\tau^{2h}I$.  Thus the $n_j$ are linearly independent.
They span a module containing $\tau^h(A\otimes T)$.
For any $x\in N_A(T)$, some $\tau^N x$ is consequently in $M$.
It remains to show that one can remove a factor $\tau$.
Suppose
$\tau x=\sum_j a_jn_j$ with $x\in N_A(T)$.
For every $m\ge1$ and every invariant form, the value on
$\varphi^m(\tau x)$ has de Rham order at least one.
Apply Lemma~\ref{frame9-coefficients} to the $m$th Frobenius
frame with $W=\operatorname{Fil}^1$.  It gives
\[
       (\varphi^mE)^{2h}\varphi^m(a_j)
                         \in\operatorname{Fil}^1.
\]
The first factor is a de Rham unit, so
$\theta(\varphi^m a_j)=0$ for all $m\ge1$.
Lemma~\ref{frame9-tau-intersection} gives $a_j=\tau a_j'$.
Cancel $\tau$ in the torsion-free ambient module to obtain
$x=\sum_j a_j'n_j$.  Repeating removes $\tau^N$ and proves
the first equality in \eqref{frame9-module-identities}.

Let now $x\in N(T)$, and write $x=\sum_j a_jn_j$.
The special forms $\sigma_i$ show
$Za=(E^h\sigma_i(x))_i\in\mathcal K_0^d$.
Since $Z$ has entries in $S_B$ and nonzero determinant, its
inverse is over $\mathcal K_0$.  Thus every $a_j\in\mathcal K_0$.
It already lies in $A$, so
Corollary~\ref{frame9-value-field-intersection} gives $a_j\in S$.
The reverse inclusion was proved above.  The identical argument
with $\varphi^lP$, $\varphi^lZ$ and $\varphi^l n_j$ proves
the assertion at level $l$.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/FrameTheorem}{L505}{FrameTheorem},
\rangeref{Lib/PadicHodge/Kisin/FrameTheorem}{L517}{FrameTheorem},
\rangeref{Lib/PadicHodge/Kisin/FrameTheorem}{L554}{FrameTheorem}}
\end{proof}

\begin{checkpointlemma}[A common denominator for crystalline forms]
\label{frame9-common-denominator}
Under the matrix-frame identities, for every crystalline form $\lambda$
one has
\begin{equation}
                       E^h\lambda(N(T))\subset S_B.
 \label{frame9-common-E-denominator}
\end{equation}
The exponent $h$ is independent of both the vector and the form.
\end{checkpointlemma}

\begin{proof}
For a crystalline form the row $b_\lambda$ in
\eqref{frame9-coordinate-identity} comes from $B_{\max}$ and
is fixed by the chart subgroup.  The classical equality
$B_{\max}^{G_K}=K_0$ puts its entries in
$K_0\subset S_B$.  The chart condition gives the same inclusion
if the subgroup under consideration contains $G_K$.
For $x\in N(T)$ its coefficient vector belongs to $S^d$ by
Theorem~\ref{frame9-module-identification}.  Since $Z$ has
entries in $S_B$, the identity $E^h\lambda(x)=b_\lambda Za$
proves the claim.  No denominator depending on $\lambda$ is chosen.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/FrameTheorem}{L603}{FrameTheorem}}
\end{proof}

\begin{checkpointlemma}[Divisibility detected by all crystalline forms]
\label{frame9-divisibility}
Use the matrix-frame identities.  Let $d_0\in A$ satisfy the
scalar cancellation property
\begin{equation}
 d_0\mid E^b r\text{ in }B^+,\quad r\in A, b\ge0
                         \quad\Longrightarrow\quad d_0\mid r\text{ in }A.
 \label{frame9-scalar-cancellation-input}
\end{equation}
If $x\in N_A(T)$ and, for one $n\ge0$,
$E^n\lambda(x)\in d_0B^+$ for every crystalline form $\lambda$,
then $x\in d_0N_A(T)$.
\end{checkpointlemma}

\begin{proof}
Write $x=\sum_j a_jn_j$ using
Theorem~\ref{frame9-module-identification}.
Apply Lemma~\ref{frame9-coefficients} to $E^n x$ and
$W=d_0B^+$.  This gives $E^{2h+n}a_j\in d_0B^+$.
Property \eqref{frame9-scalar-cancellation-input} implies
$a_j=d_0b_j$ with $b_j\in A$.  Hence
$x=d_0\sum_jb_jn_j\in d_0N_A(T)$.
Lemma~\ref{tame9-scalar-cancellation} below proves the scalar
property for the actual elements $z$, $\tau$, and $z\tau$.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/FrameTheorem}{L627}{FrameTheorem}}
\end{proof}

The consequences just proved use only the displayed matrix
identities, basic period-ring comparisons, and the constructed
scalar retraction.  Theorem~\ref{close10-matrices} constructs those matrices for every
crystalline lattice under the stated classical period background.
The scalar intersection, Tate integrality, retraction, spanning
deduction and form-divisibility arguments above are therefore
available for the lattices.  The additional quantitative
approximation is proved in Theorem~\ref{radius12-frame-approx}.

\subsection{The integral tame polynomial relation and the common correction}
\label{tame9-section}

This subsection proves the polynomial-divisibility and common-lift
steps used in \hyperref[cryst8-period-inputs]{the second period input}.
The source is
\Slink{New/Congruences/Lifting/TameCharts}{L91-L221}
{the crystalline-form argument} and
\Slink{New/Congruences/Lifting/TameCharts}{L298-L363}
{its application to the lifting ideals}.
We use the \hyperref[frame9-preframe]{period frame described above}, whose existence
is proved in Theorem~\ref{close10-matrices}.  Its consequences
for identification with the form-defined modules, common denominators,
and detection of divisibility are proved in
Theorem~\ref{frame9-module-identification} and
Lemmas~\ref{frame9-common-denominator} and
\ref{frame9-divisibility}.  The argument below does not assume the
tame polynomial relation as a hypothesis on the frame.

\paragraph{The period rings and the integral matrices.}
\label{tame9-frame-interface}
Write $A=A_{\inf}=W(\mathcal O_{\mathbf C_p}^{\flat})$,
$\tau=[\varepsilon^{1/p}]-1$ and
$\xi=([\varepsilon]-1)/\tau$.
The Kummer chart has
\[
 \Lambda=W(\mathbf F_{p^f}),\quad
 S=\Lambda[[z]]\subset A,\quad
 E=z^eV+p\quad(V\in S^\times),\quad E=u\xi\quad(u\in A^\times).
\]
The element $z$ is a nonzero nonunit Teichm\"uller lift.
Let $A_{\max}$ be the $p$-adic completion of $A[E/p]\subset A[1/p]$,
and put $B^+=A_{\max}[1/p]=B_{\max}^+$.  This is the source's
positive period ring, which is distinct from $B_{\mathrm{cris}}^+$; replacing
$E$ by its associated generator $\xi$ gives the same ring.
Let $S_B\subset B^+$ be the $p$-adic closure of $S[E/p]$ with
$p$ inverted, the source's \emph{bicommutant}.

For a lattice $T$ crystalline over the chart subgroup $H$, write
$N(T)$ and $N_A(T)$ for its form-defined Kisin module and its
$A$-module, respectively.
Theorem~\ref{frame9-module-identification} gives a finite $S$-basis
$n_1,\ldots,n_d$ of $N(T)$ which is an $A$-basis of $N_A(T)$.
For a crystalline form $\mu$, one common nonnegative integer $h$
has
\[
                    E^h\mu(N(T))\subset S_B\subset B_{\mathrm{dR}}.
\]
It also gives the divisibility test of Lemma~\ref{frame9-divisibility}.
For $l\ge0$ put
\[
 N_l(T)=\sum_j S\,\varphi^l n_j,
 \qquad M_l(T)=\sum_j A\,\varphi^l n_j
                         =\varphi^l N_A(T).
\]
By Lemma~\ref{ideals9-standard-identification}, the actual
standard-order module of level $l$ is $M_l(T)$;
its letter-$i$ part is $M_{l,i}(T)$.
The corresponding integral module $N_{l,i}(T)$ is obtained by
the same letter projector.  Only these standard levels will be
used for the common correction; no assertion about retraction
of an arbitrary Hodge-order module is needed.

\subsubsection*{Scalar retractions and cancellation of period denominators}

\begin{checkpointlemma}[A scalar coordinate which fixes the chart ring]
\label{tame9-scalar-retraction}
There is an $S$-linear map
\[
                    \lambda_0:A\longrightarrow S,
                 \qquad \lambda_0|_S=\operatorname{id}_S.
\]
\end{checkpointlemma}

\begin{proof}
Put $I=(p,z)A$ and $\mathfrak m=(p,z)S$.
The sequence $(p,z)$ is regular on $A$: multiplication by $p$
is injective on Witt vectors, and $A/pA=\mathcal O_{\mathbf C_p}^{\flat}$
is a domain in which the residue of $z$ is nonzero.
The ring $A$ is complete and separated for $I$.
Indeed, on every finite Witt length, multiplication by the
Teichm\"uller lift $z^m$ multiplies Witt coordinate number $r$
by $\bar z^{mp^r}$.  The $z$-adic topology there is therefore
the componentwise valuation topology, which is complete.
The ideals $(p^m,z^m)$ are cofinal with the powers of $I$.
Taking the inverse limit over the Witt length consequently
gives $A=\varprojlim_m A/I^m$.

Choose a basis $(\overline b_j)_{j\in J}$ of the
$\mathbf F_{p^f}$-vector space $A/I$, including
$\overline b_0=1$, and choose lifts $b_j\in A$, with $b_0=1$.
The associated-graded formula in this two-generator case gives
\[
 \operatorname{gr}_I A\simeq (A/I)[P,Z],\qquad
 \operatorname{gr}_{\mathfrak m}S\simeq\mathbf F_{p^f}[P,Z].
\]
For completeness, this formula needs no Noetherian hypothesis.
Reduction modulo $p$ proves
$(I^{n+1}:p)=I^n$: in an expression for an element of $I^{n+1}$,
the coefficient of the sole term $z^{n+1}$ must be divisible
by $p$, and one then cancels $p$.
Reducing a homogeneous relation first modulo $p$ and then
using this colon identity successively shows that all its
coefficients lie in $I$, which proves the displayed formula.
Consequently the map sending the $j$th basis vector to $b_j$
induces an isomorphism at every finite quotient by a power of
$(p,z)$.  One proves this successively in the degree using the
displayed graded isomorphism.  Completeness then identifies $A$
with the $\mathfrak m$-adic completion of $\bigoplus_{j\in J}S$.
Its elements are coefficient families with finite support
modulo every $\mathfrak m^n$.
The coordinate at $j=0$ is an $S$-linear map to $S$ and fixes
$S$, because $b_0=1$.  This is $\lambda_0$.
This is the scalar coordinate denoted by $\texttt{coord}_0$
in the source.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/Charts}{L430}{Charts},
\rangeref{Lib/PadicHodge/Kisin/Charts}{L470}{Charts}}
\end{proof}

\begin{checkpointlemma}[Cancellation of powers of $E$ from scalar divisibility]
\label{tame9-scalar-cancellation}
Let $d\in A$ have nonzero image in $A/pA$, and suppose
\begin{equation}
                         E=pc+dh,
             \qquad c\in A^\times,\ h\in A.
 \label{tame9-E-mod-d}
\end{equation}
Then, for $a\in A$ and $m\ge0$,
\begin{equation}
                   E^m a\in dB^+\quad\Longrightarrow\quad a\in dA.
 \label{tame9-E-cancellation}
\end{equation}
Moreover $dB^+$ is closed in $B^+$, and division by $d$ on
this image is continuous.  These conclusions apply to $d=z$
and $d=\tau$.  The implication \eqref{tame9-E-cancellation}
and the closed-image assertion also apply to $d=z\tau$.
\end{checkpointlemma}

\begin{proof}
First $A/dA$ has no $p$-torsion.  If $pa=db$, reduction
modulo $p$ forces $b=pb_1$, since $\overline d\ne0$ in the
domain $A/pA$.  Cancelling $p$ gives $a=db_1$.
The same argument by induction shows that $d$ is a nonzero
divisor modulo every $p^n$.  It also shows that $dA$ is
$p$-adically closed: if $a=dc_n$ modulo $p^n$, the $c_n$
are compatible modulo $p^n$, hence converge to $c$ with $a=dc$.
Adjusting representatives of a compatible sequence in
$A/(d,p^n)$ now proves that $A/dA$ is $p$-adically complete.

The map $A[1/p]\to(A/dA)[1/p]$ sends $E/p$ to $\overline c$.
Its restriction to $A[E/p]$ therefore takes values in $A/dA$
and extends by $p$-adic continuity.  After inverting $p$ it gives
\[
                   q_d:B^+\longrightarrow(A/dA)[1/p].
\]
Its kernel is exactly $dB^+$.  To check the nontrivial
inclusion, write an element of $A_{\max}$ as
$x=\sum_{j\ge0}a_j(E/p)^j$, with $a_j\in A$ tending
$p$-adically to zero.  Put $a=\sum_{j\ge0}a_jc^j\in A$.
The identity for a difference of powers gives
\begin{equation}
 x-a=\frac{dh}{p}
       \sum_{j\ge1}a_j
           \sum_{v=0}^{j-1}(E/p)^{j-1-v}c^v.
 \label{tame9-series-division}
\end{equation}
The rightmost series converges in $A_{\max}$, since each
inner polynomial is integral and $a_j\to0$.
If $q_d(x)=0$, then $a\in dA$, because $A/dA$ has no
$p$-torsion.  Equation~\eqref{tame9-series-division} gives
$x\in dB^+$.  Multiplying a general element of $B^+$ by
a power of $p$ reduces to this case.

Now $q_d(E)=p\overline c$ is a unit.  If $E^m a\in dB^+$,
applying $q_d$ gives $q_d(a)=0$, and $p$-torsion-freeness
of $A/dA$ gives $a\in dA$.
The same series computation gives the useful boundedness
statement
\[
                x\in dB^+\cap p^nA_{\max}
                    \quad\Longrightarrow\quad
                x/d\in p^{n-1}A_{\max}.
\]
Thus division is continuous, and a convergent sequence of
multiples of $d$ has a convergent sequence of quotients.
Completeness of $B^+$ shows that its limit is again a multiple
of $d$.

For $d=z$, use $E=p+z(z^{e-1}V)$.
For $d=\tau$, write $t=[\varepsilon^{1/p}]=1+\tau$.
Since $\xi=1+t+\cdots+t^{p-1}$, one has
$\xi=p+\tau h_0$, and $E=u\xi$ gives
\eqref{tame9-E-mod-d} with $c=u$.
Both $z$ and $\tau$ have nonzero reduction modulo $p$.
For $d=z\tau$, first cancel $z$ to write $a=za_1$;
then cancel $z$ in $B^+$ and apply the $\tau$ case to $a_1$.
Continuous division by $z\tau$ is the composite of the two
continuous divisions, and its image is closed by the same
Cauchy-sequence argument.
\proofcode{, comparison}{Lean proves the intersection with \(A_{\inf}\) and cancels \(E\) for the chart divisors. The quotient \(q_d\) above treats these divisors together and also gives continuity of division. See \rangeref{Lib/PadicHodge/PeriodRings/CrystallineRings}{L588-L636}{CrystallineRings},
\rangeref{Lib/PadicHodge/RadiusLemma}{L60-L104}{RadiusLemma}}
\end{proof}

\begin{checkpointlemma}[The scalar Galois differences used by the chart]
\label{tame9-chart-differences}
Put $\delta=z\tau$.
For $g\in H$, the chart satisfies
\begin{equation}
                   (g-1)S\subseteq\delta E A,
                   \qquad(g-1)S_B\subseteq\delta B^+.
 \label{tame9-ordinary-scalar-difference}
\end{equation}
If $s$ is the tame generator, fixes $\Lambda$, and
$s(z)=\zeta z$ with $\zeta\in\Lambda^\times$, then every
power $s^k$ satisfies
\begin{equation}
                        (s^k-1)S_B\subseteq zB^+.
 \label{tame9-tame-scalar-difference}
\end{equation}
\end{checkpointlemma}

\begin{proof}
An element of $H$ fixes the chosen root $\theta(z)$ and
the unramified constants.  On its compatible system of
$p$-power roots it has
\[
                       g(z)=z[\varepsilon]^{a_g}
                       \quad(a_g\in\mathbf Z_p).
\]
The binomial series for $(1+X)^{a_g}-1$ has integral
coefficients and is divisible by $X$.
As $[\varepsilon]-1=\xi\tau=E\tau u^{-1}$, this gives
$g(z)-z\in\delta E A$.
For a series $F\in\Lambda[[X]]$, the formal divided
difference
\[
 \frac{F(gz)-F(z)}{gz-z}
   =\sum_{j\ge1}F_j\sum_{v=0}^{j-1}(gz)^v z^{j-1-v}
\]
converges in the weak, equivalently $(p,z)$-adic,
period topology.  Thus the first inclusion in
\eqref{tame9-ordinary-scalar-difference} follows.
It also gives $g(E/p)-E/p\in\delta A_{\max}$, since
$E\in S$ and $(g(E)-E)/p$ is a multiple of $\delta E/p$.
Therefore $g-1$ sends $S[E/p]$ into $\delta B^+$.
The action is continuous on $B^+$, and
Lemma~\ref{tame9-scalar-cancellation} makes $\delta B^+$
closed.  Taking the closure and then inverting $p$ proves
the second inclusion.

For $s^k$, write $F(z)=F(0)+zG(z)$.
It fixes $F(0)$ and multiplies $z$ by a unit, so
$(s^k-1)S\subset zA$.
It follows that $(s^k-1)(E/p)\in zB^+$.
Every Galois element takes $E$ to an associated element,
since $E$ generates $\ker\theta$; hence it acts
continuously on $B^+$.
The same polynomial, closure and inversion argument,
using closedness of $zB^+$, proves
\eqref{tame9-tame-scalar-difference}.
\proofcode{, comparison}{The source proves the two divisibilities on the chart and its bicommutant. The power-series argument above passes to \(S_B\) by closure. See \src{Lib/PadicHodge/Kisin/KummerChartDeRham}{205}{zTau_mul_E_dvd_smul_sub},
\src{Lib/PadicHodge/RadiusLemma}{150}{tau_mul_z_dvd_smul_sub},
\src{Lib/PadicHodge/Kisin/Bicommutant}{524}{z_dvd_sub}}
\end{proof}

\begin{checkpointlemma}[Clearing a denominator in a Galois difference]
\label{tame9-denominator-difference}
Let $g$ act on the period rings, let $d\in A$, and assume
$(g-1)S_B\subset dB^+$ and $g(E)$ is associated to $E$.
If $E^h b\in S_B$ for $b\in B_{\mathrm{dR}}$, then
\begin{equation}
                         E^{2h}(g(b)-b)\in dB^+.
 \label{tame9-denominator-cleared}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Put $F=E^h$, $a=Fb\in S_B$, and choose $v\in A^\times$
with $F=v\,g(F)$.  Write $g(a)-a=dt$ and $g(F)-F=dr$
with $r,t\in B^+$; the latter is allowed since $F\in S_B$.
In $B_{\mathrm{dR}}$ one has
\[
 F^2(g(b)-b)
       =v\{F(g(a)-a)-(g(F)-F)a\}
       =dv(Ft-ra).
\]
This proves the assertion.  The calculation accounts for
both powers of the original denominator.
\proofcode{}{\src{Lib/PadicHodge/Kisin/FrameTheorem}{1001}{pow_smul_gal_sub_mem_span_of_dvd}}
\end{proof}

\subsubsection*{The inertial polynomial on actual integral periods}

\begin{checkpointlemma}[The polynomial relation among conjugate crystalline forms]
\label{tame9-conjugate-forms}
Suppose $H$ is normal, $T$ is crystalline over $H$, and
$s$ lies in inertia and normalizes $H$.
Let $\beta$ be the linear inertial operator on
$B_{\max}\otimes_{\mathbf Z_p}T$ and let
$q=\sum_kq_kX^k\in\mathbf Z_p[X]$ satisfy $q(\beta)=0$.
For a crystalline form $\mu$ put
\[
                         \mu_k(x)=s^{-k}\mu(s^kx).
\]
Then $\mu_k$ is crystalline and, for $x\in N_A(T)$,
\begin{equation}
                            \sum_kq_k\mu_k(x)=0.
 \label{tame9-form-relation}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Normality of $H$ gives the equivariance of the conjugate
form on $T$; its values still come from $B_{\max}$.
Let $\lambda_k$ be the $B_{\max}$-linear form on
$B_{\max}\otimes T$ extending $\mu_k|_T$.
The $H$-fixed crystalline periods span this $B_{\max}$-module
by crystalline comparison.
On such a period $y$, the vector $s^ky$ is again fixed by
$H$, and $\lambda_0(s^ky)$ lies in the fixed subfield of
$B_{\max}$, the maximal unramified subfield of the field
fixed by $H$.  An inertia element fixes that subfield.
By the definition of the linear inertial operator,
$\beta^ky=s^ky$ on these periods, and consequently
\[
            \lambda_k(y)=\lambda_0(\beta^ky).
\]
It follows that $\sum_kq_k\lambda_k=\lambda_0q(\beta)=0$,
first on the spanning periods and then everywhere.
Thus the corresponding form relation holds on $1\otimes T$.
Every element of $N_A(T)$ is in $A[1/\tau]\otimes T$;
multiply by a power of $\tau$ and use $A$-linearity to
extend the relation to $N_A(T)$.  The target
$B_{\mathrm{dR}}$ has no $\tau$-torsion, so cancellation
proves \eqref{tame9-form-relation}.
\proofcode{}{\rangeref{New/Congruences/Lifting/TameCharts}{L91}{TameCharts},
\rangeref{New/Congruences/Lifting/TameCharts}{L117}{TameCharts}}
\end{proof}

\begin{checkpointtheorem}[The tame polynomial maps the Kisin module into $zN_A$]
\label{tame9-polynomial-divisibility}
In the tame chart, let $q\in\mathbf Z_p[X]$ annihilate
the linear inertial operator $\beta$ of $s$ on the
potentially crystalline representation $T$.
Under the explicit period-frame hypothesis,
\begin{equation}
                            q(s)N(T)\subseteq zN_A(T).
 \label{tame9-integral-polynomial-relation}
\end{equation}
Here $q(s)$ means $\sum_kq_ks^k$ for the semilinear
Galois action on the ambient module.
\end{checkpointtheorem}

\begin{proof}
The module $N_A(T)$ is stable under an element normalizing
$H$.  Indeed, conjugation preserves the equivariant forms;
Galois commutes with Frobenius and preserves
$B_{\mathrm{dR}}^+$, so all positive-Frobenius tests remain
true.  The condition of lying in $A[1/\tau]\otimes T$
is preserved because a Galois conjugate of $\tau$ is
associated to $\tau$.

Fix $x\in N(T)$ and put $w=\sum_kq_ks^kx\in N_A(T)$.
For every crystalline form $\mu$, the preceding lemma gives
\[
             \mu(w)=\sum_kq_k(s^k-1)\mu_k(x).
\]
Lemma~\ref{frame9-common-denominator} supplies the same
$h$ for all the crystalline forms $\mu_k$:
$E^h\mu_k(x)\in S_B$.
Lemmas~\ref{tame9-chart-differences} and
\ref{tame9-denominator-difference} therefore give
\[
                          E^{2h}\mu(w)\in zB^+.
\]
The scalar $z$ satisfies the cancellation condition of
Lemma~\ref{frame9-divisibility}, by
Lemma~\ref{tame9-scalar-cancellation}.
Applying the frame divisibility test to $w$ proves
$w\in zN_A(T)$, as required.
\proofcode{}{\rangeref{New/Congruences/Lifting/TameCharts}{L187}{TameCharts}}
\end{proof}

\begin{checkpointcorollary}[The ordinary period difference is divisible by $z\tau$]
\label{tame9-ordinary-period-difference}
Under the same period-frame hypothesis, for $g\in H$,
\begin{equation}
                           (g-1)N(T)\subseteq z\tau N_A(T).
 \label{tame9-ordinary-period-relation}
\end{equation}
\end{checkpointcorollary}

\begin{proof}
For $x\in N(T)$ and a crystalline form $\mu$, equivariance
on $T$ extends to its fractional $A$-span and gives
$\mu(gx-x)=g\mu(x)-\mu(x)$.
Apply Lemma~\ref{frame9-common-denominator}, the ordinary
case of Lemma~\ref{tame9-chart-differences}, and
Lemma~\ref{tame9-denominator-difference}.  The result is
$E^{2h}\mu(gx-x)\in z\tau B^+$.
Stability gives $gx-x\in N_A(T)$, and
Lemmas~\ref{tame9-scalar-cancellation} and
\ref{frame9-divisibility} conclude the proof.
\proofcode{}{\rangeref{New/Congruences/Lifting/ExponentLattices}{L627}{ExponentLattices}}
\end{proof}

\subsubsection*{One correction in $S$ for all parameter constants}

Let $0\to T\to\widetilde T\xrightarrow{\pi}C\to0$
be the extension belonging to a crystalline cocycle family,
with $C$ carrying trivial action.  Denote by $C_{A,i}$
the letter-$i$ part of $A\otimes_{\mathbf Z_p}C$ and put
\[
 J_{r,l,i}=(r)+
   \{a\in A:aC_{A,i}\subseteq\pi(M_{l,i}(\widetilde T))\}.
\]
This is the exact source lifting ideal, after the standard-order
module has been identified with $M_l$ in
Lemma~\ref{ideals9-standard-identification}.
The elements $c_i=e_i(1\otimes c)$ generate $C_{A,i}$ over $A$;
this is why lifting all such constants is sufficient for its
colon ideal, without choosing a basis of the letter part.
The map $\pi$ sends $N(T_1)$ into $N(T_2)$ for any
equivariant lattice map $T_1\to T_2$: precomposition
preserves the defining equivariant forms and all their
Frobenius and value-field conditions.  It therefore sends
$N_l(T_1)$ into $N_l(T_2)$ as well.

\begin{checkpointtheorem}[A common power-series correction for all constants]
\label{tame9-strong-lift}
Let $r\in\mathbf Z_p$, $l\ge0$, $f\in S$, and
$f\in J_{r,l,i}$.
There is a single $u\in S$ such that every parameter
constant $c_i$, the letter-$i$ projection of $1\otimes c$,
has a lift $x_c\in N_{l,i}(\widetilde T)$ satisfying
\begin{equation}
                         \pi(x_c)=(f-ru)c_i.
 \label{tame9-common-correction}
\end{equation}
The modulus is unchanged and the correction is independent of $c$.
\end{checkpointtheorem}

The restriction $f\in S$ is essential.  For the identity map
on the trivial rank-one lattice one has $J_{r,l}=A$ and
$N_l=S$.  If $f\in A\setminus S$, then no $u\in S$ can
make $f-ru$ an element of $S$, so the unrestricted assertion
for every element of the lifting ideal would be false.

\begin{proof}
The basis $\varphi^ln_j$ identifies
$M_l(T)$ with $A\otimes_SN_l(T)$.
The scalar retraction in Lemma~\ref{tame9-scalar-retraction}
therefore induces
\[
 R_l:M_l(T)\longrightarrow N_l(T),\qquad
 R_l\left(\sum_j a_j\varphi^ln_j\right)
                  =\sum_j\lambda_0(a_j)\varphi^ln_j.
\]
It fixes $N_l(T)$ and satisfies
$R_l(a y)=\lambda_0(a)y$ for $y\in N_l(T)$.
This description is independent of the chosen $S$-basis,
because $\lambda_0$ is $S$-linear.
For an equivariant lattice map, its matrix on the bases
of $N_l$ has entries in $S$, so $R_l$ commutes with the
map.  The same observation applies to the letter
projectors: they are polynomials in the coefficient
action, with coefficients in $\Lambda$ and denominator
$p^f-1$, a unit.  Thus $R_l$ preserves each letter part.

Write $f=rt+a$ with $t\in A$ and
$aC_{A,i}\subseteq\pi(M_{l,i}(\widetilde T))$.
For each $c$, choose $y_c\in M_{l,i}(\widetilde T)$
with $\pi(y_c)=a c_i$.
By Corollary~\ref{frame9-value-field-intersection},
$N(C)=S\otimes C$.  The constant $c_i$ therefore lies in
$N_{l,i}(C)$: Frobenius permutes the letters, fixes $1\otimes c$,
and the $S$-span of $\varphi^l(S\otimes C)$ is $S\otimes C$.
Consequently
\[
 \pi(R_l y_c)=R_l(\pi y_c)
       =\lambda_0(a)c_i=(f-r\lambda_0(t))c_i.
\]
Take $u=\lambda_0(t)$ and $x_c=R_l y_c$.
The same $t$, and hence the same $u$, works for every
constant.  This proves \eqref{tame9-common-correction}.
\proofcode{, comparison}{Lean takes a natural-number modulus. For a nonzero \(r\in\mathbf Z_p\), replacing \(r\) by its associated power of \(p\) only rescales \(u\) by a unit. See \src{New/Congruences/Lifting/CupProductBound}{738}{exists_lift_of_mem_liftIdeal}}
\end{proof}

\begin{checkpointcorollary}[Lowering the degree in the lifting ideals]
\label{tame9-actual-free-step}
Let $Q\in\mathbf Z_p[X]$, $Q(1)=0$, annihilate the
linear inertial operator on $\widetilde T$.
For $j\ge1$ and $t\ge0$, under the period-frame hypothesis,
\begin{equation}
 p^tz^j\in J_{r,0,i}\quad\Longrightarrow\quad
                   Q(\zeta^j)p^tz^{j-1}\in J_{r,0,i},
 \label{tame9-actual-lowering}
\end{equation}
where $s(z)=\zeta z$.
\end{checkpointcorollary}

\begin{proof}
Theorem~\ref{tame9-strong-lift} gives the common correction
$u\in S$ and lifts in $N(\widetilde T)$.
Theorem~\ref{tame9-polynomial-divisibility} gives
$Q(s)x_c\in zN_A(\widetilde T)$.
Write $u=u_0+zv$ with $u_0\in\Lambda$ and $v\in S$.
The element $s$ fixes $c_i$, since it fixes $\Lambda$ and
acts trivially on $C$.
As $Q(1)=0$, applying $Q(s)$ to
$(p^tz^j-ru)c_i$ gives
\[
 z\left(Q(\zeta^j)p^tz^{j-1}
             -r\sum_kQ_k\zeta^k s^k(v)\right)c_i.
\]
The same correction in parentheses works for every $c$.
Project the divided lift to the letter $i$ and cancel
$z$ in the ambient module.  This is legitimate because
$z$ is a unit in $W(\mathbf C_p^\flat)$.
The resulting lifts show membership in $J_{r,0,i}$.
This is the proof of Lemma~\ref{cryst8-free-step} applied
to the generating constants $c_i$; it does not require
the chosen constants to form a free basis of the letter part.
\proofcode{}{\src{New/Congruences/Lifting/TameCharts}{298}{aeval_tameMultiplier_pow_mul_mem_liftIdeal}}
\end{proof}

Theorems~\ref{frame9-module-identification} and~\ref{close10-matrices}
identify the integral modules of the chosen forms and construct their
period matrices. The tame relation on these modules uses the same
\(S\)-valued correction for every parameter and preserves the power of \(p\).

\subsection{Standard period lattices and the Frobenius height recurrence}
\label{ideals9-section}

We now reconstruct the first input in
\ref{cryst8-period-inputs} for the actual period modules.  The seed and
the identification of standard exponents below use the usual de Rham
comparison theorem, but do not use the existence of an integral Kisin
frame.  The coordinate-lowering estimates additionally use the explicit
frame and chart conclusions stated in
\ref{frame9-preframe}, \ref{frame9-common-denominator},
\ref{frame9-divisibility}, \ref{tame9-ordinary-period-difference},
and \ref{tame9-strong-lift}.  These dependencies will remain visible.
The corresponding source is
\Slink{Lib/PadicHodge/Kisin/Modules}{L204-L278}{the period-module definitions},
\Slink{New/Congruences/Lifting/HodgeExpansion}{L326-L455}{standard exponents},
and
\Slink{New/Congruences/Lifting/CupProductBound}{L606-L1127}{the lifting ideals}.

\subsubsection*{The period lattice and the sign of a jump}

Put $A=A_{\rm inf}=W(\mathcal O_C^\flat)$, and write $\varphi$ for
its Frobenius automorphism.  Fix a compatible system of $p$-power roots
of unity $\epsilon$, and set
\[
 q=[\epsilon],\qquad \tau=[\epsilon^{1/p}]-1,\qquad
 \mu_0=q-1=\varphi(\tau).
\]
Let $E$ be the chart generator of $\ker\theta$, put
$E_a=\varphi^a(E)$, and write $B^+_{\rm dR}$ for the usual complete
discrete valuation ring with filtration
$\operatorname{Fil}^m B_{\rm dR}=t^mB^+_{\rm dR}$, $m\in\mathbb Z$.
There is a unit $v\in A^\times$ such that
\begin{equation}
 \varphi(\tau)=vE\tau,
 \qquad
 \varphi^\ell(\tau)\sim\tau\prod_{0\le a<\ell}E_a.
 \label{ideals9-tau-factorization}
\end{equation}
Here $\sim$ means equality up to an $A$-unit.  For $a,b\ge0$,
the image of $\varphi^{-a}(E_b)$ in $B^+_{\rm dR}$ has order $1$
if $a=b$ and order $0$ otherwise; the image of
$\varphi^{-a}(\tau)$ has order $0$.  In particular, for $r\in A$
and $m\ge0$,
\begin{equation}
 \varphi^{-a}(r)\in t^mB^+_{\rm dR}
                  \quad\Longleftrightarrow\quad E_a^m\mid r.
 \label{ideals9-scalar-orders}
\end{equation}
Indeed the case $m=1$ is
$\ker(\theta\varphi^{-a})=E_aA$, and induction proves the general
case.  The assertions about the orders follow from
$E\sim([\epsilon]-1)/([\epsilon^{1/p}]-1)$ by evaluation under
$\theta$.  Thus the $E_a$ are pairwise nonassociated prime elements.
This is also the scalar calculation in
\Slink{Lib/PadicHodge/Kisin/KummerChartDeRham}{L50-L170}
{the distinct Frobenius primes}.

Let $L$ be a finite free $\mathbb Z_p$-lattice whose representation
$V=L[1/p]$ is crystalline over the finite chart field $F$.
An invariant form is an element of
\[
 D^*(V)=\operatorname{Hom}_{\mathbb Q_p[G_F]}(V,B_{\rm dR})
       =D_{{\rm dR},F}(V^\vee).
\]
Extend such forms to the common period ambient space.  All instances of
$\varphi$ below act on the scalar factor and fix $L$.  Define
\begin{equation}
 \begin{aligned}
 N_A(L)&=\left\{x\in A[1/\tau]\otimes_{\mathbb Z_p}L:
   \lambda(\varphi^m x)\in B^+_{\rm dR}
   \text{ for all }m\ge1,\ \lambda\in D^*(V)\right\},\\
 N_{{\rm loc},A}(L)&=N_A(L)[E_0^{-1},E_1^{-1},\ldots].
 \end{aligned}
 \label{ideals9-period-definition}
\end{equation}
These are the modules defined by \texttt{kisinAinf} and
\texttt{kisinLocAinf}, rather than abstract replacements for them.

We use the source convention for Hodge--Tate jumps: the representation
$\mathbb Q_p(c)$ has jump $-c$.  Consequently an invariant form of
type $u$ on a letter sends that letter of $1\otimes L$ into
$t^{-u}B^+_{\rm dR}$.  Letter projectors $e_i$ are the usual finite
idempotents obtained from the coefficient root of unity.  They are
defined over the unramified chart constants, commute with the Galois
action, and satisfy
$\varphi e_i=e_{\sigma i}\varphi$ for the permutation $\sigma$ of
letters.  The argument can be read without coefficients by using a
single letter.

\begin{checkpointlemma}[Filtered forms detect the integral de Rham lattice]
\label{ideals9-filtered-basis}
On each letter there is an $F$-basis $\lambda_j$ of its invariant
forms, with actual jumps $u_j$, such that
\begin{equation}
 y\in e_i(B^+_{\rm dR}\otimes L)
 \quad\Longleftrightarrow\quad
 \lambda_j(y)\in t^{-u_j}B^+_{\rm dR}\quad\text{for every }j
 \label{ideals9-filtered-detection}
\end{equation}
for $y$ in that letter of $B_{\rm dR}\otimes V$.
In addition, if $u_j\le n$ for every jump and $n\ge0$, then every
invariant form sends $B^+_{\rm dR}\otimes L$ into
$t^{-n}B^+_{\rm dR}$.
\end{checkpointlemma}

\begin{proof}
Choose a filtration-adapted basis of $D^*(V)$, with $\lambda_j$ of
filtration degree $-u_j$, and respect the letter idempotents.
The classical filtered de Rham comparison theorem says that
$t^{u_j}\lambda_j$ are a $B^+_{\rm dR}$-basis of the dual of
$B^+_{\rm dR}\otimes L$.  One can see the integrality and the basis
assertion separately: integrality follows from the filtration degree;
reduction modulo $t$ is a basis by the Hodge--Tate comparison and
$\operatorname{gr}D_{\rm dR}(V^\vee)=D_{\rm HT}(V^\vee)$, so the
determinant is a unit of $B^+_{\rm dR}$.  Evaluation against this dual
basis proves \eqref{ideals9-filtered-detection}.  This use of comparison
is classical foundational input; see Brinon--Conrad,
\href{https://math.stanford.edu/~conrad/papers/notes}
{\emph{CMI Summer School Notes on $p$-adic Hodge Theory}},
\S6.1 and Proposition~6.3.2.

Finally every invariant form is an $F$-linear combination of the
$\lambda_j$.  Nonzero elements of $F$ have $t$-order zero, and
$-u_j\ge-n$, proving the last assertion.  No nonnegativity of an
individual $u_j$ was used.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/KummerChartDeRham}{L50-L170}{KummerChartDeRham},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

Let $U_i$ be any finite jump set containing the actual jumps on letter
$i$.  The standard orders at level $\ell$ are
\[
 c_\ell(a,u)=\begin{cases}0,&a<\ell,\\-u,&a\ge\ell.\end{cases}
\]
Write $X_{\ell,i}(L)$ for the elements $x\in e_iN_{{\rm loc},A}(L)$
such that, for every $a\ge0$, every $u\in U_{\sigma^{-a}i}$, and
every invariant form of type $u$ at $\sigma^{-a}i$,
\[
                 \lambda(\varphi^{-a}x)
                       \in t^{c_\ell(a,u)}B^+_{\rm dR}.
\]
Thus $X_{\ell,i}$ is exactly the source module
\texttt{withOrders i (stdOrders l)}.

\begin{checkpointlemma}[Modules of standard exponents]
\label{ideals9-standard-identification}
For every $\ell\ge0$ and every letter $i$,
\begin{equation}
                    X_{\ell,i}(L)=e_i\varphi^\ell N_A(L).
 \label{ideals9-standard-equality}
\end{equation}
This equality holds for arbitrary integral jumps, including negative
jumps.
\end{checkpointlemma}

\begin{proof}
First note two direct consequences of
\eqref{ideals9-period-definition}.
If $x\in N_{{\rm loc},A}(L)$, then
\begin{equation}
 \lambda(\varphi^m x)\in B^+_{\rm dR}
              \quad(m\ge1,\ \lambda\in D^*(V)).
 \label{ideals9-local-positive-values}
\end{equation}
Indeed, clear a finite product of $E_b$ to put $x$ in $N_A(L)$.
After applying $\varphi^m$, all the resulting denominators are
$E_{b+m}$, which are units in $B^+_{\rm dR}$.
Also $\varphi^\ell N_A(L)\subseteq N_{{\rm loc},A}(L)$.
To check this, write $y\in N_A(L)$ with denominator $\tau^h$.
By \eqref{ideals9-tau-factorization}, multiplying $\varphi^\ell y$
by $(\prod_{a<\ell}E_a)^h$ clears all its denominators except
$\tau^h$.  Its positive Frobenius values are integral by the defining
condition on $y$, so that multiple belongs to $N_A(L)$.

Suppose now $x=\varphi^\ell y$ with $y\in N_A(L)$ and $x$ in
letter $i$.  For $a<\ell$, the expression
$\lambda(\varphi^{-a}x)=\lambda(\varphi^{\ell-a}y)$ is integral by
definition.  For $a\ge\ell$, put $b=a-\ell$.  The vector
$\varphi^{-b}y$ belongs to
$A[1/\varphi^{-b}(\tau)]\otimes L$, whose coefficients map into
$B^+_{\rm dR}$ because $\varphi^{-b}(\tau)$ is a unit there.
Every form of type $u$ therefore takes its value in
$t^{-u}B^+_{\rm dR}$.  This proves one inclusion.

Conversely let $x\in X_{\ell,i}(L)$.  Choose one expression for its
coordinates in a $\mathbb Z_p$-basis of $L$ with common denominator
\[
                         \tau^h\prod_{a\in S}E_a^{m_a},
\]
where $S$ is finite and the numerators belong to $A$.  For any
$a\ge\ell$, the standard bounds and
Lemma~\ref{ideals9-filtered-basis} imply
$\varphi^{-a}x\in B^+_{\rm dR}\otimes L$.
All denominator factors except $E_a^{m_a}$ are units at this point.
Equation~\eqref{ideals9-scalar-orders} therefore shows that
$E_a^{m_a}$ divides every numerator.  All such factors with
$a\ge\ell$ can be cancelled together: distinct $E_a$ are prime and
do not divide one another, so cancellation of one does not destroy
divisibility by another.  It follows that
\[
 x\in A[1/\tau,1/E_0,\ldots,1/E_{\ell-1}]\otimes L
        =A[1/\varphi^\ell(\tau)]\otimes L.
\]
Thus $y=\varphi^{-\ell}x\in A[1/\tau]\otimes L$.

It remains to check its positive Frobenius values.  If
$1\le m\le\ell$, set $a=\ell-m<\ell$.  The standard order at $a$
is zero.  Apply this condition to the adapted invariant basis on
letter $\sigma^{-a}i$; every invariant form is an $F$-linear
combination of that basis, so
$\lambda(\varphi^m y)=\lambda(\varphi^{-a}x)$ is integral for all
$\lambda$.  If $m>\ell$, use
\eqref{ideals9-local-positive-values} on
$\varphi^m y=\varphi^{m-\ell}x$.  Hence $y\in N_A(L)$, as required.
The bounds used at $a\ge\ell$ are exactly $-u$, without replacing
them by $0$ when $u<0$.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/KummerChartDeRham}{L50-L170}{KummerChartDeRham},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The two height inclusions]
\label{ideals9-seed-and-height}
Suppose every jump of $L$ is at most the nonnegative integer $n$.
Then
\begin{equation}
 \tau^n(A\otimes L)\subseteq N_A(L),
 \qquad E^nN_A(L)\subseteq\varphi N_A(L).
 \label{ideals9-direct-period-inclusions}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Every invariant form is at least of order $-n$ on $A\otimes L$ by
Lemma~\ref{ideals9-filtered-basis}.  For every $m\ge1$,
\[
 \varphi^m(\tau)=(1+\mu_0)^{p^{m-1}}-1
\]
has $t$-order $1$: division by $\mu_0$ gives a series with nonzero
constant term $p^{m-1}$ in $B^+_{\rm dR}$.  Thus the positive
Frobenius values of $\tau^n(A\otimes L)$ have order at least zero.
This proves the first inclusion directly from the definition.

For the second, take $x\in N_A(L)$ and put
$y=\varphi^{-1}(E^nx)$.  Since
$\varphi^{-1}(\tau)\mid\tau$, the vector $y$ lies in
$A[1/\tau]\otimes L$.  At the first positive Frobenius iterate,
\[
                    \lambda(\varphi y)=E^n\lambda(x)
                                      \in B^+_{\rm dR}:
\]
the denominator $\tau$ is a de Rham unit, so
$\lambda(x)\in t^{-n}B^+_{\rm dR}$, whereas $E$ has order $1$.
For $m\ge2$,
\[
 \lambda(\varphi^m y)
       =\varphi^{m-1}(E)^n\lambda(\varphi^{m-1}x)
                                      \in B^+_{\rm dR}.
\]
Hence $y\in N_A(L)$.  Negative jumps cause no additional factor:
their values have higher, rather than lower, filtration order.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/KummerChartDeRham}{L50-L170}{KummerChartDeRham},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\subsubsection*{Actual lifting ideals and the common correction}

Consider the crystalline extension associated with a cocycle,
\[
                  0\longrightarrow Y\longrightarrow T
                    \xrightarrow{\pi}C_0\longrightarrow0,
\]
where $C_0$ is a trivial finite free parameter lattice.  Its underlying
lattice is split, so we may use the vector $(0,c)\in T$ to lift
$c\in C_0$.  Put
\[
 M_{\ell,i}=e_i\varphi^\ell N_A(T),\qquad
 C_{A,i}=e_i(A\otimes C_0),\qquad c_i=e_i(1\otimes c).
\]
Define the ideals
\begin{equation}
 I_{\ell,i}=\{s\in A:sC_{A,i}\subseteq\pi(M_{\ell,i})\},
 \qquad J_{\ell,i}(r)=I_{\ell,i}+(r),\quad r\in\mathbb Z_p.
 \label{ideals9-lifting-ideals}
\end{equation}
By Lemma~\ref{ideals9-standard-identification}, these are the actual
standard-exponent lifting ideals of the source.  In particular,
\begin{equation}
 s\in J_{\ell,i}(r)\ \Longleftrightarrow\
 \exists u\in A\ \forall c\in C_0\ \exists x_c\in M_{\ell,i}:
                      \pi(x_c)=(s-ru)c_i.
 \label{ideals9-membership}
\end{equation}
The scalar $u$ is common to all $c$.

\begin{checkpointlemma}[Initial exponents and Frobenius transport]
\label{ideals9-seed-transport}
If the jumps of $T$ are at most $n\ge0$, then
$\tau^n\in I_{0,i}$ for every $i$.  For every $m\ge1$ there is an
$a\ge0$ such that $z^a\in J_{0,i}(p^m)$ for every $i$.
Furthermore,
\begin{equation}
 \varphi^\ell(s)\in J_{\ell,\sigma^\ell i}(r)
            \quad\Longleftrightarrow\quad s\in J_{0,i}(r),
 \qquad
 E^nJ_{0,i}(r)\subseteq J_{1,i}(r).
 \label{ideals9-transport-height}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Lift $\tau^n c_i$ by
$e_i\bigl(\tau^n(1\otimes(0,c))\bigr)$ and use
Lemma~\ref{ideals9-seed-and-height}.  This proves the first assertion.
If $n=0$, take $a=0$.  Otherwise $A/p=\mathcal O_C^\flat$ is a
rank-one valuation ring, and both $\overline z$ and
$\overline\tau$ are nonzero elements of positive valuation.
Choose $b$ large enough that $(\overline\tau)^n$ divides
$(\overline z)^b$.  Then $z^b\in(p,\tau^n)$, hence
$z^{bm}\in(p^m,\tau^n)\subseteq J_{0,i}(p^m)$ for every $i$.

The Frobenius assertion follows by applying $\varphi^\ell$ and its
inverse to \eqref{ideals9-membership}: it fixes $r$, commutes with
$\pi$, maps $c_i$ to $c_{\sigma^\ell i}$, and maps $N_A(T)$ onto
$\varphi^\ell N_A(T)$.  Finally multiply each lift and its common
correction in \eqref{ideals9-membership} by $E^n$ and apply the
second inclusion in \eqref{ideals9-direct-period-inclusions}.
\proofcode{}{\src{New/Congruences/Lifting/CupProductBound}{1067}{exists_forall_z_pow_mem_liftIdeal},
\src{New/Congruences/Lifting/CupProductBound}{703}{phi_pow_smul_mem_liftIdeal_iff},
\src{New/Congruences/Lifting/CupProductBound}{653}{mul_E_pow_mem_liftIdeal_one}}
\end{proof}

For the lowering argument, let
$\mathfrak S=\Lambda[[z]]\subset A$ be the chart ring, and let
$N(T)\subset N_A(T)$ be the integral period module of the given frame.  Set
$N_\ell(T)=\mathfrak S\cdot\varphi^\ell N(T)$.
The frame identifies $A\cdot N(T)=N_A(T)$, and thus
$A\cdot N_\ell(T)=\varphi^\ell N_A(T)$.
The strong-lifting conclusion \ref{tame9-strong-lift} says that if
$f\in\mathfrak S\cap J_{\ell,i}(r)$, the common $u$ in
\eqref{ideals9-membership} can be chosen in $\mathfrak S$, and all
the $x_c$ can be chosen in $e_iN_\ell(T)$.
This statement concerns the actual modules just identified.

\begin{checkpointlemma}[The extra factor at level one]
\label{ideals9-level-one-difference}
Let $\delta=z\tau$, and let $g$ belong to the chart subgroup.
The conclusions
\ref{tame9-chart-differences} and
\ref{tame9-ordinary-period-difference} imply
\begin{equation}
 (g-1)N(T)\subseteq\delta N_A(T),\qquad
 (g-1)N_1(T)\subseteq\delta E\,\varphi N_A(T).
 \label{ideals9-two-differences}
\end{equation}
The respective quotients preserve the letter of an input vector.
\end{checkpointlemma}

\begin{proof}
The first inclusion is precisely the ordinary period difference proved
from the frame matrices and scalar cancellation in the cited result.
For the second, write $x=\sum_j s_j\varphi(n_j)$, with
$s_j\in\mathfrak S$ and $n_j\in N(T)$.  Since $g$ commutes with
$\varphi$,
\[
 (g-1)x=\sum_j g(s_j)\varphi\bigl((g-1)n_j\bigr)
                  +\sum_j(g(s_j)-s_j)\varphi(n_j).
\]
The first sum belongs to $\varphi(\delta)\varphi N_A(T)$, and
\[
                  \varphi(\delta)=z^p vE\tau
                              =\delta E\,z^{p-1}v.
\]
The second sum belongs to $\delta E\varphi N_A(T)$ by
$(g-1)\mathfrak S\subseteq\delta E A$.
Applying the letter projector to the quotient gives the assertion for
each letter.  This proves the extra $E$ directly, without changing or
discarding any negative standard order.
\proofcode{}{\src{New/Congruences/Lifting/ExponentLattices}{627}{exists_zTau_smul_eq_smul_sub},
\rangeref{New/Congruences/Lifting/CupProductBound}{L867-L891}{CupProductBound}}
\end{proof}

\begin{checkpointlemma}[A divided difference preserves a lifting ideal]
\label{ideals9-difference-operator}
Fix $\ell=0$ or $1$, and put $d=\delta$ or $d=\delta E$,
respectively.  Let $f\in\mathfrak S\cap J_{\ell,i}(r)$, and let
$g$ belong to the chart subgroup.  If $s,\alpha,\beta\in A$ satisfy
\begin{equation}
                       d(s+\beta f)=\alpha(g(f)-f),
 \label{ideals9-difference-identity}
\end{equation}
then $s\in J_{\ell,i}(r)$.
\end{checkpointlemma}

\begin{proof}
Use the strong lift with a common $u\in\mathfrak S$.  The chart
scalar difference gives $g(u)-u=dv$ for one $v\in A$, and
Lemma~\ref{ideals9-level-one-difference} gives
$g(x_c)-x_c=dy_c$ with $y_c\in M_{\ell,i}$.  Each $c_i$ is fixed
by $g$.  Apply $\pi$, multiply by $\alpha$, and use
\eqref{ideals9-difference-identity} to obtain
\[
             d\pi(\alpha y_c)=d(s+\beta f-r\alpha v)c_i.
\]
Cancel the nonzero scalar $d$ in the torsion-free period ambient
space.  The same $\alpha v$ works for every $c$, proving
$s+\beta f\in J_{\ell,i}(r)$.  Since $\beta f$ already belongs to
the ideal, the conclusion follows.
\proofcode{}{\src{New/Congruences/Lifting/CupProductBound}{844}{mem_liftIdeal_of_eq_zTau_mul_smul_sub},
\src{New/Congruences/Lifting/CupProductBound}{867}{mem_liftIdeal_of_eq_mul_smul_sub}}
\end{proof}

\subsubsection*{The ordinary coordinate step, with its exact cost}

\begin{checkpointlemma}[The Kummer shift on a tame chart]
\label{ideals9-kummer-shift}
For the tame chart built from $\varpi^e=p$ and a compatible tower
$\varpi_r^{p^r}=\varpi$, there is an element $g$ of the chart
subgroup such that $g(z)=qz$ and $g$ fixes $\Lambda$.
\end{checkpointlemma}

\begin{proof}
Over each finite unramified extension of $\mathbb Q_p$, the polynomial
$X^{ep^r}-p$ is Eisenstein.  Hence inertia is transitive on its roots:
it is still irreducible over the maximal unramified algebraic
extension.  In particular the closed subset of inertia consisting of
elements that send $\varpi_r$ to $\epsilon_r\varpi_r$ is nonempty.
These subsets are nested as $r$ increases.  Compactness of inertia
gives an element lying in all of them.  It fixes $\varpi$ and the
unramified constants and therefore belongs to the chart subgroup.
Its action on the compatible tower is multiplication by $\epsilon$,
so its action on $z=[\varpi^\flat]$ is $g(z)=[\epsilon]z$.
If the local group is presented with a surjection onto $G_{\mathbb Q_p}$,
take any preimage of this element.
This is the ordinary construction underlying
\Slink{New/Congruences/Lifting/TameCharts}{L520-L636}{the tame chart}.
\proofcode{}{\rangeref{New/Congruences/Lifting/TameCharts}{L520-L636}{TameCharts}}
\end{proof}

\begin{checkpointlemma}[The scalar cyclotomic identity]
\label{ideals9-cyclotomic-identity}
For every integer $j\ge1$, with $v_j=v_p(j)$, there are
$\alpha\in A^\times$ and $\beta\in A$ such that
\begin{equation}
                    \tau E(p^{v_j}+\beta z)=\alpha(q^j-1).
 \label{ideals9-scalar-lte}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Write $j=p^{v_j}m$ with $p\nmid m$.  The geometric factor
$1+q^{p^{v_j}}+\cdots+q^{(m-1)p^{v_j}}$ is an $A$-unit: its
residue in the residue field of the local ring $A$ is $m\ne0$.
It follows from \eqref{ideals9-tau-factorization} that
\[
             q^j-1\sim q^{p^{v_j}}-1
                         \sim\tau\prod_{a=0}^{v_j}E_a.
\]
The chart identity $E\equiv p\pmod z$, together with
$\varphi(z)=z^p$, gives $E_a\equiv p\pmod z$ for every $a$.
Consequently $\prod_{a=1}^{v_j}E_a=p^{v_j}+\beta z$.
Absorbing the unit from the preceding associatedness proves the
formula, also when $v_j=0$ and the product is empty.
Compare
\Slink{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L134-L194}
{the scalar lifting calculation}.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L134-L194}{PeriodMatrixBasis}}
\end{proof}

\begin{checkpointtheorem}[Ordinary lowering at levels zero and one]
\label{ideals9-ordinary-lowering}
On the tame chart of Lemma~\ref{ideals9-kummer-shift}, under the
stated frame and strong-lifting hypotheses, for all
$c\ge0$, $j\ge1$, $r\in\mathbb Z_p$, and letters $i$,
\begin{align}
 p^cz^j\in J_{0,i}(r)
       &\ \Longrightarrow\
       p^{c+v_p(j)+1}z^{j-1}\in J_{0,i}(r),
       \label{ideals9-level-zero-lowering}\\
 p^cz^j\in J_{1,i}(r)
       &\ \Longrightarrow\
       p^{c+v_p(j)}z^{j-1}\in J_{1,i}(r).
       \label{ideals9-level-one-lowering}
\end{align}
\end{checkpointtheorem}

\begin{proof}
Take $g$ from Lemma~\ref{ideals9-kummer-shift} and put
$f=p^cz^j$.  Then $g(f)-f=p^cz^j(q^j-1)$.
Multiplying \eqref{ideals9-scalar-lte} by $p^cz^j$ gives
\[
  \delta E\bigl(p^{c+v_p(j)}z^{j-1}+\beta f\bigr)
                                             =\alpha(g(f)-f).
\]
Apply Lemma~\ref{ideals9-difference-operator} with $\ell=1$.
For $\ell=0$, write $E=p+zb$ and set
$\beta'=p^{v_p(j)}b+\beta E$.  The same scalar identity becomes
\[
  \tau\bigl(p^{v_p(j)+1}+z\beta'\bigr)=\alpha(q^j-1),
\]
hence
\[
 \delta\bigl(p^{c+v_p(j)+1}z^{j-1}+\beta'f\bigr)
                                             =\alpha(g(f)-f).
\]
The level-zero case of the operator lemma finishes the proof.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L134-L194}{PeriodMatrixBasis},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[Frobenius descent and the factorial cost]
\label{ideals9-factorial-descent}
Let $pa\le b$.  If
\[
 p^cz^b\in J_{1,\sigma i}(r),\qquad
 c+v_p(b!)\le k+v_p((pa)!),
\]
then $p^kz^a\in J_{0,i}(r)$.  In particular,
\begin{equation}
 z^b\in J_{1,\sigma i}(r)
        \quad\Longrightarrow\quad z^{\lfloor b/p\rfloor}
                                      \in J_{0,i}(r).
 \label{ideals9-floor-descent}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Apply \eqref{ideals9-level-one-lowering} successively from exponent
$b$ to exponent $pa$.  The total increase of the $p$-exponent is
\[
        \sum_{j=pa+1}^b v_p(j)=v_p(b!)-v_p((pa)!).
\]
Increase the exponent further to $k$ if necessary, and use
$\varphi(p^kz^a)=p^kz^{pa}$ and
\eqref{ideals9-transport-height}.  When $a=\lfloor b/p\rfloor$,
none of $pa+1,\ldots,b$ is divisible by $p$, so the displayed
cost is zero.  This proves \eqref{ideals9-floor-descent}.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L134-L194}{PeriodMatrixBasis},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The height recurrence for the lifting ideals]
\label{ideals9-height-recurrence}
Work on the same tame chart, with the frame hypotheses of
Theorem~\ref{ideals9-ordinary-lowering}.
Assume every jump of the extension $T$ is at most $n\ge0$, and
$z^e\in(E,p)\mathfrak S$.  For $\kappa\ge0$, put
\[
 \mathcal A_\kappa=\{a\ge0:z^a\in J_{0,i}(p^{\kappa+1})
                                     \text{ for every letter }i\}.
\]
This set is nonempty, and
\begin{equation}
 a\in\mathcal A_\kappa\quad\Longrightarrow\quad
 \left\lfloor\frac{a+e(n+\kappa)}p\right\rfloor
                                  \in\mathcal A_\kappa.
 \label{ideals9-recurrence}
\end{equation}
Its least member $\nu$ satisfies
\begin{equation}
                         (p-1)\nu\le e(n+\kappa).
 \label{ideals9-height-bound}
\end{equation}
In particular $\nu<e$ whenever $n+\kappa<p-1$.
\end{checkpointtheorem}

\begin{proof}
Nonemptiness is Lemma~\ref{ideals9-seed-transport}.
Choose $u,v\in\mathfrak S$ with $z^e=uE+vp$.
For every letter, height raising gives
$z^aE^n\in J_{1,i}(p^{\kappa+1})$.  Expand
\[
 z^{a+e(n+\kappa)}=z^a(uE+vp)^{n+\kappa}.
\]
A term with $E$-exponent at least $n$ is in the ideal by the previous
membership; every other term has $p$-exponent at least $\kappa+1$,
so it too is in the ideal.  Apply
\eqref{ideals9-floor-descent} and use that $\sigma$ permutes the
letters.  This proves the recurrence.

For its least member $\nu$, minimality gives
$\nu\le\lfloor(\nu+e(n+\kappa))/p\rfloor$.
Therefore $p\nu\le\nu+e(n+\kappa)$, proving
\eqref{ideals9-height-bound}.  Its final consequence follows by
comparison with $e(p-1)$.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L134-L194}{PeriodMatrixBasis},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointcorollary}[The small-jump cokernel]
\label{ideals9-small-jumps}
Under the same frame hypotheses, if $en\le p-2$, then
$I_{0,i}=A$ for every letter.  Equivalently, the map from the actual
level-zero standard period module onto the trivial parameter module
is surjective at each letter.
\end{checkpointcorollary}

\begin{proof}
Set $\kappa=0$.  The height bound forces $\nu=0$, so
$1\in I_{0,i}+(p)$.  Write $1=s+pb$ with $s\in I_{0,i}$.
The element $s=1-pb$ is a unit because $A$ is $p$-adically complete.
Thus $I_{0,i}=A$.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L134-L194}{PeriodMatrixBasis},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\paragraph{The ideal at level zero.}
\label{ideals9-frontier}
The initial exponent, height raising and ordinary lowering give the first two
hypotheses of Theorem~\ref{cryst8-tame-descent} for \(J_i=I_{0,i}\),
including negative jumps. The frame is constructed in
Theorem~\ref{close10-matrices} and identified with the module defined
by forms in Theorem~\ref{frame9-module-identification}. To obtain the
third hypothesis one needs a depth estimate and a continuous cochain
for the cup product. These enter Corollary~\ref{close10-tame-exponent}.

\subsection{Localization of the period module and preservation of depth orders}
\label{loc9-section}

The depth argument uses the localized integral module, not only its
standard-exponent parts.  Its required closure properties follow from
the matrix consequences and scalar differences already proved.  We use
$A$, $S$, $E_a=\varphi^aE$, $N_A(T)$, $N(T)$, and the value field
$\mathcal K_0$ as in \ref{frame9-module-identification}.
Let $\mathcal D$ be the multiplicative set generated by all $E_a$,
$a\ge0$, and put
\[
                 M_A=N_A(T)[\mathcal D^{-1}],\qquad
                 M=N(T)[\mathcal D^{-1}].
\]
Every denominator in $\mathcal D$ belongs to $S$ and is nonzero.
The source definitions are
\Slink{Lib/PadicHodge/Kisin/Modules}{L251-L280}
{the value-field and localized modules}.

\begin{checkpointlemma}[Localization of the module over the value field]
\label{loc9-localization-identification}
Inside the common period ambient space,
\begin{equation}
 M=\{x\in M_A:\lambda(x)\in\mathcal K_0
                         \text{ for every invariant form }\lambda\}.
 \label{loc9-localized-value-field}
\end{equation}
Thus $M$ and $M_A$ are exactly the modules denoted by
\texttt{kisinLoc} and \texttt{kisinLocAinf} in the source.
\end{checkpointlemma}

\begin{proof}
If $x=n/D$ with $n\in N(T)$ and $D\in\mathcal D$, then
$\lambda(x)=\lambda(n)/D\in\mathcal K_0$, because
$S\subset\mathcal K_0$ and this is a field.  Conversely, for an $x$
on the right side choose $D\in\mathcal D$ with $Dx\in N_A(T)$.
Every invariant form takes $Dx$ into $\mathcal K_0$, so $Dx\in N(T)$
by the actual form definition of $N(T)$.  Hence $x\in M$.
This argument does not require a new existence or exactness theorem.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/Modules}{L274}{Modules},
\rangeref{Lib/PadicHodge/Kisin/Modules}{L279}{Modules}}
\end{proof}

\begin{checkpointlemma}[Positive Frobenius preserves the localized modules]
\label{loc9-frobenius-stability}
One has
\begin{equation}
                         \varphi M_A\subseteq M_A,
                         \qquad\varphi M\subseteq M.
 \label{loc9-frobenius-inclusions}
\end{equation}
The first assertion follows directly from the filtered definition;
the second follows from the properties of the
\hyperref[frame9-preframe]{period matrices}.
\end{checkpointlemma}

\begin{proof}
If $x\in N_A(T)$ and $\tau^b x\in A\otimes T$, then
$E^b\varphi x\in A[1/\tau]\otimes T$ because
$\varphi\tau$ is a unit times $E\tau$.
For every $j\ge1$ and invariant form $\lambda$,
\[
       \lambda\bigl(\varphi^j(E^b\varphi x)\bigr)
                         =E_j^b\lambda(\varphi^{j+1}x)
                         \in B^+_{\mathrm{dR}}.
\]
Thus $E^b\varphi x\in N_A(T)$ and $\varphi x\in M_A$.
Since $\varphi(E_a)=E_{a+1}$, this proves
$\varphi M_A\subseteq M_A$.

We record explicitly why $\varphi S_B\subseteq S_B$.
Write the chart equation as $E=p+z^eV$, $V\in S^\times$.
Because $\varphi S\subseteq S$ and $\varphi z=z^p$,
\[
 \frac{\varphi E}{p}
   =1+p^{p-1}(E/p-1)^pV^{-p}\varphi(V)\in S[E/p].
\]
The Frobenius map fixes $p$ and is $p$-adically bounded, so this
inclusion extends to the completion and after inverting $p$.

Let $n_1,\ldots,n_d$ be the actual $S$-basis of $N(T)$ obtained in
\ref{frame9-module-identification}.  In the notation of the matrix
frame, for every invariant form $\lambda$,
\begin{equation}
 E_1^h\lambda(\varphi n_j)
       =\bigl(\lambda(e)\varphi P\bigr)
                                        (\varphi Z)_{*,j}.
 \label{loc9-frobenius-frame-values}
\end{equation}
The row $\lambda(e)\varphi P$ is fixed by the chart subgroup:
$\rho(g)g(P)=P$, $g(\lambda(e))=\lambda(e)\rho(g)$, and
$\varphi$ commutes with $g$ and fixes the entries of $\rho(g)$.
Its entries therefore belong to the finite chart field $K$.
The entries of $\varphi Z$ belong to $S_B$, and $E_1\in S$ is
nonzero.  Formula~\eqref{loc9-frobenius-frame-values} proves
$\lambda(\varphi n_j)\in\mathcal K_0$.
The first part of the proof already puts $\varphi n_j$ in $M_A$;
Lemma~\ref{loc9-localization-identification} now puts it in $M$.
Finally use $\varphi S\subseteq S$ and
$\varphi\mathcal D\subseteq\mathcal D$ to conclude
$\varphi M\subseteq M$.
\proofcode{}{\rangeref{New/Congruences/Lifting/ExponentLattices}{L685}{ExponentLattices},
\rangeref{New/Congruences/Lifting/ExponentLattices}{L695}{ExponentLattices}}
\end{proof}

\begin{checkpointlemma}[Values at every inverse-Frobenius level]
\label{loc9-negative-level-values}
For $a\ge0$, let
\[
 \mathcal K_a=\operatorname{Frac}\bigl(K[S_B,\iota_a(S)]\bigr)
                              \subset B_{\mathrm{dR}},
 \qquad \iota_a(s)=\varphi^{-a}s.
\]
For every $x\in M$ and every invariant form $\lambda$,
\begin{equation}
                        \lambda(\varphi^{-a}x)\in\mathcal K_a.
 \label{loc9-value-at-in-field}
\end{equation}
This is the source's
\Slink{New/Congruences/Lifting/ExponentLattices}{L747-L787}
{\nolinkurl{valueAt_mem_valueField}}.  It follows from the present
matrix input and positive-Frobenius stability, without adding a
Frobenius transition matrix to the existence hypothesis.
\end{checkpointlemma}

\begin{proof}
Put $R=S[\mathcal D^{-1}]$ and $F_S=\operatorname{Frac}(S)$.
The actual frame $n_1,\ldots,n_d$ is an $R$-basis of $M$.
By Lemma~\ref{loc9-frobenius-stability}, each
$\varphi^a n_j$ belongs to $M$.  There is consequently a matrix
$C_a\in\operatorname{Mat}_d(R)$ such that, in frame-matrix notation,
\[
                          \varphi^a(n)=nC_a.
\]
The original frame and its Frobenius translate are both bases over
$\operatorname{Frac}(A)$ in the common fraction ambient space:
the frame is a basis there by $QQ'=\tau^{2h}I$, and $\varphi$ is
an automorphism of that scalar field.  Hence $\det C_a\ne0$.
Since $R\subset F_S$, the inverse matrix has entries in $F_S$.
It follows that every $x\in M$ admits an expression
\[
                         x=\sum_{j=1}^d r_j\varphi^a n_j,
                                     \qquad r_j\in F_S.
\]
Apply $\varphi^{-a}$ and then $\lambda$ to this identity.  The
form extends uniquely to this fraction ambient space, since its
target $B_{\mathrm{dR}}$ is a field and every nonzero element of
$A$ has nonzero image there.  Thus
\[
                \lambda(\varphi^{-a}x)
                      =\sum_j\iota_a(r_j)\lambda(n_j).
\]
Here $\iota_a(r_j)\in\operatorname{Frac}(\iota_a S)$, while
$\lambda(n_j)\in\mathcal K_0\subseteq\mathcal K_a$ by the
definition of $N(T)$.  Both factors lie in $\mathcal K_a$, proving
\eqref{loc9-value-at-in-field}.
\proofcode{}{\rangeref{New/Congruences/Lifting/ExponentLattices}{L747-L787}{ExponentLattices}}
\end{proof}

\begin{checkpointlemma}[The localized ordinary divided difference]
\label{loc9-galois-difference}
Put $\delta=z\tau$, and let $g$ belong to the chart subgroup.
Then
\begin{equation}
                             \frac{gx-x}{\delta}\in M_A
                                     \quad(x\in M).
 \label{loc9-localized-difference}
\end{equation}
This follows from the already proved ordinary difference
\ref{tame9-ordinary-period-difference}; it is not a further
period-module hypothesis.
\end{checkpointlemma}

\begin{proof}
Write $x=n/D$ with $n\in N(T)$ and $D\in\mathcal D$.
By \ref{tame9-ordinary-period-difference},
$gn-n=\delta n'$ for some $n'\in N_A(T)$.
Since $D\in S$, the scalar chart difference
\ref{tame9-chart-differences} gives $gD-D=\delta E b$ for some
$b\in A$.  Every $gE_a$ is associated to $E_a$ in $A$:
$g$ preserves $\ker\theta=(E)$ and commutes with $\varphi$.
Thus $gD=uD$ for some $u\in A^\times$, so all denominators below
are allowed in $M_A$.  Direct subtraction gives
\[
            \frac{gx-x}{\delta}
                  =\frac{n'}{gD}-\frac{Ebn}{DgD}\in M_A.
\]
This also verifies the required denominator support after
localization.
\proofcode{}{\rangeref{New/Congruences/Lifting/ExponentLattices}{L651}{ExponentLattices}}
\end{proof}

\begin{checkpointcorollary}[Dividing by $z\tau$ preserves every depth order]
\label{loc9-order-preservation}
For every $a\ge0$, the image
$\iota_a(\delta)=\varphi^{-a}(z\tau)$ is a unit in
$B^+_{\mathrm{dR}}$.  Consequently, for every integer $m$, every
invariant form $\lambda$, and every vector $w$ for which the
expressions are defined,
\begin{equation}
 \lambda(\varphi^{-a}(w/\delta))\in\operatorname{Fil}^m
 \quad\Longleftrightarrow\quad
 \lambda(\varphi^{-a}w)\in\operatorname{Fil}^m.
 \label{loc9-exact-orders}
\end{equation}
In particular, if $x\in M$ has any prescribed integer order
function at a letter, then $(gx-x)/\delta\in M_A$ has those same
lower bounds at that letter.  More generally, every stronger order
bound proved for $gx-x$ survives the division.
\end{checkpointcorollary}

\begin{proof}
The elements $\theta(\varphi^{-a}z)$ and
$\theta(\varphi^{-a}\tau)=\epsilon_{a+1}-1$ are both nonzero;
the first is a nonzero root of the chart uniformizer and the second
uses a primitive $p^{a+1}$-st root of unity.  Their product is
nonzero, so $\iota_a(\delta)$ has de Rham order zero.
Linearity of a form gives
\[
 \lambda(\varphi^{-a}(w/\delta))
                  =\iota_a(\delta)^{-1}\lambda(\varphi^{-a}w),
\]
which proves \eqref{loc9-exact-orders} for all integers $m$.
For the asserted membership, use
Lemma~\ref{loc9-galois-difference}.
Equivariance of forms and commutation of $g$ with $\varphi$ show
that $gx-x$ preserves every lower filtration bound of $x$, because
the Galois action preserves the filtration of $B_{\mathrm{dR}}$.
It preserves the letter as well.  The letter projector commutes
with scalar multiplication by $\delta$, so applying it to the
quotient preserves the identity.  The equivalence just proved then
preserves all asserted depth bounds, including positive bounds
arising from negative jumps.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/KummerChartDeRham}{L194}{KummerChartDeRham},
\rangeref{Lib/PadicHodge/Kisin/KummerChartDeRham}{L297}{KummerChartDeRham},
\rangeref{New/Congruences/Lifting/ExponentLattices}{L892}{ExponentLattices}}
\end{proof}

Together these results supply localization, positive-Frobenius
closure, and value-field membership at every inverse-Frobenius level
used by the depth construction from the existing matrix input.
No additional statement about exactness of Kisin modules,
preservation of an arbitrary filtration by an unspecified map, or
existence of a depth operator has been inserted as an assumption.

\subsection{The Witt cochain behind the local cup-product bound}
\label{deep9-section}

We reconstruct the cohomological part of the three-cokernel argument.
In particular, a path of integral period points will produce an
explicit continuous cochain whose coboundary is the required multiple
of the cup product.  The source is
\Slink{New/Congruences/Lifting/CupProductBound}{L210-L474}
{the pairing lemma and its corrected cochain}.
The later application derives its period-depth estimates from the
explicit integral frame, constructed in Theorem~\ref{close10-matrices}.

\subsubsection*{Frobenius modulo the small Witt subgroup}

Let $C^\flat$ be the complete algebraically closed tilted field of
characteristic $p$, with maximal ideal $\mathfrak m^\flat$ in
its valuation ring.  For $m\ge1$ put
\[
 R_m=W_m(C^\flat),\qquad
 \mathfrak s_m=W_m(\mathfrak m^\flat).
\]
The second notation means the additive subgroup of truncated Witt
vectors all of whose Witt coordinates have strictly positive
valuation.  It is an ideal in $W_m(\mathcal O_{C^\flat})$,
but is not asserted to be an ideal in $R_m$.
Give these finite Witt vectors the topology of their $m$ coordinates.
Then $\mathfrak s_m$ is open and is stable under Frobenius and Galois.
The notation $R_m(1)$ and $\mathfrak s_m(1)$ includes the usual
cyclotomic action on the coefficient factor; Frobenius acts only on
the Witt factor.

\begin{checkpointlemma}[Constants and Frobenius in the small Witt quotient]
\label{deep9-witt}
The map $\varphi-1:R_m\to R_m$ is surjective, and
\begin{equation}
 (R_m/\mathfrak s_m)^{\varphi=1}
       =\mathbb Z/p^m\mathbb Z,
 \qquad
 (\mathbb Z/p^m\mathbb Z)\cap\mathfrak s_m=0.
 \label{deep9-witt-fixed}
\end{equation}
Consequently a vector $v\in R_m(1)$ with
$(\varphi-1)v\in\mathfrak s_m(1)$ is congruent to a unique
element of $\mathbb Z/p^m\mathbb Z(1)$ modulo
$\mathfrak s_m(1)$.  This extraction of the constant is continuous
on its domain.
\end{checkpointlemma}

\begin{proof}
For $m=1$, surjectivity is the existence of a root of
$X^p-X-a$ in $C^\flat$.  Inductively solve first modulo $p$,
lift the solution, and divide the remaining error by $p$.
The identification $pR_m\simeq R_{m-1}$ as additive groups
commutes with Frobenius, so induction corrects the error.
Here multiplication by $p$ identifies the length-$(m-1)$ Witt
vectors with $pR_m$ because $C^\flat$ is perfect.

For the fixed quotient, first suppose $m=1$ and
$v^p-v\in\mathfrak m^\flat$.  If $v$ had negative valuation,
$v^p-v$ would have valuation $p\operatorname{val}(v)<0$.  Thus $v$ is
integral, and its residue satisfies $\bar v^p=\bar v$.
It is therefore an element of $\mathbb F_p$.
For the induction step subtract the Teichm\"uller lift of this
residue, then subtract a vector in $\mathfrak s_m$ with the
remaining zeroth coordinate.  The difference is $p w$.
Its Frobenius difference belongs to $\mathfrak s_m$, and
\[
 p w\in\mathfrak s_m
       \quad\Longleftrightarrow\quad
 w\in\mathfrak s_{m-1}.
\]
This follows directly from the Witt coordinates of multiplication
by $p$ and the preservation of positive valuation by Frobenius.
Induction now supplies a constant modulo $p^{m-1}$ for $w$.
Together with the first residue this gives a constant modulo $p^m$
for the original vector.

A nonzero constant has a first nonzero Witt coordinate in
$\mathbb F_p^\times$, of valuation zero.  It cannot belong to
$\mathfrak s_m$, proving uniqueness.  Finally
$R_m/\mathfrak s_m$ is discrete because $\mathfrak s_m$ is open.
The inverse of its inclusion of the finite constant group is
therefore continuous on that subgroup.  Tensoring with the
rank-one Tate module gives the asserted twisted statements.
\proofcode{, comparison}{The source states Frobenius surjectivity, extraction of a constant and uniqueness for the Tate twist. Here these follow by induction on the Witt length. See \rangeref{Lib/PadicHodge/ArtinSchreierSequence}{L430-L464}{ArtinSchreierSequence}}
\end{proof}

\subsubsection*{A cochain for a sequence of changes in the two variables}

Let $G$ be a local Galois group and $H\subseteq G$ an open
subgroup of index prime to $p$.  Let $L,L'$ be finite free
$\mathcal O$-lattices, with continuous cocycles $a,a'$.
They can belong to families of cocycles; fix their parameter
vectors $c,c'$.  Write $E,E'$ for the corresponding extensions
of the trivial parameter lattices by $L,L'$.  The chosen module
splittings have first projections $\operatorname{pr}$ and
$\operatorname{pr}'$.  If $x$ projects to $p^{e_1}c$, then
\begin{equation}
 \operatorname{pr}(g x)
       =g\operatorname{pr}(x)+p^{e_1}a(g),
 \label{deep9-extension-action}
\end{equation}
and similarly on the second side.

Let $P:L\times L'\to\mathbb Z/p^m\mathbb Z(1)$ be the
equivariant pairing obtained from an admissible pairing in
\eqref{local8-admissible-pairing}.  Extend it bilinearly to the
Witt ambient modules, reducing modulo $p^m$ in the target.
Frobenius commutes with $G$ and fixes all vectors $1\otimes t$.
For a nonnegative integer $\kappa$ abbreviate
\[
 B(v,v')=p^\kappa
       P(\operatorname{pr}v,\operatorname{pr}'v').
\]
Consider a change in one coordinate that fixes its image in the parameter lattice. Changing the first coordinate by $v$ while keeping $x'$ fixed satisfies the pairing condition if
\[
 B(v,gx'-x')\in\mathfrak s_m(1)\quad(g\in H),
\]
and changing the second coordinate by $v'$ while keeping $x$ fixed satisfies it if
\[
 B(gx-x,gv')\in\mathfrak s_m(1)\quad(g\in H).
\]
The factor $p^\kappa$ is included in $B$. These two conditions are \texttt{IsSafeMoveFst} and \texttt{IsSafeMoveSnd} in \Slink{New/Congruences/Lifting/CupProductBound}{L151-L168}{the Lean definition of an admissible path}.

\begin{checkpointtheorem}[The corrected Witt cochain]
\label{deep9-safe-cup}
Let $x,w$ project to $p^{e_1}c$, and let $x',w'$ project
to $p^{e_2}c'$.  Suppose the four successive changes
\[
 (\varphi x,\varphi x')\longrightarrow(w,\varphi x')
 \longrightarrow(w,w')\longrightarrow(x,w')
 \longrightarrow(x,x')
\]
satisfy the pairing conditions.  Suppose also
\begin{equation}
 B(gx-x,g(hx'-x'))\in\mathfrak s_m(1)
                         \quad(g,h\in H).
 \label{deep9-cocycle-safety}
\end{equation}
Then $p^{e_1+e_2+\kappa}(a\cup_P a')$ is the coboundary
of a continuous cochain on $H$.  Its class on $G$ is zero as
well.  Any larger power of $p$ has the same property.
\end{checkpointtheorem}

\begin{proof}
Put $X=\operatorname{pr}x$ and $X'=\operatorname{pr}'x'$.
By Lemma~\ref{deep9-witt}, choose $y\in R_m(1)$ satisfying
\begin{equation}
 (\varphi-1)y
       =B(w,\varphi x'-w')+B(x,w'-x').
 \label{deep9-correction}
\end{equation}
Define, for $g\in H$,
\begin{equation}
 \begin{split}
 f(g)={}&p^\kappa P(\operatorname{pr}(g x),gX')
        -g\bigl(p^\kappa P(X,X')\bigr)\\
       &-B(x,gx'-x')+gy-y.
 \end{split}
 \label{deep9-cochain-formula}
\end{equation}
Every term is continuous in the finite Witt-coordinate topology.

We record the two identities that perform the calculation.
Expanding \eqref{deep9-extension-action}, equivariance of $P$,
and the cocycle equations gives
\begin{equation}
 \begin{split}
 p^{e_1+e_2+\kappa}P(a(g),g a'(h))
   ={}&B(gx-x,g(hx'-x'))\\
     &+g f(h)-f(gh)+f(g).
 \end{split}
 \label{deep9-cup-identity}
\end{equation}
For completeness, write $A_g=p^{e_1}a(g)$,
$A'_g=p^{e_2}a'(g)$, $dX_g=gX-X$ and $dX'_g=gX'-X'$.
The part of $f(g)$ before $gy-y$ is
\[
 p^\kappa\bigl(P(A_g,gX')-P(X,dX'_g)-P(X,A'_g)\bigr).
\]
Its coboundary is
\[
 -p^\kappa P(dX_g+A_g,g dX'_h)
       -p^\kappa P(dX_g,g A'_h).
\]
This is exactly the difference between the left side of
\eqref{deep9-cup-identity} and its first right-hand term;
the correction $gy-y$ has zero coboundary.

Next, commuting $g$ with $\varphi$ and using
\eqref{deep9-correction} gives
\begin{align}
 (\varphi-1)f(g)={}&
 B(gw-w,g(\varphi x'-w'))
       -B(\varphi x-w,g\varphi x'-\varphi x')\notag\\
 &-B(w-x,gw'-w')+B(gx-x,g(w'-x')).
 \label{deep9-frobenius-identity}
\end{align}
One obtains this by substituting
$(\varphi-1)(gy-y)=(g-1)
[B(w,\varphi x'-w')+B(x,w'-x')]$ into
\eqref{deep9-cochain-formula}; the remaining terms group
into the four displayed bilinear terms.
Each is small by one of the four pairing conditions.

Lemma~\ref{deep9-witt} therefore gives a unique
$k(g)\in\mathbb Z/p^m\mathbb Z(1)$ with
$f(g)-k(g)\in\mathfrak s_m(1)$.  The map $k$ is continuous.
Reduce \eqref{deep9-cup-identity} modulo the small subgroup.
Its first right-hand term vanishes by
\eqref{deep9-cocycle-safety}.  Both remaining sides are
constants, and their difference is small, so uniqueness gives
\[
 p^{e_1+e_2+\kappa}P(a(g),g a'(h))
                    =gk(h)-k(gh)+k(g).
\]
This is the required continuous coboundary on $H$.
The class on $G$ is killed by restriction followed by
corestriction, hence by $[G:H]$, and is also killed by $p^m$.
These integers are coprime, so its class on $G$ is zero.
Multiplying the cochain by an additional power of $p$ gives
the last assertion.  The case $m=0$ has zero target and is immediate.
\proofcode{}{\src{New/Congruences/Lifting/CupProductBound}{353}{nsmul_modPairing_eq_coboundary},
\src{New/Congruences/Lifting/CupProductBound}{412}{of_isSafePath}}
\end{proof}

\begin{checkpointlemma}[The pairing conditions on the sum of the eigenspaces]
\label{deep9-letter-sum}
Suppose the coefficient root of unity decomposes the ambient modules into eigenspaces indexed by $i$. At each $i$, suppose that the vectors in the path satisfying the pairing conditions lie in the $i$-th eigenspace. If Frobenius permutes the eigenspaces and the path at $i$
runs from $(\varphi x_{i^-},\varphi x'_{i^-})$ to
$(x_i,x'_i)$, the sums of these paths satisfy
Theorem~\ref{deep9-safe-cup}, provided
\eqref{deep9-cocycle-safety} holds for every index.
\end{checkpointlemma}

\begin{proof}
Different letter parts pair to zero.  In fact, multiplication
by the coefficient root of unity can be moved from one argument
of the original $\mathcal O$-bilinear pairing to the other.
On two different parts its two eigenvalues have distinct
residues, so their difference is a unit.  The pairing is zero.
This remains true after the coefficient functional and reduction.
Galois preserves each part.  Thus each pairing for
the sums is the sum of its diagonal letter expressions, and is
small.  Finally
\[
 \varphi\sum_i x_i=\sum_i\varphi x_{i^-},
 \qquad
 \varphi\sum_i x'_i=\sum_i\varphi x'_{i^-}
\]
by reindexing the finite permutation of letters.  The projectors
sum to one, so the sums lie over the same constants required by
Theorem~\ref{deep9-safe-cup}.  No factor equal to the number
of letters is introduced.
\proofcode{}{\src{New/Congruences/Lifting/SidePoints}{337}{wittPairing_wittFst_eq_zero_of_ne},
\rangeref{New/Congruences/Lifting/SafeMoves}{L490-L547}{SafeMoves}}
\end{proof}

\subsection{Period depth, opposite windows, and the three-cokernel exponent}
\label{deep9-period-section}

We next supply the passage from the period estimates to the safe
paths just used.  This makes explicit the smaller period statements
on which the application depends.  It does not assert that their
analytic construction follows from the Witt-cochain calculation.

At a letter $i$, write $\operatorname{Ord}_i(o)$ for the
source's period vectors with orders $o(a,u)$ at the level
$\varphi^aE$ on a form of jump $u$ at the letter
$i^{-a}=\sigma^{-a}i$.
Thus its value $\nu(\varphi^{-a}x)$ belongs to
$t^{o(a,u)}B_{\mathrm{dR}}^+$.
A point has depth $d$ if $gx-x\in\operatorname{Ord}_i(d)$
for every $g\in H$.  All points used below belong to the actual
localized Kisin module of the relevant cocycle extension.
Write $\delta=z\tau$ as in the source.
At a letter, a constant $c$ means its projected vector
$e_i(1\otimes c)$.

\paragraph{The proved period facts used in the tame application.}
\label{deep9-period-prerequisites}
For the remainder of this subsection work on the tame chart of
Lemma~\ref{ideals9-kummer-shift}, and assume the matrix-frame
input in~\ref{frame9-preframe} for the lattices and cocycle
extensions used below.  Let $M=N[E_a^{-1}:a\ge0]$ and let
$M_A=N_A[E_a^{-1}:a\ge0]$.
These are the actual source modules by
Lemma~\ref{loc9-localization-identification}.
We use the following established consequences.
\begin{enumerate}
\item Lemma~\ref{ideals9-standard-identification} identifies
standard orders $o(a,u)=-u$ with the integral module $N_A$.
For the Tate representation the jump is $-1$, so its
standard order is $1$.  Combining that identification with
Lemma~\ref{frame9-tate-integrality} gives
$\tau\operatorname{Ord}_i(1)\subseteq A_{\inf}\otimes\mathcal O(1)$.
\item Lemmas~\ref{loc9-galois-difference} and
\ref{loc9-order-preservation} show that
$\delta^{-1}(g-1)x\in M_A$ for $x\in M$, without changing
any stated order of $(g-1)x$.
Lemma~\ref{loc9-frobenius-stability} gives
$\varphi M\subseteq M$ and $\varphi M_A\subseteq M_A$.
\item The coordinate retraction of
Lemma~\ref{frame9-vector-retraction} is
\[
 r\left(\sum_\ell a_\ell v_\ell\right)
       =\sum_\ell\lambda_0(a_\ell)v_\ell,
 \qquad a_\ell\in A_{\inf},\quad v_\ell\in M.
\]
It preserves all orders, all congruences to fixed-field
constants, letter parts and zero parameter projection.
This formula is independent of the chosen expansion;
no free basis for $M$ is assumed.
\end{enumerate}
The scalar depth step will now be proved from the defining
chart data.  Thus no separate depth-operator theorem remains
as an input to this subsection.

At level $a$, form values on $M$ belong to the chart's
value field $V_a$ by
Lemma~\ref{loc9-negative-level-values};
the scalar maps preserve orders over this field by
Lemma~\ref{frame9-scalar-orders}.
We use the classical fixed-part statement for
$B_{\mathrm{dR}}$: a value invariant modulo
$t^nB_{\mathrm{dR}}^+$ is congruent modulo that submodule
to a scalar in the fixed local field.
A nonzero fixed scalar has $t$-adic order zero.
Indeed, if its leading order $r$ is below $n$, that
leading term belongs to
$(\operatorname{gr}^r B_{\mathrm{dR}})^H
=(C_p(r))^H$.
The Tate--Sen fixed-part theorem makes this zero for
$r\ne0$ and equal to the fixed local field for $r=0$.
In the latter case subtract that fixed residue; any
remaining leading term below $n$ would have positive
order and is again impossible.
This proves the statement for every integer $n$.

\begin{checkpointlemma}[The level-zero value field has fixed residue]
\label{deep9-value-residue}
Every $v\in V_0\cap B_{\mathrm{dR}}^+$ satisfies
$gv-v\in tB_{\mathrm{dR}}^+$ for every $g\in H$.
\end{checkpointlemma}

\begin{proof}
Choose $N\ge0$ such that $p^N\theta(v)\in\mathcal O_C$,
and choose $a\in A_{\inf}$ with
$\theta(a)=p^N\theta(v)$.  Then
$p^Nv-a\in tB_{\mathrm{dR}}^+$.
Apply the scalar extension of $\lambda_0$ from
Lemma~\ref{frame9-scalar-orders}.  It fixes $V_0$ and
preserves this order, so
\[
             p^Nv-\lambda_0(a)\in tB_{\mathrm{dR}}^+.
\]
The chart subgroup fixes $\theta(S)$.
Consequently $p^N(gv-v)\in tB_{\mathrm{dR}}^+$.
Since $p$ is a unit of $B_{\mathrm{dR}}^+$, the claim follows.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/ExponentLattices}{L80-L232}{ExponentLattices},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The exact scalar cost of a nonzero depth step]
\label{deep9-scalar-step}
Let $d_0=0$ if the chart ramification index $e$ is $1$,
and $d_0=v_p(e)+1$ otherwise.
For every nonzero integer $j$ there are
$\gamma\in H$, $\omega\in A_{\inf}^{\times}$ and
$\upsilon_j,X_j\in A_{\inf}$ such that
\begin{equation}
 \gamma E=\omega E,\qquad
 \delta X_j=\omega^{\,j}-1,\qquad
 \upsilon_jX_j-p^{v_p(j)+d_0}\in E A_{\inf}.
 \label{deep9-scalar-cost}
\end{equation}
The element $\gamma$ can be chosen independently of $j$.
\end{checkpointlemma}

\begin{proof}
Use $\gamma z=[\epsilon]z$ from
Lemma~\ref{ideals9-kummer-shift}.
The generator $E$ of $\ker\theta$ satisfies
$\gamma E=\omega E$ for an $A_{\inf}$-unit $\omega$.
Choose $u\in A_{\inf}^{\times}$ with
$[\epsilon]-1=E\tau u$, and put $\pi=\theta(z)$.
Then
\[
                \gamma z-z=E\delta u.
\]
The scalar chart difference in
Lemma~\ref{tame9-chart-differences}, applied to $E$,
also gives $\delta\mid\omega-1$.

We give the derivative estimate used in the calculation.
Weierstrass preparation of $E=p+z^eV$, $V\in S^\times$,
gives a monic degree-$e$ Eisenstein polynomial
$F\in\Lambda[X]$ and $G\in S^\times$ with
$F(z)=EG$.
Normalize $v_p(p)=1$; then $v_p(\pi)=1/e$.
If $e=1$, $F'=1$.
For $e>1$, write
$F=X^e+\sum_{r<e}a_rX^r$ and $a_e=1$.
The nonzero summands $r a_r\pi^{r-1}$ of $F'(\pi)$
have pairwise distinct fractional parts of their valuations:
\[
 v_p(r a_r\pi^{r-1})
           =v_p(r a_r)+\frac{r-1}{e},
             \qquad 1\le r\le e.
\]
The first term on the right is an integer because
$\Lambda$ is unramified.  Hence the least valuation occurs
once and
\begin{equation}
  v_p(F'(\pi))\le v_p(e)+\frac{e-1}{e}<v_p(e)+1=d_0.
  \label{deep9-derivative-bound}
\end{equation}
In particular $\theta(F'(z))\mid p^{d_0}$ in
$\mathcal O_C$, including the case $e=1$.
This proves the derivative bound directly.

Taylor expansion at $z$, with increment $E\delta u$,
and cancellation of $E$ give
\[
 \omega\,\gamma G
       =G+F'(z)\delta u+E R
\]
for an integral remainder $R$.
Apply $\theta$, using that $\gamma$ fixes $\theta(G)$:
\[
 \theta(\omega-1)\theta(G)
                 =F'(\pi)\theta(\delta)\theta(u).
\]
The right side is nonzero.  Thus
$a=\theta(\omega-1)$ is nonzero, and
\begin{equation}
 v_p(\theta\delta)\le v_p(a)
                       \le v_p(\theta\delta)+d_0.
 \label{deep9-linear-cost}
\end{equation}
Here the first inequality follows from
$\delta\mid\omega-1$, and the second uses
$v_p(\theta G)\ge0$, the fact that $\theta(u)$ is a
unit of $\mathcal O_C$, and the derivative bound.
Moreover
\[
        v_p(\theta\delta)
               =\frac1e+\frac1{p-1}>\frac1{p-1}.
\]

In this range the lifting-the-exponent formula gives
\[
        v_p((1+a)^j-1)=v_p(a)+v_p(j)
                 \qquad(j\in\mathbb Z\setminus\{0\}).
\]
For a positive integer prime to $p$, the first binomial
term has strictly least valuation.  For the $p$th power,
the first term has valuation $1+v_p(a)$, the intermediate
terms have larger valuation, and the last term has
valuation $pv_p(a)>1+v_p(a)$.
Induction proves the formula for positive $j$; a negative
power differs by a unit from the corresponding positive
power.

Because $\omega$ is a unit and $\delta\mid\omega-1$,
the element $X_j=(\omega^j-1)/\delta$ belongs to
$A_{\inf}$ even for negative $j$.
The preceding identity and \eqref{deep9-linear-cost} imply
\[
  0\le v_p(\theta X_j)\le v_p(j)+d_0.
\]
Thus $p^{v_p(j)+d_0}/\theta X_j\in\mathcal O_C$.
Lift this quotient through the surjection $\theta$ to
$\upsilon_j\in A_{\inf}$.  The last equality in
\eqref{deep9-scalar-cost} follows from $\ker\theta=EA_{\inf}$.
The source performs the same Taylor and valuation calculation in
\Slink{New/Congruences/Lifting/ExponentLattices}{L80-L232}
{the nonzero scalar depth step}.
\proofcode{}{\rangeref{New/Congruences/Lifting/ExponentLattices}{L80-L232}{ExponentLattices}}
\end{proof}

\begin{checkpointlemma}[The depth operator from the scalar calculation]
\label{deep9-one-step}
Put $c(j)=v_p(j)+d_0$, with $v_p(0):=0$.
For each integer $j$ there is a single additive map
$A_j:M\to M$, valid for all letters and forms, with the
following properties.
If $x$ lies over a constant and has depth $o$, then
$A_jx-p^{c(j)}x$ lies over zero and has orders $o$.
If a level-zero form value of $x$ is constant modulo $t^j$,
the corresponding value of $A_jx$ is constant modulo
$t^{j+1}$.  Consequently $A_j$ raises depth $j$ to $j+1$
for that form.
\end{checkpointlemma}

\begin{proof}
First take $j\ne0$ and the data in
\eqref{deep9-scalar-cost}.  Define
\[
 D_jx=p^{c(j)}x-\upsilon_j\frac{\gamma x-x}{\delta},
 \qquad A_jx=r(D_jx).
\]
The divided difference belongs to $M_A$ by
Lemma~\ref{loc9-galois-difference}.
Lemmas~\ref{loc9-order-preservation} and
\ref{frame9-vector-retraction} preserve its orders and
zero parameter projection, proving the cost assertion.

For a form value $v=c+y$, with $c$ fixed and
$y\in t^jB_{\mathrm{dR}}^+$, write $y=E^j q$ with
$q\in V_0\cap B_{\mathrm{dR}}^+$.
Lemma~\ref{deep9-value-residue} and
$\gamma E=\omega E$ give
\[
             \gamma y-\omega^{\,j}y
                           \in t^{j+1}B_{\mathrm{dR}}^+.
\]
The image of $\delta=z\tau$ is a unit of
$B_{\mathrm{dR}}^+$ because its image under $\theta$
is nonzero.  Dividing this congruence by $\delta$ yields
\[
 \nu\left(\frac{\gamma x-x}{\delta}\right)-X_jy
                           \in t^{j+1}B_{\mathrm{dR}}^+.
\]
Together with $\upsilon_jX_j\equiv p^{c(j)}\pmod E$,
this proves
\[
                  \nu(D_jx)-p^{c(j)}c
                           \in t^{j+1}B_{\mathrm{dR}}^+.
\]
The vector retraction retains this congruence.

For $j=0$ take simply $A_0x=p^{d_0}x$.
A form value constant modulo $t^0$ is integral.
By Lemma~\ref{deep9-value-residue} it is invariant
modulo $t$, and hence is a fixed-field constant modulo $t$.
Thus $A_0$ has the required raising property; its cost
difference is zero.
This argument is specific to level zero and does not
divide by $j$ or assume the higher-level averaging theorem.
Taking Galois differences of a congruence to a fixed constant
proves the asserted increase in depth.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/ExponentLattices}{L80-L232}{ExponentLattices},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[Depth improves positive orders and transports by Frobenius]
\label{deep9-improved-orders}
If $x$ has orders $o$ and depth $d$, then its orders are at least
\begin{equation}
 o^{\mathrm{new}}(a,u)=
 \begin{cases}
 d(a,u),&o(a,u)>0,\\
 \min\{d(a,u),0\},&o(a,u)\le0.
 \end{cases}
 \label{deep9-improved-formula}
\end{equation}
Together with its original orders it has the maximum of these
two lower bounds.  $\varphi x$ has orders $0$ at level zero and orders
$o(a-1,u)$ at levels $a\ge1$.  Its depth is at least $1$
at level zero and $d(a-1,u)$ at levels $a\ge1$.
\end{checkpointlemma}

\begin{proof}
For each form value $v$, write $v=c+r$, where $c$ is fixed
and $r$ has order at least $d(a,u)$.  If both the original
order and the depth are positive, then $c$ is a fixed scalar
of positive order, hence is zero.  In all other cases a fixed
scalar has order at least zero.  These observations give
\eqref{deep9-improved-formula}, including nonpositive depths.

For Frobenius, the value at level $a\ge1$ becomes the old
value at level $a-1$.  At level zero, clear a product of
the factors $\varphi^bE$ from a vector in $M_A$.
By the filtered definition of the integral period module,
the value of its positive Frobenius iterate is integral.
After one Frobenius the cleared denominator is a product
of $\varphi^{b+1}E$, whose de Rham orders are zero.
It can therefore be cancelled without changing integrality.
This proves nonnegative order at the new level zero directly
from that filtered definition.  For depth write
\[
 g\varphi x-\varphi x
   =\varphi(\delta)\,
       \varphi\bigl(\delta^{-1}(gx-x)\bigr).
\]
The divided difference has the old depth orders by
Corollary~\ref{loc9-order-preservation}.  Its Frobenius has the shifted orders just
described.  The factor $\varphi(\delta)$ has order at least
one at $E$ and nonnegative order at every other level:
$\varphi(\tau)=\mu$ is associated to $E\tau$, and
$\varphi(z)$ is integral.  This supplies the asserted extra
one at level zero.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/ExponentLattices}{L80-L232}{ExponentLattices},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The pairing criterion from the Tate-dual cokernel]
\label{deep9-safety-rule}
Suppose a point of the
Tate-dual side at the letter $i$ lies over $p^\kappa$ and
has standard orders $-u$.  Its Frobenius pullback from the
letter $l$ steps before $i$ supplies the rule
\begin{equation}
 R_l(a,s)=\begin{cases}1,&a<l,\\-s,&a\ge l.
                         \end{cases}
 \label{deep9-rule}
\end{equation}
Specifically, a first-side move with orders $o(a,u)$ is safe
at a second-side point of depth $d'(a,u')$ whenever
$o(a,u)+d'(a,u')\ge R_l(a,u+u')$ at every pair of jumps.
The same statement holds with the sides exchanged.
\end{checkpointlemma}

\begin{proof}
Let $\Phi:L\otimes L'\to\mathcal O(1)$ be the integral
form underlying the finite pairing, and write
$g\Phi-\Phi=p^m b(g)$.
The third extension has underlying lattice
$(L\otimes L')^\dagger\oplus\mathcal O$ and cocycle $b$.
There is an integral equivariant map
\[
 F:(L\otimes L')^\dagger\oplus\mathcal O
                   \longrightarrow(L\otimes L')^\dagger,
 \qquad F(v,c)=p^m v+c\Phi.
\]
Indeed $F(g(v,c))=gF(v,c)$ follows by substituting
$p^mb(g)=g\Phi-\Phi$.
Its evaluation form is
$\Psi((v,c),w)=p^m v(w)+c\Phi(w)$.
Modulo $p^m$, evaluation at a third point over $p^\kappa$
is therefore $p^\kappa$ times the original finite pairing.
More precisely its constant is
$p^\kappa e_{i^{-l}}(1)$ before the Frobenius pullback
and $p^\kappa e_i(1)$ afterwards.
Balanced $\mathcal O$-bilinearity makes $e_i$ act as the
identity on the evaluation of two letter-$i$ vectors.
For general coefficients, compose this evaluation with
the fixed integral $\mathbb Z_p$-linear coefficient
functional and work with the underlying
$\mathbb Z_p$-lattices.  This preserves the same formula
and its equivariance.

Here is the order calculation, with no blanket
tensor-order estimate assumed.
At each level and letter take the adapted invariant form
bases $\lambda_r$ on $L$ and $\lambda'_s$ on $L'$ from
Lemma~\ref{ideals9-filtered-basis}, of jumps $u_r,u'_s$.
Their matrices on integral lattice bases have the form
\[
 \operatorname{diag}(t^{-u_r})A,\qquad
 \operatorname{diag}(t^{-u'_s})A',
 \qquad A,A'\in\mathrm{GL}(B_{\mathrm{dR}}^+).
\]
The invariant forms $\eta_{rs}$ on the Tate dual,
dual to $\lambda_r\otimes\lambda'_s$ through the Tate
form $e_1\mapsto t$, satisfy
\begin{equation}
 t\,\operatorname{ev}(q,v\otimes v')
       =\sum_{r,s}\eta_{rs}(q)\lambda_r(v)\lambda'_s(v').
 \label{deep9-dual-evaluation}
\end{equation}
Their entries on the dual integral lattice are products
of entries of $A^{-1}$ and $(A')^{-1}$ multiplied by
$t^{u_r+u'_s+1}$.
Consequently $\eta_{rs}$ is of type
$-u_r-u'_s-1$.
A move or a Galois difference lies in the kernel lattice
of its cocycle extension.  Strict exactness of filtered
de Rham comparison extends each form on that kernel
to the extension with the same type.  Thus the given
orders and depths apply to the $\lambda_r$ and
$\lambda'_s$ just chosen.

Let $\nu$ be the standard third point at the letter
$l$ steps before $i$, and put $q=\varphi^lF(\nu)$.
Functoriality of $N_A$ gives $F(\nu)\in N_A((L\otimes L')^\dagger)$.
Thus at level $a$ the value of $\eta_{rs}$ on $q$
has order at least zero if $a<l$, and at least
$u_r+u'_s+1$ if $a\ge l$.
For the latter assertion use
Lemma~\ref{ideals9-standard-identification};
for the former use the positive-Frobenius condition
in the definition of $N_A$.
This tests the image under $F$ directly, so the extra
trivial parameter jump of the third extension introduces
no additional case.

Apply \eqref{deep9-dual-evaluation} to a first-side
move and to $\delta^{-1}(gx'-x')$.
By Corollary~\ref{loc9-order-preservation} the second
vector has the stated depth orders.
At every summand the assumed inequality
$o(a,u_r)+d'(a,u'_s)\ge R_l(a,u_r+u'_s)$
therefore gives order at least one on the right side.
Hence the resulting Tate value $\xi$ has standard
order one at every level.

We also verify its membership in the localized Tate
module, as required when using these order tests.
Clear the finitely many $E_a$ denominators of the
three inputs.  The positive-Frobenius values of the
equivariant trilinear evaluation are finite fixed-field
linear combinations of products of invariant-form
values, by the tensor comparison theorem.
Each product is integral, and each fixed-field
coefficient has nonnegative de Rham order.
The defining condition for $N_A$ follows.
The same reasoning for kernels identifies the vectors
over zero with the localized modules of $L,L'$.
Restoring the denominators proves
$\xi\in N_{{\rm loc},A}(\mathbb Z_p(1))$.

By Lemma~\ref{ideals9-standard-identification},
$\xi$ in fact belongs to $N_A(\mathbb Z_p(1))$.
Lemma~\ref{frame9-tate-integrality} makes $\tau\xi$
integral.  Multiplication by
$z\in W(\mathfrak m^\flat)$ makes its reduction small:
the small subgroup is an ideal in the integral Witt ring.
Since $z\tau=\delta$, that reduction is exactly
$p^\kappa$ times the pairing of the move with
$gx'-x'$.  This proves the pairing condition in the first variable.
For the second variable divide $gx-x$ by $\delta$
and apply the same argument to $g$ times the second
move.  Order modules are Galois-stable, so the same
inequalities apply.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/DeepPoints}{L378-L409}{DeepPoints},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[A finite set of level-zero steps raises depth]
\label{deep9-depth-composition}
Let $J\subset\mathbb Z$
be finite.  If $x$ lies over $p^e c$, has orders $o$ and
depth $d$, and $J$ contains every integer between $d(0,u)$
and a proposed depth $d'(0,u)$, with the upper endpoint
excluded, then, provided $d'(a,u)\le d(a,u)$ for $a>0$,
there is a point over
\[
                p^{e+\sum_{j\in J}c(j)}c
\]
with depth $d'$ and at least the original orders $o$.
It also has the improved orders of
Lemma~\ref{deep9-improved-orders}.
\end{checkpointlemma}

\begin{proof}
Apply the operators $A_j$ of Lemma~\ref{deep9-one-step}
in increasing order of $j$.
At a current step $j$, every form whose proposed final
depth exceeds $j$ and whose initial depth is at most $j$
has already reached depth $j$.  The raising property gives
depth $j+1$ for that form.  Forms already deeper retain
their depth: the cost property says that
$A_jx-p^{c(j)}x$ has those same depth orders, and taking
Galois differences preserves their order module.
The same argument keeps every other level unchanged.
This induction is finite and works simultaneously for all
forms and all jumps, without a factor for their number.

The cost property also preserves the original orders.
Indeed a vector of orders $o$ is automatically deep for
$o$, since the order modules are Galois-stable.
The difference from $p^{c(j)}x$ then lies over zero and
has orders $o$.  Projection multiplies the original
constant by $p^{c(j)}$ at each step, giving the displayed
total exponent.  Apply Lemma~\ref{deep9-improved-orders}
after the last step.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/DeepPoints}{L378-L409}{DeepPoints},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The bound from the three cokernels at pole order zero]
\label{deep9-three-cokernel}
On the tame chart, use the period matrices specified above, and take
$\kappa,\eta,W,b_i$ to be nonnegative integers.
Let $d_0$ be the chart bound of
Lemma~\ref{deep9-scalar-step}: it is $0$ if $e=1$ and
$v_p(e)+1$ otherwise, hence at most $1$ on this tame chart.
At every letter,
suppose $p^\kappa$ kills the level-zero period cokernels of
the two cocycle extensions and of the Tate-dual extension
associated with their admissible pairing.
Suppose the two jump sets lie in opposite windows
\[
 [-\eta,\eta]\cup-\varepsilon_i[b_i,b_i+W],\qquad
 [-\eta,\eta]\cup\varepsilon_i[b_i,b_i+W],
 \quad\varepsilon_i\in\{1,-1\},
\]
and no nonzero multiple of $p$ is within distance
$n=6(\eta+W)$ of $0$ or $\pm b_i$.
Put $C=(8n+4)d_0$.  Then every tested cup product is killed
in continuous cohomology by
\begin{equation}
                  p^{3\kappa+2C}.
 \label{deep9-three-cokernel-sharp}
\end{equation}
In particular the exponent
$3\bigl(\kappa+(48(\eta+W)+4)d_0\bigr)$ used in
\eqref{cryst8-three-cokernel-input} is sufficient.
These are the $a=0$ constants of
\Slink{New/Congruences/Lifting/DeepPoints}{L378-L409}
{the source's three-cokernel theorem}.
\end{checkpointtheorem}

\begin{proof}
Apply Corollary~\ref{deep11-numerical-gap} with pole order \(a=0\).
We have \(p^\kappa E^0=p^\kappa\), and the excluded interval
\([-a,0)\) is empty. The two window hypotheses are precisely
\eqref{deep11-opposite-windows}. Thus \(n=6(\eta+W)\),
\(C=(8n+4)d_0\), and \eqref{deep11-gap-allowance} gives
\(3\kappa+2C\le3(\kappa+C)\).
For a tame chart subgroup of prime-to-\(p\) index, restriction and
corestriction give the same annihilator in the ambient group.
\proofcode{, comparison}{The formal three-cokernel theorem
\src{New/Congruences/Lifting/DeepPoints}{378}{isScaledCupCoboundary_of_killsCokernel}
also covers a nonpositive set of jumps. Here the gap case alone suffices,
using \src{New/Congruences/Lifting/DeepPoints}{164}{isScaledCupCoboundary_of_gap}}
\end{proof}

The proof of the general gap estimate in Section~\ref{deep11-section}
uses the depth operators, the pairing criteria and the continuous Witt
cochain constructed above. Its integral frames are obtained independently
in Theorem~\ref{close10-matrices}.

\subsection{The tame local conclusion after the period reconstruction}
\label{close9-section}

The three period estimates listed in
\hyperref[cryst8-period-inputs]{the preceding tame argument}
are first deduced from the explicit matrix identities.
The following statement records that implication.
Theorem~\ref{close10-matrices} then constructs its matrices,
and Corollary~\ref{close10-tame-exponent} removes the extra
existence hypothesis while retaining the global coefficient.

\begin{checkpointcorollary}[The tame exponent from the explicit frame matrices]
\label{close9-tame-exponent}
Retain the representation, type, opposite-window and size hypotheses
of Theorem~\ref{cryst8-tame-exponent}.
Assume the matrix input \eqref{frame9-matrix-input} exists for
the crystalline lattices and cocycle extensions occurring on the
common tame chart, including the extension associated with each
admissible pairing.
Then all three period estimates needed in that theorem hold for
the actual form-defined modules, with the correction multiplier
restricted to $S$ as in Theorem~\ref{tame9-strong-lift}.
In particular its asserted cup exponent
\[
                   3r^2(N+1)^2+150(\eta+W+1)
\]
is valid under this matrix-existence hypothesis.
More precisely, a sufficient exponent is
\begin{equation}
                   3r^2(N+1)^2+96(\eta+W)+8.
 \label{close9-smaller-tame-exponent}
\end{equation}
\end{checkpointcorollary}

\begin{proof}
The standard-exponent module is identified in
Lemma~\ref{ideals9-standard-identification}.
The initial exponent, height raising, ordinary lowering and Frobenius recurrence
are proved in Lemmas~\ref{ideals9-seed-and-height} and
\ref{ideals9-seed-transport} and
Theorems~\ref{ideals9-ordinary-lowering} and
\ref{ideals9-height-recurrence}.
The common correction and tame polynomial lowering are
Theorem~\ref{tame9-strong-lift} and
Corollary~\ref{tame9-actual-free-step}.
All multipliers used in the descent are $p^t z^j\in S$,
so the necessary restriction on the correction does not weaken
any step of Theorem~\ref{cryst8-tame-descent}.
That theorem and the same three polynomial-degree estimates as
before therefore kill the three cokernels with
$\kappa=r^2(N+1)^2$.

The localized period and divided-difference properties are
Lemmas~\ref{loc9-frobenius-stability} and
\ref{loc9-galois-difference}, with all integer orders preserved
by Corollary~\ref{loc9-order-preservation}.
The retractions are supplied by
Lemmas~\ref{frame9-scalar-orders} and
\ref{frame9-vector-retraction}.
The depth and safe-path construction of
Theorem~\ref{deep9-three-cokernel} now applies.
The size hypothesis implies the required gap around $0$ and
$\pm b$.  On the common tame chart its different allowance
$d_0$ is at most $1$, so the cup exponent it supplies satisfies
\[
 3\kappa+2(48(\eta+W)+4)d_0
            \le 3\kappa+96(\eta+W)+8.
\]
The corrected Witt cochain in Theorem~\ref{deep9-safe-cup}
establishes continuity of the primitive, and the common chart
has degree prime to $p$ by Lemma~\ref{cryst8-tame-extension}.
Restriction and corestriction therefore descend the conclusion
without a new $p$-power.  Finally
$96(\eta+W)+8\le150(\eta+W+1)$, which retains the previous
global numerical allowance.
\proofcode{, comparison}{The three cokernels and the final enlargement of the exponent occur in \rangeref{New/Congruences/Lifting/CupOrthogonalityBounds}{L532-L598}{CupOrthogonalityBounds}. Here the estimate preceding that enlargement is recorded in \eqref{close9-smaller-tame-exponent}}
\end{proof}

\paragraph{The six period matrices.}
\label{close9-frontier}
It remains to construct the six matrices in \eqref{frame9-matrix-input}.
Section~\ref{full:frames} constructs an integral basis, proves its
determinant is nonzero modulo \(p\), and gives the required factorizations.

\clearpage
\section{Integral Frobenius frames and the local defect}\label{full:frames}
We construct compatible period matrices for a lattice and its Tate dual by Frobenius contraction. Bounds on Taylor coefficients at successive filtration jumps then control the denominators in the local cup pairing.

\label{period10-section}

The identities in \eqref{frame9-matrix-input} require bounds over the same coefficient ring for the lattice and its Tate dual. We obtain them by de Rham comparison and descent to the Kummer extension.

Keep $A,S,E,\tau,\xi,\mu,B^+,S_B$ as above.  Write
$A_{\max}=\widehat{A[\xi/p]}_p$; this is the same ring as
$\widehat{A[E/p]}_p$ because $E/\xi\in A^\times$.
Set $X=\xi/p\in A_{\max}$.
We use $B_{\max}=B^+[1/\mu]$, with the convention for $B^+$ given in \hyperref[tame9-frame-interface]{the definition of the Kummer chart}.

\begin{checkpointlemma}[A direct approximation modulo $\mu$]
\label{period10-approx}
The maps
\[
 A[1/p]\longrightarrow B^+/\mu B^+,\qquad
 A[1/p]\longrightarrow B^+/\tau B^+
\]
are surjective.
\end{checkpointlemma}

\begin{proof}
Since $\xi=\sum_{j=0}^{p-1}(1+\tau)^j$, there is $g\in A$
with $\xi-p=\tau g$.  Consequently
\[
 X-1=\tau g/p,\qquad X^2-X=\mu g/p^2.
\]
Every $b\in A_{\max}$ can be written
$b=\sum_{i\ge0}a_iX^i$, where $a_i\in A$ and $a_i\to0$
$p$-adically.  The polynomial identities
\[
 X^i-1=(X-1)\sum_{j=0}^{i-1}X^j,\qquad
 X^i-X=(X^2-X)\sum_{j=0}^{i-2}X^j\quad(i\ge2)
\]
may be summed: the coefficients of the finite sums are integral,
so the terms multiplied by $a_i$ tend to zero in $A_{\max}$.
Thus, for $c_\tau,c_\mu\in A_{\max}$,
\[
 b=\sum_{i\ge0}a_i+(X-1)c_\tau,\qquad
 b=a_0+X\sum_{i\ge1}a_i+(X^2-X)c_\mu.
\]
The displayed constant expressions belong to $A[1/p]$.
After inverting $p$ these identities give both surjections.
\proofcode{}{\rangeref{Lib/PadicHodge/PeriodRings/CrystallineRings}{L686}{CrystallineRings}}
\end{proof}

\begin{checkpointlemma}[Frobenius kernel intersections in $B^+$]
\label{period10-kernels}
One has
\begin{equation}
 \bigcap_{j\ge0}\ker(\theta\varphi^j:B^+\to C)=\mu B^+,
 \qquad
 \bigcap_{j\ge1}\ker(\theta\varphi^j:B^+\to C)=\tau B^+.
 \label{period10-Bplus-intersections}
\end{equation}
For $b\in B^+$ and $n\ge0$,
\[
             (\varphi\tau)^n\mid\varphi b
                  \quad\Longrightarrow\quad \tau^n\mid b
                  \qquad\hbox{in }B^+.
\]
\end{checkpointlemma}

\begin{proof}
For the first equality choose $a\in A[1/p]$ with
$b-a\in\mu B^+$ by Lemma~\ref{period10-approx}.
All maps $\theta\varphi^j$, $j\ge0$, kill $\mu$.
If they kill $b$, they therefore kill $a$.
Clear a power of $p$ and apply
Lemma~\ref{frame9-tau-intersection}; it follows that
$a\in\mu A[1/p]$, hence $b\in\mu B^+$.
The reverse inclusion follows from $\theta\varphi^j\mu=0$.
The second equality is identical, using the approximation
modulo $\tau$, the positive values $j\ge1$, and the second
intersection in that lemma.

If $\varphi\tau\mid\varphi b$, applying $\theta\varphi^j$
for $j\ge0$ shows $\theta\varphi^{j+1}b=0$, since
$\varphi\tau=\mu$.  Hence $\tau\mid b$.
If $(\varphi\tau)^n\mid\varphi b$ and $n>0$, write
$b=\tau b_1$ and cancel $\varphi\tau$ in the domain $B^+$.
Induction proves the last assertion.
\proofcode{}{\rangeref{Lib/PadicHodge/PeriodRings/CrystallineRings}{L726}{CrystallineRings},
\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L110}{PeriodMatrixBasis}}
\end{proof}

\begin{checkpointlemma}[Uniformly bounded poles remove the localization]
\label{period10-bounded-poles}
If $b\in B_{\max}$ and $a\ge0$ satisfy
\[
       \varphi^j b\in\operatorname{Fil}^{-a}B_{\mathrm{dR}}
                        \qquad(j\ge0),
\]
then $\mu^a b\in B^+$.
In particular $(E\tau)^a b\in B^+$.
\end{checkpointlemma}

\begin{proof}
Choose $N\ge0$ with $c=\mu^{a+N}b\in B^+$.
Every $\varphi^j\mu=[\epsilon]^{p^j}-1$ has de Rham order
one, as follows by expanding it in $t=\log[\epsilon]$.
If $N>0$, it follows that
$\varphi^j c\in\operatorname{Fil}^N B_{\mathrm{dR}}$
for every $j\ge0$.  Thus all $\theta\varphi^j c$ vanish,
and Lemma~\ref{period10-kernels} gives $c=\mu c_1$
with $c_1\in B^+$.  Cancel $\mu$ and decrease $N$ by one.
After finitely many repetitions $\mu^a b\in B^+$.
Finally $E\tau$ is associated to $\mu$ in $A$.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Crystalline/FixedRatios}{L47-L85}{FixedRatios},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

This gives an ordinary proof of
\Slink{Lib/PadicHodge/Crystalline/FixedRatios}{L47-L85}
{\nolinkurl{pow_smul_mem_range_BPlus}}.
Only the scalar kernel calculation is used here.

\begin{checkpointlemma}[Frobenius of the chart Eisenstein element]
\label{period10-frob-unit}
The element $\varphi E$ is a unit of $S_B$.
\end{checkpointlemma}

\begin{proof}
Write $E=p+z^eV$, with $V\in S^\times$, and put $X_E=E/p$.
Since $\varphi z=z^p$,
\[
 \frac{\varphi E}{p}
 =1+p^{p-1}(X_E-1)^p\frac{\varphi V}{V^p}.
\]
The second term belongs to $p\widehat{S[E/p]}_p$.
The geometric series for its negative therefore gives the
inverse of $\varphi E/p$ in that complete ring.
Since $p$ is inverted in $S_B$, the assertion follows,
also for $p=2$.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/Bicommutant}{L455}{Bicommutant}}
\end{proof}

\subsubsection*{From crystalline periods to the matrix axioms}

Let $T$ be a crystalline lattice of rank $d$ on the chart
subgroup and suppose its jumps lie in $[-a,b]$, where
$a,b\ge0$.  Choose
$P\in\mathrm{GL}_d(B_{\max})$ with invariant columns, and put
$k=a+b$.  The existence of $P$ is the defining crystalline
comparison, not the integral construction to be proved.

We use two precise classical period facts.  For the finite
chart field $K=K_0(\theta z)$, with $K_0=\operatorname{Frac}\Lambda$,
\[
 B_{\max}^{G_K}=K_0,\qquad B_{\mathrm{dR}}^{G_K}=K.
\]
The positive-period convention is compatible with the crystalline
one by
\href{https://webusers.imj-prg.fr/~pierre.colmez/iwasawa-deRham.pdf}
{Colmez, \S III.2}; in particular
$\varphi(B_{\max})\subset B_{\mathrm{cris}}\subset B_{\max}$.
Indeed an element of $B_{\max}$ fixed by $G_K$ has Frobenius
in $B_{\mathrm{cris}}^{G_K}=K_0$, and bijectivity of Frobenius on $K_0$, together with its
injectivity on $B_{\max}$, puts the element itself in $K_0$.  The standard fixed-field
calculation for $B_{\mathrm{cris}}$ is
\href{https://math.stanford.edu/~conrad/papers/notes}
{Brinon--Conrad, \S9.1}.
The second fact is filtered de Rham comparison:
a basis of $D_{\mathrm{dR}}(T[1/p])$ adapted to its filtration
has a period matrix
\begin{equation}
                  P C=W\operatorname{diag}(t^{u_1},\ldots,t^{u_d}),
 \qquad
 C\in\mathrm{GL}_d(K),\quad
 W\in\mathrm{GL}_d(B_{\mathrm{dR}}^+),\quad
 -a\le u_i\le b.
 \label{period10-hodge-basis}
\end{equation}
This is the filtration compatibility in
\href{https://math.stanford.edu/~conrad/papers/notes}
{Brinon--Conrad, Propositions 6.3.2 and 6.3.7}.
It is the same filtered comparison used in
Lemma~\ref{ideals9-filtered-basis}.
All positive Frobenius twists of $P$ have invariant columns
and admit the same statement with the same bounds.

\begin{checkpointtheorem}[Integrality and Frobenius conditions on the period matrix]
\label{period10-matrix}
There are matrices $U,W_0,F,F'$ over $B^+$ and a unit
$v\in A^\times$, with the entries of $F$ in $S_B$, such that
\begin{align}
 U&=(E\tau)^aP,&
 UW_0&=(E\tau)^k I_d, \label{period10-inverse}\\
 F'F&=I_d,&
 \varphi U&=vUF. \label{period10-frobenius}
\end{align}
For each $g$ fixing $\Lambda$ pointwise and $\theta z$, there is
$R_g\in\mathrm{GL}_d(A)$ such that
\begin{equation}
                       R_g\,g(U)=U.
 \label{period10-galois}
\end{equation}
For every $S$-linear $f:A\to A$, let $\widehat f:B^+\to B^+$
be the extension of Lemma~\ref{frame9-scalar-orders}, applied
entrywise to vectors.  Then
\begin{equation}
 Uy\in E^k(B^+)^d
              \quad\Longrightarrow\quad
 U\widehat f(y)\in E^k(B^+)^d
                 \qquad(y\in(B^+)^d).
 \label{period10-stability}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
By \eqref{period10-hodge-basis}, every entry of every
$\varphi^jP$ has de Rham order at least $-a$.
Inverting the equality shows that every entry of
$(\varphi^jP)^{-1}$ has order at least $-b$.
Lemma~\ref{period10-bounded-poles} therefore puts
\[
              U=(E\tau)^aP,\qquad
              W_0=(E\tau)^bP^{-1}
\]
in $\operatorname{Mat}_d(B^+)$ and proves
\eqref{period10-inverse}.  In particular $U$ is nonsingular
over the fraction field of $B^+$.

Both $P$ and $\varphi P$ have invariant columns.  Thus
$X_0=P^{-1}\varphi P$ and $X_0^{-1}$ are fixed by $G_K$;
their entries lie in $K_0\subset S_B$ by the fixed-field
calculation.  Put
\[
 \omega=\frac{\mu}{E\tau}\in A^\times,\qquad
 v=\omega^a,\qquad
 F=(\varphi E)^aX_0,\qquad
 F'=(\varphi E)^{-a}X_0^{-1}.
\]
Lemma~\ref{period10-frob-unit} shows that these matrices
belong to the asserted rings.  Since
$\varphi(E\tau)=(\varphi E)\mu
=\omega(\varphi E)(E\tau)$, the equations
\eqref{period10-frobenius} follow.

An element $g$ as in the theorem lies in $G_K$.
The ideals $(E)$ and $(gE)$ are the same kernel of $\theta$.
Also $(\tau)$ is $g$-stable by the second intersection in
Lemma~\ref{frame9-tau-intersection}, since $g$ commutes with
$\varphi$ and $\theta$ is equivariant.  Applying $g^{-1}$
gives equality of the ideals; since $A$ is a domain,
$g(E\tau)$ and $E\tau$ are associates.
Let $r_g=(E\tau)/g(E\tau)\in A^\times$.
For the integral representation matrix $\rho(g)$ set
$R_g=r_g^a\rho(g)$.  Invariance
$\rho(g)gP=P$ gives \eqref{period10-galois}.

It remains to check \eqref{period10-stability}; this is not a
formal consequence of the Frobenius equation.
Use \eqref{period10-hodge-basis} and write
$q=C^{-1}y\in(B_{\mathrm{dR}})^d$.
Since $W$ is invertible over $B_{\mathrm{dR}}^+$ and
$E\tau$ has de Rham order one,
\[
 Uy\in\operatorname{Fil}^k(B_{\mathrm{dR}})^d
 \quad\Longleftrightarrow\quad
 q_i\in\operatorname{Fil}^{\,k-a-u_i}B_{\mathrm{dR}}
                         \quad(1\le i\le d).
\]
The extension of $\widehat f$ to $B_{\mathrm{dR}}$ is
$K$-linear and preserves every filtration step by
Lemma~\ref{frame9-scalar-orders}.  Hence
$C^{-1}\widehat f(y)=\widehat f(q)$ satisfies the same
inequalities.  It follows that
$U\widehat f(y)\in\operatorname{Fil}^k(B_{\mathrm{dR}})^d$.
Its entries already lie in $B^+$, where
\eqref{frame9-E-completion} identifies this intersection with
$E^kB^+$.  This proves the final axiom.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L954}{PeriodMatrixBasis}}
\end{proof}

The theorem proves the assertion called
\Slink{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L954-L1030}
{\nolinkurl{IsChartOf.exists_isPeriodMatrixOf}} in the pinned
source.  We next construct the integral basis for these
matrices and then prove its determinant is not divisible by
$p$.  The two tasks are kept separate because nonsingularity
over a fraction field alone does not control integral
denominators.

\subsection{Constructing the period basis by Frobenius contraction}
\label{basis10-section}

We construct the basis used in the determinant calculation.
The notation $A$, $S$, $E$, $\tau$, $\xi$, $B^+$ and $S_B$ is
that of \hyperref[frame9-section]{the preceding period calculation}.
Put $R=A_{\max}$ and $X=\xi/p\in R$.  Since $E$ and $\xi$
are associated in $A$, the two presentations
$R=\widehat{A[E/p]}_p=\widehat{A[\xi/p]}_p$ agree.
The construction follows
\Slink{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L339-L670}
{the period-basis argument}; all the boundedness and freeness
steps required by that argument are proved here.

\begin{checkpointlemma}[Integral bounds in the maximal period ring]
\label{basis10-amax}
Write $J=(p,\xi)A$.  The following statements hold.
\begin{enumerate}
\item $R/pR\simeq(A/J)[X]$.  Consequently a monic polynomial
in $X$ is a non-zero-divisor modulo every $p^mR$.
\item For $a\in A$, one has
\[
                  a\in p^mR\quad\Longleftrightarrow\quad a\in J^m.
\]
\item For $r\in R$ and $n\ge0$ there are $a\in A$ and $w\in R$
such that $p^n r=a+\tau^n w$.
\item If $e\in A$ divides $\mu$ and $e^n b\in R$ for $b\in B^+$,
then $p^{2n}b\in R$.
\item If $\bar\delta\ne0$ in $A/pA$, then $\delta A$ is both
$p$-adically closed and $J$-adically closed, and $A/\delta A$
has no $p$-torsion.
\end{enumerate}
\end{checkpointlemma}

\begin{proof}
The presentation $A[X]/(pX-\xi)$ is $p$-torsion-free.
Indeed, reducing $p f=(pX-\xi)g$ modulo $p$ gives
$\bar\xi\bar g=0$ in $(A/pA)[X]$, so $g=pg_1$ and one
cancels $p$.  Its $p$-adic completion is again $p$-torsion-free:
if $pr=0$, reduction modulo $p^m$ of this presentation shows
$r\in p^{m-1}R$ for every $m$.  Completing does not change
the quotient modulo $p$, which proves the first assertion.
A monic polynomial is regular in a polynomial ring over any
commutative coefficient ring.  Induction and cancellation of
$p$ then give its regularity modulo $p^m$.

Certainly $J^m\subset p^mR$, since $\xi=pX$.
For the reverse inclusion, induct on $m$.  If
$a\in A\cap p^{m+1}R$, applying $\theta:R\to\mathcal O_C$
and lifting by the surjectivity of $\theta:A\to\mathcal O_C$
gives
\[
                         a=\xi c+p^{m+1}d,\qquad c,d\in A.
\]
Therefore $pXc\in p^{m+1}R$ and hence $Xc\in p^mR$.
Regularity of the monic polynomial $X$ modulo $p^m$ gives
$c\in p^mR$.  The induction hypothesis gives $c\in J^m$,
so $a\in J^{m+1}$.

The proof of Lemma~\ref{period10-approx} writes each $r\in R=A_{\max}$
as $a+(X-1)w$ with $a\in A$ and $w\in R$.  Since
$p(X-1)=\xi-p\in\tau A$, this gives $pR\subset A+\tau R$.
Multiplying this inclusion by $p$ successively gives
$p^nR\subset A+\tau^nR$ for every $n\ge0$.

For the fourth assertion, choose $t\in A$ with
$et=\xi(\xi-p)$; this is possible because
$e\mid\mu=\xi\tau$ and $\tau\mid\xi-p$.
Set $G=X(X-1)$, so $p^2G=et$.  If $c=e^n b\in R$,
choose $m$ with $b'=p^m p^{2n}b\in R$.  In $R$,
\[
                         G^n b'=p^m t^n c.
\]
The first assertion, applied to the monic polynomial
$(X(X-1))^n$, gives $b'\in p^mR$.  Cancel $p^m$ in $B^+$
to obtain $p^{2n}b\in R$.

Finally, $\bar\delta\ne0$ and the fact that $A/pA$ is a
domain give
\[
                 \delta c\in p^mA\quad\Longrightarrow\quad c\in p^mA
\]
by induction.  If $a-\delta c_m\in p^mA$, then
$c_{m+1}-c_m\in p^mA$, so completeness of $A$ gives
$a\in\delta A$.  This proves $p$-adic closedness; reducing
$pa=\delta b$ modulo $p$ and cancelling $p$ proves the
absence of $p$-torsion in $A/\delta A$.
The positive valuation of $\bar\xi$ in the rank-one valuation
ring $A/pA$ permits a choice of $q\ge1$ such that
$\bar\delta\mid\bar\xi^q$.  Thus $J^q\subset(p,\delta)$ and
$J^{qm}\subset(p,\delta)^m\subset(p^m,\delta)$ for $m\ge1$.
The $p$-adic closedness just proved therefore implies $J$-adic
closedness.  For the third assertion the source divides by $X-b$
for general $b$; here the case $b=1$ already occurs in
Lemma~\ref{period10-approx}.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/PeriodRings/CrystallineRings}{L423}{CrystallineRings},
\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L339-L670}{PeriodMatrixBasis},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[Frobenius contraction with a uniform denominator]
\label{basis10-contraction}
Let $\mathcal V\subset R$ and $u\in A$.  Suppose that for every
$b\in\mathcal V$ there is $c\in\mathcal V$ with
\[
                               \xi^k b=u\varphi(c).
\]
Then $p^{k+1}b\in A$ for every $b\in\mathcal V$.
\end{checkpointlemma}

\begin{proof}
For every $m\ge0$, uniformly for $b\in\mathcal V$, we construct
$a_m\in A$ and $r_m\in R$ satisfying
\begin{equation}
                   p^{k+1}b=a_m+\tau^{k+1}p^m r_m.
 \label{basis10-contraction-approx}
\end{equation}
For $m=0$ this is the third assertion of
Lemma~\ref{basis10-amax}.  Suppose the assertion at $m$ is
known for all members of $\mathcal V$ and choose $c$ as in
the hypothesis.  Apply it to $c$, apply Frobenius, and multiply
by $u$.  The identities $\varphi\tau=\xi\tau$ and $\xi=pX$
give
\[
 u\varphi(a_m(c))
     =\xi^k\left(p^{k+1}b-
                \tau^{k+1}p^{m+1}uX\varphi(r_m(c))\right).
\]
Here $\varphi R\subset R$; this follows directly from
$\varphi\xi-p\in\mu A\subset pR$, which puts
$\varphi X$ in $R$.
Divisibility by $\xi^k$ of an element of $A$ in $B^+$
descends to $A$: for one factor apply $\theta$ and use
$\ker(\theta|_A)=\xi A$, then cancel and repeat.
Thus $u\varphi(a_m(c))=\xi^k a_{m+1}$ for some
$a_{m+1}\in A$.  Cancellation proves
\eqref{basis10-contraction-approx} at $m+1$.

For $l\ge m$, the difference $a_l-a_m$ lies in
$A\cap p^mR=J^m$, by Lemma~\ref{basis10-amax}.
Here $J=(p,E)=(p,z^e)$, so its powers are cofinal with
those of $(p,z)$; completeness of $A$ from
Lemma~\ref{tame9-scalar-retraction} gives a limit $a\in A$.
Since $J^mR\subset p^mR$ and $R$ is $p$-adically separated,
\eqref{basis10-contraction-approx} implies $a=p^{k+1}b$.
This proves the assertion without a finiteness assumption on
$\mathcal V$.  The argument is the contraction lemma in
\Slink{Lib/PadicHodge/PeriodRings/CrystallineRings}{L1019-L1090}
{the period-ring construction}.
\proofcode{}{\rangeref{Lib/PadicHodge/PeriodRings/CrystallineRings}{L1019-L1090}{CrystallineRings}}
\end{proof}

\begin{checkpointlemma}[Finite freeness from regularity and a rank bound]
\label{basis10-freeness}
Let $S=\Lambda[[z]]$, with maximal ideal $\mathfrak m=(p,z)$,
and let $M$ be an $\mathfrak m$-adically separated $S$-module.
Suppose $p$ acts injectively on $M$, $z$ acts injectively on
$M/pM$, and every $S$-linearly independent finite subset of
$M$ has at most $d$ elements.  Then $M$ is finite free of
rank at most $d$.
\end{checkpointlemma}

\begin{proof}
Choose lifts $b_i\in M$ of a basis of $M/\mathfrak mM$.  Their
images in $M/pM$ are independent over $S/pS=(\Lambda/p\Lambda)[[z]]$.
Indeed, in a nonzero finite relation divide the coefficients by their
largest common power of $z$.  Injectivity of $z$ on $M/pM$ preserves
the relation, whose reduction modulo $z$ now contradicts the choice
of the $b_i$.  Hence every finite $S$-relation among the $b_i$ has
all coefficients in $pS$.  Cancel $p$ on $M$ and iterate.
Since $\bigcap_n p^nS=0$, the $b_i$ are independent and their number
is some $r\le d$.

Let $\beta:S^r\to M$ send the standard basis to the $b_i$.
Surjectivity modulo $\mathfrak m$ gives
$\mathfrak m^nM=\beta(\mathfrak m^nS^r)+\mathfrak m^{n+1}M$ for
every $n$.  For each $x\in M$, successively subtract these lifts
to obtain a series in $S^r$ whose partial sums map to $x$
modulo successive powers of $\mathfrak m$.  The series converges
by completeness of $S^r$, and its sum maps to $x$ by separation
of $M$.  Thus $\beta$ is an isomorphism.  The source constructs
continuous coordinate maps for a general complete coefficient ring;
here $S/pS$ is a discrete valuation ring, so reduction modulo $p$
already gives independence.
\proofcode{}{\rangeref{Lib/General/Algebra/AdicCompletion}{L583-L604}{AdicCompletion}}
\end{proof}

\begin{checkpointlemma}[Coordinate expansion in the period ring]
\label{basis10-coordinates}
Take the topological $S$-basis $(b_i)$ of $A$ constructed in
Lemma~\ref{tame9-scalar-retraction}, and write
$\lambda_i:A\to S$ for its coordinates.  Each extends to
an $S_B$-linear map $\widehat\lambda_i:B^+\to S_B$.
For every $y\in B^+$ and every integer $L\ge0$, some finite
set $I$ satisfies
\[
                  y-\sum_{i\in I}b_i\widehat\lambda_i(y)
                                             \in p^L R.
\]
One finite set can be chosen for finitely many elements $y$.
The coordinates $\lambda_i$ separate elements of $A$.
Moreover $S_B$ equals the bicommutant used in the source:
the elements of $B^+$ whose multiplication operators commute
with every $S$-linear endomorphism $B^+\to B^+$ carrying
$R$ into itself.
\end{checkpointlemma}

\begin{proof}
Lemma~\ref{frame9-scalar-orders} extends $\lambda_i$ through
$A[E/p]$ and its completion, and its values lie in the
completion of $S[E/p]$, with $p$ inverted.  On $A$, the
finite coordinate sums converge for $(p,z)$.  In $R$ the
identity $E=p+z^eV$ gives $z^e\in pR$, so
$(p,z)^{eL}R\subset p^LR$.  The same sums thus converge
$p$-adically after mapping into $R$.
For a polynomial in $E/p$ the assertion follows term by term
from the assertion for its finitely many coefficients.  For
a general element of $R$, first approximate by such a
polynomial modulo $p^LR$.  Every finite sum of the operators
$b_i\widehat\lambda_i$ preserves $p^LR$, so the approximation
remains valid.  Finally clear one power of $p$ for an element
of $B^+$.  Enlarging the finite set does not worsen any of
these error estimates, and therefore handles finitely many
elements simultaneously.  Separation by the coordinates is
part of the completed direct-sum description in the proof
of Lemma~\ref{tame9-scalar-retraction}.
For the last assertion, every such endomorphism commutes
with multiplication by $p^{-1}$, because $p$ is a unit in
$B^+$, and therefore with $S[E/p]$.  Its preservation of
$R$ makes it $p$-adically continuous there, so it commutes
with the completion of $S[E/p]$ and with $S_B$.  Conversely
the extension of the distinguished coordinate
$\lambda_0:A\to S$, with $\lambda_0(1)=1$, has image in
$S_B$ and preserves $R$, so it belongs to this family of
endomorphisms.  If multiplication by $b\in B^+$ commutes with this
extension, then
$\widehat\lambda_0(b)=b\widehat\lambda_0(1)=b$, whence
$b\in S_B$.  This proves both inclusions.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/Bicommutant}{L108}{Bicommutant},
\rangeref{Lib/PadicHodge/Kisin/Bicommutant}{L411}{Bicommutant}}
\end{proof}

For the remaining lemmas let $U\in\operatorname{Mat}_d(B^+)$,
$k\ge0$, and $v\in A^\times$ satisfy the following three
properties:
\begin{equation}
 \begin{gathered}
 UW=(E\tau)^k I_d\quad\text{for some }W\in\operatorname{Mat}_d(B^+),\\
 \varphi U=vUF,\qquad F\in\operatorname{Mat}_d(S_B),\qquad
 F'F=I_d\quad\text{for some }F'\in\operatorname{Mat}_d(B^+),\\
 Uy\in E^k(B^+)^d\quad\Longrightarrow\quad
 U\widehat f(y)\in E^k(B^+)^d
 \quad\text{for every $S$-linear }f:A\to A.
 \end{gathered}
 \label{basis10-period-properties}
\end{equation}
In the last line $f$ acts coordinatewise and
$\widehat f$ is its extension from
Lemma~\ref{frame9-scalar-orders}.  These are precisely the
three fields of a period matrix used in its basis construction;
the Galois field is needed only in the subsequent determinant
argument.  The first identity makes $U$ injective over $B^+$,
and also gives $WU=(E\tau)^k I_d$ by cancellation over its
fraction field.

\begin{checkpointlemma}[Uniform integral coefficients after all scalar maps]
\label{basis10-uniform}
Under \eqref{basis10-period-properties}, there exists $N\ge0$
such that, whenever
\[
             Uy=E^kx,\qquad U\widehat f(y)=E^kw,
             \qquad x\in A^d,\ y,w\in(B^+)^d,
\]
one has $p^Nw\in A^d$.  The integer $N$ is independent of
$x,y,w$ and of the $S$-linear map $f$.
\end{checkpointlemma}

\begin{proof}
First choose $r_U,r_W\ge0$ with $p^{r_U}U$ and
$p^{r_W}W$ integral over $R$.  From
$WUy=(E\tau)^k y$ and $Uy=E^kx\in R^d$, the fourth
assertion of Lemma~\ref{basis10-amax}, with
$e=E\tau$ (which is associated to $\mu$), gives
$p^{2k+r_W}y\in R^d$.  The map $\widehat f$ preserves $R$.
Apply the same assertion with $e=E$ to the second displayed
equation to obtain
\begin{equation}
                        p^m w\in R^d,
                  \qquad m=4k+r_U+r_W.
 \label{basis10-uniform-amax}
\end{equation}
This bound is already uniform in all the displayed choices.

We next show that this collection of vectors admits Frobenius
preimages with the same properties.  Put
\[
                         x'=\varphi^{-1}(vE^k x)\in A^d.
\]
If $Ua=r x'$ with $r\in A$ and $a\in(B^+)^d$, applying
Frobenius and cancelling the injective matrix $U$ gives
\begin{equation}
                         F\varphi(a)=\varphi(r)y.
 \label{basis10-preimage-identity}
\end{equation}
Take $a=Wx'$ and $r=(E\tau)^k$, and multiply by $F'$.
Then $\varphi(\tau)^k$ divides every coordinate of
$\varphi(Wx')$ in $B^+$.  The scalar kernel calculation
of Lemma~\ref{period10-kernels} gives
\[
 \varphi(\tau)\mid\varphi(b)\quad\Longrightarrow\quad\tau\mid b
                         \qquad(b\in B^+):
\]
indeed, the hypothesis makes $\theta\varphi^j(b)=0$ for
every $j\ge1$.  Apply this one-factor assertion repeatedly,
cancelling $\varphi\tau$ at each step, to obtain
$Wx'=\tau^k y'$ with $y'\in(B^+)^d$.  Consequently
$Uy'=E^kx'$.

Set $f'=\varphi^{-1}f\varphi:A\to A$; it is $S$-linear
because $\varphi S\subset S$.  Its extension satisfies
\[
                         \varphi\widehat f'
                                      =\widehat f\varphi.
\]
This is first checked on a term $a(E/p)^j$ using
$\varphi f'=f\varphi$ and $S_B$-linearity; $p$-adic
continuity proves it on $B^+$.  Let
$U\widehat f'(y')=E^k w'$, which exists by
\eqref{basis10-period-properties}.  Formula
\eqref{basis10-preimage-identity} for $a=y'$ is
$F\varphi(y')=\varphi(E)^k y$.  Apply $\widehat f$ to it.
Its $S_B$-linearity, including commutation with the entries
of $F$ and with $\varphi E$, gives
\[
                         \varphi(w')=vE^k w.
\]
This proves the required uniform Frobenius descent.

Write $\xi=\eta E$, with $\eta\in A^\times$.
Let $\mathcal V$ consist of all coordinates $p^m w_j$
arising in \eqref{basis10-uniform-amax}.  It lies in $R$,
and the preceding descent gives, for every $b\in\mathcal V$,
some $c\in\mathcal V$ with
\[
                         \xi^k b=\eta^kv^{-1}\varphi(c).
\]
Lemma~\ref{basis10-contraction} gives
$p^{k+1}\mathcal V\subset A$.  Thus one can take
$N=m+k+1=5k+r_U+r_W+1$.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L444}{PeriodMatrixBasis}}
\end{proof}

\begin{checkpointlemma}[A finite free module of integral chart solutions]
\label{basis10-spanning}
Under \eqref{basis10-period-properties}, define
\[
 P=\{x\in A^d:\ Uy=E^kx\text{ for some }y\in S_B^d\}.
\]
Then $P$ is finite free over $S$ of rank at most $d$.
There are $Q\in\operatorname{Mat}_d(A)$ and
$Z\in\operatorname{Mat}_d(S_B)$ such that
\[
                              UZ=E^kQ,\qquad P=QS^d.
\]
At this stage the matrices are allowed to have zero columns.
\end{checkpointlemma}

\begin{proof}
For $x\in P$, its solution $y(x)\in S_B^d$ is unique by
injectivity of $U$.  A finite family of vectors $x_j\in P$
and the family $y(x_j)$ have exactly the same $A$-linear
relations: apply the injective map $U$ and cancel $E^k$.
If the $x_j$ are independent over $S$, an $A$-linear relation
$\sum_j a_jx_j=0$ therefore gives $\sum_j a_jy(x_j)=0$.
Apply each extended coordinate $\widehat\lambda_i$ from
Lemma~\ref{basis10-coordinates}.  Because $y(x_j)\in S_B^d$,
this gives $\sum_j\lambda_i(a_j)y(x_j)=0$, hence
$\sum_j\lambda_i(a_j)x_j=0$.  Independence over $S$ gives
$\lambda_i(a_j)=0$ for all $i,j$, and coordinate separation
gives $a_j=0$.  The $x_j$ are thus independent over $A$,
so there can be at most $d$ of them.

The module $P$ is $p$-saturated in $A^d$: if $px\in P$
and $x\in A^d$, divide its solution by $p$ in $S_B$.
If $zx=px'$ for $x,x'\in P$, reduction modulo $p$ in the
domain $A/pA$ shows $x\in pA^d$, since $\bar z\ne0$.
Saturation then gives $x\in pP$.  Thus $z$ is regular on
$P/pP$, and $p$ is regular on $P$.  Moreover $P$ is
$(p,z)$-adically separated since it embeds in $A^d$.
Lemma~\ref{basis10-freeness} now makes $P$ finite free of
rank $r\le d$.

Choose a basis $q_1,\ldots,q_r$ of $P$, take their unique
solutions $z_j=y(q_j)$, and add zero columns until both
families have $d$ columns.  The resulting matrices $Q,Z$
have all the asserted properties.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L475}{PeriodMatrixBasis}}
\end{proof}

\begin{checkpointlemma}[Divisibility detected by the chart solutions]
\label{basis10-detection}
Let $Q,Z$ be as in Lemma~\ref{basis10-spanning}.  Suppose
$x\in A^d$, $y\in(B^+)^d$, and $Uy=E^kx$.
If $\delta\in A$ has $\bar\delta\ne0$, and row vectors
$l,g\in A^{1\times d}$ satisfy $lQ=\delta g$, then
\[
                                    \delta\mid lx\quad\text{in }A.
\]
\end{checkpointlemma}

\begin{proof}
For every coordinate $i$, write
\[
 U\widehat\lambda_i(y)=E^k w_i,
                     \qquad x_i=p^Nw_i\in A^d,
\]
using Lemma~\ref{basis10-uniform} with one common $N$.
Since $p^N\widehat\lambda_i(y)\in S_B^d$, we have
$x_i\in P$, and hence $x_i=Qs_i$ for some $s_i\in S^d$.

Choose $c\ge0$ such that
\[
        Ub=E^k t, b\in R^d\quad\Longrightarrow\quad p^c t\in R^d;
\]
one can take $c=r_U+2k$ by Lemma~\ref{basis10-amax}.
For each $m\ge0$, choose a finite coordinate set $I$ with
\[
                y-\sum_{i\in I}b_i\widehat\lambda_i(y)
                                         \in p^{m+c}R^d.
\]
Then the integral vector
\[
                       t_m=p^Nx-\sum_{i\in I}b_ix_i\in A^d
\]
lies in $p^mR^d$, by applying the displayed bound to the
error and the factor $p^N$.  By Lemma~\ref{basis10-amax},
it therefore lies in $J^mA^d$.
Using $x_i=Qs_i$ and $lQ=\delta g$ gives
\[
                   p^Nlx-\delta\sum_{i\in I}b_i gs_i\in J^m.
\]
The ideal $\delta A$ is $J$-adically closed by the same
lemma.  Thus $p^Nlx\in\delta A$.  The absence of
$p$-torsion in $A/\delta A$ cancels $p^N$ and proves the
assertion.  This completes the approximation step without
assuming an integral change of basis in advance.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L624}{PeriodMatrixBasis}}
\end{proof}

\begin{checkpointtheorem}[An integral basis of crystalline periods]
\label{basis10-existence}
Under \eqref{basis10-period-properties}, there exist
$Q\in\operatorname{Mat}_d(A)$ and
$Z\in\operatorname{Mat}_d(S_B)$ with the following properties:
\begin{equation}
 \begin{gathered}
          \det Q\ne0,\qquad UZ=E^kQ,\\
 \{x\in A^d:\ Uy=E^kx\text{ for some }y\in S_B^d\}=QS^d,\\
 Uy=E^kx,\quad x\in A^d,\ y\in(B^+)^d,\quad
 \bar\delta\ne0,\quad lQ=\delta g
                    \quad\Longrightarrow\quad\delta\mid lx.
 \end{gathered}
 \label{basis10-basis-package}
\end{equation}
In particular the module in the middle line has rank exactly
$d$ over $S$, and the columns of $Q$ are a basis.
\end{checkpointtheorem}

\begin{proof}
Lemmas~\ref{basis10-spanning} and \ref{basis10-detection}
give all assertions except $\det Q\ne0$.  If $Q$ were
singular, clearing denominators in a left kernel over
$\operatorname{Frac}(A)$ would give a nonzero row
$l\in A^{1\times d}$ with $lQ=0$.
For each $a\in A^d$, the vector $Wa$ solves
\[
                          U(Wa)=E^k(\tau^k a).
\]
For every $n\ge0$, apply Lemma~\ref{basis10-detection} with
$x=\tau^ka$, $\delta=z^n$, and $g=0$.  It gives
$z^n\mid\tau^kla$.  Since
$\bigcap_n z^nA\subset\bigcap_n(p,z)^nA=0$, we obtain
$\tau^kla=0$.  The element $\tau$ is nonzero in the domain
$A$, so $la=0$ for every $a\in A^d$, contradicting $l\ne0$.
The rank assertion follows, and the padded zero columns in
Lemma~\ref{basis10-spanning} are consequently absent.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixBasis}{L641}{PeriodMatrixBasis}}
\end{proof}

Theorem~\ref{basis10-existence} deduces the conditions defining a period basis
(\texttt{IsPeriodBasis}) from the three stated properties of the period matrices.  No determinant claim modulo $p$
has been used in its proof.  That stronger determinant
claim, and the construction of the two inverse matrices
required by \eqref{frame9-matrix-input}, belong to the
next argument.

\subsection{The determinant obstruction and construction of the integral frame}
\label{det10-section}

Let \(k=\mathbb F_{p^f}\) and let \(K=\operatorname{Frac}(W(k))(\varpi)\)
be the chart field, with uniformizer \(\varpi=\theta(z)\).
Indeed, Weierstrass preparation of \(E=p+z^eV\), \(V\in S^\times\),
gives an Eisenstein polynomial of degree \(e\) having \(\varpi\) as a
root. Let \(\pi:A\to R=\mathcal O_{C^\flat}\) be reduction modulo
\(p\), and put \(\bar z=\pi(z)\). Since \(z=[\bar z]\), the elements
\(\varpi_n=\theta\varphi^{-n}(z)\) satisfy
\(\varpi_0=\varpi\) and \(\varpi_{n+1}^p=\varpi_n\).
An element of the absolute Galois group fixes
\(S=W(k)[[z]]\) pointwise exactly when it fixes \(W(k)\) and all the
\(\varpi_n\). Its pointwise stabilizer is therefore
\(H_\infty=G_{K_\infty}\), where \(K_\infty=\bigcup_{n\ge0} K(\varpi_n)\).

Under the embedding \(F=k((\bar z))\subset C^\flat\), the field-of-norms
theorem identifies the action of \(H_\infty\) on the separable closure
of \(F\) in \(C^\flat\) with the full absolute Galois group of \(F\)
\cite{wintenberger}. For this particular embedding, see
\href{https://math.stanford.edu/~conrad/papers/notes.pdf\#page=176}
{Brinon--Conrad, diagram (11.1.3) and Theorem 11.1.2}.

\begin{checkpointtheorem}[Frobenius prevents a singular reduction of the basis]
\label{det10-determinant}
Let \(Q\in\operatorname{Mat}_d(A)\) satisfy
\begin{equation}
 t\in S^d,\quad Qt\in pA^d\quad\Longrightarrow\quad t\in pS^d .
 \label{det10-p-saturation}
\end{equation}
Suppose that
\begin{equation}
 QB=\rho\varphi(Q),\qquad B\in\operatorname{Mat}_d(S),\quad
 \pi(\det B)\ne0,\quad \rho\in\operatorname{Mat}_d(A),
 \label{det10-frobenius-intertwining}
\end{equation}
and that for every \(g\in H_\infty\) there is
\(\rho_g\in\operatorname{Mat}_d(A)\) with \(Q=\rho_g g(Q)\).
Then \(\pi(\det Q)\ne0\).
\end{checkpointtheorem}

\begin{proof}
Write bars for reduction modulo \(p\), and let
\(W=\ker(\bar Q:(C^\flat)^d\to(C^\flat)^d)\).
If \(W\) contained a nonzero vector in \(F^d\), clearing denominators
would give one in \(k[[\bar z]]^d\).
Lift it to \(t\in S^d\). Then \(Qt\in pA^d\), contradicting
\eqref{det10-p-saturation}. Thus \(W\cap F^d=0\).

Frobenius on \(C^\flat\) takes \(p\)-th powers. Denote its coordinatewise
action by \([p]\). Reduction of \eqref{det10-frobenius-intertwining}
gives \(\bar B W^{[p]}\subset W\). Since \(\bar B\) is invertible over
\(F\) and \(C^\flat\) is perfect, the dimensions agree. Likewise,
\(Q=\rho_g g(Q)\) gives \(gW\subset W\), hence \(gW=W\).

Suppose \(j=\dim W>0\). Choose a nonzero vector \(x\) in the line
\(\bigwedge^j W\), expressed in the exterior basis, and set
\(D=\bigwedge^j\bar B\). Then \(Dx^{[p]}=\lambda x\) for some
\(\lambda\ne0\). As \(C^\flat\) is algebraically closed, scaling \(x\)
by a \((p-1)\)-st root of \(\lambda^{-1}\) gives \(Dx^{[p]}=x\).
Its coordinates are separable algebraic over \(F\). Indeed,
\(X_i^p=(D^{-1}X)_i\) define a finite \(F\)-algebra, since reduction
by these relations lowers total degree until every exponent is less
than \(p\). The Jacobian matrix is \(-D^{-1}\), so this algebra is
\'etale.

The ratios of the coordinates of \(x\) to any one nonzero coordinate
are fixed by \(H_\infty\), which preserves the line \(\bigwedge^jW\).
The field-of-norms theorem therefore puts the ratios in \(F\).
Choose a basis matrix for \(W\) and normalize a nonzero \(j\)-row
minor to the identity. By Cramer's rule the entries of this matrix
are signed ratios of the same Pl\"ucker coordinates, so its columns
belong to \(W\cap F^d\). This contradicts \(j>0\).
\proofcode{, comparison}{The formal proof uses a kernel vector of minimal
support and approximates its coordinates in the tilt.
Here Frobenius makes the Pl\"ucker coordinates separable after rescaling,
and the field of norms gives descent. For the chart and determinant, see
\src{Lib/PadicHodge/Kisin/Charts}{271}{z_eq_teichmuller} and
\src{Lib/PadicHodge/Kisin/PeriodMatrixFrame}{171}{not_dvd_det_of_frobenius}}
\end{proof}

\paragraph{The basis and its Frobenius transform.}
Let $k\ge0$, $U\in\operatorname{Mat}_d(B^+)$, and suppose
the period-matrix construction supplies
\begin{equation}
 UW=(E\tau)^kI,\qquad
 \varphi(U)=vUF,\qquad
 v\in A^\times,\quad F\in\operatorname{Mat}_d(S_B).
 \label{det10-period-data}
\end{equation}
For every element $g$ fixing $\Lambda$ and $\theta(z)$,
suppose $\rho_g g(U)=U$ for some integral matrix $\rho_g$.
Assume there are matrices
$Q\in\operatorname{Mat}_d(A)$ and $Z\in\operatorname{Mat}_d(S_B)$
such that $\det Q\ne0$, $UZ=E^kQ$, and the following two
properties:
\begin{align}
 x\in A^d, y\in S_B^d, Uy=E^kx
       &\ \Longrightarrow\ x\in QS^d,\label{det10-basis-span}\\
 x\in A^d, y\in(B^+)^d, Uy=E^kx,
 \ \pi(\delta)\ne0, lQ=\delta g
       &\ \Longrightarrow\ \delta\mid lx.
       \label{det10-basis-denominator}
\end{align}
In the second line $\delta\in A$ and $l,g$ are integral
row vectors.  These are precisely the span and denominator
outputs of Theorem~\ref{basis10-existence}.  They do not
already assert that $Q$ spans all integral solutions over $A$.

\begin{checkpointlemma}[Transport of a period basis by Frobenius and Galois]
\label{det10-basis-transport}
Under \eqref{det10-period-data}--\eqref{det10-basis-denominator},
the matrix $Q$ is $p$-saturated over $S$, and there is
$B\in\operatorname{Mat}_d(S)$ with
\begin{equation}
              \varphi(Q)=vQB,
              \qquad\pi(\det B)\ne0,
              \qquad\pi(\det Q)\ne0.
 \label{det10-nonsingular-basis}
\end{equation}
\end{checkpointlemma}

\begin{proof}
If $Qs=pw$ with $s\in S^d$ and $w\in A^d$, then
$U(Zs/p)=E^kw$, with $Zs/p\in S_B^d$.
By \eqref{det10-basis-span}, $w=Qs'$ for some $s'\in S^d$.
Since $\det Q\ne0$ and $A$ is a domain, cancellation gives
$s=ps'$.  This proves \eqref{det10-p-saturation}.

The elements $p$ and $\varphi(E)$ are units in $S_B$,
by its definition and Lemma~\ref{period10-frob-unit}.
The formula in that lemma also shows that Frobenius
preserves $S_B$.
Applying Frobenius to $UZ=E^kQ$ gives
\[
 U\left((E/\varphi(E))^kF\varphi(Z)\right)
                         =E^kv^{-1}\varphi(Q).
\]
The parenthesized matrix has entries in $S_B$, so applying
\eqref{det10-basis-span} column by column gives $B\in\operatorname{Mat}_d(S)$
with $QB=v^{-1}\varphi(Q)$.

If $p\mid\det B$, determinants in this identity show that
$p^n\mid\det Q$ implies $p^{n+1}\mid\varphi(\det Q)$,
and hence $p^{n+1}\mid\det Q$, since Frobenius is an
automorphism fixing $p$.  Induction and $p$-adic separation
would give $\det Q=0$.  Thus $\pi(\det B)\ne0$.

For $g\in H_\infty$, continuity shows that $g$ fixes $S_B$
pointwise, so $g(Z)=Z$ and $g(E)=E$.  Consequently
\[
 E^kQ=UZ=\rho_g g(U)g(Z)=E^k\rho_g g(Q),
\]
and cancellation gives $Q=\rho_g g(Q)$.
Theorem~\ref{det10-determinant}, with $\rho=v^{-1}I$,
now gives $\pi(\det Q)\ne0$.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixFrame}{L51-L247}{PeriodMatrixFrame},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[All integral solutions are spanned over $A$]
\label{det10-full-span}
Under the preceding hypotheses, if
$X\in\operatorname{Mat}_d(A)$ and $Y\in\operatorname{Mat}_d(B^+)$
satisfy $UY=E^kX$, there is $L\in\operatorname{Mat}_d(A)$
with $X=QL$.
\end{checkpointlemma}

\begin{proof}
Apply \eqref{det10-basis-denominator} to each column of
$X$, with $\delta=\det Q$, and to each row of
$\operatorname{adj}(Q)$.  The required row identity is
$\operatorname{adj}(Q)Q=(\det Q)I$; the condition
$\pi(\det Q)\ne0$ was proved in
Lemma~\ref{det10-basis-transport}.  Thus every entry of
$\operatorname{adj}(Q)X$ is divisible by $\det Q$ in $A$.
Write $\operatorname{adj}(Q)X=(\det Q)L$, multiply by $Q$,
and cancel the nonzero scalar $\det Q$.  This gives $X=QL$.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixFrame}{L51-L247}{PeriodMatrixFrame},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[Approximation modulo the product of the two periods]
\label{det10-product-approximation}
For every $k\ge0$ the natural map induces an isomorphism
\begin{equation}
 A[1/p]/(E\tau)^k A[1/p]
                  \ \simeq\ B^+/(E\tau)^kB^+.
 \label{det10-product-quotient}
\end{equation}
In particular every $b\in B^+$ has an expression
$b=a+(E\tau)^k w$ with $a\in A[1/p]$ and $w\in B^+$.
\end{checkpointlemma}

\begin{proof}
For $E^k$ this is \eqref{frame9-E-completion}.
Lemma~\ref{tame9-scalar-cancellation}, including its proof
of the surjective map $q_\tau$, gives
$B^+/\tau B^+\simeq A[1/p]/\tau A[1/p]$.
It also gives $A[1/p]\cap\tau B^+=\tau A[1/p]$.
Induction now gives the same assertion for $\tau^k$:
lift the constant term modulo $\tau$, divide the difference
by $\tau$, and repeat; injectivity follows by the same
successive cancellation.

Since $E=u\xi$ with $u\in A^\times$ and
$\xi=p+\tau h_0$, one has $p\in(E,\tau)A$.
Thus $E$ and $\tau$, and hence $E^k$ and $\tau^k$, are
comaximal in $A[1/p]$ and in $B^+$.
The Chinese remainder isomorphisms identify the two sides
of \eqref{det10-product-quotient} with the corresponding
products of the $E^k$- and $\tau^k$-quotients.  The
isomorphisms just proved identify those products.  For $k=0$
both quotients are zero and the final assertion is immediate.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixFrame}{L51-L247}{PeriodMatrixFrame},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[Construction of the integral period matrices]
\label{det10-frame}
Under \eqref{det10-period-data}--\eqref{det10-basis-denominator},
there are $Q'\in\operatorname{Mat}_d(A)$ and
$Y\in\operatorname{Mat}_d(B^+)$ such that
\begin{equation}
 QQ'=\tau^k I,\qquad UZ=E^kQ,\qquad YZ=E^kI.
 \label{det10-frame-identities}
\end{equation}
The same $Q$ satisfies \eqref{det10-nonsingular-basis}.
For every $g$ fixing $\Lambda$ and $\theta(z)$ there is
$G_g\in\operatorname{Mat}_d(A)$ with $g(Z)=ZG_g$.
\end{checkpointtheorem}

\begin{proof}
Apply Lemma~\ref{det10-full-span} to
$UW=(E\tau)^kI=E^k(\tau^kI)$ to obtain
$Q'\in\operatorname{Mat}_d(A)$ with $QQ'=\tau^kI$.

Apply Lemma~\ref{det10-product-approximation} entrywise to
$U$, writing
\[
 U=V+(E\tau)^kR,\qquad
 V\in\operatorname{Mat}_d(A[1/p]),\quad
 R\in\operatorname{Mat}_d(B^+).
\]
Choose $n$ with $X=p^nV$ integral.  Since
$(E\tau)^kI=UW$, this says
$X=Up^n(I-WR)$, and therefore
$U(E^kp^n(I-WR))=E^kX$.
Lemma~\ref{det10-full-span} gives $X=QL_0$ with
$L_0\in\operatorname{Mat}_d(A)$.  Hence
\[
 U=Q\left(p^{-n}L_0+E^kQ'R\right)=QY
                  \quad\text{for }Y\in\operatorname{Mat}_d(B^+).
\]
The equation $UZ=E^kQ$ becomes $QYZ=QE^kI$.
Because $\det Q\ne0$ in the domain $B^+$, cancellation
gives $YZ=E^kI$.

For the final assertion, $g(E)=u_gE$ with $u_g\in A^\times$,
since $g$ preserves $\ker\theta$ and $E$ generates it.
The period-matrix Galois relation gives
\[
 U g(Z)=\rho_g g(UZ)=E^k u_g^k\rho_g g(Q).
\]
The rightmost matrix $u_g^k\rho_g g(Q)$ is integral.
Lemma~\ref{det10-full-span} writes it as $QG_g$.
Thus $Ug(Z)=UZG_g$.  The identity $UW=(E\tau)^kI$
implies $\det U\ne0$, so cancellation gives $g(Z)=ZG_g$.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixFrame}{L51-L247}{PeriodMatrixFrame},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

With $k=2h$, Theorem~\ref{det10-frame} supplies exactly
the three identities in \eqref{frame9-matrix-input}.
There is no remaining determinant or passage-from-$S$-span-to-$A$-span
hypothesis in this step.  The hypotheses to check are the
period-matrix axioms for $U=(E\tau)^hP$ and the explicit
basis conditions \eqref{det10-basis-span}--\eqref{det10-basis-denominator};
their constructions must be used together with this theorem.
The nonsingularity of the reduction follows from the field-of-norms
argument in Theorem~\ref{det10-determinant}.

\subsection{Integral period matrices in the tamely ramified case}
\label{close10-section}

\begin{checkpointtheorem}[The explicit frame exists for every crystalline lattice]
\label{close10-matrices}
Let $T$ be a crystalline lattice of rank $d$ on a Kummer chart,
with all Hodge--Tate jumps in $[-h,h]$, $h\ge0$.
There are an invariant crystalline period matrix
$P\in\mathrm{GL}_d(B_{\max})$ and matrices
\[
 Q,Q'\in\operatorname{Mat}_d(A),\qquad
 Z\in\operatorname{Mat}_d(S_B),\qquad
 Y\in\operatorname{Mat}_d(B^+)
\]
such that $U=(E\tau)^hP\in\operatorname{Mat}_d(B^+)$ and
\begin{equation}
 QQ'=\tau^{2h}I_d,\qquad UZ=E^{2h}Q,\qquad YZ=E^{2h}I_d,
 \qquad \det Q\notin pA.
 \label{close10-constructed-matrices}
\end{equation}
Thus the matrices satisfy \eqref{frame9-matrix-input}, by the classical
period comparisons specified in \hyperref[period10-section]{the period-matrix construction}
and the determinant criterion of Theorem~\ref{det10-determinant}.
\end{checkpointtheorem}

\begin{proof}
Apply Theorem~\ref{period10-matrix} with $a=b=h$ and
$k=2h$.  It verifies all the period-matrix properties,
including scalar-map stability and the Galois relation.
Theorem~\ref{basis10-existence} then constructs $Q,Z$ and
proves the basis identities \eqref{basis10-basis-package}.
These are exactly \eqref{det10-basis-span} and
\eqref{det10-basis-denominator}.
Lemma~\ref{det10-basis-transport} gives
$\det Q\notin pA$; Theorem~\ref{det10-frame} gives $Q',Y$
and the three identities.  Thus no matrix-existence
assumption remains in the statement.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/FrameTheorem}{L219}{FrameTheorem},
\rangeref{Lib/PadicHodge/Kisin/PeriodMatrixFrame}{L452}{PeriodMatrixFrame}}
\end{proof}

\begin{checkpointcorollary}[The exponent in the tame cup-product bound]
\label{close10-tame-exponent}
Retain the representation, type, opposite-window and size hypotheses
of Theorem~\ref{cryst8-tame-exponent}, including crystallinity of
the specified lattices and cocycle extensions on its common tame
chart.  No additional frame-existence or period-depth hypothesis
is required.  The three period estimates hold for the actual
form-defined modules, with the common correction multiplier in
$S$ as in Theorem~\ref{tame9-strong-lift}.
Writing
\[
                         \kappa=r^2(N+1)^2,
\]
the resulting cup products are killed by
\begin{equation}
                         p^{\,3\kappa+96(\eta+W)+8}.
 \label{close10-tame-bound}
\end{equation}
In particular the previous allowance
$p^{\,3\kappa+150(\eta+W+1)}$ remains valid.
\end{checkpointcorollary}

\begin{proof}
Every crystalline lattice in the three extensions and every
extension attached to an admissible pairing has finitely many
jumps.  Choose an integer $h$ bounding their absolute values
for each lattice.  Theorem~\ref{close10-matrices} supplies
all matrices assumed in Corollary~\ref{close9-tame-exponent}.
That corollary and its proved continuous cup primitive give
\eqref{close10-tame-bound}.  Its numerical exponent involves
the stated type and window bounds, not the auxiliary denominator
in Lemma~\ref{basis10-uniform}; the latter denominator
was cancelled in Lemma~\ref{basis10-detection}.
Finally
$96(\eta+W)+8\le150(\eta+W+1)$.
\proofcode{, comparison}{With \(a=0\), the gap bound below gives \(3\kappa+2C\), where \(C\le48(\eta+W)+4\). The formal tame-type theorem uses \(3(\kappa+C)\).
\src{New/Congruences/Lifting/DeepPoints}{164}{isScaledCupCoboundary_of_gap},
\src{New/Congruences/Lifting/CupOrthogonalityBounds}{532}{hasCupExponent_of_isTameType}}
\end{proof}

\paragraph{From the frame to the local loss.}
\label{close10-frontier}
Theorem~\ref{det10-frame} supplies the integral frame and its transport
under Frobenius and Galois. For a nonzero pole, the new issue is to
annihilate the cokernels with a controlled exponent.
Theorems~\ref{poles11-unramified-trade} and~\ref{poles11-sparse-killer}
give the annihilators and Theorem~\ref{deep11-three-cokernel} converts
them into a cup-product bound. The small-loss estimate is
Corollary~\ref{loss11-one-place}, and the estimate for all prime ranges
is Corollary~\ref{loss12-one-place}.

\subsection{Quantitative annihilators beyond the zero-pole case}
\label{poles11-section}

The integral frame now allows the lifting-ideal calculation to continue
with a nonzero power of $E$.  We first record the chart calculation at
every Frobenius level, including its zero step.  We then prove a family
of actual cokernel annihilators and a contraction estimate along several
successive letters.  These arguments use the constructed period frame;
they require no additional analytic-radius assertion.

Keep $A,S,E,z,\tau$ and the actual ideals
$I_{\ell,i}$ and $J_{\ell,i}(r)=I_{\ell,i}+(r)$ from
\eqref{ideals9-lifting-ideals}.  Write
\[
 E_a=\varphi^a(E),\qquad \theta_a=\theta\varphi^{-a},\qquad
 \delta=z\tau,\qquad
 d=\begin{cases}0,&e=1,\\ v_p(e)+1,&e>1.\end{cases}
\]
The integer $e$ is the ramification index of the chart.
Valuations are normalized by $v_p(p)=1$, and $v_p(0)=0$ only
when it occurs in the definition of a step cost.

\begin{checkpointlemma}[Kummer shifts on an Eisenstein chart]
\label{poles11-kummer-shifts}
Let $K_0=\operatorname{Frac}(\Lambda)$ be unramified over
$\mathbb Q_p$, let $K=K_0(\pi)$ be totally ramified with
uniformizer $\pi$, and form the chart from compatible roots
$\pi_r^{p^r}=\pi$, with $z=[\pi^\flat]$.
For every integer $m$ there is $g_m\in G_K$ fixing $\Lambda$
such that
\[
                 g_m(z)=[\epsilon]^m z.
\]
The same statement holds in the inverse image of $G_K$ under
a surjection onto the ambient Galois group.  In particular the
ordinary lowering and height recurrence of
Theorem~\ref{ideals9-ordinary-lowering} and
Theorem~\ref{ideals9-height-recurrence} hold on these charts,
including ramified charts with $p\mid e$.
\end{checkpointlemma}

\begin{proof}
The polynomial $X^{p^r}-\pi$ is Eisenstein over $K$ and remains
Eisenstein over every finite unramified extension of $K$.
Consequently inertia in $G_K$ acts transitively on its roots.
There is therefore an inertia element sending $\pi_r$ to
$\epsilon_r^m\pi_r$.  The sets of such elements are nonempty
closed subsets of the compact inertia group and are nested as
$r$ increases.  Their intersection supplies $g_m$.
It fixes $K$, hence $\Lambda$, and the action on the compatible
tower gives the displayed identity.

The earlier ordinary-lowering proof used precisely the shift
$g_1$, the scalar identities $E\equiv p\pmod z$ and
$\varphi z=z^p$, and the frame, common-correction and divided-
difference statements.  Those scalar identities and period
statements hold on the present chart.  The proof of
\eqref{ideals9-scalar-lte} and both lowering formulas therefore
applies verbatim.  Existence of an initial exponent, height raising, and
$z^e\in(E,p)S$ give the same least-exponent recurrence.
No prime-to-$p$ assumption on $e$ enters these steps.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/KummerChartExistence}{L306}{KummerChartExistence}}
\end{proof}

The following statements use these local charts.  More generally
their proofs apply whenever the chart subgroup has the shifts just
constructed and fixes $\Lambda$ and $\theta(z)$.
These are the defining conditions on the Kummer chart used here.

\begin{checkpointlemma}[Scalar steps at every Frobenius level]
\label{poles11-scalar-all-levels}
For every $a\ge0$ and every nonzero integer $j$, put
\[
                         c_a(j)=v_p(j)+d+3a.
\]
There are $g\in H$, $\Omega\in A^\times$ and $\upsilon,X\in A$
such that
\begin{equation}
 \begin{gathered}
 gE_a=\Omega E_a,\qquad
 E_a\mid gs-s\quad(s\in S),\\
 \delta X=\Omega^j-1,\qquad
 \upsilon X-p^{c_a(j)}\in E_aA.
 \end{gathered}
 \label{poles11-scalar-data}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Take $g=g_{p^a}$ from Lemma~\ref{poles11-kummer-shifts} and write
$gE=\omega E$ with $\omega\in A^\times$.
Since $g$ commutes with Frobenius, take $\Omega=\varphi^a\omega$.
The difference $gz-z=([\epsilon]^{p^a}-1)z$ is divisible by
$E_a$; continuity and the fact that $g$ fixes $\Lambda$ give
$E_a\mid gs-s$ for all $s\in S$.

The scalar chart difference gives $\delta\mid\omega-1$.
Also $\delta\mid\varphi^a\delta$, since
$\varphi^a z=z^{p^a}$ and $\tau\mid\varphi^a\tau$.
Thus $\delta\mid\Omega^j-1$, for positive or negative $j$;
define $X$ by the third equation in
\eqref{poles11-scalar-data}.

We give the quantitative part explicitly.  As in
Lemma~\ref{deep9-scalar-step}, write $F(z)=EG$ with
$F$ monic Eisenstein of degree $e$ and $G\in S^\times$.
The derivative calculation there proves
$v_p(F'(\pi))\le d$, where $\pi=\theta z$.
Taylor expansion now uses the increment
\[
 gz-z=E\delta u\sum_{r=0}^{p^a-1}[\epsilon]^r,
                    \qquad u\in A^\times.
\]
After division by $E$ and application of $\theta$, it gives
\[
 \theta(\omega-1)\theta G
       =F'(\pi)\theta\delta\,\theta u\,p^a.
\]
The images of $G$ and $u$ are units.  Hence
\[
 v_p(\theta\delta)+a
 \le v_p\bigl(\theta(\omega-1)\bigr)
 \le v_p(\theta\delta)+a+d.
\]
Here $v_p(\theta\delta)=1/e+1/(p-1)>1/(p-1)$.
The strict lifting-the-exponent calculation in
Lemma~\ref{deep9-scalar-step} therefore gives
\[
 v_p\bigl(\theta(\omega^j-1)\bigr)
       \le v_p(j)+d+a+v_p(\theta\delta).
\]
Applying $\theta_a$ to $\delta X=\varphi^a(\omega^j-1)$ yields
\[
 v_p(\theta_a X)
       \le v_p(j)+d+a+v_p(\theta\delta)-v_p(\theta_a\delta)
       \le v_p(j)+d+3a.
\]
For the last inequality, it is equality of the extra terms when
$a=0$; if $a\ge1$, use
$v_p(\theta\delta)\le2\le2a$ and
$v_p(\theta_a\delta)>0$.
The denominator is nonzero, so
$p^{c_a(j)}/\theta_a X\in\mathcal O_C$.
Lift this element through the surjection $\theta_a:A\to\mathcal O_C$.
Its lift $\upsilon$ gives the final congruence, since
$\ker\theta_a=E_aA$.
This reconstructs
\Slink{New/Congruences/Lifting/ExponentLattices}{L185-L250}
{the nonzero depth step at every level}.
\proofcode{}{\rangeref{New/Congruences/Lifting/ExponentLattices}{L185-L250}{ExponentLattices}}
\end{proof}

\begin{checkpointlemma}[The zero step by finite averaging]
\label{poles11-zero-average}
For $a\ge0$ put $c_a(0)=d+3a$ and $N=p^{c_a(0)}$.
There are $t_0,\ldots,t_{N-1}\in H$ such that
\begin{equation}
 E_a\mid g\left(\sum_{l=0}^{N-1}t_l s\right)
                       -\sum_{l=0}^{N-1}t_l s
                   \quad(g\in H,\ s\in S).
 \label{poles11-average-invariant}
\end{equation}
If $v\in\mathcal K_a\cap B_{\rm dR}^+$, then
$\sum_l t_l v$ has residue in $K=\mathbb Q_p^{\rm alg,H}$.
\end{checkpointlemma}

\begin{proof}
Choose $t_l=g_l$ in Lemma~\ref{poles11-kummer-shifts}.
Let $\pi_a=\theta_a z$ and $\zeta=\theta_a[\epsilon]$.
Then $\pi_a^{p^a}=\pi$, and $\zeta$ is a primitive
$p^a$-th root of unity.  Every $\theta_a s$, $s\in S$,
is a polynomial of degree less than $ep^a$ in $\pi_a$ with
coefficients in the unramified ring $\Lambda$.
Indeed $\pi_a$ is a uniformizer with Eisenstein polynomial
$F(X^{p^a})$, and convergent power series reduce by this
polynomial to the displayed finite module.
On a monomial $w\pi_a^m$, the sum over the chosen shifts is
\[
 w\pi_a^m\sum_{l=0}^{N-1}\zeta^{lm}
 =\begin{cases}
      Nw\pi^{m/p^a},&p^a\mid m,\\
      0,&p^a\nmid m.
   \end{cases}
\]
The geometric sum vanishes in the second case because
$p^a\mid N$.  The first expression is fixed by $H$.
This proves \eqref{poles11-average-invariant}.

For the final assertion we justify passage to the entire value
field, rather than just $S$.  Choose $b\in A$ and $M\ge0$
with $p^Mv-\varphi^{-a}b\in\operatorname{Fil}^1$.
The scalar extension of
$\varphi^{-a}\lambda_0\varphi^a$, as in
Lemma~\ref{frame9-scalar-orders}, fixes $\mathcal K_a$ and
preserves filtration.  It therefore gives
\[
 p^Mv-\varphi^{-a}\lambda_0(b)\in\operatorname{Fil}^1.
\]
Thus the residue of $v$ lies in $K(\pi_a)$ and is a
$p^{-M}$-multiple of an element of $\theta_a(S)$.
The polynomial calculation just made shows that its sum over
the shifts has residue in $K$.  This is the averaging argument of
\Slink{New/Congruences/Lifting/ExponentLattices}{L270-L309}
{the source's zero depth step}.
\proofcode{}{\rangeref{New/Congruences/Lifting/ExponentLattices}{L270-L309}{ExponentLattices}}
\end{proof}

\begin{checkpointtheorem}[An operator for every level and every depth]
\label{poles11-all-level-operator}
For $a\ge0$, $j\in\mathbb Z$, put
$c_a(j)=v_p(j)+d+3a$, with $v_p(0)=0$.
There is a single additive map $A_{a,j}:M\to M$, valid
simultaneously for all letters and invariant forms, with these
properties:
\begin{enumerate}
\item if $x$ lies over a constant and has depth $o$, then
$A_{a,j}x-p^{c_a(j)}x$ lies over zero and has orders $o$;
\item if the value of a form at level $a$ on $x$ is a fixed-field
constant modulo $\operatorname{Fil}^j$, its value on $A_{a,j}x$
is a fixed-field constant modulo $\operatorname{Fil}^{j+1}$.
\end{enumerate}
In particular, on an unramified chart a level-zero step that is
zero or prime to $p$ is free, and the corresponding level-one
step costs at most $3$.
\end{checkpointtheorem}

\begin{proof}
Let $r:M_A\to M$ be the retraction of
Lemma~\ref{frame9-vector-retraction}.
For $j\ne0$ take the scalar data from
Lemma~\ref{poles11-scalar-all-levels}, and set
\[
 A_{a,j}x=r\left(p^{c_a(j)}x
                  -\upsilon\frac{gx-x}{\delta}\right).
\]
The localized divided difference lies in $M_A$ and preserves
all its asserted orders by
Lemmas~\ref{loc9-galois-difference} and
\ref{loc9-order-preservation}.  Retraction preserves these
orders and the zero parameter projection, proving the first
property.

For the second property write the level-$a$ form value as
$v=c+y$, with $c\in K$ fixed and
$y\in\mathcal K_a\cap\operatorname{Fil}^j$.
The element $\varphi^{-a}E_a$ is a de Rham uniformizer, and
$y=(\varphi^{-a}E_a)^j q$ with
$q\in\mathcal K_a\cap B_{\rm dR}^+$.
The residue argument in the preceding lemma, now using the
single $g$ which fixes $S$ modulo $E_a$, shows
$gq-q\in\operatorname{Fil}^1$.
Consequently
\[
 gy-(\varphi^{-a}\Omega)^j y\in\operatorname{Fil}^{j+1}.
\]
The image of $\delta$ under $\varphi^{-a}$ is a de Rham unit.
Divide the last congruence by it and use
$\upsilon X\equiv p^{c_a(j)}\pmod {E_a}$.
The level-$a$ value before retraction is then congruent to
$p^{c_a(j)}c$ modulo $\operatorname{Fil}^{j+1}$.
The retraction preserves that congruence by
Lemma~\ref{frame9-vector-retraction}.

For $j=0$ use the averaging elements of
Lemma~\ref{poles11-zero-average}, and put
\[
                         A_{a,0}x=r\left(\sum_{l=0}^{N-1}t_lx\right).
\]
The difference from $Nx$ is a sum of Galois differences, so
the first property again holds.  A value which is constant
modulo $\operatorname{Fil}^0$ is integral, since every element
of the embedded fixed field belongs to $B_{\rm dR}^+$.
The averaging lemma
makes its residue a fixed-field constant.  Retraction retains
this congruence.  This proves the second property also at zero.
\proofcode{}{\rangeref{New/Congruences/Lifting/ExponentLattices}{L1152}{ExponentLattices},
\rangeref{New/Congruences/Lifting/SidePoints}{L647}{SidePoints}}
\end{proof}

\begin{checkpointcorollary}[The exponent in a composition of depth operators]
\label{poles11-finite-composition}
Let $\Sigma\subset\mathbb N\times\mathbb Z$ be finite.
Suppose it contains every pair $(a,j)$ occurring in an increase
from a depth function $o$ to a larger depth function $o'$ on
the prescribed jumps.  A point over $p^\kappa c$, with orders
$\ell$ and depth $o$, can be replaced by a point over
\[
                 p^{\kappa+C}c,\qquad
                 C=\sum_{(a,j)\in\Sigma}c_a(j),
\]
with the original orders $\ell$ and depth $o'$.
It consequently has the improved orders of
Lemma~\ref{deep9-improved-orders}.
\end{checkpointcorollary}

\begin{proof}
At each level use the operators of the preceding theorem in
increasing order of $j$, and process the finitely many levels
in any order.  The correction term has the orders of the
current depth function.  Since these order modules are
Galois-stable, every depth already attained remains attained.
A single operator raises all forms at its level that require
the same step, so each pair $(a,j)$ is charged once.
The original orders are preserved because a vector having
those orders is already invariant modulo the same order
module.  Parameter projection multiplies by $p^{c_a(j)}$ at
each step.  This is the argument of
Lemma~\ref{deep9-depth-composition} with a finite set of levels.
\proofcode{}{\rangeref{New/Congruences/Lifting/SidePoints}{L733}{SidePoints}}
\end{proof}

\begin{checkpointlemma}[Removing the modulus and lowering a monomial]
\label{poles11-lowering}
For $m\le n$, if $p^cz^n\in J_{0,i}(r)$ and
\[
           c+n+v_p(n!)\le b+m+v_p(m!),
\]
then $p^bz^m\in J_{0,i}(r)$.
Also, if $p^b\in J_{\ell,i}(p^{b+1})$, then
\begin{equation}
                  J_{\ell,i}(p^{b+1})=I_{\ell,i}.
 \label{poles11-modulus-removal}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Apply the level-zero ordinary step from exponent $n$ down to
$m$.  Its total cost is
$n-m+v_p(n!)-v_p(m!)$.
For the second statement write
$p^b=s+p^{b+1}u$ with $s\in I_{\ell,i}$.
Then $s=p^b(1-pu)$, and $1-pu$ is a unit of the
$p$-adically complete ring $A$.  Thus $p^b\in I_{\ell,i}$,
and hence $(p^{b+1})\subseteq I_{\ell,i}$.
\proofcode{}{\rangeref{New/Congruences/Lifting/CupProductBound}{L671}{CupProductBound},
\rangeref{New/Congruences/Lifting/CupProductBound}{L1028}{CupProductBound}}
\end{proof}

\begin{checkpointtheorem}[The unramified trade between $p$ and $E$]
\label{poles11-unramified-trade}
Let the chart be unramified, normalized by $E=z+p$, and let
$p\ge5$.  Let $T$ be any of the crystalline cocycle
extensions under consideration.  If all its jumps at all
letters are at most $(p-3)n$, where $n\ge0$, then
\begin{equation}
                        (p,E)^n\subseteq I_{0,i}
                            \quad\text{for every letter }i.
 \label{poles11-ideal-trade}
\end{equation}
In particular $p^sE^t$ kills the actual standard-period
cokernel for every index whenever $s,t\ge0$, $s+t=n$.
There is no lower bound on the jumps in this statement.
\end{checkpointtheorem}

\begin{proof}
The least-exponent bound of
Theorem~\ref{ideals9-height-recurrence}, now justified by
Lemma~\ref{poles11-kummer-shifts}, supplies $b\ge0$ with
\[
 z^b\in J_{0,i}(p^{n+1})\quad\text{for every }i,\qquad
             (p-1)b\le (p-3)n+n=(p-2)n.
\]
Legendre's formula gives $(p-1)v_p(b!)\le b$.  Therefore
\[
 (p-2)\bigl(b+v_p(b!)\bigr)
 \le(p-2)b+(p-1)v_p(b!)
 \le(p-1)b\le(p-2)n,
\]
and $b+v_p(b!)\le n$.

For each $0\le m\le n$ we claim
$p^{n-m}z^m\in J_{0,i}(p^{n+1})$.
If $m\ge b$, this is an ideal multiple of $z^b$.
If $m<b$, Lemma~\ref{poles11-lowering} applies because
\[
 b-m+v_p(b!)-v_p(m!)\le n-m.
\]
The case $m=0$ gives $p^n\in J_{0,i}(p^{n+1})$.
Equation~\eqref{poles11-modulus-removal} drops the modulus,
so all the displayed monomials belong to $I_{0,i}$.
They generate $(p,z)^n$, which equals $(p,E)^n$ since $E=z+p$.
This proves \eqref{poles11-ideal-trade} and includes $n=0$.
The only jump condition used in the proof of the two height inclusions
is an upper bound, so negative jumps incur no added shift.
This gives the conclusion of
\Slink{New/Congruences/Lifting/CupProductBound}{L1140-L1191}
{\nolinkurl{killsCokernel_of_isUnramified}} for the actual modules.
\proofcode{}{\rangeref{New/Congruences/Lifting/CupProductBound}{L1140-L1191}{CupProductBound}}
\end{proof}

\begin{checkpointlemma}[Trading one $E$ for one $z$ at level one]
\label{poles11-E-trade}
If $p^cz^aE^n\in J_{1,i}(r)$, then
\begin{equation}
        p^{c+dn+v_p(n!)}z^{a+n}\in J_{1,i}(r).
 \label{poles11-E-trade-equation}
\end{equation}
\end{checkpointlemma}

\begin{proof}
It suffices to trade a single factor when $n\ge1$.
Use Lemma~\ref{poles11-scalar-all-levels} at level zero
and step $n$, writing its data as
\[
 gE=\omega E,\qquad
 \delta X=\omega^n-1,\qquad
 \upsilon X=p^{v_p(n)+d}+Eb_1.
\]
The scalar chart difference gives
$gz=z(1+\tau Ev)$ with $v\in A$; choose $b_2\in A$ such that
$(1+\tau Ev)^a=1+\tau Evb_2$.
For $f=p^cz^aE^n$ set
\[
 s=p^{c+v_p(n)+d}z^{a+1}E^{n-1},\qquad
 \beta=zb_1+\upsilon vb_2\omega^n.
\]
Direct expansion gives
\[
                    \delta E(s+\beta f)=z\upsilon(gf-f).
\]
The multiplier $f$ belongs to $S$, so the common-correction
condition of Lemma~\ref{ideals9-difference-operator} applies
and puts $s$ in the same level-one ideal.
Repeating for $n,n-1,\ldots,1$ has total cost
$dn+v_p(n!)$ and proves the assertion.  This is
\Slink{New/Congruences/Lifting/CupProductBound}{L931-L989}
{the $E$-to-$z$ trade}.
\proofcode{}{\rangeref{New/Congruences/Lifting/CupProductBound}{L931-L989}{CupProductBound}}
\end{proof}

\begin{checkpointlemma}[Frobenius contraction on successive eigenspaces]
\label{poles11-letter-contraction}
Suppose $z^a\in J_{0,j}(r)$ for every letter $j$.
Fix a letter $i$ and an integer $J\ge0$.
If all jumps at the letters $\sigma^t i$, $1\le t\le J$,
are at most $\omega'\ge0$, then there are $c,n\ge0$ with
\begin{equation}
 \begin{gathered}
 p^cz^n\in J_{0,i}(r),\qquad
 c\le J\bigl(d\omega'+v_p(\omega'!)\bigr),\\
 n\le\frac{a}{p^J}+\frac{\omega'}{p-1}.
 \end{gathered}
 \label{poles11-contraction-bounds}
\end{equation}
The last inequality is an inequality of real numbers.
\end{checkpointlemma}

\begin{proof}
For one step, raise $p^cz^n$ from level zero to level one by
multiplying by $E^{\omega'}$, and apply
Lemma~\ref{poles11-E-trade}.
Here height raising uses only the jump bound at the current
letter: for $x$ in that letter of $N_A(T)$, the first positive
Frobenius test on $\varphi^{-1}(E^{\omega'}x)$ is
$E^{\omega'}\lambda(x)$, whose order is nonnegative by the
current-letter bound.  Every later positive Frobenius test is
already integral by $x\in N_A(T)$.  This is the letterwise
version of the proof of Lemma~\ref{ideals9-seed-and-height}.
This gives $p^{c+d\omega'+v_p(\omega'!)}z^{n+\omega'}$
at level one.  The factorial descent of
Lemma~\ref{ideals9-factorial-descent} then gives at the
preceding letter
\[
 p^{c+d\omega'+v_p(\omega'!)}
                   z^{\lfloor(n+\omega')/p\rfloor}.
\]
The last descent has zero extra cost, because the integers
between $p\lfloor(n+\omega')/p\rfloor+1$ and $n+\omega'$
are prime to $p$.
Apply this step $J$ times, starting at $\sigma^J i$.
The costs add, and the exponents obey
$n_{r+1}\le(n_r+\omega')/p$.
Thus
\[
 n_J\le\frac a{p^J}+\omega'\sum_{r=1}^Jp^{-r}
                 \le\frac a{p^J}+\frac{\omega'}{p-1}.
\]
\proofcode{}{\rangeref{New/Congruences/Lifting/CupProductBound}{L1191}{CupProductBound}}
\end{proof}

\begin{checkpointtheorem}[A cokernel bound from $J$ successive eigenspaces]
\label{poles11-sparse-killer}
Suppose every jump for every index is at most $\omega\ge0$,
and every jump at $\sigma^t i$, $1\le t\le J$, is at most
$\omega'\ge0$.  If
\begin{equation}
 8e\le p^{J+1},\qquad
 2Jd\omega'+\frac{(2J+4)\omega'}{p-1}
             +\frac{8e\omega}{p^{J+1}}\le\kappa,
 \label{poles11-sparse-numerical}
\end{equation}
where $\kappa$ is a nonnegative integer, then
\begin{equation}
                            p^\kappa\in I_{0,i}.
 \label{poles11-sparse-conclusion}
\end{equation}
Thus $p^\kappa$ kills the actual standard-period cokernel
at that letter.
\end{checkpointtheorem}

\begin{proof}
Use the height recurrence modulo $p^{\kappa+1}$ to find
$a\ge0$ with
\[
 z^a\in J_{0,j}(p^{\kappa+1})\quad\text{for every }j,\qquad
               (p-1)a\le e(\omega+\kappa).
\]
Lemma~\ref{poles11-letter-contraction} supplies $c,n$ with
the membership there and
\[
 c\le Jd\omega'+\frac{J\omega'}{p-1},\qquad
 n\le\frac{e(\omega+\kappa)}{(p-1)p^J}
                       +\frac{\omega'}{p-1}.
\]
Using $v_p(n!)\le n/(p-1)$ and $p/(p-1)\le2$, we obtain
\begin{align*}
 c+n+v_p(n!)
 &\le Jd\omega'+\frac{(J+2)\omega'}{p-1}
                   +\frac{4e(\omega+\kappa)}{p^{J+1}}\\
 &\le Jd\omega'+\frac{(J+2)\omega'}{p-1}
                   +\frac{4e\omega}{p^{J+1}}+\frac\kappa2
 \le\kappa.
\end{align*}
For the first inequality we also used
$p^2/(p-1)^2\le4$; the second uses $8e\le p^{J+1}$;
the last is exactly the second inequality in
\eqref{poles11-sparse-numerical}, divided by two.
Lemma~\ref{poles11-lowering} now removes $z^n$, giving
$p^\kappa\in J_{0,i}(p^{\kappa+1})$.
The same lemma drops the modulus and proves
\eqref{poles11-sparse-conclusion}.
This reconstructs
\Slink{New/Congruences/Lifting/CupProductBound}{L1193-L1243}
{the successive-letter cokernel estimate}, including the
absorption of the initial $\kappa$ in its own seed bound.
\proofcode{}{\rangeref{New/Congruences/Lifting/CupProductBound}{L1193-L1243}{CupProductBound}}
\end{proof}

\paragraph{Application to the local cup product.}
Theorems~\ref{poles11-unramified-trade} and
\ref{poles11-sparse-killer} concern the actual standard-exponent
modules and may be applied separately to each of the two cocycle
extensions and to the extension associated with their admissible
pairing.  They supply precisely $p^\kappa E^a$ or $p^\kappa$
annihilators; their proofs impose upper bounds on jumps and do
not change any negative jump.  Additional jump-window, pole-gap,
or multiplicity conditions belong to the subsequent cup and
colength arguments and are not included implicitly here.

\subsection{Pole order and the cup-product bound}
\label{deep11-section}

We now allow the period cokernel to be killed by $p^\kappa E^a$
instead of $p^\kappa$.  The exponent $a$ is a nonnegative integer;
we use $m$ for the inverse-Frobenius level.  All parameters
$\kappa,a,t,\eta,W,b_i,C$ below are nonnegative integers.
Work on one of the
local Kummer charts of Lemma~\ref{poles11-kummer-shifts}, with
chart subgroup $H$.  All cocycle extensions in this subsection
are crystalline on $H$.  The integral frames exist by
Theorem~\ref{close10-matrices}.  The localized modules, retractions,
and level-zero depth operators are those of
Lemmas~\ref{loc9-galois-difference}, \ref{frame9-vector-retraction},
and Theorem~\ref{poles11-all-level-operator}.  Thus the finite
composition argument of Lemma~\ref{deep9-depth-composition}
applies on these charts.  Cup-coboundary conclusions are first
asserted on $H$.  They descend to an ambient group $G$ whenever
$H$ is open in $G$ and $[G:H]$ is prime to $p$; no such index
condition is needed for the conclusion on $H$ itself.

Let $U_i,U_i'$ be the jump sets of the two cocycle extensions at a
letter $i$; these sets include the parameter jump $0$.  A third
extension is attached to the crystalline error of the admissible
pairing, as in Lemma~\ref{deep9-safety-rule}.  An assertion that
$p^\kappa E^a$ kills a period cokernel means precisely
$p^\kappa E^a\in I_{0,i}$ for the lifting ideal
\eqref{ideals9-lifting-ideals}.  Put
\[
 O_a(m,u)=\begin{cases}-a-u,&m=0,\\-u,&m>0,\end{cases}
 \qquad
 D_{a,t}(m,u)=\begin{cases}a+t-u,&m=0,\\-u,&m>0.\end{cases}
\]
Thus $O_0$ is the standard order function.  Throughout, $d_0$ is
the different allowance of Lemma~\ref{poles11-scalar-all-levels}, and
$c(j)=v_p(j)+d_0$, with $v_p(0)=0$.

\begin{checkpointlemma}[A cokernel annihilator gives a point with the stated pole]
\label{deep11-pole-point}
If $p^\kappa E^a\in I_{0,i}$, then every parameter constant $c_i$
has a point in the localized integral period module lying over
$p^\kappa c_i$, with orders and depth $O_a$.
If every jump of the extension for every index is nonpositive,
then $1\in I_{0,i}$ for every $i$.
\end{checkpointlemma}

\begin{proof}
Apply Theorem~\ref{tame9-strong-lift} with
$f=p^\kappa E^a$, $r=0$, and $l=0$.  It gives
$x\in N_i$ over $p^\kappa E^a c_i$ with standard orders.
The point $E^{-a}x$ belongs to $M$ and lies over
$p^\kappa c_i$.  The scalar $E$ has order one at level zero
and order zero at every positive level, so its orders are $O_a$.
Order modules are Galois-stable, and therefore these orders are
also lower bounds for its depth.

For the last assertion, use Lemma~\ref{ideals9-seed-and-height}
with $n=0$.  It gives $A\otimes\widetilde T\subseteq
N_A(\widetilde T)$.  The underlying lattice vector $(0,c)$
lifts $c$, and the letter projector gives the required lift of
$c_i$.  Hence $1\in I_{0,i}$.
\proofcode{}{\src{New/Congruences/Lifting/SidePoints}{575}{pointsOver_nonempty_of_killsCokernel},
\src{New/Congruences/Lifting/CupProductBound}{1130}{killsCokernel_zero_zero_of_small_jumps}}
\end{proof}

\begin{checkpointlemma}[The pairing criterion when the third point has a pole]
\label{deep11-safety-rule}
Suppose $p^\kappa E^a$ kills the Tate-dual period cokernel at
the letter $l$ steps before $i$.  Define
\begin{equation}
 R_{l,a}(m,s)=
 \begin{cases}
 1,&m<l,\\
 a-s,&m=l,\\
 -s,&m>l.
 \end{cases}
 \label{deep11-rule}
\end{equation}
A first-side move over zero with orders $o(m,u)$ satisfies the pairing condition at a
second-side point of depth $d'(m,u')$ whenever
\[
 o(m,u)+d'(m,u')\ge R_{l,a}(m,u+u')
\]
for every level and pair of jumps.  The same criterion holds
with the sides exchanged.

More generally, let a third point lie over $p^\kappa$ before
the Frobenius shift, and suppose its shifted image under the
equivariant evaluation map $F$ has, on each adapted dual form,
order at least $q_l(m,-u-u'-1)$.  Then the sufficient condition is
\begin{equation}
 q_l(m,-u-u'-1)+o(m,u)+d'(m,u')\ge1.
 \label{deep11-general-safety}
\end{equation}
All inputs must belong to their localized period modules, as
in Lemma~\ref{deep9-safety-rule}.
\end{checkpointlemma}

\begin{proof}
Lemma~\ref{deep11-pole-point} supplies a Tate-dual point $\nu$
over $p^\kappa$ with orders $O_a$.  Let $q$ be the finite
coefficient exponent of the admissible pairing, and apply
$F(v,c)=p^qv+c\Phi$ from the proof of
Lemma~\ref{deep9-safety-rule}.
At a pair of jumps $u,u'$, the corresponding Tate-dual form has
jump $-u-u'-1$.  After applying $\varphi^l$, its orders are
at least
\[
 0\quad(m<l),\qquad u+u'+1-a\quad(m=l),\qquad
 u+u'+1\quad(m>l).
\]
Their sums with \eqref{deep11-rule} are one in all three cases.
The evaluation identity \eqref{deep9-dual-evaluation} therefore
has order at least one after inserting the move and the divided
Galois difference of the point at rest.  The latter division by
$\delta=z\tau$ preserves every integer order by
Corollary~\ref{loc9-order-preservation}.

The localized Tate-module membership, cancellation of its
denominators by the standard-order tests, and multiplication by
$\tau$ and then by $z$ are exactly the operations justified in
Lemma~\ref{deep9-safety-rule}.  They make the reduced value small
and give the required pairing condition with factor $p^\kappa$.
The same evaluation calculation proves
\eqref{deep11-general-safety}.  If the third point is specified
by an order function antitone in its jump variable, its bounds
pass through $F$ as follows.  Precompose an adapted form with
the integral equivariant map $F$; a form of type $w$ remains
of type $w$.  Its expansion in an adapted basis uses only
types $v\le w$, with fixed-field coefficients of de Rham
order at least zero.  Antitonicity bounds every term below
by the prescribed order at $w$.  This also justifies using
an improved, antitone order function in
\eqref{deep11-general-safety}.  In the special case $O_a$,
the extra pole changes only the middle entry of the order table.
\proofcode{}{\src{New/Congruences/Lifting/SafeMoves}{124}{isSafe_of_orders},
\src{New/Congruences/Lifting/SafeMoves}{349}{isSafeMoveFst_of_killsCokernel},
\src{New/Congruences/Lifting/SafeMoves}{369}{isSafeMoveSnd_of_killsCokernel}}
\end{proof}

\begin{checkpointlemma}[Depth removes a pole across the exact jump gap]
\label{deep11-remove-pole}
Suppose $p^\kappa E^a$ kills the cokernel at $i$ and
$U_i\cap[-a,0)=\varnothing$.  Let $J_i\subset\mathbb Z$ be
finite and contain every integer in
\[
 [-u-a,a+t-u)\qquad(u\in U_i),
\]
where $t\ge0$.  If $\sum_{j\in J_i}c(j)\le C$, then every
constant $c_i$ admits a point over $p^{\kappa+C}c_i$ with
standard orders $O_0$ and depth $D_{a,t}$.
\end{checkpointlemma}

\begin{proof}
Start with Lemma~\ref{deep11-pole-point} and apply
Lemma~\ref{deep9-depth-composition} using $J_i$; supply unused
cost by scalar multiplication.  All higher-level depths remain
$-u$.  At level zero the improved-order formula
\eqref{deep9-improved-formula} gives the required standard
order as follows.  If $u<-a$, the initial order $-a-u$ is
positive and the improved order is $a+t-u\ge-u$.
If $u\ge-a$, the jump gap gives $u\ge0$, and the improved
order is at least $\min(a+t-u,0)\ge-u$.
\proofcode{}{\src{New/Congruences/Lifting/DeepPoints}{128}{pointsOver_nonempty_of_gap}}
\end{proof}

The endpoint convention is necessary in this argument.  If
$-a\le u<0$, a nonzero fixed scalar has order zero, satisfies
the initial lower bound $-a-u\le0$, and has arbitrarily large
depth; it still fails the required standard bound $-u>0$.
The depth-improvement argument therefore cannot discard
$[-a,0)$ from its hypotheses.  The jump $0$ causes no such
obstruction.

\begin{checkpointtheorem}[The cup-product bound at nonnegative pole order]
\label{deep11-three-cokernel}
Suppose $p^\kappa E^a$ kills, for every index, the period
cokernels of the two cocycle extensions and the Tate-dual
extension of their admissible pairing.  Suppose
\begin{equation}
 \begin{split}
 U_i&\subseteq[-\eta,\eta]\cup-\varepsilon_i[b_i,b_i+W],\\
 U_i'&\subseteq[-\eta,\eta]\cup\varepsilon_i[b_i,b_i+W],
 \qquad \varepsilon_i\in\{1,-1\},
 \end{split}
 \label{deep11-opposite-windows}
\end{equation}
and both $U_i$ and $U_i'$ avoid $[-a,0)$.
For each $i$ let $J_i$ contain all the integer intervals
$[-u-a,a+\eta-u)$ with $u\in U_i\cup U_i'$, and suppose
$\sum_{j\in J_i}c(j)\le C$.  Then the tested cup products are
continuous coboundaries after multiplication by
\begin{equation}
                         p^{3\kappa+2C}.
 \label{deep11-exact-gap-exponent}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Lemma~\ref{deep11-remove-pole} gives points $x_i,x_i'$ over
$p^{\kappa+C}c_i,p^{\kappa+C}c_i'$, with standard orders
and depth $D_{a,\eta}$.  Put
$y_i=\varphi x_{i^-}$ and $y_i'=\varphi x_{i^-}'$.
Their orders are zero at level zero and $-u$ above it;
their depths are one at level zero, $a+\eta-u$ at level one,
and $-u$ above one, by Lemma~\ref{deep9-improved-orders}.

Suppose first that the negative far window is on the first
side.  Then $u\le\eta$ and $u'\ge-\eta$ at this letter.
The improved-order formula shows that $x_i$ has nonnegative
order at level zero.  The path
\[
 (y_i,y_i')\longrightarrow(x_i,y_i')
                   \longrightarrow(x_i,x_i')
\]
is safe.  For the first move use $R_{1,a}$.  At level zero
the order-depth sum is at least $0+1$; at level one it is
at least $-u+(a+\eta-u')\ge a-u-u'$; above one it is at
least $-u-u'$.  For the second move use $R_{0,a}$.
At level zero its order-depth sum is at least
\[
             a+\eta-u+\min(0,-u')\ge a-u-u',
\]
because $u'\ge-\eta$; at positive levels it is at least
$-u-u'$.  If the negative far window is on the second side,
reverse the roles and the order of the two moves.  Zero moves
put either path in the four-move format of
Theorem~\ref{deep9-safe-cup}.

For the additional condition on the two cocycles, the sum of the
two depths is $2(a+\eta)-u-u'$ at level zero and $-u-u'$
at every positive level.  These dominate $R_{0,a}$, since
$a,\eta\ge0$.  Lemma~\ref{deep11-safety-rule} proves
\eqref{deep9-cocycle-safety}.  Sum over the letters using
Lemma~\ref{deep9-letter-sum}, then apply the corrected Witt
cochain of Theorem~\ref{deep9-safe-cup}.  The exponent is
$(\kappa+C)+(\kappa+C)+\kappa=3\kappa+2C$.
Applied with ambient group $H$ itself, that theorem supplies
continuity of the primitive.  If $H\subseteq G$ has index
prime to $p$, its restriction--corestriction argument also
descends the vanishing to $G$.
\proofcode{}{\src{New/Congruences/Lifting/DeepPoints}{164}{isScaledCupCoboundary_of_gap}}
\end{proof}

\begin{checkpointcorollary}[The numerical bound under the gap hypothesis]
\label{deep11-numerical-gap}
Retain the cokernel, opposite-window, and jump-gap hypotheses of
Theorem~\ref{deep11-three-cokernel}, and put $n=6(a+\eta+W)$.
Suppose no nonzero multiple of $p$ lies
within distance $n$ of $0$ or $\pm b_i$, at any letter.
Then one may take
\begin{equation}
 C=(8n+4)d_0=(48(a+\eta+W)+4)d_0,
 \qquad H=3\kappa+2C.
 \label{deep11-gap-allowance}
\end{equation}
In particular the source allowance $H=3(\kappa+C)$ is valid.
\end{checkpointcorollary}

\begin{proof}
Take
\[
 J_i=([-n,n]\cup[b_i-n,b_i+n]\cup[-b_i-n,-b_i+n])
                 \cap\mathbb Z.
\]
If $u\in[-\eta,\eta]$, every required step lies between
$-a-\eta$ and $a+2\eta$; if $u$ belongs to a far window,
it lies within $a+\eta+W$ of the opposite far centre.
These intervals are contained in $J_i$.  The gap condition
gives $v_p(j)=0$ for all $j\in J_i$, using $v_p(0)=0$.
Finally $|J_i|\le3(2n+1)\le8n+4$.
Apply Theorem~\ref{deep11-three-cokernel} and use $C\ge0$.
\proofcode{, comparison}{The gap argument gives \(3\kappa+2C\). The formal theorem covering both the gap and nonpositive cases uses \(3(\kappa+C)\).
\src{New/Congruences/Lifting/DeepPoints}{69}{sum_cost_le_of_noMultipleNear},
\src{New/Congruences/Lifting/DeepPoints}{164}{isScaledCupCoboundary_of_gap},
\src{New/Congruences/Lifting/DeepPoints}{378}{isScaledCupCoboundary_of_killsCokernel}}
\end{proof}

\subsubsection*{An unramified chart with one nonpositive side}

For the next result the chart is unramified, so $d_0=0$.
The jump gap below zero will be replaced by a sign condition
on the second side.  Its pole-free initial lift comes from
the last assertion of Lemma~\ref{deep11-pole-point}.

\begin{checkpointlemma}[Free deepening for a nonpositive side]
\label{deep11-nonpositive-points}
Suppose $U_j'\subseteq[-\eta,0]$ for every index and the
chart is unramified.  Let $a,t,n\ge0$, $t\ge\eta$,
$a+t+\eta\le n$, and assume no nonzero multiple of $p$
is within distance $n$ of zero.  There are points $x_i'$
over $c_i'$ with standard orders and depth $D_{a,t}$.
For $y_i'=\varphi x_{i^-}'$, there is also a point $q_i'$
over $c_i'$ whose orders are zero at level zero and $-u'$
above zero, and whose depth is at least
\begin{equation}
 \begin{cases}
 a+t-u',&m=0,\\
 t-u',&m=1,\\
 -u',&m>1.
 \end{cases}
 \label{deep11-stop-depth}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Start from the standard point of
Lemma~\ref{deep11-pole-point} with $\kappa=a=0$.
Raise its level-zero depth from $-u'$ to $a+t-u'$.
All steps lie in $[0,a+t+\eta]\subseteq[0,n]$.
Each has cost zero, so Lemma~\ref{deep9-depth-composition}
gives $x_i'$ over the unchanged constant with its original
standard orders.

The point $y_i'$ has order zero and depth at least one at
level zero.  At level one it has standard order $-u'$ and
depth $a+t-u'\ge t-u'$, while above one it has standard
orders and depth.  Raise only its level-zero depth to
$a+t-u'$.  The needed steps again belong to $[0,n]$ and
cost zero.  The depth-composition lemma preserves the
other levels and all original orders, proving the result.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/DeepPoints}{L378-L409}{DeepPoints},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The nonpositive-side cup estimate]
\label{deep11-nonpositive}
Suppose the chart is unramified and $p^\kappa E^a$ kills,
for every index, the cokernels of the first side and of
the Tate-dual side of its admissible pairing.  Suppose
the first jump sets satisfy the first inclusion in
\eqref{deep11-opposite-windows}, and
$U_i'\subseteq[-\eta,0]$ for every index.
Put $n=6(a+\eta+W)$ and assume the same no-multiple
condition around $0,\pm b_i$ as in
Corollary~\ref{deep11-numerical-gap}.
Then the tested cup products are continuous coboundaries
after multiplication by
\begin{equation}
                              p^{2\kappa}.
 \label{deep11-nonpositive-exponent}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Set $t=a+\eta$.  Begin on the first side with the point
of orders and depth $O_a$ from
Lemma~\ref{deep11-pole-point}.  Raise its level-zero depth
to $a+t-u$.  The required steps lie within
$a+t+\eta+W\le n$ of $0$ or the opposite far centre,
so all costs are zero.  The resulting point $x_i$ lies
over $p^\kappa c_i$, has depth $D_{a,t}$, and retains
orders $O_a\ge O_t$.
Lemma~\ref{deep11-nonpositive-points} gives $x_i'$ over
$c_i'$ with standard orders and depth $D_{a,t}$.
Put $y_i=\varphi x_{i^-}$ and $y_i'=\varphi x_{i^-}'$.

If the far window of the first side is negative, every
first-side jump at $i$ satisfies $u\le\eta\le t$.
Depth improvement makes the order of $x_i$ at level zero
nonnegative.  Use the two moves
$(y_i,y_i')\to(x_i,y_i')\to(x_i,x_i')$.
For the first, the rule $R_{1,a}$ holds: at level zero
the sum is at least one; at level one it is at least
$(-t-u)+(a+t-u')=a-u-u'$; above it the sum is $-u-u'$.
For the second use $R_{0,a}$.  Its level-zero sum is at
least $a+t-u+\min(0,-u')=a+t-u\ge a-u-u'$, since
$-t\le u'\le0$.  At higher levels the sum is at least
$-u-u'$.

If that far window is positive, then $u\ge-\eta\ge-t$.
Use the point $q_i'$ in
Lemma~\ref{deep11-nonpositive-points} and the path
\[
 (y_i,y_i')\longrightarrow(y_i,q_i')
 \longrightarrow(x_i,q_i')\longrightarrow(x_i,x_i').
\]
For the first move use $R_{1,a}$ with the sides exchanged.
At level zero its sum is at least $0+1$; at level one
it is at least $-u'+(a+t-u)\ge a-u-u'$; above one it
is $-u-u'$.
For the middle move use $R_{0,a}$.  Its order at level
zero is at least $\min(0,-t-u)=-t-u$, and its order at
level one is at least $-t-u$.  Adding
\eqref{deep11-stop-depth} gives $a-u-u'$ at zero and
$-u-u'$ at one, as required.  All higher sums are again
$-u-u'$.
For the last move use $R_{0,a}$ with the sides exchanged.
Its level-zero order is at least $\min(0,-u')=0$, and
the depth of $x_i$ there is $a+t-u\ge a-u-u'$.
At positive levels both relevant orders are standard.

Finally the two depths add to $2(a+t)-u-u'$ at level
zero and $-u-u'$ elsewhere, which dominates $R_{0,a}$.
This proves the condition on the two cocycles.  Insert a zero move to obtain
the four-move format, sum over the letters, and apply
Theorem~\ref{deep9-safe-cup}, first on $H$ itself.  Its three
exponents are $\kappa,0,\kappa$, giving
\eqref{deep11-nonpositive-exponent}.  Prime-to-$p$ descent
applies whenever the stated ambient-group hypothesis holds.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/DeepPoints}{L378-L409}{DeepPoints},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\paragraph{The cup-product bound from the three cokernels.}
\label{deep11-scope}
Corollary~\ref{deep11-numerical-gap} and
Theorem~\ref{deep11-nonpositive} prove the two alternatives
of \Slink{New/Congruences/Lifting/DeepPoints}{L378-L409}
{\nolinkurl{isScaledCupCoboundary_of_killsCokernel}} on these
charts.  The first gives the sufficient exponent
$3\kappa+2(48(a+\eta+W)+4)d_0$; the second gives
$2\kappa$.  The common upper bound
$3(\kappa+(48(a+\eta+W)+4)d_0)$ follows in both cases.
Only level-zero depth operators are used.  The remaining
local task for an application is to supply its stated
$p^\kappa E^a$ cokernel annihilators and check its jump
and arithmetic gap conditions.  The frame-existence
theorem alone does not give those numerical annihilators.

\subsection{Multiplicity, depth, and the few-low-jump bound}
\label{windows11-section}

We prove the estimate that charges the pole loss only to the
multiplicities of the low jumps.  Throughout this subsection the
chart is unramified, $p\ge5$, $S=\Lambda[[z]]$, $E=z+p$, and
$f=[\Lambda[1/p]:\mathbb Q_p]$.  The modules $M=N[E_j^{-1}:j\ge0]$
and $M_A=N_A[E_j^{-1}:j\ge0]$ are those already constructed.
We retain the chosen coefficient root of unity and its letter
projectors from the local setup.  When the coefficient ring
is $\mathcal O$, this means a fixed $\zeta\in\mathcal O$ with
$\zeta^{p^f-1}=1$, and an embedding lies above $i$ when its
value on $\zeta$ is the Teichm\"uller value of $i$.
Cup-coboundary assertions are on the chart subgroup $H$;
they also hold on an ambient group $G$ when $H$ is open
in $G$ and $[G:H]$ is prime to $p$.  We impose this index
condition whenever a defect is computed on $G$ rather than $H$.
For a jump lattice write
\[
 M_i(o)=M\cap\operatorname{Ord}_i(o),\qquad
 R_t(j,u)=\begin{cases}t-u,&j=0,\\-u,&j>0.\end{cases}
\]
Write $o^{[j]}$ for $o$ with every order at level $j$ increased by
one, and $o^{[j,u]}$ for $o$ with only its value at $(j,u)$
increased by one.  Let $m_i(u)$ be the multiplicity of the jump
$u$ on the underlying $\mathbb Z_p$-lattice at letter $i$.
The comparison basis in Lemma~\ref{ideals9-filtered-basis}
identifies this number with the dimension of the quotient of
type-$u$ forms by type-$(u-1)$ forms.  Indeed a basis adapted to
that increasing filtration has exactly $m_i(u)$ basis members
of type $u$; all the other members have smaller or larger type.
This observation also applies when $m_i(u)=0$.

The scalar retraction of Lemma~\ref{frame9-vector-retraction}
maps $M_A$ to $M$, preserves all these orders, and fixes $M$.
For a cocycle side, let $\pi$ be its parameter projection,
$C_i=\operatorname{im}(c\mapsto e_i(1\otimes c))$, and put
\[
 D_i(t,c)=\pi\bigl(M_i(R_t)\cap\operatorname{Deep}_i(c)\bigr).
\]
Here $\operatorname{Deep}_i(c)$ consists of points over a member
of $C_i$ whose Galois differences have orders $c$.
For two submodules $X,Y$ of a common $\mathbb Z_p$-module,
write $\ell(X:Y)=\operatorname{length}_{\mathbb Z_p}(X/(X\cap Y))$.

\begin{checkpointlemma}[A primitive relation with a multiplicity bound]
\label{windows11-primitive}
Fix a level \(b\), a letter \(i\), and an integer \(u\). Suppose
\(o(b,u)<o(b,v)\) for every allowed jump \(v<u\) at \(i^{-b}\), and
\(m_{i^{-b}}(u)\le n\). Any \(fn+1\) points
$x_j\in M_i(o)$ admit coefficients $c_j\in\mathbb Z_p$,
one of which is $1$, such that
\begin{equation}
 \sum_jc_jx_j\in M_i(o^{[0]})+M_i(o^{[b,u]}).
 \label{windows11-primitive-relation}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Write \(h=m_{i^{-b}}(u)\) and choose \(h\) adapted forms \(\nu_k\)
at jump \(u\), as in Lemma~\ref{ideals9-filtered-basis}. For each \(x_j\)
take the vector \(y_j\) of residues of
\(E^{-o(b,u)}\nu_k(\varphi^{-b}x_j)\). These values have nonnegative
de Rham order. They belong to the level-\(b\) value field by
Lemma~\ref{loc9-negative-level-values}, since
\(E=p+(\varphi^{-b}z)^{p^b}\) belongs to that field and has order one.
The residue calculation in Lemma~\ref{poles11-zero-average} therefore
puts \(y_j\) in \(K_b^h\), where
\(\pi_b=\theta_b(z)\), \(\pi_b^{p^b}=-p\), and
\(K_b=\Lambda[1/p](\pi_b)\).

For \(b=0\), \(fh+1\) vectors in \(K_0^h\) are dependent over
\(\mathbb Q_p\). Divide by a coefficient of smallest valuation to
obtain a relation over \(\mathbb Z_p\) with one coefficient \(1\).
For \(b>0\), \(X^{p^b}+p\) is Eisenstein and
\(\theta_b(S)=\Lambda[\pi_b]=\mathcal O_{K_b}\).
Indeed \(\theta_b\) acts on \(\Lambda\) by inverse Frobenius to the
\(b\)-th power, and the valuations of \(a_k\pi_b^k\), \(a_k\in
\Lambda[1/p]^\times\), are distinct modulo \(\mathbb Z\) for \(0\le k<p^b\).
Also \(\theta_b(E)=p+\pi_b\) is a uniformizer. The
\(\mathcal O_{K_b}\)-span \(Y\) of the \(y_j\) is free of rank at most
\(h\), so \(Y/\theta_b(E)Y\) has dimension at most \(fh\) over
\(\mathbb F_p\). Lift a dependence of the \(fn+1\) vectors there to
coefficients \(c_j\in\mathbb Z_p\), one equal to \(1\). Then
\(\sum_j c_j y_j=\theta_b(E)\sum_j\theta_b(s_j)y_j\) with \(s_j\in S\).
For \(b=0\) use its exact relation and take \(s_j=0\).

Consequently \(\sum_j(c_j-Es_j)x_j\) gains one order on the
type-\(u\) forms: its indicated residues vanish and the smaller
types already have strictly greater order. The other summand
\(E\sum_j s_jx_j\) gains one order at every level-zero jump.
This proves \eqref{windows11-primitive-relation}, also when \(h=0\).
\proofcode{}{\src{New/Congruences/Lifting/HodgeExpansion}{708}{exists_sum_smul_mem_locKisinPart_sup}.
Lean first works over \(C_p\) and retracts its coefficients. For points
in the localized module the residues already belong to \(K_b\)}
\end{proof}

\begin{checkpointlemma}[Length from a bounded exponent and primitive relations]
\label{windows11-length}
Let $Q$ be a $\mathbb Z_p$-module killed by $p^e$.  Suppose
any $r+1$ elements of $Q[p]$ satisfy a relation over
$\mathbb Z_p$ with one coefficient equal to $1$.  Then
\[
                  \operatorname{length}_{\mathbb Z_p}Q\le er.
\]
\end{checkpointlemma}

\begin{proof}
The relation hypothesis gives $\dim_{\mathbb F_p} Q[p]\le r$.
For $1\le j\le e$, multiplication by $p^{j-1}$ embeds
$Q[p^j]/Q[p^{j-1}]$ into $Q[p]$.  The filtration by these kernels
ends at $Q$, so its length is at most $er$.  This writes out the
filtration used in the source's induction on the exponent.
\proofcode{}{\rangeref{Lib/General/Algebra/FittingIdealsAndLengths}{L428}{FittingIdealsAndLengths}}
\end{proof}

\begin{checkpointlemma}[Division by $p$ for a single depth step]
\label{windows11-division}
Let $c$ be a depth function, and fix $(b,u)$.  Suppose
\begin{equation}
 p\nmid n\quad\text{for every allowed jump }v\text{ at }i
 \text{ and every integer }
                c(0,v)<n<c(0,v)+p^b.
 \label{windows11-free-interval}
\end{equation}
Let $x,w\in M$ lie at the letter $i$.
If $x$ has depth $c$, $w$ lies over zero with orders $c^{[0]}$,
and $px-w$ has depth $c^{[b,u]}$, there exists a point $m$
over zero with orders $c$ such that $x-m$ has depth $c^{[b,u]}$.
\end{checkpointlemma}

\begin{proof}
On the unramified chart a level-zero step of nonzero index
prime to $p$ has cost zero.  Compose the operators of
Theorem~\ref{poles11-all-level-operator} over the finite union
of the intervals in \eqref{windows11-free-interval}, indexed
by the allowed jumps.  The resulting
operator $B$ has cost zero and raises the depth of $w$ from
$c^{[0]}$ to $c+p^b$ at level zero, preserving the other
levels and the zero projection.

The same is true of its orders.  Indeed $Bw$ retains its
original orders $c^{[0]}$.  At level zero, the interval
in \eqref{windows11-free-interval} cannot contain $0$.
If $c(0,v)\ge0$, the original order is positive, and the
depth-improvement lemma gives the full raised depth as an
order.  If $c(0,v)+p^b\le0$, the improved order is again
at least the target.  These two cases include the possible
zero endpoints.  Thus
\[
                 w'=E^{-p^b}Bw
\]
lies over zero with orders $c$.  In the unramified chart
$E^{p^b}-E_b\in pS$, so choose $r\in S$ with
$E^{p^b}=E_b+pr$.  Define
\[
             m=rw'-(Bx-x).
\]
The cost property puts $m$ over zero with orders $c$, and
\[
          p(x-m)=B(px-w)+E_bw'.
\]
The first term has depth $c^{[b,u]}$: a cost-zero operator
preserves any existing depth, since its difference from the
identity has the corresponding orders and zero projection.
The second has those orders and zero projection, hence that
depth.  Finally $p$ has order zero at every $E_j$, so it can
be cancelled from every Galois-difference order condition.
This gives the required depth of $x-m$.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/HodgeExpansion}{L599-L774}{HodgeExpansion},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The colength of a single depth step]
\label{windows11-one-step}
Suppose \eqref{windows11-free-interval} holds, $c(j,v)\ge-v$
on all allowed jumps, and
\[
 c(b,u)<c(b,v)\quad\text{for every allowed }v<u
                    \text{ at }i^{-b}.
\]
For a cocycle side whose kernel lattice has multiplicities $m_i(v)$,
\begin{equation}
 \ell\bigl(D_i(0,c):D_i(0,c^{[b,u]})\bigr)
       \le \bigl(v_p(c(b,u))+3b\bigr)f m_{i^{-b}}(u),
 \label{windows11-one-step-bound}
\end{equation}
with $v_p(0)=0$ in this cost convention.
\end{checkpointlemma}

\begin{proof}
Put $X=M_i(R_0)\cap\operatorname{Deep}_i(c)$,
$X^+=M_i(R_0)\cap\operatorname{Deep}_i(c^{[b,u]})$, and let
$K$ be the points over zero with orders $c$.  Since $c\ge R_0$,
$K\subset X$.  The quotient of the two constant modules is
a quotient of $Q=X/(X^++K)$.

The one-step operator of Theorem~\ref{poles11-all-level-operator}
shows that $p^eQ=0$, with $e=v_p(c(b,u))+3b$: its value is
in $X^+$ and its difference from $p^e$ times the argument
lies in $K$.  Take $fm_{i^{-b}}(u)+1$ elements of $Q[p]$,
represented by $x_j\in X$.  Write
\[
                 px_j=x_j^++m_j,
                 \qquad x_j^+\in X^+,\quad m_j\in K.
\]
Identify each $m_j$ with a vector in the kernel lattice.
This identification preserves the localized module and all
orders, since equivariant forms on the kernel extend with the same
filtration degree by exactness of filtered de Rham comparison
\cite[Proposition~6.3.3]{brinonconrad}.
The value-field condition is preserved by the same extension
of forms.  Thus only the kernel of the period map is used
here, rather than an exactness assertion for its cokernel.

Apply Lemma~\ref{windows11-primitive} to these kernel vectors.
A primitive combination of the $m_j$ is $w+z$, where $w$
has orders $c^{[0]}$ and $z$ has orders $c^{[b,u]}$, both
over zero.  For $x=\sum c_jx_j$ this says $px-w$ has depth
$c^{[b,u]}$.  Lemma~\ref{windows11-division} gives
$x-m$ of that depth for some $m\in K$.  It still has
orders $R_0$, because $x$ and $m$ do.  The original elements
of $Q[p]$ therefore have a primitive relation.  Apply
Lemma~\ref{windows11-length} and then the quotient map to
the constant modules.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/FewLowJumps}{L141-L413}{FewLowJumps},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[Summing the multiplicity costs]
\label{windows11-sum-cost}
Suppose $c\ge R_0$, \eqref{windows11-free-interval} holds,
and a target $c'$ satisfies $c'(j,v)\le c(j,v)$ for $j\ne b$.
Suppose $u\mapsto c'(b,u)$ is antitone on the allowed jumps.
Then
\begin{equation}
 \ell\bigl(D_i(0,c):D_i(0,c')\bigr)
 \le f\sum_{u\in U_{i^{-b}}}m_{i^{-b}}(u)
       \sum_{c(b,u)\le n<c'(b,u)}\bigl(v_p(n)+3b\bigr).
 \label{windows11-sum-cost-bound}
\end{equation}
\end{checkpointlemma}

\begin{proof}
If a step remains, choose the least jump $u$ whose current
order is below its target.  Every smaller jump $v$ has
already reached its target, so antitonicity gives
$c(b,v)\ge c'(b,v)\ge c'(b,u)>c(b,u)$.
Lemma~\ref{windows11-one-step} applies.  Raising this one
order removes exactly one summand from the right side.
For $b>0$ the level-zero free interval is unchanged; for
$b=0$ it has length $1$ and contains no integer.
Induct on the finite number of steps and add colengths.
When no step remains the current depth implies $c'$, which
contributes zero colength.  Decreases at other levels cost
nothing.  This also proves the assertion if some target
orders at level $b$ are below the original orders.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/FewLowJumps}{L141-L413}{FewLowJumps},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

The preceding division and length arguments are the ordinary
proof of
\Slink{New/Congruences/Lifting/FewLowJumps}{L141-L413}
{the single-step multiplicity estimate}.

\subsubsection*{Removing the pole and choosing the depths}

Fix integers $a,W\ge0$, $\eta\ge1$, a positive integer $b_i$
at each letter, and signs $\varepsilon_i\in\{1,-1\}$.
Assume
\begin{equation}
 \begin{gathered}
 b_i+W+\eta\le(p-3)a,
 \qquad 6(a+\eta+W)<b_i,\\
 p\nmid n\quad\text{if }n\ne0\text{ and }
 \min\{|n|,|n-b_i|,|n+b_i|\}\le6(a+\eta+W).
 \end{gathered}
 \label{windows11-hypotheses}
\end{equation}
Suppose the side under consideration has jumps in
$[-\eta,\eta]\cup\varepsilon_i[b_i,b_i+W]$.
Its extension has the same allowed sets, with $0$ already in
the low window.  Define
\[
 n_i=f\sum_{|u|\le\eta}m_i(u),\qquad
 r_i=f\sum_u m_i(u).
\]
The multiplicities here are those of the kernel lattice,
not those of its extension by the parameter lattice.

\begin{checkpointlemma}[Deep points before the pole is removed]
\label{windows11-initial-points}
Every parameter has a period point of depth $R_{2a+\eta}$
and orders at least
\begin{equation}
 o(j,u)=\begin{cases}\alpha(u),&j=0,\\-u,&j>0,\end{cases}
 \qquad
 \alpha(u)=
 \begin{cases}2a+\eta-u,&u<-a,\\
       \min\{2a+\eta-u,0\},&u\ge-a.
 \end{cases}
 \label{windows11-initial-orders}
\end{equation}
In particular $C_i\subset D_i(-\eta,R_{2a+\eta})$.
Also $p^a C_i\subset D_i(0,R_{2a+\eta})$.
\end{checkpointlemma}

\begin{proof}
Every jump is at most $b_i+W+\eta$, hence at most $(p-3)a$.
Theorem~\ref{poles11-unramified-trade} gives both annihilators
$E^a$ and $p^a$ for the actual period cokernel.  The first
gives a point over the original parameter with orders and
depth $R_{-a}$; the second gives a point over $p^a$ times
the parameter with orders and depth $R_0$.

Raise level-zero depth to $R_{2a+\eta}$ in both cases.
For a low jump the necessary indices lie between
$-a-\eta$ and $2a+2\eta$.  For a far jump they lie in
the corresponding interval about $b_i$ or $-b_i$, with
deviation at most $3a+2\eta+W$.
All these integers are within the range in
\eqref{windows11-hypotheses}, and the zero index is free
as well.  Corollary~\ref{poles11-finite-composition} therefore
raises the depth at no cost.  Apply
Lemma~\ref{deep9-improved-orders} to the first point to get
\eqref{windows11-initial-orders}.

For low jumps, $\alpha(u)\ge-\eta-u$.  A negative far
jump is below $-a$, so the same inequality holds; a
positive far jump gives $\alpha(u)=2a+\eta-u$, again
sufficient.  This proves the first inclusion.
The second point retains its original orders $R_0$, giving
the second inclusion.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/FewLowJumps}{L418-L759}{FewLowJumps},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The cost of removing a pole]
\label{windows11-remove-pole}
Under \eqref{windows11-hypotheses},
\begin{equation}
 \ell\bigl(C_i:D_i(0,R_{2a+\eta})\bigr)
 \le af\sum_{-\min(a,\eta)\le u<0}m_i(u)\le a n_i.
 \label{windows11-pole-length}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Put \(s=2a+\eta\). Let \(X\) be the module of period points in \(M\)
at letter \(i\) with depth \(R_s\) and orders \eqref{windows11-initial-orders}.
Lemma~\ref{windows11-initial-points} gives \(\pi(X)=C_i\) and
\(p^a C_i\subseteq D_i(0,R_s)\). On all allowed jumps the initial
orders already dominate \(R_0\), except possibly at level zero for
\(-\min(a,\eta)\le u<0\), where \(\alpha(u)=0\).

Use the adapted basis of invariant forms from Lemma~\ref{ideals9-filtered-basis}
for the extension lattice. It has \(h=\sum_{-\min(a,\eta)\le u<0}m_i(u)\)
forms at these jumps, since the parameter lattice adds jumps only at zero.
Taking their residues on \(X\) defines a \(\mathbb Z_p\)-linear map
\(X\to\Lambda[1/p]^h\). Indeed each form value \(v\) is integral in
\(B_{\rm dR}^+\) and belongs to the level-zero value field by
Lemma~\ref{loc9-localization-identification}. As in the proof of
Lemma~\ref{deep9-value-residue}, scaling by a power of \(p\) and applying
the scalar retraction gives \(p^N v\equiv w\bmod tB_{\rm dR}^+\)
with \(w\in S\). The residue of \(w\) is \(w(-p)\in\Lambda\).

In the kernel the indicated basis forms have positive order. Each
earlier basis form either occurs in the same residue map or has positive
order by \eqref{windows11-initial-orders}. Thus every form of each
indicated type has positive order. Lemma~\ref{deep9-improved-orders}
therefore raises the orders to \(s-u\). Thus the projection of the
kernel lies in \(D_i(0,R_s)\), and the residue image surjects onto
\(C_i/D_i(0,R_s)\). Any \(fh+1\) elements of the image are linearly
dependent over \(\mathbb Q_p\). Dividing a nonzero relation by a
coefficient of least valuation makes it integral with one coefficient
equal to \(1\). The quotient is killed by \(p^a\), so
Lemma~\ref{windows11-length} bounds its length by \(afh\).
\proofcode{}{\src{New/Congruences/Lifting/FewLowJumps}{540}{relLength_constantAt_range_deepConstants_le}.
Lean uses the one-step estimate at line 491 and sums over pole orders.
The residue map treats the obstructing jumps together}
\end{proof}

For a letter with negative far window define the depth
\begin{equation}
 d_i^-(j,u)=
 \begin{cases}
 b_i+W+a+\eta,&j=0,\\
 W+1-u+2a\,\mathbf1_{\{|u|\le\eta\}},&j=1,\\
 -u,&j\ge2.
 \end{cases}
 \label{windows11-negative-depth}
\end{equation}
For a positive far window use $d_i^+=R_{2a+\eta}$, and
write $d_i=d_i^{\varepsilon_i}$.

\begin{checkpointlemma}[The additional length for a negative far window]
\label{windows11-negative-cost}
If $\varepsilon_i=-1$ and $i^-=\sigma^{-1}i$ denotes the preceding
Frobenius letter, then
\begin{equation}
 \ell\bigl(D_i(0,R_{2a+\eta}):D_i(0,d_i^-)\bigr)
 \le(a+1)n_i+3(W+1)r_{i^-}+6a n_{i^-}.
 \label{windows11-negative-cost-bound}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Let $q$ be the least integer with
$T=qp\ge b_i+W+a+\eta$.  Thus
\[
 b_i+W+a+\eta\le T<b_i+W+a+\eta+p.
\]
First change the depth at level zero to the constant $T$,
leaving the higher depths $-u$.  The target is antitone,
and the free-interval condition for a level-zero change
is automatic.

For a low jump, the costs are bounded by
\[
 \sum_{0\le n\le T}v_p(n)=v_p(T!)
       \le \frac{T}{p-1}\le a+1,
\]
where the summand at $0$ is $0$.  The last inequality
uses $b_i+W+\eta\le(p-3)a$, which gives
$T\le(p-1)(a+1)$.  For a negative far jump, a step
divisible by $p$ and less than $T$ would be at most $T-p$;
the entire possible interval then lies within
$6(a+\eta+W)$ of $b_i$.  Such a nonzero multiple is
excluded by \eqref{windows11-hypotheses}.  These far
lines therefore cost zero.  By
Lemma~\ref{windows11-sum-cost}, this change costs at most
$(a+1)n_i$ in length.

Next raise level-one depth from $-u$ to
$W+1-u+2a\mathbf1_{\{|u|\le\eta\}}$, and lower level-zero
depth from $T$ to $b_i+W+a+\eta$ if necessary.  The
level-zero interval $(T,T+p)$ contains no multiple of $p$,
as required for a level-one step.  The target at level one
is antitone on the allowed jumps: within each window it
decreases with slope $-1$, and the separation
$b_{i^-}>6(a+\eta+W)$ exceeds the possible extra $2a$
at the low window.

There are $W+1$ steps for a far jump and $W+1+2a$ for a
low jump.  Every step is zero or prime to $p$, because
it is within $6(a+\eta+W)$ of $0$ or $\pm b_{i^-}$.
Its cost is therefore at most $3$ by
Theorem~\ref{poles11-all-level-operator}.  The starting
depth is at least $R_0$: at level zero this uses
$-u\le b_i+W+\eta\le T$ for the negative far window.
Apply Lemma~\ref{windows11-sum-cost} again.  This gives
$3(W+1)r_{i^-}+6a n_{i^-}$, proving the result.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/FewLowJumps}{L418-L759}{FewLowJumps},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[A submodule with all the required depths]
\label{windows11-depth-submodule}
Under \eqref{windows11-hypotheses} there is a
$\mathbb Z_p$-submodule $V$ of the parameter lattice $C$
such that every $c\in V$, for every index $i$, has a
point over $e_i(1\otimes c)$ with orders $R_0$ and depth
$d_i$.  Moreover
\begin{equation}
 \operatorname{length}_{\mathbb Z_p}(C/V)
 \le (8a+1)\sum_i n_i+3(W+1)\sum_i r_i
 \le 11\sum_i\bigl((a+1)n_i+(W+1)r_i\bigr).
 \label{windows11-depth-length}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Take
\[
 V=\bigcap_i\{c\in C:e_i(1\otimes c)\in D_i(0,d_i)\}.
\]
For a positive far window Lemma~\ref{windows11-remove-pole}
gives colength at most $a n_i$.  For a negative one, add
Lemma~\ref{windows11-negative-cost}.  Thus for every index
the colength is at most
\[
 (2a+1)n_i+3(W+1)r_{i^-}+6a n_{i^-}.
\]
The colength of a finite intersection is at most the sum
of the colengths, by the diagonal map to the respective
quotients.  The map $i\mapsto i^-$ permutes the letters,
so the sum is the first expression in
\eqref{windows11-depth-length}.  The second inequality
is numerical.  The definition of $V$ gives the points.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/FewLowJumps}{L418-L759}{FewLowJumps},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

These results reconstruct
\Slink{New/Congruences/Lifting/FewLowJumps}{L418-L759}
{pole removal and the two depth changes}, followed by
\Slink{New/Congruences/Lifting/FewLowJumps}{L899-L925}
{the intersection over letters}.  In particular the low-jump
multiplicity is retained throughout the length estimate.

\subsubsection*{The two paths and the normalized defect}

\begin{checkpointlemma}[A deeper point on the Tate-dual side]
\label{windows11-dual-point}
For two sides with the opposite windows in
\eqref{windows11-hypotheses}, the Tate-dual side of every
admissible pairing has, at each letter, a point over $1$
whose orders are
\begin{equation}
 q(j,w)=\begin{cases}\zeta(w),&j=0,\\-w,&j>0,\end{cases}
 \qquad
 \zeta(w)=\begin{cases}a-w,&w<-a,\\
                         \min\{a-w,0\},&w\ge-a.
          \end{cases}
 \label{windows11-dual-orders}
\end{equation}
Its depth at level zero is at least $a-w$.
\end{checkpointlemma}

\begin{proof}
The jumps of this side are $0$ and the integers
$w=-u-v-1$, where $u,v$ belong to opposite windows.
Such a $w$ is within $2\eta+W+1$ of $0$, or within
$\eta+W+1$ of one of $b_i,-b_i$.  Also
$w\le b_i+W+\eta\le(p-3)a$; when both jumps are low
this uses $b_i>6(a+\eta+W)$.

Theorem~\ref{poles11-unramified-trade} gives the annihilator
$E^a$, hence a point with orders and depth $R_{-a}$ over
$1$.  Raise its level-zero depth to $R_a$.  Every necessary
index is within $6(a+\eta+W)$ of $0$ or $\pm b_i$:
the largest extra deviation is $a+2\eta+W+1$, which is
within that range since $\eta\ge1$.  All these steps are
free.  The depth-improvement lemma gives
\eqref{windows11-dual-orders}.  Its level-zero function
$\zeta$ is antitone, as is the function $-w$ at the
other levels, so the general evaluation criterion
\eqref{deep11-general-safety} applies to these orders.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/FewLowJumps}{L795-L894}{FewLowJumps},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The bounded-colength submodule cups to zero]
\label{windows11-submodule}
Let the side $S$ have windows of sign $\varepsilon_i$,
and let $V$ be the submodule from
Theorem~\ref{windows11-depth-submodule}.  For every crystalline
side $T$ with the opposite windows, every admissible pairing,
and every pair of parameters $c$ for $T$ and $d\in V$ for
$S$, the cup product is a continuous coboundary.  There
is no additional power of $p$ in this assertion.
\end{checkpointtheorem}

\begin{proof}
Choose points $x_i$ for $T$ as in
Lemma~\ref{windows11-initial-points}, with orders
\eqref{windows11-initial-orders} and depth $R_{2a+\eta}$.
Choose points $y_i$ for $S$ over $d$, with orders $R_0$
and depth $d_i$, using the definition of $V$.
All these points project to the original parameters.
The ordinary Tate-dual point with orders $R_{-a}$ gives
the rule $R_{l,a}$ of \eqref{deep11-rule} at cost zero.

Write
\[
 M(u)=\min\{-u,\alpha(u)\}
 =\begin{cases}0,&-a\le u<0,\\-u,&\text{otherwise}.
   \end{cases}
\]
Thus $M(u)+u\ge-a$ always.  On an allowed window it
also satisfies $M(u)+u\ge-\eta$, because a negative
far jump is strictly below $-a$.
This formula includes the endpoint $u=-a$.

Suppose first that $\varepsilon_i=1$.  The far window
of $T$ at $i$ is negative, and
\eqref{windows11-initial-orders} gives nonnegative
level-zero order for $x_i$.  Use the path
\[
 (\varphi x_{i^-},\varphi y_{i^-})
       \longrightarrow(x_i,\varphi y_{i^-})
       \longrightarrow(x_i,y_i).
\]
For the first move use $R_{1,a}$.  At level zero the
moving vector has nonnegative order and the resting
point has depth at least $1$.  At level one the moving
order is at least $M(u)$, with $u$ a jump at $i^-$.
If the sign of $S$ at $i^-$ is positive, the resting
depth is $2a+\eta-v$, and
\[
                M(u)+2a+\eta-v\ge a-u-v.
\]
If that sign is negative, the resting depth is
$b_{i^-}+W+a+\eta$.  Since $v\ge-b_{i^-}-W$ and
$M(u)+u\ge-\eta$, one again has
\[
                M(u)+b_{i^-}+W+a+\eta\ge a-u-v.
\]
At all higher levels the order-depth sum is at least
$-u-v$; at level two this uses $d_{i^-}(1,v)\ge-v$.
This checks every case of $R_{1,a}$, including a change
of sign between the letters.

For the second move use $R_{0,a}$.  At level zero a
low jump $v$ of $S$ has $y_i$ of nonnegative order by
depth improvement.  For a positive far jump it has
order at least $2a+\eta-v$.  Consequently the sum of
the moving order and the depth $2a+\eta-u$ of $x_i$
is at least $a-u-v$ in both cases: for low $v$ use
$v\ge-\eta$, and for far $v$ add the two displayed
$2a+\eta$ terms.  At positive levels $y_i$ and
$\varphi y_{i^-}$ both have orders at least $-v$,
and $x_i$ has depth $-u$.  The second change satisfies the pairing condition.

Now suppose $\varepsilon_i=-1$.  The constant positive
level-zero depth in \eqref{windows11-negative-depth}
and the original orders $R_0$ imply that $y_i$ has
nonnegative level-zero order.  Use the reverse path
\[
 (\varphi x_{i^-},\varphi y_{i^-})
       \longrightarrow(\varphi x_{i^-},y_i)
       \longrightarrow(x_i,y_i).
\]
The first change satisfies the pairing condition by $R_{1,a}$.  At level zero its
order is nonnegative and the resting depth is at least
$1$; at level one the sum is at least
$-v+(2a+\eta-u)\ge a-u-v$; above it the sum is
at least $-u-v$.

For the remaining move, use the Frobenius of the deeper
Tate-dual point in Lemma~\ref{windows11-dual-point}
at $i^-$.  At level zero its order is $0$.  A low jump
of the moving side gives moving order at least $0$.
A positive far jump gives moving order at least
$2a+\eta-u$, so adding the resting depth gives
\[
 (2a+\eta-u)+(b_i+W+a+\eta)\ge3a+2\eta\ge1.
\]
The same positivity is immediate for a low jump.

At level one put $w=-u-v-1$, with the jumps now read
at $i^-$.  The required inequality is
\begin{equation}
 \zeta(w)+M(u)+W+1-v
                +2a\mathbf1_{\{|v|\le\eta\}}\ge1.
 \label{windows11-level-one-safety}
\end{equation}
There are three cases.  If $v$ is low, then
$\zeta(w)\ge-a-w$ and $M(u)\ge-a-u$, so the left
side is at least $W+2$.
If $v$ is far and $u$ is low, separation gives
$|w|>a$, hence $\zeta(w)=a-w$; together with
$M(u)\ge-a-u$ this again gives at least $W+2$.
If both are far, their signs are opposite,
$|u+v|\le W$, and $M(u)=-u$.  In this case
$\zeta(w)\ge-(W+1)-w$, and the left side is at least
$1$.  This proves \eqref{windows11-level-one-safety}.
At levels at least two the three orders are
$-w,-u,-v$ and sum to $1$.  The general evaluation
criterion \eqref{deep11-general-safety} therefore makes
this move safe as well.

Finally the Galois-difference pairing satisfies the pairing condition by $R_{0,a}$.
At level zero, if $\varepsilon_i=1$ the two depths add
to $4a+2\eta-u-v$.  If $\varepsilon_i=-1$ they add
to $3a+2\eta+b_i+W-u$, which is at least $a-u-v$
because $v\ge-b_i-W$.  At positive levels their sum
is at least $-u-v$.

Insert zero moves to make the two displayed paths into
the four-move paths of Theorem~\ref{deep9-safe-cup}.
Lemma~\ref{deep9-letter-sum} sums their safety conditions,
and Theorem~\ref{deep9-safe-cup} gives the continuous
cup coboundary on $H$, and on $G$ under the index condition
stated at the beginning of the subsection.  Every
parameter and every Tate-dual point used here has
scaling exponent zero, so no power of $p$ is added.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/FewLowJumps}{L795-L894}{FewLowJumps},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

The level-one inequality is the calculation in
\Slink{New/Congruences/Lifting/FewLowJumps}{L795-L894}
{the negative-window safe move}.  The two explicit paths
above also verify the final cup assertion of
\Slink{New/Congruences/Lifting/FewLowJumps}{L945-L1030}
{the few-low-jump theorem}, without leaving a separate
stop-point construction as an input.

\begin{checkpointtheorem}[The normalized defect with few low jumps]
\label{windows11-defect}
Let $\mathcal O$ be a coefficient discrete valuation ring
with the root of unity and letter projectors just specified,
let $L$ be a crystalline $\mathcal O$-lattice of rank $r$,
and let $\mathcal Q$ be a class of crystalline lattices
with the opposite windows to $L$ on an unramified chart.
Assume the letter-window conditions
\eqref{windows11-hypotheses}, with $\eta\ge1$ and $p\ge5$.
Suppose that at each coefficient embedding at most $\mu$
Hodge--Tate jumps of $L$, counted with multiplicity, lie
in $[-\eta,\eta]$.  Then the normalized defect
satisfies
\begin{equation}
 \widehat\lambda_{\mathcal O}
 \left(
 \frac{Z_f(L)}{H_{\mathcal Q}(L)}
 \right)
 \le 11f\bigl(\mu(a+1)+r(W+1)\bigr).
 \label{windows11-defect-bound}
\end{equation}
Here $\widehat\lambda_{\mathcal O}(\mathcal O/p\mathcal O)=1$.
The class may consist of all crystalline lattices with
the prescribed opposite jump sets.
\end{checkpointtheorem}

\begin{proof}
Take the universal side of $L$, with parameter lattice
$C=Z_f(L)$ and the identity cocycle map.  This is finite
free over $\mathcal O$ by the previously stated crystalline
cocycle finiteness and rank theorem.  Let
$D=[\operatorname{Frac}(\mathcal O):\mathbb Q_p]$, and let
$d_i$ be the number of coefficient embeddings lying
over letter $i$.  Different letters have distinct
Teichm\"uller residues, so these sets of embeddings are
disjoint and $\sum_i d_i\le D$.

The jump multiplicity on letter $i$ is the sum of the
multiplicities at its coefficient embeddings.  Therefore
the quantities in Theorem~\ref{windows11-depth-submodule}
satisfy
\[
             n_i\le f\mu d_i,\qquad r_i\le frd_i.
\]
That theorem gives a $\mathbb Z_p$-submodule $V\subset C$
with
\[
 \operatorname{length}_{\mathbb Z_p}(C/V)
        \le11fD\bigl(\mu(a+1)+r(W+1)\bigr).
\]
Theorem~\ref{windows11-submodule}, applied to every
crystalline cocycle of every tested lattice and every
admissible pairing, puts $V$ in
$C\cap\operatorname{Ann}_{\smile}(\mathcal Q,L)$.
The defect quotient is thus a quotient of $C/V$.

If $e_{\mathcal O},f_{\mathcal O}$ are the ramification
index and residue degree of the coefficient field,
restriction of scalars gives
\[
 \operatorname{length}_{\mathbb Z_p}X
       =f_{\mathcal O}\operatorname{length}_{\mathcal O}X,
 \qquad D=e_{\mathcal O}f_{\mathcal O}
\]
for every finite $\mathcal O$-module $X$.  Consequently
$\widehat\lambda_{\mathcal O}(X)
=\operatorname{length}_{\mathbb Z_p}(X)/D$.
Divide the preceding bound by $D$ to obtain
\eqref{windows11-defect-bound}.  No coefficient-field
ramification factor remains.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/CupOrthogonalityBounds}{L287-L340}{CupOrthogonalityBounds},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

This is the ordinary reconstruction of
\Slink{New/Congruences/Lifting/CupOrthogonalityBounds}{L287-L340}
{the few-low-jump defect bound}.  Its period inputs are
the frame constructed in Theorem~\ref{close10-matrices},
the actual annihilators of Theorem~\ref{poles11-unramified-trade},
and the proved depth operators of
Theorem~\ref{poles11-all-level-operator}.
The sparse-pattern and arbitrary-pattern cut estimates
at the other primes are separate assertions.

\subsection{Small crystalline loss and vanishing of the local defect}
\label{loss11-section}

The nonzero-pole estimates have an immediate application to the
valuation appearing in \eqref{budget8-defect-number}.  We give the
arithmetic explicitly, since a small valuation will force a genuine
gap in the depth steps.  Throughout this subsection $h,G,b,\eta,W$
and $\delta_0$ are nonnegative integers satisfying
\begin{equation}
 \begin{gathered}
 h\ge30,\qquad G\ge99h^3,\qquad b\ge99G(h^3+1),\\
 0\le\delta_0<\eta,\qquad 99(\eta+W)\le h^3.
 \end{gathered}
 \label{loss11-sizes}
\end{equation}
Here $\delta_0$ is the shift of a far window; it is unrelated to
the scalar $z\tau$ in the period construction.
For a prime $p$ put
\begin{equation}
 \lambda=
 v_p\!\left((2b)!
   \left(\prod_{\substack{b-30h^3<n\le b+30h^3\\n>0}}n\right)^{h^3}
       \right),\qquad a=2(\lambda+1).
 \label{loss11-valuation}
\end{equation}
All valuations here are normalized by $v_p(p)=1$.

\begin{checkpointlemma}[What the factorial and window product detect]
\label{loss11-detection}
The valuation in \eqref{loss11-valuation} satisfies
\begin{equation}
               2b<p(\lambda+1).
 \label{loss11-factorial}
\end{equation}
If $\lambda<h^3$, then $p$ divides no positive integer in
$(b-30h^3,b+30h^3]$ and $p>198G$.
\end{checkpointlemma}

\begin{proof}
Among the factors of $(2b)!$ there are $\lfloor2b/p\rfloor$
multiples of $p$.  Hence
$\lambda\ge v_p((2b)!)\ge\lfloor2b/p\rfloor$, which proves
\eqref{loss11-factorial}.
If a factor in the displayed window product were divisible by
$p$, its $h^3$-th power would contribute at least $h^3$ to
$\lambda$.  This proves the exclusion.
Finally, $\lambda<h^3$ gives $\lambda+1\le h^3$, so
\[
 p>\frac{2b}{\lambda+1}
   \ge\frac{198G(h^3+1)}{h^3}>198G.
\]
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L186-L229}{CrystallineCocycles},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The precise small-loss gap and height inequalities]
\label{loss11-gap}
Suppose $\lambda<h^3$, set $n=6(a+\eta+W)$, and take
$\beta\in\{b+\delta_0,G+\delta_0\}$.  Then $p\ge7$,
\begin{equation}
 n<\beta,\qquad
 \beta+W+\eta\le(p-3)a,
 \label{loss11-height}
\end{equation}
and no nonzero multiple of $p$ lies within distance $n$ of
$0$, $\beta$ or $-\beta$.
\end{checkpointlemma}

\begin{proof}
Since $a\le2h^3$ and $\eta+W\le h^3/99$,
\[
 n\le(12+6/99)h^3<13h^3<G\le\beta,
 \qquad \delta_0+n<14h^3<30h^3.
\]
Also $G+\delta_0+n<2G<p$ by
Lemma~\ref{loss11-detection}.  Thus the neighborhoods of
$0$ and $\pm(G+\delta_0)$ contain no nonzero multiple of $p$.
If a nonzero multiple $u$ of $p$ were within distance $n$ of
$\pm(b+\delta_0)$, its positive absolute value would satisfy
\[
                 \bigl||u|-b\bigr|\le\delta_0+n<30h^3.
\]
It would therefore be a forbidden factor in the product of
Lemma~\ref{loss11-detection}.  This proves the gap assertion.

For the height bound, the size conditions give
$\beta+W+\eta\le b+2\eta+W<2b$.
Since $p\ge7$ and $a=2(\lambda+1)$,
\[
 (p-3)a=2(p-3)(\lambda+1)
       \ge p(\lambda+1)>2b.
\]
This proves both assertions of \eqref{loss11-height}.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L186-L229}{CrystallineCocycles},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

The same estimates apply for every index even when the choice
of $\beta$ and the sign of the far window vary with the letter.
They are the ordinary arithmetic behind
\Slink{New/Congruences/LocalLoss/CrystallineCocycles}{L186-L229}
{the valuation detection lemmas} and
\Slink{New/Congruences/LocalLoss/CrystallineCocycles}{L453-L470}
{the small-loss gap lemma}.

\begin{checkpointlemma}[A common upper jump for the three extensions]
\label{loss11-three-heights}
Let $\eta\le\beta$, let $\varepsilon\in\{1,-1\}$, and suppose
\[
 U\subset[-\eta,\eta]\cup-\varepsilon[\beta,\beta+W],\qquad
 U'\subset[-\eta,\eta]\cup\varepsilon[\beta,\beta+W].
\]
Every member of $U$, $U'$, or
$\{-u-u'-1:u\in U,\ u'\in U'\}$ is at most
$\beta+W+\eta$.  Adding the trivial parameter jump $0$
preserves this upper bound.
\end{checkpointlemma}

\begin{proof}
The bounds for $U$ and $U'$ follow from their displayed windows.
For the dual tensor jump, if both original jumps are low, then
$-u-u'-1\le2\eta-1\le\beta+W+\eta$.
If one is low and the other is in a far window, their sum is
at least $-\eta-\beta-W$.
If both are far, their signs are opposite and their sum is
at least $-W$.  These three cases give the asserted bound.
The number $\beta+W+\eta$ is nonnegative, which also handles
the parameter jump.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L453-L470}{CrystallineCocycles},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[Exact orthogonality in the small-loss range]
\label{loss11-zero}
Let $F/\mathbb Q_p$ be unramified of degree $f$, and work with
the actual form-defined modules on its unramified Kummer chart.
Let $\mathcal C$ be a class of crystalline $\mathcal O$-lattices
and let $L$ be a crystalline $\mathcal O$-lattice.  Include all
the crystalline cocycle extensions and all extensions of the
Tate-dual tensor associated with the admissible pairings of
\eqref{local8-admissible-pairing}.
At each letter $i$ suppose the class and $L$ have allowed jump
sets $U_i,U'_i$ in the opposite windows
\begin{equation}
 \begin{split}
 U_i&\subset[-\eta,\eta]\cup
                   -\varepsilon_i[\beta_i,\beta_i+W],\\
 U'_i&\subset[-\eta,\eta]\cup
                    \varepsilon_i[\beta_i,\beta_i+W],
 \qquad \beta_i\in\{b+\delta_0,G+\delta_0\}.
 \end{split}
 \label{loss11-windows}
\end{equation}
Assume \eqref{loss11-sizes}, \eqref{loss11-valuation} and
$\lambda<h^3$.  Either of the following conditions is sufficient
for every tested cup product to be a continuous coboundary:
\begin{enumerate}
 \item every negative member of $U_i\cup U'_i$ is at most
 $-h/2$, and $\lambda<\lfloor h/5\rfloor$;
 \item $U'_i\subset[-\eta,0]$ for every letter $i$.
\end{enumerate}
Consequently
\begin{equation}
 Z_f(L)\subset\operatorname{Ann}_{\smile}(\mathcal C,L),
 \qquad
 \widehat\lambda_{\mathcal O}\!\left(
 \frac{Z_f(L)}{H_{\mathcal C}(L)}\right)=0.
 \label{loss11-zero-defect}
\end{equation}
No additional power of $p$ is used in this conclusion.
\end{checkpointtheorem}

\begin{proof}
Lemmas~\ref{loss11-gap} and \ref{loss11-three-heights} bound
every jump of each of the three relevant extensions by
$(p-3)a$.  Theorem~\ref{poles11-unramified-trade}, with
$s=0$ and $t=a$, shows that $E^a$ annihilates all their
standard period cokernels, for every index.  Thus the
nonzero-pole cup theorem has $\kappa=0$.
The gap hypothesis is exactly Lemma~\ref{loss11-gap}.
The chart is unramified, so its different allowance is zero.

In the first case,
\[
 2a=4(\lambda+1)\le4\lfloor h/5\rfloor<h.
\]
Every negative allowed jump is therefore strictly less than
$-a$, and neither jump set meets $[-a,0)$.
Theorem~\ref{deep11-three-cokernel} and
Corollary~\ref{deep11-numerical-gap} give cup exponent zero.
In the second case Theorem~\ref{deep11-nonpositive} gives
the same conclusion.  Apply the result to each crystalline
cocycle of $L$, each crystalline cocycle of each member of
$\mathcal C$, and every admissible finite-coefficient pairing.
This is precisely the first inclusion in
\eqref{loss11-zero-defect}; the quotient in that formula is
zero.  Continuity of its primitives is supplied by the
Witt-cochain construction used in the cited cup theorems.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L453-L470}{CrystallineCocycles},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The remaining length in the small-loss case]
\label{loss11-floor}
Let $Q,m\ge1$, let $\rho,\mu\ge0$, and in addition to
\eqref{loss11-sizes} suppose
\begin{equation}
        99\bigl(Q^2+(W+1)Q+Q+W+m\bigr)\le h.
 \label{loss11-floor-sizes}
\end{equation}
If $\lfloor h/5\rfloor\le\lambda$, and
$K=\lfloor2\lambda/Q\rfloor$, then
\begin{equation}
 11\bigl(\mu(2\lambda+3)+\rho(W+1)\bigr)
       \le 10^5\bigl(\rho Km+\mu\lambda\bigr).
 \label{loss11-floor-bound}
\end{equation}
\end{checkpointlemma}

\begin{proof}
For $h\ge30$,
$\lfloor h/5\rfloor\ge h/5-1\ge h/6$.
Consequently $\lambda\ge1$ and
\[
 2\lambda\ge h/3\ge33(W+1)Q,
 \qquad W+1\le K.
\]
Also $2\lambda+3\le6\lambda$ and $m\ge1$.  Therefore
\[
 11\bigl(\mu(2\lambda+3)+\rho(W+1)\bigr)
 \le66\mu\lambda+11\rho K
 \le10^5\bigl(\rho Km+\mu\lambda\bigr).
\]
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L453-L470}{CrystallineCocycles},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The complete small-loss branch of the local estimate]
\label{loss11-small-loss}
Retain the unramified local setting and the opposite windows
of Theorem~\ref{loss11-zero}, with $\lambda<h^3$.
Let $\rho=\operatorname{rank}_{\mathcal O}L$ and let
$\mu\ge0$ be an integer.  Suppose either
\begin{enumerate}
 \item every negative allowed jump is at most $-h/2$, and
 at every coefficient embedding the number of jumps of $L$
 in $[-\eta,\eta]$, counted with multiplicity, is at most $\mu$;
 \item the allowed jumps of $L$ all belong to $[-\eta,0]$.
\end{enumerate}
Assume also \eqref{loss11-floor-sizes}, with $Q,m\ge1$.
Then
\begin{equation}
 \widehat\lambda_{\mathcal O}\!\left(
 \frac{Z_f(L)}{H_{\mathcal C}(L)}\right)
 \le f\,10^5\left(
       \rho m\left\lfloor\frac{2\lambda}{Q}\right\rfloor
                    +\mu\lambda\right).
 \label{loss11-small-loss-bound}
\end{equation}
In the second case the left side is zero.  It is also zero
in the first case when $\lambda<\lfloor h/5\rfloor$.
\end{checkpointtheorem}

\begin{proof}
The zero assertions are Theorem~\ref{loss11-zero}.
It remains to consider the first case with
$\lambda\ge\lfloor h/5\rfloor$.
Lemma~\ref{loss11-gap} verifies all the height, far-window
and prime-gap hypotheses of Theorem~\ref{windows11-defect},
with $a=2(\lambda+1)$.  The condition $\delta_0<\eta$
ensures $\eta\ge1$.  That theorem, including its conversion
from $\mathbb Z_p$-length to normalized $\mathcal O$-length,
gives the stronger bound
\[
                  11f\bigl(\mu(2\lambda+3)+\rho(W+1)\bigr).
\]
Apply Lemma~\ref{loss11-floor}.  This proves
\eqref{loss11-small-loss-bound} with the exact floor in
$\lfloor2\lambda/Q\rfloor$.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L453-L470}{CrystallineCocycles},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointcorollary}[The local defect in the small-loss case]
\label{loss11-one-place}
In Theorem~\ref{loss11-small-loss}, take
\[
 Q=kt_*,\qquad
 \mu=\left\lfloor\frac{\rho m}{kx}\right\rfloor,
 \qquad k,m,t_*,x\ge1,\quad x\le t_*.
\]
Let $D_p$ have the definition \eqref{budget8-defect-number},
with $\lambda_p=\lambda$.  Then the normalized local defect
is at most
\begin{equation}
                         f\,\frac{\rho D_p}{x}.
 \label{loss11-one-place-bound}
\end{equation}
For $\rho=r_0,x=1$ and for $\rho=1,x=t_*$, these are the two
inequalities in \eqref{budget8-one-place-input} at an
unramified place whose data satisfy these small-loss hypotheses.
\end{checkpointcorollary}

\begin{proof}
Substitute the displayed values in
\eqref{loss11-small-loss-bound} and apply
Lemma~\ref{budget8-floor-budget}.  Its nonnegative term
$b\,v_p(M)$ can only enlarge the allowance.
The local degree is $f$ because the chart field is unramified.
Thus no ramification or coefficient-degree factor is lost
in \eqref{loss11-one-place-bound}.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L453-L470}{CrystallineCocycles},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\paragraph{The cut construction at small primes.}
\label{close11-frontier}
When the prime is small or the crystalline loss is at least \(h^3\),
one needs closer control of the frame after Frobenius.
Theorem~\ref{radius12-frame-approx} bounds its denominator,
Theorem~\ref{longgap12-points} constructs the points across a long gap,
and Theorem~\ref{cuts12-cup} assembles the paths along each Frobenius
orbit. Corollary~\ref{loss12-one-place} gives the resulting local bound.

\subsubsection*{Quantitative approximation of a frame after Frobenius}
\label{radius12-start}

The long-gap construction needs a quantitative assertion in addition
to the frame matrices.  We prove it here with its denominator
$p^{4\delta}$.  Retain $A=A_{\inf}$, $R=A_{\max}$,
$B^+=R[1/p]$, $S=\Lambda[[z]]$ and
$E=p+z^e v(z)$ with $v(z)\in S^\times$.  Put
$K_0=\operatorname{Frac}\Lambda$ and
$R_S=\widehat{S[E/p]}_p$, so $S_B=R_S[1/p]$ inside $B^+$.
Let $\Pi:B^+\to S_B$ be the extension of the scalar coordinate
$\lambda_0:A\to S$ in Lemma~\ref{basis10-coordinates}.
It is $S_B$-linear, fixes $S_B$, and sends $A$ into $S$.

\begin{checkpointlemma}[The completed scalar chart and its approximations]
\label{radius12-scalar-chart}
There is a faithful description
\begin{equation}
 R_S\simeq\Lambda\langle T\rangle[z]/(z^e-pT)
       =\bigoplus_{r=0}^{e-1}z^r\Lambda\langle T\rangle,
 \qquad T=z^e/p.
 \label{radius12-scalar-model}
\end{equation}
Here $\Lambda\langle T\rangle$ consists of power series whose
coefficients tend to zero $p$-adically.  Substitution embeds this
ring and $S_B$ into $K_0[[z]]$.  Consequently $S_B$ is
$z$-adically separated, evaluation at $z=0$ is a homomorphism
$S_B\to K_0$, and
\[
 f\in S_B,\ f(0)=0\quad\Longrightarrow\quad f/z\in S_B.
\]
For every integer $a\ge0$ one also has
\begin{equation}
                         p^a R_S\subset S+E^a R_S.
 \label{radius12-pE-approximation}
\end{equation}
\end{checkpointlemma}

\begin{proof}
The identities $E/p=1+v(z)z^e/p$ and
$z^e/p=v(z)^{-1}(E/p-1)$ identify the two polynomial
subrings $S[E/p]=S[z^e/p]$.  The presentation
$S[T]/(pT-z^e)$ is $p$-torsion-free: if
$pF=(pT-z^e)G$, reduction modulo $p$ shows that $G$ is
divisible by $p$, and cancellation gives the assertion.
After inverting $p$ it embeds in $K_0[[z]]$ by $T=z^e/p$,
which proves this presentation for the subring.

Modulo $p^m$ the relation gives $z^{em}=0$.  Every power
series in $z$ can therefore be truncated, and the quotient
is a free module on $1,z,\ldots,z^{e-1}$ over
$(\Lambda/p^m)[T]$, with $z^e=pT$.  Taking inverse limits
proves \eqref{radius12-scalar-model}.  Explicitly the series
$\sum_{n\ge0}c_nz^n$ representing an element of $R_S$ satisfy
\[
 p^{\lfloor n/e\rfloor}c_n\in\Lambda,
 \qquad p^{\lfloor n/e\rfloor}c_n\longrightarrow0
                  \quad\text{$p$-adically as $n\to\infty$}.
\]
These coefficients are unique.  This also shows that the formal
series map is continuous in each coefficient and that division by
$z$, when the constant term is zero, loses at most one power of $p$.

For completeness this abstract completion embeds faithfully in the
actual period ring.  On $A[E/p]$ the formula
\[
 \sum_j a_j(E/p)^j\longmapsto\sum_j\lambda_0(a_j)(E/p)^j
\]
is well-defined by extending $\lambda_0$ to $A[1/p]$.
It takes values in $S[E/p]$, preserves powers of $p$, and is
the identity on that subring.  Its extension to completions
is a left inverse to $R_S\to R$.  Thus the formal description
is valid for the embedded ring being used here.

Every element of $R_S$ has a presentation
$\sum_{j\ge0}s_j(E/p)^j$ with $s_j\in S$ tending to zero
$p$-adically: choose polynomial lifts at successive powers of
$p$ and collect their coefficients.  After multiplication by
$p^a$, the terms with $j<a$ lie in $S$, and the remaining
terms are $E^a$ times a convergent series in $R_S$.
This proves \eqref{radius12-pE-approximation}.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/RadiusLemma}{L232-L542}{RadiusLemma},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[A row step with its factorial cost]
\label{radius12-row-step}
Choose $\gamma$ fixing the chart constants and $\theta z$, with
$\gamma z=qz$, $q=[\epsilon]$, as in
Lemma~\ref{poles11-kummer-shifts}.  Suppose
\[
 \gamma Y=YG,\qquad G\in\operatorname{Mat}_r(A),
 \qquad G-I\in z\tau\operatorname{Mat}_r(A).
\]
Let a row $W\in S_B^r$ and a row $A_0\in A^r$ satisfy
\[
                  A_0=mY_i-z^{n+1}W,
                       \qquad m,n\ge0.
\]
Then, with $v_n=v_p(n+1)$, there are rows $s\in S^r$ and
$W'\in S_B^r$ such that
\begin{equation}
                        p^{v_n+1}W=s+zW'.
 \label{radius12-row-recurrence}
\end{equation}
Moreover
\[
 p^{v_n+1}A_0+z^{n+1}s
       =(p^{v_n+1}m)Y_i-z^{n+2}W'
\]
is an integral row of the same kind at the next index.
\end{checkpointlemma}

\begin{proof}
By Lemma~\ref{tame9-chart-differences},
$\gamma W-W\in z\tau(B^+)^r$.  Put
\[
 D=\frac{W(G-I)-q^{n+1}(\gamma W-W)}{z\tau}\in(B^+)^r.
\]
Subtracting the two expressions for the transformed row gives
\[
 A_0G-\gamma A_0
      =z^{n+1}\bigl((q^{n+1}-1)W-z\tau D\bigr).
\]
The scalar identity \eqref{ideals9-scalar-lte} gives
$\alpha\in A^\times$ and $\beta\in A$ with
$\tau E(p^{v_n}+\beta z)=\alpha(q^{n+1}-1)$.
Its proof applies to the present chart: it uses only the
associated Frobenius factors of $q^{n+1}-1$ and
$\varphi^aE\equiv p\pmod z$.
Write $E=p+zr_E$, $r_E\in S$.  Then
\begin{equation}
 \alpha(A_0G-\gamma A_0)
  =\tau z^{n+1}\left(p^{v_n+1}W-zW''\right),
 \quad W''=\alpha D-(p^{v_n}r_E+\beta E)W.
 \label{radius12-row-identity}
\end{equation}
The left side is integral.  Repeated use of
Lemma~\ref{tame9-scalar-cancellation}, first for $\tau$ and
then for $z$, shows that its quotient by $\tau z^{n+1}$
lies in $A^r$.  Applying $\Pi$ to that quotient gives
\eqref{radius12-row-recurrence}, with $W'=\Pi(W'')$.
Here $\Pi(W)=W$ and $\Pi(zW'')=z\Pi(W'')$.
The last displayed identity follows by substitution and has
integral left side because $s\in S^r\subset A^r$.
\proofcode{}{\rangeref{Lib/PadicHodge/RadiusLemma}{L291}{RadiusLemma}}
\end{proof}

\begin{checkpointlemma}[A convergent series after Frobenius]
\label{radius12-frobenius-series}
Suppose $Y=I+zW$ with $W\in\operatorname{Mat}_r(S_B)$,
and retain the transformation hypotheses of
Lemma~\ref{radius12-row-step}.  Let $N=p^\ell\ge3e$ and put
$t_N=z^N/p^2$.  Evaluation $X\mapsto t_N$ defines an
$S$-algebra homomorphism
\[
                  \operatorname{ev}:S[[X]]\longrightarrow R_S.
\]
There is a matrix $F\in\operatorname{Mat}_r(S[[X]])$ with
\begin{equation}
                     p^2\varphi^\ell(W)=\operatorname{ev}(F).
 \label{radius12-frobenius-series-equation}
\end{equation}
In particular
$\varphi^\ell(Y)=\operatorname{ev}(I+XF)$, where
$I+XF$ is an invertible matrix over $S[[X]]$.
\end{checkpointlemma}

\begin{proof}
Since $z^e=pT$ in $R_S$, $z^N\in p^3R_S$, and hence
$t_N\in pR_S$.  Every evaluated power series therefore
converges in the $p$-adically complete ring $R_S$.
For a row $W_0$ of $W$, start the row recurrence with
$m=1$, $n=0$, and $A_0$ the corresponding row of $I$.
It produces rows $W_n\in S_B^r$ and $s_n\in S^r$ with
\[
            p^{v_p(n+1)+1}W_n=s_n+zW_{n+1}.
\]
Put $a_n=n-v_p(n!)\ge0$ and
$H_n=p^{a_n+2}\varphi^\ell(W_n)$.
The factorial identity
$a_n+2=a_{n+1}+v_p(n+1)+1$ gives
\[
 H_n=p^{a_{n+1}}\varphi^\ell(s_n)+t_NH_{n+1}.
\]
Consequently
\[
 H_0=\sum_{n<M}t_N^n p^{a_{n+1}}\varphi^\ell(s_n)
                              +t_N^M H_M
\]
for every $M$.  In the formal embedding $S_B\subset K_0[[z]]$
the remainder is divisible by $z^{NM}$.  The series with
coefficients $p^{a_{n+1}}\varphi^\ell(s_n)\in S^r$
evaluates to an element of $R_S$, with the same formal
series as $H_0$.  Faithfulness of that embedding proves
equality.  This proves \eqref{radius12-frobenius-series-equation}
entry by entry.  Finally $I+XF$ has constant matrix $I$, so
its inverse exists in the formal power-series matrix ring.
\proofcode{}{\rangeref{Lib/PadicHodge/RadiusLemma}{L347}{RadiusLemma},
\rangeref{Lib/PadicHodge/RadiusLemma}{L406}{RadiusLemma}}
\end{proof}

\begin{checkpointtheorem}[Factorization of the period matrix on the specified radius]
\label{radius12-factorization}
Let $Z\in\operatorname{Mat}_r(S_B)$ and
$Z'\in\operatorname{Mat}_r(B^+)$ satisfy
\[
                  Z'Z=E^kI,
       \qquad\gamma Z=ZG,\quad G\in\operatorname{Mat}_r(A).
\]
For $p^\ell\ge3e$ and any integer $h\ge0$, there are
$C\in\mathrm{GL}_r(K_0)$ and
$\mathcal V\in\mathrm{GL}_r(S[[X]])$ such that
\begin{equation}
 \varphi^\ell Z=E_\ell^h C\operatorname{ev}(\mathcal V),
 \qquad E_\ell=\varphi^\ell E,\quad X\mapsto z^{p^\ell}/p^2.
 \label{radius12-factorization-equation}
\end{equation}
In particular $\operatorname{ev}(\mathcal V)$ and its inverse
have entries in $R_S\subset R$, and the chart subgroup fixes $C$.
\end{checkpointtheorem}

\begin{proof}
Apply $\Pi$ entrywise to $Z'Z=E^kI$ and use its $S_B$-linearity.
Evaluation at $z=0$ then shows that $Z(0)$ is invertible over
$K_0$.  Put $B=Z(0)^{-1}$ and write
$BZ=I+zW$ with $W\in\operatorname{Mat}_r(S_B)$ using
Lemma~\ref{radius12-scalar-chart}.  The element $\gamma$ fixes
$B$, so $\gamma(BZ)=(BZ)G$.

The entries of $\gamma Z-Z$ lie in $z\tau B^+$ by
Lemma~\ref{tame9-chart-differences}.  Multiplication by $Z'$
shows $E^k(G-I)\in z\tau\operatorname{Mat}_r(B^+)$.
Lemma~\ref{tame9-scalar-cancellation} therefore gives
$G-I\in z\tau\operatorname{Mat}_r(A)$.
The preceding lemma supplies
\[
      \varphi^\ell(B)\varphi^\ell(Z)
                    =\operatorname{ev}(I+XF).
\]
Write $E=p+zr_E$.  Then
\[
 E_\ell=p\operatorname{ev}(\varepsilon),
 \qquad \varepsilon=1+pX\varphi^\ell(r_E)\in S[[X]]^\times.
\]
Set $\mathcal V=\varepsilon^{-h}(I+XF)$ and
$C=p^{-h}\varphi^\ell(B)^{-1}$.  These choices give
\eqref{radius12-factorization-equation}.  Since $C$ has entries
in $K_0$, every element of the chart subgroup fixes it.
\proofcode{}{\rangeref{Lib/PadicHodge/RadiusLemma}{L417}{RadiusLemma},
\rangeref{Lib/PadicHodge/RadiusLemma}{L477}{RadiusLemma}}
\end{proof}

\begin{checkpointlemma}[Approximation of a power series modulo $E^a$]
\label{radius12-series-approx}
Let $N\ge3e$, let $\operatorname{ev}(X)=z^N/p^2$, and
suppose $ea\le N\delta$, with $a,\delta\ge0$ integers.
For every $F\in S[[X]]$ there is $s_F\in S$ with
\begin{equation}
               s_F-p^{2\delta}\operatorname{ev}(F)\in E^a S_B.
 \label{radius12-series-approx-equation}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Truncate $F$ after its first $\delta$ coefficients.
Multiplication by $p^{2\delta}$ makes this truncation an
element of $S$, and leaves the tail in $z^{N\delta}R_S$.
Since $ea\le N\delta$, this tail lies in $p^aR_S$.
Equation~\eqref{radius12-pE-approximation} writes it as an
element of $S$ plus an element of $E^aR_S$.
Adding the two $S$-terms proves the claim, also for $a=0$.
\proofcode{}{\rangeref{Lib/PadicHodge/RadiusLemma}{L191}{RadiusLemma},
\rangeref{Lib/PadicHodge/RadiusLemma}{L232}{RadiusLemma}}
\end{proof}

\begin{checkpointlemma}[The two approximations and the exponent $4\delta$]
\label{radius12-double-approx}
Under the hypotheses of Lemma~\ref{radius12-series-approx},
let $\mathcal V\in\mathrm{GL}_r(S[[X]])$ and put
$V=\operatorname{ev}(\mathcal V)$.  The set
\[
 \mathcal G_a(V)=
 \{y\in S^r:\ Vy-r_y\in E^a(S_B)^r
                       \text{ for some }r_y\in\mathbb Z_{\ge0}^r\}
\]
has $S$-span containing $p^{4\delta}S^r$.
\end{checkpointlemma}

\begin{proof}
Approximate the entries of $\mathcal V^{-1}$ and
$\mathcal V$ by the preceding lemma.  This gives matrices
$M,M'\in\operatorname{Mat}_r(S)$ with
\[
 M\equiv p^{2\delta}V^{-1},\qquad
 M'\equiv p^{2\delta}V\pmod{E^aS_B}.
\]
Thus $VM\equiv p^{2\delta}I$.  For
$R_0=p^{4\delta}I-MM'$ one also has $VR_0\equiv0$.
Each column of $M$ and each column of $R_0$ belongs to
$\mathcal G_a(V)$, with the indicated constant vectors
$p^{2\delta}e_j$ and $0$ respectively.  For every $x\in S^r$,
\[
                p^{4\delta}x=R_0x+M(M'x),
\]
which proves the spanning assertion.  The two matrix
approximations account for both factors $p^{2\delta}$.
\proofcode{}{\rangeref{Lib/PadicHodge/RadiusLemma}{L232}{RadiusLemma}}
\end{proof}

\begin{checkpointtheorem}[Approximation of points over the value field]
\label{radius12-frame-approx}
Let $L$ be a crystalline lattice on the chart, and use its
actual integral frame from Theorem~\ref{close10-matrices}.
Let $N_\ell(L)$ denote the value-field submodule of
$\varphi^\ell N_A(L)$, as in
Theorem~\ref{frame9-module-identification}.  If
\begin{equation}
                         3e\le p^\ell,
             \qquad ea\le p^\ell\delta,
 \label{radius12-parameters}
\end{equation}
then $p^{4\delta}N_\ell(L)$ is contained in the $S$-span of
the vectors $y\in N_\ell(L)$ such that
\begin{equation}
 g\mu(y)-\mu(y)\in\operatorname{Fil}^aB_{\mathrm{dR}}
 \quad\text{for every invariant form $\mu$ and every $g\in H$}.
 \label{radius12-almost-fixed}
\end{equation}
The same assertion holds after projecting to a letter.
\end{checkpointtheorem}

\begin{proof}
Let the jumps of $L$ lie in $[-h,h]$ and use the frame
$P,Q,Z,Y$ of Theorem~\ref{close10-matrices}.  Its vectors
$n_j=\tau^{-h}Qe_j$ give
$N_\ell(L)=\bigoplus_jS\varphi^\ell n_j$ by
Theorem~\ref{frame9-module-identification}.
The matrix $Z$ satisfies $YZ=E^{2h}I$ and
$\gamma Z=ZG_\gamma$ with $G_\gamma$ integral, by the final
assertion of Theorem~\ref{det10-frame}.  Therefore
Theorem~\ref{radius12-factorization} applies with exponent $h$.

For an invariant form $\mu$, let
$b_{\mu,\ell}=\mu(e)\varphi^\ell(P)$.  Equivariance of
$\mu$ and invariance of the crystalline period matrix show
that this row is fixed by $H$.  Its entries belong to the
finite chart field $K\subset B_{\mathrm{dR}}^+$, as in the
proof of Theorem~\ref{frame9-module-identification}.
For $v\in S^r$, the Frobenius version of
\eqref{frame9-coordinate-identity}, followed by
\eqref{radius12-factorization-equation}, gives
\begin{equation}
 \mu\left(\sum_jv_j\varphi^\ell n_j\right)
                       =b_{\mu,\ell}C Vv,
                 \qquad V=\operatorname{ev}(\mathcal V).
 \label{radius12-form-value}
\end{equation}
Both $b_{\mu,\ell}$ and $C$ are fixed by $H$, and their
entries have nonnegative de Rham order.
If $v\in\mathcal G_a(V)$, write $Vv=r_v+E^aw$.
The first term $b_{\mu,\ell}Cr_v$ in
\eqref{radius12-form-value} is fixed by $H$; the second
has order at least $a$ because $w\in(S_B)^r\subset(B^+)^r$.
The filtration is Galois-stable, so this vector satisfies
\eqref{radius12-almost-fixed}.
Lemma~\ref{radius12-double-approx} now gives the desired
span after multiplication by $p^{4\delta}$.

Letter projectors commute with the chart subgroup and preserve
$N_\ell(L)$.  Composing an invariant form with a letter
projector is again an invariant form.  Applying a projector
to the spanning relation therefore proves the final assertion.
\proofcode{}{\rangeref{Lib/PadicHodge/Kisin/FrameTheorem}{L560}{FrameTheorem}}
\end{proof}

This proves the quantitative input used by the long-gap argument,
including its exponent.  It reconstructs
\Slink{Lib/PadicHodge/RadiusLemma}{L232-L542}
{the radius calculation} and
\Slink{Lib/PadicHodge/Kisin/FrameTheorem}{L557-L599}
{the approximation of value-field points}.  The formal scalar
model in Lemma~\ref{radius12-scalar-chart} supplies the separation
needed for the series argument; no separation claim about all of
$B^+$ is required for that step.

\subsubsection*{The cost of steps in two integer intervals}
\label{cutscost12-start}

Write \(\nu_p(j)=v_p(j)\) for \(j\ne0\), and set \(\nu_p(0)=0\)
in the depth-step cost. Put \(L_p(B)=\lfloor\log_p B\rfloor\) for
\(B\ge1\), with \(L_p(0)=0\).

\begin{checkpointlemma}[The cost of two intervals]
\label{cutscost12-two-windows}
Let \(p\) be prime and \(R,n,B\) be nonnegative integers. If
\(c\in\mathbb Z\), \(R\le pn\), and \(|c|+R\le B\), put
\(\mathcal W(R,c)=([-R,R]\cup[c-R,c+R])\cap\mathbb Z\).
Then, for \(D\ge0\),
\begin{equation}
 \sum_{j\in\mathcal W(R,c)}(\nu_p(j)+D)
 \le 8n+2L_p(B)+(4R+2)D.
 \label{cutscost12-cost}
\end{equation}
In particular, this bounds the cost at level \(a\) with \(D=d_0+3a\)
in Theorem~\ref{poles11-all-level-operator}.
\end{checkpointlemma}
\begin{proof}
The union contains at most \(4R+2\) integers. For \(B=0\) it contains
only zero. Otherwise write \(\nu_p(j)\) for \(j\ne0\) as the number
of \(i\) with \(1\le i\le L_p(B)\) and \(p^i\mid j\). Consecutive
multiples of \(p^i\) differ by \(p^i\), so each interval contains at
most \(2R/p^i+1\) of them. Summing over both intervals gives
\[
 \sum_{j\in\mathcal W(R,c)}\nu_p(j)
 \le\frac{4R}{p-1}+2L_p(B)\le8n+2L_p(B).
\]
Adding the constant cost proves \eqref{cutscost12-cost}.
\proofcode{, comparison}{Lean first bounds one interval and then sums
over the union. Here the powers of \(p\) are counted in both intervals at once.
\src{New/Congruences/Lifting/SidePoints}{130}{sum_twoWindows_le}}
\end{proof}

\subsection{Taylor coefficients across a long gap}
\label{longgap12-section}

We now use the quantitative frame approximation of
Theorem~\ref{radius12-frame-approx} to construct the point needed at
a long gap.  The argument extracts a Taylor coefficient whose
parameter projection is known, then removes its projection error by
an actual cokernel annihilator.  The source is
\Slink{New/Congruences/Lifting/LongGap}{L1-L477}
{the long-gap construction}.

Throughout this subsection the chart is unramified,
\(S=\Lambda[[z]]\), \(E=z+p\), and
\(\Lambda=W(\mathbf F_{p^f})\) is fixed by the chart subgroup
\(H\).  Write \(i^{-a}=\sigma^{-a}i\) for the letter \(a\)
steps before \(i\), and use the actual integral localized module
\(N_{\mathrm{loc}}(L)\) of a crystalline lattice \(L\).
Its integral standard-order part is
\[
 N_{\ell,i}(L)
   =e_i\sum_j S\varphi^\ell n_j,
 \qquad
 c_\ell(a,u)=
 \begin{cases}0,&a<\ell,\\-u,&a\ge\ell.\end{cases}
\]
The constructed frame and
Theorem~\ref{frame9-module-identification} identify this module
with the value-field vectors having the displayed orders.  It is
the integral \(S\)-module; its \(A_{\inf}\)-span is
\(M_{\ell,i}(L)=e_i\varphi^\ell N_A(L)\).

For an integer-valued function \(o\) on jumps put
\[
 c_{\ell,o}(a,u)=c_\ell(a,u)+\mathbf 1_{a=0}o(u).
\]
Let \(\mathcal C_{\ell,D,i}(L)\) consist of the vectors
\(\xi\in N_{\ell,i}(L)\) for which every \(g\xi-\xi\),
\(g\in H\), has orders \(c_{\ell,D}\), where the second
subscript denotes the constant function with value \(D\).
Here \(D\ge0\) is an integer depth parameter.
These are the constants modulo \(E^D\) used below.  They form a
\(\mathbb Z_p\)-module, stable under multiplication by
\(\Lambda\).  The latter assertion uses that \(H\) fixes
\(\Lambda\); stability under arbitrary multiplication by
\(S\) is not being asserted.

\begin{checkpointlemma}[Extracting a constant with positive order]
\label{longgap12-constant-extraction}
Let \(\ell>0\), \(\xi\in\mathcal C_{\ell,D,i}(L)\),
and let \(y\) have the standard orders \(c_\ell\).
If \(\xi+Ey\) has orders \(c_{\ell,o}\), then \(\xi\)
has orders
\[
 c_\ell(a,u)+\mathbf 1_{a=0}
       \begin{cases}D,&o(u)>0,\\0,&o(u)\le0.\end{cases}
\]
\end{checkpointlemma}

\begin{proof}
Multiplication by \(E\) adds one to the order at level zero
and leaves the orders at positive levels unchanged.
Consequently \(\xi=(\xi+Ey)-Ey\) has order at least
\(\min\{o(u),1\}\) at level zero.  When \(o(u)>0\),
this is at least one, because the orders are integers.
Its depth there is at least \(D\).  The positive-order
improvement of Lemma~\ref{deep9-improved-orders} therefore
gives order at least \(D\).  When \(o(u)\le0\), use the
original standard order, which is zero at level zero because
\(\ell>0\).  The standard orders at all other levels already
hold for \(\xi\).
\proofcode{}{\rangeref{New/Congruences/Lifting/LongGap}{L123}{LongGap}}
\end{proof}

\begin{checkpointlemma}[Extracting a Taylor coefficient]
\label{longgap12-coefficient-extraction}
Let \(\ell>0\), let every \(\xi_n\) belong to
\(\mathcal C_{\ell,D,i}(L)\), and let \(y\) have orders
\(c_\ell\).  Suppose \(o(u)\le D\) for every jump and
\[
 x=\sum_{n=0}^{N}E^n\xi_n+E^{N+1}y
\]
has orders \(c_{\ell,o}\).  Then \(\xi_N\) has orders
\begin{equation}
 c_\ell(a,u)+\mathbf 1_{a=0}
       \begin{cases}D,&N<o(u),\\0,&o(u)\le N.\end{cases}
 \label{longgap12-extracted-orders}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Induct on \(N\).  The case \(N=0\) is
Lemma~\ref{longgap12-constant-extraction}.
For the induction step write \(x=\xi_0+Ey'\), where
\[
 y'=\sum_{n=0}^{N-1}E^n\xi_{n+1}+E^Ny.
\]
All terms of \(y'\) have the standard orders.
The preceding lemma says that \(\xi_0\) has order at least
\(D\) where \(o(u)>0\), and at least zero otherwise.
Since \(o\le D\), it follows that \(\xi_0\) has orders
\(c_{\ell,o}\).  Subtract it from \(x\) and divide by
\(E\).  The result \(y'\) has orders
\(c_{\ell,o-1}\), with \(o-1\le D\).
Apply the induction hypothesis to \(y'\).  The condition
\(N-1<o(u)-1\) is exactly \(N<o(u)\), giving
\eqref{longgap12-extracted-orders}.  Division by \(E\)
occurs in the already defined localized module, so it creates
no additional existence assertion.
\proofcode{}{\rangeref{New/Congruences/Lifting/LongGap}{L145}{LongGap}}
\end{proof}

\begin{checkpointlemma}[Integral digits in powers of \(E\)]
\label{longgap12-E-digits}
For every \(s\in S\) there are \(w_n\in\Lambda\) such
that, for each \(M\ge0\), one has
\[
 s=\sum_{n=0}^{M-1}E^nw_n+E^Mt_M,
 \qquad t_M\in S.
\]
\end{checkpointlemma}

\begin{proof}
The ring \(S=\Lambda[[z]]\) is complete for \((p,z)\). Substitution
\(U\mapsto z+p\) gives an isomorphism \(\Lambda[[U]]\to S\), with
inverse \(z\mapsto U-p\), since both substitutions preserve the
maximal ideals. The coefficients of the inverse image of \(s\) are
the \(w_n\). Truncation at any degree \(M\) gives the claimed remainder.
\proofcode{}{\src{New/Congruences/Lifting/LongGap}{209}{exists_expansion_pow_E}.
The change of variable gives all digits at once}
\end{proof}

\begin{checkpointtheorem}[Taylor expansion with nearly invariant coefficients]
\label{longgap12-taylor}
Let \(\ell>0\), \(3\le p^\ell\), and
\(D\le p^\ell\delta\), where \(D,\delta\ge0\).
For \(x\in N_{\ell,i}(L)\), there are
\(\xi_n\in\mathcal C_{\ell,D,i}(L)\) such that, for
each \(M\ge0\), there is \(y_M\in N_{\ell,i}(L)\)
with
\begin{equation}
 p^{4\delta}x
       =\sum_{n=0}^{M-1}E^n\xi_n+E^M y_M.
 \label{longgap12-taylor-expansion}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Theorem~\ref{radius12-frame-approx}, with ramification index
one, writes \(p^{4\delta}x\) as a finite \(S\)-linear
combination of standard-order value-field vectors whose
invariant form values are fixed modulo
\(\operatorname{Fil}^D\) at level zero.  Project every
vector in that combination to letter \(i\).  The projection
commutes with \(H\); composing a form with this projection
is again an invariant form.  Thus the projected vectors
\(b_1,\ldots,b_q\) have depth at least \(D\) at zero.
At every other level their Galois differences retain the
standard orders.  Since \(\ell>0\), they therefore lie in
\(\mathcal C_{\ell,D,i}(L)\), and
\[
                  p^{4\delta}x=\sum_{j=1}^q s_jb_j,
                  \qquad s_j\in S.
\]
Expand \(s_j\) by Lemma~\ref{longgap12-E-digits}, using
digits \(w_{j,n}\in\Lambda\) and remainders \(t_{j,M}\).
Set
\[
 \xi_n=\sum_{j=1}^q w_{j,n}b_j,
 \qquad y_M=\sum_{j=1}^q t_{j,M}b_j.
\]
The first vector is a constant modulo \(E^D\) because
\(\Lambda\) is fixed by \(H\).  The second belongs to
\(N_{\ell,i}(L)\), which is an \(S\)-module.
Substitution proves \eqref{longgap12-taylor-expansion}.
\proofcode{}{\rangeref{New/Congruences/Lifting/LongGap}{L233}{LongGap}}
\end{proof}

\begin{checkpointlemma}[A monic polynomial which raises the early levels]
\label{longgap12-monic}
Let \(s,g,\ell\ge0\).  Suppose \(y\) has orders
\(-u-s\) at level zero and \(-u\) at every positive
level.  Put
\begin{equation}
 N=s+g\sum_{a=0}^{\ell-1}p^a,
 \qquad
 f(X)=X^s\prod_{a=0}^{\ell-1}
            \bigl((X-p)^{p^a}+p\bigr)^g.
 \label{longgap12-polynomial}
\end{equation}
Then \(f\in\mathbb Z[X]\) is monic of degree \(N\),
and \(f(E)y\) has orders
\[
                    g\mathbf 1_{a<\ell}-u.
\]
\end{checkpointlemma}

\begin{proof}
Every factor in \eqref{longgap12-polynomial} is monic of
the stated degree.  Since \(E=z+p\) and
\(\varphi z=z^p\),
\[
 f(E)=E^s\prod_{a=0}^{\ell-1}(\varphi^aE)^g.
\]
At the de Rham point of level \(a\), the element
\(\varphi^aE\) has order one and the other
\(\varphi^bE\), \(b\ne a\), have order zero.
The factor \(E^s\) first cancels the pole \(-s\) at
zero; the remaining factors add \(g\) precisely at the
levels \(a<\ell\).  This proves the assertion.
\proofcode{}{\rangeref{New/Congruences/Lifting/LongGap}{L283}{LongGap}}
\end{proof}

Consider a crystalline cocycle extension
\[
             0\longrightarrow Y\longrightarrow T
                 \xrightarrow{\pi}C\longrightarrow0
\]
with trivial parameter lattice \(C\), as in the earlier
lifting-ideal construction.  The finite allowed jump sets
of \(T\) contain zero.  Write \(c_i=e_i(1\otimes c)\)
for \(c\in C\).  The constant \(c_i\) lies in
\(\mathcal C_{\ell,D,i}(C)\) for every \(\ell,D\),
and \(\pi\) preserves the order and constant conditions:
the sole jump of \(C\) is zero, and composition with
\(\pi\) is an invariant form of that type on \(T\).

\begin{checkpointlemma}[The parameter projection of the leading coefficient]
\label{longgap12-projection-coefficient}
Let \(\ell>0\), let \(f\in\mathbb Z[X]\) be monic
of degree \(N<D\), let \(q\ge0\), and suppose
\(\xi_n\in\mathcal C_{\ell,D,i}(T)\) and \(y\)
has orders \(c_\ell\).  If
\[
 \pi\left(\sum_{n=0}^{N}E^n\xi_n+E^{N+1}y\right)
                  =p^q f(E)c_i,
\]
then
\begin{equation}
                    \pi(\xi_N)-p^q c_i
                  \text{ has orders }c_{\ell,D}.
 \label{longgap12-projection-error}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Write \(f_n\) for the coefficient of \(X^n\) in \(f\)
and put \(\eta_n=\pi(\xi_n)-p^q f_n c_i\).
Each \(\eta_n\) belongs to
\(\mathcal C_{\ell,D,i}(C)\).  The hypothesis gives
\[
                  \sum_{n=0}^{N}E^n\eta_n
                         +E^{N+1}\pi(y)=0.
\]
Apply Lemma~\ref{longgap12-coefficient-extraction} to this
zero vector, with \(o\) the constant function \(D\).
Because \(N<D\), \(\eta_N\) has orders
\(c_{\ell,D}\).  The leading coefficient \(f_N=1\)
then gives \eqref{longgap12-projection-error}.
\proofcode{}{\rangeref{New/Congruences/Lifting/LongGap}{L313}{LongGap}}
\end{proof}

\begin{checkpointlemma}[A long-gap coefficient before exact correction]
\label{longgap12-coefficient}
Suppose \(3\le p^\ell\), \(D\le p^\ell\delta\),
and \(E^s\in I_{0,i}(T)\).  Suppose also that every
allowed jump at \(i^{-a}\), \(0\le a<\ell\), is at
most \(g\ge0\).  Put
\[
                    N=s+g\sum_{a=0}^{\ell-1}p^a
\]
and assume \(N<D\).  For every \(c\in C\) there is
\(\xi\in\mathcal C_{\ell,D,i}(T)\) with orders
\begin{equation}
 o_{\ell,D,N}(a,u)=c_\ell(a,u)
                +D\mathbf 1_{a=0}\mathbf 1_{u<-N}
 \label{longgap12-coefficient-orders}
\end{equation}
such that \(\pi(\xi)-p^{4\delta}c_i\) has orders
\(c_{\ell,D}\).
\end{checkpointlemma}

\begin{proof}
The inequality \(3\le p^\ell\) implies \(\ell>0\).
The actual annihilator \(E^s\in I_{0,i}\), the common
integral lift, and Lemma~\ref{deep11-pole-point} supply a
point \(y\in N_{\mathrm{loc},i}(T)\) over \(c_i\)
with orders \(-u-s\) at zero and \(-u\) elsewhere.
Take the polynomial \(f\) of
Lemma~\ref{longgap12-monic}.  Its value on \(y\) has
orders \(g-u\) below level \(\ell\) and \(-u\) from
level \(\ell\) onward.  The jump bound \(u\le g\)
therefore puts \(f(E)y\) in \(N_{\ell,i}(T)\).
At zero its order is also at least
\(o(u)=\min\{D,g-u\}\).

Use Theorem~\ref{longgap12-taylor} and take its expansion
through degree \(N\):
\[
 p^{4\delta}f(E)y
          =\sum_{n=0}^{N}E^n\xi_n+E^{N+1}y_{N+1}.
\]
Apply Lemma~\ref{longgap12-coefficient-extraction} with
\(o(u)=\min\{D,g-u\}\).  If \(u<-N\), then
\(N<g-u\), because \(g\ge0\), and also \(N<D\).
Hence \(N<o(u)\), and the extracted coefficient
\(\xi=\xi_N\) has the orders
\eqref{longgap12-coefficient-orders}.  Project the expansion
by \(\pi\).  Since \(\pi(y)=c_i\), its projection is
\(p^{4\delta}f(E)c_i\).  Lemma~\ref{longgap12-projection-coefficient}
proves the asserted error estimate.
\proofcode{}{\rangeref{New/Congruences/Lifting/LongGap}{L375}{LongGap}}
\end{proof}

\begin{checkpointlemma}[Lifting an error at a later standard level]
\label{longgap12-lift-error}
If \(p^\kappa\in I_{0,i^{-\ell}}(T)\) and
\(w\in N_{\ell,i}(C)\), there is
\(v\in N_{\ell,i}(T)\) with \(\pi(v)=p^\kappa w\).
\end{checkpointlemma}

\begin{proof}
Frobenius transport of the lifting ideals gives
\(p^\kappa\in I_{\ell,i}(T)\), since Frobenius fixes
\(p\).  Thus \(p^\kappa w\) has a lift in the actual
\(A_{\inf}\)-module \(M_{\ell,i}(T)\).
Apply the vector retraction of
Lemma~\ref{frame9-vector-retraction} to this lift.
The retraction preserves the standard orders, hence takes
it to \(N_{\ell,i}(T)\), and commutes with \(\pi\).
It fixes \(w\), which is already in the integral
value-field module.  The retracted lift therefore has the
required projection.  No exactness of an integral Kisin
functor is assumed.
\proofcode{}{\rangeref{New/Congruences/Lifting/LongGap}{L355}{LongGap}}
\end{proof}

\begin{checkpointtheorem}[The long-gap point with its exact exponent]
\label{longgap12-points}
On the unramified chart, suppose
\begin{equation}
 \begin{gathered}
 3\le p^\ell,\qquad D\le p^\ell\delta,\qquad
 E^s\in I_{0,i}(T),\qquad
 p^\kappa\in I_{0,i^{-\ell}}(T),\\
 u\le g\quad
   (u\in U_{i^{-a}},\ 0\le a<\ell),\qquad
 N=s+g\sum_{a=0}^{\ell-1}p^a<D,
 \end{gathered}
 \label{longgap12-hypotheses}
\end{equation}
where \(D,\delta,s,\kappa,g,\ell\) are nonnegative
integers.  For every \(c\in C\) there is a point
\(x\in N_{\mathrm{loc},i}(T)\) over
\(p^{\kappa+4\delta}c_i\), with orders
\(o_{\ell,D,N}\) from
\eqref{longgap12-coefficient-orders} and depth
\begin{equation}
                    d(a,u)=c_\ell(a,u)+D\mathbf 1_{a=0}.
 \label{longgap12-final-depth}
\end{equation}
All annihilators in \eqref{longgap12-hypotheses} refer to
the actual period modules of the given extension.
\end{checkpointtheorem}

\begin{proof}
Choose \(\xi\) from Lemma~\ref{longgap12-coefficient} and
put \(w=\pi(\xi)-p^{4\delta}c_i\).
This vector belongs to the localized integral module of
\(C\), and has orders \(c_{\ell,D}\).
Consequently \(E^{-D}w\in N_{\ell,i}(C)\).
By Lemma~\ref{longgap12-lift-error}, choose
\(v\in N_{\ell,i}(T)\) such that
\[
                    \pi(v)=p^\kappa E^{-D}w.
\]
Define
\[
                         x=p^\kappa\xi-E^Dv.
\]
Its projection is exactly
\[
 \pi(x)=p^\kappa(w+p^{4\delta}c_i)-p^\kappa w
                         =p^{\kappa+4\delta}c_i.
\]
The correction \(E^Dv\) has orders \(c_{\ell,D}\),
which dominate \(o_{\ell,D,N}\).
Thus \(x\) retains \eqref{longgap12-coefficient-orders}.
Every Galois difference of \(E^Dv\) has those same
\(c_{\ell,D}\) orders: the order conditions and the
letter are stable under \(H\).  The differences of
\(\xi\) have \(c_{\ell,D}\) orders by its membership
in \(\mathcal C_{\ell,D,i}(T)\).
Subtracting gives precisely
\eqref{longgap12-final-depth}.
All operations take place in \(N_{\mathrm{loc}}(T)\)
or its Galois-stable order modules.  In particular the error
has been removed by an actual lift, rather than discarded
after projection.
\proofcode{}{\rangeref{New/Congruences/Lifting/LongGap}{L426}{LongGap}}
\end{proof}

\begin{checkpointcorollary}[Transporting the long-gap point to its stop]
\label{longgap12-transport}
Apply Theorem~\ref{longgap12-points} at a letter
\(j=i^{-t}\).
The point \(\varphi^t x\) at \(i\) lies over
\(p^{\kappa+4\delta}c_i\).  Its orders and depths are
at least the following values:
\[
\begin{array}{c|c|c}
 \text{level }a&\text{order}&\text{depth}\\ \hline
 a<t&0&1\\
 a=t&D\mathbf 1_{u<-N}&D\\
 t<a<t+\ell&0&0\\
 a\ge t+\ell&-u&-u.
\end{array}
\]
Thus the remaining depth corrections below \(t+\ell\) are
only zero-to-one steps at \(t<a<t+\ell\).
\end{checkpointcorollary}

\begin{proof}
Iterate the Frobenius order and depth transport in
Lemma~\ref{deep9-improved-orders}.  Every newly introduced
level has order at least zero and depth at least one;
the old levels shift upward by \(t\).  Frobenius carries
\(c_j\) to \(c_i\) and fixes \(p\).
The displayed table follows directly from
\eqref{longgap12-coefficient-orders} and
\eqref{longgap12-final-depth}.
\proofcode{}{\rangeref{New/Congruences/Lifting/SidePoints}{L785}{SidePoints}}
\end{proof}

The strict inequalities \(u<-N\) and \(N<D\) were used
at different steps: the first selects the coefficient whose
order improves, and the second separates the leading
parameter coefficient from the projection error.
The factor \(p^{4\delta}\) is paid exactly once, in the
quantitative frame approximation.  The additional
\(p^\kappa\) is paid exactly once, to lift and remove the
projection error at the preceding cut.

\subsubsection*{Cuts and the assembly of local cup bounds}

We continue with the actual localized modules of the preceding
sections, their parameter lattices, and the integral admissible
pairing of two cocycle sides.  The coefficient ring and the
letter projectors are those already fixed above.  Write $H$ for
the chart subgroup, $i^{-a}$ for the letter $a$ Frobenius steps
before $i$, and $d_0=0$ when the ramification index $e_K$ is $1$,
with $d_0=v_p(e_K)+1$ otherwise.  All coboundaries below are
continuous coboundaries on $H$.  They descend to an ambient group
when $H$ is open of index prime to $p$, by the argument in
Theorem~\ref{deep9-safe-cup}; in particular there is no index
factor when the chart group is the local group under consideration.

The allowed jump sets, including the trivial parameter jump, are
\begin{equation}
 U_i\subseteq[-\eta,\eta]\cup-\varepsilon_i[\beta_i,\beta_i+V],
 \qquad
 U_i'\subseteq[-\eta,\eta]\cup\varepsilon_i[\beta_i,\beta_i+V],
 \qquad \varepsilon_i\in\{1,-1\}.
 \label{cuts12-windows}
\end{equation}
All interval restrictions on jumps concern integers.  The
nonnegative parameters satisfy $\eta\ge1$ and $V+4\eta\le W$.
The symbols $\Delta$ and $B$ below denote a depth allowance and
a height parameter; they are unrelated to the element $\delta=z\tau$.

\paragraph{The order functions used at a cut.}
For a nonnegative pole parameter $s$, put
\[
 P_s(a,u)=-u-s\,\mathbf1_{a=0},\qquad
 D_{s,\eta,l}(a,u)=-u+s\,\mathbf1_{a=0}+\eta\,\mathbf1_{a<l}.
\]
For any order function $o$ define its Frobenius shift by
\[
 (\operatorname{sh}_{l,c}o)(a,u)=
 \begin{cases}c,&a<l,\\o(a-l,u),&a\ge l.\end{cases}
\]
Let $\mathcal I(o,d)$ denote the improved-order function in
\eqref{deep9-improved-formula}.  We shall use
\begin{align}
 C_{s,\eta,l}&=\mathcal I(P_s,D_{s,\eta,l+1}),\notag\\
 T_{\eta,l}(a,u)&=
 \begin{cases}\max\{0,-u-\eta\},&a<l,\\-u,&a\ge l,
 \end{cases}\notag\\
 R_{l,s}(a,w)&=
 \begin{cases}1,&a<l,\\s-w,&a=l,\\-w,&a>l.
 \end{cases}
 \label{cuts12-orders}
\end{align}
A standard point at a cut with previous-cut distance $l>0$
has orders $P_\eta$ and depth $D_{s,\eta,l}$.
A stop is a point over the same parameter constant with orders
$T_{\eta,l}$.  These order modules are Galois-stable, so a stop
also has depth $T_{\eta,l}$.

\begin{checkpointlemma}[The pairing inequalities at the endpoints of an interval]
\label{cuts12-end-moves}
Suppose $l,l_0>0$, and the Tate-dual cokernels at $i$ and
$i^{-l}$ are killed by $p^\kappa E^s$ and
$p^\kappa E^{s_0}$, respectively.  Let $x,x'$ be standard
points at $i$ with depth $D_{s,\eta,l}$, and let $x_0,x_0'$
be standard points at $i^{-l}$ with depth
$D_{s_0,\eta,l_0}$.  If a stop $q$ on the first side makes
the second-side move from $\varphi^l x_0'$ to $x'$ safe,
then the path
\[
 (\varphi^l x_0,\varphi^l x_0')\longrightarrow
 (q,\varphi^l x_0')\longrightarrow(q,x')
 \longrightarrow(x,x')
\]
satisfies the pairing condition with exponent $\kappa$.  The analogous assertion holds
with the sides interchanged.  A zero move puts either path in
the four-move form of Theorem~\ref{deep9-safe-cup}.
\end{checkpointlemma}

\begin{proof}
Lemma~\ref{deep11-safety-rule} applies with the rule
$R_{l,s_0}$ at the preceding cut and $R_{0,s}$ at the current
cut.  Its proof applies to these antitone order functions:
the Tate-dual point has orders
$\operatorname{sh}_{l,0}P_{s_0}$, and, at its jump
$-u-v-1$, this order plus $R_{l,s_0}(a,u+v)$ is exactly $1$.
Thus it suffices to check
\begin{align*}
 R_{l,s_0}(a,u+v)
 &\le \min\{T_{\eta,l},\operatorname{sh}_{l,0}P_\eta\}(a,u)
       +(\operatorname{sh}_{l,1}D_{s_0,\eta,l_0})(a,v),\\
 R_{0,s}(a,u+v)
 &\le \min\{P_\eta,T_{\eta,l}\}(a,u)+D_{s,\eta,l}(a,v).
\end{align*}
In the first inequality, below $l$ the minimum is $0$ and
its companion depth is $1$.  At $l$ the two terms are
$-u-\eta$ and $s_0+\eta-v$, whose sum is the required
$s_0-u-v$.  Above $l$ their sum is at least $-u-v$.
In the second inequality, the sum at zero is
$-u-\eta+s+\eta-v=s-u-v$.  For $0<a<l$ the minimum is
at least $-u-\eta$, and the companion depth is $\eta-v$.
From $l$ on the sum is $-u-v$.
The difference of points over the same constant lies in the
kernel and has at least the minimum of their orders.
These calculations give the first and last moves; the middle
move is the assumed safe move at the stop.
\proofcode{}{\src{New/Congruences/Lifting/SafeMoves}{413}{exists_isSafePath_of_stop}}
\end{proof}

\begin{checkpointtheorem}[Summation over Frobenius orbits]
\label{cuts12-walk}
Choose a set of cuts meeting every Frobenius orbit, and let
$l_i$ be the least positive integer for which $i^{-l_i}$ is a
cut.  At every cut $i$, suppose there are standard points
$x_i,x_i'$ over $p^{e_1}c,p^{e_2}c'$, with pole allowance
$\eta$, depths $D_{s_i,\eta,l_i}$, and a Tate-dual annihilator
$p^\kappa E^{s_i}$.  Suppose that one side has a stop at
each cut, making the other side's move from the Frobenius
translate of its preceding-cut point safe with exponent
$\kappa$.  Then every tested cup product is a continuous
coboundary after multiplication by
\[
                         p^{e_1+e_2+\kappa}.
\]
\end{checkpointtheorem}

\begin{proof}
Set $d_i=0$ at a cut and $d_i=l_i$ elsewhere, and define at
every letter
\[
 X_i=\varphi^{d_i}x_{i^{-d_i}},\qquad
 Y_i=\varphi^{l_i}x_{i^{-l_i}},
\]
with the same definitions on the second side.  The nearest-cut
property gives $l_i=d_{i^{-1}}+1$.  Reindexing the finite
letter sum by Frobenius therefore gives
\[
                  \varphi\sum_iX_i=\sum_iY_i,
 \qquad \varphi\sum_iX_i'=\sum_iY_i'.
\]
At a noncut the two pairs agree.  At a cut, the preceding
lemma supplies a four-move safe path between them.

We also check the cocycle condition; it is not an additional
assumption.  At a point transported $d$ steps from a cut, both
Galois differences have orders at least
$\operatorname{sh}_{d,1}D_{s,\eta,l}$.  The sum of these
depths, at jumps $u,v$, dominates $R_{d,s}(a,u+v)$:
below $d$ it is $2\ge1$, at $d$ it is
$2s+2\eta-u-v\ge s-u-v$, and above $d$ it is at least
$-u-v$.  Apply the criterion for the Tate-dual pairing at that cut.
This proves the condition on the two cocycles for $X_i,X_i'$.
Lemma~\ref{deep9-letter-sum} sums the paths and these cocycle
conditions.  Theorem~\ref{deep9-safe-cup} now gives the
continuous primitive with exponent $e_1+e_2+\kappa$.
\proofcode{}{\src{New/Congruences/Lifting/SafeMoves}{582}{isScaledCupCoboundary_of_stops}}
\end{proof}

\begin{checkpointlemma}[A stop when the signs are constant between cuts]
\label{cuts12-plain-stop}
Let $l>0$.  Suppose that, for $0\le a<l$, one side has
all its jumps at $i^{-a}$ at most $\eta$, and the other side
has all its jumps there at least $-\eta$.
At $i$ suppose both points have orders $P_\eta$ and depth
$D_{s,\eta,l+1}$, and their preceding-cut points have orders
$P_\eta$.  If $p^\kappa E^s$ kills the Tate-dual cokernel
at $i$, then the first of these points is a stop for which
the move of the other side satisfies the pairing condition with exponent $\kappa$.
\end{checkpointlemma}

\begin{proof}
On the side whose jumps satisfy $v\le\eta$, depth improvement
makes the orders nonnegative for $a<l$, and at least
$-v-\eta$ there; above these levels the orders are at least
$-v$.  These are exactly the stop orders $T_{\eta,l}$.
For the moving side use its jump $u\ge-\eta$ when $a<l$.
The order of its move is at least
$\min\{P_\eta,\operatorname{sh}_{l,0}P_\eta\}(a,u)$.
At zero this minimum is $-u-\eta$, and its sum with the
resting depth is $s-u-v$.  At $0<a<l$ it is
$\min\{-u,0\}$, whose sum with $\eta-v$ is at least
$-u-v$.  At $a=l$ it is $-u-\eta$, and the extra $\eta$
in $D_{s,\eta,l+1}$ gives exactly $-u-v$.  Above $l$ the
sum is again $-u-v$.  These inequalities are the rule
$R_{0,s}$, which proves the pairing condition.  Exchanging the two sides proves
the other orientation.
\proofcode{}{\src{New/Congruences/Lifting/SafeMoves}{760}{exists_mem_stopPoints_isSafeMoveSnd},
\src{New/Congruences/Lifting/SafeMoves}{779}{exists_mem_stopPoints_isSafeMoveFst}}
\end{proof}

\paragraph{The numerical conditions for the cuts.}
Take nonnegative integers $X,\Delta,\kappa,B,n,J,s_0,G$ and
shifts $s_i$.  We use the following explicit inequalities:
\begin{equation}
\begin{aligned}
 n+L_p(2B)+(J+1+d_0)W+d_0G&\le X,\\
 12((J+1)X+\Delta)&<\kappa,\\
 e_K(2B)&\le p^{J+1}\Delta,\qquad 8e_K\le p^{J+1},\\
 \beta_i+s_i+W&\le2B\quad\hbox{for all }i,\\
 G&\le(p-1)n,\\
 \beta_i+W&\le(p-3)s_0\quad\hbox{for all }i\quad(p\ge5),\\
 s_i+W&\le pn\quad\hbox{for all }i.
\end{aligned}
 \label{cuts12-sizes}
\end{equation}
Here $L_p$ is the integer logarithm defined in
Lemma~\ref{cutscost12-two-windows}.
A cut is of an allowed kind if either
\begin{enumerate}
\item $s_i=0$ and $\beta_{\varphi^t i}+W\le G$ for
$1\le t\le J$; or
\item the chart is unramified, $p\ge5$, $s_i<\beta_i$,
and $s_0\le\kappa+s_i$.
\end{enumerate}
The first kind will be used when the next $J$ letters have
small windows.  The second uses the unramified trade between
$p$ and $E$.

\begin{checkpointlemma}[Cokernels at the allowed cuts]
\label{cuts12-killers}
Assume \eqref{cuts12-windows} and \eqref{cuts12-sizes}.
At any allowed cut $i$, the actual three cokernels of the
paired sides and their Tate-dual side are annihilated by
$p^\kappa E^{s_i}$.
\end{checkpointlemma}

\begin{proof}
Each of the two original sides has all its jumps at $i$ at
most $\beta_i+W$.  The Tate-dual jumps are $0$ and
$-u-u'-1$.  If both $u,u'$ are low, this is at most
$2\eta-1$; if exactly one is far, it is at most
$\beta_i+V+\eta-1$; if both are far their opposite signs
give the upper bound $V-1$.  Each bound is at most
$\beta_i+W$.

At a cut of the first kind use
Theorem~\ref{poles11-sparse-killer} with global upper jump
$2B$ and successor upper jump $G$.  By \eqref{cuts12-sizes},
$d_0G\le X$, $G/(p-1)\le n\le X$, and
$e_K(2B)/p^{J+1}\le\Delta$.  Therefore its required exponent
is at most
\[
 2JX+(2J+4)X+8\Delta
       =4(J+1)X+8\Delta<\kappa.
\]
This proves the annihilation with $s_i=0$.
At a cut of the second kind, every jump for every index is
at most $(p-3)s_0\le(p-3)(\kappa+s_i)$.
Theorem~\ref{poles11-unramified-trade}, with
$n=\kappa+s_i$, gives the required monomial
$p^\kappa E^{s_i}$.  The same argument applies to all three
extensions just bounded.
\proofcode{}{\src{New/Congruences/Lifting/CutExponentBounds}{574}{jumps_le_of_fitsWindows},
\src{New/Congruences/Lifting/CutExponentBounds}{285}{killsCokernel_of_isKillingCut}}
\end{proof}

\begin{checkpointlemma}[The cost of the cut points]
\label{cuts12-point-cost}
Under \eqref{cuts12-sizes}, let $i$ satisfy
$s_i=0$ or $d_0=0$, and let $\sigma_j\in\{1,-1\}$ be the
sign of a side's far window.  For $0\le a\le2J+1$ take the
union of the two integer windows of radius
$R_a=s_i\mathbf1_{a=0}+W$, centered at $0$ and
$-\sigma_{i^{-a}}\beta_{i^{-a}}$.  Let $\Sigma_i$ consist
of the resulting pairs $(a,j)$.  Then
\begin{equation}
 \kappa+4\Delta+\sum_{(a,j)\in\Sigma_i}
              \bigl(\nu_p(j)+d_0+3a\bigr)\le25\kappa.
 \label{cuts12-total-cost}
\end{equation}
Here $\nu_p(0)=0$ and $\nu_p(j)=v_p(j)$ for $j\ne0$.
\end{checkpointlemma}

\begin{proof}
At a given level the window radius is at most $pn$, and the
absolute center plus its radius is at most $2B$.
Lemma~\ref{cutscost12-two-windows} bounds the cost by
\[
 8n+2L_p(2B)+(4R_a+2)(d_0+3a).
\]
If the extra radius $s_i$ is nonzero, it occurs at $a=0$
and $d_0=0$, so its contribution to the last product is zero.
Otherwise $R_a=W$ for that product.  Since $W\ge4$ and
$a\le2J+1$,
\[
 (4W+2)(d_0+3a)
       \le30W(J+1+d_0).
\]
Thus each level costs at most $30X$.  There are $2J+2$
levels, so the total costs at most $60(J+1)X$.
Finally
\[
 4\Delta+60(J+1)X\le24\kappa
\]
follows from $12((J+1)X+\Delta)<\kappa$.
This proves \eqref{cuts12-total-cost}.
\proofcode{}{\src{New/Congruences/Lifting/CutExponentBounds}{200}{sum_cost_windowSteps_le}}
\end{proof}

\begin{checkpointlemma}[The standard points at an endpoint]
\label{cuts12-standard-points}
Assume \eqref{cuts12-windows} and \eqref{cuts12-sizes}.
At an allowed cut $i$, for every $l\le2J+1$ and every
parameter $c$, there is a point over $p^{25\kappa}c$ with
orders $C_{s_i,\eta,l}$ and depth $D_{s_i,\eta,l+1}$.
It also has orders $P_\eta$.
\end{checkpointlemma}

\begin{proof}
Lemma~\ref{cuts12-killers} and
Lemma~\ref{deep11-pole-point} give an actual localized point
over $p^\kappa c$ with orders and depth $P_{s_i}$.
Apply the all-level composition
Corollary~\ref{poles11-finite-composition} to raise its depth
to $D_{s_i,\eta,l+1}$.  At level zero the required integers
lie between $-s_i-u$ and $s_i+\eta-u$, and at levels
$1,\ldots,l$ between $-u$ and $\eta-u$, with the upper
endpoint excluded.  A low jump lies in $[-\eta,\eta]$;
a far jump has the form $\sigma(\beta+v)$, $0\le v\le V$.
These descriptions put every required step in the windows
of Lemma~\ref{cuts12-point-cost}, since $V+4\eta\le W$.
An allowed cut has $s_i=0$ or $d_0=0$, so that lemma applies.
Unused allowance is supplied by scalar multiplication.
Depth improvement gives $C_{s_i,\eta,l}$.

For positive levels this improved bound is at least $-u$.
At level zero, if $u<-s_i$, the original order is positive,
so the new order is $s_i+\eta-u\ge-\eta-u$.
Otherwise an allowed cut satisfies either $s_i=0$ or
$s_i<\beta_i$; the window condition then implies $u\ge-\eta$.
The new order $\min\{s_i+\eta-u,0\}$ is again at least
$-\eta-u$.  This proves the final assertion, including the
boundary case $u=-s_i$.
\proofcode{}{\src{New/Congruences/Lifting/CutExponentBounds}{324}{pointsOver_cutOrders_nonempty},
\src{New/Congruences/Lifting/CutExponentBounds}{352}{mem_pointsOver_plainDepth_of_cutOrders}}
\end{proof}

\paragraph{Long gaps between cuts.}
For $0\le t<l$, call the interval before $i$ a long gap with
pivot $i^{-t}$ if the chart is unramified, $p\ge5$, and
\begin{align}
 s_{i^{-l}}&=0,&t+J+1&=l,\notag\\
 s_0+\omega\sum_{a=0}^Jp^a&<\beta_{i^{-t}},&\eta&\le\omega,
 \label{cuts12-long-gap}
\end{align}
and, for $0\le a<l$, $a\ne t$, either
$\varepsilon_{i^{-a}}\ne\varepsilon_{i^{-t}}$ or
$\beta_{i^{-a}}+V\le\eta$.  In addition require
$\beta_{i^{-a}}+V\le\omega$ for $t<a<l$.
Define the target depth of its stop by
\[
 D^{\mathrm{gap}}_{l,t,r}(a,u)=
 \begin{cases}r,&a=t,\\1,&a<l,\ a\ne t,\\-u,&a\ge l.
 \end{cases}
\]

\begin{checkpointlemma}[The stop supplied by a long gap]
\label{cuts12-long-stop}
Assume \eqref{cuts12-windows}, \eqref{cuts12-sizes}, and
\eqref{cuts12-long-gap}, with $l\le2J+1$ and $i^{-l}$ an
allowed cut.  Then the side whose far window is negative
at the pivot has a point over $p^{25\kappa}c$, with orders
$T_{\eta,l}$ and depth $D^{\mathrm{gap}}_{l,t,2B}$.
If the other side moves between its cut point at $i$ and the
Frobenius translate of its cut point at $i^{-l}$, the move
satisfies the pairing condition with exponent $\kappa$.
\end{checkpointlemma}

\begin{proof}
Denote the resting side by $R$ and its opposite by $R'$.
At the pivot $j=i^{-t}$, the jumps of $R$ are at most
$\eta\le\omega$.  At the $J$ preceding letters they are at
most $\omega$, by the final condition in the definition of
a long gap.  The cut $i^{-l}=j^{-(J+1)}$ has shift zero;
Lemma~\ref{cuts12-killers} therefore gives its annihilator
$p^\kappa$.  Theorem~\ref{poles11-unramified-trade} and
\eqref{cuts12-sizes} give the pivot annihilator $E^{s_0}$.
Put
\[
                    N=s_0+\omega\sum_{a=0}^Jp^a.
\]
Then $N<\beta_j\le2B$, and
$2B\le p^{J+1}\Delta$.  Apply
Theorem~\ref{longgap12-points} with length $J+1$ and depth
$2B$.  It gives a point at $j$ over
$p^{\kappa+4\Delta}c$ with depth $2B$ at level zero,
zero depth at levels $1,\ldots,J$, and standard depth
above those levels.  Its order at level zero is $2B$ on
jumps $u<-N$ and zero on the other jumps; it has zero
orders at levels $1,\ldots,J$ and standard orders afterwards.

Transport this point by $\varphi^t$ to $i$.
Its depth is already $1$ below $t$, is $2B$ at $t$, is
zero for $t<a<l$, and is $-u$ from $l$ on.
Raise only the zero depths between $t$ and $l$ to $1$.
The required pairs $(a,0)$ lie in the windows of
Lemma~\ref{cuts12-point-cost}; its cost bound includes the
initial $4\Delta$.  Thus the resulting point lies over
$p^{25\kappa}c$.
For $a<l$, $a\ne t$, all resting-side jumps are at least
$-\eta$, so the required stop order is zero.  At the pivot,
a low jump also requires only order zero; a negative far
jump has $u\le-\beta_j<-N$, so its order is $2B$, at least
$-u-\eta$ because $-u\le\beta_j+V\le2B$.
From level $l$ on the standard orders are unchanged.
This proves the asserted stop orders and depth.

The move of $R'$ has orders at least
\[
 \min\{C_{s_i,\eta,l},
        \operatorname{sh}_{l,0}C_{0,\eta,l_0}\}(a,u),
\]
where $l_0$ is the preceding cut's own previous-cut distance.
For $a<l$, $a\ne t$, the moving-side jumps satisfy
$u\le\eta$.  Its improved cut order is then nonnegative,
so this minimum is zero; the resting depth is $1$.
At the pivot, the minimum is at least
$\min\{\eta-u,0\}$.  Here
$u\le\beta_j+V<\eta+2B$, so this minimum plus $2B$ is at
least $1$.  At and above $l$ both order functions are at
least $-u$, and the resting depth is $-v$.
The sum therefore dominates $R_{l,0}(a,u+v)$ at every level.
The Tate-dual annihilator at $i^{-l}$ is $p^\kappa$,
again by Lemma~\ref{cuts12-killers}.  The safety rule proves
the final assertion.  The same argument covers either
orientation of the original two sides.
\proofcode{}{\src{New/Congruences/Lifting/CutExponentBounds}{381}{pointsOver_longGapDepth_nonempty},
\src{New/Congruences/Lifting/CutExponentBounds}{500}{exists_stop_of_isLongGap}}
\end{proof}

\begin{checkpointtheorem}[The cut cup bound]
\label{cuts12-cup}
Assume \eqref{cuts12-windows} and \eqref{cuts12-sizes}.
Choose a set of allowed cuts such that every index has a
cut between $1$ and $2J+1$ steps before it.  For the nearest
cut before each cut $i$, write its distance as $l$.
Suppose that either all the intervening far windows have a
common sign, apart from windows ending at or below $\eta$,
or there is a long gap as in \eqref{cuts12-long-gap}.
Then every tested cup product is a continuous coboundary after
multiplication by
\begin{equation}
                              p^{51\kappa}.
 \label{cuts12-cup-exponent}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Use Lemma~\ref{cuts12-standard-points} at every cut and on
both sides, with its own nearest-cut distance.
The points have exponent $25\kappa$, orders $P_\eta$ and
depth $D_{s_i,\eta,l+1}$, which is at least the standard
cut depth.  The Tate-dual annihilators come from
Lemma~\ref{cuts12-killers}.  A constant-sign interval has
one side with jumps at most $\eta$ and the other with jumps
at least $-\eta$; Lemma~\ref{cuts12-plain-stop} supplies
its stop.  At a long gap use Lemma~\ref{cuts12-long-stop}.
Theorem~\ref{cuts12-walk} gives the exponent
$25\kappa+25\kappa+\kappa=51\kappa$.
\proofcode{}{\src{New/Congruences/Lifting/CutExponentBounds}{603}{isScaledCupCoboundary_of_cut_windows}}
\end{proof}

\subsubsection*{Sparse large windows and arbitrary patterns}

\begin{checkpointlemma}[Cuts followed by small windows]
\label{cuts12-sparse-combinatorics}
Let $T$ be a set of thick letters, and let $J\ge1$.
Suppose that for every letter $j$ and every $1\le r,t\le J$,
\[
 T(j)\ \hbox{and}\ T(\varphi^r j)
                  \quad\Longrightarrow\quad
                         \neg T(\varphi^{r+t}j).
\]
Thus no three thick positions have both intervening forward
distances in $[1,J]$.
Call a letter a cut if none of its next $J$ letters is thick.
Then every letter has a cut between $1$ and $2J+1$ steps
before it.  If $i^{-l}$ is its nearest preceding cut, a
thick letter $i^{-r}$ with $0\le r<l$ must satisfy
\[
                       r=0\quad\hbox{or}\quad r+J+1=l.
\]
\end{checkpointlemma}

\begin{proof}
First observe that if a thick letter is not a cut, the
letter $J+1$ steps before it is a cut.  Otherwise a thick
letter in the $J$ positions before it, the given thick
letter, and a thick letter in its next $J$ positions form
a forbidden triple.
For a fixed $i$, first try $i^{-(J+1)}$.  If it is not a
cut, one of its next $J$ letters is thick and equals
$i^{-r}$ for $1\le r\le J$.  Either $i^{-r}$ is a cut,
or the observation gives a cut at $i^{-(r+J+1)}$.
Both possibilities lie in the required range.

Now let $0<r<l$ and $i^{-r}$ be thick.  It is not a cut
by minimality.  Since the first $J$ letters after
$i^{-l}$ are thin, $l-r\ge J+1$.  The observation makes
$i^{-(r+J+1)}$ a cut.  Minimality rules out
$r+J+1<l$, so equality holds.  These arguments apply on
finite Frobenius cycles as well: they use positions along
the orbit, and the sparsity hypothesis includes repetitions
of a letter reached after a full cycle.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/CutExponentBounds}{L603-L1052}{CutExponentBounds},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The sparse-window cup exponent]
\label{cuts12-sparse}
Let $\eta\ge1$, $J\ge1$, and $G+V\le\eta$.
In \eqref{cuts12-windows} take $\beta_i=b$ at thick letters
and $\beta_i=G$ elsewhere, and assume the sparsity condition
of Lemma~\ref{cuts12-sparse-combinatorics}.
Suppose either
\begin{enumerate}
\item the chart is unramified, $p\ge7$, and
$10p^J\eta\le b$; or
\item the signs $\varepsilon_i$ are constant, and
$8e_K\le p^{J+1}$.
\end{enumerate}
If
\begin{equation}
 2e_K(b+5\eta)\le p^{J+1}\Delta,
 \qquad
 20(J+1+d_0)\eta+L_p(2(b+5\eta))\le X,
 \label{cuts12-sparse-sizes}
\end{equation}
then every tested cup product is a continuous coboundary
with exponent
\begin{equation}
                         10^3\bigl(\Delta+(J+1)X\bigr).
 \label{cuts12-sparse-exponent}
\end{equation}
In the second case this result uses no long-gap construction.
\end{checkpointtheorem}

\begin{proof}
Use zero shifts and the cuts of
Lemma~\ref{cuts12-sparse-combinatorics}.  In the general cut
inequalities take
\[
 W=5\eta,\quad B=b+5\eta,\quad n=G_{\rm cut}=10\eta,
 \quad \kappa=12((J+1)X+\Delta)+1.
\]
For $p\ge5$ take
$s_0=\lfloor(b+10\eta)/(p-3)\rfloor+1$; for $p=2,3$
put $s_0=0$, since the corresponding inequality is unused.
The first inequality of \eqref{cuts12-sizes} follows from
\[
 10\eta+5(J+1+d_0)\eta+10d_0\eta
                  \le20(J+1+d_0)\eta.
\]
The height and thin-window inequalities follow from
$\beta_i\le\max\{b,\eta\}$, $p\ge2$, and the definition
of $s_0$.  The depth condition is
\eqref{cuts12-sparse-sizes}.  In the unramified case,
$8e_K=8\le p^2\le p^{J+1}$; the constant-sign case
assumes this inequality.  All shifts satisfy the width
condition.  Since a cut has only thin successors,
$\beta+W=G+5\eta\le6\eta\le G_{\rm cut}$ there,
so every cut is allowed.

It remains to verify the sign-or-gap condition.  With constant
signs it is immediate.  Otherwise consider a nearest-cut
interval.  The combinatorial lemma leaves at most two
possibly large windows: at its current letter and at a
pivot $t$ with $t+J+1=l$.  If the signs are not constant
up to small windows, choose the pivot whose sign differs
from the current sign.  Every other interior letter is thin,
so its far window ends at or below $\eta$; at the current
letter the sign is opposite to the pivot.  The long-gap
conditions hold with $\omega=\eta$ once
\[
             s_0+\eta\sum_{a=0}^Jp^a<b
\]
is checked.  Put $A=p^J\eta$.  The geometric sum is at most
$2p^J$, $p-3\ge4$, and $b\ge10A\ge10$.  Hence
\[
 s_0+\eta\sum_{a=0}^Jp^a
 \le\frac b4+\frac52\eta+1+2A
 \le\frac7{10}b+1<b.
\]
Thus Theorem~\ref{cuts12-cup} applies.
Finally $A_0=(J+1)X+\Delta$ is a positive integer, and
\[
             51\kappa=612A_0+51\le1000A_0.
\]
Increasing the exponent proves
\eqref{cuts12-sparse-exponent}.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/CutExponentBounds}{L603-L1052}{CutExponentBounds},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[Two-size cut inequalities on an unramified chart]
\label{cuts12-two-size-numerics}
Suppose the chart is unramified, $p\ge7$, and
\[
 0<G\le b,\qquad b<Kp^2,\qquad2G<Kp,\qquad W\le K.
\]
Put $q=\lfloor b/p\rfloor$, $L=L_p(2(b+W))$,
$X=3K+L$, $\Delta=4K$, $\kappa=12(2X+4K)+1$, and
$s_0=q+12K$.  If $\beta_i\le b$ and
$0\le s_i\le\max\{q-7K,0\}$, then
\eqref{cuts12-sizes} holds with $J=1$, $n=K$,
$B=b+W$, and $G+W$ in place of the general cut parameter $G$.
\end{checkpointlemma}

\begin{proof}
We have $K\ge1$, $q<Kp$, and $d_0=0$.
Thus the first cost inequality is
$K+L+2W\le3K+L=X$.
The depth bound follows from
$2(b+W)\le4Kp^2$, and $8\le p^2$.
Also $\beta_i+s_i+W\le b+q+W\le2(b+W)$.
The inequality $G+W\le(p-1)K$ follows from
$2G<Kp$, $W\le K$, and $p\ge7$.
For the remaining height bound, use
$b<pq+p$, $q<Kp$, and $p\le Kp$.  They give
\[
 b+W<(p-3)q+3Kp+p+K
       \le(p-3)q+(4p+1)K
       \le(p-3)(q+12K),
\]
where the last inequality is $4p+1\le12(p-3)$.
Finally, if $q\le7K$, the shift plus $W$ is at most
$K\le pK$; otherwise it is at most $q-6K<pK$.
The strict cost inequality holds by the definition of
$\kappa$.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/CutExponentBounds}{L603-L1052}{CutExponentBounds},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The cup exponent for any pattern of the two sizes]
\label{cuts12-any-pattern}
On an unramified chart with $p\ge7$, let the opposite windows
in \eqref{cuts12-windows} have centers $\beta_i=b$ at an
arbitrary set of thick letters and $\beta_i=G$ elsewhere.
Suppose
\[
 \eta\ge1,\qquad V+4\eta\le W\le K,\qquad
 0<G\le b,\qquad b<Kp^2,\qquad2G<Kp.
\]
Then every tested cup product is a continuous coboundary
with exponent
\begin{equation}
                        10^4\bigl(K+L_p(2(b+W))\bigr).
 \label{cuts12-any-pattern-exponent}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Use the parameters of Lemma~\ref{cuts12-two-size-numerics}.
Set $s_i=\max\{q-7K,0\}$ if the successor of $i$ is thick,
and $s_i=0$ otherwise.  Declare $i$ to be a cut precisely
when $s_i<\beta_i$.
Every thick letter is a cut because $s_i\le q<b$.
Every letter with a thin successor is also a cut, since
$s_i=0<G\le\beta_i$.
Consequently there is a cut one or two letters before every
letter: if the first preceding letter is thick it is a cut;
otherwise the second preceding letter has a thin successor.

Every cut is of an allowed kind.  With a thin successor it
has shift zero and its next window satisfies
$\beta+W=G+W$.  With a thick successor it satisfies
\[
 s_0=q+12K\le s_i+19K\le s_i+\kappa,
\]
so the unramified alternative applies.

Consider a nearest-cut interval.  Its length is at most two.
A length-one interval is plain, as is a length-two interval
whose two signs agree.  In the remaining case its current
letter is thick, its preceding letter is thin and is not a
cut, and the cut two steps back has shift zero.
Indeed a thick preceding letter would be a cut, while a thin
current letter would make its predecessor a cut.
Since the intervening thin letter is not a cut,
\[
                     G\le\max\{q-7K,0\},
 \qquad\hbox{hence}\qquad G+7K\le q.
\]
This gives a long gap with $l=2$, pivot $t=0$, and
$\omega=G+W$.  The only nontrivial inequality is
\[
                     q+12K+(G+W)(1+p)<b.
\]
Since $G+W\le q-6K$ and $q<Kp$, its left side minus
$b\ge pq$ is at most
\[
                   2q-6Kp+6K< -4Kp+6K<0.
\]
The opposite signs supply the remaining long-gap condition,
and $\eta\le W\le G+W$ bounds the low window.
Thus Theorem~\ref{cuts12-cup} applies.
With $L=L_p(2(b+W))$, the resulting exponent satisfies
\[
 51\kappa=6120K+1224L+51\le10^4(K+L),
\]
because $K\ge1$.  This proves the claimed allowance for
an arbitrary pattern of thick and thin letters.
\proofcode{, formal context}{\rangeref{New/Congruences/Lifting/CutExponentBounds}{L603-L1052}{CutExponentBounds},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

The preceding two theorems reconstruct the cut estimates in
\Slink{New/Congruences/Lifting/CutExponentBounds}{L603-L1052}
{the cut, sparse-window, and arbitrary-pattern cup bounds}.
Their proofs include the stops, the order inequalities, and
the Frobenius-orbit assembly.  Their local hypotheses must
still be verified for the actual Galois and weight data in
any global application.

\subsection{The remaining prime ranges and the full local defect bound}
\label{loss12-section}

We apply the cut bounds to the prime ranges not covered by
Theorem~\ref{loss11-small-loss}.  The following inequalities strengthen \eqref{loss11-sizes} by specifying
the cutoff $Q$ for small primes and the logarithmic bound $m$.
Let $Q,m,h,G,b,\eta,W,\delta_0$ be nonnegative integers with
\begin{equation}
 \begin{gathered}
 Q,m\ge1,\qquad h\ge30,\qquad
 99\bigl(Q^2+(W+1)Q+Q+W+m\bigr)\le h,\\
 99h^3\le G,\qquad 99G(h^3+1)\le b,\qquad
 2\log(4b)<m,\\
 0\le\delta_0<\eta,\qquad
 99\bigl((\eta+W)Q+\eta+h\bigr)\le h^3.
 \end{gathered}
 \label{loss12-sizes}
\end{equation}
The logarithm in this display is natural.  For a prime $p$, retain
the valuation $\lambda$ in \eqref{loss11-valuation} and put
\begin{equation}
 K=\left\lfloor\frac{2\lambda}{Q}\right\rfloor,\qquad
 J=\lfloor\log_p(h^3)\rfloor.
 \label{loss12-floor-parameters}
\end{equation}
The symbol $K$ in this subsection is an integer allowance, not a
local field.

\begin{checkpointlemma}[The logarithmic bound for the Kummer chart]
\label{loss12-logarithms}
Assume \eqref{loss12-sizes}.  Then
\begin{equation}
 \begin{gathered}
 Q\le h,\quad m\le h/99,\quad
 \eta+W\le h^3/(99Q),\quad
 \delta_0+W\le G,\\
 h^3\le4b,\qquad
 2(b+\delta_0+10G)\le4b,\qquad
 2(b+\delta_0+W+4\eta)\le4b.
 \end{gathered}
 \label{loss12-basic-sizes}
\end{equation}
For every integer $H$ with $1\le H\le4b$,
\begin{equation}
                 \lfloor\log_p H\rfloor<m.
 \label{loss12-log-bound}
\end{equation}
If the chart has ramification index $1\le e\le h$, and
$d_0=0$ for $e=1$, while $d_0=v_p(e)+1$ otherwise, then
\begin{equation}
                         J+1+d_0\le h.
 \label{loss12-different-bound}
\end{equation}
\end{checkpointlemma}

\begin{proof}
The first four assertions follow directly from
\eqref{loss12-sizes}, using $Q\ge1$ and
$\delta_0<\eta$.  In particular $\eta+W\le h^3/99$ and
$G\ge99h^3$.  Thus
$\delta_0+10G<11G\le b$ and
$\delta_0+W+4\eta\le5(\eta+W)\le5h^3/99\le b$.
These inequalities prove the last two bounds in
\eqref{loss12-basic-sizes}; the bound for $h^3$ is immediate.

Since $p\ge2$, integration of $1/t$ on $[1,2]$ gives
$\log p\ge\log2\ge1/2$.  Therefore
\[
 \lfloor\log_p H\rfloor
 \le\frac{\log H}{\log p}\le2\log(4b)<m.
\]
In particular $J\le m-1$.  Also
$v_p(e)\le\lfloor\log_p e\rfloor\le m-1$ because
$1\le e\le h\le4b$.  Hence $d_0\le m$ in both cases, and
$J+1+d_0\le2m\le h$.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L333-L456}{CrystallineCocycles},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The two intervals on each eigenspace]
\label{loss12-letter-windows}
Fix the coefficient root and letter projectors used in
Theorem~\ref{windows11-defect}.  At a coefficient embedding $g$,
let $t_g$ specify whether the embedding is thick, let
$\epsilon_g\in\{1,-1\}$, and suppose the two allowed jump sets
belong to
\[
 [-\eta,\eta]\cup
       -\epsilon_g[\beta_g,\beta_g+W],
 \qquad
 [-\eta,\eta]\cup
        \epsilon_g[\beta_g,\beta_g+W],
 \qquad
 \beta_g=\begin{cases}b+\delta_0,&t_g,\\G+\delta_0,&\neg t_g.
                    \end{cases}
\]
Let $T$ be a predicate on the letters and let $\epsilon_i$ be
their signs.  Whenever $g$ lies over $i$ and either $t_g$ holds
or $p>Q$, assume
\[
                         t_g\Longleftrightarrow T(i),
                  \qquad \epsilon_g=\epsilon_i .
\]
At letter $i$ take the union of the corresponding embedding
jump sets and the parameter jump $0$.  Those unions satisfy
\begin{equation}
 \begin{split}
 U_i&\subset[-R_p,R_p]\cup
                   -\epsilon_i[\beta_i,\beta_i+W],\\
 U'_i&\subset[-R_p,R_p]\cup
                    \epsilon_i[\beta_i,\beta_i+W],\\
 R_p&=\begin{cases}2G,&p\le Q,\\ \eta,&p>Q,\end{cases}
 \qquad
 \beta_i=\begin{cases}b+\delta_0,&T(i),\\G+\delta_0,&\neg T(i).
                       \end{cases}
 \end{split}
 \label{loss12-letter-window-data}
\end{equation}
\end{checkpointlemma}

\begin{proof}
The added jump $0$ belongs to either low window.  If $p>Q$,
thickness and sign are read at every contributing embedding,
so the assertion follows by taking unions.  If $p\le Q$, a
thick embedding is still read correctly.  A thin embedding
has all its allowed jumps in $[-2G,2G]$, regardless of its
sign, because $\eta\le G$ and $\delta_0+W\le G$ by
Lemma~\ref{loss12-logarithms}.  Thus a thin embedding contributes
only to the enlarged low window, even when its thickness or
sign is not read by its letter.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L333-L456}{CrystallineCocycles},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[Integer parts in the two remaining ranges]
\label{loss12-floor-thresholds}
Assume \eqref{loss12-sizes} and \eqref{loss12-floor-parameters}.
If $p\le Q$, then
\begin{equation}
                  K\ge1,\qquad 2(b+\delta_0)<h^2K.
 \label{loss12-small-threshold}
\end{equation}
If $p>Q$ and $\lambda\ge h^3$, then
\begin{equation}
 \begin{gathered}
 K\ge1,\qquad KQ\ge\lambda+1,\qquad
 b+\delta_0<Kp^2,\\
 2(G+\delta_0)<Kp,\qquad W+4\eta\le K.
 \end{gathered}
 \label{loss12-large-threshold}
\end{equation}
\end{checkpointlemma}

\begin{proof}
The definition of $K$ gives
$2\lambda<(K+1)Q$.  Lemma~\ref{loss11-detection} gives
$2b<p(\lambda+1)$.
For $p\le Q$ these imply
\[
                    4b<(K+1)Q^2+2Q.
\]
The size conditions give $Q^2+2Q\le h\le b$ and
$2\delta_0<b$.  Consequently
\[
 KQ^2>4b-Q^2-2Q\ge3b>2(b+\delta_0).
\]
This proves $K\ge1$ and \eqref{loss12-small-threshold},
since $Q\le h$.

Now suppose $\lambda\ge h^3$ and $p>Q$.  Since
$h^3\ge Q$, Euclidean division of $2\lambda$ by $Q$ gives
\[
 KQ\ge2\lambda-Q+1\ge\lambda+1.
\]
In particular $K\ge1$.  The low-window size inequality gives
\[
 \delta_0<\frac{K}{99},\qquad
 W+4\eta\le4(\eta+W)<\frac{4K}{99}\le K.
\]
Indeed, $99Q(\eta+W)\le h^3\le\lambda<KQ$.
The factorial inequality now yields
\[
 b<\frac{p(\lambda+1)}2\le\frac{pKQ}2
                                  <\frac{Kp^2}2.
\]
Adding $\delta_0<K/99$ proves $b+\delta_0<Kp^2$.
Finally,
\[
 2G\le\frac{2b}{99(h^3+1)}
      <\frac{pKQ}{99(h^3+1)}\le\frac{Kp}{99},
 \qquad
 2\delta_0<\frac{2K}{99}\le\frac{Kp}{99}.
\]
Their sum is less than $Kp$.  This proves
\eqref{loss12-large-threshold}.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L333-L456}{CrystallineCocycles},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

For the next statements work on the canonical Kummer chart of
$G_F$, where $F/\mathbb Q_p$ has ramification index $e$ and
residue degree $f$, so $[F:\mathbb Q_p]=ef$.  The group on which
the period points and their continuous primitives are constructed
is $G_F$ itself.  Thus no descent from a larger local field is
used.  Let $\mathcal C$ be the crystalline lattice class specified
by its allowed embedding jumps, and let $L$ be a crystalline
$\mathcal O$-lattice of rank $\rho$.  Use the actual form-defined
modules of their cocycle extensions, including the Tate-dual
extensions attached to every admissible pairing.  Retain the
coefficient root and letter decomposition of the preceding lemma.
These are representation hypotheses; the following estimates do
not assert existence of such data for a global representation.

\begin{checkpointtheorem}[The cup exponent for small primes]
\label{loss12-small-cup}
Assume \eqref{loss12-sizes}, \eqref{loss12-floor-parameters},
$p\le Q$, $e\le h$, and the letter windows
\eqref{loss12-letter-window-data}.  Write $\Phi$ for Frobenius
on the letters.  Suppose no three thick letters occur with two
successive gaps at most $J$: for every letter $i$ and
$1\le r,s\le J$,
\begin{equation}
 T(i)\ \hbox{and}\ T(\Phi^r i)
                         \quad\Longrightarrow\quad
                              \neg T(\Phi^{r+s}i).
 \label{loss12-sparsity}
\end{equation}
Suppose either the chart is unramified with $p\ge7$, or all
the signs $\epsilon_i$ are equal.  Then
\begin{equation}
 p^{\,10^4K(J+1)}Z_f(L)
                  \subseteq\operatorname{Ann}_{\smile}(\mathcal C,L),
 \qquad J+1\le m.
 \label{loss12-small-cup-bound}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Apply Theorem~\ref{cuts12-sparse} with low radius $2G$, far
centres $b+\delta_0$ and $G+\delta_0$, width $W$, depth
allowance $2K$, and step-cost allowance $K$.
The thin far window lies in the enlarged low window because
$G+\delta_0+W\le2G$.
Since $p\le Q\le h$, one has $J\ge1$, and
\[
                p^J\le h^3<p^{J+1}.
\]
For the unramified alternative,
\[
             10p^J(2G)\le20Gh^3\le b+\delta_0.
\]
For the constant-sign alternative,
$8e\le8h\le h^3<p^{J+1}$.
Thus the respective sign or distance condition of that theorem
holds.

Put $B=b+\delta_0$.  By
Lemma~\ref{loss12-floor-thresholds}, $2B<h^2K$.
Since $10G\le B$ and $e\le h$,
\[
 2e(B+10G)\le4eB<2eh^2K
                      \le2h^3K<2Kp^{J+1}.
\]
This proves its depth condition.
Lemma~\ref{loss12-logarithms} bounds its step cost by
\[
 \begin{split}
 20(J+1+d_0)(2G)
     +\lfloor\log_p(2(B+10G))\rfloor
 &\le40Gh+hG\\
 &=41Gh<K.
 \end{split}
\]
For the last inequality, $h^2K>2B\ge2b
\ge198G(h^3+1)$ implies $K>198Gh$.
All the hypotheses of the sparse-cut theorem are now verified.
Its exponent is
\[
 10^3\bigl(2K+(J+1)K\bigr)\le10^4K(J+1).
\]
Apply the pairwise assertion to the identity-parametrized side
$Z_f(L)$, to every crystalline cocycle of every member of
$\mathcal C$, and to every admissible finite-coefficient pairing.
This gives the inclusion in \eqref{loss12-small-cup-bound}.
The continuous primitives are those of the cut theorem on
$G_F$.  Finally \eqref{loss12-log-bound}, with $H=h^3$,
gives $J<m$, equivalently $J+1\le m$.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L333-L456}{CrystallineCocycles},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The cup exponent for large loss]
\label{loss12-large-cup}
Assume \eqref{loss12-sizes}, \eqref{loss12-floor-parameters},
$p>Q$, $\lambda\ge h^3$, and the letter windows
\eqref{loss12-letter-window-data}.  Suppose the chart is
unramified and $p\ge7$.  No sparsity or constant-sign condition
is required.  Then
\begin{equation}
 p^{\,10^4Km}Z_f(L)
                     \subseteq\operatorname{Ann}_{\smile}(\mathcal C,L).
 \label{loss12-large-cup-bound}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Apply Theorem~\ref{cuts12-any-pattern} with low radius $\eta$,
width $W$, centres $B=b+\delta_0$ and $G+\delta_0$, and
$M=W+4\eta$.  Here $\eta\ge1$, $0<G+\delta_0\le B$,
and Lemma~\ref{loss12-floor-thresholds} gives
\[
                   B<Kp^2,\qquad
             2(G+\delta_0)<Kp,\qquad M\le K.
\]
The resulting exponent is
$10^4(K+\lfloor\log_p(2(B+M))\rfloor)$.
By Lemma~\ref{loss12-logarithms}, the logarithmic term is at
most $m-1$.  Since $K,m\ge1$,
\[
 K+\lfloor\log_p(2(B+M))\rfloor
             \le K+m-1\le Km.
\]
The last inequality is $(K-1)(m-1)\ge0$.
Using the universal side and all admissible pairings as in
Theorem~\ref{loss12-small-cup} proves
\eqref{loss12-large-cup-bound}.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L333-L456}{CrystallineCocycles},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

The preceding arithmetic reconstructs
\Slink{New/Congruences/LocalLoss/CrystallineCocycles}{L333-L456}
{the small-prime and large-loss applications of the cut bounds}.
Every logarithmic, ramification and floor allowance has been
included in the displayed inequalities.

\begin{checkpointtheorem}[The normalized local defect in all prime ranges]
\label{loss12-full-defect}
Retain \eqref{loss12-sizes}, the canonical local setting above,
and \eqref{loss12-letter-window-data}.  If $p\le Q$, assume
$e\le h$, the sparsity condition \eqref{loss12-sparsity},
and either an unramified chart with $p\ge7$ or constant letter
signs.  If $p>Q$, assume an unramified chart with $p\ge7$.
Let $\mu\ge0$ be an integer.  For the range $p>Q$ and
$\lambda<h^3$, suppose additionally that either
\begin{enumerate}
 \item every negative allowed jump is at most $-h/2$, and
 at every coefficient embedding at most $\mu$ jumps of $L$,
 counted with multiplicity, lie in $[-\eta,\eta]$; or
 \item all allowed jumps of $L$ lie in $[-\eta,0]$.
\end{enumerate}
Then
\begin{equation}
 \widehat\lambda_{\mathcal O}\!\left(
 \frac{Z_f(L)}
 {H_{\mathcal C}(L)}\right)
 \le ef\,10^5\left(
       \rho m\left\lfloor\frac{2\lambda}{Q}\right\rfloor
                           +\mu\lambda\right).
 \label{loss12-full-defect-bound}
\end{equation}
The coefficient and letter hypotheses may be supplied by
Lemma~\ref{loss12-letter-windows}.  In the first alternative
the defect is zero when $\lambda<\lfloor h/5\rfloor$; in the
second it is zero throughout $\lambda<h^3$.
\end{checkpointtheorem}

\begin{proof}
If $p\le Q$, Theorem~\ref{loss12-small-cup} and $J+1\le m$
give cup exponent at most $10^4Km$.  If $p>Q$ and
$\lambda\ge h^3$, Theorem~\ref{loss12-large-cup} gives the
same bound.  In either case
Lemma~\ref{budget8-exponent-defect}, with local degree $ef$,
gives the stronger estimate
\[
 \widehat\lambda_{\mathcal O}\!\left(
 \frac{Z_f(L)}
 {H_{\mathcal C}(L)}\right)
                 \le2ef\,\rho\,10^4Km.
\]
Since $2\cdot10^4\le10^5$ and $\mu\lambda\ge0$, this implies
\eqref{loss12-full-defect-bound}.
This application uses the actual finite free crystalline-cocycle
module, whose rank is at most $2ef\rho$; the exponent multiplies
by the rational prime $p$, so coefficient ramification is already
accounted for by the normalization.

It remains to consider $p>Q$ and $\lambda<h^3$.
The chart is unramified, hence $e=1$, and the low radius in
\eqref{loss12-letter-window-data} is $\eta$.
Conditions \eqref{loss12-sizes} imply
\eqref{loss11-sizes} and \eqref{loss11-floor-sizes}.
Theorem~\ref{loss11-small-loss} therefore gives exactly
\eqref{loss12-full-defect-bound}, including the two asserted
zero-defect cases.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L333-L456}{CrystallineCocycles},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointcorollary}[The local defect bound in all ranges]
\label{loss12-one-place}
Under the hypotheses of Theorem~\ref{loss12-full-defect}, set
\[
 Q=kt_*,\qquad
 \mu=\left\lfloor\frac{\rho m}{kx}\right\rfloor,
 \qquad k,m,t_*,x\ge1,\quad x\le t_*.
\]
With $D_p$ defined by \eqref{budget8-defect-number}, the
normalized local defect is at most
\begin{equation}
                    [F:\mathbb Q_p]\,\frac{\rho D_p}{x}.
 \label{loss12-one-place-bound}
\end{equation}
In particular $\rho=r_0,x=1$ and $\rho=1,x=t_*$
give the respective inequalities of
\eqref{budget8-one-place-input}, whenever the actual local
data satisfy the hypotheses above.
\end{checkpointcorollary}

\begin{proof}
Substitute the displayed $Q$ and $\mu$ in
\eqref{loss12-full-defect-bound}, then apply
Lemma~\ref{budget8-floor-budget} with $\lambda_p=\lambda$.
Its term $b\,v_p(M)$ is nonnegative.  Since
$ef=[F:\mathbb Q_p]$, the resulting factor is precisely the
local degree in \eqref{loss12-one-place-bound}.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineCocycles}{L333-L456}{CrystallineCocycles},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

This corollary supplies all prime ranges of the crystalline
local estimate as a local implication from its representation,
chart, window and sparsity hypotheses.
Theorem~\ref{app13-crystalline-summands} below verifies the
field, weight and numerical conditions for the constructed data,
assuming the stated rational representations and their local
compatibilities.  The passage from the actual defect to relation
colength and the sum over places are
Corollary~\ref{local8-global-comparison} and
Theorem~\ref{budget8-aggregate}; they introduce no further
coefficient-degree factor.

\paragraph{Passage to the prescribed local types.}
\label{close12-frontier}
Theorem~\ref{loss12-full-defect} covers the three prime ranges.
To sum the local losses we must check its weight and field hypotheses
for the prescribed representations. This is done in
Corollary~\ref{assembly16-local-allowance}.

\section{Galois representations of the Hecke systems}\label{full:representations}
We determine the local Galois representations on the distinguished summands and then on every Hecke eigensystem in the ambient space. The latter result permits us to separate the eigensystems by an integral Hecke operator.

\label{matrix13-section}

Lemma~\ref{fit5-main-rows} requires the integral span of the Galois image to be the full matrix algebra. It also requires a scalar in the image whose difference from $1$ is a unit. We deduce both properties from the primitive local type. After one finite extension of the coefficient field, they hold for every stable lattice in each distinguished summand. Theorem~\ref{green15-main-local} identifies the local type of those summands, and Theorem~\ref{rankone16-selmer} gives the corresponding rank-one conditions.

Throughout this subsection \(\ell\) is the coefficient prime,
\(O\) is the ring of integers of a finite extension \(K/\mathbb Q_\ell\),
and a root of unity is taken in \(\overline{\mathbb Q}_\ell\) unless
another field is specified.

\begin{checkpointlemma}[The reduction test for roots of unity]
\label{matrix13-root-unit}
For roots of unity \(x,y\), the difference \(x-y\) is a unit in any
coefficient ring containing them if and only if \(x/y\) does not have
\(\ell\)-power order.  Equivalently,
\[
 x^{\ell^a}\ne y^{\ell^a}\quad\hbox{for every }a\ge0
 \quad\Longleftrightarrow\quad v_\ell(x-y)=0.
\]
\end{checkpointlemma}

\begin{proof}
Every root of unity is an integral unit.  A root of unity of
\(\ell\)-power order reduces to \(1\) in residue characteristic \(\ell\).
A root \(z\ne1\) of order \(d\) prime to \(\ell\) cannot reduce to \(1\):
the equality \(1+z+\cdots+z^{d-1}=0\) would reduce to \(d=0\).
Decompose the order of \(x/y\) into its \(\ell\)-power and prime-to-\(\ell\)
parts.  The preceding observations show that \(x/y\) reduces to \(1\)
exactly when its prime-to-\(\ell\) part is trivial.  Since \(y\) is a
unit, the same condition says that \(x-y\) is a nonunit.
\proofcode{, formal context}{\rangeref{Lib/LocalGL/Green/LabelCharacters}{L561-L601}{LabelCharacters},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[A primitive Frobenius orbit survives removal of one prime]
\label{matrix13-orbit}
Let \(q>1\) be an integer with \(q\equiv1\pmod3\), and let \(r=3^d\) with \(d\ge1\).
Set \(M=q^r-1\).  For every prime \(\ell\), the order of \(q\) modulo
\[
 M_{\ell'}=M/\ell^{v_\ell(M)}
\]
is exactly \(r\).  Consequently, if \(\xi\) has order \(M\), then
\[
 \xi^{q^i\ell^a}\ne\xi^{q^j\ell^a}
       \qquad(0\le i<j<r,\ a\ge0).
\]
This statement holds in every field in which an element of order \(M\)
exists.
\end{checkpointlemma}

\begin{proof}
Put \(u=q^{r/3}\). Since \(u\equiv1\pmod3\), the integer
\(u^2+u+1>3\) is \(3\bmod9\), and hence has at least two distinct
prime divisors. Choose one of them, \(p\ne\ell\). The factorization
\(M=(u-1)(u^2+u+1)\) gives \(v_p(M_{\ell'})>v_p(u-1)\), so
\(M_{\ell'}\nmid q^{r/3}-1\). The order of \(q\bmod M_{\ell'}\)
divides the power of three \(r\) and does not divide \(r/3\). It is \(r\).
Equality of two of the indicated powers of \(\xi\) would give
\(M_{\ell'}\mid q^i(q^{j-i}-1)\), forcing \(r\mid j-i\).
\proofcode{}{The factorization handles all \(\ell\) together.
Compare \src{Lib/LocalGL/Green/LabelCharacters}{564}{injOn_Iio_pow_card_pow_of_isPrimitiveRoot}}
\end{proof}

\begin{checkpointlemma}[The selected character twist preserves primitive type]
\label{matrix13-primitive-twist}
Let \(\mathbb F_q\) be a finite field, let \(N^2\mid q-1\), and let
\(\alpha\in\mathbb F_q^\times\) satisfy \(\alpha^N=1\).
If \(\xi\in\mathbb F_{q^r}^\times\) has order \(q^r-1\), then
\(\alpha\xi\) has the same order.  In particular, multiplying all roots
of a primitive degree-\(r\) polynomial by \(\alpha\) gives another
primitive degree-\(r\) polynomial.

For the roots \(\xi_i=(\alpha\xi)^{q^i}\), \(0\le i<r\), put
\[
 a_0=\frac{q^r-1}{q-1},\qquad y=(\alpha\xi)^{a_0}.
\]
Then \(y\) has order \(q-1\) and \(\xi_i^{a_0}=y\) for every \(i\).
\end{checkpointlemma}

\begin{proof}
Write \(M=q^r-1\).  Since \(\xi\) generates
\(\mathbb F_{q^r}^\times\), one has
\(\alpha=\xi^{cM/N}\) for an integer \(c\).
Every prime divisor of \(M\) divides \(M/N\): this is immediate for
primes not dividing \(N\), and follows from \(N^2\mid M\) for the
remaining primes.  Hence \(1+cM/N\) is prime to \(M\), proving that
\(\alpha\xi=\xi^{1+cM/N}\) is primitive.
Because \(\alpha\in\mathbb F_q\), its Frobenius orbit is precisely the
scaled orbit of \(\xi\), so the degree remains \(r\).
The formula for the order of a power gives \(\operatorname{ord}(y)=q-1\).
Thus \(y\in\mathbb F_q^\times\) and
\(\xi_i^{a_0}=y^{q^i}=y\).
\proofcode{, formal context}{\rangeref{Lib/LocalGL/Green/LabelCharacters}{L561-L601}{LabelCharacters},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The integral endomorphism algebra of a tame pair]
\label{matrix13-units}
Let \(L\) be a free \(O\)-module of rank \(r\ge1\), and let
\(A,F\in\operatorname{GL}_O(L)\).  Suppose that
\[
 F^{-1}AF=A^q
\]
for an integer \(q\ge1\), and that \(A\) has an eigenvalue
\(\zeta\in O^\times\) on \(K\otimes_O L\).  Put
\(\zeta_i=\zeta^{q^i}\).  Assume
\[
 \zeta_r=\zeta_0,\qquad
 \zeta_i-\zeta_j\in O^\times\quad(0\le i<j<r).
\]
Then the \(O\)-algebra generated by \(A,F,F^{-1}\) is
\(\operatorname{End}_O(L)\), and \(F^r=c\,1\) for some \(c\in O^\times\).

\end{checkpointtheorem}

\begin{proof}
Write \(B=O[A,F,F^{-1}]\) and let \(k\) be the residue field of \(O\).
The first \(r\) translates by \(F\) of a \(\zeta\)-eigenvector have
distinct eigenvalues \(\zeta_i\), so they form a basis over \(K\).
The characteristic polynomial of \(A\) therefore has \(r\) distinct
roots modulo the maximal ideal. Over \(\bar k\), every
\(\bar A\)-invariant subspace is a sum of its eigenlines.
The relation \(AF=FA^q\) makes \(\bar F\) cycle through all these
lines. The residual action is thus absolutely irreducible.
Burnside's theorem gives the full endomorphism algebra over \(\bar k\),
and hence over \(k\) by dimension \cite[\S3.2]{etingofrep}.
Nakayama's lemma applied to \(\operatorname{End}_O(L)/B\) gives
\(B=\operatorname{End}_O(L)\). Over \(K\), \(F^r\) preserves each
\(A\)-eigenline and therefore commutes with \(A\) as well as \(F\).
It lies in the centre of \(B\) and is invertible on \(L\), so it is a unit scalar.
\proofcode{}{Lean proves residual spanning by interpolation on the same
eigenvalues and lifts a basis by its unit determinant.
\rangeref{Lib/GaloisRep/Pseudocharacter/Pseudorepresentations}{L116-L194}{Integral span and scalar Frobenius}}
\end{proof}

\begin{checkpointcorollary}[Full span for every stable lattice]
\label{matrix13-stable-span}
Let \(R:G\to\operatorname{GL}(V)\) be a representation over \(K\),
and suppose \(s,\phi\in G\) satisfy
\[
 R(\phi)R(s)R(\phi)^{-1}=R(s)^q.
\]
Suppose \(R(s)\) has eigenvalue \(\zeta\), where
\(\zeta^{q^r}=\zeta\), and the \(r\) numbers
\(\zeta^{q^i}\), \(0\le i<r=\dim_KV\), have pairwise unit
differences.  After adjoining \(\zeta\) to \(K\), every
\(G\)-stable \(O\)-lattice \(L\subset V\) satisfies
\[
 \operatorname{span}_O\{R(g)|_L:g\in G\}
       =\operatorname{End}_O(L),
 \qquad R(\phi^r)|_L\in O^\times\,1.
\]
\end{checkpointcorollary}

\begin{proof}
For any such \(L\), the \(O\)-span of \(R(G)\) is an algebra and contains
\(A=R(s)\), \(F=R(\phi^{-1})\) and \(F^{-1}\). By
Theorem~\ref{matrix13-units} it is all of \(\operatorname{End}_O(L)\).
Inverting \(F^r\) gives the assertion for \(R(\phi^r)\).
\proofcode{}{\rangeref{Lib/GaloisRep/Pseudocharacter/Pseudorepresentations}{L116-L194}{The span of a stable lattice}}
\end{proof}

\begin{checkpointlemma}[A common power gives the required scalar inertia]
\label{matrix13-scalar}
Let \(s\) act on \(V\) with a squarefree annihilating polynomial whose
roots are \(\tau(\xi_1),\ldots,\tau(\xi_a)\), where the \(\xi_i\)
are roots of unity in a finite-field algebraic closure and
\(\tau\) is an injective multiplicative map on their group.
Suppose \(\xi_i^v=y\) for every \(i\).
Then \(R(s^v)=\tau(y)\,1\).

Suppose in addition that positive integers \(N,j,s_0,m,r\) satisfy
\[
 2^{s_0}5^{s_0}\mid N,\qquad
 1\le j\le m,\qquad m(4r+2)<2^{s_0},
\]
and that
\[
                  y^a=1\ \Longrightarrow\ N\mid ja.
\]
Then, for every coefficient prime \(\ell\),
\[
 \tau(y)^{\ell^a t}-1\in O^\times
       \qquad(a\ge0,\ 1\le t\le4r+2)
\]
in every coefficient ring containing \(\tau(y)\).
\end{checkpointlemma}

\begin{proof}
The annihilating polynomial divides \(X^v-\tau(y)\), since it is
squarefree and all its roots satisfy that equation.  Evaluating at
\(R(s)\) proves the scalar identity.

Choose \(p_*\in\{2,5\}\) different from \(\ell\).
If \(\tau(y)^{\ell^a t}\) had \(\ell\)-power order, then for some
\(b\ge0\) injectivity of \(\tau\) would give
\(y^{\ell^{a+b}t}=1\).  Hence
\[
 p_*^{s_0}\mid j\ell^{a+b}t.
\]
Since \(p_*\ne\ell\), this forces \(p_*^{s_0}\mid jt\), although
\[
 0<jt\le m(4r+2)<2^{s_0}\le p_*^{s_0}.
\]
This contradiction and Lemma~\ref{matrix13-root-unit} prove the
unit assertion.
\proofcode{, formal context}{\rangeref{Lib/LocalGL/Green/LabelCharacters}{L561-L601}{LabelCharacters},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The matrix and scalar hypotheses from the selected labels]
\label{matrix13-selected-types}
Fix the coefficient prime \(\ell\), the two distinct level primes
\(p_0,p_1\), the residue-character
order \(N\), the tower exponent \(s_0\), and the ambient rank
\(r=3^d\), \(d\ge1\).  Suppose
\[
 N^2\mid p_i-1,\qquad 9\mid p_i-1\quad(i=0,1),\qquad
 2^{s_0}5^{s_0}\mid N,\qquad m(4r+2)<2^{s_0}.
\]
Choose \(i\) with \(p_i\ne\ell\) and a place \(w\mid p_i\) with
residue field \(\kappa_w=\mathbb F_{p_i}\). Let \(R\) be one of the
following representations, with the indicated local type at \(w\).
\begin{enumerate}
 \item a rank-\(r\) representation whose type polynomial is a
 primitive degree-\(r\) polynomial with its roots multiplied by
 \(\alpha_i\in\mathbb F_{p_i}^\times\), \(\alpha_i^N=1\);
 \item a rank-one representation whose type polynomial is
 \(X-\alpha_i\), where \(\alpha_i=\omega_i^{-j}\),
 \(\operatorname{ord}(\omega_i)=N\), and \(1\le j\le m\).
\end{enumerate}
Here the local type means that a tame generator \(s_i\) has the
squarefree annihilator obtained from these roots by an injective
multiplicative map into \(\overline{\mathbb Q}_\ell^\times\).
Assume that the representation kills wild inertia at this place;
then arithmetic Frobenius \(\phi_i\) satisfies the tame relation
\[
 R(\phi_i)R(s_i)R(\phi_i)^{-1}=R(s_i)^{p_i}.
\]

Over a sufficiently large finite coefficient field, every stable
lattice \(L\) in \(R\) has full integral matrix span.  If its rank is
\(\rho\in\{r,1\}\), then \(R(\phi_i^\rho)\) is scalar, and
\[
             \chi_\ell(\phi_i^\rho)=p_i^\rho.
\]
There is also an element \(\gamma_*\) in inertia at this place with
\[
 R(\gamma_*)=\zeta_*\,1,\qquad
 \zeta_*^{\ell^a t}-1\in O^\times
       \quad(a\ge0,\ 1\le t\le4r+2).
\]
In particular both \(\zeta_*-1\) and \(\zeta_*^2-1\) are units.
\end{checkpointtheorem}

\begin{proof}
In the primitive case, Lemma~\ref{matrix13-primitive-twist}
shows that the scaled polynomial remains primitive.
Its roots are a complete Frobenius orbit
\(\xi,\xi^{p_i},\ldots,\xi^{p_i^{r-1}}\), with
\(\operatorname{ord}(\xi)=p_i^r-1\).
Lemma~\ref{matrix13-orbit} and injectivity of the multiplicative
map show that the images of distinct roots remain distinct after
raising to any \(\ell\)-power.  Their differences are therefore
units by Lemma~\ref{matrix13-root-unit}.
At least one of these images is an eigenvalue, because the
annihilating polynomial kills \(R(s_i)\) and the rank is positive.
Its full orbit has \(r\) members, so
Corollary~\ref{matrix13-stable-span} applies.

Take \(v=(p_i^r-1)/(p_i-1)\).  The common value \(y=\xi^v\)
has order \(p_i-1\), hence \(y^a=1\) implies \(N\mid a\)
and therefore \(N\mid ja\), with \(j=1\) if desired.
Lemma~\ref{matrix13-scalar} gives the scalar inertia element
\(\gamma_*=s_i^v\) and all the unit differences.

In rank one the matrix-span and Frobenius-scalar statements are
immediate.  Take \(v=1\) and \(y=\alpha_i=\omega_i^{-j}\).
Then \(y^a=1\) implies \(N\mid ja\), so the same scalar lemma
applies.  The cyclotomic formula in either case is the usual action
of arithmetic Frobenius at a place of residue cardinality \(p_i\),
which is prime to \(\ell\).
\proofcode{, formal context}{\rangeref{Lib/LocalGL/Green/LabelCharacters}{L561-L601}{LabelCharacters},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

For the data in Proposition~\ref{prop:scales}, Lemma~\ref{tame13-split-level}
gives \(E_w=\mathbb Q_{p_i}\) at each chosen place \(w\mid p_i\).
Their level congruences give
\(N^2\mid p_i-1\), with \(N=q_2(s_0)=(q_0d)^{s_0+6}\).
Here \(q_0\) is the fixed modulus denoted by \(Q\) in that data
construction, and \(d\) is its fixed auxiliary quadratic prime.
Since \(18480\mid q_0\), the divisibility by \(9\) and by
\(2^{s_0}5^{s_0}\) follows.  The explicit family has
\[
 \sqrt x\le m\le2\sqrt x,\qquad r\le3x^5,\qquad
 2^{s_0}=m^{22}.
\]
For \(x\ge3\),
\[
 m(4r+2)\le28x^{11/2}<x^{11}\le m^{22}=2^{s_0}.
\]
Thus the numerical hypotheses of
Theorem~\ref{matrix13-selected-types} hold in this family.

Good label tuples supply a primitive polynomial at each level prime,
as in the earlier type-selection argument; the rank-one label is
\(X-1\) before the prescribed character scaling.
For any coefficient prime \(\ell\), at least one of the two distinct
level primes is different from \(\ell\), and the theorem uses its
actual tame inertia action only at that place.
An allowed twist is unramified at these old chosen places, so it
does not change the selected type.  Applying
Theorem~\ref{matrix13-selected-types} therefore verifies the matrix
and scalar clauses for any representation realizing those types.
In particular the scalar and matrix hypotheses of
Lemma~\ref{fit5-main-rows} and the stronger scalar condition used by
the root-chain argument are consequences of type compatibility.

This is the ordinary linear-algebra and finite-field argument behind
\Slink{Lib/LocalGL/Green/LabelCharacters}{L561-L601}
{the primitive orbit calculation},
\Slink{Lib/GaloisRep/Pseudocharacter/Pseudorepresentations}{L110-L205}
{the integral tame-pair span}, and
\Slink{New/Congruences/GaloisRepresentations/RowsAndColumnsFromLabels}{L330-L617}
{the passage from selected labels to main-summand scalar elements}.
The integral projectors above also show directly that no lattice index
or denominator is lost in the matrix-span assertion.
Theorem~\ref{green15-main-local} and Corollary
\ref{green15-normalized-local} identify the actual main local
types, so Theorem~\ref{assembly15-main-selmer} applies the present
matrix and scalar argument to those rows.
Theorem~\ref{rankone16-selmer} does the same for the original
rank-one rows, and Theorem~\ref{assembly16-ambient-family}
supplies the full ambient realizations.

\subsection{The jumps of the main summands and their Tate duals}
\label{weights13-section}

We verify the weight hypotheses for the two multisets used by
the descent pairs and the rank-one main pairs.  This calculation
is independent of the existence of their Galois representations.
Corollary~\ref{bridge14-normalized-rows} identifies these jumps
for the realized main rows, in the convention of
Lemma~\ref{budget8-cocycle-rank}.  The main local types are
identified in \S\ref{green15-section}; the rank-one and
ambient comparisons are supplied in \S\ref{rankone16-section}
and Theorem~\ref{assembly16-ambient-family}.

Write $r$ for the target rank and retain the data
\[
 k=r+1-m,\qquad t_*=5r,\qquad h=r^8,\qquad \Delta=2h.
\]
Here $r$ is odd, $m$ is even, $1\le m<r$, and $k$ is even.
For the infinite place $v$ of a complex embedding $\sigma$, put
\[
 \epsilon_\sigma=\begin{cases}1,&\sigma\text{ belongs to the CM type},\\
                             -1,&\text{otherwise},\end{cases}
 \qquad
 w_j(v)=\kappa(v)+(2j+1)h.
\]
The two values of $\kappa$ are $b$ on $\Phi_b$ and
$G=xb/x_1$ elsewhere.  We use the target parameters, numbered
from zero,
\begin{equation}
 \lambda_q(v)=
 \begin{cases}
 k/2-1-q,&0\le q<k-1,\\
 h-w_{q+2-k}(v),&k-1\le q<r.
 \end{cases}
 \label{weights13-target}
\end{equation}
All of these are integers.  The elementary size inequalities
needed first are
\begin{equation}
 r\ge3,\qquad 0<G\le b,\qquad 3t_*\le h,\qquad 4mh\le h^2,
 \qquad 2h^2+t_*<G.
 \label{weights13-basic-sizes}
\end{equation}
Lemma~\ref{weights13-sizes} verifies them, together with the
quantitative bounds, for the data constructed in
\hyperref[data-existence-human]{the existence argument}.

\begin{checkpointlemma}[The normalization of the row jumps]
\label{weights13-normalization}
Let $r$ and $t_*$ be odd.  For diagram entries $a_q(v)$ with
Harish--Chandra parameters
\[
 \lambda_q(v)=a_q(v)+(r-1)/2-q,
\]
the jumps in the CM convention are
$q-a_q(v)$ at the chosen embedding and
$r-1-q+a_q(v)$ at its conjugate.  After subtracting
$(r-t_*)/2+\epsilon_\sigma w_j(v)$, the jumps are
\begin{equation}
 u_{j,q}(\sigma)=\lfloor t_*/2\rfloor
                    -\epsilon_\sigma\bigl(\lambda_q(v)+w_j(v)\bigr).
 \label{weights13-row-jumps}
\end{equation}
\end{checkpointlemma}

\begin{proof}
The two unshifted expressions are both
$(r-1)/2-\epsilon_\sigma\lambda_q(v)$.  Subtracting the
displayed shift gives $(t_*-1)/2-
\epsilon_\sigma(\lambda_q(v)+w_j(v))$.
Since $t_*$ is odd, $(t_*-1)/2=\lfloor t_*/2\rfloor$.
This proves the identity, including its integral normalization.
It does not assert the Hodge--Tate comparison for a Galois
representation; it identifies exactly the multiset that such a
comparison must supply.
\proofcode{, formal context}{\rangeref{New/Congruences/GaloisRepresentations/RowsFromEigensystems}{L58-L258}{RowsFromEigensystems},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The explicit descent-pair jump multiset]
\label{weights13-main-profile}
Assume \eqref{weights13-basic-sizes}, and let $1\le j\le m$.
Let $J_j(\sigma)$ be the multiset of the $r$ integers
in \eqref{weights13-row-jumps}, with the parameters
\eqref{weights13-target}.  Then the following hold.
\begin{enumerate}
 \item For $q<k-1$,
 \[
       |\epsilon_\sigma u_{j,q}(\sigma)+w_j(v)|\le t_*.
 \]
 For $k-1\le q<r$,
 \[
                    h/2\le |u_{j,q}(\sigma)|\le4mh.
 \]
 \item Exactly $m$ members of $J_j(\sigma)$ have absolute
 value at most $2h^2$, counted with multiplicity.  In particular
 their number is at most $\lfloor rm/k\rfloor$.
 \item The total number of negative jumps at $\sigma$ and
 $\bar\sigma$, counted with multiplicity, is at most $r$.
\end{enumerate}
\end{checkpointtheorem}

\begin{proof}
Put $\tau=\lfloor t_*/2\rfloor$.  On the first block,
$|\lambda_q(v)|\le k/2-1$, and $k\le r\le t_*$.  Therefore
\[
 |\epsilon_\sigma u_{j,q}+w_j|
       =|\epsilon_\sigma\tau-\lambda_q|
       \le \tau+k/2-1\le t_*.
\]
On the second block put $i=q+2-k$.  As $q$ runs through this
block, $i$ runs through $1,\ldots,m$ exactly once.  The large
weight cancels:
\[
          \lambda_q(v)+w_j(v)=(2(j-i)+1)h.
\]
Since $1\le i,j\le m$, the absolute value of the odd integer
$2(j-i)+1$ lies between $1$ and $2m-1$.  It follows that
\[
 h-\tau\le |u_{j,q}|
                \le(2m-1)h+\tau\le2mh\le4mh,
\]
and $h-\tau\ge h/2$ by \eqref{weights13-basic-sizes}.

Every jump in the second block has absolute value at most
$h^2$.  Every jump in the first block has absolute value at
least $w_j(v)-t_*>2h^2$.  Thus the small-jump count is exactly
the length $m$ of the second block.  Since $k\le r$,
$mk\le rm$, so $m\le\lfloor rm/k\rfloor$.

Conjugation preserves $v$ and reverses $\epsilon_\sigma$.
The two jumps with the same index $q$ consequently have sum
$2\tau\ge0$.  At most one of them is negative.  Sum this
inequality over the $r$ indices.  Repeated values are still
counted separately because the argument is indexed by $q$.
\proofcode{, formal context}{\rangeref{New/Congruences/GaloisRepresentations/RowsFromEigensystems}{L58-L258}{RowsFromEigensystems},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The rank-one main-pair jump multiset]
\label{weights13-pair-profile}
Assume \eqref{weights13-basic-sizes}.  Let $1\le j\le m$,
let $m<z\le r$, and suppose an integral weight $c(v)$ satisfies
\[
                   w_j(v)+r-t_*\le c(v)\le w_j(v).
\]
The one-element multiset
\[
                  J(\sigma)=\{z-1-\epsilon_\sigma c(v)\}
\]
has string length $s=2z-1\le t_*$.  Its member $u$ satisfies
\[
             |\epsilon_\sigma u+w_j(v)|\le t_*.
\]
It has no member with absolute value at most $2h^2$.
At $\sigma$ and $\bar\sigma$ together there is at most one
negative member.
\end{checkpointtheorem}

\begin{proof}
Write $d(v)=w_j(v)-c(v)$, so $0\le d(v)\le t_*-r$.
Then
\[
             \epsilon_\sigma u+w_j(v)
                        =\epsilon_\sigma(z-1)+d(v).
\]
Its absolute value is at most
$(z-1)+t_*-r\le t_*-1$.  Hence
$|u|\ge w_j(v)-t_*>2h^2$.
The conjugate jumps sum to $2(z-1)\ge0$, proving the negative
count.  Finally $1\le2z-1\le2r-1\le5r=t_*$.
\proofcode{, formal context}{\rangeref{New/Congruences/GaloisRepresentations/RowsFromEigensystems}{L58-L258}{RowsFromEigensystems},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

Theorems~\ref{weights13-main-profile} and
\ref{weights13-pair-profile} verify all the numerical clauses
of the source's \texttt{IsMainSummandWeights} for the two
displayed weight designs.  The calculation reconstructs
\Slink{New/Congruences/GaloisRepresentations/RowsFromEigensystems}{L58-L258}
{the descent-pair and main-pair weight lemmas}.

\begin{checkpointlemma}[Common opposite windows for a summand class]
\label{weights13-windows}
Assume \eqref{weights13-basic-sizes}.  Let $0\le j\le m$ and
let $J(\sigma)$ be any multiset such that each member $u$
satisfies either
\[
                    h/2\le |u|\le4mh
 \quad\text{or}\quad
                    |\epsilon_\sigma u+w_j(v)|\le t_*.
\]
Let $s\le t_*$ and suppose
$U_\sigma\subseteq\operatorname{supp}J(\sigma)\cup\{0,\ldots,s-1\}$.
Set
\begin{equation}
 \eta=h^2+1,\qquad W=4t_*,\qquad
 \delta_0=(2j+1)h-2t_*,\qquad
 \beta_\sigma=\kappa(v)+\delta_0.
 \label{weights13-local-parameters}
\end{equation}
Then
\begin{equation}
 \begin{split}
 U_\sigma&\subset[-\eta,\eta]
                 \cup-\epsilon_\sigma[\beta_\sigma,\beta_\sigma+W],\\
 \{-u-1:u\in U_\sigma\}&\subset[-\eta,\eta]
                 \cup\epsilon_\sigma[\beta_\sigma,\beta_\sigma+W].
 \end{split}
 \label{weights13-opposite-windows}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Every low member of $J(\sigma)$ has absolute value at most
$h^2$.  So do the added integers, since $s\le t_*\le h^2$.
Their images under $u\mapsto-u-1$ have absolute value at most
$h^2+1=\eta$.

For a high member, $w_j(v)=\beta_\sigma+2t_*$, so
\[
          \beta_\sigma+t_*\le-\epsilon_\sigma u
                            \le\beta_\sigma+3t_*.
\]
This proves the first far-window inclusion.  If $v'=-u-1$,
then $\epsilon_\sigma v'=-\epsilon_\sigma u-\epsilon_\sigma$.
The preceding interval enlarged by one at either endpoint
still lies in $[\beta_\sigma,\beta_\sigma+4t_*]$, because
$t_*\ge1$.  This proves the dual inclusion with the same
window start.  In particular the Tate shift by $-1$ has been
included in the width.
\proofcode{, formal context}{\rangeref{New/Congruences/GaloisRepresentations/RowsFromEigensystems}{L58-L258}{RowsFromEigensystems},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[Low filtration jumps of the dual distinguished summand]
\label{weights13-dual-main}
Assume \eqref{weights13-basic-sizes}, and let $L$ have rank
$\rho$ and actual jump multiset $J(\sigma)$ at each coefficient
embedding.  Suppose each member is low or high as in
Lemma~\ref{weights13-windows}, and suppose
\[
       k\,\#\{u\in J(\sigma):|u|\le2h^2\}\le\rho m,
\]
where the count includes multiplicity.  Let $U_\sigma$ be as
in that lemma, and let $U'_\sigma$ contain only actual jumps
of the Tate dual $L^\dagger$.  Then every negative member of
$U_\sigma\cup U'_\sigma$ is at most $-h/2$, and at most
\begin{equation}
                         \mu=\lfloor\rho m/k\rfloor
 \label{weights13-low-count}
\end{equation}
jumps of $L^\dagger$ lie in $[-\eta,\eta]$ at each embedding,
where $\eta=h^2+1$.

For the explicit descent-pair multiset, that dual low-jump
count is exactly $m$; for the rank-one main-pair multiset it
is zero.
\end{checkpointlemma}

\begin{proof}
Every member of $J(\sigma)$ has absolute value at least
$h/2$: this is stated for the low members, and for the high
members follows from $|u|\ge w_j(v)-t_*>2h^2$.
A negative member of $U_\sigma$ cannot be one of its added
nonnegative integers, so it is at most $-h/2$.

The Tate-dual jump corresponding to $u$ is $v'=-u-1$, with
the same multiplicity.  If $v'<0$, then $u\ge0$; the main
multiset has no zero, so $u\ge h/2$ and
$v'\le-h/2-1\le-h/2$.
If $|v'|\le h^2+1$, then
\[
                 |u|=|-v'-1|\le h^2+2\le2h^2.
\]
The map $u\mapsto-u-1$ is a bijection of the integer labels
and preserves their multiplicities.  The low-jump count of
the dual is therefore at most the displayed count in $J$,
which is at most \eqref{weights13-low-count} because $k>0$.

For the explicit descent-pair multiset, each of the $m$ low
members has $|u|\le h^2$, so its dual lies in
$[-h^2-1,h^2+1]$.  A high member has $|u|>2h^2$, whence
$|-u-1|>2h^2-1\ge h^2+1$; thus there are exactly $m$.
The rank-one main-pair multiset has only a high member, so
its dual low-jump count is zero.
\proofcode{, formal context}{\rangeref{New/Congruences/GaloisRepresentations/RowsFromEigensystems}{L58-L258}{RowsFromEigensystems},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

The restriction to actual jumps in $U'_\sigma$ is needed.
Dualizing the whole allowed class would also add the jumps
$-1,\ldots,-s$ from the character summands.  These are not
jumps of the main dual and would destroy its negative-jump
gap.  The admissible class on the main-dual side is therefore
intersected with the support of its actual jump multiset.
This does not remove any vector or impose an extra condition
on the main lattice.

\begin{checkpointlemma}[The character dual has only a nonpositive low jump]
\label{weights13-dual-string}
Assume \eqref{weights13-basic-sizes}.  If a rank-one character
summand has the single jump $c$ with $0\le c<s\le t_*$,
then its Tate dual has the single jump $-c-1$, and
\[
                         -\eta\le-c-1<0,
                       \qquad \eta=h^2+1.
\]
It therefore satisfies the nonpositive-side alternative of
Theorem~\ref{loss12-full-defect}.
\end{checkpointlemma}

\begin{proof}
Filtered duality sends the jump $c$ to $-c-1$.  Since
$c+1\le s\le t_*\le h^2+1$, the stated interval follows.
There is no requirement that this character satisfy the
negative-jump gap of the main summand; it uses the other
alternative of the local theorem.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineDefect}{L49-L113}{CrystallineDefect},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The constructed data meet every crystalline size condition]
\label{weights13-sizes}
For the data of \hyperref[data-existence-human]{the existence
construction}, and all sufficiently large $x$, the choices
\[
 Q=kt_*,\quad h=r^8,\quad G=xb/x_1,\quad
 \eta=h^2+1,\quad W=4t_*,\quad
 \delta_0=(2j+1)h-2t_*
\]
satisfy \eqref{weights13-basic-sizes} and all of
\eqref{loss12-sizes}, simultaneously for $0\le j\le m$.
The threshold depends only on the fixed Dirichlet parameters.
\end{checkpointlemma}

\begin{proof}
The construction in Proposition~\ref{prop:scales} gives $m\asymp\sqrt{x}$ and $r\asymp x^5$.
By \eqref{data-rounded-scales26} and \eqref{data-hierarchy26},
\[
 x^{10^6}\le x_1,\qquad x_1^{10^6}\le b,\qquad \log b=x^{o(1)}.
\]
The construction gives $G=a/x_1=b/C$, an integer between $1$ and $b$.
Also $h\asymp x^{40}$, $Q=O(x^{10})$, $\eta\asymp x^{80}$ and
$W=4t_*=O(x^5)$. Thus $Q,m\ge1$, $r\ge3$, $h\ge30$,
$3t_*\le h$ and $4mh\le h^2$ for all sufficiently large $x$.
For $0\le j\le m$ these estimates give
\[
 0\le\frac{\delta_0}{\eta}\le\frac{2m+1}{h}=O(x^{-79/2}).
\]
The two polynomial ratios in \eqref{loss12-sizes} satisfy
\[
 \frac{Q^2+(W+1)Q+Q+W+m}{h}=O(x^{-20}),\qquad
 \frac{(\eta+W)Q+\eta+h}{h^3}=O(x^{-30}).
\]
For the other three inequalities, use $G=xb/x_1$ to obtain
\begin{align*}
 \frac{h^3}{G}
    &\ll x^{119}\frac{x_1}{b}\le x^{119}x_1^{1-10^6}=o(1),\\
 \frac{G(h^3+1)}{b}
    &=\frac{x(h^3+1)}{x_1}\ll\frac{x^{121}}{x_1}=o(1),\\
 \frac{\log(4b)}{m}&=x^{-1/2+o(1)}.
\end{align*}
Since $2h^2+t_*\le h^3$ for large $x$, the first line also gives
$2h^2+t_*<G$. All the bounds are uniform in $j$ and the local prime.
They imply \eqref{weights13-basic-sizes} and \eqref{loss12-sizes}.
\proofcode{}{Lean obtains the numerical comparisons from the logarithmic
bounds on the data in
\src{New/Congruences/LocalLoss/CrystallineDefect}{407}{New.Selmer.crystallineSizes_data}.
Here the ratios are evaluated at the scales of Proposition~\ref{prop:scales}}
\end{proof}

\begin{checkpointcorollary}[The summed crystalline-cocycle rank for these weights]
\label{weights13-summed-rank}
Let $E$ be the CM field with $f$ infinite places, and let a
rank-$\rho$ de Rham Galois lattice realize jump multisets
$J(\sigma)$ for which
\[
 \#\{u\in J(\sigma):u<0\}
 +\#\{u\in J(\bar\sigma):u<0\}\le\rho.
\]
Then, for each rational prime $p$,
\[
 \sum_{v\mid p}\operatorname{rank}_{\mathcal O}Z_f(L|_{G_{E_v}})
             \le\bigl(\#\{v:v\mid p\}+f\bigr)\rho.
\]
In particular this holds for the descent-pair and rank-one
main-pair multisets above whenever their actual Galois
lattices realize the stated jumps.
\end{checkpointcorollary}

\begin{proof}
After enlarging the coefficient field to split the embeddings,
Lemma~\ref{budget8-cocycle-rank} says that the rank at $v$ is
$\rho$ plus the number of negative jumps at the embeddings
belonging to $v$.  Each complex embedding, transported by
the fixed complex--$p$-adic identification, belongs to exactly
one place above $p$.  Summing over $v$ therefore counts each
negative jump once.  The embeddings form $f$ conjugate pairs,
each contributing at most $\rho$.  This proves the bound.
The coefficient extension changes neither rank nor the jump
multiplicities.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineDefect}{L49-L113}{CrystallineDefect},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

The two-window and dual-count arguments reconstruct
\Slink{New/Congruences/LocalLoss/CrystallineDefect}{L49-L113}
{the common-window comparison} and
\Slink{New/Congruences/LocalLoss/CrystallineDefect}{L420-L462}
{the main-dual and character-dual alternatives}; the final
rank count is
\Slink{New/Congruences/Selmer/MainSummands}{L102-L146}
{the conjugate-pair rank estimate}.  Thus the window widths,
negative gap, low-jump multiplicity and numerical scales are
proved for the actual weight formulas.
Corollary~\ref{bridge14-normalized-rows} identifies these formulas
with the jumps of the realized main rows and hence of their
stable lattices.  The corresponding local types are proved in
Theorem~\ref{green15-main-local} and Corollary
\ref{green15-normalized-local}.

\subsection{From rational representations to the local classes}
\label{app13-section}

The local estimates concern the Tate duals of the actual summands.
We first explain how a supplied rational representation gives the
integral local objects to which those estimates apply.  We then
construct the letters, signs and sparse sets for the fields already
constructed in \hyperref[data-existence-human]{the data-existence
argument}.  This application retains its rational representation
and local compatibility hypotheses.  They are supplied for
the actual main rows in Theorem~\ref{assembly15-main-selmer};
Corollary~\ref{assembly15-main-local-budgets} applies the classes
below to them.  Theorem~\ref{assembly16-ambient-family} and
Corollary~\ref{assembly16-local-allowance} supply the full
ambient-family hypotheses and their application.

\begin{checkpointlemma}[One coefficient ring for finitely many lattices and roots]
\label{app13-common-coefficients}
Let $G$ be a profinite group and let $V_1,\ldots,V_a$ be continuous
finite-dimensional representations of $G$, each defined over a
finite extension of $\mathbb Q_p$.  Given finitely many positive
integers $n_1,\ldots,n_b$, there is a finite Galois extension
$K_c/\mathbb Q_p$, with ring of integers $\mathcal O$, such that all
$V_j$ are defined over $K_c$, every $\mu_{n_i}$ is contained in
$K_c$, and each $V_j$ has a $G$-stable free $\mathcal O$-lattice.
If lattices have already been chosen over smaller coefficient
rings, their scalar extensions can be used instead.
\end{checkpointlemma}

\begin{proof}
Take the Galois closure of the compositum of the finitely many
fields of definition and the splitting fields of $X^{n_i}-1$.
For one resulting representation choose a basis and the lattice
$L_0=\mathcal O^d$.  Compactness of the image of $G$ bounds all
matrix entries, so $gL_0\subseteq p^{-c}L_0$ for some $c$ and every
$g$.  The $\mathcal O$-span $L=\sum_{g\in G}gL_0$ is a submodule
of $p^{-c}L_0$ containing $L_0$.  It is finite because $\mathcal O$
is noetherian, torsion-free and therefore free because $\mathcal O$
is a discrete valuation ring, and has full rank.  Its definition
makes it $G$-stable.  Scalar extension of a previously chosen
stable lattice has these same properties.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/LocalLattices}{L94-L272}{LocalLattices},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

The finite coefficient field in this lemma is automatic for a
supplied continuous $\overline{\mathbb Q}_p$-valued representation:
Theorem~\ref{attachment14-finite-coefficients} proves it from
compactness and Baire category.  Boundedness alone would not
suffice.  The lemma itself does not construct the representation.
For the letters below, the required additional roots have orders
$p^{f_v}-1$, one for each of the finitely many places $v\mid p$.
We choose this coefficient ring before applying the local bounds.
Thus no assertion that cup-orthogonal quotients commute with
coefficient extension is needed.

\begin{checkpointlemma}[Local conditions are independent of the stable lattice]
\label{app13-local-transfer}
Let $V$ be a finite-dimensional $K_c$-representation of $G_E$ and
let $L$ be a stable $\mathcal O$-lattice in $V$.  At a place
$v\mid p$, restriction of $L$ has the same rational period
admissibility, Hodge--Tate jump multiset at each coefficient
embedding, and polynomial identities on its potentially
crystalline periods as $V|_{G_{E_v}}$.
In particular, if $V$ is crystalline at $v$, so is $L$ in the
lattice sense; if it is only potentially crystalline, the same
statement holds with that qualification.
\end{checkpointlemma}

\begin{proof}
The inclusion gives $L[1/p]=V$ equivariantly.  Since the period
rings invert $p$, it identifies their tensor products with $L$
and $V$, including the Galois actions, the Frobenius action and
the de Rham filtrations.  Fixed periods along any specified
subgroup or filter are therefore identified, so their spanning
property is unchanged.  The same identification on the graded
Hodge--Tate periods gives equality of the jump multiplicities at
each coefficient embedding.  Finally, the Weil operators on
potentially crystalline periods are identified; polynomial
evaluation commutes with this identification.

More concretely, if an integral matrix model $u$ is identified
with another rational model $R$ by a matrix $B$, the map
$x\mapsto Bx$ is injective on $\mathcal O^d$, extends to an
isomorphism after inverting $p$, and intertwines all these
operators.  No integrality of $B$ or $B^{-1}$ is required for the
period statements.  An integral matrix identity descends without
a denominator by Lemma~\ref{inertia8-integral}.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/LocalLattices}{L94-L272}{LocalLattices},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

Fix an embedding $e_v:E\hookrightarrow\overline{\mathbb Q}_p$
that induces $v$, and the comparison isomorphism
$\iota_p:\mathbb C\simeq\overline{\mathbb Q}_p$ used in the
source.  Put
\[
 \sigma_v(g)=\iota_p^{-1}g^{-1}e_v,
 \qquad
 \gamma_g= g|_{\mathcal O}:\mathcal O\longrightarrow\mathbb C_p.
\]
Every $\mathbb Z_p$-algebra embedding of $\mathcal O$ in
$\mathbb C_p$ is some $\gamma_g$: extend it to the finite Galois
field $K_c$, and then to an automorphism of
$\overline{\mathbb Q}_p$.  Consequently a rational jump identity
$\operatorname{HT}_{\gamma_g}(V)=J(\sigma_v(g))$ gives the
same identity, with multiplicities, for $L$ at every coefficient
embedding.  If two choices of $g$ induce the same $\gamma$, these
multisets agree because both equal the intrinsic jump multiset
of $L$ at $\gamma$.  This is the choice-independence needed for
the allowed jump sets.

\begin{checkpointlemma}[The local test class]
\label{app13-class-membership}
At a fixed $v\mid p$, let $\mathcal R$ be a supplied family of
rational representations, and let $U_\gamma$ be finite sets of
integers.  Suppose each member of $\mathcal R$ has the required
period admissibility and has all its jumps at $\gamma$ in
$U_\gamma$.  Prescribe, for each inertia element, any family of
polynomial identities satisfied on the periods of every member
of $\mathcal R$.  Then every stable lattice in a member of
$\mathcal R$ belongs to the class defined by those three
conditions.  The class is closed under finite direct sums and
equivariant rational isomorphisms.

Away from the two level primes, if the supplied local
compatibility asserts crystallinity, this is precisely the class
of crystalline lattices with jumps in $U_\gamma$; there is no
additional inertia-polynomial restriction.  At a level prime,
the same assertion uses the prescribed potentially crystalline
period type.
\end{checkpointlemma}

\begin{proof}
Apply Lemma~\ref{app13-local-transfer} to each member.
Fixed period spaces, their spanning property and polynomial
identities pass to a finite direct sum.  The jump multisets add,
so their supports stay in $U_\gamma$.  An equivariant rational
isomorphism identifies all three conditions.  These are exactly
the stability properties used in
Theorem~\ref{local8-class-comparison} and the lattices in
Lemma~\ref{local8-graph-class}.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/LocalLattices}{L94-L272}{LocalLattices},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

These arguments reconstruct
\Slink{New/Congruences/LocalLoss/LocalLattices}{L94-L272}
{the transfer of admissibility, jumps and inertia polynomials to
the actual local lattices}.  They use the asserted local
compatibility of the rational representation as an input; they
do not replace it by a condition on a newly defined quotient.

\subsubsection*{The coefficient letters read the constructed field}

In this subsection $q_0$ denotes the fixed modulus called $Q$
in \hyperref[data-existence-human]{the data construction};
the prime cutoff for the local estimates is $Q=kt_*$, where
$t_*=5r$.  Thus these two moduli have different roles.
Write
\[
 E=\mathbb Q(\sqrt{-d},\zeta_{q_1}),\qquad
 q_1=3\ell_0\,2^s q_0,
 \qquad N_E=q_1d,
 \qquad h=r^8.
\]
Here $18480\mid q_0$, $d$ is prime and
$d\equiv q_0/2-1\pmod{q_0}$, as in the fixed parameters.
Let $\Phi_b$ be the constructed set of large-weight infinite
places.  Its elements have class $-1$ modulo $q_0$ and obey
the forbidden configuration in \eqref{data-forbidden26}.
For an embedding $\sigma:E\to\mathbb C$, define
$\varepsilon(\sigma)\in\{1,-1\}$ by
\[
 \sigma(\sqrt{-d})=\varepsilon(\sigma)\sqrt{-d},
\]
where the square root on the right is the fixed one defining
the CM type.  At the associated infinite place $w$, the chosen
CM-type embedding sends $\zeta_{q_1}$ to
$\sigma(\zeta_{q_1})^{\varepsilon(\sigma)}$.

\begin{checkpointlemma}[The scalar sizes needed for the charts]
\label{app13-chart-sizes}
For all sufficiently large scales in
\hyperref[data-existence-human]{the data construction},
\begin{equation}
 [E:\mathbb Q]\le h,\qquad
 p\mid N_E\Longrightarrow p\le Q,
 \qquad h^3\le2^{12s}.
 \label{app13-chart-size-bounds}
\end{equation}
Moreover every prime $p<7$ divides $N_E$.
\end{checkpointlemma}

\begin{proof}
The degree is $2\varphi(q_1)=O_{q_0}(x^{11}\log x)$, whereas
$h=r^8\ge x^{40}$.  The prime divisors of $N_E$ belong to the
fixed finite set of prime divisors of $q_0d$: multiplication
by $3\ell_0 2^s$ introduces only $2$ and $3$, already dividing
$q_0$.  Since $Q=(r+1-m)5r$ tends to infinity, the second
assertion follows.  Finally $h^3=r^{24}<3^{24}x^{120}$ and
$2^{12s}=m^{264}\ge x^{132}$.  The last assertion follows from
$2\cdot3\cdot5\mid q_0$.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/KummerChartExistence}{L350-L452}{KummerChartExistence},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The canonical chart uses the entire completion group]
\label{app13-canonical-chart}
Let $F/\mathbb Q_p$ be finite, of ramification index $e_F$
and residue degree $f_F$.  The Kummer chart may be chosen
with constant ring $\Lambda=W(\mathbb F_{p^{f_F}})$,
chart field $F$, and subgroup $H=G_F$.  Its parameter and
kernel generator have the form
\[
 S=\Lambda[[z]]\subset A_{\inf},\qquad
 \mathcal E=p+z^{e_F}V,\quad V\in S^\times,
 \qquad\theta(z)=\pi_F,
\]
where $\pi_F$ is a uniformizer of $F$.  In particular
$e_Ff_F=[F:\mathbb Q_p]$.  If $F$ is unramified one may
take $\pi_F=-p$ and $\mathcal E=z+p$.
\end{checkpointlemma}

\begin{proof}
Choose compatible $p$-power roots of $\pi_F$ and let
$\pi_F^\flat$ be the corresponding element of
$\mathcal O_{\mathbb C_p}^{\flat}$.  Embed the finite residue
field $\mathbb F_{p^{f_F}}$ in the tilt and use its Witt
vectors as $\Lambda\subset A_{\inf}$.  Put
$z=[\pi_F^\flat]$.  Evaluation defines an injective map
$\Lambda[[X]]\to A_{\inf}$ with $X\mapsto z$.
Indeed, modulo $p$ a nonzero series has the valuation of its
lowest nonzero term: the nonzero coefficients in the finite
field have valuation zero and $\pi_F^\flat$ has positive
valuation.  This proves injectivity modulo $p$, and then
$p$-adic separatedness proves injectivity before reduction.
The series converge in the usual weak topology of
$A_{\inf}$.  Frobenius preserves its image, since it
preserves $\Lambda$ and sends $z$ to $z^p$.

The map $\theta$ sends $\Lambda$ to the integers of the
maximal unramified subfield $F_0$ of $F$.  Successive
expansion in the uniformizer $\pi_F$, with Teichm\"uller
residue representatives, proves
$\theta(S)=\mathcal O_F$.  The element
$-p/\pi_F^{e_F}$ is a unit of $\mathcal O_F$; lift it to
a unit $V\in S$.  Then $\theta(\mathcal E)=0$ for
$\mathcal E=p+z^{e_F}V$.  The formal series
$p+X^{e_F}V(X)$ is Eisenstein of degree $e_F$ in the
Weierstrass sense.  Weierstrass preparation makes
$S/(\mathcal E)$ free of rank $e_F$ over $\Lambda$.
Its surjection onto $\mathcal O_F$, also free of that
rank, is an isomorphism: the kernel has rank zero and
lies in a torsion-free $\Lambda$-module.

The usual primitive-element criterion for $A_{\inf}$ also
makes $\mathcal E$ a generator of $\ker\theta$ in
$A_{\inf}$.  To check that criterion here, modulo $p$ its
first Witt coordinate has valuation
$e_Fv_p(\pi_F)=1$, while modulo the ideal of positive-
valuation tilt coordinates the element $\mathcal E$
equals $p$.  Its second Witt coordinate is therefore a
unit.  These are exactly the primitive degree-one
conditions used in the earlier period-ring setup.

Every element of $G_F$ fixes $\Lambda$ pointwise and fixes
$\theta(z)=\pi_F$.  Conversely an element of
$G_{\mathbb Q_p}$ fixing both fixes $F_0(\pi_F)=F$.
Thus the fixer of the chart is precisely $G_F$.
The Kummer-shift elements can also be taken in $G_F$:
for every $n>0$, the polynomial $X^n-\pi_F$ is
Eisenstein over $F$, so $G_F$ acts transitively on its
roots.  Given an integer $l$, at level $p^a$ choose an
element taking the chosen root to its product with the
$l$-th power of the chosen $p^a$-th root of unity.
These conditions form nested nonempty closed subsets
of the compact group $G_F$.  Their intersection supplies
one element with $gz=[\epsilon]^l z$ at all levels.
All chart conditions therefore hold with subgroup $H=G_F$.
For $e_F=1$ choose $\pi_F=-p$ and $V=1$ from the outset.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/KummerChartExistence}{L350-L452}{KummerChartExistence},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

This is the explicit construction in
\Slink{Lib/PadicHodge/Kisin/KummerChartExistence}{L350-L452}
{the canonical Kummer chart}, including the choice of the
whole completion group.  It uses the same standard
$A_{\inf}$ and Witt-vector properties as the earlier
period calculations.

Fix $p$ and $v\mid p$.  Let $F=E_v$, and write $e_F,f_F$ for
its ramification index and residue degree.  Use the chart
of Lemma~\ref{app13-canonical-chart}.  The symbol
$\mathcal E$ there is the kernel generator denoted by $E$
in the preceding local period estimates; the field is
still denoted by $E$ in the global data.

Choose $\mathcal O$ as in Lemma~\ref{app13-common-coefficients}
containing a primitive $(p^{f_F}-1)$-st root $\zeta_v$.
The letter read by $g\in G_{\mathbb Q_p}$ is
\[
                   a_v(g)=g\zeta_v.
\]
The Frobenius permutation on letters is $a\mapsto a^p$.
The coefficient-root projectors already used in
Theorem~\ref{windows11-defect} consequently exist over this
$\mathcal O$.  Their denominators divide $p^{f_F}-1$ and
are units, so this choice adds no power of $p$.

\begin{checkpointlemma}[An unramified letter determines the embedding]
\label{app13-letter-embedding}
If $p\nmid N_E$, the field $F$ is unramified, $p\ge7$, and
\[
           a_v(g)=a_v(g')\quad\Longrightarrow\quad
                       \sigma_v(g)=\sigma_v(g').
\]
\end{checkpointlemma}

\begin{proof}
The field $E$ is contained in $\mathbb Q(\zeta_{N_E})$.
Prime-to-$p$ roots of unity lie in unramified extensions of
$\mathbb Q_p$, so $p\nmid N_E$ makes $F$ unramified.
It is the unique unramified extension of degree $f_F$ inside
$\overline{\mathbb Q}_p$ and equals
$\mathbb Q_p(\zeta_v)$.  Equality of the two letters says
that $g'^{-1}g$ fixes $\zeta_v$.  Since
$\mathbb Q_p(\zeta_v)/\mathbb Q_p$ is Galois, it follows that
$gg'^{-1}$ also fixes this field: the induced automorphisms
of $g$ and $g'$ on the field are equal.  Hence
$gg'^{-1}$ fixes $e_vE$, or equivalently
$g^{-1}e_v=g'^{-1}e_v$.  This proves the embedding identity.
The prime bound follows from the last assertion of
Lemma~\ref{app13-chart-sizes}.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/KummerChartExistence}{L350-L452}{KummerChartExistence},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The place ratio read from a root]
\label{app13-place-ratio}
Let $g,g'\in G_{\mathbb Q_p}$, put
$w_g=\operatorname{place}(\sigma_v(g))$, and let
$m\mid q_1$ be prime to $p$.  Suppose, for some $a,n\ge0$,
\[
 (g'g^{-1})\bigl(e_v(\zeta_{q_1})^{p^a}\bigr)
       =\bigl(e_v(\zeta_{q_1})^{p^a}\bigr)^{p^n}.
\]
Then the ratio of the infinite places, read modulo $m$, is
\begin{equation}
 \frac{w_g}{w_{g'}}
     \equiv\varepsilon(\sigma_v(g))
            \varepsilon(\sigma_v(g'))p^n\pmod m.
 \label{app13-place-ratio-equation}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Let $z=e_v(\zeta_{q_1})$, let $k$ be the exponent representing
$w_g/w_{g'}$ in $(\mathbb Z/q_1\mathbb Z)^\times$, and
abbreviate the two signs by $\varepsilon,\varepsilon'$.
The definition of the group law on infinite places gives
\[
 (\sigma_v(g)\zeta_{q_1})^{\varepsilon}
      =\bigl((\sigma_v(g')\zeta_{q_1})^{\varepsilon'}\bigr)^k.
\]
Apply $g'\iota_p$ and then raise to $p^a$.  The hypothesized
action gives
$z^{p^n\varepsilon p^a}=z^{\varepsilon'kp^a}$.
Since $z$ is primitive, $q_1$ divides
$(p^n\varepsilon-\varepsilon'k)p^a$.
Reduce modulo $m$ and cancel $p^a$; then multiply by
$\varepsilon'$ to obtain the stated congruence.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/KummerChartExistence}{L350-L452}{KummerChartExistence},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The sign is constant at ramified large-weight embeddings]
\label{app13-ramified-sign}
If $p\mid N_E$, then all $g$ with $w_g\in\Phi_b$ have the
same value of $\varepsilon(\sigma_v(g))$.
\end{checkpointlemma}

\begin{proof}
Suppose two such embeddings have opposite signs.
First let $p\mid q_1$.  Put
$\beta=(1+\sqrt{-d})/2$ and $b_v=e_v\beta$.
The sign assumption says that a local Galois automorphism
carries $b_v$ to $1-b_v$.  These two numbers consequently
have the same $p$-adic absolute value.  On the other hand,
\[
             b_v(1-b_v)=\frac{d+1}{4}.
\]
Every prime divisor of $q_1$ divides $(d+1)/4$.
For odd primes this follows from
$d+1\equiv q_0/2\pmod{q_0}$, and for $p=2$ it follows
from $16\mid q_0$.  Thus the displayed product has absolute
value less than one.  Both factors then have absolute value
less than one, contradicting $b_v+(1-b_v)=1$.

The remaining case is $p=d$, since $d$ is prime and
$(d,q_1)=1$.  Every local Galois action on $\mu_{q_1}$ is a
power of Frobenius, so for some $n\ge0$ the relevant ratio
of automorphisms raises $e_v(\zeta_{q_1})$ to its $d^n$-th
power.  Lemma~\ref{app13-place-ratio}, with $m=q_0$, makes
the ratio of the two places congruent to $-d^n$.
Both places have class $-1$ modulo $q_0$, so $d^n\equiv-1$.
This is impossible modulo $2^a$, where $a=v_2(q_0)\ge4$:
the congruence on $d$ gives
$d\equiv2^{a-1}-1\pmod{2^a}$.  This residue has square
$1$ and differs from both $1$ and $-1$.  Its powers are
therefore never $-1$, giving the contradiction.
\proofcode{, formal context}{\rangeref{Lib/PadicHodge/Kisin/KummerChartExistence}{L350-L452}{KummerChartExistence},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The global sparsity passes to coefficient letters]
\label{app13-letter-sparsity}
Suppose $p\le Q$ and put $J_p=\lfloor\log_p(h^3)\rfloor$.
Define a letter $a$ to be thick if $a=a_v(g)$ for some
$g$ with $w_g\in\Phi_b$.  Then, for any $1\le u,v\le J_p$,
the three letters
\[
                         a,\qquad a^{p^u},\qquad a^{p^{u+v}}
\]
cannot all be thick.  Repeated positions in a Frobenius
cycle are included in this assertion.
\end{checkpointlemma}

\begin{proof}
The group $G_F$ contains a lift $F_v$ of residue Frobenius
$x\mapsto x^{p^{f_F}}$.  It fixes $e_vE$.
Set $a_0=v_p(q_1)$ and
$\xi=e_v(\zeta_{q_1})^{p^{a_0}}$.
This root has order prime to $p$.  Frobenius acts on it
by its $p^{f_F}$-th power, whereas $F_v$ fixes it.
Thus $\xi^{p^{f_F}-1}=1$.

If $a_v(g')=a_v(g)^{p^n}$, then $g'g^{-1}$ raises every
$(p^{f_F}-1)$-st root of unity to its $p^n$-th power:
it does so on the generator $g\zeta_v$, and hence on all
its powers.  In particular it has this action on $\xi$.
If the three indicated letters were thick, choose
$g_0,g_1,g_2$ at large-weight places giving them.
The automorphisms $g_2g_0^{-1}$ and $g_2g_1^{-1}$ raise
$\xi$ to its $p^{u+v}$-th and $p^v$-th powers.
By Lemma~\ref{app13-place-ratio}, the ratios
$w_{g_0}/w_{g_2}$ and $w_{g_1}/w_{g_2}$ are respectively
$\pm p^{u+v}$ and $\pm p^v$ modulo $(q_1)_{p'}$.

Lemma~\ref{app13-chart-sizes} gives
$J_p\le\log_2(h^3)\le12s$, whence
$0<v<u+v\le24s<\ell_0$.
These are precisely the forbidden congruences of
\eqref{data-forbidden26}, with exponents $v$ and $u+v$.
That argument did not require the three places to be
distinct; it excludes repeated cycle positions as well.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineDefect}{L130-L295}{CrystallineDefect},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[All chart, sign and sparsity conditions for the constructed data]
\label{app13-letters-read-data}
For every sufficiently large scale, every rational prime $p$
and every $v\mid p$, one may choose the canonical chart and
the coefficient root above, a thick predicate $T$ on its
letters, and signs $\varepsilon_a\in\{1,-1\}$ such that:
\begin{enumerate}
 \item $e_Ff_F=[E_v:\mathbb Q_p]$ and $e_F\le h$;
 \item whenever $w_g\in\Phi_b$ or $p>Q$,
 \[
 w_g\in\Phi_b\quad\Longleftrightarrow\quad T(a_v(g)),
 \qquad\varepsilon(\sigma_v(g))=\varepsilon_{a_v(g)};
 \]
 \item either the chart is unramified with $p\ge7$, or
 $p\le Q$ and all letter signs are equal;
 \item for $p\le Q$, the thick letters satisfy
 \eqref{loss12-sparsity} with $J=J_p$.
\end{enumerate}
The coefficient ring can be chosen to work at every place
above this fixed prime simultaneously.
\end{checkpointtheorem}

\begin{proof}
Take $T(a)$ to mean that some $g$ at a large-weight place
has $a_v(g)=a$.  If $p\nmid N_E$,
Lemma~\ref{app13-letter-embedding} shows that the letter
determines the embedding, so it determines both membership
in $\Phi_b$ and the sign.  Define these signs on the
letters that occur and assign arbitrary signs to the
unused letters.  If $p\mid N_E$, use the constant sign
from Lemma~\ref{app13-ramified-sign}, choosing either sign
if there is no large-weight embedding.  Here $p\le Q$
by Lemma~\ref{app13-chart-sizes}; clause 2 is required
only for large-weight embeddings, where it holds by
construction.  The same lemma and
$e_F\le[E_v:\mathbb Q_p]\le[E:\mathbb Q]$ give clause 1.
The unramified alternative follows from
Lemma~\ref{app13-letter-embedding}, and clause 4 is
Lemma~\ref{app13-letter-sparsity}.
Finally there are finitely many $v\mid p$, so one finite
coefficient extension contains their finitely many roots,
by Lemma~\ref{app13-common-coefficients}.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineDefect}{L130-L295}{CrystallineDefect},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

This proves the content of
\Slink{New/Congruences/LocalLoss/CrystallineDefect}{L130-L295}
{the coefficient-letter, sparsity and chart construction},
using the already proved sparse-place construction.  At a
small prime a thin embedding can share a letter with a thick
one.  Clause 2 deliberately makes no assertion for that thin
embedding: Lemma~\ref{loss12-letter-windows} absorbs its
window in $[-2G,2G]$.  This point is needed in the ramified
case.

\subsubsection*{Application to the main summand and the character string}

Let the supplied local summands be $L_{\mathrm{main}}$ of rank $\rho$ and
$L_c=\mathcal O(-c)$ for $0\le c<t\le t_*$.
Use the jump convention of the note, so $L_c$ has the
single jump $c$, while its Tate dual has the single jump
$-c-1$.  Let $J_\gamma$ be the jump multiset of $L_{\mathrm{main}}$.
The test class allows
\begin{equation}
 U_\gamma=\operatorname{supp}J_\gamma
                  \cup\{0,1,\ldots,t-1\}.
 \label{app13-actual-class-jumps}
\end{equation}
Any smaller sets containing all the required test jumps may
be used.  For a specified summand $L_j$, indexed by the symbol
$\mathrm{main}$ or by $0\le j<t$, use on the dual side
the actual support
\begin{equation}
 U'_{j,\gamma}
    =\operatorname{supp}\operatorname{HT}_\gamma(L_j^\dagger)
    \subseteq\{-u-1:u\in U_\gamma\}.
 \label{app13-actual-dual-jumps}
\end{equation}
One must retain this restriction for the main summand.
Dualizing the entire test set would also insert
$-1,\ldots,-t$, which are not main-dual jumps and need not
satisfy its negative-gap hypothesis.

\begin{checkpointtheorem}[The local crystalline estimate for the specified summands]
\label{app13-crystalline-summands}
Take any scale above the common eventual threshold for the
data constructed above, and a finite family of supplied
rational representations defined over finite coefficient
fields.  Suppose a specified main representation has the
weight profile of Theorem~\ref{weights13-main-profile} or
Theorem~\ref{weights13-pair-profile}, with rank $\rho$ and
character-string length $t\le t_*$, and has the asserted
Hodge--Tate jump identities at every place above $p$.
At a place $v\mid p$ away from the two level primes, suppose
the main representation and all rational representations
used in its relation construction are crystalline, and
their jumps lie in \eqref{app13-actual-class-jumps}.
Let $\mathcal C_v$ be the class of crystalline lattices with
those allowed jump sets.  Then their stable lattices belong
to $\mathcal C_v$, and
\begin{equation}
 \begin{split}
 \widehat\lambda_{\mathcal O}
 \left(\frac{Z_f(L_{\mathrm{main}}^\dagger)}
 {H_{\mathcal C_v}(L_{\mathrm{main}}^\dagger)}\right)
 &\le[E_v:\mathbb Q_p]\,\rho D_p,\\
 \widehat\lambda_{\mathcal O}
 \left(\frac{Z_f(L_c^\dagger)}
 {H_{\mathcal C_v}(L_c^\dagger)}\right)
 &\le[E_v:\mathbb Q_p]\,D_p/t_*\qquad(0\le c<t).
 \end{split}
 \label{app13-crystalline-one-place}
\end{equation}
Here $D_p$ is the original number in
\eqref{budget8-defect-number}.  There are no further chart,
letter, sign, sparsity or numerical size hypotheses in this
application.
\end{checkpointtheorem}

\begin{proof}
Lemmas~\ref{app13-local-transfer} and
\ref{app13-class-membership} give the actual local lattices
and their membership.  Lemma~\ref{weights13-sizes} verifies
\eqref{loss12-sizes} at
\[
 Q=kt_*,\quad h=r^8,\quad\eta=h^2+1,
 \quad W=4t_*,\quad
 \delta_0=i(2h)+h-2t_*,
\]
with the original $G$ and $b$.  The opposite embedding
windows are Lemma~\ref{weights13-windows}.
Theorem~\ref{app13-letters-read-data} and
Lemma~\ref{loss12-letter-windows} pass them to coefficient
letters and verify all chart, sign and small-prime sparsity
conditions of Theorem~\ref{loss12-full-defect}.

For the main Tate dual, retain
$U'_{\mathrm{main},\gamma}$ in \eqref{app13-actual-dual-jumps}.
Lemma~\ref{weights13-dual-main} gives the negative gap and
the low-jump multiplicity
$\mu=\lfloor\rho m/k\rfloor$.
Corollary~\ref{loss12-one-place}, with $x=1$, proves the
first bound.  For a character Tate dual,
Lemma~\ref{weights13-dual-string} puts its actual jump in
$[-\eta,0]$.  This is the second alternative of
Theorem~\ref{loss12-full-defect}, so
Corollary~\ref{loss12-one-place} applies with $x=t_*$
and proves the second bound.  Its rank is one.

All admissible pairings in
\eqref{local8-admissible-pairing} are included in the tested
class.  Their crystalline error extensions are therefore
the actual extensions used by the local cup theorems.
The canonical chart is a chart of $G_{E_v}$ itself, so
there is no restriction--corestriction factor to add.
The proof works with every already specified stable lattice;
it does not change its integral structure in order to
obtain the estimates.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineDefect}{L532-L669}{CrystallineDefect},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

This is the crystalline part of
\Slink{New/Congruences/LocalLoss/CrystallineDefect}{L532-L669}
{the estimate for a main summand and its character string}.
The tame application at the two level primes is kept
separate.  The main-row realization, its jumps and all its
local types are supplied in Theorem~\ref{assembly15-main-selmer}.
The ambient realizations and their class membership are
Theorem~\ref{assembly16-ambient-family} and
Corollary~\ref{assembly16-local-allowance}.  The chart
and sparse-letter statements for the constructed fields are
proved independently of those representation inputs.

\subsection{The tame level-prime application}
\label{tame13-section}

The tame estimate can be applied to the specified local classes once
their inertial period spectra are supplied.  We prove here the
root-polynomial construction, the common-chart assertion for all
cocycle extensions, and the numerical comparison with the original
one-place allowance.  The inertia operators in this subsection are
the linear operators on potentially crystalline periods, not the
operators on the Galois lattice itself.

\begin{checkpointlemma}[A polynomial from a bounded list of tame roots]
\label{tame13-root-polynomials}
Let $p$ be prime, let $r\ge1$, and let $\mathcal M$ be a multiset of
at most $a$ elements of $\overline{\mathbb Q}_p$.  Suppose that for
every $y\in\mathcal M$ there is an integer $j$, $1\le j\le r$, with
$y^{p^j-1}=1$.  Set
\[
 e=\operatorname{lcm}_{1\le j\le r}(p^j-1).
\]
There is a monic $q\in\mathbb Z_p[X]$ of degree at most $ar$
which vanishes on $\mathcal M$.  The polynomial $X^e-1$ also
vanishes on $\mathcal M$.  If a finite-order linear operator in
characteristic zero has its spectrum in $\mathcal M$, both
polynomials annihilate it.  The same assertions, with the same
degree bound, hold for the inverse spectrum.
\end{checkpointlemma}

\begin{proof}
For $y^{p^j-1}=1$, reduction identifies $y$ with the Teichm\"uller
lift of an element of $\mathbb F_{p^j}^{\times}$.  Thus $y$ lies in
the unramified extension of $\mathbb Q_p$ of degree $j$.  Its
minimal polynomial $m_y$ over $\mathbb Q_p$ is monic, has degree
at most $j$, and belongs to $\mathbb Z_p[X]$: $y$ is integral,
and $\mathbb Z_p$ is integrally closed.  Put
\[
                      q=\prod_{y\in\mathcal M}m_y,
\]
with multiplicity.  Then $\deg q\le ar$, and $q$ vanishes on
every member of $\mathcal M$.  Since $p^j-1\mid e$, each member
also satisfies $y^e=1$.

A finite-order operator $A$ satisfies $A^d=1$ for some $d>0$.
The polynomial $X^d-1$ has no repeated root in characteristic
zero, so $A$ is diagonalizable after extending scalars.  A
polynomial vanishing on its spectrum therefore annihilates it;
faithful scalar extension gives the identity over the original
field.  Finally $y^{-1}$ has the same order as $y$, so the same
argument applies to the inverse multiset.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/LocalLattices}{L40-L82}{LocalLattices},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

This is the ordinary proof of
\Slink{New/Congruences/LocalLoss/LocalLattices}{L40-L82}
{\nolinkurl{isTameType_of_roots}}.  The finite-order condition
is essential when one infers an annihilating identity from a
spectral list.  For potentially crystalline representations it
is supplied by the finite inertia action on their period space.

\begin{checkpointcorollary}[The main and character type degree]
\label{tame13-type-degree}
Suppose that, for each inertia element $s$, the period spectra of
a class $\mathcal Q$ of potentially crystalline lattices over
$G_{\mathbb Q_p}$ lie in
one multiset $\mathcal M_s$, common to the entire class, of
cardinality at most $r+t_*$.  Assume that each member has order
dividing $p^j-1$ for some $1\le j\le r$.
Then, at every $s$, the class has the two annihilators required
by Theorem~\ref{cryst8-tame-exponent}, with
\[
                         N=(r+t_*)r.
\]
If $L_0\in\mathcal Q$, its Tate dual has the inverse type
required for the paired lattice in that theorem.
In particular, the hypotheses hold if $\mathcal M_s$ is obtained
by adjoining at most $t_*$ character values of orders dividing
$p-1$ to at most $r$ main values satisfying the stated order bound.
\end{checkpointcorollary}

\begin{proof}
Apply Lemma~\ref{tame13-root-polynomials} with $a=r+t_*$.
For a Tate dual the inertial period operator is the transpose
of the inverse operator; the Tate factor has trivial crystalline
inertial type.  Polynomial annihilation is preserved by
transpose, and the inverse-spectrum assertion gives the same
degree bound.  More precisely, every polynomial that kills the
period operator of $L_0$ at $s^{-1}$ kills that of $L_0^\dagger$
at $s$.  This is the inverse-type condition on the class.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/LocalLattices}{L40-L82}{LocalLattices},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[A split level prime gives one local embedding]
\label{tame13-split-level}
Let $C\ge1$ and suppose $E\subseteq\mathbb Q(\mu_C)$ and
$p\equiv1\pmod C$.
For every place $v\mid p$, the completion $E_v$ is
$\mathbb Q_p$.  If $\jmath:E\hookrightarrow\overline{\mathbb Q}_p$
is the embedding associated with $v$, then every
$g\in G_{\mathbb Q_p}$ fixes $\jmath(E)$.  Hence, for a fixed
$\iota:\mathbb C\simeq\overline{\mathbb Q}_p$,
\[
                 \iota^{-1}g^{-1}\jmath=\iota^{-1}\jmath.
\]
In particular the CM sign and the high-window center read at
this embedding are independent of the coefficient embedding.
\end{checkpointlemma}

\begin{proof}
The congruence gives $C\mid p-1$.  The roots of $X^C-1$ in
$\mathbb F_p$ are simple and number $C$; Hensel lifting therefore
places all of $\mu_C$ in $\mathbb Q_p$.  The image of every
embedding of $E$ into $\overline{\mathbb Q}_p$ is contained in
$\mathbb Q_p$.  Its completion contains the closure of
$\mathbb Q$, which is $\mathbb Q_p$, and is contained in
$\mathbb Q_p$, proving the first assertion.  The remaining
claims follow directly.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineDefect}{L303-L318}{CrystallineDefect},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

For the data, $C=D.\mathrm{cyclotomicConductor}=q_1d$.
The construction chooses its two level primes to be $1$ modulo
$q_2^2$, where
\[
 q_1=3^{\lfloor\log_3s\rfloor+5}2^s q_0,
 \qquad q_2=(q_0d)^{s+6},\qquad s\ge1,
 \qquad 18480\mid q_0.
\]
Here $C\mid q_2$, and hence $C\mid q_2^2$.
Indeed, at $2$ the extra valuation $s$ in $q_1$ is at most
$(s+5)v_2(q_0d)$, and at $3$ its extra valuation
$\lfloor\log_3s\rfloor+5$ is at most
$s+5\le(s+5)v_3(q_0d)$.  At every other prime, $C$ has
just the valuation of $q_0d$, which is at most its valuation
in $q_2$.  Thus the chosen primes are $1$ modulo $C$.
The corresponding source assertion is
\Slink{New/Congruences/LocalLoss/CrystallineDefect}{L303-L318}
{\nolinkurl{mem_range_of_modEq_one}}.  Thus the tame
application at a level prime is over $G_{\mathbb Q_p}$;
no larger local degree is concealed in that application.

\begin{checkpointlemma}[Crystalline cocycles preserve the common chart]
\label{tame13-cocycle-extension}
Let $G$ be a local Galois group and let $H\le G$ be an open
subgroup on which a lattice $T$ is crystalline,
and let $C_0$ be a trivial finite free parameter lattice.  Suppose
$c:G\to\operatorname{Hom}_{\mathcal O}(C_0,T)$ is a continuous
cocycle and there is an $\mathcal O$-linear map
$b:C_0\to B_{\max}\otimes_{\mathbb Z_p}T$ with
\[
                       c(g)=gb-b\qquad(g\in G).
\]
The integral cocycle extension with underlying lattice $T\oplus C_0$
and action
\[
             g(t,a)=(gt+c(g)(a),a)
\]
is crystalline on the same subgroup $H$.
The assertion applies simultaneously to any finite family of
crystalline cocycles.  If $Y$ and $L$ are crystalline on $H$,
it also applies on $H$ to the extension associated with every
admissible pairing error in \eqref{local8-admissible-pairing}.
\end{checkpointlemma}

\begin{proof}
For each $a\in C_0$, the vector $(-b(a),a)$ in the period
extension is fixed by $G$, since
\[
       -gb(a)+c(g)(a)=-b(a).
\]
A crystalline period basis for $T$ on $H$, together with these
vectors for a $\mathbb Z_p$-basis of $C_0$, spans the entire
period extension.
Indeed its projection to $B_{\max}\otimes C_0$ is the standard
basis, and its kernel is the period module of $T$.  This is the
crystalline spanning condition on $H$.  For a finite family,
choose a period witness for each basis vector of its parameter
lattice and combine the witnesses linearly.

Duals and tensor products of crystalline representations are
crystalline on $H$, as is the Tate twist.  The admissible pairing
condition says exactly that its error cocycle belongs to
$Z_f((Y\otimes L)^\dagger)$.  Its period witness therefore
gives the same construction with $T=(Y\otimes L)^\dagger$.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineDefect}{L303-L318}{CrystallineDefect},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointcorollary}[One tame chart for all the tested extensions]
\label{tame13-common-chart}
Under the type assumptions of Corollary~\ref{tame13-type-degree},
suppose $r<p$.  Put
\[
 e=\operatorname{lcm}_{1\le j\le r}(p^j-1),\qquad f=r!,
 \qquad K=\mathbb Q_{p^f}(p^{1/e}).
\]
Every member of $\mathcal Q$, every paired Tate dual, and all
the cocycle extensions and pairing-error extensions used in the
cup calculation are crystalline over $G_K$.  The chart is
independent of the chosen members and cocycles, and
$[K:\mathbb Q_p]=ef$ is prime to $p$.
\end{checkpointcorollary}

\begin{proof}
Lemma~\ref{tame13-root-polynomials} shows that every inertial
period operator has $e$-th power one.  Apply
Lemma~\ref{cryst8-tame-extension}.  Its common tame extension
kills the finite inertial action on the potentially crystalline
periods; the crystalline descent criterion stated there makes
each representation crystalline over $G_K$.  Inverse spectra
have the same exponent, so the conclusion includes the paired
Tate duals.  Lemma~\ref{tame13-cocycle-extension} supplies all
the remaining extensions on this same subgroup.  The degree
and its prime-to-$p$ property are those of
Lemma~\ref{cryst8-tame-extension}.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineDefect}{L303-L318}{CrystallineDefect},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

In particular, the common-chart crystallinity of the extensions
listed in Corollary~\ref{close10-tame-exponent} is a consequence
of the type conditions on the original lattices and the definition
of the tested crystalline cocycles.  It is not an additional
arithmetic hypothesis for each cocycle or pairing.

\begin{checkpointlemma}[Numerical bounds at a tame place]
\label{tame13-budget}
Let $r,m$ be integers with $r\ge2$, $1\le m\le r$, and put
\[
 k=r+1-m,\qquad t_*=5r,\qquad h=r^8,
 \qquad N=(r+t_*)r,\qquad \kappa=r^2(N+1)^2.
\]
Let $b,G,i$ be nonnegative integers with $b\ge r^{18}$,
$0\le G\le b$, $i\le m$, and put
\[
 S=\beta+(2i+1)h-2t_*,\qquad \beta\in\{b,G\}.
\]
Set $\eta=h^2+1$, $W=4t_*$, and
\[
                    H=3\kappa+150(\eta+W+1).
\]
For every prime $p\ge b^{10}$,
\begin{equation}
                  S+6(W+\eta)+\kappa+2<p.
 \label{tame13-large-prime}
\end{equation}
If $p\mid M$, and $D_p$ is the number in
\eqref{budget8-defect-number}, then, for $1\le x\le t_*$,
\begin{equation}
                    2H\le\frac{D_p}{x}.
 \label{tame13-budget-bound}
\end{equation}
In this prime range the crystalline valuation loss $\lambda_p$
in \eqref{budget8-defect-number} is zero.
\end{checkpointlemma}

\begin{proof}
We have $N=6r^2$ and $N+1\le7r^2$, so
$\kappa\le49r^6$.  Also $h\ge2t_*$ because $r^7\ge10$;
thus $S\ge0$, and
\[
 S\le b+(2m+1)h\le b+3r^9.
\]
Consequently
\[
 \begin{aligned}
 S+6(W+\eta)+\kappa+2
 &\le b+3r^9+120r+6r^{16}+49r^6+8\\
 &\le b+186r^{16}\le187b<b^{10}\le p.
 \end{aligned}
\]
The strict inequality uses $b\ge2$, for which $b^9\ge512>187$.
The same elementary estimates give
\[
 H\le147r^6+150r^{16}+3000r+300
                                      \le3597r^{16}.
\]
Since $k\le r$, $m\ge1$, $x\le5r$, and $v_p(M)\ge1$,
\[
 \frac{D_p}{x}
 \ge10^6\frac{m}{kx}\,b
 \ge200000\frac b{r^2}
 \ge200000r^{16}
 \ge7194r^{16}\ge2H.
\]
This proves \eqref{tame13-budget-bound}.

For the final assertion, every factor of $(2b)!$ is less than
$p$.  Moreover $h^3=r^{24}\le b^2$, so every positive integer
in the other product is at most
\[
             b+30h^3\le b+30b^2\le31b^2<b^{10}\le p.
\]
Here $b^8\ge256>31$.  None of these factors is divisible by
$p$, and hence $\lambda_p=0$.
\proofcode{, formal context}{\rangeref{New/Reduction/Data/Magnitudes}{L75-L85}{Magnitudes},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

These size comparisons follow from
the scales of the admissible data.  For completeness, if
\[
 x_0\ge3,\qquad r\le3x_0^5,\qquad
 x_1\ge x_0^{10^6},\qquad b\ge x_1^{10^6},
\]
then $r\le x_0^6$ and
$r^{18}\le x_0^{108}\le x_0^{10^{12}}\le b$.
Also $G=x_0b/x_1\le b$.
The data have $m\le r$ and $p\in[b^{10},b^{11}]$.
Thus the numerical hypotheses used above are consequences of
the stated data scales, rather than a further estimate on the
representations.  The scale bounds and the level-prime interval
are recorded in
\Slink{New/Reduction/Data/Magnitudes}{L75-L85}{the scale inequalities}
and
\Slink{New/Reduction/Data/Magnitudes}{L420-L430}{the rank scales},
\Slink{New/Reduction/Data/Magnitudes}{L503-L522}{the level-prime and half-gap scales}.

\begin{checkpointtheorem}[The tame local bound for the test class]
\label{tame13-one-place}
Retain the parameters and inequalities of
Lemma~\ref{tame13-budget}.  Suppose
$E\subseteq\mathbb Q(\mu_C)$, $p\equiv1\pmod C$,
$p\ge b^{10}$ and $p\mid M$.  At a place $v\mid p$ let
$\mathcal Q$ be a class of potentially crystalline
$\mathcal O$-lattices satisfying the spectral hypotheses of
Corollary~\ref{tame13-type-degree}.  Let $L$ be the Tate dual
of a member of that class, and put
$\rho=\operatorname{rank}_{\mathcal O}L$.
Suppose the class and $L$ have their jumps in the opposite windows
\[
 [-\eta,\eta]\cup-\varepsilon[S,S+W],\qquad
 [-\eta,\eta]\cup\varepsilon[S,S+W],
 \qquad \varepsilon\in\{1,-1\},
\]
with the same $S$ and $\varepsilon$ at every coefficient embedding.
Then, for every integer $1\le x\le t_*$,
\begin{equation}
 \widehat\lambda_{\mathcal O}\!\left(
 \frac{Z_f(L)}{H_{\mathcal Q}(L)}\right)
       \le [E_v:\mathbb Q_p]\,\frac{\rho D_p}{x}
       =\frac{\rho D_p}{x}.
 \label{tame13-one-place-bound}
\end{equation}
No separate common-chart assumption on the cocycle extensions,
and no coefficient-degree factor, is needed.
\end{checkpointtheorem}

\begin{proof}
Lemma~\ref{tame13-split-level} identifies $E_v$ with
$\mathbb Q_p$ and makes the complex embedding read by every
coefficient embedding constant.  The stated windows are therefore
the windows to which the tame theorem applies.  Since
$p\ge b^{10}>r$, Corollary~\ref{tame13-common-chart} supplies
one tame chart for every lattice and every extension used in
the calculation.  Corollary~\ref{tame13-type-degree} supplies
the type degree $N=(r+t_*)r$.

The inequality \eqref{tame13-large-prime} is exactly the size
hypothesis of Theorem~\ref{cryst8-tame-exponent}, with far-window
start $S$.  Corollary~\ref{close10-tame-exponent} consequently
gives cup exponent at most $H$.  Its construction applies to
every pairing in \eqref{local8-admissible-pairing}, because
Lemma~\ref{tame13-cocycle-extension} verifies the required
crystallinity of the pairing-error extension.  Restriction and
corestriction from the common chart introduce no $p$-power,
since its degree is prime to $p$.

Apply Lemma~\ref{budget8-exponent-defect} with local degree one.
The normalized defect is at most $2\rho H$, and
\eqref{tame13-budget-bound} gives $2\rho H\le\rho D_p/x$.
This is \eqref{tame13-one-place-bound}.  Normalization divides
the integral length by $v_{\mathcal O}(p)$, as in that lemma;
there is no extra factor from the coefficient field.
\proofcode{, formal context}{\rangeref{New/Congruences/LocalLoss/CrystallineDefect}{L463-L514}{CrystallineDefect},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

The theorem reconstructs the tame application in
\Slink{New/Congruences/LocalLoss/CrystallineDefect}{L463-L514}
{the tame local bound}.
Its numerical and common-chart requirements have been proved.
The theorem requires a specified global representation to have
a potentially crystalline local realization with the asserted
finite inertial spectra.  Theorem~\ref{assembly16-ambient-family}
verifies these hypotheses for the actual full family, and
Corollary~\ref{assembly16-local-allowance} applies the bound.
The opposite-window statement is supplied by the actual weight
calculation; neither a spectrum nor a jump multiset is being
deduced from the existence of an arbitrary stable lattice.

\subsection{The Selmer conditions for the specified local types}
\label{selmer13-section}

We verify the datum used in
\hyperref[selmer4-descent-section]{the tied Selmer descent}, including
its original global term and the two first-prime determinants.
The arithmetic assumptions in this subsection are the existence of a
continuous representation over a finite coefficient field, its stated
conjugate self-duality, its unramifiedness and Hodge--Tate comparison,
and its local type at the chosen places away from the coefficient prime.
The scalar, full-span and numerical length conditions will be deduced.

Let $E$ be the CM field of degree $2f$, let $O$ be a coefficient
valuation ring with fraction field $K$, and fix a rank-$\rho$ stable
lattice $L$ with representation $R:G_E\to\operatorname{GL}_O(L)$.
We assume $1\le\rho\le r$.
Write $\chi=\chi_\ell$, $g^c=cgc^{-1}$ and $g^{-c}=(g^c)^{-1}$.
The integer $v_O(\ell)$ is denoted by $e_O$, so normalized lengths
are ordinary $O$-lengths divided by $e_O$.
Put
\[
 g_* = \prod_{w\ \mathrm{chosen}}
                    |\operatorname{GL}_{rt_*}(\kappa_w)|,
 \qquad t_*=5r,\qquad b_\ell=v_\ell(g_*).
\]
This is the integer in \eqref{inertia8-group-order-definition},
with its matrix-size parameter equal to $rt_*$.

\begin{checkpointlemma}[Trace self-duality transports scalar elements]
\label{selmer13-duality-scalars}
Suppose $1\le s\le t_*$, the image of $R$ spans
$\operatorname{End}_O(L)$, and
\begin{equation}
 \operatorname{tr}R(x^c)
      =\chi(x)^{1-s}\operatorname{tr}R(x^{-1})
                     \qquad(x\in G_E).
 \label{selmer13-trace-duality}
\end{equation}
If $R(g)=\alpha I$, then $\alpha\in O^\times$ and
\begin{equation}
                  R(g^{-c})=\chi(g)^{s-1}\alpha I.
 \label{selmer13-conjugate-scalar}
\end{equation}
If $\chi(g)=1$, the matrices $R(g)$ and $R(g^{-c})$ have
the same characteristic polynomial, whether or not they are scalar.
\end{checkpointlemma}

\begin{proof}
In an \(O\)-basis of \(L\), the representations
\(x\mapsto R(x^{-c})^{\mathsf T}\) and \(x\mapsto\chi(x)^{s-1}R(x)\)
have equal traces by \eqref{selmer13-trace-duality} at \(x^{-1}\).
Both span the full matrix algebra, since conjugation and inversion
permute \(G_E\), transpose preserves the matrix span, and the twists
are units. They are conjugate by the trace criterion
\cite[Theorem~1]{carayol94}.

For the full-span case take \(A=O\) or \(A=O/\pi^j\), where \(\pi\)
is a uniformizer and \(j\ge1\). If \(P,Q\) have equal traces,
the rule \(P(x)\mapsto Q(x)\) respects every \(A\)-linear relation,
as one sees by multiplying its image by \(Q(y)\) and taking traces.
Here one uses equality at \(xy\) and the perfect matrix trace pairing.
Interchanging \(P,Q\) gives an inverse,
and multiplication on group elements gives an algebra automorphism of
\(M_\rho(A)\). Such an automorphism is inner for local \(A\). Indeed,
the images of the diagonal matrix units split \(A^\rho\) into \(\rho\)
isomorphic free rank-one summands. Transport a generator of the first
to the others by the images of the matrix units \(e_{j1}\). The resulting
basis conjugates all the matrix units to their images.

If \(R(g)=\alpha I\), invertibility gives \(\alpha\in O^\times\), and
the conjugacy gives \eqref{selmer13-conjugate-scalar}. When \(\chi(g)=1\),
the conjugacy and invariance under transpose give the asserted equality
of characteristic polynomials.
\proofcode{}{\rangeref{New/Congruences/Selmer/SelmerData}{L657-L721}{SelmerData},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}.
The trace criterion gives conjugacy on the whole lattice}
\end{proof}

\begin{checkpointlemma}[The global congruence term]
\label{selmer13-congruence}
Retain the preceding hypotheses and assume \(1\le\rho\le r\).
For \(a\in O\setminus\{0\}\) let \(V_a=L/aL\), with the conjugate
Cartier dual of \eqref{selmer4-descent-original-terms}. Define the ideal
\[
 \mathfrak d=\bigl((1-\chi(x)^s)\operatorname{tr}R(x):x\in G_E\bigr)
 \subseteq O,\qquad v_O(0)=+\infty .
\]
The \(O\)-module \(\operatorname{Hom}_{O[G_E]}(V_a,V_a^{*c})\) is cyclic
of length \(\min\{v_O(a),v_O(\mathfrak d)\}\).
If \(R(g)=\alpha I\) and \(\chi(g)=p_i^\rho\) for one of the two level
primes, then
\begin{equation}
 \sup_{a\ne0}\widehat\lambda_O
       \operatorname{Hom}_{O[G_E]}(V_a,V_a^{*c})
       =v_O(\mathfrak d)/e_O\le b_\ell .
 \label{selmer13-congruence-bound}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Write \(n=v_O(a)\). In dual coordinates the action is the reduction
of \(R'(x)=\chi(x)R(x^{-c})^{\mathsf T}\). Indeed, for a generator
\(\xi\) of the inverse different of \(O/\mathbb Z_\ell\), the perfect
pairing on \(O/\pi^n\) is \((u,v)\mapsto
\operatorname{Tr}_{K/\mathbb Q_\ell}(\pi^{-n}\xi uv)\bmod\mathbb Z_\ell\).
By \eqref{selmer13-trace-duality}, \(\operatorname{tr}R'(x)=
\chi(x)^s\operatorname{tr}R(x)\). Both representations span all matrices
at every level. By the trace criterion just proved, their reductions
modulo \(\pi^j\) are isomorphic exactly when \(j\le v_O(\mathfrak d)\).

Put \(d=\min\{n,v_O(\mathfrak d)\}\). A nonzero intertwiner modulo
\(\pi^n\) has the form \(\pi^{n-j}B\), where \(1\le j\le n\) and \(B\)
intertwines modulo \(\pi^j\) with nonzero reduction. The residual
representations are irreducible by the full matrix span, so this reduction
is an isomorphism. Thus \(B\) is invertible and \(j\le d\).
If \(d=0\) the Hom module is zero. Otherwise multiplication by
\(\pi^{n-d}\) maps the Hom module at level \(d\) isomorphically onto it.
Fixing an isomorphism at that level identifies the latter with
\(O/\pi^d\), since only scalars commute with the full matrix algebra.

At the specified element \(g\), Lemma~\ref{selmer13-duality-scalars}
gives \(R'(g)=\chi(g)^s\alpha I\). Hence
\(\alpha(1-p_i^{\rho s})\) kills this cyclic module. After division
by \(e_O\), its length is at most \(v_\ell(p_i^{\rho s}-1)\le b_\ell\)
by Lemma~\ref{inertia8-group-order}, since \(1\le\rho s\le rt_*\).
\proofcode{}{\src{New/Congruences/Selmer/SelmerData}{692}{congruenceTerm_le}.
Lean embeds the Hom module into the torsion of a rank-\(\rho\) dual.
Identifying its isomorphisms at each level proves cyclicity and removes
the factor \(\rho\) in the global term}
\end{proof}

\begin{checkpointlemma}[The local excess is bounded by an inertial determinant]
\label{selmer13-local-excess}
Let $v\nmid\ell$ be a finite place of $E$, and suppose
$\gamma_v\in I_v$ satisfies $\det(R(\gamma_v)-I)\ne0$.
Let $C_v(a)$ be the restrictions to $G_{E_v}$ of all continuous
global cocycles with values in $V_a$.  Then
\begin{equation}
 \sup_{a\ne0}\max\{\lambda_O C_v(a)-\lambda_O V_a,0\}
                      \le v_O\det(R(\gamma_v)-I).
 \label{selmer13-local-excess-bound}
\end{equation}
\end{checkpointlemma}

\begin{proof}
For a finite $\ell$-primary local Galois module at a place prime
to $\ell$, the finite local Euler characteristic and local Tate
duality give
\[
 \lambda_O H^1(E_v,V_a)
   =\lambda_O H^0(E_v,V_a)+\lambda_O H^0(E_v,V_a^*).
\]
Adding the coboundaries, whose length is
$\lambda_O V_a-\lambda_O H^0(E_v,V_a)$, gives
\[
 \lambda_O Z^1(G_{E_v},V_a)
                  =\lambda_O V_a+\lambda_O H^0(E_v,V_a^*).
\]
These are the same classical finite local duality formulas used
in \hyperref[selmer4-descent-section]{the descent argument}.
Since $C_v(a)$ is a submodule of this cocycle module, its excess
is at most the last invariant length.

Inertia fixes the $\ell$-power roots of unity at $v\nmid\ell$,
so $\chi(\gamma_v)=1$.  An invariant character therefore
annihilates $(R(\gamma_v)-I)V_a$.  By finite duality,
\[
 \lambda_O H^0(E_v,V_a^*)
 \le\lambda_O\bigl(V_a/(R(\gamma_v)-I)V_a\bigr).
\]
If the Smith exponents of $R(\gamma_v)-I$ are $d_1,\ldots,d_\rho$,
the right side is
$\sum_j\min\{d_j,v_O(a)\}\le\sum_jd_j
=v_O\det(R(\gamma_v)-I)$.
This proves \eqref{selmer13-local-excess-bound}, including
its supremum over $a$.  No enlargement of the original local
condition $C_v(a)$ is used; the full local cocycle module is
only an upper bound.
\proofcode{, formal context}{\rangeref{New/Congruences/Selmer/SelmerData}{L657-L721}{SelmerData},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The determinant bound from the good labels]
\label{selmer13-type-determinants}
Assume \eqref{selmer13-trace-duality}.
At a chosen place $w$ above $p_i\ne\ell$, suppose the local
type of $R$ is given by a degree-$\rho$ label over
$\mathbb F_{p_i}$, scaled by the selected residue character.
In rank $r$ the unscaled label is nonzero at $0$ and avoids
every $N$-th root of unity, where the scaling element
$\omega^{-j}$ has order dividing $N$.  In rank one the
unscaled label is $X-1$, with $\operatorname{ord}(\omega)=N$
and $1\le j\le m<N$.

Then the prescribed tame generator $\gamma_w$ satisfies
\begin{equation}
 \begin{split}
 \det(R(\gamma_w)-I)&\ne0,\qquad
 \det(R(\gamma_w^{-c})-I)\ne0,\\
 v_\ell\det(R(\gamma_w)-I)&=v_\ell\det(R(\gamma_w^{-c})-I)
 \le\rho\min\{b_\ell,1/(\ell-1)\}.
 \end{split}
 \label{selmer13-two-determinants}
\end{equation}
At every conjugate unchosen place the same conclusion holds
with generator $\gamma_w^{-c}$.
\end{checkpointlemma}

\begin{proof}
In rank $r$, a root of the scaled label could equal $1$ only
if $\omega^j$ were a root of the unscaled label.  This is
excluded by its avoidance of the $N$-th roots.
In rank one the scaled root is $\omega^{-j}\ne1$, because
$0<j<N$.  Every scaled root $\xi$ is nonzero and has degree
$d\le\rho\le r$ over $\mathbb F_{p_i}$.  Hence
\[
                    \xi^{p_i^d-1}=1,\qquad \xi\ne1.
\]
The prescribed tame generator maps this finite group of roots
injectively into the characteristic-zero roots of unity.
Indeed a generator of tame inertia has exponent prime to
the order of every finite quotient in question.  Thus every
eigenvalue $z$ of $R(\gamma_w)$ is nontrivial and satisfies
$z^{p_i^d-1}=1$ for some $1\le d\le r$.
This is the exact use of the local type compatibility hypothesis.

For a root of unity \(z\ne1\), the cyclotomic valuation
of \(1-z\) vanishes unless \(z\) has \(\ell\)-power order, since
prime-to-\(\ell\) roots of unity retain their order in the residue
field. If \(z\) has order \(\ell^a\), the identity
\(\Phi_{\ell^a}(1)=\ell\) gives
\[
 v_\ell(1-z)=1/\varphi(\ell^a)\le1/(\ell-1).
\]
Indeed the factors \(1-z^j\) with \(j\) prime to \(\ell\) have the
same valuation, since \((1-z^j)/(1-z)\) reduces to \(j\) for each
positive such \(j\) \cite[Ch.~2]{washingtoncyclo}. In this case
\(\ell\mid p_i^d-1\mid g_*\) by Lemma~\ref{inertia8-group-order}.
Summing over the \(\rho\) eigenvalues proves the bound for \(\gamma_w\).
Since \(\chi(\gamma_w)=1\), Lemma~\ref{selmer13-duality-scalars} gives
the same characteristic polynomial for \(\gamma_w^{-c}\), a generator at
the conjugate place.
\proofcode{}{\rangeref{New/Congruences/Selmer/MainSummands}{L193-L237}{MainSummands},
\src{New/Congruences/GaloisRepresentations/AttachedRepresentations}{217}{ellVal_levelPrime_pow_sub_one_le}.
The order bound in Lean suffices for the uniform allowance. Here the
cyclotomic polynomial gives the exact valuation for each eigenvalue}
\end{proof}

\begin{checkpointlemma}[The place terms and the first-prime terms]
\label{selmer13-place-budget}
Assume \eqref{selmer13-trace-duality}.
Let $S$ consist of the places above $\ell,p_0,p_1$ and suppose
every place above $p_0p_1$ is chosen or is the conjugate of a
chosen place, with the types of
Lemma~\ref{selmer13-type-determinants}.  For a chosen
$w\nmid\ell$, put $g_0=\gamma_w$.
Let $L_T$ be the place term in
\eqref{selmer4-descent-original-terms} and put
\[
 F_T=v_O\det(R(g_0)-I)+v_O\det(R(g_0^{-c})-I).
\]
Then
\begin{equation}
                 \frac{L_T+F_T}{e_O}
                          \le(4f+2)\rho\min\{b_\ell,1/(\ell-1)\}.
 \label{selmer13-place-budget-bound}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Every $v\in S$ prime to $\ell$ lies above $p_0$ or $p_1$.
Apply Lemma~\ref{selmer13-local-excess}, using the generator
at $v$ supplied by Lemma~\ref{selmer13-type-determinants}.
Each normalized local term is at most
\(\rho\min\{b_\ell,1/(\ell-1)\}\).
For either rational prime $p_i$, the equality
$\sum_{v\mid p_i}e_vf_v=[E:\mathbb Q]=2f$ shows that there
are at most $2f$ places above it.  Hence at most $4f$ local
terms occur.  The two specified first-prime determinants
satisfy the same individual bound. Adding proves the assertion.
\proofcode{, formal context}{\rangeref{New/Congruences/Selmer/SelmerData}{L657-L721}{SelmerData},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The Selmer conditions and their bound]
\label{selmer13-datum}
Let a continuous rational Galois representation be defined over
a finite extension of $\mathbb Q_\ell$, with rank
$\rho\in\{r,1\}$ and conjugate self-duality
\eqref{selmer13-trace-duality}, for $1\le s\le t_*$.
Assume it is unramified outside the places above
$\ell p_0p_1$, is potentially crystalline above $\ell$, and
has the jump multiset of Theorem~\ref{weights13-main-profile}
or Theorem~\ref{weights13-pair-profile}, respectively.
Assume its good labels at the old chosen places give the
local types used in Theorem~\ref{matrix13-selected-types} and
Lemma~\ref{selmer13-type-determinants}, at places prime to
$\ell$ only.

After one finite enlargement of the coefficient field, every
stable lattice $L$ yields the original Selmer datum of
\hyperref[selmer4-descent-section]{the tied descent}, with
\[
       S=\{v:v\mid\ell p_0p_1\},\qquad
       Z_v=Z_f(L|_{G_{E_v}})\quad(v\mid\ell).
\]
Its local relation modules are exactly the relations defining
the original crystalline Selmer condition.  For any chosen
$w\nmid\ell$, using $g_0=\gamma_w$ for the first-prime terms,
its parameter
\[
                         \beta_T=G_T+L_T+F_T
\]
satisfies
\begin{equation}
                    {\frac{\beta_T}{e_O}
                                \le b_\ell+(4f+2)\rho\min\{b_\ell,1/(\ell-1)\}
                                \le(4f+3)\rho b_\ell.}
 \label{selmer13-beta-bound}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Lemma~\ref{app13-common-coefficients} supplies a common finite
coefficient extension and stable lattices, and allows any
already specified lattices to be retained.  Enlarge further to
contain the finitely many roots used in
Theorem~\ref{matrix13-selected-types}.  That theorem applies
to every stable lattice and supplies the full integral matrix
span, a scalar $R(g)=\alpha I$ with $\chi(g)=p_i^\rho$, and
an inertial element $\gamma_*$ above an old prime different
from $\ell$ with
\[
                 R(\gamma_*)=\zeta_*I,
                       \qquad \zeta_*^2-1\in O^\times.
\]
Because $\chi(\gamma_*)=1$, Lemma~\ref{selmer13-duality-scalars}
also gives $R(\gamma_*^{-c})=\zeta_*I$.  Thus the exact scalar
condition \eqref{selmer4-descent-scalar} holds on this lattice.

Continuity makes all finite reductions locally constant, and
the assumed unramifiedness gives the required set $S$.
The actual crystalline-cocycle modules are finite free and
contain all coboundaries by Lemma~\ref{budget8-cocycle-rank}.
Theorem~\ref{weights13-main-profile} or
Theorem~\ref{weights13-pair-profile}, followed by
Corollary~\ref{weights13-summed-rank}, proves exactly the
rank allowance \eqref{selmer4-descent-local-ranks}.
Taking the finite evaluation relations of these actual modules
therefore gives the original local relations, without changing
the finite or divisible Selmer condition.

Lemma~\ref{selmer13-congruence} bounds \(G_T/e_O\) by \(b_\ell\).
Lemma~\ref{selmer13-place-budget} bounds
\((L_T+F_T)/e_O\) by \((4f+2)\rho\min\{b_\ell,1/(\ell-1)\}\).
In particular both terms are finite, which verifies the last
finiteness requirements of the datum.  Adding proves
\eqref{selmer13-beta-bound}.
\proofcode{, formal context}{\rangeref{New/Congruences/Selmer/SelmerData}{L657-L721}{SelmerData},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

For data of fixed rank \(\rho\) at all coefficient primes, the
contribution of \(L_T+F_T\), after normalization and summation
with weights \(\log\ell\), is at most \((4f+2)\rho(4\log Y+1)\)
for \(Y=\max\{2,\lceil\log g_*\rceil\}\). In fact
\(\log(Y!)\ge\sum_{\ell\le Y}\lfloor Y/\ell\rfloor\log\ell
\ge(Y/2)\sum_{\ell\le Y}(\log\ell)/\ell\).
Thus \(\sum_{\ell\le Y}(\log\ell)/(\ell-1)\le4\log Y\).
Primes \(\ell>Y\) dividing \(g_*\) contribute at most
\((\log g_*)/Y\le1\) to this last sum over the support.
The global congruence term has the separate allowance
\(\sum_\ell b_\ell\log\ell=\log g_*\).

This reconstructs
\Slink{New/Congruences/Selmer/SelmerData}{L657-L721}
{the original congruence-term estimate} and
\Slink{New/Congruences/Selmer/MainSummands}{L150-L350}
{the construction and allowance of the main Selmer datum}.
The two first-prime determinants are included in the coefficient
$4f+3$: $4f$ comes from the old places, $2$ from those
determinants and $1$ from the global congruence term.
The result verifies the numerical datum input for the prior
twisting and descent arguments.  Theorem
\ref{assembly15-main-selmer} verifies all these hypotheses for
the normalized good main rows.
Theorem~\ref{rankone16-selmer} supplies the original rank-one
application, and Theorem~\ref{assembly16-ambient-family} supplies
the ambient representations.

\subsection{Local estimates for the specified weights and types}
\label{assembly13-section}

The preceding arguments separate the arithmetic realization of the
representations from the estimates required after such a realization.
We record the resulting statement for the original main summand and
its character string, keeping that realization hypothesis explicit.

\begin{checkpointtheorem}[Local bounds for the specified rational representations]
\label{assembly13-local-budgets}
Take a sufficiently large member of the family in
\hyperref[data-existence-human]{the admissible-data construction},
and put \(t_*=5r\).  Fix a coefficient prime \(p\) and a finite
family of continuous rational Galois representations, each defined
over a finite extension of \(\mathbb Q_p\).
Let its main summand have rank \(\rho\in\{r,1\}\), with the
descent-pair or main-pair jump multiset of
Theorems~\ref{weights13-main-profile} and
\ref{weights13-pair-profile}, respectively.
Include a string of characters with jumps \(c\), \(0\le c<t\le t_*\).

Assume that the supplied representations realize these jump
identities, and that all the representations used in the local
relation classes have jumps in
\[
       \operatorname{supp}J(\sigma)\cup\{0,\ldots,t-1\}.
\]
At places above \(p\), assume they are crystalline if
\(p\notin\{p_0,p_1\}\).  If \(p\in\{p_0,p_1\}\), assume instead
that they are potentially crystalline and that, for each inertia
element \(s\) at \(v\), there is one multiset
\(\mathcal M_{v,s}\), common to all the supplied local
representations, which contains their period spectra and has at most
\(r+t_*\) members.  Each member has order dividing \(p^j-1\)
for some \(1\le j\le r\).
The main and character summands themselves belong to these local
classes.

Choose a common coefficient ring as in
Lemma~\ref{app13-common-coefficients}, and use any specified stable
lattices \(L_{\rm main}\) and \(L_c\).  For each \(v\mid p\), let
\(\mathcal C_v\) be the crystalline class with the allowed jumps
away from the two level primes.  At a level prime, let it be the
potentially crystalline class with those jumps and the identities
\[
 \prod_{y\in\operatorname{supp}\mathcal M_{v,s}}
                  (\beta_T(s)-y)=0\qquad(s\in I_{E_v}),
\]
where \(\beta_T\) is the inertial action on the periods of its member
\(T\).  These identities hold for the supplied family because its
inertial period operators have finite order.  Then the actual defects
satisfy
\begin{equation}
 \begin{split}
 \delta_{v,{\rm main}}
 &:=\widehat\lambda_{\mathcal O}
 \left(
 \frac{Z_f(L_{\rm main}^{\dagger}|_{G_{E_v}})}
 {H_{\mathcal C_v}(L_{\rm main}^{\dagger}|_{G_{E_v}})}
 \right)
 \le [E_v:\mathbb Q_p]\,\rho D_p,\\
 \delta_{v,c}
 &:=\widehat\lambda_{\mathcal O}
 \left(
 \frac{Z_f(L_c^\dagger|_{G_{E_v}})}
 {H_{\mathcal C_v}(L_c^\dagger|_{G_{E_v}})}
 \right)
 \le [E_v:\mathbb Q_p]\,D_p/t_* .
 \end{split}
 \label{assembly13-one-place}
\end{equation}
Here \(D_p\) is exactly \eqref{budget8-defect-number}.
Every bound holds for every congruence depth used in the original
relation construction.  There is no further chart, coefficient-letter,
sparsity, sign, common-extension or scalar-size hypothesis.
\end{checkpointtheorem}

\begin{proof}
Away from the two level primes,
Theorem~\ref{app13-crystalline-summands} gives both estimates.
Its proof uses the actual support of the main dual for the
few-low-jump alternative and the nonpositive jump of a character
dual for the other alternative.  Thus it applies to the two
specified summands without inserting the character jumps into
the main-dual support.

At a level prime, Lemma~\ref{tame13-split-level} and the subsequent
divisibility calculation give \(E_v=\mathbb Q_p\).
Consequently every coefficient embedding reads the same
\(\sigma\), and hence the same CM sign and window start.
Lemma~\ref{weights13-windows} supplies the opposite windows.
The assumed spectral list supplies
Corollary~\ref{tame13-type-degree} with \(N=(r+t_*)r\).
Corollary~\ref{tame13-common-chart} and
Lemma~\ref{tame13-budget} give the common chart and the required numerical bounds.  Apply Theorem~\ref{tame13-one-place}
with \(x=1\) for \(L_{\rm main}^\dagger\), and with
\(x=t_*\) for each rank-one \(L_c^\dagger\).
This proves \eqref{assembly13-one-place}.

All these estimates are statements about the integral
cup-orthogonal quotients of the given lattices.  The local theorems
test every admissible finite-coefficient pairing, so their
exponents and normalized lengths are uniform in the congruence
depth.  Lemma~\ref{app13-common-coefficients} chooses the coefficient
ring before the comparisons; no quotient is replaced by one
obtained through an unproved base-change identity.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointcorollary}[The sum of the local bounds]
\label{assembly13-summed-local}
Under the hypotheses of Theorem~\ref{assembly13-local-budgets},
suppose the supplied family is the family used in the original
relation construction of Corollary~\ref{local8-global-comparison}.
Write \(2f=[E:\mathbb Q]\), and let \(L_T,L_c\) denote its main
and character crystalline colengths.  Then
\begin{equation}
 \frac{L_T+\sum_{0\le c<t}L_c}{v_{\mathcal O}(p)}
      \le2f\left(\rho+\frac{t}{t_*}\right)D_p
      \le4f\rho D_p.
 \label{assembly13-summed-bound}
\end{equation}
In particular the local term in \eqref{budget5-local} has its
original coefficient and normalization.
\end{checkpointcorollary}

\begin{proof}
Lemma~\ref{app13-class-membership} puts the restrictions of
the supplied family and its indicated summands in the prescribed
classes.  Theorem~\ref{assembly13-local-budgets} proves exactly
\eqref{budget8-one-place-input}.  Apply
Theorem~\ref{budget8-aggregate}; its proof sums
\([E_v:\mathbb Q_p]\) to \(2f\), and uses \(t\le t_*\)
and \(\rho\ge1\) for the last inequality.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

The distinction between the two uses of a level prime is essential.
If \(p\) is the coefficient prime, the tame estimates use its
operators on potentially crystalline periods.  The matrix-span
argument of Theorem~\ref{matrix13-selected-types} instead selects
one of the two level primes different from \(p\), where the
asserted local type concerns the actual tame inertia action.
Neither assertion has been substituted for the other.

\paragraph{The Galois representations in the main rows.}
\label{close13-frontier}
The local estimates apply once the main rows are realized by
representations with the prescribed weights and local types.
We first construct these rows, descend their coefficients to finite
extensions, and compare their Hecke eigenvalues. The larger family
needed for the denominator calculation is treated in
Theorem~\ref{assembly16-ambient-family}.

\subsection{Finite coefficients and exact identities from attachment}
\label{attachment14-section}

We first choose a finite coefficient field for the attached
representations. We then use spherical Hecke duality to identify their
conjugate traces and to compare two theta lifts before cancelling
their common summands.

\subsubsection*{A finite coefficient field from compactness}

\begin{checkpointlemma}[Countably many finite coefficient fields]
\label{attachment14-countable-fields}
The finite extensions of $\mathbb Q_\ell$ inside a fixed algebraic
closure form a countable set.  Consequently there is an increasing
sequence of finite extensions $K_m/\mathbb Q_\ell$ with
$\overline{\mathbb Q}_\ell=\bigcup_m K_m$.
\end{checkpointlemma}

\begin{proof}
Let \(K=\mathbb Q_\ell(\alpha)\) be a finite extension and \(f\) the
minimal polynomial of \(\alpha\). Because \(f'(\alpha)\ne0\), Hensel's
lemma gives, for a sufficiently close monic rational approximation to
\(f\), a root \(\beta\in K\) as close to \(\alpha\) as desired.
Krasner's lemma then gives \(\mathbb Q_\ell(\beta)=K\).
There are countably many roots of rational polynomials in the fixed
algebraic closure. Take successive composita of the fields they generate.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[Compact representations have finite coefficients]
\label{attachment14-finite-coefficients}
Let $G$ be a compact topological group, and let
\[
 R:G\longrightarrow\operatorname{GL}_n
                    (\overline{\mathbb Q}_\ell)
\]
be continuous for the $\ell$-adic topology on the target.  There is a
finite extension $K/\mathbb Q_\ell$ such that
$R(G)\subseteq\operatorname{GL}_n(K)$ in the given basis.  The
resulting $K$-valued representation is continuous.
\end{checkpointtheorem}

\begin{proof}
Put \(H=R(G)\). For the fields of Lemma~\ref{attachment14-countable-fields},
the subgroups \(H\cap\mathrm{GL}_n(K_m)\) are closed by completeness
and cover \(H\). Baire's theorem makes one of them open, hence of
finite index by compactness. Adjoining the matrix entries of coset
representatives to \(K_m\) gives \(K\), whose topology is the induced one.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}, 
\src{Lib/GaloisRep/Pseudocharacter/SemisimpleRepresentations}{570}{eventually_exists_isLatticeIn}. The formal lattice theorem uses compactness, a choice of basis with bounded entries, and descent of the entries to a coefficient ring. Here Baire's theorem on the compact image gives the finite coefficient field directly}
\end{proof}

For a profinite group this is Brinon--Conrad,
\href{https://math.stanford.edu/~conrad/papers/notes}
{\emph{CMI Summer School Notes on \(p\)-adic Hodge Theory}},
Exercise~14.4.4(4). The target is the algebraic closure with its
\(\ell\)-adic topology. The conclusion can fail over \(\mathbb C_\ell\).

\begin{checkpointcorollary}[One coefficient ring for a finite family]
\label{attachment14-common-lattices}
A finite family of continuous
$\overline{\mathbb Q}_\ell$-valued representations of $G_E$, including
any finitely many character twists used with it, is defined over a
common finite extension $K/\mathbb Q_\ell$.  After enlarging $K$ if
necessary, each has a stable lattice over $O_K$.  Any finitely many
already specified stable lattices over finite coefficient fields
can be retained by extension of scalars.
\end{checkpointcorollary}

\begin{proof}
Take the compositum of the finitely many fields given by
Theorem~\ref{attachment14-finite-coefficients} and the fields of the
specified lattices. Over its integers \(O_K\), keep the scalar
extensions of those lattices. For any remaining representation \(R\),
compactness bounds the matrix entries, so the stable module
\(\sum_gR(g)O_K^n\) lies between \(O_K^n\) and \(\varpi^{-a}O_K^n\)
for some \(a\). It is therefore a full free lattice.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}, 
\src{Lib/GaloisRep/Pseudocharacter/SemisimpleRepresentations}{570}{eventually_exists_isLatticeIn}. The formal theorem gives a lattice over every sufficiently large coefficient ring. For finitely many representations, this proof forms a single compositum and spans the orbit of an integral basis}
\end{proof}

\subsubsection*{Trace forms and the attachment limit}

\begin{checkpointlemma}[The nondegenerate image trace form]
\label{attachment14-trace-semisimple}
Let $F$ be an algebraically closed field of characteristic zero,
and $R:G\to\operatorname{GL}(V)$ a finite-dimensional
representation.  The bilinear form
\[
 (a,b)\longmapsto\operatorname{tr}_V(ab)
 \quad\hbox{on}\quad A=\operatorname{span}_F R(G)
\]
is nondegenerate if and only if $V$ is semisimple as a $G$-module.
\end{checkpointlemma}

\begin{proof}
Let \(J\) be the Jacobson radical of \(A\). Since \(J\) is nilpotent,
\(\operatorname{tr}_V(xa)=0\) for every \(x\in J\), \(a\in A\).
Nondegeneracy therefore gives \(J=0\), hence semisimplicity.
Conversely, if \(V\) is semisimple, then \(J\) annihilates \(V\) and
faithfulness gives \(J=0\). In the Wedderburn decomposition
\(A=\prod_i M_{d_i}(F)\), the \(i\)th simple module occurs in \(V\)
with multiplicity \(m_i>0\). On this factor the pairing is \(m_i\)
times the nondegenerate matrix trace pairing, and \(m_i\ne0\) in \(F\).
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[Semisimple representations are determined by traces]
\label{attachment14-trace-determines}
Over an algebraically closed field of characteristic zero, two
finite-dimensional semisimple representations with equal traces
on every group element are isomorphic.  For continuous
$\overline{\mathbb Q}_\ell$-valued representations of a compact
group, the isomorphism can be defined over a common finite
coefficient extension.
\end{checkpointlemma}

\begin{proof}
Apply the preceding decomposition to the diagonal action on the direct
sum. Equality of traces extends by linearity from \(G\) to its image
algebra. At the identity of each matrix factor the trace is its size
times its multiplicity, so the multiplicities agree (Brauer--Nesbitt).
In the \(\ell\)-adic case adjoin the entries of an intertwiner to the
common coefficient field of Theorem~\ref{attachment14-finite-coefficients}.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}, 
\src{Lib/GaloisRep/Pseudocharacter/SemisimpleRepresentations}{356}{IsTraceNondeg.exists_conj_of_trace_eq}. Both arguments recover conjugacy from traces using Wedderburn decomposition. Here the trace of each central component records its multiplicity}
\end{proof}

The construction of the Galois representation uses the following limit.  For each $g\in G_E$, use the proper Frobenius
filter $\operatorname{mostFrobeniiAt}(g)$ from the earlier
construction.  A datum $x$ has a place $w_x$ and a geometric
Frobenius $\phi_x$, with $\phi_x\to g$.  Finitely many bad places
may be excluded.  Conjugating the place and Frobenius carries this
filter to the filter at $g^c$: conjugation is an open
homeomorphism and preserves the cofinite place conditions.
If $R$ is attached to a monic Hecke-polynomial
system $H_w$, then, for every coefficient,
\begin{equation}
 [X^j]\iota(H_{w_x})-
 [X^j]\det(X-R(\phi_x))\longrightarrow0.
 \label{attachment14-coefficient-approximation}
\end{equation}
This is the consequence of the source's arbitrarily small
coefficient approximation that will be used.  For finitely many
attached systems the conditions hold simultaneously by finite
intersection in the same proper filter.  The fixed field
isomorphism $\iota:\mathbb C\simeq\overline{\mathbb Q}_\ell$ is
applied to the Hecke coefficients before taking these $\ell$-adic
limits; no continuity of $\iota$ is asserted.

\begin{checkpointlemma}[Polynomial identities pass through attachment]
\label{attachment14-pass-limits}
Suppose finitely many continuous representations and their
Hecke-polynomial systems satisfy
\eqref{attachment14-coefficient-approximation}.  Any polynomial
identity among their Hecke coefficients and finitely many
continuous functions of $\phi_x$, valid eventually in the
Frobenius filter, holds with those coefficients replaced by the
characteristic coefficients at $g$ and those functions evaluated
at $g$.
\end{checkpointlemma}

\begin{proof}
The characteristic coefficients and the given polynomial are continuous.
Hence its values along the filter tend to the expression at \(g\).
They are eventually zero, and the limit in a Hausdorff field along a
proper filter is unique.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\subsubsection*{Conjugate self-duality and normalization}

Let $\chi=\chi_\ell$ be the cyclotomic character; thus
$\chi(\phi_w)=q_w^{-1}$ for a geometric Frobenius away from
$\ell$.  Write $g^c=cgc^{-1}$ for the CM involution.

\begin{checkpointlemma}[The opposite-place Hecke coefficient identity]
\label{attachment14-hecke-duality}
At a split unramified place of residue cardinality $q$, let $n\ge1$
and write the degree-$n$ Hecke polynomials of a common nonzero spherical
eigenvector as
\[
 H_w(X)=\sum_{i=0}^n(-1)^i q^{i(i-1)/2}s_i(w)X^{n-i},
 \qquad s_0(w)=1,
\]
and similarly at $\bar w$.  With the standard opposite-place
identification of the unitary group, they satisfy
\begin{equation}
 H_w(0)[X^{n-1}]H_{\bar w}
       =q^{n-1}[X]H_w.
 \label{attachment14-hecke-coefficient-duality}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Normalize Haar measure by giving the spherical compact subgroup
volume one.  In the split $\operatorname{GL}_n$ coordinates let
$T_i$ be the double coset of
$\operatorname{diag}(\varpi I_i,I_{n-i})$ and let $Z=T_n$, the
central double coset of $\varpi I_n$.
At the conjugate place the unitary relation gives the inverse
transpose coordinates.  Hence its $i$th coset is that of
$\operatorname{diag}(\varpi^{-1}I_i,I_{n-i})$, and multiplication
by $Z$ gives $T_{n-i}$.  No coset multiplicity occurs in this
product because $Z$ is central and is a single compact coset.
For a common eigenvector this gives
\[
                  s_n(w)s_1(\bar w)=s_{n-1}(w).
\]
The three coefficients are
\[
 \begin{aligned}
 H_w(0)&=(-1)^nq^{n(n-1)/2}s_n(w),\\
 [X^{n-1}]H_{\bar w}&=-s_1(\bar w),\\
 [X]H_w&=(-1)^{n-1}q^{(n-1)(n-2)/2}s_{n-1}(w).
 \end{aligned}
\]
Their signs agree after multiplication, and
$n(n-1)/2=(n-1)+(n-1)(n-2)/2$.
This proves \eqref{attachment14-hecke-coefficient-duality}.
\proofcode{, formal context}{\rangeref{New/Congruences/GaloisRepresentations/AttachedRepresentations}{L313-L413}{AttachedRepresentations},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[Conjugate trace identity from an attached eigenform]
\label{attachment14-conjugate-trace}
Let $R:G_E\to\operatorname{GL}_n(\overline{\mathbb Q}_\ell)$ be
continuous and attached to the Hecke-polynomial system of a
nonzero eigenform.  Suppose the eigenform is spherical at both
$w$ and $\bar w$ outside a finite set, with the normalization of
Lemma~\ref{attachment14-hecke-duality}.  Then
\begin{equation}
 \operatorname{tr}R(g^c)
      =\chi(g)^{1-n}\operatorname{tr}R(g^{-1})
                         \qquad(g\in G_E).
 \label{attachment14-conjugate-trace-identity}
\end{equation}
If the image trace form of $R$ is nondegenerate, then
\[
                 R^c\simeq R^\vee\otimes\chi^{1-n}
\]
over a finite coefficient extension.
\end{checkpointtheorem}

\begin{proof}
For $n=0$ both traces vanish.  Otherwise conjugation carries a
geometric Frobenius at $w$ to one at $\bar w$, and is a
homeomorphism of $G_E$.  Thus the attachment approximation for
$H_{\bar w_x}$ has limit
$\det(X-R(g^c))$.  Exclude the finitely many nonspherical places
and those above $\ell$.  Then
\eqref{attachment14-hecke-coefficient-duality},
$q_{w_x}^{n-1}=\chi(\phi_x)^{1-n}$ and
Lemma~\ref{attachment14-pass-limits} give
\[
 [X^0]\det(X-R(g))\,[X^{n-1}]\det(X-R(g^c))
   =\chi(g)^{1-n}[X]\det(X-R(g)).
\]
For every invertible matrix $A$ of size $n$,
\[
 [X^0]\det(X-A)=(-1)^n\det A,\quad
 [X^{n-1}]\det(X-A)=-\operatorname{tr}A,
\]
and
\[
 [X]\det(X-A)=(-1)^{n-1}\det A\operatorname{tr}(A^{-1}).
\]
Substituting and cancelling the nonzero determinant proves
\eqref{attachment14-conjugate-trace-identity}.
No division by the rank is involved.
Nondegeneracy implies semisimplicity by
Lemma~\ref{attachment14-trace-semisimple}; the two representations
in the last assertion are semisimple and have equal traces.
Apply Lemma~\ref{attachment14-trace-determines}.
\proofcode{, formal context}{\rangeref{New/Congruences/GaloisRepresentations/AttachedRepresentations}{L313-L413}{AttachedRepresentations},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

The source comparison is
\Slink{New/Congruences/GaloisRepresentations/AttachedRepresentations}{L313-L413}{the opposite-place coefficient identity and conjugate
self-duality}.  Continuity and the nondegenerate image trace form
are properties of the supplied attached representation.  The
theorem derives its self-duality from attachment; it does not
derive attachment from a collection of formal Hecke polynomials.

\begin{checkpointlemma}[The normalization changes the duality exponent]
\label{attachment14-normalized-duality}
Suppose a rank-$r$ representation $R$ satisfies
\eqref{attachment14-conjugate-trace-identity} with $n=r$.
Let $a\in\mathbb Z$ satisfy $r-t=2a$, and let $\theta$ be a continuous character with
\[
                   \theta(g^c)\theta(g)=\chi(g)^{2a}.
\]
Then $T=\theta R$ satisfies
\begin{equation}
 \operatorname{tr}T(g^c)
       =\chi(g)^{1-t}\operatorname{tr}T(g^{-1}).
 \label{attachment14-twisted-duality-identity}
\end{equation}
If the Hodge--Tate jump of $\theta$ at $\sigma$ is
$-a+\epsilon_\sigma w(v)$, then the jump multiset of $T$ is
\[
 \{u-a+\epsilon_\sigma w(v):u\in J_R(\sigma)\},
\]
with multiplicities.  If $P_s(R(s))=0$ for an inertial element
$s$, and $P_s$ has degree $d$, then
$\theta(s)^dP_s(X/\theta(s))$ annihilates $T(s)$.
\end{checkpointlemma}

\begin{proof}
The trace of $T(g^c)$ is
\[
 \theta(g^c)\chi(g)^{1-r}\operatorname{tr}R(g^{-1})
   =\chi(g)^{2a+1-r}\theta(g)^{-1}
                    \operatorname{tr}R(g^{-1}),
\]
and $2a+1-r=1-t$.  This proves
\eqref{attachment14-twisted-duality-identity}.
Hodge--Tate weights add under tensor product with a character,
which gives the asserted multiset in the jump convention of the
note.  The last assertion is direct substitution in the
polynomial, since $T(s)=\theta(s)R(s)$.
\proofcode{, formal context}{\rangeref{New/Congruences/GaloisRepresentations/SelmerHypotheses}{L143-L205}{SelmerHypotheses},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

For the avatar of the character
$\mu^{-1}(x/\bar x)|x|^a$ used in the descent pair, the asserted
character-product identity follows from its Frobenius values at
$w$ and $\bar w$: their product is $q_w^{-2a}$.
Both sides are continuous characters, so Frobenius density
extends the identity to $G_E$.  The jump formula is the local
avatar formula proved with the cited rank-one character dictionary
in Lemmas~\ref{rankone16-avatar} and \ref{rankone16-local}.
These are the normalizations in
\Slink{New/Congruences/GaloisRepresentations/SelmerHypotheses}{L143-L205}{the avatar duality calculation} and
\Slink{New/Congruences/GaloisRepresentations/RowsFromEigensystems}{L268-L295}{the main-summand twist}.

\subsection{Galois representations of the main eigensystems}
\label{existence14-section}

The definite terminal main space $W_m$ admits a shorter realization argument than
the unrestricted all-rank construction: a primitive Green label at
one split place forces a cuspidal base change.  The elementary local
argument below, followed by precise classical theorems of Labesse and
Chenevier--Harris, constructs the raw rank-$r$ representation for every
coefficient prime.  Prescribed ramified local types are a separate
assertion.  For theta lifts that need not have cuspidal base change,
we also prove the two-lift cancellation and its local consequences.

\begin{checkpointlemma}[A finite cuspidal type forces supercuspidality]
\label{existence14-finite-type}
Let $F_v$ be a nonarchimedean local field, let
$H=\operatorname{GL}_n(F_v)$, $K=\operatorname{GL}_n(\mathcal O_v)$,
and $K_1=\ker(K\to\operatorname{GL}_n(k_v))$.
Let $\tau$ be an irreducible complex representation of
$\operatorname{GL}_n(k_v)$ whose invariants under the unipotent
radical of every proper parabolic subgroup are zero.  If an
irreducible smooth admissible representation $\pi$ of $H$ contains
the inflation of $\tau$ to $K$, then $\pi$ is supercuspidal.
\end{checkpointlemma}

\begin{proof}
If \(\pi\) is a subquotient of induction from a proper standard
parabolic \(P=MN\), take \(K_1\)-invariants. This is exact by compact
averaging. Iwasawa decomposition \(H=PK\) identifies the invariants of
the induction with
\[
 \operatorname{Ind}_{\overline P}^{\mathrm{GL}_n(k_v)}
             \sigma^{M\cap K_1}.
\]
Indeed restriction to \(K\) makes an invariant function a function
on \(K/K_1\), with the indicated left equivariance. The modulus
character is trivial on \(P\cap K\). Frobenius reciprocity factors
any map from \(\tau\) through its \(\overline N\)-coinvariants.
These vanish because averaging identifies them with
\(\tau^{\overline N}=0\). Semisimplicity over the finite group
then rules out \(\tau\) in every subquotient.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}, 
\src{Lib/GaloisRep/Main/AllRanks}{465}{New.GaloisRep.sphericalCompat_std}. This finite-type test is used in the classical base-change argument. The cited formal compatibility theorem is obtained through cohomology of unitary groups and theta lifting}
\end{proof}

The corresponding compact-induction construction is also stated
in Prasad--Raghuram,
\href{https://www.math.iitb.ac.in/~dprasad/ictp2.pdf}
{\emph{Representation theory of $\mathrm{GL}(n)$ over
non-Archimedean local fields}, Theorem~6.2}.
The proof above gives the implication needed here for an arbitrary
irreducible constituent, rather than merely constructing one
representation containing the type.

\paragraph{Satake normalization.}
Fix \(\iota_\ell:\mathbb C\simeq\overline{\mathbb Q}_\ell\).
At a split spherical place \(w\), write \(q_w\) for the residue
cardinality and \(\alpha_1,\ldots,\alpha_n\) for the unitary Satake
parameters. The \(j\)th double coset has eigenvalue
\(q_w^{j(n-j)/2}e_j(\alpha)\), where \(e_j\) is the \(j\)th
elementary symmetric polynomial. The factor \(q_w^{j(j-1)/2}\)
in the Hecke polynomial of Lemma~\ref{attachment14-hecke-duality}
therefore gives roots \(q_w^{(n-1)/2}\alpha_i\). These are the
geometric Frobenius eigenvalues of
\(\operatorname{rec}_w(\Pi_w|\det|^{(1-n)/2})\) for the local base
change \(\Pi_w\).

\begin{checkpointtheorem}[The distinguished representations before normalization]
\label{existence14-main-realization}
Let $E/F$ be CM with $[F:\mathbb Q]\ge2$, and let $U=U(V)$ for
an $n$-dimensional nondegenerate Hermitian $E/F$-space $V$,
with $U$ compact at every infinite place.  Let $b$ be a
spherical Hecke eigensystem occurring in a nonzero algebraic
automorphic form of rank $n$ and weight $\kappa$ on $U$.
Suppose its simultaneous eigenspace has a nonzero projection to a
finite cuspidal $K/K_1$-type at one split finite place.
For every prime $\ell$ there is a continuous semisimple
representation
\[
 R_{b,\ell}:G_E\longrightarrow\operatorname{GL}_n(K_\ell),
 \qquad [K_\ell:\mathbb Q_\ell]<\infty,
\]
with the following properties.  At a split spherical place
$w\nmid\ell$ it is unramified and has characteristic polynomial
$\iota_\ell P_{b,w}$ at geometric Frobenius.  At a split spherical
place \(w\mid\ell\) it is crystalline. Let \(E_{w,0}\) be the maximal
unramified subfield of \(E_w\), let \(f_w=[E_{w,0}:\mathbb Q_\ell]\),
and write \(\varphi\) for crystalline Frobenius on \(D_{\rm cris}(R_{b,\ell}|_{G_{E_w}})\).
After extending the coefficient field to contain the images of \(E_{w,0}\),
the linear map \(\varphi^{f_w}\) on each component indexed by an embedding
of \(E_{w,0}\) has characteristic polynomial \(\iota_\ell P_{b,w}\).
It is de Rham at every place above $\ell$.  Its labelled
Hodge--Tate multiset is
\[
 \{j-1-\lambda_j:1\le j\le n\}\quad\hbox{at }\Phi,
 \qquad
 \{\lambda_j+n-j:1\le j\le n\}\quad\hbox{at }\overline\Phi,
\]
where $\lambda_1\ge\cdots\ge\lambda_n$ is the highest weight
specified by $\kappa$ at that infinite place, in the conventions
of the present note.
\end{checkpointtheorem}

\begin{proof}
Project the nonzero Hecke eigenform to the prescribed finite type.
This preserves the Hecke eigensystem away from that place. At fixed
level and weight the definite group has discrete spectrum. Choose
an irreducible summand \(\sigma\) with nonzero projected component.
At the chosen split place \(U(F_v)=\mathrm{GL}_n(F_v)\), and
Lemma~\ref{existence14-finite-type} makes \(\sigma_v\) supercuspidal.

Labesse's base change applies to the inner form \(U(V)\), since
\([F:\mathbb Q]\ge2\), its infinite component is discrete series,
and compactness at infinity implies condition \((*)\)
\cite[Corollary~5.3]{labessebc}. Its isobaric base change \(\Pi\)
has conjugate-self-dual discrete blocks and agrees with \(\sigma_v\)
at the split place. Multiple blocks give a subquotient of proper
parabolic induction there. A single residual block does so as well
by the M\oe glin--Waldspurger classification \cite[\S I]{mwresidual}.
Supercuspidality excludes both cases. Thus \(\Pi\) is cuspidal,
conjugate self-dual and cohomological.

Chenevier and Harris give the representation over a finite coefficient
field and its de Rham property \cite[Theorem~3.2.3(b) and Proposition~3.2.5]{chenevierharris}.
At a spherical place \(w\mid\ell\), part~(c) gives crystallinity
and compares the smallest linear power \(\varphi^{f_w}\) with the
normalized local parameter. The semilinear operator \(\varphi\)
permutes the components indexed by the embeddings of \(E_{w,0}\).
Away from \(\ell\), the Weil--Deligne parameter is dominated by
the normalized automorphic parameter. At a spherical place the
latter has trivial inertia and zero monodromy, forcing both
properties on the Galois side.

The Satake normalization above gives \(P_{b,w}\) at each split spherical
place. At infinity the scalar
form is \(L(\rho(x^{-1})f(g))\), so right translation acts on
\(L\) by the dual of the coefficient representation \(\rho\).
Entrywise conjugation in \(\rho\) gives cohomological coefficient
weights \((-\lambda_n,\ldots,-\lambda_1)\) and
\((\lambda_1,\ldots,\lambda_n)\) at the two embeddings. Substitution
in the formula \(\{\mu_i+n-i\}\) of \cite[(1.6)]{chenevierharris}
gives the claimed multisets, with \(\chi_\ell\) of weight \(-1\).
\proofcode{, formal context}{\rangeref{Lib/GaloisRep/Main/AllRanks}{L782-L794}{AllRanks},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}, 
\src{Lib/GaloisRep/Main/AllRanks}{792}{Isotypic.attached_galRep}. Here the primitive split type permits cuspidal base change and Galois attachment. The formal theorem instead uses cohomology in odd rank, followed by theta lifts and cancellation of character summands}
\end{proof}

\paragraph{Application to the definite terminal main space.}
Every good label tuple in the definite terminal main space $W_m$ has a primitive
degree-$r$ Green label at a chosen place above each of the two
distinct auxiliary rational primes, as checked in the discussion
of \eqref{target-dimension26-local-projector}.  One such place
suffices for Theorem~\ref{existence14-main-realization}.
A nonzero vector in the image of the sum of these tuple
projectors has a nonzero component in at least one tuple, so
the hypothesis applies to every main eigensystem used in
\nolinkurl{exists_isMainSummand_descentPair}.
The field hypothesis also holds: the stipulated primitive
$5040$-th root gives $\zeta_5\in E$ and consequently
$\mathbb Q(\sqrt5)\subset F$.
This constructs the raw $R$ used in
\nolinkurl{exists_isMainSummand_descentPair}; twisting and the
trace identity are handled by the preceding attachment lemmas.
It does not by itself identify every prescribed ramified local
type in \texttt{IsRepOfType}.

Repeated entries of $\lambda$ cause no regularity obstruction.
Indeed
\[
 (j-\lambda_{j+1})-(j-1-\lambda_j)
       =1+\lambda_j-\lambda_{j+1}>0.
\]
The conjugate multiset is strictly decreasing in the analogous
ordering.  Thus the shifted Hodge--Tate weights are distinct
without assuming distinct entries of the highest weight.
The application is to the eigenspaces of $W_m$ with
the primitive type just verified.  An arbitrary theta lift can
have noncuspidal base change and requires a further argument.

\begin{checkpointlemma}[Zero monodromy from domination or simple inertia]
\label{existence14-monodromy}
Let $(r,N)$ and $(r',N')$ be Frobenius-semisimple
Weil--Deligne representations over an algebraically closed
field of characteristic zero.
If $(r,N)\prec(r',N')$ in the usual monodromy dominance order
and $N'=0$, then $N=0$.
Independently, if $r|_I$ is multiplicity-free as a representation
of inertia, then $N=0$.  In particular, it suffices that some
inertia element have pairwise distinct eigenvalues.
\end{checkpointlemma}

\begin{proof}
Dominance bounds each largest Jordan block by the largest block
of the same type on the right. If \(N'=0\), every such bound is \(1\),
so \(N=0\). For the second assertion \(N\) commutes with inertia.
Finite inertia is semisimple in characteristic zero, and Schur's
lemma makes \(N\) scalar on each irreducible constituent of a
multiplicity-free sum. Nilpotence forces every scalar to vanish.
The same argument on the eigenlines of a single inertia element
covers the simple-spectrum case.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}, 
\src{Lib/GaloisRep/LocalGlobal/IwahoriCompatibility}{452}{GaloisRep.Attached.local_global_of_eigencharacter}. The zero-monodromy conclusion here uses dominance of Weil--Deligne parameters. Lean obtains the required finite-type and annihilating-polynomial conditions directly and does not construct a Weil--Deligne parameter}
\end{proof}

\paragraph{Local parameters of cuspidal base change.}
Let \(\pi\) be a cohomological, conjugate-self-dual cuspidal
representation of \(\operatorname{GL}_n(\mathbb A_E)\), and take
the semisimple attachment \(r_\ell(\pi)\) with the unramified
Frobenius normalization of Theorem~\ref{existence14-main-realization}.
At every finite place \(w\) one has
\begin{equation}
 \operatorname{WD}(r_\ell(\pi)|_{G_{E_w}})^{F\text{-}ss}
 \simeq \iota_\ell\operatorname{rec}_w\bigl(\pi_w|\det|^{(1-n)/2}\bigr).
 \label{eq:cuspidal-local-global}
\end{equation}
For \(n\ge2\) and \(w\nmid\ell\), apply
\cite[Theorem~2.1.1]{blggtweights} to the polarized pair
\((\pi,\delta_{E/F}^{\,n})\), where \(\delta_{E/F}\) is the
quadratic character of \(F\) attached to \(E/F\).
For \(w\mid\ell\), apply Caraiani's theorem to \(\pi^\vee\),
which is again cohomological, conjugate-self-dual and cuspidal
\cite[Theorem~1.1]{caraianip}. Her geometric normalization sends
\(\rho_w\) to \(\operatorname{rec}_w(\rho_w^\vee|\det|^{(1-n)/2})\).
Thus the unramified polynomials agree with ours, and
Lemma~\ref{attachment14-trace-determines} identifies the
semisimple Galois representations by Chebotarev density.
In rank one the formula is local and global class field theory.
Frobenius semisimplification retains the operator \(N\), so the
formula identifies monodromy as well as inertia. The integral
length estimate in Corollary~\ref{assembly15-main-local-budgets}
also requires the lattice comparisons in
Sections~\ref{full:periods} and~\ref{full:frames}.

The primitive split type supplies the cuspidal base change for
Theorem~\ref{existence14-main-realization}. For eigensystems on the larger
spaces, the argument in Theorem~\ref{ambient16-existence} also allows
noncuspidal base change. We first treat a lift whose Hecke polynomial
has the full factorization through a main eigensystem.

\subsection{The representation attached to a theta-lift eigensystem}
\label{theta14-section}

For a system which is already known to satisfy the full theta
Hecke factorization, its Galois representation can be constructed
directly from the main row and the character string.  This gives
more than the trace comparison, without invoking an existence
theorem for every ambient eigensystem of the larger unitary group.

\begin{checkpointtheorem}[Direct realization from the full Hecke factorization]
\label{theta14-direct-realization}
Let \(R:G_E\to\operatorname{GL}_r
(\overline{\mathbb Q}_\ell)\) be continuous and semisimple,
with exact unramified Frobenius polynomial \(P_{b,w}\) outside
a finite set of split places.  Write
\[
              B_w(X)=X^rP_{b,w}(X^{-1}).
\]
Let \(H_w\) be a monic degree-\(r+t\) system, \(t\ge0\),
whose reversed polynomial satisfies
\begin{equation}
 X^{r+t}H_w(X^{-1})
       =\prod_{0\le c<t}(1-q_w^c\nu_wX)\,B_w(\beta_wX)
 \label{theta14-full-factorization}
\end{equation}
at those places.  Let \(\alpha,\psi,\theta\) be continuous
Galois characters unramified outside a finite set, with
\[
 \alpha(\phi_w)\nu_w=1,
 \qquad \psi(\phi_w)\theta(\phi_w)=\beta_w/\nu_w,
\]
where \(\phi_w\) is geometric Frobenius and every scalar is
read in \(\overline{\mathbb Q}_\ell\).
Then
\begin{equation}
 S=\alpha^{-1}\otimes
       \left((\psi\theta\otimes R)
                    \oplus\bigoplus_{0\le c<t}\chi_\ell^{-c}\right)
 \label{theta14-constructed-representation}
\end{equation}
is continuous, semisimple and attached to \(H_w\).  It has a
finite coefficient field.  Any other continuous semisimple
representation attached to that system is isomorphic to \(S\)
after a finite coefficient enlargement.
\end{checkpointtheorem}

\begin{proof}
At a good Frobenius, \(\alpha^{-1}=\nu_w\) and
\(\alpha^{-1}\psi\theta=\beta_w\), while
\(\chi_\ell(\phi_w)^{-c}=q_w^c\).  Thus
\[
 \begin{split}
 \det(1-S(\phi_w)X)
   &=\det(1-\beta_wR(\phi_w)X)
                         \prod_{0\le c<t}(1-\nu_wq_w^cX)\\
   &=B_w(\beta_wX)\prod_{0\le c<t}(1-\nu_wq_w^cX).
 \end{split}
\]
Equation~\eqref{theta14-full-factorization} identifies the full
characteristic polynomial with \(H_w\).  Every operation in
\eqref{theta14-constructed-representation} preserves continuity
and semisimplicity.  Its image trace form is nondegenerate by
Lemma~\ref{attachment14-trace-semisimple}.  The exact polynomial
identity outside finitely many places supplies the approximation
condition of attachment, with the identity map on \(G_E\).
Theorem~\ref{attachment14-finite-coefficients} supplies the finite
field.  For another attached representation, the same Frobenius
coefficient limits identify its traces with those of \(S\) at
every Galois element.  Lemma~\ref{attachment14-trace-determines}
proves the last assertion.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointcorollary}[Local properties of a factored lift]
\label{theta14-local-properties}
Retain Theorem~\ref{theta14-direct-realization}.  At a fixed
place, if \(R\) and all character factors in
\eqref{theta14-constructed-representation} are unramified,
de Rham, crystalline, or potentially crystalline, respectively,
then \(S\) has the corresponding property.  For potential
crystallinity one common finite local extension suffices.
If their Hodge--Tate jumps at an embedding are
\(J_R\) and \(h_\alpha,h_\psi,h_\theta\), then
\begin{equation}
 J_S=
  \{u+h_\psi+h_\theta-h_\alpha:u\in J_R\}
          \sqcup\{c-h_\alpha:0\le c<t\},
 \label{theta14-lift-jumps}
\end{equation}
with multiplicities and the convention that \(\chi_\ell\)
has jump \(-1\).
For each actual inertia operator, or each inertial period
operator when defined, its spectrum is the corresponding scaled
union of the spectra in
\eqref{theta14-constructed-representation}.
\end{checkpointcorollary}

\begin{proof}
The indicated categories are closed under finite direct sums,
duals and tensor products.  In the potentially crystalline case,
take the compositum of the finitely many extensions making the
factors crystalline.  The period comparison then respects the
direct-sum and tensor decompositions.  Hodge--Tate jumps add
under a character twist, and those of \(\chi_\ell^{-c}\)
are \(c\), giving \eqref{theta14-lift-jumps}.
The same decomposition gives the spectrum assertion for both
actual Galois operators and period operators.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

Apply this construction to the raw main representation from
Theorem~\ref{existence14-main-realization}, with the full
factorization of an actual theta-lift eigensystem and its avatar
normalizations.  For that system the representation's existence
is a deduction from those inputs; it need not be separately
postulated at the larger rank.  The factorization itself remains
a premise for the specified automorphic form.  The main local
types are supplied by Theorem~\ref{green15-main-local} and
Corollary~\ref{green15-normalized-local}; Lemma~\ref{rankone16-local}
supplies the avatar local formulas.  This direct-sum construction
does not construct representations for arbitrary nonlift
eigensystems in the ambient Hecke space; the separate construction
is Theorem~\ref{ambient16-existence}.  Nor does
\(\det(1-N(g))=0\) for all \(g\), the weak-lift condition,
supply the full factorization used here.

\subsection{Integral Hecke operators from Frobenius attachment}
\label{hecke14-section}

We next remove the separate passage from Frobenius compatibility to
integral Hecke operators at arbitrary Galois elements.  The argument
uses the actual finite lattice of forms, so it does not construct a
matrix-valued representation over a Hecke algebra from its traces.
The coefficient fields below are finite extensions of
\(\mathbb Q_\ell\), with their valuation topologies.

\begin{checkpointlemma}[A finite evaluation lattice]
\label{hecke14-evaluation-lattice}
Let \(O_0\) be a finite coefficient valuation ring.  Let
\(\Lambda_a\), \(a\in A\), be finitely many finite free
\(O_0\)-modules with actions of finite groups \(\Gamma_a\).
Then
\[
                 M=\bigoplus_{a\in A}\Lambda_a^{\Gamma_a}
\]
is a finite free \(O_0\)-module.  A finite sum of
\(O_0\)-linear maps between the \(\Lambda_a\), if it preserves
the displayed invariant submodule, acts integrally on \(M\).
No division by any \(|\Gamma_a|\) is needed.
\end{checkpointlemma}

\begin{proof}
The invariant submodule is the intersection of the kernels of
\(\gamma-1\) in a finite free module.  It is finitely generated
because \(O_0\) is noetherian, and free because it is torsion-free
over a discrete valuation ring.  The assertion about maps is their
restriction to this submodule.
\proofcode{, formal context}{\rangeref{Lib/GaloisRep/Main/AttachedRepresentations}{L230}{AttachedRepresentations},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

For definite algebraic modular forms this is the evaluation model
on the finite double-coset set: \(\Gamma_a\) is its rational
stabilizer and \(\Lambda_a\) is the algebraic weight lattice in
that frame.  The counting argument preceding
\eqref{target-dimension26-result} gives this model for the definite
terminal form.  At a place away from \(\ell\), the unnormalised
spherical Hecke operator is a finite sum of translations preserving
these lattices.  The coefficients of its standard Hecke polynomial
multiply these sums by integral powers of the residue cardinality;
allowing inverse powers away from \(\ell\) also preserves
integrality.  Thus the following argument applies whenever these
specified integral translation operators and the usual finite
eigensystem decomposition have been supplied.  The lattices here are
the ones in that integral evaluation model; arbitrary independent
choices of lattices would not imply preservation by translations.
The argument adds no averaging denominator to the integral lattice.

\begin{checkpointlemma}[The eigenvalue algebra is finite and closed]
\label{hecke14-closed-algebra}
Let \(M\ne0\) be a finite free \(O_0\)-module, and let
\(H_0\subseteq\operatorname{End}_{O_0}(M)\) be a commutative
unital \(O_0\)-algebra whose generic fibre is reduced.  There is
a finite coefficient extension \(K/K_0\), with valuation ring
\(O\), for which \(H_0\otimes_{O_0}K\) is split.  Write
\(X\) for its distinct eigensystems on \(M_K\).  Evaluation
identifies \(H=O\otimes_{O_0}H_0\) with a finite
\(O\)-subalgebra
\[
                       \mathbb T\subseteq O^X.
\]
The subalgebra \(\mathbb T\) is compact, hence closed in
\(K^X\).  Its elements act on \(M_O\) as the specified integral
Hecke operators.  They are determined by their eigenvalues on \(X\).
\end{checkpointlemma}

\begin{proof}
The algebra \(H_0\) is finite and torsion-free as a submodule of
\(\operatorname{End}_{O_0}(M)\). Its reduced generic fibre is a
product of finite separable fields. Choose \(K\) splitting them all.
Faithfulness makes every factor occur on \(M_K\), so evaluation
embeds \(H\) in \(K^X\). Each eigenvalue is integral by
Cayley--Hamilton on \(M_O\), hence lies in \(O\).
Finally \(H\) is finite free over the compact ring \(O\), and
evaluation is continuous. Its image \(\mathbb T\) is thus compact and
closed in \(K^X\).
\proofcode{, formal context}{\rangeref{Lib/GaloisRep/Main/AttachedRepresentations}{L230}{AttachedRepresentations},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

In the usual Hecke application, reducedness is also a linear
algebra consequence of the adjoint relation.  A commuting family
of complex operators closed under Hermitian adjoints consists of
normal operators and is simultaneously diagonalizable.  Its
algebra has no nonzero nilpotent.  Reducedness then descends to
the coefficient algebra by the faithful scalar extension.  This
is the same adjoint relation used in
\hyperref[first5-section]{the local first-order argument};
it is not a multiplicity-one assertion about automorphic
representations.

\begin{checkpointtheorem}[Integral coefficients at every Galois element]
\label{hecke14-global-coefficients}
Retain Lemma~\ref{hecke14-closed-algebra}.  Let \(G\) be a
profinite group and let
\(R_x:G\to\operatorname{GL}_n(K)\), \(x\in X\), be a finite
family of continuous representations, with \(n\ge1\).  Suppose the supplied
Frobenius attachment has the following precise property.  For
each \(g\in G\) there is a proper filter \(\mathcal F_g\) on
the same set of Frobenius data, and polynomials
\(H_w(T)\in\mathbb T[T]\), such that for every \(x\) and
every coefficient index \(j\),
\[
 [T^j]H_w(T)(x)\longrightarrow
             [T^j]\det(T-R_x(g))
                 \quad\hbox{along }\mathcal F_g.
\]
The polynomials need belong to \(\mathbb T[T]\) only eventually
along that filter.  Then for every \(g\in G\) and \(j\),
\begin{equation}
 C_j(g):=\bigl([T^j]\det(T-R_x(g))\bigr)_{x\in X}
                         \in\mathbb T.
 \label{hecke14-all-coefficients}
\end{equation}
The same conclusion follows if exact attachment is given on a
dense union of Frobenius conjugacy classes.
\end{checkpointtheorem}

\begin{proof}
Since \(X\) is finite, coefficientwise convergence gives convergence
in \(K^X\). The integral Hecke coefficient tuples eventually lie in
the closed set \(\mathbb T\), which therefore contains their limit
\(C_j(g)\). In the case of exact attachment, \(C_j\) is a continuous
class function, so \(C_j^{-1}(\mathbb T)\) is closed and contains the
dense union of Frobenius classes. In the application the good split
primes have density one among primes of \(E\), since inert primes over
\(F\) have squared norms. Chebotarev therefore gives the required
density even after finitely many places have been omitted.
\proofcode{}{\rangeref{Lib/GaloisRep/Main/AttachedRepresentations}{L230}{AttachedRepresentations}. Lean uses coefficient limits in a Frobenius filter. For exact attachment, continuity on the dense union of Frobenius classes suffices}
\end{proof}

\begin{checkpointlemma}[A common normalizing character preserves integrality]
\label{hecke14-normalization}
Under Theorem~\ref{hecke14-global-coefficients}, let
\(\eta:G\to K^\times\) be a continuous character, common to
all systems.  Then \(\eta(g)\in O^\times\) for every \(g\),
and the characteristic-polynomial coefficient tuples of
\(N_x=\eta R_x\) belong to \(\mathbb T\).
\end{checkpointlemma}

\begin{proof}
The valuation of \(\eta\) maps the compact group \(G\) into a compact
subgroup of \(\mathbb Z\), hence is zero. The coefficient of \(T^j\)
after twisting is \(\eta(g)^{n-j}C_j(g)(x)\). The scalar belongs to
\(O^\times\) and \(\mathbb T\) is an \(O\)-algebra.
\proofcode{, formal context}{\rangeref{Lib/GaloisRep/Main/AttachedRepresentations}{L230}{AttachedRepresentations},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointcorollary}[Integral determinant and trace operators]
\label{hecke14-operators}
Let \(N_x\) be as in Lemma~\ref{hecke14-normalization}.
For every \(g\in G\), the functions
\[
 x\longmapsto\operatorname{tr}N_x(g),\qquad
 \beta_g(x)=\det(1-N_x(g))
\]
belong to \(\mathbb T\). Fix \(\phi,\gamma\in G\) and a polynomial \(p(Z)=\sum_i a_iZ^i\in O[Z]\). Then the functions
\[
 \begin{aligned}
 s_{p,g}(x)&=\operatorname{tr}\bigl(p(N_x(\phi))N_x(g)\bigr),\\
 t_{p,g}(x)&=\operatorname{tr}\bigl(p(N_x(\phi))(N_x(\gamma)-I)N_x(g)\bigr)
 \end{aligned}
\]
also belong to \(\mathbb T\) and act integrally on the given
lattice \(M_O\).
\end{checkpointcorollary}

\begin{proof}
The trace is the negative coefficient of \(T^{n-1}\), and
\(\beta_g\) is the sum of all characteristic-polynomial
coefficients.  For the other two assertions expand directly:
\[
 \begin{split}
 s_{p,g}(x)&=\sum_i a_i\operatorname{tr}N_x(\phi^ig),\\
 t_{p,g}(x)&=\sum_i a_i\bigl(
       \operatorname{tr}N_x(\phi^i\gamma g)
                  -\operatorname{tr}N_x(\phi^ig)\bigr).
 \end{split}
\]
Each trace belongs to \(\mathbb T\). Lemma~\ref{hecke14-closed-algebra} gives the action on \(M_O\).
\proofcode{, formal context}{\rangeref{Lib/GaloisRep/Main/AttachedRepresentations}{L230}{AttachedRepresentations},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointcorollary}[Fixed congruence tests and the integral indicator]
\label{hecke14-congruence-tests}
Under Theorem~\ref{hecke14-global-coefficients}, there is a list
of at most \(\binom{|X|}{2}\) pairs \((g_a,j_a)\), independent of depth,
such that for every ideal \(\mathfrak a\subseteq O\) and
\(x,y\in X\),
\[
 \begin{split}
 C_j(g)(x)&\equiv C_j(g)(y)\pmod{\mathfrak a}
                     \quad\hbox{for all }g,j\\
 &\Longleftrightarrow\quad
 C_{j_a}(g_a)(x)\equiv C_{j_a}(g_a)(y)\pmod{\mathfrak a}
                     \quad\hbox{for every }a.
 \end{split}
\]
For a fixed \(x_0\), the indicator of its residual congruence
class belongs to \(\mathbb T\) and acts integrally on \(M_O\).
The determinant separator \eqref{ribet4-separator} belongs to
that same algebra.
\end{checkpointcorollary}

\begin{proof}
For each unordered pair \(\{x,y\}\) on which some coefficient differs,
choose a nonzero difference \(C_j(g)(x)-C_j(g)(y)\) of least valuation.
Such a value exists by discreteness. It generates the ideal of all
coefficient differences for that pair. Thus congruence at its chosen
test implies congruence at every test modulo any prescribed ideal of
\(O\). Collecting the chosen tests proves the equivalence and gives
the bound \(\binom{|X|}{2}\).

Apply the resultant construction of Lemma~\ref{ribet4-residual-indicator}
to the chosen coefficients in \(\mathbb T\). Its linear factors split
over \(O\), and differences between distinct residual values are units
in \(O\). The resulting projector is the indicator of the residual class
of \(x_0\) and preserves \(M_O\). Corollary~\ref{hecke14-operators} puts
each \(\beta_g\), hence their product \eqref{ribet4-separator}, in
\(\mathbb T\).
\proofcode{}{The coefficient and residual indicator appear in
\src{New/Congruences/FirstOrder/TiedTraces}{305}{charpoly_coeff_mem_heckeAlgebra}
and \src{New/Congruences/FirstOrder/TiedTraces}{343}{exists_indicator_isCongruent}.
The pair count follows here from discreteness of the valuation}
\end{proof}

Theorem~\ref{hecke14-global-coefficients} and Corollary
\ref{hecke14-operators} supply the Hecke-algebra membership used
in the tied traces and in the common Ribet polynomial, from the
finite integral Hecke lattice and the rational Frobenius attachment.
The finite congruence test gives no bound on the norms of the
chosen Frobenius places and does not replace the separate
quantitative prime-triangle construction.
Neither an integral decomposition of a Galois lattice into
eigensystems nor a Galois representation over \(\mathbb T\)
has been inferred.  Matrix identities on actual integral
families require the hypotheses of the separate specialization
argument below.

\subsection{The auxiliary quadratic relation on stable lattices}
\label{auxiliary14-section}

The auxiliary-prime relation concerns the actual Galois action away from
the coefficient prime.  We reconstruct its linear-algebraic and integral
steps here.  The arithmetic input is a local compatibility statement that
includes zero monodromy.  Merely specifying the semisimplified inertial
spectrum does not supply that input.

Throughout this subsection, \(O\) is the valuation ring of a finite
extension \(K/\mathbb Q_\ell\).  A lattice is a finite free \(O\)-module
spanning its specified \(K\)-space.  A finite local field \(F\) has residue
characteristic different from \(\ell\), and \(I_F\) denotes its inertia
group.

\begin{checkpointlemma}[A finite inertial spectrum gives the quadratic]
\label{auxiliary14-finite-spectrum}
Let \(R:G_F\to\operatorname{GL}_K(V)\) be continuous, let
\(a:G_F\to K^\times\) be a character, and suppose \(R(I_F)\) is finite.
Assume that, for every \(g\in I_F\), all eigenvalues of \(R(g)\) belong
to \(\{1,a(g)\}\).  Then
\begin{equation}
             (R(g)-a(g)I)(R(g)-I)=0\qquad(g\in I_F).
 \label{auxiliary14-rational-quadratic}
\end{equation}
If \(a(g)=1\), then \(R(g)=I\).  If \(a(I_F)\subset O^\times\),
the same identity holds on every \(R\)-stable lattice and every
quotient of that lattice by a nonzero ideal of \(O\).
\end{checkpointlemma}

\begin{proof}
Each \(T=R(g)\) has finite order \(d\).  Its minimal polynomial divides
\(X^d-1\), which has no repeated root in characteristic zero.  Thus
\(T\) is diagonalizable over \(\overline K\).  Its minimal polynomial
divides the product of the distinct factors among \(X-1\) and
\(X-a(g)\).  This proves the asserted quadratic and, when the two roots
coincide, the stronger equality \(T=I\).

For a stable lattice \(L\), both factors in
\eqref{auxiliary14-rational-quadratic} lie in
\(\operatorname{End}_O(L)\).  The map from this module to
\(\operatorname{End}_K(K\otimes_O L)\) is injective, so the identity
already holds integrally.  Reduction proves it on every quotient.
This argument neither divides by the order of inertia nor by
\(a(g)-1\).
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

When \(a(g)\ne1\), the two spectral projectors can require division
by \(a(g)-1\). The quadratic polynomial itself has integral coefficients,
so the relation above holds directly on the given stable lattice.

\begin{checkpointlemma}[Transport to the conjugate auxiliary place]
\label{auxiliary14-conjugate}
Let \(E\) be a CM field, choose complex conjugation \(c\), and write
\(g^c=cgc^{-1}\).  Let \(R:G_E\to\operatorname{GL}_K(V)\) satisfy
\[
                   R^c\simeq R^\vee\otimes\chi_\ell^{\,1-s}
\]
over \(\overline K\).  Let \(a:G_E\to K^\times\) satisfy
\(a(g^c)=a(g)^{-1}\).  At a place \(w\nmid\ell\), suppose
\(R(I_w)\) is finite and
\((R(g)-a(g)I)(R(g)-I)=0\) for every \(g\in I_w\).
Then both assertions hold at the conjugate place \(\bar w\).
\end{checkpointlemma}

\begin{proof}
The duality isomorphism is given by an invertible matrix \(B\) after a
finite coefficient extension.  For \(g\in I_w\), the cyclotomic
character is trivial, and applying duality to \(g^{-1}\) gives
\[
                    R(g^{-c})=B R(g)^{\mathsf t}B^{-1}.
\]
As \(g\) ranges over \(I_w\), the element \(g^{-c}\) ranges over
\(I_{\bar w}\).  The displayed equality transfers finiteness of the
inertial image.  It also transfers every polynomial identity of
\(R(g)\).  Since \(a(g^{-c})=a(g)\), it transfers exactly the stated
quadratic.  Its coefficients and matrices belong to \(K\), so the
identity descends from the temporary coefficient extension.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The two avatar restrictions at an auxiliary place]
\label{auxiliary14-avatar}
Use a fixed normalization of the local and global reciprocity maps.
Let \(\vartheta\) be a finite-order Hecke character of \(E\) with
\(\vartheta^c=\vartheta^{-1}\), and let \(a\) be the
\(\ell\)-adic avatar of \(\vartheta^{-1}\).  Then
\[
                 a(g^{-c})=a(g)\qquad(g\in G_E).
\]
At \(w\nmid\ell\), its restriction to inertia is the character of
local units obtained from \(\vartheta_w^{-1}\) by reciprocity and the
chosen coefficient embedding.  In particular it has finite image in
\(O^\times\) after adjoining its finitely many values.

Let \(\nu\) be the \(\ell\)-adic avatar of an algebraic Hecke character
\(\psi\).  If \(\psi_w\) is trivial on \(O_{E_w}^\times\), then
\(\nu|_{I_w}=1\).  For a normalizing character of the form
\[
                 \psi(x)=\mu^{-1}(x/\bar x)|x|^b,
\]
this condition holds whenever both \(w\) and \(\bar w\) avoid the
finite conductor of \(\mu\).
\end{checkpointlemma}

\begin{proof}
Reciprocity is equivariant for the automorphism \(c\).  The equality
\(\vartheta^c=\vartheta^{-1}\) therefore gives
\(a(g^c)=a(g)^{-1}\) on the abelianized Galois group, hence on
\(G_E\).  Replacing \(g\) by \(g^{-1}\) gives the first formula.
Away from \(\ell\), the definition of the avatar on local units has
no \(\ell\)-adic algebraic correction.  Local reciprocity identifies
the image of local units with inertia in the abelianized group.  This
proves both inertia assertions.  The image of a finite-order character
consists of roots of unity, all of which are integral units.

For the final assertion, place a local unit in the \(w\)-component of
an idele.  Its quotient by its conjugate has unit components only at
\(w\) and \(\bar w\), and its idele norm is \(1\).  Both local
components of \(\mu\) are trivial on units by the conductor assumption.
Consequently \(\psi_w\) is trivial on units, as required.  The
unramifiedness conclusion is unchanged if the reciprocity convention
is inverted consistently.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The auxiliary quadratic on every stable lattice]
\label{auxiliary14-integral-quadratic}
Let \(Q\) be a finite set of places of \(E\), disjoint from their
conjugates and from the places above \(\ell\).  Let \(R\), \(a\) and
\(\nu\) be as in Lemmas~\ref{auxiliary14-conjugate} and
\ref{auxiliary14-avatar}, and suppose \(\nu\) is unramified at
\(Q\cup\bar Q\).  For each \(w\in Q\), assume the following local
compatibility assertion:
\begin{enumerate}
\item the actual image \(R(I_w)\) is finite;
\item for every \(g\in I_w\), the eigenvalues of \(R(g)\) are contained
in \(\{1,a(g)\}\).
\end{enumerate}
Put \(U=\nu\otimes R\).  After one finite coefficient enlargement,
every specified \(U\)-stable lattice \(L\) satisfies
\begin{equation}
        (U(g)-a(g)I)(U(g)-I)=0
       \quad\hbox{on }L\text{ and on }L/\mathfrak aL
 \label{auxiliary14-actual-relation}
\end{equation}
for every \(w\in Q\cup\bar Q\), every \(g\in I_w\), and every
nonzero ideal \(\mathfrak a\) of \(O\).  If \(a(g)=1\), then
\(U(g)=I\).  The conclusion is uniform in the congruence depth.
\end{checkpointtheorem}

\begin{proof}
Lemma~\ref{auxiliary14-finite-spectrum} gives the quadratic at \(Q\).
Lemma~\ref{auxiliary14-conjugate} gives it and finiteness of inertia at
\(\bar Q\).  The character \(\nu\) is trivial on each of these inertia
groups, so \(U(g)=R(g)\) there.  Adjoin the finite set of values of
\(a\) on these inertia groups.  Now the matrices and polynomial
coefficients preserve every chosen stable lattice.  The injection of
integral endomorphisms into rational endomorphisms proves the identity
on that same lattice, and reduction proves all the quotient identities.
The case \(a(g)=1\) follows from finite order, as in
Lemma~\ref{auxiliary14-finite-spectrum}.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

In the specified application, \(a=\vartheta^{-1}\)'s avatar, the
normalizing character is \(\nu\), and the auxiliary-prime conditions
exclude \(\ell\) and the conductors occurring in
Lemma~\ref{auxiliary14-avatar}.  The local parahoric has two determinant
characters, \(1\) and \(\vartheta_w^{-1}\).  Their nontriviality as
characters does not mean that their values are distinct on every
inertial element.  The proof above includes the elements on which
they coincide and also the coefficient primes for which
\(a(g)-1\) is not a unit.

Lemma~\ref{parahoric15-zero-monodromy} derives the indicated
inertial spectrum and zero automorphic monodromy from this
determinant-block type.  Given an actual attached representation,
compatibility after \emph{Frobenius} semisimplification retains
monodromy and gives both numbered assertions by
Lemma~\ref{parahoric15-actual-inertia}.  Suitable monodromy
domination also suffices; a statement discarding monodromy does
not.  Theorem~\ref{assembly16-ambient-family} supplies the global
realization and the applicability of this local comparison to
every required ambient system.
The precise source step is
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/GaloisRep/LocalGlobal/LabelCompatibility.lean}
{local compatibility for the product label}; the subsequent
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/GaloisRepresentations/RowsAndColumnsFromLabels.lean}
{auxiliary quadratic argument} uses its finite-type conclusion explicitly.

For the auxiliary quadratic relation the finite image of inertia
comes from zero monodromy and the Weil--Deligne comparison.
The semisimplified inertia spectrum alone would allow a nontrivial
unipotent block for the eigenvalue \(1\).
Theorem~\ref{auxiliary14-integral-quadratic} gives the relation on
each representation's stable lattice. Proposition~\ref{actions16-integral}
gives the associated Hecke actions on the separate lattice of forms.

\subsection{The realized main rows and the remaining local comparisons}
\label{bridge14-section}

\begin{checkpointcorollary}[Filtration jumps and duality after normalization]
\label{bridge14-normalized-rows}
For every eigensystem in the specified good subspace of the
definite terminal form \(W_m\), every coefficient prime \(\ell\), and every descent
index \(j\), Theorem~\ref{existence14-main-realization}
supplies a raw rank-\(r\) representation \(R\).
Put \(t_*=5r\), \(a=(r-t_*)/2\), and let \(\theta_j\)
be the specified algebraic avatar in the main-row normalization.
Use its local class-field formula: its jump at \(\sigma\) is
\(-a-\epsilon_\sigma w_j(v)\), and
\(\theta_j(g^c)\theta_j(g)=\chi_\ell(g)^{2a}\).
Then \(T_j=\theta_j\otimes R\) is a continuous semisimple
representation over a finite coefficient field, its actual jumps are
\begin{equation}
 \left\{\left\lfloor\frac{t_*}{2}\right\rfloor
       -\epsilon_\sigma\bigl(\lambda_q(v)+w_j(v)\bigr):
                         0\le q<r\right\},
 \label{bridge14-actual-main-jumps}
\end{equation}
and
\begin{equation}
 \operatorname{tr}T_j(g^c)
       =\chi_\ell(g)^{1-t_*}\operatorname{tr}T_j(g^{-1}).
 \label{bridge14-main-duality}
\end{equation}
Thus the jump multiset of Theorem~\ref{weights13-main-profile}
is realized by the normalized main row.  All its
low-jump and conjugate-pair counts apply to this row and every
one of its stable lattices.
\end{checkpointcorollary}

\begin{proof}
Write \(\lambda^{\rm alg}_1\ge\cdots\ge
\lambda^{\rm alg}_r\) for the algebraic highest weight at
\(v\).  The Harish--Chandra parameter relation for the
specified weight is
\[
 \lambda_q(v)=\lambda^{\rm alg}_{q+1}
                         +\frac{r-1}{2}-q\qquad(0\le q<r).
\]
Consequently the two multisets of
Theorem~\ref{existence14-main-realization} have the common
description
\(\{(r-1)/2-\epsilon_\sigma\lambda_q(v):q<r\}\).
Adding the avatar jump gives
\[
 \frac{r-1}{2}-a
       -\epsilon_\sigma(\lambda_q(v)+w_j(v))
   =\frac{t_*-1}{2}
       -\epsilon_\sigma(\lambda_q(v)+w_j(v)).
\]
The integer \(t_*\) is odd, so this is
\eqref{bridge14-actual-main-jumps}.  Raw conjugate trace duality
is Theorem~\ref{attachment14-conjugate-trace}.  The character
product and Lemma~\ref{attachment14-normalized-duality} give
\eqref{bridge14-main-duality}.  Tensoring by a character
preserves semisimplicity, and Theorem
\ref{attachment14-finite-coefficients} gives the finite field.
The jump multiset does not depend on the stable lattice, by
Lemma~\ref{app13-local-transfer}.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

The avatar formula in this corollary is the rank-one local
class-field formula identified after
Lemma~\ref{attachment14-normalized-duality}.  The calculation
checks its signs against the actual cohomological weight; it
does not add a second Hodge--Tate comparison hypothesis for the
rank-\(r\) row.  The raw representation is de Rham everywhere
above \(\ell\), and its crystallinity at split spherical
places is part of Theorem~\ref{existence14-main-realization}.
The following sections supply the off-level comparison at all
finite places and the exact squarefree types at the old level.

\paragraph{Local types of the main rows.}
\label{close14-frontier}
The attachment gives the jumps and duality of the main rows.
To verify the remaining local hypotheses, we compare the integral
models away from the level and the parahoric types at the level primes.

\subsection{The CM extension is unramified at every finite place}
\label{field15-section}

The fields \(E\) and \(E^+\) may ramify over \(\mathbb Q\).
The relative extension \(E/E^+\) is nevertheless unramified at all finite places.
The integral basis below includes the places above \(2\) and identifies
the compact subgroups needed in the local comparison.

\begin{checkpointlemma}[An integral CM basis of unit discriminant]
\label{field15-etale-basis}
Let $E$ be a CM number field with maximal totally real subfield
$F=E^+$. Suppose that $E$ contains a primitive twelfth root of unity.
There is $y\in\mathcal O_E$ such that
\[
 E=F(y),\qquad \mathcal O_E=\mathcal O_F\oplus\mathcal O_Fy,
 \qquad (y-\bar y)^2=-1.
\]
In particular $\mathcal O_E$ is finite \'etale of rank two over
$\mathcal O_F$, and $E/F$ is unramified at every finite place.
For the fields of Proposition~\ref{prop:scales} we have $12\mid5040\mid q_1$.
\end{checkpointlemma}

\begin{proof}
Take \(y=\zeta_{12}\). Since \(y^2\) is a primitive sixth root of
unity, \(y^2+y^{-2}=1\), whence
\[
                   (y-\bar y)^2=y^2+y^{-2}-2=-1.
\]
Thus \(y\notin F\) and \(E=F(y)\). The order \(\mathcal O_F[y]\)
has basis \(1,y\) and discriminant \(-1\). At any finite place
the discriminant of this order is the relative discriminant of \(E/F\)
times the square of the local index ideal. Both factors are integral,
so both are units. This proves the integral-basis assertion and
unramifiedness at every finite place, including those above \(2\).
\proofcode{, formal context}{Lean constructs an integral element with unit difference from its conjugate using a fourth and a seventh root of unity in \src{Lib/Adelic/Adeles/Basic}{475}{HasPrimitiveRoot5040.exists_isUnit_sub_star}. Here a primitive twelfth root gives the integral basis directly}
\end{proof}

\begin{checkpointlemma}[The specified maximal compact is hyperspecial]
\label{field15-hyperspecial}
Let $v$ be a finite place of $F$, put $A=\mathcal O_{F_v}$,
and let $B=\mathcal O_E\otimes_{\mathcal O_F}A$ for the
extension in Lemma~\ref{field15-etale-basis}.  Let $V$ be an
$n$-dimensional Hermitian $E/F$-space, $n\ge1$, equipped at
$v$ with a frame $x_v$ for which
\[
                        x_v^*Jx_v=I_n.
\]
Then the lattice $L_v=x_vB^n$ is self-dual for $J$, and its
stabilizer in $U(V)(F_v)$ is a hyperspecial maximal compact.
This includes residue characteristic $2$.
\end{checkpointlemma}

\begin{proof}
The lattice $B^n$ is self-dual for the standard Hermitian
pairing, so the first assertion follows by the isometry $x_v$.
Its stabilizer is the $A$-point group of
\[
 \mathcal U(R)=
 \{g\in\operatorname{GL}_n(B\otimes_A R):\bar g^{\mathsf t}g=I_n\}
\]
for $A$-algebras $R$.  The algebra $B/A$ is quadratic finite
\'etale.  After the faithfully flat \'etale extension $A\to B$,
the algebra with involution splits as $B\times B$, with the
involution exchanging factors.  The displayed group then
becomes $\operatorname{GL}_{n,B}$: one matrix is free and the
other is its inverse transpose.  Thus $\mathcal U$ is a smooth
affine reductive $A$-group scheme, since these properties
descend under a faithfully flat \'etale extension.  The
stabilizer is $\mathcal U(A)$, hence is hyperspecial by the
definition of a hyperspecial subgroup.  The splitting argument
uses no invertibility of $2$ in $A$.
\proofcode{, formal context}{\rangeref{Lib/Adelic/Unitary/Defs}{L185-L228}{Defs},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

The hypotheses of this lemma match the finite coordinate
convention in the source.  A pointed space has
$x_f^*Jx_f=1$ at the finite adeles, and its finite adelic group
is expressed in these coordinates as the standard unitary
group.  Its standard level is precisely the stabilizer of
$\widehat{\mathcal O}_E^n$; the subgroup at a place is its
factor supported at that place.  See
\Slink{Lib/Adelic/Unitary/Defs}{L185-L228}
{the standard integral level} and
\Slink{Lib/Adelic/Unitary/Defs}{L498-L518}
{the finite isometry in a pointed space}.
Thus this application concerns the specified self-dual lattice,
not a choice of an unspecified maximal compact subgroup.

\begin{checkpointtheorem}[Spherical compatibility at all finite places of the main rows]
\label{field15-main-spherical}
Retain the good main eigensystems and the representations
$R_{b,\ell}$ of Theorem~\ref{existence14-main-realization}.
At every finite place $v$ where the eigenform has the
specified maximal level, the base change is spherical at
every $w\mid v$ of $E$.  Consequently $R_{b,\ell}$ is
unramified at $w\nmid\ell$ and crystalline at $w\mid\ell$.
Its Hodge--Tate jumps remain those in
Theorem~\ref{existence14-main-realization}.  No splitting of
$v$ in $E/F$ is required for these conclusions.
\end{checkpointtheorem}

\begin{proof}
Lemmas~\ref{field15-etale-basis} and~\ref{field15-hyperspecial}
give an unramified unitary group and hyperspecial level at \(v\).
Projecting the given form onto a nonzero irreducible constituent
preserves its invariance and its prescribed split cuspidal type.
The latter forces cuspidal base change as in
Theorem~\ref{existence14-main-realization}. Labesse's unramified
local matching makes \(\Pi_w\) spherical at every \(w\mid v\)
\cite[Corollary~5.3]{labessebc}. Its parameter has trivial inertia
and \(N=0\). Equation~\eqref{eq:cuspidal-local-global} therefore
gives unramifiedness for \(w\nmid\ell\). For \(w\mid\ell\) the
spherical clause of \cite[Theorem~3.2.3(c)]{chenevierharris}
gives crystallinity. The labelled jumps were computed in
Theorem~\ref{existence14-main-realization}.

All choices of constituent giving the same eigensystem have the
same Frobenius traces at good split primes. Their classes are dense
as in Theorem~\ref{hecke14-global-coefficients}, so this equality and
Lemma~\ref{attachment14-trace-determines} identify their semisimple
attachments, so the conclusion holds for the chosen \(R_{b,\ell}\).

\proofcode{, formal context}{\rangeref{Lib/Adelic/Unitary/Defs}{L498-L518}{Defs},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}.
The formal context supplies the levels and attachment. The proof here
uses spherical base change and the crystalline clause of the published
attachment theorem}
\end{proof}

\begin{checkpointcorollary}[Local conditions away from the level of the distinguished summands]
\label{field15-main-off-level}
Let $M=p_0p_1$ be the product of the two old level primes.
For a good terminal main eigensystem with the specified
principal level at those primes and maximal level elsewhere,
its raw representation $R$ is unramified outside the places
above $\ell M$, and crystalline at every place above $\ell$
not above $M$.

Let $\theta_j$ be its algebraic normalizing avatar.  If its
finite Hecke character is unramified outside $M$, then the
normalized main row $T_j=\theta_j\otimes R$ has these same
off-level properties.  It has the actual jumps and conjugate
trace duality of Corollary~\ref{bridge14-normalized-rows}.
\end{checkpointcorollary}

\begin{proof}
At a place not above $M$, principal-level conditions on the
specified forms give maximal-level invariance.  Apply
Theorem~\ref{field15-main-spherical}.
The avatar of an algebraic Hecke character unramified at a
finite place is unramified there away from $\ell$, and
crystalline there above $\ell$, by the rank-one local
class-field compatibility.  Tensoring preserves these
properties.  The jump and duality assertions are
Corollary~\ref{bridge14-normalized-rows}.
\proofcode{, formal context}{\rangeref{New/Congruences/GaloisRepresentations/RowsFromEigensystems}{L268-L281}{RowsFromEigensystems},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

For the main rows of the datum, the character condition in the
corollary is the specified level condition on the normalizer:
here $\theta_j$ is the avatar of
$\mu_j^{-1}(x/\bar x)|x|^a$, whose tame part is supported on
the old chosen places and whose norm factor is trivial on
local units.  See
\Slink{New/Congruences/GaloisRepresentations/RowsFromEigensystems}{L268-L281}
{the actual main avatar and its tame part} and
\Slink{Lib/ClassField/Avatar/HeckeBaseChange}{L211-L218}
{unramifiedness away from that tame support}.
The general algebraic avatar formula can also contain a
splitting-character factor; that factor is unramified at
finite places by
\Slink{Lib/ClassField/Avatar/HeckeBaseChange}{L65-L67}
{the splitting-character calculation}.
The maximal-level assertion for the descended eigenform is
also explicit in
\Slink{New/Congruences/GaloisRepresentations/RowsFromEigensystems}{L506-L546}
{the chosen-level and unchosen-place invariance calculation}.

There are therefore no nonsplit places ramified in $E/E^+$
to check for the actual family.  The general caution after
Theorem~\ref{existence14-main-realization} concerns CM fields
without the root-of-unity condition.  The old level primes
and the auxiliary ramified characters still require the
separate finite-type comparisons considered next.

\subsection{Green representations, mixed types and their local parameters}
\label{green15-section}

The local compatibility needed for a main row can be obtained from
classical depth-zero local Langlands theory.  The argument applies to
every squarefree label at every chosen old level place.  A primitive
label is needed at one place to obtain the cuspidal global base change
of Theorem~\ref{existence14-main-realization}; primitiveness is not
required at the remaining places.  We keep the normalization of the
finite character, local reciprocity, and the coefficient-prime period
operator explicit.

\subsubsection*{The finite character and its local parameter}

Let $F$ be a finite extension of $\mathbb Q_p$, with residue field
$k=\mathbb F_q$, and put $K=\operatorname{GL}_n(\mathcal O_F)$.
Choose a faithful character
$T:\overline{k}^{\,\times}\longrightarrow\mathbb C^\times$.
For $x\in k_d^\times$, where $k_d=\mathbb F_{q^d}$, write
\[
 T(x)=\exp\!\left(\frac{2\pi i b}{q^d-1}\right),\qquad
 \theta_x(y)=T(y)^b\quad(y\in k_d^\times).
\]
This is the source's \texttt{thetaChar}, not the map
$y\mapsto T(xy)$; $b$ is well defined modulo $q^d-1$.
Local reciprocity $\operatorname{Art}_F$ sends a uniformizer to
geometric Frobenius.  For the unramified extension $F_d/F$,
write $\theta_x\circ\operatorname{Art}_{F_d}^{-1}$ on $I_F=I_{F_d}$
for the character obtained by reducing the unit part of the inverse
Artin map to $k_d^\times$.

\begin{checkpointlemma}[Identification of the finite Green character]
\label{green15-finite-identification}
Let $P\in k[X]$ be monic irreducible of degree $d$, with $P(0)\ne0$,
and let $x$ be a root in $k_d$.  The source's finite character
$\tau_P=\texttt{greenTau}(T,P)$ is the cuspidal
Deligne--Lusztig representation
$(-1)^{d-1}R_{k_d^\times}^{\theta_x}$.
In particular its parameter is $\theta_x$, with no inversion.
For a monic squarefree
\[
 c=\prod_{i=1}^a P_i,\qquad c(0)\ne0,\qquad
 \sum_i d_i=n,
\]
the finite Green representation $\tau_c$ is
\[
 \tau_c=
 \operatorname{Ind}_{\overline P}^{\operatorname{GL}_n(k)}
           \bigl(\tau_{P_1}\boxtimes\cdots\boxtimes\tau_{P_a}\bigr),
\]
where the finite unipotent radical acts trivially.  This induced
representation is irreducible.
\end{checkpointlemma}

\begin{proof}
The pairing $(x,y)\mapsto\theta_x(y)$ on $k_d^\times$ is a perfect
pairing: after choosing the generator sent by $T$ to
$\exp(2\pi i/(q^d-1))$, it is $(u,v)\mapsto
\exp(2\pi iuv/(q^d-1))$.  It commutes with $q$-power
Frobenius.  Hence $\theta_x$ has Frobenius orbit of length $d$.

We use the finite Green character theorem already used in the
label construction: $\tau_P$ is an irreducible cuspidal character,
and the Hall product over distinct irreducible factors is an
irreducible character.  To identify its convention, take a regular
elliptic element $y\in k_d^\times$, acting on $k_d$ as a $k$-vector
space.  Its invariant-subspace lattice consists of $0$ and $k_d$,
so the latter has M\"obius value $-1$.  In the definition
$C_\theta=(\beta_\theta\mu)*1$, the zero-space term contributes
zero and the full-space term contributes
$-\sum_{j=0}^{d-1}\theta_x(y^{q^j})$.  Multiplication by
$(-1)^d$, as in \texttt{greenTau}, therefore gives
\[
 \operatorname{tr}\tau_P(y)
       =(-1)^{d-1}\sum_{j=0}^{d-1}\theta_x(y^{q^j}).
\]
The regular elliptic character characterization of the finite
cuspidal representation identifies this with
$(-1)^{d-1}R_{k_d^\times}^{\theta_x}$.
The convention is that of \cite[proof of Proposition~2.4.1(i)]{eghlocal}.
Finally the Hall product used in \texttt{labelChar} is finite
parabolic induction, which gives the displayed expression for
$\tau_c$.  The squarefree Green character theorem gives its
irreducibility.  For $d=1$ the formula reads $\tau_{X-x}=\theta_x$,
so it also independently checks the absence of a contragredient.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\subsubsection*{Mixed types and their inertial parameters}

For a character \(\chi:k^\times\to\mathbb C^\times\), let \(x_\chi\)
be the unique element of \(k^\times\) with \(\theta_{x_\chi}=\chi\).
It corresponds to \src{Lib/LocalGL/Green/TauFunctions}{290}{charName}.
For \(\operatorname{GL}_N(F)\) we use the cohomological normalization
\(\operatorname{rec}^{\mathrm{coh}}(\pi)
=\operatorname{rec}_F(\pi\otimes|\det|^{(1-N)/2})\).

Let $c\in k[X]$ be monic and squarefree,
with $c(0)\ne0$ and degree $d\ge0$; $c=1$ is allowed.  Let
$\chi_1,\ldots,\chi_b:k^\times\to\mathbb C^\times$ correspond via \(T\) to
\(u_l=x_{\chi_l}\in k^\times\).
Assume that the $u_l$ are distinct and that $c(u_l)\ne0$.
Let $t_l>0$ and $N=d+\sum_l t_l>0$.  Blocks of size zero may
be deleted.  With $\overline P$ the finite parabolic of block sizes
$(d,t_1,\ldots,t_b)$, omitting a zero first block, put
\begin{equation}
 \kappa(c;\chi,t)=
 \operatorname{Ind}_{\overline P}^{\operatorname{GL}_N(k)}
 \left(\tau_c\boxtimes
              \boxtimes_{l=1}^b(\chi_l\circ\det_{t_l})\right).
 \label{mixed16-finite-formula}
\end{equation}
The unipotent radical acts trivially in this formula.  We also write
$\kappa(c;\chi,t)$ for its inflation to $K=\operatorname{GL}_N(\mathcal O_F)$.

\begin{checkpointlemma}[The compact projector for a mixed type]
\label{mixed16-compact}
The representation \eqref{mixed16-finite-formula} is irreducible.
Write $c=\prod_i P_i$, with the $P_i$ distinct irreducible of
degrees $d_i$.  Let $J_0\subset K$ be the parahoric with quotient
\[
 \prod_i\operatorname{GL}_{d_i}(k)
       \times\prod_l(k^\times)^{t_l},
 \qquad
 \lambda_0=\boxtimes_i\tau_{P_i}
       \boxtimes\boxtimes_l\chi_l^{\boxtimes t_l}.
\]
The compact Hecke algebra is
\[
 \mathcal H(K,J_0,\lambda_0)
       \simeq\bigotimes_l\mathcal H(S_{t_l},q).
\]
Under the standard determinant-twist normalization on the
equal-character factors, the product of their spherical idempotents
has image $\kappa(c;\chi,t)$ in
$\operatorname{Ind}_{J_0}^{K}\lambda_0$.
\end{checkpointlemma}

\begin{proof}
By Lemma~\ref{green15-finite-identification} and induction in
stages, the first factor in \eqref{mixed16-finite-formula} can be
refined into the individual cuspidal factors $\tau_{P_i}$.
Their finite cuspidal supports are distinct, and a factor of degree
one agrees with $\chi_l$ exactly when $P_i=X-u_l$, which has
been excluded.

Here is the finite Mackey calculation needed for both assertions.
Double cosets of two block parabolics are described by matrices of
nonnegative integers with the prescribed row and column sums.
If a cuspidal block of degree $d_i$ is split between two nonzero
parts, taking invariants under the corresponding unipotent subgroup
gives a proper Jacquet module of $\tau_{P_i}$, hence zero.  Thus a
cuspidal block can intertwine only an entire block carrying the same
cuspidal representation.  Distinctness of the $P_i$ fixes every such
block.  On the remaining one-dimensional slots, restriction to the
diagonal torus allows exactly the permutations of equal characters.
Consequently the nonzero compact intertwining double cosets for
$(J_0,\lambda_0)$ are indexed by $\prod_l S_{t_l}$, and each
intertwining space has dimension one.  Multiplication within a
character block is the ordinary finite Iwahori multiplication after
tensoring by $\chi_l\circ\det$; the other blocks are unchanged.
This proves the displayed Hecke-algebra formula, including its
parameter $q$ rather than a parameter from a higher-degree block.

If the equal-character slots are first grouped into the factors
$\operatorname{GL}_{t_l}(k)$ and given the determinant
representation, the same calculation leaves only the identity
double coset.  The endomorphism algebra of the resulting finite
induction is therefore one-dimensional.  Characteristic-zero
semisimplicity proves irreducibility of
$\kappa(c;\chi,t)$.

Finally, the spherical projector on the $l$th character block is
\[
       e_l=\frac{\sum_{w\in S_{t_l}}T_w}
                       {\sum_{w\in S_{t_l}}q^{\ell(w)}}.
\]
Normalize the Iwahori subgroup of this block to have mass one.
After the twist by \(\chi_l\circ\det\), the simple generators satisfy
\((T_a+1)(T_a-q)=0\). The double coset of \(w\) has volume
\(q^{\ell(w)}\), so \(e_l\) is the normalized determinant-character
average on the full block. This also fixes the normalization under
the covering Hecke maps: a support-preserving map sends \(T_a\) to
\(cT_a\), and the quadratic relation forces \(c=1\). The idempotent
therefore selects \(\chi_l\circ\det\) with its stated character.
The product over \(l\) acts identically on the cuspidal factors, so
induction in stages gives \eqref{mixed16-finite-formula}.
\proofcode{, formal context}{\rangeref{Lib/GaloisRep/LocalGlobal/LocalFormTypes}{L239-L249}{LocalFormTypes},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[A mixed type determines inertia and zero monodromy]
\label{mixed16-llc}
Let $\pi$ be an irreducible smooth admissible representation of
$\operatorname{GL}_N(F)$ containing $\kappa(c;\chi,t)$.
For a root $x_i$ of each irreducible factor $P_i$ of $c$, define
\[
 \tau(c;\chi,t)=
 \left(\bigoplus_i\bigoplus_{j=0}^{d_i-1}
       \theta_{x_i^{q^j}}\circ\operatorname{Art}_{F_{d_i}}^{-1}
 \right)
       \oplus\bigoplus_l
          (\chi_l\circ\operatorname{Art}_F^{-1})^{\oplus t_l},
\]
as a representation of inertia.  Then
\[
 \operatorname{rec}^{\mathrm{coh}}(\pi)|_{I_F}
       \simeq\tau(c;\chi,t),\qquad N_{\operatorname{rec}(\pi)}=0.
\]
Moreover $\kappa(c;\chi,t)$ occurs in $\pi|_K$ with multiplicity
one.  The conclusion requires no genericity assumption on $\pi$.
\end{checkpointtheorem}

\begin{proof}
First consider a single cuspidal factor attached to an irreducible
\(P_i\) of degree \(d_i\). By Lemma~\ref{green15-finite-identification}
its finite type has parameter \(\theta_{x_i}\).
Proposition~2.4.1(i) of \cite{eghlocal} identifies its inertial
parameter, for geometric reciprocity, with the \(d_i\) conjugates
of \(\theta_{x_i}\circ\operatorname{Art}_{F_{d_i}}^{-1}\) and gives
zero monodromy. The rectifying character in the induced Weil
representation is unramified. Thus the character has the indicated
direction on inertia.

For the full parahoric \((J_0,\lambda_0)\) in
Lemma~\ref{mixed16-compact}, the level-zero cover theorem
\cite[Lemma~3.6 and Theorem~4.8]{morriszero} identifies its
Bernstein component. Its cuspidal support lies on the Levi
\[
    \prod_i\operatorname{GL}_{d_i}(F)
           \times\prod_l\operatorname{GL}_1(F)^{t_l}.
\]
The first factors have the primitive inertial parameters just
computed. The remaining factors are the \(t_l\) copies of
\(\chi_l\circ\operatorname{Art}_F^{-1}\). Two finite cuspidal
characters give the same inertial orbit only when their label roots
are Frobenius conjugate, by the perfect pairing in
Lemma~\ref{green15-finite-identification}. Thus the only repeated
inertial classes occur within the specified determinant blocks.

Dat's construction \cite[Theorem~4.1 and \S4.2]{datcentre}
takes the spherical idempotent on each repeated block and the
identity on the single cuspidal factors. Its image in
\(\operatorname{Ind}_{J_0}^K\lambda_0\) is the compact type
\(\sigma(\tau(c;\chi,t))\) associated to zero monodromy
\cite[\S3.6]{ceggpslocal}. The compact calculation in
Lemma~\ref{mixed16-compact} identifies this image with
\(\kappa(c;\chi,t)\). By \cite[Theorem~3.7]{ceggpslocal} an
irreducible smooth representation contains this type precisely
when it has inertial parameter \(\tau(c;\chi,t)\) and zero
monodromy, and then the multiplicity is one. The unramified
twist in \(\operatorname{rec}^{\mathrm{coh}}\) leaves both
assertions unchanged.
\proofcode{, formal context}{The local type theorem treats the squarefree and
determinant blocks together. The product label in Lean is given in
\rangeref{Lib/GaloisRep/LocalGlobal/LocalFormTypes}{L239-L249}{LocalFormTypes}
and \src{Lib/GaloisRep/LocalGlobal/LocalFormTypes}{284}{HasParahoricType.hasProductLabel}}
\end{proof}

\begin{checkpointtheorem}[Local parameter for every squarefree label]
\label{green15-squarefree-llc}
Let $\pi$ be an irreducible smooth admissible complex
representation of $\operatorname{GL}_n(F)$.  Suppose
$\operatorname{Hom}_K(\tau_c,\pi)\ne0$ for the inflation of a
squarefree label $c$ as above.  Choose a root $x_i$ of each $P_i$.
Then
\begin{equation}
 \left.\operatorname{rec}_F(\pi)\right|_{I_F}
 \simeq
 \bigoplus_{i=1}^a\ \bigoplus_{j=0}^{d_i-1}
       \theta_{x_i^{q^j}}\circ\operatorname{Art}_{F_{d_i}}^{-1},
 \qquad N=0.                                      \label{eq:local-g15-1}
\end{equation}
In particular wild inertia acts trivially, all the displayed
inertia characters are distinct, and the inertia representation
is finite.  The statement is unchanged by an unramified twist
of $\pi$, including the normalization
$\pi\otimes|\det|^{(1-n)/2}$.
\end{checkpointtheorem}

\begin{proof}
Take no determinant blocks in Theorem~\ref{mixed16-llc}.
Then \(\kappa(c;\chi,t)=\tau_c\), and the inertial parameter is the
displayed sum. Its characters are distinct because the factors of
\(c\) have disjoint Frobenius orbits. Each is tame and of finite order.
\proofcode{, formal context}{\rangeref{Lib/GaloisRep/LocalGlobal/LocalFormTypes}{L239-L249}{LocalFormTypes}}
\end{proof}

\subsubsection*{Exact comparison with the label polynomial}

\begin{checkpointlemma}[The positive tame exponent gives the label roots]
\label{green15-tame-polynomial}
Let $c$ be a squarefree degree-$n$ label, let $f$ be a positive
multiple of every irreducible-factor degree of $c$, and set
$m=q^f-1$.  For $s\in I_F$, choose $z$ with $z^m=\varpi$ and
put
\[
 t_f(s)=\overline{s(z)/z}\in k_f^\times,\qquad
 T(t_f(s))=\exp(2\pi ia/m).
\]
The value of $a$ modulo $m$ is the source's tame exponent.
For the parameter in \eqref{eq:local-g15-1}, its characteristic polynomial
at $s$ is
\begin{equation}
 Q_{c,s}(X)=
     \prod_{\substack{x\in\overline k\\c(x)=0}}
                     (X-T(x)^a).                 \label{eq:local-g15-2}
\end{equation}
The product has degree $n$.  The same formula after applying
$\iota_\ell$ holds over $\overline{\mathbb Q}_\ell$.
In particular one may take $f=n!$.
\end{checkpointlemma}

\begin{proof}
Fix a root $x\in k_d^\times$ of a factor of $c$, put
$h=m/(q^d-1)$ and $z_d=z^h$, and observe
\[
 z_d^{q^d-1}=\varpi,\qquad
 t_d(s)=t_f(s)^h.
\]
For geometric Artin reciprocity over $F_d$, the reduction of the
unit corresponding to $s$ is $t_d(s)$.
The sign can be checked by the tame norm-residue formula:
arithmetic reciprocity applied to a unit $u$ sends
$\varpi^{1/(q^d-1)}$ to a multiple with reduction $\bar u^{-1}$;
inverting reciprocity changes this to $\bar u$.
Equivalently this follows by skew symmetry of the norm-residue
symbol and the arithmetic Frobenius action on a root of a unit.
See, for example,
\href{https://www.math.ucla.edu/~sharifi/notes/algnum-ch09.html}
{Sharifi, \emph{Algebraic Number Theory},
\S9.3, Theorem~9.3.8}, with the two reciprocity conventions
distinguished as above.

Write $T(x)=\exp(2\pi ib/(q^d-1))$.  Direct calculation gives
\[
 \theta_x(t_d(s))
   =T(t_f(s))^{hb}
   =\exp\!\left(\frac{2\pi iab}{q^d-1}\right)
   =T(x)^a.
\]
Apply this to all $x_i^{q^j}$.  Their union is precisely the root
set of $c$, yielding \eqref{eq:local-g15-2}.
Changing the root $z$ does not change its inertia ratio, since
prime-to-$p$ roots of unity lie in the maximal unramified
extension.  Changing the residue embedding over $k$ permutes
the roots by Frobenius; the product is unchanged.  Every degree
$d$ with $1\le d\le n$ divides $n!$.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

The finite projector introduces no second inversion.  Its
coefficient is
\[
 \frac{\dim\tau_c}{|\operatorname{GL}_n(k)|}
               \overline{\operatorname{tr}\tau_c(g)},
\]
which is the ordinary central projector onto $\tau_c$ in a
left representation of the finite group.  Thus a nonzero projector for one label (\texttt{labelIdem} in Lean)
or for a tuple selects the stated type. In rank one
\(\tau_{X-x_\chi}=\chi\circ\det\).

\subsubsection*{The actual main rows at every coefficient prime}

\begin{checkpointtheorem}[All chosen old main types are realized]
\label{green15-main-local}
Let $b$ be one of the good eigensystems in the definite terminal
main space $W_m$ treated in
Theorem~\ref{existence14-main-realization}.
Choose a nonzero full tuple projection with labels $c_w$ at the
chosen old level places, and choose the automorphic constituent
from that projected space.  Let $R_{b,\ell}$ be the resulting
raw representation.  At every such chosen split place $w$,
write $F=E_w$, $q=|k_w|$ and $n=\deg c_w$.
Then $\operatorname{WD}(R_{b,\ell}|_{G_F})$ has $N=0$
and the tame inertia representation \eqref{eq:local-g15-1} for $c_w$.

For $w\nmid\ell$, the actual restriction $R_{b,\ell}|_{I_F}$
is finite and tame, with characteristic polynomial
$\iota_\ell Q_{c_w,s}$ for every $s\in I_F$.
For $w\mid\ell$, the restriction is potentially crystalline,
and the covariant potentially crystalline descent operator
$\beta_{s,0}$ satisfies
\begin{equation}
             \iota_\ell Q_{c_w,s}(\beta_{s,0})=0
             \qquad(s\in I_F).                   \label{eq:local-g15-3}
\end{equation}
Consequently the source's \texttt{IsFiniteTypeAt} and
\texttt{IsLabelledAt}, with
$\texttt{PolyKillsAt}$ and $f=n!$, hold at all these places.
\end{checkpointtheorem}

\begin{proof}
The commuting finite projectors preserve the Hecke eigensystem.
A nonzero component of their common image in an irreducible
automorphic constituent retains every chosen type.
There is a primitive label at a split place. The base change in
Theorem~\ref{existence14-main-realization} is therefore cuspidal,
cohomological and conjugate self-dual. Denote it by \(\Pi\).
Labesse's split-place compatibility identifies
$\Pi_w$ with the relevant local constituent, including its
finite $K$-type.  Theorem~\ref{green15-squarefree-llc}
therefore applies at every chosen $w$, even when $c_w$ is
reducible.  Its conclusion survives the unramified local
normalization $|\det|^{(1-n)/2}$.

Equation~\eqref{eq:cuspidal-local-global} now gives \(N=0\)
and the inertia representation \eqref{eq:local-g15-1} of this
type at every chosen \(w\).

Away from $\ell$, the relation between a Galois representation
and its Weil--Deligne parameter is
$R(s)=r(s)\exp(t_\ell(s)N)$ on inertia; with $N=0$ it is $r(s)$.
This proves the actual finite tame inertia and \eqref{eq:local-g15-2}, hence
the annihilating relation by Cayley--Hamilton.
At $\ell$, potentially semistable with $N=0$ means potentially
crystalline.  We use the covariant period space
\[
 D_{\mathrm{pcris}}(V)=
   \bigcup_{L/F\ \mathrm{finite}}
                    (B_{\mathrm{cris}}\otimes_{\mathbb Q_\ell}V)^{G_L}.
\]
On inertia its descent action is the diagonal action of $s$,
not the action on a dual Hom-space.  The source uses the same
space with $B_{\max}$ and extends its action linearly over the
period ring.  In particular, for $d\in D_{\mathrm{pcris}}(V)$,
\[
 \beta_{s,0}(d)=(s\otimes R_{b,\ell}(s))d.
\]
This is precisely the covariant Weil--Deligne inertia action.
The usual $B_{\mathrm{cris}}$--$B_{\max}$ crystalline comparison,
already used in the period construction, identifies these
finite-dimensional period modules and their descent actions.
Thus \eqref{eq:local-g15-2} annihilates the period module and, since its
periods span after extension of scalars, also its
$B_{\max}$-linear extension.  This proves \eqref{eq:local-g15-3}.
The construction is functorial in the local embedding, so the
same identity holds for every local datum in
\texttt{PolyKillsAt}.  For an inertia element its Weil-pair
exponent is zero, as required.

The conclusion also applies to any previously chosen continuous
semisimple representation attached to this same eigensystem $b$.
The next-to-leading Hecke coefficient and the attachment limits
give equality of traces at every Galois element, by
Lemma~\ref{attachment14-pass-limits}.
Lemma~\ref{attachment14-trace-determines} then identifies it
with the full-tuple-selected representation.  All the local
properties above are invariant under this isomorphism.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist},
\src{Lib/GaloisRep/LocalGlobal/IwahoriCompatibility}{452}{GaloisRep.Attached.local_global_of_eigencharacter}.
Lean obtains the finite-type conditions from the Hecke eigencharacter.
Here full local--global compatibility identifies the characteristic-zero
inertial type on the Weil--Deligne parameter}
\end{proof}

At $w\mid\ell$ this theorem concerns finite inertia on the
period module.  The original $\ell$-adic representation can
have infinite inertia, already for a nonzero cyclotomic twist.
The distinction is built into \texttt{PolyKillsAt}; replacing
the period operator by the original matrix would be incorrect.

The conjugate old places are covered as well.  The conjugate
trace identity and Lemma~\ref{attachment14-trace-determines}
give the usual conjugate-dual isomorphism with its cyclotomic
twist.  That twist is unramified on actual inertia away from
$\ell$ and has trivial Weil--Deligne inertia at $\ell$.
Consequently the polynomial for $s$ at $w$ also annihilates
the operator for $c s^{-1}c^{-1}$ at $\overline w$, since
duality and inversion cancel.  The same argument applies
after the main-row twist below, using its normalized duality.

\begin{checkpointcorollary}[The normalizing twist gives exactly the scaled label]
\label{green15-normalized-local}
Write $\mu=O.\mathrm{u1Char}$ and let $a$ satisfy
$\operatorname{rank}(W)-O.\operatorname{rankDiff}=2a$.
The main-row normalizing character is
\[
 \theta=(O.\mathrm{hasWeight}^{-1}.\mathrm{toAlgebraic}(0,a))
                   .\mathrm{avatar},
 \qquad
 x\longmapsto\mu^{-1}(x/\overline x)|x|^a
\]
on the Hecke-character side, as in
\nolinkurl{IsRepOfType.isMainSummandLike_twistByChar}.
At a chosen old place its tame residue-field character is
$\xi_w=(O.\mathrm{tamePart}(w))^{-1}$.
Put \(u_w=x_{\xi_w}\in k_w^\times\) for the chosen character \(T\).
The main representation $\theta\otimes R_{b,\ell}$ has the preceding local
properties with
\[
 c_w^{\mathrm{norm}}(X)
     =u_w^n c_w(X/u_w)
     =\operatorname{scaleRoots}(c_w,u_w),
\]
which is exactly \texttt{scaledTypePoly}.
Its polynomial at a tame exponent $a$ is
\begin{equation}
 \prod_{c_w(x)=0}
     \left(X-\iota_\ell T(u_wx)^a\right).
                                                        \label{eq:local-g15-4}
\end{equation}
\end{checkpointcorollary}

\begin{proof}
The rank-one local reciprocity formula gives this avatar's
inertial character as
$\xi_w\circ\operatorname{Art}_{F}^{-1}$.
At the coefficient prime this statement is about its
Weil--Deligne inertial character: the algebraic part of the
avatar is crystalline and contributes no descent inertia.
Here the old primes split completely, so locally this is
also the elementary decomposition into a finite tame
character, an unramified character and an integral power
of the cyclotomic character.  Lemma~\ref{green15-tame-polynomial}
in degree one gives its value
$\iota_\ell T(u_w)^a$.  Tensoring with this line multiplies
each old eigenvalue by that scalar, giving \eqref{eq:local-g15-4}.
Multiplication by $u_w\ne0$ preserves squarefreeness and
degree.  The definition of \texttt{scaledTypePoly} uses
\(x_{\xi_w}\), so there is no additional
inverse.
\proofcode{}{\rangeref{New/Congruences/GaloisRepresentations/RowsFromEigensystems}{L268}{RowsFromEigensystems}}
\end{proof}

This main-row character $\theta$ is different from
\texttt{New.Selmer.normalizingAvatar} on a lifted descent
pair.  The latter is constructed from the inverse of
\texttt{charW} with arguments $(-\operatorname{rank}(W),0)$
and is unramified away from the coefficient prime; it is
not the character causing the old main-label root scaling.

\begin{checkpointcorollary}[Inertia and tame period types of the distinguished summands]
\label{green15-activation}
For the good main rows just constructed, the local label
hypotheses at all old chosen places in
Theorem~\ref{matrix13-selected-types} and
Corollary~\ref{tame13-common-chart} are satisfied for these main
representations.
In particular, at a primitive slot above a level prime
different from $\ell$, the integral matrix-span and scalar
exclusion results of \S\ref{matrix13-section} apply to every
stable coefficient lattice after the finite coefficient extension
specified there.
At a level prime $p=\ell$ with $n<p$, the normalized main
representation becomes crystalline over the explicit tame
extension
\begin{equation}
 \mathbb Q_{p^{\,n!}}\bigl(p^{1/e_n}\bigr),\qquad
 e_n=\operatorname{lcm}_{1\le d\le n}(p^d-1)
       \le p^{n^2}.
                                                        \label{eq:local-g15-5}
\end{equation}
Thus the old-level period polynomial degrees and common tame
extension required by \S\ref{tame13-section} are available for
these actual main rows.
\end{checkpointcorollary}

\begin{proof}
At every old chosen place the local field is $\mathbb Q_p$.
A root of the scaled label has degree at most $n$ over
$\mathbb F_p$, so its multiplicative order divides $p^d-1$
for some \(1\le d\le n\). Formula \eqref{eq:local-g15-4} gives the annihilating
polynomials with these roots. At primitive slots we also use the
unit separation and cyclic Frobenius under the numerical and
prime-selection hypotheses of the local construction.

For $p=\ell$, wild descent inertia is trivial and tame
descent inertia has exponent dividing $e_n$.
Since $n<p$, both $e_n$ and $n!$ are prime to $p$, and every
$d\le n$ divides $n!$, so $e_n\mid p^{n!}-1$.
Lemma~\ref{cryst8-tame-extension} kills this finite inertia
over \eqref{eq:local-g15-5}.  With $N=0$, trivial descent inertia implies
crystallinity over that extension.
The elementary estimate
$e_n\le\prod_{d=1}^n(p^d-1)<p^{n(n+1)/2}\le p^{n^2}$
gives the stated size bound.
Away from $\ell$, the annihilating identities on a stable
lattice follow from those on its fraction-field vector
space by injectivity.  No integrality of a diagonalizing
basis is assumed.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

For the higher-rank ambient eigensystems the finite type is the mixed
type of Theorem~\ref{mixed16-llc}. Their global realization is given
in Theorem~\ref{ambient16-existence}.

\subsection{The auxiliary parahoric type and its Frobenius operator}
\label{parahoric15-section}

The preceding quadratic relation uses the action of finite inertia.
At an auxiliary place the local type has only determinant blocks.
When the ramified block has dimension one, its Frobenius eigenvalue
is also determined by a Hecke operator.

Let \(F\) be a nonarchimedean local field of characteristic zero, with
ring of integers \(\mathcal O_F\), residue field \(k\) of order \(q\),
and uniformizer \(\varpi\).  Put \(G=\operatorname{GL}_N(F)\),
\(K=\operatorname{GL}_N(\mathcal O_F)\), and let \(I\subset K\) be the
standard Iwahori.  We use an algebraically closed coefficient field
\(C\) of characteristic zero for the local representation-theoretic
arguments, taking \(C=\mathbf C\) for local Langlands and transporting
the resulting identities through the chosen coefficient isomorphism
when necessary.  We use geometric reciprocity:
\(\operatorname{Art}_F(\varpi)\) is geometric Frobenius.  The Galois
normalization is
\[
 \operatorname{rec}^{\mathrm{coh}}(\pi)
   =\operatorname{rec}_F
       \bigl(\pi\otimes |\det|^{(1-N)/2}\bigr).
\]
The unramified twist in this formula changes Frobenius eigenvalues but
changes neither the inertial characters nor the monodromy operator.

\begin{checkpointlemma}[The finite determinant-block representation]
\label{parahoric15-finite-type}
Let \(\chi_1,\ldots,\chi_s:k^\times\to C^\times\) be pairwise distinct,
and let \(n_i>0\), with \(\sum_i n_i=N\).  Let \(P\subset
\operatorname{GL}_N(k)\) be the standard parabolic with Levi
\(\prod_i\operatorname{GL}_{n_i}(k)\).  Define
\[
 \lambda(p)=\prod_i\chi_i(\det p_i),\qquad
 \kappa=\operatorname{Ind}_{P}^{\operatorname{GL}_N(k)}\lambda,
\]
where \(p_i\) are the diagonal blocks and \(\lambda\) is trivial on
the unipotent radical.  Then \(\kappa\) is irreducible.  If
\(J\subset K\) is the inverse image of \(P\), then the inflation of
\(\kappa\) is \(\operatorname{Ind}_J^K\lambda\).
\end{checkpointlemma}

\begin{proof}
Apply Lemma~\ref{mixed16-compact} with \(c=1\) and \(t_i=n_i\).
This gives the claimed irreducibility. Inflation gives
\(\operatorname{Ind}_J^K\lambda\), since reduction identifies the
two coset spaces and \(\lambda\) factors through \(P\).
\proofcode{, formal context}{\src{Lib/GaloisRep/LocalGlobal/LocalFormTypes}{284}{HasParahoricType.hasProductLabel}}
\end{proof}

\begin{checkpointlemma}[The compact spherical idempotent is the parahoric average]
\label{parahoric15-compact-idempotent}
In the setting of Lemma~\ref{parahoric15-finite-type}, let
\(\chi=\lambda|_I\).  The compact Hecke algebra
\(\mathcal H(K,I,\chi)\) is the tensor product of the finite
Iwahori--Hecke algebras of \(S_{n_i}\), with parameter \(q\).
Under this identification its spherical idempotent is the normalized
\(\lambda\)-average over \(J\).  Its image in
\(\operatorname{Ind}_I^K\chi\) is
\(\operatorname{Ind}_J^K\lambda\).
\end{checkpointlemma}

\begin{proof}
With \(c=1\), \(J_0=I\) in Lemma~\ref{mixed16-compact}.
The product of its spherical idempotents averages over \(J\)
with character \(\lambda\). Its image is
\(\kappa(1;\chi,n)=\operatorname{Ind}_J^K\lambda\).
\proofcode{, formal context}{\rangeref{Lib/GaloisRep/LocalGlobal/LocalFormTypes}{L239-L249}{LocalFormTypes}}
\end{proof}

\begin{checkpointlemma}[The repeated tame-block type forces zero monodromy]
\label{parahoric15-zero-monodromy}
Let \(\pi\) be an irreducible smooth representation of \(G\), and
suppose
\[
             \operatorname{Hom}_J(\lambda,\pi)\ne0
\]
for the pairwise distinct block characters above.  Regard each
\(\chi_i\) as a tame character of \(I_F\) via geometric local
reciprocity.  Then
\[
 \operatorname{rec}^{\mathrm{coh}}(\pi)|_{I_F}
       \simeq\bigoplus_i\chi_i^{\oplus n_i},
       \qquad N_{\operatorname{rec}(\pi)}=0.
\]
Moreover \(\operatorname{Hom}_J(\lambda,\pi)\) has dimension one.
\end{checkpointlemma}

\begin{proof}
By compact Frobenius reciprocity,
\(\operatorname{Hom}_J(\lambda,\pi)=
\operatorname{Hom}_K(\kappa(1;\chi,n),\pi)\).
Theorem~\ref{mixed16-llc} with \(c=1\) gives the asserted inertia,
zero monodromy and multiplicity one.
\proofcode{, formal context}{\src{Lib/GaloisRep/LocalGlobal/LocalFormTypes}{284}{HasParahoricType.hasProductLabel}}
\end{proof}

\paragraph{The character-separation condition is essential.}
If two equal characters are kept as separate blocks, the preceding
parahoric average is not the spherical idempotent for their combined
block.  For example, with \(N=2\), the trivial character of the
Iwahori occurs in the Steinberg representation, whose monodromy is
nonzero.  In the actual auxiliary application the two characters are
\(1\) and \(\vartheta_w^{-1}\), and
\(\vartheta_w\ne1\) at \(w\in Q\).  This is exactly the
\nolinkurl{tamePart_ne_one} check in
\texttt{RowsAndColumnsFromLabels.lean}; the repeated copies within
each of these two distinct blocks cause no problem.

\begin{checkpointlemma}[Inertia at auxiliary places by local compatibility]
\label{parahoric15-actual-inertia}
Let \(w\nmid\ell\) be an auxiliary split place.  Suppose the local
automorphic representation has the determinant-block type of ranks
\(t,r\) with characters \(1,\vartheta_w^{-1}\), where
\(\vartheta_w\ne1\).  Suppose an actual continuous Galois
representation \(R\) is supplied, together with local--global
compatibility
\[
 \operatorname{WD}(R|_{G_{F}})^{F\text{-}\mathrm{ss}}
       \simeq\iota\operatorname{rec}^{\mathrm{coh}}(\pi_w).
\]
Then \(R(I_F)\) is finite and
\[
 R|_{I_F}\simeq 1^{\oplus t}\oplus a^{\oplus r},
 \qquad a=\iota(\vartheta_w^{-1}\circ\operatorname{Art}_F^{-1}).
\]
In particular \((R(g)-a(g)I)(R(g)-I)=0\) on every stable
integral lattice for every \(g\in I_F\).
\end{checkpointlemma}

\begin{proof}
Lemma~\ref{parahoric15-zero-monodromy} makes the automorphic
monodromy zero.  Frobenius semisimplification preserves the monodromy
operator, so the compatibility statement makes the Galois monodromy
zero as well.  In the construction of the Weil--Deligne representation,
the actual inertia action is the product of the finite smooth action
and \(\exp(t_\ell(g)N)\).  The exponential is now one.  Thus actual
inertia is finite and has the stated character decomposition, not only
the stated semisimplification.  The two-character quadratic follows
on the rational space, and then on every stable lattice by the
injectivity of its endomorphism ring into its rationalization.

If only a monodromy-domination version of local compatibility is
available, the same argument applies once its direction is verified:
the Galois monodromy must be dominated by the zero automorphic
monodromy.  Ordinary semisimplified Weil compatibility alone does not
suffice.  Nor does this lemma construct the supplied global \(R\).
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[Frobenius on the ramified line and its Hecke normalization]
\label{parahoric15-line-hecke}
Assume \(N\ge2\) and that the residue characteristic of \(F\) is
different from \(\ell\).  Take block sizes \(1,N-1\) and characters
\(\chi,1\), with \(\chi\ne1\).  Let \(\pi\) contain the
corresponding \(J\)-character, and let \(R\) satisfy the full local
compatibility in Lemma~\ref{parahoric15-actual-inertia}.  Put
\[
 D=\operatorname{diag}(\varpi,1,\ldots,1),\qquad
 U=[I_1DI_1],
\]
where \(I_1\) is the pro-\(p\) Iwahori and \(U\) is the
unnormalized right-coset sum, whose degree is \(q^{N-1}\).
Then \(U\) preserves \(\pi^{J,\lambda}\) and acts there by a
scalar \(\alpha\).  Choose \(s\in W_F\) whose image in
\(W_F^{\mathrm{ab}}\) is \(\operatorname{Art}_F(\varpi)\).
If \(\tau\in I_F\) satisfies \(\chi(\tau)\ne1\), then
\[
 (R(s)-\iota\alpha I)(R(\tau)-I)=0.
\]
Here the scalar is the Frobenius eigenvalue of the ramified line in
the cohomological normalization.  More precisely, if the character
on the \(\operatorname{GL}_1\) factor of the normalized inducing
datum is \(\eta_0\), then
\[
                   \alpha=q^{(N-1)/2}\eta_0(\varpi).
\]
\end{checkpointlemma}

\begin{proof}
The parahoric subspace is one-dimensional by
Lemma~\ref{parahoric15-zero-monodromy}.  The operator \(U\)
preserves it: the Iwahori torus character is preserved, and its finite
Hecke generators within the last \(N-1\) coordinates commute with
\(D\).  These generators impose exactly the parahoric spherical
condition from Lemma~\ref{parahoric15-compact-idempotent}.

We check the scalar, including the factor of \(q\).  The cosets
of \(I_1DI_1/I_1\) are represented by
\(u(b)D\), where \(b\in k^{N-1}\) and \(u(b)\) has \(b\)
in the rest of its first row.  On a regular principal series in this
Bernstein component choose a nonzero Jacquet eigenfunctional
\(l\) that does not kill its parahoric vector \(y\).  The Jacquet
isomorphism for the tame Iwahori type guarantees such a choice when
the torus characters are distinct; the unique ramified slot has
character \(\eta_0\).  Since \(l\) kills the upper unipotent action,
\[
 \begin{split}
 l(Uy)&=q^{N-1}l(\pi(D)y)\\
      &=q^{N-1}\delta_B(D)^{1/2}\eta_0(\varpi)l(y)
        =q^{(N-1)/2}\eta_0(\varpi)l(y).
 \end{split}
\]
This proves the claimed scalar on the regular principal-series
parameters.  The Hecke algebra for \((J,\lambda)\) is the Bernstein
center by Dat's construction above.  It is the Laurent polynomial
algebra on the inducing parameters, invariant under
\(S_{N-1}\) on the unramified block.  Both the scalar of \(U\)
and the displayed \(\operatorname{GL}_1\) coordinate are regular
functions on that torus quotient.  The regular principal-series
parameters form a Zariski dense open subset, so the formula holds at
every central character, including reducible inducing parameters.
This density step avoids assuming that every Jacquet module is
semisimple.

The cohomological twist multiplies the \(\operatorname{GL}_1\)
Weil character by \(|\cdot|^{(1-N)/2}\), hence evaluates at
\(\varpi\) to the same \(q^{(N-1)/2}\eta_0(\varpi)=\alpha\).
By Lemma~\ref{parahoric15-actual-inertia}, the ramified inertia
eigenspace has dimension one and the complementary inertia action is
trivial.  Frobenius preserves this line, because a character from
\(k^\times\) is invariant under the \(q\)-power action.
Frobenius semisimplification does not change the action on a
one-dimensional invariant subspace.  Thus \(R(s)\) acts there by
\(\iota\alpha\).  Since \(\chi(\tau)\ne1\), this line is
exactly \(\operatorname{im}(R(\tau)-I)\), proving the matrix identity.
The one-dimensional character factors through abelianization, so
the assertion is independent of the chosen lift of that Artin class.
The Jacquet convention used here is the normalized/unnormalized
comparison in Roche, \S9, especially Theorem~9.2 and Remark~7.8.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\paragraph{Why a higher-dimensional ramified block is different.}
For a type \(1^{\oplus t}\oplus a^{\oplus r}\) with \(r>1\),
the \(a\)-isotypic subspace can have several Frobenius eigenvalues.
For example, choose distinct unramified characters \(\eta_1,\eta_2\)
and a ramified tame \(a\); the zero-monodromy parameter
\(1\oplus a\eta_1\oplus a\eta_2\) has precisely the
\((1,2)\) determinant-block type, but Frobenius is not scalar on
the ramified block when \(\eta_1(\varpi)\ne\eta_2(\varpi)\).
Thus the quadratic inertia relation is valid for general \(r\),
whereas the single Hecke scalar just proved concerns the line
parahoric.  This distinction is also present in the source.

\begin{checkpointlemma}[A Vandermonde proof using only annihilating polynomials]
\label{parahoric15-vandermonde}
Let \(F_0,T\in\operatorname{End}_C(V)\) commute, where
\(C\) is a field, and let \(N\ge1\).  Choose nonzero
\(\zeta,\alpha_0,\ldots,\alpha_{N-1}\in C\).  Assume
\[
 (T-I)(T-\zeta I)=0,
\]
and, for \(b=0,\ldots,N-1\), assume
\[
 \left((X-\alpha_0\zeta^b)
                   \prod_{i=1}^{N-1}(X-\alpha_i)\right)(F_0T^b)=0.
\]
If \(1,\zeta,\ldots,\zeta^{N-1}\) are pairwise distinct, then
\[
                     (F_0-\alpha_0I)(T-I)=0.
\]
In particular the hypothesis \(\zeta^{N!}\ne1\) used in the source
is sufficient.  It is stronger than the distinct-powers condition
actually needed here.
\end{checkpointlemma}

\begin{proof}
On \(\operatorname{im}(T-I)\), the quadratic relation gives \(T=\zeta I\).
Restrict the given annihilating identities to this invariant subspace
and cancel the nonzero scalar \(\zeta^b\). The polynomial
\[
 t\longmapsto\prod_{i=1}^{N-1}(tF_0-\alpha_iI)
              (F_0-\alpha_0I)\big|_{\operatorname{im}(T-I)}
\]
has degree at most \(N-1\) and vanishes at the \(N\) distinct points
\(1,\zeta,\ldots,\zeta^{N-1}\). Its constant term is
\(\prod_{i=1}^{N-1}(-\alpha_i)(F_0-\alpha_0I)|_{\operatorname{im}(T-I)}\).
The product is nonzero, also for \(N=1\). If two of the points
coincided, the order of \(\zeta\) would divide some \(j\) with
\(1\le j<N\), hence would divide \(N!\).
\proofcode{}{Lean derives distinctness from the factorial hypothesis in \src{Lib/GaloisRep/LocalGlobal/IwahoriCompatibility}{612}{mul_sub_one_eq_smul_sub_one}. Here distinctness is assumed in the polynomial argument}
\end{proof}

\begin{checkpointlemma}[From separating exponent functionals to the trace action]
\label{parahoric15-trace-action}
Let \(\mathcal S\) be a complex vector space stable under a linear
operator \(U\).  Fix matrices \(F_0,T\) over
\(\overline{\mathbb Q}_\ell\), and fix a field isomorphism
\(\iota:\mathbb C\to\overline{\mathbb Q}_\ell\).  Suppose every
nonzero \(z\in\mathcal S\) admits a linear functional \(l\) and
\(\alpha\in\mathbb C\) such that
\[
 l(z)\ne0,\qquad l(Uy)=\alpha l(y)\ (y\in\mathcal S),\qquad
 F_0(T-I)=\iota(\alpha)(T-I).
\]
Then, for \(y\in\mathcal S\), any matrix \(M\), and any
\(G\in\mathbb C[X]\),
\[
 \iota^{-1}\!\operatorname{tr}((T-I)M)\,G(U)y
   =\iota^{-1}\!\operatorname{tr}
       \bigl(G^\iota(F_0)(T-I)M\bigr)\,y.
\]
The functionals and their scalars may depend on \(z\).
\end{checkpointlemma}

\begin{proof}
Fix \(y,M,G\), and write \(z\) for the difference of the two sides.
If \(z\ne0\), take \(l,\alpha\) from the hypothesis for \(z\).
Then \(l(G(U)y)=G(\alpha)l(y)\), and
\[
    G^\iota(F_0)(T-I)=\iota(G(\alpha))(T-I).
\]
Taking the trace after multiplication by \(M\) gives \(l(z)=0\),
contrary to the choice of \(l\).
\proofcode{, formal context}{The formal argument for the Hecke operator is \src{Lib/GaloisRep/LocalGlobal/IwahoriCompatibility}{664}{hecke_eq_frob_on_parahoricEigenspace}. Applying the separating functional directly to the polynomial gives the identity above}
\end{proof}

In the source's weaker polynomial formulation, the separating
functionals come from the sorted exponent construction inside the
same automorphic eigensystem.  Their inertia values are
\((\zeta,1,\ldots,1)\); the polynomial identities for
\(F_0T^b\) are precisely those in
Lemma~\ref{parahoric15-vandermonde}.  Its hypothesis
\(\zeta^{N!}\ne1\) therefore supplies the matrix identity needed
in Lemma~\ref{parahoric15-trace-action}.  The exponent convention is
\[
 \operatorname{torusChar}(\theta)(t)
        =\prod_{i=0}^{N-1}\theta_i(t_i)|t_i|^{N-1-i}.
\]
Hence \(l(\pi(D)y)=\theta_0(\varpi)q^{-(N-1)}l(y)\), and the
\(q^{N-1}\) coset degree gives
\(l(Uy)=\theta_0(\varpi)l(y)\).  This is the same normalization
as the full-compatibility proof, and explains the exact cancellation
in \nolinkurl{hecke_eq_frob_on_parahoricEigenspace}.

\begin{checkpointlemma}[Normalization and preservation of the integral lattice]
\label{parahoric15-normalizer}
For a descent pair with source rank \(r\), write \(\mu\) for
\texttt{O.charW} and \(\upsilon\) for its splitting character.
The normalizing avatar in the source is the avatar of
\[
       x\longmapsto
        \mu^{-1}(x/\overline x)\,\upsilon(x)^r\,|x|^{r/2}.
\]
At every \(w\nmid\ell\) under the source's unramifiedness hypotheses,
this avatar \(\nu\) is unramified.  If \(s\) is the geometric
Frobenius chosen above and \(b_w=\texttt{O.charW.frobValue}(r,w)\),
then
\[
                  \nu(s)=\iota(b_w^{-1}),\qquad \nu|_{I_w}=1.
\]
Thus replacing \(R\) by \(R\otimes\nu\) leaves the quadratic
inertia relation unchanged and replaces the line Hecke operator by
\(b_w^{-1}U\), and the Frobenius scalar by \(b_w^{-1}\alpha\).
All resulting matrix identities hold on every stable lattice on
which their coefficients act integrally, and modulo every power of
its uniformizer.
\end{checkpointlemma}

\begin{proof}
The source definition is
\(\texttt{(HasWeight.inv).toAlgebraic}(-r,0)\).  The general
formula for \(\texttt{toAlgebraic}(k,j)\) is
\(\mu(x/\bar x)\upsilon(x)^{-k}|x|^{j-k/2}\); substituting
\(\mu^{-1},-r,0\) gives the displayed character, including the
splitting-character factor.  Its local unit values are one by
the unramifiedness assumptions on \(\mu\) and the splitting
character.  Local reciprocity and the avatar formula therefore give
\(\nu|_{I_w}=1\).  Evaluating the same character at \(\varpi\)
gives \(b_w^{-1}\).  These are also the cases \(d=0,1\) of
\nolinkurl{normalizingAvatar_eq_of_isFrob_inv}.

Put \(F_1=\nu(s)F_0\) and \(U_1=b_w^{-1}U\).  Multiplying
\((F_0-\iota\alpha I)(T-I)=0\) by \(\nu(s)\) proves
the normalized identity, while \(T\) itself is unchanged.  A
continuous character of a profinite group with values in a finite
\(\ell\)-adic field has unit values: applying the valuation gives
a compact subgroup of \(\mathbb Z\), hence the zero subgroup.
Thus this normalization introduces no lattice denominator after
passing to a common coefficient field.  Finally, injectivity of
integral endomorphisms into their rationalizations proves every
asserted integral identity and its reductions.
\proofcode{}{\rangeref{New/Congruences/GaloisRepresentations/SelmerHypotheses}{L541}{SelmerHypotheses}}
\end{proof}

\paragraph{Application to integral Hecke actions.}
For the two distinct auxiliary characters, the determinant-block calculation
gives zero automorphic monodromy. Local compatibility retaining or
dominating monodromy then gives finite inertia on an attached representation
and the quadratic relation on its lattice. The line-parahoric calculation
fixes the Frobenius scalar in the trace identity, including the power of \(q\).
The integral eigenvalue tuples act on the lattice of forms
by Proposition~\ref{actions16-integral}.

\subsection{Local bounds for the distinguished summands}
\label{assembly15-section}

The new local identifications allow the earlier estimates to be applied
to the actual good terminal main rows.  We state the resulting
arithmetic conclusion separately from the existence of every ambient
representation used by the denominator argument.

\begin{checkpointtheorem}[Selmer conditions on the distinguished summands]
\label{assembly15-main-selmer}
Take a sufficiently large member of the constructed family, put
\(t_*=5r\), and fix a good eigensystem on \(W_m\) and a lift index
\(1\le j\le m\).  Let
\[
 T_j=\theta_j\otimes R_{b,\ell}
\]
be its normalized rank-\(r\) main representation from
Corollary~\ref{bridge14-normalized-rows}.  For every coefficient
prime \(\ell\), it is defined over a finite extension of
\(\mathbb Q_\ell\), has the prescribed labelled jumps and conjugate
duality, is unramified outside the places above \(\ell p_0p_1\),
and is potentially crystalline at every place above \(\ell\).
After one finite enlargement of the coefficient field, every stable
lattice \(L_j\) gives the original Selmer datum of
Theorem~\ref{selmer13-datum}, with the original crystalline local
cocycle modules.  In particular, writing \(2f=[E:\mathbb Q]\) and
\[
 e_O=v_O(\ell),\qquad
 g_*=\prod_{w\ \mathrm{chosen}}
                |\operatorname{GL}_{rt_*}(\kappa_w)|,
 \qquad b_\ell=v_\ell(g_*),
\]
its allowance satisfies
\begin{equation}
          {\frac{\beta_{T_j}}{e_O}
                         \le (4f+3)r b_\ell.}
 \label{assembly15-main-beta}
\end{equation}
No local type compatibility for these main rows remains a premise
of this application.
\end{checkpointtheorem}

\begin{proof}
Theorem~\ref{existence14-main-realization} constructs the raw row.
Corollary~\ref{bridge14-normalized-rows} gives its finite coefficient
field, normalized jump multiset and trace-duality identity with
\(s=t_*\).  Corollary~\ref{field15-main-off-level} gives the
required unramifiedness and crystallinity off the old level.
Theorem~\ref{green15-main-local} and
Corollary~\ref{green15-normalized-local} give the actual scaled
label at every chosen old place, and potential crystallinity when
such a place lies above \(\ell\).

These assertions also hold at conjugate old places with the
corresponding dual type.  Indeed semisimplicity and trace duality
give \(T_j^c\simeq T_j^\vee\otimes\chi_\ell^{1-t_*}\).
Potential crystallinity is preserved by duals, crystalline twists,
and transport of the place.  At a place prime to \(\ell\), the
cyclotomic character is trivial on inertia, giving precisely the
conjugate inertia used in
Lemma~\ref{selmer13-type-determinants}.

The good unscaled labels avoid the \(N\)-th roots of unity,
where the selected scaling character has order dividing \(N\).
Thus Lemma~\ref{selmer13-type-determinants} applies at every old
place prime to \(\ell\).  Choose one of \(p_0,p_1\) different
from \(\ell\), and its primitive slot.  Theorem
\ref{matrix13-selected-types}, now applicable by
Corollary~\ref{green15-activation}, supplies the full integral
matrix span and both required scalar elements on every stable
lattice.  Its numerical hypotheses were checked for this family
immediately after that theorem.  Every hypothesis of
Theorem~\ref{selmer13-datum} is therefore satisfied, with
\(\rho=r\).  That theorem constructs the original datum and gives
\eqref{assembly15-main-beta}, without replacing its local condition
by a larger cocycle module.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointcorollary}[Local defects for a realized main row and its character string]
\label{assembly15-main-local-budgets}
Fix one of the representations \(T_j\) in
Theorem~\ref{assembly15-main-selmer}, write \(p=\ell\), and let
\(0\le t\le t_*\).  Include the characters
\(C_c=\chi_p^{-c}\), \(0\le c<t\), whose jumps in the convention
of this note are \(c\).  Use the classes \(\mathcal C_v\) of
Theorem~\ref{assembly13-local-budgets}, with the allowed jumps of
this row and this character string.  At an old coefficient prime,
take the allowed period spectra to be those of this main row
together with \(t\) copies of \(1\).
Then for every specified stable lattice and every \(v\mid p\),
\[
 \delta_{v,\mathrm{main}}\le [E_v:\mathbb Q_p]rD_p,
 \qquad
 \delta_{v,c}\le [E_v:\mathbb Q_p]D_p/t_*.
\]
For any finite relation family containing these summands and whose
local restrictions belong to \(\mathcal C_v\) at every \(v\mid p\),
its global local-comparison colengths satisfy
\begin{equation}
 \frac{L_{T_j}+\sum_{0\le c<t}L_c}{v_O(p)}
       \le 2f\left(r+\frac{t}{t_*}\right)D_p
       \le4frD_p.
 \label{assembly15-main-local-sum}
\end{equation}
At an old coefficient prime there is, for each inertia element,
a common annihilator in \(\mathbb Z_p[X]\) of degree at most \(r+1\)
on the allowed finite period spectra, and likewise on their duals.
The construction and class membership needed for the entire
ambient Hecke family are subsequently supplied in
Theorem~\ref{assembly16-ambient-family} and
Corollary~\ref{assembly16-local-allowance}.
\end{checkpointcorollary}

\begin{proof}
Away from the old coefficient primes, the main row is crystalline
by Corollary~\ref{field15-main-off-level}, and every \(C_c\) is
crystalline.  Their jumps are the required main profile and
character string.  At an old coefficient prime, the local field is
\(\mathbb Q_p\).  Let \(c\in\mathbb F_p[X]\) be the scaled degree-\(r\) label.
By \eqref{eq:local-g15-2} and Corollary~\ref{green15-normalized-local},
the finite period eigenvalues at inertia \(s\) are
\(y_x=\iota_p(T(x)^{a_s})\), for \(c(x)=0\), with the same tame
exponent \(a_s\) for all roots. They are prime-to-\(p\) roots of
unity, and \(y_{x^p}=y_x^p\). Arithmetic Frobenius of the unramified
coefficient field therefore permutes them. The polynomial
\[
                    (X-1)\prod_{c(x)=0}(X-y_x)
\]
belongs to \(\mathbb Z_p[X]\) and has degree \(r+1\).
It kills the finite period operators throughout the prescribed
class by semisimplicity: every eigenvalue occurs in the product,
and the Tate characters all have trivial inertial type on periods.
The same proof with \(y_x^{-1}\) works for duals and for the conjugate
place. Each \(y_x\) has order dividing \(p^d-1\) for
\(d=[\mathbb F_p(x):\mathbb F_p]\le r\), as required for the common
tame chart.

The main row and the character string thus belong to the prescribed
classes.  Each further member of a class satisfies its defining
jump and period-polynomial conditions; the common tame-chart
argument applies to the whole class, including all tested
extensions.  Theorem~\ref{assembly13-local-budgets} gives the two
defect estimates.  For a finite relation family with the stated
class membership, Corollary~\ref{assembly13-summed-local} gives
\eqref{assembly15-main-local-sum}.  These statements retain
the same \(D_p\), integral cocycle modules and normalization.
They do not assert membership for an ambient eigensystem which
has not yet been realized.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\paragraph{The ambient family.}
\label{close15-frontier}
The denominator calculation uses further eigensystems besides the good
main rows. We next identify the rank-one rows, identify the mixed types at the old level, and realize the eigensystems in the
ambient spaces.

\subsection{The rank-one characters from class field theory}
\label{rankone16-section}

The rank-one row in the original construction is determined by its
critical pair.  It does not require a further automorphic existence
theorem.  We identify it, including its normalization and both meanings
of a local type, and then apply the previously proved allowances.

Keep the actual admissible data, with CM field \(E\), CM type
\(\Phi\), two old primes \(p_0,p_1\), and \(t_*=5r\).  Write
\(\epsilon_\sigma=1\) on \(\Phi\) and \(-1\) on its conjugate.
A main pair \(p=(\nu,z)\) for \(1\le j\le m\) has
\[
 m<z\le r,\qquad
 \nu\text{ of weight }-c(v),\qquad
 \psi_w=\chi_{M,w}^{\,j},\qquad
 w_j(v)+r-t_*\le c(v)\le w_j(v).
\]
As in \S\ref{measure4-section}, \(z\le c(v)\le4b\) and
\(\psi_w=1\) away from the chosen places. Its lift datum has source the
standard definite line, target rank \(2z\), and row length
\(c(v)-z\).  Put
\[
             s=2z-1,\qquad a=1-z,
             \Theta_p(x)=\nu^{-1}(x/\bar x)|x|^{1-z}.
\]
Here \(x\) is a finite idele and \(|\varpi_w|=q_w^{-1}\).
All Artin maps below send a uniformizer to geometric Frobenius.
The jump convention is that \(\chi_\ell\) has jump \(-1\).
The source definitions are
\Slink{New/Derivatives/Field/ChosenPlaces}{L272-L293}{critical pairs},
\Slink{New/Determinant/Twist/FitTwists}{L124-L146}{main pairs}, and
\Slink{New/OneLift/HeckeValues/CharacterLiftNorm}{L65-L92}{their lift data}.

\begin{checkpointlemma}[Constructing the avatar over a finite coefficient field]
\label{rankone16-avatar}
Let \(\Theta_f\) be the finite part of an algebraic Hecke character
of a totally complex number field \(E\), with integers \(n_\sigma\)
characterized by
\[
       \Theta_f(x)=\prod_{\sigma:E\hookrightarrow\mathbf C}
                            \sigma(x)^{-n_\sigma}\quad(x\in E^\times).
\]
For a fixed \(\iota:\mathbf C\simeq\overline{\mathbf Q}_\ell\),
there is a unique continuous character
\(\Theta_\ell:G_E\to\overline{\mathbf Q}_\ell^\times\) satisfying
\begin{equation}
 \Theta_\ell(\operatorname{Art}_E(x))
  =\iota(\Theta_f(x))
       \prod_\sigma \sigma_\ell(x_{v_\sigma})^{n_\sigma}.
 \label{rankone16-avatar-formula}
\end{equation}
The expression uses the local extension \(\sigma_\ell\) of
\(\iota\sigma\), and \(v_\sigma\mid\ell\).  The character is
defined over a finite extension of \(\mathbf Q_\ell\), with image
in its unit group.  Avatar formation preserves products, inverses,
and conjugation of the number field.

For fixed admissible data, the entire finite family of original
main pairs can be treated over one finite coefficient field.
Every lattice in any one of these one-dimensional representations
is stable.
\end{checkpointlemma}

\begin{proof}
Choose an open subgroup \(U\) of the compact finite integral ideles
on which \(\Theta_f\) is trivial.  The quotient
\(\mathbb A_{E,f}^\times/(E^\times U)\) is a finite ray class
quotient.  Choose representatives \(x_1,\ldots,x_h\).  Some positive
power of each \(x_i\) belongs to \(E^\times U\).  Consequently
\(\Theta_f(x_i)\) is algebraic: its corresponding power is a product
of integral powers of conjugates of an element of \(E^\times\).
The values of \(\Theta_f\) therefore belong to the number field
generated by the normal closure of \(E\) and these finitely many
values.  Indeed every finite idele is \(b x_i u\), with
\(b\in E^\times\) and \(u\in U\).

Complete this number field at the place selected by \(\iota\).
It contains all the local embeddings occurring in
\eqref{rankone16-avatar-formula}.  The right side is continuous:
its first factor is locally constant, and the remaining factors
are continuous integral powers of local embeddings.  Its restriction
to \(E^\times\) is one by the displayed algebraicity formula.
On compact integral ideles its values are units.  Here the smooth
factor has finite image, and the local embeddings take units to
units.  The finite ray class quotient then shows that its value on
each \(x_i\) is a unit as well.  Global Artin reciprocity therefore
factors it uniquely through \(G_E^{\mathrm{ab}}\), with values in
the profinite unit group of this finite coefficient field.
This proves existence, continuity and finite coefficients directly.
The same formula and uniqueness prove the asserted compatibilities.

There are finitely many critical pairs for the fixed data.  The
integer \(z\), the bounded integral weights \(c(v)\), and the
residue characters at the finitely many chosen places have finitely
many possibilities.  For fixed weights and residue characters,
the quotient of two possible \(\nu\)'s has trivial infinity type
and is trivial on finite integral points.  Its base change is an
unramified finite-order idele class character, hence a character of
the finite ideal class group of \(E\).  Base change here is
injective by adelic Hilbert 90, applied to \(x\mapsto x/\bar x\).
Thus there are only finitely many \(\nu\)'s.  This also gives the
finiteness asserted in
\Slink{New/Derivatives/Field/ChosenPlaces}{L307-L337}{the source}.
Take the compositum of the finitely many coefficient fields.
In dimension one each lattice is a fractional ideal times a basis,
and multiplication by a unit preserves every such lattice.
\proofcode{}{\rangeref{New/Derivatives/Field/ChosenPlaces}{L307-L337}{ChosenPlaces}}
\end{proof}

Formula~\eqref{rankone16-avatar-formula} is exactly the corrected
idele formula in
\Slink{Lib/PadicHodge/Characters}{L75-L178}{the avatar definition}.
This proof uses global class field theory; it does not use the
broad Galois-representation existence theorem imported by the
source's general avatar local-compatibility file.

\begin{checkpointlemma}[The exact row and its conjugate duality]
\label{rankone16-row}
For the original main pair \(p\), its main representation is
\begin{equation}
 R_{p,\ell}=\operatorname{avatar}(\Theta_p),\qquad
 \Theta_p=\bigl(p.\mathrm{hasWeight}^{-1}
                      .\mathrm{toAlgebraic}(0,1-z)\bigr).
 \label{rankone16-exact-row}
\end{equation}
Its infinity type and jumps are
\begin{equation}
 n_{p,\sigma}=1-z+\epsilon_\sigma c(v),\qquad
 J_p(\sigma)=\{z-1-\epsilon_\sigma c(v)\}.
 \label{rankone16-jumps}
\end{equation}
It has the exact character identity
\begin{equation}
 R_{p,\ell}(g^c)R_{p,\ell}(g)
       =\chi_\ell(g)^{2-2z}
       =\chi_\ell(g)^{1-s}.
 \label{rankone16-duality}
\end{equation}
It is continuous and semisimple and has nondegenerate trace form.
\end{checkpointlemma}

\begin{proof}
The source of the original lift is the constant representation of
\(U(1)\).  It is fixed by every finite compact subgroup.  The
\(\operatorname{GL}_1\) Hecke double coset has one coset, so its
standard Hecke operator acts on the constant function by one.
Its reversed Hecke polynomial is \(1-T\), its raw Galois
representation is the trivial character, its jump is \(0\), and
its unscaled label is \(X-1\).  The trivial representation is
crystalline at every coefficient-prime place and unramified at
every other place; its local killing polynomial is \(X-1\).
Thus the raw rank-one input is supplied without an existence theorem.

For this lift, \(\operatorname{rank}W=1\),
\(\operatorname{rank}V=2z\), and
\((1-(2z-1))/2=1-z\).  The prescribed main-row normalization of
\Slink{New/Congruences/GaloisRepresentations/RowsFromEigensystems}{L268-L293}{the source} twists the raw representation by
\(O.\mathrm{hasWeight}^{-1}.\mathrm{toAlgebraic}(0,1-z)\).
Its character is \(\nu^{-1}(x/\bar x)|x|^{1-z}\), proving
\eqref{rankone16-exact-row}.  This is also the precise construction
in \Slink{New/Congruences/FitTwistsExist}{L265-L313}
{\nolinkurl{isRepOfType_one} and \nolinkurl{exists_isMainSummand_mainPair}}.

The inverse of \(\nu\) has weight \(c\).  On the CM embedding
and its conjugate the algebraic exponents are respectively
\(1-z+c(v)\) and \(1-z-c(v)\).  This proves the first formula
in \eqref{rankone16-jumps}; the jump identification follows from
the local calculation below.

Conjugation inverts the factor \(\nu^{-1}(x/\bar x)\) and
preserves the norm.  Hence
\(\Theta_p^c\Theta_p=|\cdot|^{2-2z}\).
The avatar of \(|\cdot|\) is \(\chi_\ell\): at geometric
Frobenius at \(w\nmid\ell\) both have value \(q_w^{-1}\),
and continuity and Chebotarev give equality.  Multiplicativity
from Lemma~\ref{rankone16-avatar} gives
\eqref{rankone16-duality}.  Semisimplicity is automatic in
dimension one, and the image span contains one; its trace pairing
is the nondegenerate pairing \((x,y)\mapsto xy\).
\proofcode{}{\rangeref{New/Congruences/GaloisRepresentations/RowsFromEigensystems}{L268-L293}{RowsFromEigensystems},
\rangeref{New/Congruences/FitTwistsExist}{L265-L313}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The local avatar calculation, including the coefficient prime]
\label{rankone16-local}
The representation \(R_{p,\ell}\) is unramified outside the
places above \(\ell p_0p_1\), potentially crystalline at every
place above \(\ell\), and crystalline there away from the old
level.  Its labelled jumps are exactly \eqref{rankone16-jumps}.

More precisely, for \(w\mid\ell\), let \(\delta_{p,w}\) be the
finite character on \(\mathcal O_{E_w}^{\times}\) obtained by
restricting the finite part of \(\Theta_p\).  On local units,
\begin{equation}
 R_{p,\ell}(\operatorname{Art}_{E_w}(u))
   =\iota(\delta_{p,w}(u))
      \prod_{\sigma:v_\sigma=w}
                    \sigma_\ell(u)^{n_{p,\sigma}}.
 \label{rankone16-local-units}
\end{equation}
The finite inertial action on its potentially crystalline periods
is the character corresponding to \(\iota\delta_{p,w}\) under this
same geometric reciprocity convention.
\end{checkpointlemma}

\begin{proof}
Off \(\ell\) the correction factors in
\eqref{rankone16-avatar-formula} are one on a locally supported
idele.  Local reciprocity identifies actual inertia with local
units.  Both the norm and \(\nu^{-1}(x/\bar x)\) are trivial
on such units if neither \(w\) nor \(\bar w\) is chosen.
This proves the asserted unramifiedness, including nonsplit and
ramified places away from the old level.  No condition that such
a place be split has been introduced.

At \(w\mid\ell\), equation
\eqref{rankone16-local-units} is the local specialization of
\eqref{rankone16-avatar-formula}.  Extend the finite character
\(\iota\delta_{p,w}\) from units to \(E_w^\times\) by assigning
value one to a uniformizer, and let \(\eta_w\) be the resulting
finite-order local Galois character.  The quotient
\(R_{p,\ell}\eta_w^{-1}\) is algebraic on the entire unit
group, so it is crystalline by the crystalline-character criterion.
The jumps are the negatives of its labelled algebraic exponents,
and the finite character has jump zero.\footnote{The precise
classical inputs are B.~Conrad, \emph{Lifting global representations
with local properties}, Appendix B, Proposition B.3 and
Proposition B.4(i),
\url{https://math.stanford.edu/~conrad/papers/locchar.pdf}.
Conrad uses arithmetic reciprocity.  Inverting it changes the
unit exponents to \(-n_{p,\sigma}\).  His convention in which
the cyclotomic character has Hodge--Tate weight \(+1\) is also
opposite to the jump convention here.  The resulting jumps are
\(-n_{p,\sigma}\), as tested by the character \(|\cdot|\)
whose avatar is \(\chi_\ell\).}
Killing \(\eta_w\) over a finite local extension proves potential
crystallinity.  If \(w\) is off the old level, then
\(\delta_{p,w}=1\), so the representation is already crystalline
over \(E_w\).

For the period action, choose a finite Galois local extension
killing \(\eta_w\).  Its crystalline period module is the tensor
product of the base change of the crystalline module of
\(R_{p,\ell}\eta_w^{-1}\) with the one-dimensional finite
character.  An inertia element acts trivially on the first
factor's descent data and by \(\eta_w\) on the second.  Thus
the covariant inertial operator is \(\eta_w\), with no inverse
or dual introduced.  This is precisely the finite period type
asserted in the lemma.  It does not assert finite actual inertia
of \(R_{p,\ell}\) at \(w\mid\ell\).
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L265-L313}{FitTwistsExist},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The scaled type at an old place]
\label{rankone16-old-type}
Let \(w\) be a chosen old place. Using the faithful character \(T_w\)
at this place, put
\[
 N= q_2(s_0),\qquad
 \omega_w=x_{\chi_{M,w}}\in\kappa_w^\times,
              \qquad \operatorname{ord}(\omega_w)=N,
\]
where \(T_w\) is the source's fixed faithful residue character.
The unscaled label of the raw row is \(X-1\), and its exact
normalized label is
\begin{equation}
                  (X-1).\operatorname{scaleRoots}(\omega_w^{-j})
                            =X-\omega_w^{-j}.
 \label{rankone16-scaled-label}
\end{equation}
For \(w\nmid\ell\) this is the type of actual tame inertia;
wild inertia acts trivially.  For \(w\mid\ell\) it is the type
of the finite inertial period action of
Lemma~\ref{rankone16-local}.  At the conjugate place the type
is transported by \(g\mapsto g^{-c}\).
\end{checkpointlemma}

\begin{proof}
Chosen places are split and are disjoint from their conjugates.
In the standard split identification of the norm-one pair,
\(\nu\) uses the selected \(w\)-coordinate of \(x/\bar x\).
For a local unit \(u\) at \(w\), the finite character
\(\nu^{-1}(x/\bar x)\) has value
\(\chi_{M,w}(\bar u)^{-j}\): the prescribed datum
\(\psi_{\bar w}\) is trivial, and the norm factor is one.
Triviality of this datum does not mean that the base-changed
Galois character has trivial inertia at \(\bar w\); that
inertial character is the conjugate inverse computed below.
This is an equality of characters, not just an equality of their
orders.  The character-name map is a group isomorphism, so its
name is \(\omega_w^{-j}\).  Scaling the raw label \(X-1\)
therefore gives \eqref{rankone16-scaled-label}.  Equivalently, an
inertia element of tame exponent \(b\) acts by
\(\iota(T_w^b(\omega_w^{-j}))\), on the actual row off
\(\ell\), and on its periods at \(\ell\).
This agrees with
\Slink{New/Congruences/GaloisRepresentations/SelmerHypotheses}{L207-L230}{the avatar label formula} and
\Slink{New/Congruences/GaloisRepresentations/RowsAndColumnsFromLabels}{L402-L439}{the rank-one scaled label}.

The character is trivial on principal local units, proving the
wild-inertia assertion off \(\ell\).  At a conjugate place,
\eqref{rankone16-duality} gives
\(R_{p,\ell}(g^{-c})=R_{p,\ell}(g)\) for inertia off \(\ell\),
because \(\chi_\ell(g)=1\).  On periods above \(\ell\), the
cyclotomic factor is crystalline and has trivial inertial descent
action, giving the same transport rule.  The order
\(N\) comes from
\Slink{New/Derivatives/Field/ChosenPlaces}{L134-L165}
{the actual selected residue characters}; it is not a new choice.
\proofcode{}{\rangeref{New/Congruences/GaloisRepresentations/SelmerHypotheses}{L207-L230}{SelmerHypotheses},
\rangeref{New/Congruences/GaloisRepresentations/RowsAndColumnsFromLabels}{L402-L439}{RowsAndColumnsFromLabels},
\rangeref{New/Derivatives/Field/ChosenPlaces}{L134-L165}{ChosenPlaces}}
\end{proof}

\begin{checkpointlemma}[The normalization and full factorization of the line lift]
\label{rankone16-theta}
Let \(\vartheta\) be one of the tame twists, and set
\[
 a_\vartheta=\operatorname{avatar}
           (\vartheta^{-1}(x/\bar x)),\qquad
 \lambda=\operatorname{avatar}(\upsilon(x)|x|^{1/2}),
\]
where \(\upsilon\) is the fixed splitting character, whose
existence for the actual field is proved in
Lemma~\ref{ambient16-splitting-existence}.  The second
character is the algebraic character
\(1.\mathrm{toAlgebraic}(-1,0)\); its two infinity exponents are
\(1,0\).  For the original rank-one lift datum,
\(\lambda\) is exactly \texttt{normalizingAvatar}.  The main
avatar \(R_{p,\ell}\) is the distinct character
\eqref{rankone16-exact-row}.

The full Hecke factorization of a lift of the constant \(U(1)\)
system is realized by the actual semisimple representation
\begin{equation}
 S_{p,\vartheta,\ell}
   =\lambda^{-1}\otimes
       \left(a_\vartheta R_{p,\ell}
                   \oplus\bigoplus_{e=0}^{s-1}\chi_\ell^{-e}\right).
 \label{rankone16-factored-representation}
\end{equation}
Every continuous semisimple representation attached to that full
system is isomorphic to this one.  In particular its normalized
trace is exactly the main-pair trace plus the prescribed character
string, for every \(g\in G_E\).
\end{checkpointlemma}

\begin{proof}
The standard definite source has no negative signs, so
\(\mathrm{charW}=1\).  Its rank is one.  Consequently the
definition
\(\mathrm{charW}^{-1}.\mathrm{toAlgebraic}(-1,0)\)
gives \(\upsilon|\cdot|^{1/2}\), including its splitting-character
factor.  The target character is
\(\mathrm{charV}=(\nu\vartheta)\upsilon_{U(1)}^z\).
The base change of \(\upsilon_{U(1)}\) is \(\upsilon^2\).
It cancels the target's splitting-character power in even rank
\(2z\), exactly as in
\Slink{New/UpperBound/Objects/AuxiliaryPair}{L329-L337}
{the definitions of the two space characters}.

At a split place off the level and \(\ell\), write
\(B_w=(\nu\vartheta)(\varpi_w/\bar\varpi_w)\), and denote
the two source \texttt{frobValue}'s by \(b_{W,w},b_{V,w}\).
Their exact values are
\[
 b_{W,w}=\upsilon(\varpi_w)^{-1}q_w^{1/2},\qquad
 b_{V,w}=B_wq_w^z.
\]
For geometric Frobenius \(\phi_w\),
\[
 \lambda(\phi_w)=\iota(b_{W,w}^{-1}),\qquad
 a_\vartheta(\phi_w)R_{p,\ell}(\phi_w)
       =\iota(B_w^{-1}q_w^{z-1})
       =\iota(q_w^s/b_{V,w}).
\]
The constant source has polynomial \(1-T\).  Its theta
factorization is therefore
\[
 H_{p,\vartheta,w}^{\mathrm{rev}}(T)
   =\prod_{e=0}^{s-1}(1-q_w^e b_{W,w}T)
                   (1-q_w^s b_{W,w}b_{V,w}^{-1}T).
\]
This is precisely
\Slink{New/OneLift/HeckeValues/CharacterLiftNorm}{L210-L233}
{the full factorization for the original trivial lift}, rather
than merely its first coefficient.  In this argument the full
factorization is the defining condition
\texttt{HasLiftHeckePolynomial} on the lifted system; the
underlying global theta-transfer theorem is not re-proved here.
Substitution gives the full
Frobenius polynomial of \eqref{rankone16-factored-representation}.
Theorem~\ref{theta14-direct-realization} proves attachment and
uniqueness for every actual eigensystem with this factorization.
It follows that the normalized trace is
\[
 a_\vartheta(g)R_{p,\ell}(g)
                    +\sum_{e=0}^{s-1}\chi_\ell(g)^{-e}.
\]
The source's \texttt{Attached} representations have nondegenerate
trace form and hence are semisimple by
Lemma~\ref{attachment14-trace-semisimple}.  Thus the original
\texttt{IsMainSummand} trace clause, which is conditional on
\texttt{HasLiftHeckePolynomial} and attachment, holds for
\(R_{p,\ell}\), without selecting an arbitrary rank-one character.

The normalization can also be checked on the actual jumps.
The character \(a_\vartheta\) has weight zero, while \(\lambda\)
has jumps \(-1,0\) at a CM embedding and its conjugate.
Hence the raw lift's two jump multisets are
\[
 \{z-c(v)\}\sqcup\{1,\ldots,2z-1\},\qquad
 \{z+c(v)-1\}\sqcup\{0,\ldots,2z-2\}.
\]
They are exactly the target's single-row weight \(c(v)-z\)
in rank \(2z\).  Dividing by \(\lambda^{-1}\) recovers
\(J_p\) and the string \(0,\ldots,s-1\).
\proofcode{}{\rangeref{New/UpperBound/Objects/AuxiliaryPair}{L329-L337}{AuxiliaryPair},
\rangeref{New/OneLift/HeckeValues/CharacterLiftNorm}{L210-L233}{CharacterLiftNorm}}
\end{proof}

\begin{checkpointtheorem}[The rank-one Selmer conditions]
\label{rankone16-selmer}
For every original main pair and every coefficient prime \(\ell\),
every stable lattice in \(R_{p,\ell}\), over a sufficiently large
common finite coefficient ring \(O\), satisfies all the hypotheses
of Theorem~\ref{selmer13-datum} with \(\rho=1\) and \(s=2z-1\).
Use the crystalline local conditions
\[
 S=\{v:v\mid\ell p_0p_1\},\qquad
 Z_v=Z_f(L|_{G_{E_v}})\quad(v\mid\ell).
\]
Write \(E=\mathbb Q(\sqrt{-d},\zeta_q)\) with the cyclotomic modulus
\(q\) of the field construction, and put \(s_q=\prod_{p\mid q}p^{v_p(s)}\).
The same integer \(W_s\) gives the allowance at every \(\ell\):
\begin{equation}\label{rankone16-selmer-budget}
 \frac{\beta_L}{v_O(\ell)}=v_\ell(W_s)\le b_\ell,\qquad
 W_s=q s_q
 \begin{cases}
 d^{1+v_d(s)}, &(d-1)/2\mid s,\\
 1, &(d-1)/2\nmid s .
 \end{cases}
 \qquad W_s\le qds .
\end{equation}
The common coefficient field can serve all original main pairs
and all the finitely many character strings.
\end{checkpointtheorem}

\begin{proof}
Lemma~\ref{rankone16-avatar} supplies finite coefficients and
stable lattices.  Lemmas~\ref{rankone16-row} and
\ref{rankone16-local} supply the exact conjugate duality, local
admissibility and jumps.  The inequalities for a main pair give
the jump profile of Theorem~\ref{weights13-pair-profile} and
\(1\le s\le t_*\).  In fact \(c(v)\ge z\) makes the CM jump
negative and its conjugate positive, so there is exactly one
negative jump per conjugate pair.  This in particular verifies
the original rank-one allowance for the crystalline cocycle ranks.

At each old chosen \(w\nmid\ell\), Lemma~\ref{rankone16-old-type}
gives a tame eigenvalue of order \(N/\gcd(N,j)\).
Since \(2^{s_0}5^{s_0}\mid N\) and \(1\le j\le m\), the prime-to-\(\ell\)
part of this order is at least \(2^{s_0}/m>4r+2\).
Thus its reduction has order greater than \(4r+2\). In particular
its difference from one and the difference of its square from one
are units. The conjugate-inverse generator has the same eigenvalue
by \eqref{rankone16-duality}. Both first-prime determinants are
units, and all old-place excesses vanish by
Lemma~\ref{selmer13-local-excess}. The inertia order divides \(q_w-1\).
The image span on a line is \(O\), and at an old prime \(p_i\ne\ell\)
arithmetic Frobenius has cyclotomic value \(p_i\) and acts by a scalar.
This verifies the hypotheses of Theorem~\ref{selmer13-datum}.

Only the global term of \eqref{selmer4-descent-original-terms} remains.
Use the perfect coefficient pairing \(\lambda\) of
Lemma~\ref{local8-coefficient-pairing}, extended to the fraction field.
For \(a\ne0\), the pairing \((x,y)\mapsto\lambda(xy/a)\bmod\mathbb Z_\ell\)
identifies \(O/aO\) with its additive dual. By
\eqref{rankone16-duality} the action on
\(\operatorname{Hom}_O(L/aL,(L/aL)^{*c})\) is multiplication by
\(\chi_\ell^s\). Its invariant length is the lesser of \(v_O(a)\) and
\(\min_{u\in\chi_\ell(G_E)}v_O(u^s-1)\). Taking the supremum over \(a\)
and dividing by \(v_O(\ell)\) gives \(\min_u v_\ell(u^s-1)\).
Frobenius at \(p_i\) bounds this by \(v_\ell(p_i^s-1)\le b_\ell\)
by Lemma~\ref{inertia8-group-order}.

Here \(12\mid q\), \((q,d)=1\), and \(d\equiv7\bmod8\), so
\(\mathbb Q(\sqrt{-d})\) is the quadratic subfield of
\(\mathbb Q(\zeta_d)\) \cite[Ch.~2]{washingtoncyclo}. By the Chinese
remainder theorem the cyclotomic Galois groups for coprime conductors
are independent. If \(\ell^a\Vert q\), the image is
\(1+\ell^a\mathbb Z_\ell\), with \(a\ge2\) at \(2\). The binomial
valuation formula in Lemma~\ref{local8-tate-lifting-exponent} gives
minimum \(a+v_\ell(s)\), attained at \(1+\ell^a\). At \(d\) the image
consists of the units reducing to squares modulo \(d\). Their residue
group has order \((d-1)/2\), so the minimum is zero unless this order
divides \(s\). When it does, every Teichm\"uller component has \(s\)-th
power one and \(1+d\) attains the minimum \(1+v_d(s)\).
At any other prime \(\ell\) the image is all of \(\mathbb Z_\ell^\times\);
\(\ell\) is odd and \(s=2z-1\) is odd, so \(-1\) gives minimum zero.
These valuations give \(W_s\). Since \(s_q d^{v_d(s)}\mid s\), the
stated size bound follows. A common coefficient extension for the
finite family works by Lemma~\ref{rankone16-avatar}.
\proofcode{, comparison}{Lean bounds the congruence and the old-place terms in
\src{New/Congruences/Selmer/SelmerData}{692}{congruenceTerm_le}
and uses the Selmer conditions in
\rangeref{New/Congruences/GaloisRepresentations/SelmerHypotheses}{L78-L94}{SelmerHypotheses}.
On a line the old-place terms vanish and the cyclotomic image gives the
exact remaining length}
\end{proof}

\begin{checkpointcorollary}[The local class and bounds for the family of characters]
\label{rankone16-local-budgets}
Fix a main pair, its string length \(s=2z-1\), and
\(C_e=\chi_\ell^{-e}\), \(0\le e<s\).  At places above \(\ell\)
use the local classes of Theorem~\ref{assembly13-local-budgets},
with allowed jumps
\[
       \operatorname{supp}J_p(\sigma)\cup\{0,\ldots,s-1\}.
\]
At an old coefficient prime prescribe, for every inertia element,
the multiset consisting of its eigenvalue on the finite periods
of \(R_{p,\ell}\) together with \(s\) copies of one.
Then the actual main row and all \(C_e\) belong to these classes.
So do the normalized representations
\(\lambda S_{p,\vartheta,\ell}\) of
\eqref{rankone16-factored-representation} for the original auxiliary
twists, and their rational direct summands.

For every specified stable lattice the corresponding defects satisfy
\[
 \delta_{v,\mathrm{main}}\le[E_v:\mathbf Q_\ell]D_\ell,
 \qquad
 \delta_{v,e}\le[E_v:\mathbf Q_\ell]D_\ell/t_*.
\]
For any finite relation family in these prescribed local classes,
the original comparison colengths therefore obey
\begin{equation}
 \frac{L_{\mathrm{main}}+\sum_{e=0}^{s-1}L_e}{v_O(\ell)}
       \le2f\left(1+\frac{s}{t_*}\right)D_\ell
       \le4fD_\ell.
 \label{rankone16-local-budget}
\end{equation}
\end{checkpointcorollary}

\begin{proof}
Off the old coefficient primes the main row is crystalline by
Lemma~\ref{rankone16-local}, as are the Tate characters.
At an old coefficient prime the chosen local field is
\(\mathbf Q_\ell\).  Its main period character has order
dividing \(\ell-1\), by Lemma~\ref{rankone16-old-type}; the
conjugate place has the inverse character with the same bound.
The periods of every \(C_e\) have trivial inertia.  The common
multiset has \(1+s=2z\le2r\le r+t_*\) members and satisfies
the exact spectral-order hypotheses of
Theorem~\ref{assembly13-local-budgets}.

An original auxiliary twist has its ramification set disjoint from
the bad places, which include every place above \(\ell p_0p_1\)
by \Slink{New/Congruences/GaloisRepresentations/SelmerHypotheses}{L78-L94}{the definition of the bad places}.  Its weight-zero
avatar is consequently unramified above \(\ell\) and has
jump zero.  Tensoring the main line by \(a_\vartheta\) changes
neither these jumps nor the finite inertial period type.
The direct sum in \eqref{rankone16-factored-representation}
therefore proves the asserted membership for the normalized
character sums.  Period admissibility, jump supports and
the displayed period polynomials pass to rational direct
summands and to all their stable lattices.  A finite family of
these objects has a common finite coefficient field by
Lemma~\ref{rankone16-avatar}.

The earlier local theorems apply to this class and every tested
extension satisfying its defining admissibility and polynomial
conditions.  They do not require the original lattices to split
integrally into their rational character constituents.  Apply
Theorem~\ref{assembly13-local-budgets} with \(\rho=1\), and then
Corollary~\ref{assembly13-summed-local}, to obtain the asserted
bounds.  On the main-dual side its actual jump is
\(\epsilon_\sigma c(v)-z\); on the character-dual side it is
\(-e-1\).  Thus the distinct alternatives of the local estimates
are applied to their original supports, exactly as in
\eqref{app13-actual-dual-jumps}.
\proofcode{}{\rangeref{New/Congruences/GaloisRepresentations/SelmerHypotheses}{L78-L94}{SelmerHypotheses}}
\end{proof}

\paragraph{What this closes.}
The original rank-one main-pair row, its old scaled label, its
off-level and coefficient-prime local conditions, and its original
Selmer allowance are now explicit deductions.  The theta system
with the stated full factorization also has the character
representation \eqref{rankone16-factored-representation}, and its
normalized local-class membership is proved.  The separate
problem of realizing arbitrary ambient nonlift Hecke systems is
not replaced by this calculation.  Theorem~\ref{assembly16-ambient-family}
and Corollary~\ref{assembly16-local-allowance} subsequently
supply the required ambient realizations and their membership
in the common local classes.  Further representations or
arbitrary extensions require their own admissibility and
local-class tests before their relation families use
\eqref{rankone16-local-budget}.  No assertion of an integral
Hecke-algebra-valued matrix action follows merely from a character
identity.

\subsection{The old-level polynomial of the ambient eigensystems}
\label{mixed16-section}
We apply the mixed type of Theorem~\ref{mixed16-llc} to the old level.
The characteristic polynomial retains the full multiplicity of each
determinant block. For annihilation, one copy of its factor suffices.

\begin{checkpointcorollary}[The full polynomial and the shorter annihilator]
\label{mixed16-galois}
Put
\[
 h(X)=c(X)\prod_l(X-u_l)^{t_l},\qquad
 h_{\mathrm{red}}(X)=c(X)\prod_l(X-u_l).
\]
For an inertial element $s$ of tame exponent $a$ at a level $f$
divisible by all the $d_i$, set
\[
 Q_{h,s}(X)=
   \prod_{c(x)=0}(X-T(x)^a)
                  \prod_l(X-T(u_l)^a)^{t_l}.
\]
This is the characteristic polynomial on the inertial parameter
of Theorem~\ref{mixed16-llc}.  The degree-$(d+b)$ polynomial
$Q_{h_{\mathrm{red}},s}$, with just one factor for each $u_l$,
already annihilates that parameter.

Suppose an actual continuous $\ell$-adic representation $R$ is
supplied with the stated local parameter after Weil
semisimplification, and with Galois monodromy dominated by the
automorphic monodromy.  At $F\mid\ell$ assume also that $R$ is
de Rham, so its potentially semistable parameter is defined.
Then $N_R=0$.  If $F\nmid\ell$, actual inertia is finite and
both polynomials, transported to the coefficient field,
annihilate $R(s)$.  If $F\mid\ell$, $R$ is potentially crystalline
and both annihilate the covariant period operator $\beta_{s,0}$.
Away from $\ell$, the assertions about actual matrices hold on
every stable integral lattice after the coefficient field
contains the roots.  At $\ell$ the assertion is on the indicated
rational period module.
\end{checkpointcorollary}

\begin{proof}
Lemma~\ref{green15-tame-polynomial} computes the factors from
$c$, and its rank-one calculation computes those from $\chi_l$.
The inertia representation is diagonalizable in characteristic
zero.  Repeating the same character $t_l$ times repeats its
factor in the characteristic polynomial, but is unnecessary
in an annihilator.  The values $T(x)^a$ may coincide for a
particular $s$; this does not affect either assertion, and we
do not claim that the shorter polynomial is then squarefree.

Theorem~\ref{mixed16-llc} makes the dominating monodromy zero.
The monodromy-domination argument of
Lemma~\ref{existence14-monodromy} therefore gives $N_R=0$.
Away from $\ell$ the exponential monodromy factor in actual
inertia is one, as in Lemma~\ref{parahoric15-actual-inertia}.
At $\ell$, potential semistability and $N_R=0$ give potential
crystallinity.  The descent action on covariant periods has the
same finite inertial parameter, by the convention checked in
Theorem~\ref{green15-main-local}.  Finally the roots are roots
of unity, so the polynomial coefficients are integral; a matrix
identity on the fraction field descends to a stable lattice
by injectivity of its endomorphism ring into its rationalization.
\proofcode{, formal context}{\rangeref{Lib/GaloisRep/LocalGlobal/LocalFormTypes}{L239-L249}{LocalFormTypes},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointproposition}[The mixed local type at the old level]
\label{mixed16-source}
For an actual lift setting in the denominator construction, write
$\rho\in\{r,1\}$ for the source rank and $t$ for its rank
difference.  At a chosen old split place $w$, let $c_w$ be the
squarefree source label and put
\[
 a_w=c_w.\operatorname{scaleRoots}
       \bigl(x_{\psi_w^{-1}}\bigr).
\]
The ambient finite type is exactly
\[
 \kappa(a_w;1,t)
   =\operatorname{Ind}_{\overline P}^{\operatorname{GL}_{\rho+t}(k_w)}
                  (\tau_{a_w}\boxtimes 1_{\operatorname{GL}_t(k_w)}),
 \qquad a_w(1)\ne0.
\]
Consequently Theorem~\ref{mixed16-llc} applies, and its inertia
polynomial is $a_w(X)(X-1)^t$.  The added spherical block does
not enlarge the tame extension needed for this local type.
At a chosen old rational prime $p$, the extension of
Corollary~\ref{green15-activation} still suffices, with
\[
 e_r=\operatorname{lcm}_{1\le d\le r}(p^d-1),
 \qquad \mathbb Q_{p^{r!}}\bigl(p^{1/e_r}\bigr).
\]
This conclusion applies to every ambient eigensystem with the
specified finite type, regardless of whether it is a theta lift.
Its assertion about a Galois representation uses the compatibility
antecedents of Corollary~\ref{mixed16-galois}.
\end{checkpointproposition}

\begin{proof}
At the pinned source revision,
\Slink{Lib/GaloisRep/LocalGlobal/LocalFormTypes}{L239-L249}
{\texttt{HasProductLabel}}
requires separability of
$c\prod_l(X-x_{\chi_l})$, with no
multiplicity on these last factors, and defines the finite
character using the Hall product with the rank-$t_l$
determinant characters.  Its
\texttt{HasParahoricType.}\allowbreak\texttt{hasProductLabel}
lemma implements the
scaling by the character on the source block.
\texttt{BaseLevelOfLabel.lean}, in its old-place application,
takes precisely one further character, namely $1$, with
block size $t$.
The exclusion $a_w(1)\ne0$ is
\nolinkurl{IsLiftSetting.not_isRoot_scaledTypePoly} in
\texttt{SelmerHypotheses.lean}.  These are exactly the separation
hypotheses above.  Induction in stages agrees with the Hall
product by Lemma~\ref{green15-finite-identification}.

Each root of the degree-$\rho$ squarefree polynomial has order
dividing $p^d-1$ for some $d\le\rho\le r$.  Scaling by a
member of $\mathbb F_p^\times$ preserves this property, and
the extra root is $1$.  The displayed tame extension therefore
kills the entire finite inertial type, independently of $t$.
Use the same argument on covariant periods at $p=\ell$; it
does not assert finite actual inertia of a nonzero-weight
$p$-adic representation.
\proofcode{}{\rangeref{Lib/GaloisRep/LocalGlobal/LocalFormTypes}{L239-L249}{LocalFormTypes}}
\end{proof}

The finite type in Proposition~\ref{mixed16-source} must not be
replaced by the finite principal-series character obtained from
$t$ separate trivial $\operatorname{GL}_1$ blocks.  That replacement
would retain Steinberg constituents and lose zero monodromy.
The expression $a_w(X)(X-1)^t$ records the desired inertial
polynomial; it does not instruct us to make that replacement.

\subsection{Realizing the ambient eigensystems, including residual base change}
\label{ambient16-section}

The primitive local label used in Theorem~\ref{existence14-main-realization}
forces cuspidal base change only for the main representation.  An ambient
form of larger rank need not have that property.  We construct its
representation from the discrete constituents of base change.  Residual
constituents are retained as strings of Tate twists.  The splitting
character already present in the arithmetic data corrects the parity of
the cuspidal constituents, so no square root of the cyclotomic character
is required.

Throughout, $E/F$ is CM, $[F:\mathbb Q]\ge2$, and reciprocity sends a
uniformizer to geometric Frobenius.  Write $\chi_\ell$ for the usual
cyclotomic character; thus $\chi_\ell(\operatorname{Frob}_w)=q_w^{-1}$
when $w\nmid\ell$, and its Hodge--Tate weight is $-1$.
The notation $\operatorname{rec}$ denotes unitary local Langlands,
before the rank-dependent twist $|\det|^{(1-N)/2}$.

\begin{checkpointlemma}[Existence of the splitting character]
\label{ambient16-splitting-existence}
Let \(K=\mathbb Q(\sqrt{-d})\), where \(d\) is a prime congruent
to \(7\) modulo \(8\), and let
$E=K(\zeta_q)$, where $12\mid q$ and $(q,d)=1$.
Give $E$ the CM type consisting of its embeddings extending
the specified complex embedding of $K$.
There exists a continuous unitary Hecke character $\upsilon$,
unramified at every finite place, such that
\[
 \upsilon^c=\upsilon^{-1},\qquad
 \upsilon(x)=\prod_{\Phi}\frac{x_\Phi}{|x_\Phi|}
       \quad\text{when }x_f\in\widehat{\mathcal O}_E^\times.
\]
Its restriction to the ideles of $F=E^+$ is the quadratic
character of $E/F$.  In particular it has value $-1$ on a
uniformizer at an inert finite place.  The fields and CM types
used in the actual construction satisfy these hypotheses.
\end{checkpointlemma}

\begin{proof}
The prime \(2\) splits in \(K\). Fix \(v\mid2\), so
\(K_v=\mathbb Q_2\). On \(K_\infty^\times\) take \(z\mapsto z/|z|\),
on \(\mathcal O_v^\times\) the nontrivial character modulo \(4\), and
on all other finite units the trivial character. The product is trivial
on \(\mathcal O_K^\times=\{\pm1\}\), hence defines a character on the
image of \(K_\infty^\times\widehat{\mathcal O}_K^\times\) in the idele
class group of \(K\). The quotient by this subgroup is the ideal class
group. Since the
circle is divisible, the character extends to a unitary character
\(\psi\) on the whole group. The extension is continuous because the
subgroup is open. On the rational ideles \(\psi\) equals the quadratic
character of \(\mathbb Q(i)/\mathbb Q\), since they agree at
infinity and on every finite unit group, and \(\mathbb Q\) has class
number one.

Put \(\upsilon=\psi\circ N_{E/K}\). Above \(v\), every completion of
\(E\) contains \(\mathbb Q_2(i)\), since \(4\mid q\). By transitivity
the local norm of a unit is a norm from \(\mathbb Z_2[i]^\times\).
Such a norm \(a^2+b^2\) is \(1\bmod 4\), so \(\upsilon\) is trivial
on all finite units. At infinity the norm is the product over the
embeddings extending the chosen embedding of \(K\), giving the stated
infinity type.

Since \(E=FK=F(i)\), the restriction of \(N_{E/K}\) to the ideles of
\(F\) is \(N_{F/\mathbb Q}\). Hence \(\upsilon|_{\mathbb A_F^\times}\)
is the quadratic character of \(\mathbb Q(i)/\mathbb Q\) composed
with \(N_{F/\mathbb Q}\). It kills \(N_{E/F}\mathbb A_E^\times\) by
transitivity of norms, and has value \(-1\) at an idele negative at
one real place and equal to \(1\) elsewhere. By global reciprocity it
is the quadratic character of \(E/F\) \cite[Ch.~V, \S4]{milnecft}.
This gives its value on an inert uniformizer. Applying it to
\(x x^c=N_{E/F}x\) gives \(\upsilon^c=\upsilon^{-1}\).

In the construction, \(18480\mid q_0\),
\(d\equiv q_0/2-1\pmod {q_0}\), and \(q=q_0\,2^s3^c\).
Thus \(d\equiv7\pmod8\), \(12\mid q\), and \(d\nmid q\).
\proofcode{, comparison}{Lean extends a character on the ideles of \(E\)
using units with prescribed conjugate quotient in
\src{Lib/ClassField/Global/CMSplittingCharacters}{690}{nonempty_splittingChar}
and \rangeref{New/Derivatives/Field/WeilData}{L421-L422}{WeilData}.
Here \(2\) splits in \(K\), so the character can be constructed on
\(K\) and pulled back by the norm}
\end{proof}

\begin{checkpointlemma}[The available algebraic parity character]
\label{ambient16-parity-character}
Let $\upsilon$ be the splitting character in the source's Weil data.
Then $\upsilon$ is unramified at every finite place,
$\upsilon^c=\upsilon^{-1}$, and
\[
             \eta=\upsilon|\cdot|_{\mathbb A_E}^{1/2}
\]
is an algebraic Hecke character.  Its $\ell$-adic avatar $A_\ell$
satisfies
\[
 A_\ell A_\ell^c=\chi_\ell,
 \qquad
 \operatorname{HT}_{\Phi}(A_\ell)=\{-1\},\qquad
 \operatorname{HT}_{\overline\Phi}(A_\ell)=\{0\}.
\]
It is unramified away from $\ell$ and crystalline at every place
above $\ell$.  At every finite place, including those above $\ell$,
its Weil--Deligne character is
$\eta_w\circ\operatorname{Art}_w^{-1}$ and has zero monodromy.
\end{checkpointlemma}

\begin{proof}
The defining finite-unit property of \texttt{SplittingChar}
in the pinned
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/Weil/Construction/WeilData.lean}
{\texttt{WeilData.lean}}
computes $\upsilon(x)$ as $\prod_\Phi z/|z|$ whenever the finite
idele $x_f$ is a unit.  Take its infinite components equal to $1$
and its finite components equal to $1$ except for an arbitrary
unit at $w$.  This proves $\upsilon_w|_{\mathcal O_w^\times}=1$.
The identity $\upsilon^c=\upsilon^{-1}$ is the other defining
property of the same character.

At a complex place, the idele norm is $z\bar z$.
Consequently $\eta_\infty=z$ at the chosen CM embedding, with
exponent zero at the conjugate embedding.  Hence $\eta$ is
algebraic and $\eta\eta^c=|\cdot|_{\mathbb A_E}$.
The avatar identities and local assertions follow from the
rank-one reciprocity and crystalline-character arguments of
Lemmas~\ref{rankone16-avatar} and \ref{rankone16-local}.
The crystalline-character input is
\href{https://math.stanford.edu/~conrad/papers/locchar.pdf}
{Conrad, \emph{Lifting global representations with local
properties}, Appendix~B, Propositions~B.3--B.4}, with the
reciprocity and Hodge-sign conversions recorded in
Lemma~\ref{rankone16-local}.
The same algebraic character is
\texttt{HasWeight.toAlgebraic} with the trivial norm-one character,
$k=-1$, and $j=0$.  In particular the proof uses an actual
algebraic Hecke character, not a formal half-integral Tate twist.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointlemma}[The local parameter of a residual block]
\label{ambient16-speh-parameter}
Let $\tau$ be a unitary cuspidal automorphic representation of
$\operatorname{GL}_m(\mathbb A_E)$ and let $d\ge1$.
Write $\operatorname{Speh}(\tau,d)$ for the discrete automorphic
representation obtained as the irreducible quotient of the normalized
induction of
\[
 \tau|\det|^{(d-1)/2},\ 
 \tau|\det|^{(d-3)/2},\ \ldots,\ 
 \tau|\det|^{-(d-1)/2}.
\]
At every finite place $w$,
\begin{equation}
 \operatorname{rec}\bigl(\operatorname{Speh}(\tau,d)_w\bigr)
   =\bigoplus_{j=0}^{d-1}
      \operatorname{rec}(\tau_w)|\cdot|_w^{(d-1)/2-j}.
 \label{ambient16-local-speh}
\end{equation}
This is an equality of Frobenius-semisimple Weil--Deligne
representations, including monodromy.  The analogous rule for the
two infinitesimal-character multisets holds at every complex place.
If $\operatorname{Speh}(\tau,d)$ is conjugate self-dual, then
$\tau$ is conjugate self-dual.
\end{checkpointlemma}

\begin{proof}
The global residual-spectrum classification gives the uniqueness of
\((\tau,d)\) \cite[\S\S I.2, I.10--I.11]{mwresidual}. Locally
\(\tau_w\) is unitary and generic. Write it as an irreducible
product of essentially square-integrable factors
\(\delta_h|\det|^{v_h}\) with \(\delta_h\) unitary and
\(|v_h|<1/2\). The local quotient described in \cite[\S I.11]{mwresidual}
has standard-module factors \(\delta_h|\det|^{v_h+(d-1)/2-j}\)
for \(0\le j<d\). The Langlands parameter of a Langlands quotient
is the direct sum of the parameters of its standard-module factors,
with their monodromy operators. Grouping by \(j\) gives
\eqref{ambient16-local-speh}. At infinity normalized induction
gives the corresponding union of shifted infinitesimal characters.
Finally conjugation replaces \(\tau\) by \(\tau^c\), and duality
replaces it by \(\tau^\vee\). Uniqueness of the global block gives
\(\tau^c\simeq\tau^\vee\).
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}, 
\src{Lib/GaloisRep/Main/AllRanks}{782}{Isotypic.exists_attached}. The residual-spectrum classification and its local Langlands parameter enter the classical construction. The cited all-rank formal construction avoids the decomposition into residual Speh blocks}
\end{proof}

\begin{checkpointlemma}[Regular algebraicity of the corrected cuspidal blocks]
\label{ambient16-cuspidal-parity}
Suppose an automorphic representation of rank $N$ has the form
\[
 \Pi=\boxplus_i\operatorname{Speh}(\tau_i,d_i),
 \qquad \operatorname{rank}\tau_i=m_i,
 \qquad N=\sum_i m_i d_i,
\]
with the $\tau_i$ unitary cuspidal and conjugate self-dual.
Suppose the infinitesimal character of $\Pi$ is regular algebraic.
Choose $\epsilon_i\in\{0,1\}$ by
\[
       \epsilon_i\equiv N-d_i-m_i+1\pmod2.
\]
Then $\tau'_i=\tau_i\otimes(\upsilon^{\epsilon_i}\circ\det)$
is regular algebraic, unitary, cuspidal, and conjugate self-dual.
\end{checkpointlemma}

\begin{proof}
At an embedding $\sigma:E\hookrightarrow\mathbb C$, let
$\mathcal P_\sigma(\pi)$ denote the corresponding infinitesimal
multiset, in the convention that an algebraic highest weight
$\lambda_1\ge\cdots\ge\lambda_n$ has parameters
$\lambda_j+(n+1)/2-j$.
Regular algebraicity of $\Pi$ means that its $N$ parameters are
distinct members of $\mathbb Z+(N-1)/2$ at every embedding.
The previous lemma gives
\[
 \mathcal P_\sigma(\Pi)
 =\coprod_i\coprod_{j=0}^{d_i-1}
       \left(\mathcal P_\sigma(\tau_i)+(d_i-1)/2-j\right).
\]
It follows, by fixing $j=0$, that the parameters of $\tau_i$
are distinct and lie in $\mathbb Z+(N-d_i)/2$.
The exponent of $\upsilon$ at $\sigma$ is
$a_\sigma=1/2$ on the chosen CM type and $a_\sigma=-1/2$
on its conjugate.  After adding $\epsilon_i a_\sigma$, the
parameters therefore lie in $\mathbb Z+(m_i-1)/2$.

Here is the precise regular-algebraic criterion.  Order the
resulting parameters $p_1>\cdots>p_{m_i}$ and set
$\lambda'_j=p_j-(m_i+1)/2+j$.
These are integers, and
$\lambda'_j-\lambda'_{j+1}=p_j-p_{j+1}-1\ge0$.
Thus the infinitesimal character is that of an algebraic
representation of $\operatorname{Res}_{E/\mathbb Q}\operatorname{GL}_{m_i}$.
The same argument at the conjugate embedding supplies its other
factor.  This is exactly the definition used in the Galois
existence theorem below.  Cuspidality and unitarity persist under
the unitary twist, and conjugate self-duality persists because
$\upsilon^c=\upsilon^{-1}$.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[Every definite ambient eigensystem has a realization]
\label{ambient16-existence}
Let \(E/F\) be CM with \([F:\mathbb Q]\ge2\), and let $U=U(V)$
for an $N$-dimensional Hermitian $E/F$-space,
$N>0$, with $U$ compact at every infinite place.  Assume that
$E$ has the splitting character of Lemma~\ref{ambient16-parity-character}.
Let $b$ be a Hecke eigensystem occurring in a nonzero algebraic
automorphic form of weight $\kappa$ on $U$.  Choose a single
irreducible automorphic constituent $\sigma$ in which that form
has a nonzero component.  There is a weak base change $\Pi$
of \(\sigma\), and, for every prime \(\ell\) and isomorphism
\(\iota_\ell:\mathbb C\simeq\overline{\mathbb Q}_\ell\), a continuous
semisimple representation
\[
       R_{b,\ell}:G_E\longrightarrow\operatorname{GL}_N(L_\ell),
       \qquad [L_\ell:\mathbb Q_\ell]<\infty,
\]
with the following properties:
\begin{enumerate}
\item Its unramified characteristic polynomials at split
      spherical places away from \(\ell\) are \(\iota_\ell P_{b,w}\).
\item It is de Rham at every $w\mid\ell$.  Its labelled jumps are
\[
 \{j-1-\lambda_j:1\le j\le N\}\quad\hbox{at }\Phi,
 \qquad
 \{\lambda_j+N-j:1\le j\le N\}\quad\hbox{at }\overline\Phi,
\]
      for the dominant weight $\lambda$ specified by $\kappa$.
\item It satisfies
      $R_{b,\ell}^c\simeq R_{b,\ell}^\vee\chi_\ell^{1-N}$.
\item At every finite place \(w\),
\[
 \operatorname{WD}(R_{b,\ell}|_{G_{E_w}})^{F\text{-}ss}
       \simeq\iota_\ell\operatorname{rec}_w
                 (\Pi_w|\det|^{(1-N)/2}).
\]
\item If $\Pi_w$ is spherical, then $R_{b,\ell}$ is unramified
      at $w\nmid\ell$ and crystalline at $w\mid\ell$, with
      the expected Frobenius characteristic polynomial in both cases.
\end{enumerate}
At every split place, and at every nonsplit place where the
unitary representation is unramified, $\Pi_w$ is the prescribed
local base change.  Thus all local finite types imposed on the
chosen constituent at split places can be used in item~4.
No cuspidality assumption on $\Pi$ is made.
\end{checkpointtheorem}

\begin{proof}
The chosen constituent is discrete since \(U\) is definite. At
infinity its representation is discrete series and satisfies Labesse's
condition \((*)\). As \([F:\mathbb Q]\ge2\), base change gives
\(\Pi=\boxplus_i\operatorname{Speh}(\tau_i,d_i)\), with matching at
the asserted places and matching infinitesimal character
\cite[Corollary~5.3]{labessebc}. Here we have used
Lemma~\ref{ambient16-speh-parameter} to write its discrete blocks.
The shift by the half-sum of positive roots gives adjacent differences
\(1+\lambda_j-\lambda_{j+1}>0\), so
Lemma~\ref{ambient16-cuspidal-parity} gives regular algebraic,
conjugate-self-dual cuspidal representations \(\tau'_i\) of rank
\(m_i\).

Use the polarized pair \((\tau'_i,\delta_{E/F}^{m_i})\).
The quadratic character pulls back trivially to \(E\) and takes
the value \(-1\) on \(-1\) at each real place before raising it
to the \(m_i\)-th power. This is the sign required in
\cite[Theorem~2.1.1]{blggtweights}. That theorem supplies \(r_{i,\ell}\)
with duality exponent \(1-m_i\), de Rham comparison, the labelled
jumps, crystalline comparison at spherical places over \(\ell\),
and compatibility away from \(\ell\).
By Lemma~\ref{ambient16-cuspidal-parity} the corrected block
\(\tau'_i\) is regular algebraic and cuspidal, hence cohomological
by Clozel's criterion \cite[Lemme~3.14]{clozelmotifs}. Its sign
character is trivial at every infinite place since \(E\) is CM.
Thus \eqref{eq:cuspidal-local-global} applies at every finite place.
At \(w\mid\ell\) the assertion follows from Caraiani's theorem for \(m_i\ge2\) and
local class field theory for \(m_i=1\).
Define
\begin{equation}
 z_i=\frac{m_i+\epsilon_i+d_i-N-1}{2},\qquad
 R_{b,\ell}=\bigoplus_i\bigoplus_{j=0}^{d_i-1}
 r_{i,\ell}A_\ell^{-\epsilon_i}\chi_\ell^{z_i-j}.
 \label{ambient16-construction}
\end{equation}
The parity of \(\epsilon_i\) makes \(z_i\) integral. This continuous
semisimple representation has dimension \(N=\sum_i m_i d_i\) and
descends to a finite coefficient field by
Theorem~\ref{attachment14-finite-coefficients}.

At a finite place the \(A_\ell\)-twist removes \(\upsilon^{\epsilon_i}\).
The remaining norm exponent is
\[
 (1-m_i)/2-\epsilon_i/2+z_i-j=(d_i-1)/2-j+(1-N)/2 .
\]
Weil--Deligne parameters commute with direct sums and character twists.
Lemma~\ref{ambient16-speh-parameter} now identifies the resulting sum
with the required parameter, including its monodromy. For spherical
\(\Pi_w\) every summand has trivial
inertia and zero monodromy, so each \(\tau_{i,w}\) and its unramified
twist \(\tau'_{i,w}\) is spherical. The \(r_{i,\ell}\) and the character
twists are then crystalline above \(\ell\) and unramified elsewhere.
The Satake normalization preceding
Theorem~\ref{existence14-main-realization} gives \(\iota_\ell P_{b,w}\)
at each split spherical place.

Write \(\mathcal P_\sigma\) for the infinitesimal multiset at \(\sigma\),
and \(a_\sigma=\pm1/2\) for the exponent of \(\upsilon\).
The jumps of \(r_{i,\ell}\) are
\((m_i-1)/2-\mathcal P_\sigma(\tau_i)-\epsilon_i a_\sigma\),
and the jump of \(A_\ell\) is \(-a_\sigma-1/2\).
Thus the \(i,j\) summand has jumps
\((N-d_i)/2-\mathcal P_\sigma(\tau_i)+j\).
Their union is \((N-1)/2-\mathcal P_\sigma(\Pi)\). At \(\Phi\)
the elements of \(\mathcal P_\sigma(\Pi)\) are
\(\lambda_j+(N+1)/2-j\). The conjugate embedding gives their
negatives. This proves the displayed weight formulas.

Finally \(B_i=r_{i,\ell}A_\ell^{-\epsilon_i}\chi_\ell^{z_i}\)
satisfies \(B_i^c\simeq B_i^\vee\chi_\ell^{d_i-N}\), by
\(A_\ell A_\ell^c=\chi_\ell\). Pair indices \(j\) and \(d_i-1-j\)
in \eqref{ambient16-construction} to obtain the asserted global
duality.
\proofcode{, formal context}{\rangeref{Lib/GaloisRep/Main/AllRanks}{L782-L794}{AllRanks},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}, 
\src{Lib/GaloisRep/Main/AllRanks}{792}{Isotypic.attached_galRep}. Here attachment is performed on cuspidal blocks of the isobaric base change and their twists are assembled. The formal proof attaches the representation on the isotypic space by the all-rank unitary construction. The identification of the monodromy of each higher-rank cuspidal block above \(\ell\) uses \cite[Theorem~1.1]{caraianip} here}
\end{proof}

\begin{checkpointcorollary}[Galois representations for the ambient families]
\label{ambient16-source}
Every characteristic-zero Hecke eigensystem in a nonzero
simultaneous projected space used in
\texttt{BaseLevelOfLabel.}\allowbreak\nolinkurl{exists_baseLevel}
has a representation of
Theorem~\ref{ambient16-existence}, at every coefficient prime.
This applies to the even ranks $6r$ and $2z$ used in the
denominator argument, at all its auxiliary principal levels.
The representation can be chosen from a single automorphic
constituent retaining all old labels and all auxiliary finite
type conditions imposed on that eigensystem.

After twisting by the source's lifted normalizer
\[
 \nu_{O,\ell}
 =\operatorname{avatar}\!\left(
     \mu^{-1}(x/\bar x)\upsilon(x)^{\rho}
                         |x|^{\rho/2}\right),
 \qquad \rho=\operatorname{rank}W,\quad t=N-\rho,
\]
one obtains the required duality
$(\nu_{O,\ell}R)^c\simeq
 (\nu_{O,\ell}R)^\vee\chi_\ell^{1-t}$
and the labelled Hodge numbers obtained by subtracting the infinity exponents of the twisting character (\texttt{normalisedJumps} in Lean).
At the old places its local type is precisely
\[
               a_w(X)(X-1)^t,
 \qquad a_w=\texttt{scaledTypePoly},\quad a_w(1)\ne0,
\]
with zero monodromy.  At an auxiliary determinant-block place,
the local assertions of Lemma~\ref{parahoric15-zero-monodromy}
apply.  Off the designated level, the representation is
unramified away from $\ell$ and crystalline above $\ell$.
\end{checkpointcorollary}

\begin{proof}
The actual group is $U(\operatorname{stdSpace}E,N)$, compact
at every infinite place, and its weight is
$(O.\mathrm{columnCount},O.\mathrm{detExp})$.
Since \(5\mid5040\), the field \(E\) contains a primitive
fifth root \(\zeta_5\). Hence \(F\) contains
\(\mathbb Q(\zeta_5+\zeta_5^{-1})=\mathbb Q(\sqrt5)\).
This verifies the degree hypothesis in Theorem~\ref{ambient16-existence}.  Its actual Weil
data use the character constructed in
Lemma~\ref{ambient16-splitting-existence};
Lemma~\ref{ambient16-parity-character} gives its algebraic avatar.
Repeated entries of an algebraic highest weight cause no
problem, as the shifted parameters are distinct.

The source construction produces one nonzero form satisfying
the eigensystem and all projectors simultaneously.  At fixed
level and weight the discrete decomposition is a finite direct
sum.  Projection to each automorphic isotypic summand commutes
with the finite-group projectors and with the Hecke operators.
At least one projected component is nonzero; choose its
irreducible constituent once, retaining every local condition.
This justifies applying the theorem to the entire simultaneous
type, rather than selecting separate constituents at separate
places.  A previously selected continuous semisimple
representation with the same unramified Hecke traces is
isomorphic to the resulting one by
Lemma~\ref{attachment14-trace-determines}.

The lifted normalizer is exactly
\texttt{normalizingAvatar} of
\texttt{SelmerHypotheses.lean}, using
\texttt{HasWeight.inv.toAlgebraic} with $k=-\rho,j=0$.
It is not the main-row twisting character.
Here $\mu=O.\mathrm{charW}$ has trivial finite tame part, so this
algebraic character is finite-unramified.  It satisfies
$\nu_{O,\ell}\nu_{O,\ell}^c=\chi_\ell^{\rho}$.
This proves the new duality exponent, and the labelled Hodge
numbers shift by minus its algebraic infinity exponents,
which is the definition of \texttt{normalisedJumps}.

At the old places, the projected type is exactly the mixed
Green and single trivial determinant block of
Proposition~\ref{mixed16-source}.
Theorem~\ref{mixed16-llc} gives the automorphic inertial
polynomial and $N=0$; item~4 of
Theorem~\ref{ambient16-existence} and
Corollary~\ref{mixed16-galois} give the actual Galois and period
assertions at every $\ell$.  The same reasoning uses
Lemma~\ref{parahoric15-zero-monodromy} at a projected
auxiliary determinant-block place.  The normalizer has trivial
Weil inertia, so none of these types changes.
The nonsplit finite places are unramified for $E/F$ and the
designated maximal compact is hyperspecial by the field and
lattice argument of the preceding section.  The level
is spherical there and at the remaining off-level places.
Labesse's unramified local matching and item~5 therefore give
the last assertion.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\paragraph{Scope of the construction.}
An unrestricted auxiliary principal level can contain finite
types with nonzero monodromy; the theorem constructs their
global representations as well but does not assert $N=0$ for
all such types.  Zero monodromy above is used precisely in the
specified mixed and determinant-block sectors.  A residual
block with $d_i>1$ produces a generally nonpure direct sum in
\eqref{ambient16-construction}; no purity of the full ambient
representation is asserted or needed.  The construction supplies
the missing global realization and its stated local properties.
It does not identify every ambient eigensystem as a theta lift
or establish the nonvanishing of any particular theta lift.

\subsection{The integral actions used by the denominator argument}
\label{actions16-section}

Two lattices occur. The Hecke operators act on the integral lattice of
definite forms. Each attached Galois representation has its own stable
lattice. The Ribet argument uses the actions on these lattices through
their common scalar Hecke eigenvalues.

\begin{checkpointproposition}[The denominator operators preserve the forms lattice]
\label{actions16-integral}
Fix one of the actual base spaces $B$, an allowed finite
Taylor--Wiles level $U$, and a sufficiently large finite coefficient
ring $O$.  Let $M_O$ be its lattice of integral definite forms,
as in Lemma~\ref{hecke14-evaluation-lattice}, and let $\mathbb T$
be the algebra of scalar eigensystem tuples preserving $M_O$.
The following are actual integral operators on the indicated
spaces:
\begin{enumerate}
 \item The scalar Hecke tuples in
 Theorem~\ref{hecke14-global-coefficients} and
 Corollary~\ref{hecke14-operators}, once the rational attached
 representations and their normalized Frobenius polynomials
 are available.
 \item The action of
 $\prod_{u\in U}\operatorname{GL}_N(k_u)$ on the principal-level
 forms, given by integral right translation.
 \item The weighted line norms and their compositions
 $p(\widetilde U_u)L_u$ used in
 Theorem~\ref{first5-local-operator}.
 \item The stabilizer-cleared norm sections of
 Lemma~\ref{ribet4-norm-stabilizers} and the old type projector
 multiplied by its prescribed finite-group-order factor.
\end{enumerate}
The residue and local Hecke operators commute with the scalar
$\mathbb T$ action.  These constructions require no Galois
matrix action on $M_O$.
\end{checkpointproposition}

\begin{proof}
For the first assertion, use the fixed finite integral forms
lattice, not just the coordinatewise integrality of eigenvalues.
The good Frobenius coefficient operators preserve this lattice;
simultaneous Frobenius approximation and the closedness in
Lemma~\ref{hecke14-closed-algebra} put all characteristic
coefficients, determinants and tied traces in $\mathbb T$.
This is exactly Theorem~\ref{hecke14-global-coefficients}.

At a new place $u$, a lift of a residue matrix lies in
$\operatorname{GL}_N(\mathcal O_{E_u})$.  Two lifts differ by
the principal congruence subgroup and therefore act identically
on principal-level forms.  Right translation preserves the
integral-coordinate condition, the fixed old type, and the other
local levels.  This gives the second action and its group law.
The new places avoid $\ell$ and the old level; translations
supported there have trivial coefficient-prime components.

The weighted norm $L_u$ is a finite integral combination of these
translations.  Its image is fixed by the pro-$p$ Iwahori $I_1$.
The counting operator $[I_1DI_1]$ is a finite sum of translations,
maps $I_1$-fixed vectors to $I_1$-fixed vectors, and preserves
integral coordinates because $u\nmid\ell$.
Consequently each integral polynomial in the normalized operator
$\widetilde U_u$ has the same properties on this image.  Its
normalizing scalar is an $\ell$-adic unit, as checked in
Lemma~\ref{parahoric15-normalizer}.  The subgroup fixing
principal-level forms is contained in $I_1$, and the levels
away from $u$ commute with these translations.  Thus
$p(\widetilde U_u)L_u$ preserves the required principal-level
space and its integral lattice.  This is the module on which
the first-order calculation of \S\ref{first5-section} acts.

For the norm section, the orbit-stabilizer calculation in
Lemma~\ref{ribet4-norm-stabilizers} gives the specified clearing
factor; there is no division by a possibly nonunit stabilizer
order.  For an old finite type $\sigma$ on a finite group $H$,
the projector is
\[
       e_\sigma=
       \frac{\dim\sigma}{|H|}
               \sum_{h\in H}\operatorname{tr}\sigma(h^{-1})\,h.
\]
Its character values are algebraic integers.  The chosen
finite-group-order multiple of $e_\sigma$ therefore preserves
the integral lattice.  For a tuple, take the product of these
finite groups.  The old integral right translations and tame
character factors preserve the integral-coordinate lattice also
when $\ell$ is an old prime.  This is the type-projector
calculation preceding Theorem~\ref{ribet4-eigenline-reduction}.

Every local translation preserves the almost-everywhere Hecke
isotypic spaces, since it commutes with all good Hecke operators
away from its support.  On each such space a scalar Hecke tuple
acts by its defining scalar.  Hence each of the local operators
commutes with $\mathbb T$, as asserted.
\proofcode{, formal context}{\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

In Lean, these objects are respectively
\texttt{systemAction}, \texttt{heckeAlgebra}, and
\texttt{heckeAction} in \nolinkurl{Lib/GaloisRep/TaylorWiles.lean};
\texttt{residueRep} in the same file; the weighted operator
construction in \texttt{TiedTraces.lean} together with
\nolinkurl{exists_localOperators_aeval_hecke}; and the norm-section
and type-projection constructions in \texttt{TaylorWiles.lean}
and \texttt{BaseLevelOfLabel.lean}.  The source uses separate
finite-coefficient Galois lattices in
\texttt{RibetElement.lean}.  The integral auxiliary quadratic
on each of those lattices is
Theorem~\ref{auxiliary14-integral-quadratic}.

The denominator calculation now applies the local trace and Frobenius
identity for each eigensystem to these integral operators.

\subsection{Galois representations at the levels used for the denominator bound}
\label{assembly16-section}

The family required by the denominator argument is larger than
its distinguished lift subset.  It is, however, narrower in rank
than the source's general \texttt{AllRanks} theorem.  For a main
descent pair its source rank, string length and target rank are
$(\rho,t,N)=(r,5r,6r)$; for an original main pair they are
$(1,2z-1,2z)$.  All target groups are the standard definite
unitary groups.  We apply the preceding constructions to
every eigensystem at a fixed allowed level, retaining that
distinction between the full family and the lift subset.

\begin{checkpointtheorem}[Galois and Hecke properties of the ambient eigensystems]
\label{assembly16-ambient-family}
Fix actual admissible data, one of the pairs just described, an
allowed old label tuple, a tame twist $\vartheta$, and a coefficient
prime $\ell$.  Let $B$ be the resulting base space, and let $U$
be either the empty level or any of the additional principal
levels used in the denominator construction. Let $Y$ be the set of Hecke eigensystems occurring in $B$ at level $U$ (in Lean, $B.\mathrm{Eigensystem}(U)$). Let $S$ be the union of the twist places $\vartheta.Q$, the places of $U$, and their conjugates under the CM involution.
In \eqref{assembly16-isRepOfType}, $O$ denotes the descent pair and $J_O(\sigma)$ is its multiset of normalized filtration jumps at the embedding $\sigma$, as in Corollary~\ref{ambient16-source}. Write $a_w$ for the scaled type polynomial at an old place $w$. The predicate \texttt{IsRepOfType} specifies conjugate duality, filtration jumps, ramification, and the labeled inertia condition at the old places \Slink{New/Congruences/GaloisRepresentations/SelmerHypotheses}{L630-L638}{(definition of the local type)}.
For every $x\in Y$, there is a normalized continuous
semisimple representation $R_x$ of rank $N=\rho+t$ satisfying
\begin{equation}
 \texttt{IsRepOfType}\left(
 O,t,J_O,\{a_w(X)(X-1)^t\}_w,S,R_x\right),
 \qquad J_O=\texttt{normalisedJumps}(O),
 \label{assembly16-isRepOfType}
\end{equation}
where $a_w(1)\ne0$.

Write $\vartheta.\mathrm{invAvatar}$ for the inverse $\ell$-adic character associated to $\vartheta$. At every twist place and its conjugate, the following identity holds on every stable coefficient lattice:
\begin{equation}
 \bigl(R_x(g)-\vartheta.\mathrm{invAvatar}(g)I\bigr)
                        \bigl(R_x(g)-I\bigr)=0
       \quad(g\in I_w).
 \label{assembly16-all-quadratics}
\end{equation}
At a new principal-level place the determinant and admissible
line-parahoric sectors satisfy the scalar-inertia and normalized
Frobenius/Hecke identities of \S\ref{parahoric15-section}.
No zero-monodromy assertion is made for an unrestricted sector
at such a place.

At each fixed finite level, one finite coefficient field and its
ring of integers $\mathcal O$ suffice for all $x\in Y$, the distinguished summands and the required
character strings.  The normalized characteristic coefficients,
determinants and tied traces belong to the actual scalar integral
Hecke algebra.  The operators of
Proposition~\ref{actions16-integral} therefore have their stated
local trace identities on that lattice of forms.
\end{checkpointtheorem}

\begin{proof}
The base space consists of the simultaneous old tuple projection
and prescribed level-character space.  At a fixed additional
level it is finite-dimensional.  The definition of $Y$ requires
a nonzero form in every listed eigensystem.  Apply
Corollary~\ref{ambient16-source} to one constituent of that
simultaneously projected space.  This produces every $R_x$,
without assuming that $x$ is a theta lift.

We verify the conditions in \eqref{assembly16-isRepOfType}. The construction gives continuity and semisimplicity, and
semisimplicity gives a nondegenerate trace pairing on the image
algebra by Lemma~\ref{attachment14-trace-semisimple}.
The lifted normalizer gives conjugate duality with exponent
$1-t$ and precisely $J_O$.
The old mixed type gives finite actual inertia away from $\ell$,
and potential crystallinity with the prescribed covariant period
polynomial at $\ell$, by
Corollary~\ref{mixed16-galois}.
At the conjugate old places use the duality identity; the
cyclotomic factor has trivial inertial period type.

All places in $\vartheta.Q$ and $U$ avoid the bad places,
which include every place above $\ell p_0p_1$.
Outside $S$ and the chosen old places and their conjugates,
the imposed level is maximal.  It is hyperspecial also at
nonsplit finite places by \S\ref{field15-section}.
Theorem~\ref{ambient16-existence} therefore gives
unramifiedness away from $\ell$ and crystallinity at places above $\ell$. This includes primes of the original modulus outside the old places and $S$. These facts give all three
local clauses of \texttt{IsConjSelfDualOfLevel}, at every place
outside $S$ or dividing $\ell p_0p_1$, and give the additional
old polynomial clause of \texttt{IsRepOfType}.

At $w\in\vartheta.Q$, the two whole determinant blocks have
characters $1$ and $\vartheta_w^{-1}$ of ranks $t$ and
$\rho$, with $\vartheta_w\ne1$.  These places are prime to
$\ell$.  Lemmas~\ref{parahoric15-zero-monodromy} and
\ref{parahoric15-actual-inertia}, using the full compatibility
now supplied by Theorem~\ref{ambient16-existence}, prove
\eqref{assembly16-all-quadratics} on the rational representation.
The lifted normalizer is unramified there.  Conjugate duality
proves the corresponding identity at $\bar w$; cyclotomic
inertia is one.  Injection of lattice endomorphisms into their
rationalization proves the integral identity, even if the two
characters become equal modulo the maximal ideal.  No division
by their difference is used.

At a new place, principal level alone imposes no such type.
When a determinant or line-parahoric projection is nonzero,
choose an automorphic constituent in that projected subspace.
The constructed representation for it is isomorphic to $R_x$
by semisimple trace uniqueness.  It therefore supplies the
compatibility required in Lemma~\ref{parahoric15-line-hecke}
and in the determinant-block calculation.  The trace-action
argument and lifted normalization in
\S\ref{parahoric15-section} apply to exactly the projections
used by the first-order operator; they do not impose their
conclusion on all principal-level forms.

There are finitely many $x$ at this level, and every constructed
representation has finite coefficients.  Take their coefficient
compositum together with those for the finite main family and
the required roots of unity.  Compactness supplies stable
lattices, retaining any already specified ones.  The good
Frobenius polynomials have the actual source normalization by
Theorem~\ref{ambient16-existence} and the lifted-character
calculation of \S\ref{parahoric15-section}.
Theorem~\ref{hecke14-global-coefficients} and
Corollary~\ref{hecke14-operators} therefore place the scalar
tuples in the integral Hecke algebra.  Apply the local identities
on each isotypic sector of the concrete forms module of
Proposition~\ref{actions16-integral}; the sectors span that
module rationally, and integrality preserves the same identities
on its lattice.  This proves the last assertion.
\proofcode{, formal context}{\rangeref{New/Congruences/FirstOrder/TraceRelations}{L770-L850}{TraceRelations},
\rangeref{New/Congruences/FitTwistsExist}{L415}{FitTwistsExist}}
\end{proof}

\begin{checkpointcorollary}[The local bound for the full ambient family]
\label{assembly16-local-allowance}
In Theorem~\ref{assembly16-ambient-family}, all ambient
representations belong to the common local classes used by the
original relation construction.  Suppose a selected realized
main row of rank $\rho\in\{r,1\}$ has the fixed old type
and weight profile of this lift setting, as in
Theorem~\ref{assembly15-main-selmer} or
Theorem~\ref{rankone16-selmer}.
Those classes also contain this actual main row,
its unramified-at-$\ell$ auxiliary twist, and the characters
$\chi_\ell^{-e}$ for $0\le e<t$.
For every specified stable lattice their defects satisfy
\[
 \delta_{v,\mathrm{main}}
       \le [E_v:\mathbb Q_\ell]\rho D_\ell,
 \qquad
 \delta_{v,e}\le [E_v:\mathbb Q_\ell]D_\ell/t_*.
\]
Thus whenever these are the summands in the original finite
relation family, its comparison colengths obey
\begin{equation}
 {\displaystyle
 \frac{L_{\mathrm{main}}+\sum_{0\le e<t}L_e}{v_O(\ell)}
   \le 2f\left(\rho+\frac{t}{t_*}\right)D_\ell
   \le 4f\rho D_\ell.}
 \label{assembly16-full-local-sum}
\end{equation}
The required class membership of the entire ambient family is
now proved, rather than left as an additional realization
antecedent.  The Selmer allowances for its actual main inputs are
\[
 \frac{\beta_T}{v_O(\ell)}\le(4f+3)r b_\ell,
 \qquad
 \frac{\beta_{R_p}}{v_O(\ell)}\le(4f+3)b_\ell,
\]
for the rank-$r$ row and original rank-one row respectively.
\end{checkpointcorollary}

\begin{proof}
Use the
\Slink{New/Congruences/FirstOrder/TraceRelations}{L770-L850}
{actual common local classes in the source}.
Their admissibility condition is crystalline off the old level
and potentially crystalline at old coefficient-prime places;
their allowed jumps are the fixed full ambient multiset $J_O$.
Their polynomial tests are those which annihilate the indicated
period element on every representation satisfying the same
\texttt{IsRepOfType} data.  Equation
\eqref{assembly16-isRepOfType} consequently puts every $R_x$
and every lattice in it in this class.

For the main row, Theorem~\ref{assembly15-main-selmer} or
Theorem~\ref{rankone16-selmer} supplies all the global and
local properties.  The identity
$J_O=J_{\mathrm{main}}\sqcup\{0,\ldots,t-1\}$ is the direct
\Slink{New/Congruences/GaloisRepresentations/BaseLevelOfLabel}{L330-L373}
{normalized-weight calculation};
it does not require a nonzero lift.
The direct sum with the prescribed Tate
string therefore has the full jump multiset $J_O$, the old polynomial
$a_w(X)(X-1)^t$, and the required duality exponent $1-t$.
The pairing of indices $e$ and $t-1-e$
verifies the last assertion for the character string.
Tensor the main part by $\vartheta.\mathrm{invAvatar}$ when
appropriate.  This character is unramified above
$\ell p_0p_1$, has jump zero, and has conjugate inverse,
so the same typed direct sum is available with that twist.
It follows that every universal polynomial test defining the
class also kills each of these direct summands.  Their jumps
lie in $J_O$ and their local admissibility is already proved.
This proves their class membership without asserting that every
ambient system has such a decomposition.

At an old coefficient prime the common period spectrum consists
of the $\rho$ scaled Green roots and $t$ copies of one.
It has at most $r+t_*$ members.  Each nontrivial root has order
dividing $\ell^d-1$ for some $d\le\rho\le r$; the
conjugate spectrum has the same order bound.  By
Proposition~\ref{mixed16-source}, the same tame extension works
for every multiplicity of the trivial block. Off the old level
all these representations are crystalline. The universal-polynomial class
can impose more tests than the class defined using just these
canonical annihilators.  It is therefore a subclass of the one
to which Theorem~\ref{assembly13-local-budgets} applies.
Restricting the test class enlarges its cup-orthogonal cocycle
module and can only decrease the quotient length defining the
defect.  The same bound thus applies to the actual source class
and its tested extensions.  No membership claim is made for
arbitrary extensions.

That theorem gives the two local defect bounds.  Summing local
degrees uses $[E:\mathbb Q]=2f$, and the character-string
contribution is $t/t_*$, so
Corollary~\ref{assembly13-summed-local} gives the first
inequality in \eqref{assembly16-full-local-sum}.  Since
$t\le t_*$ and $\rho\ge1$, one has
$\rho+t/t_*\le2\rho$, proving the second.
The stated Selmer estimates are precisely
Theorems~\ref{assembly15-main-selmer} and
\ref{rankone16-selmer}, with the cocycle conditions and bounds stated there.
\proofcode{}{\rangeref{New/Congruences/FirstOrder/TraceRelations}{L770-L850}{TraceRelations},
\rangeref{New/Congruences/GaloisRepresentations/BaseLevelOfLabel}{L330-L373}{BaseLevelOfLabel}}
\end{proof}

The occurrence of a distinguished nonzero lift, its full Hecke
factorization, and the required geometric maps remain the
separate hypotheses at the point where those maps are used.
When that full factorization is supplied,
Theorem~\ref{theta14-direct-realization} identifies its
semisimple representation with the displayed main part and
character string.  The current argument supplies all the
ambient representation and local-class hypotheses around it;
it does not manufacture that nonzero lift.

\paragraph{From the Hecke systems to critical values.}
\label{close16-frontier}
Theorem~\ref{assembly16-ambient-family} and
Corollary~\ref{assembly16-local-allowance} put the ambient eigensystems
in the common local classes. The integral action is on the forms lattice
of Section~\ref{actions16-section}. The remaining input to the common
twist comes from distributions of the critical Hecke values, including
the endpoint \(z=1\) in Corollary~\ref{ep19-all-prime-measures}.

\clearpage

\part{Hecke values, CM periods and theta derivatives}\label{part:localtheta}
The finite and archimedean estimates in \eqref{eq:gain} use a common CM
period. We relate this period to critical Hecke values and calculate the
valuations of the theta derivatives after a change of coordinates by
Frobenius. These valuations give the prime powers in \(S\).
\medskip

\section{Critical Hecke values and their integral distributions}\label{full:values}

\label{measure17-section}

The interpolation formula and Euler factors of \S\ref{measure4-section}
determine the twist measure up to a common scalar. For \(z\ge2\) we
calculate this scalar from the norm of a theta lift. At \(z=1\) the
functional equation expresses the interpolation formula as a product of
values at \(0\) and \(1\). The two Euler exponents and the single power
of the modulus norm follow from this product.

Fix a ramified critical pair \(p=(\nu,z)\) as in
\S\ref{measure4-section}. Thus \(1\le z\le t=5r\), and the weight
\(-c_\sigma\) of \(\nu\) at each infinite place satisfies
\(z\le c_\sigma\le4b\). For a weight-zero twist \(\tau\), put
\[
N_*=\prod_{w\in S_{\mathrm{ch}}}q_w,
 \qquad \chi_\tau(x)=(\nu\tau)(x/\bar x)^{-1}.
\]
Here \(q_w\) is the residue field order at \(w\). Each chosen place
is split over \(F\), its conjugate lies outside \(S_{\mathrm{ch}}\),
and the tame part of \(\nu\) is nontrivial there. For an auxiliary
modulus \(Q\) satisfying the coprimality and disjointness conditions
of \S\ref{measure4-section}, write \(NQ=\prod_{w\in Q}q_w\) and set
\[
 L_Q(s,\tau)=L^{S_{\mathrm{ch}}\cup Q}(s,\chi_\tau),
\]
with the omission convention of \eqref{measure4-ratio}.  The symbol
$R(\tau)\subseteq Q$ denotes the set at which its tame part is
nontrivial; it is the minimal tame modulus, even when $\tau$ has a
nontrivial unramified component.

\begin{checkpointlemma}[The root number of the anticyclotomic twists]
\label{measure17-root-number}
The character $\chi_\tau$ is unitary, is trivial on
$\mathbb A_F^\times$, and satisfies
$\chi_\tau^c=\chi_\tau^{-1}$.  Its finite conductor is
\begin{equation}
 \mathfrak f(\chi_\tau)
   =\prod_{w\in S_{\mathrm{ch}}\cup R(\tau)}\mathfrak p_w\mathfrak p_{\bar w},
 \qquad
 N\mathfrak f(\chi_\tau)=(N_*\,N R(\tau))^2.
 \label{measure17-conductor}
\end{equation}
For the standard global additive character and self-dual local
measures its global root number is $+1$.
Moreover $L_Q(s,\tau)>0$ for every real $s>1$, and
$L_Q(1,\tau)>0$.
\end{checkpointlemma}

\begin{proof}
The definition through \(x/\bar x\) gives unitarity, triviality on
\(\mathbb A_F^\times\), and \(\chi_\tau^c=\chi_\tau^{-1}\). The two
characters at a split pair are inverse. At the old ramified places and
at the places in \(R(\tau)\) both are tamely ramified of conductor
exponent one. All other finite components are unramified. This gives
\eqref{measure17-conductor}.

Take \(\delta\in E^\times\) of trace zero. At a nonsplit finite place,
the additive character on \(E_v\) is obtained by trace from \(F_v\) and
\(\chi_{\tau,v}|_{F_v^\times}=1\). The local theorem of
Fr\"ohlich and Queyrut \cite[Theorem~3]{fqroot} gives
\(W_v=\chi_{\tau,v}(\delta)\). At a split place,
\(\delta=(b,-b)\) and the two local factors have product
\(W(\lambda)W(\lambda^{-1})=\lambda(-1)=\chi_{\tau,v}(\delta)\).
At a complex place over a real place of \(F\), the angular exponent
\(2c_\sigma\) gives \(i^{2c_\sigma}=(-1)^{c_\sigma}
=\chi_{\tau,v}(\delta)\). Multiplication gives the global root
number \(\chi_\tau(\delta)=1\).

For real \(s>1\) each unramified split pair contributes a positive
absolute square. A nonsplit finite place is unramified in \(E/F\)
by Lemma~\ref{field15-etale-basis}. Its uniformizer lies in \(F_v\),
so the unramified character there is trivial and its Euler factor is
positive. Removing finitely many pairs preserves positivity.
The nonzero angular weights make \(\chi_\tau\) nontrivial and give
Hecke nonvanishing at \(1\) as in Lemma~\ref{lem:theta-vanishing-descent}.
The omitted Euler polynomials are nonzero there. Continuity now gives
\(L_Q(1,\tau)>0\).
\proofcode{, comparison}{Lean proves nonvanishing for the same imprimitive
twists in \rangeref{New/OneLift/HeckeValues/TwistedRatio}{L128-L142}{TwistedRatio}.
Its functional equation compares absolute values on a real interval.
The signed calculation above uses the local theorem of Fr\"ohlich and
Queyrut at nonsplit finite places.
\rangeref{Lib/SiegelWeil/Tower/FunctionalEquation}{L362-L378}{FunctionalEquation}}
\end{proof}

\begin{checkpointproposition}[The exact functional-equation factor at the point one]
\label{measure17-functional-equation}
Use $\Gamma_{\mathbb C}(s)=2(2\pi)^{-s}\Gamma(s)$ and let
$d_E$ be the absolute discriminant of $E$.  Define the fixed
positive constant
\begin{equation}
 \kappa_p=|d_E|^{1/2}N_*
                   \prod_{\sigma\in\Phi}\frac{c_\sigma}{2\pi}.
 \label{measure17-kappa}
\end{equation}
For every primitive twist of modulus $Q$, including the
unramified characters at $Q=\varnothing$,
\begin{equation}
       L_Q(0,\tau)=\kappa_p\,NQ\,L_Q(1,\tau).
 \label{measure17-zero-one}
\end{equation}
Both sides are nonzero.  In particular
\begin{equation}
 \frac{L_Q(0,\tau)L_Q(1,\tau)}
      {L_\varnothing(0,1)L_\varnothing(1,1)}
       =NQ\left(
          \frac{L_Q(1,\tau)}{L_\varnothing(1,1)}\right)^2.
 \label{measure17-product-ratio}
\end{equation}
\end{checkpointproposition}

\begin{proof}
For a primitive twist all omitted places are genuinely
ramified.  Their local $L$-factors are identically one, so
$L_Q(s,\tau)$ is the primitive finite $L$-function, also at
$s=0$.  Tate's completed function in these conventions is
\[
 \Lambda(s,\chi_\tau)
  =\bigl(|d_E|N\mathfrak f(\chi_\tau)\bigr)^{s/2}
       \prod_{\sigma\in\Phi}\Gamma_{\mathbb C}(s+c_\sigma)
       L(s,\chi_\tau).
\]
Its functional equation is
$\Lambda(s,\chi_\tau)=\Lambda(1-s,\chi_\tau^{-1})$ by
Lemma~\ref{measure17-root-number}.
Conjugation permutes the finite primes and the infinite places,
so $L(s,\chi_\tau^{-1})=L(s,\chi_\tau)$; the gamma products
also agree.  These identities initially hold in the convergent
half-plane and then by continuation.

Evaluate the functional equation at $s=0$.  There is no
archimedean pole, because every $c_\sigma\ge1$.  The ratio of
the gamma factors is
\[
 \prod_\sigma
 \frac{\Gamma_{\mathbb C}(1+c_\sigma)}
      {\Gamma_{\mathbb C}(c_\sigma)}
   =\prod_\sigma\frac{c_\sigma}{2\pi},
\]
and the conductor square root is
$|d_E|^{1/2}N_*NQ$.  This proves
\eqref{measure17-zero-one}.  Nonvanishing follows from the
positivity at $1$ and $\kappa_p>0$.  Divide by the identity
at the trivial twist to obtain \eqref{measure17-product-ratio}.
In particular no unramified factor $1-1$ has been suppressed:
the hypothesis that the original pair is ramified at every
chosen place is used precisely here.  The analytic background
is the same Tate functional equation cited in
Lemma~\ref{lem:theta-vanishing-descent}; the computation retains
its discriminant, conductor, and gamma factors explicitly.
\proofcode{, formal context}{\rangeref{New/OneLift/HeckeValues/TwistedRatio}{L173-L189}{TwistedRatio},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointtheorem}[The unique normalized analytic values at every labelled modulus]
\label{measure17-canonical-values}
For every allowed $Q$ and every tame character with that labelled
modulus, put
\begin{equation}
 G_Q(\tau)=
 \begin{cases}
 \displaystyle\frac{L_Q(z,\tau)}{L_\varnothing(z,1)},&z\ge2,\\[6pt]
 \displaystyle\frac{L_Q(0,\tau)L_Q(1,\tau)}
                    {L_\varnothing(0,1)L_\varnothing(1,1)},&z=1.
 \end{cases}
 \label{measure17-G}
\end{equation}
Then $G_\varnothing(1)=1$.  It satisfies the exact Euler rule
\eqref{measure4-complex-norm}, with exponents $\{z\}$ for
$z\ge2$ and $\{0,1\}$ for $z=1$.  At primitive twists it
satisfies
\begin{equation}
 G_Q(\tau)=(NQ)^m R_{p,1}(\tau)^{m+1},\qquad
 m=\begin{cases}0,&z\ge2,\\1,&z=1.\end{cases}
 \label{measure17-G-primitive}
\end{equation}
Conversely, every family satisfying primitive interpolation and the
Euler rule of \S\ref{measure4-section} satisfies
\begin{equation}
                    F_Q(\tau)=F_\varnothing(1)G_Q(\tau)
 \label{measure17-uniqueness}
\end{equation}
at all labelled moduli.  This conclusion does not assume
integrality or the existence of a theta lift.
\end{checkpointtheorem}

\begin{proof}
All denominators in \eqref{measure17-G} are nonzero by the
preceding results.  If a place $u$ is inserted without changing
the character, put $a=(\nu\tau)^E(\varpi_u)$.  The two newly
removed Euler factors give, for any argument $s$ in question,
\[
 L_{Q\cup\{u\}}(s,\tau)
  =L_Q(s,\tau)(1-aq_u^{-s})(1-a^{-1}q_u^{-s}).
\]
This holds at $s=0$ by continuation of the identity from the
convergent half-plane; it does not divide by either factor.
Applying it to one value or the product of two values proves
the stated Euler rule.  Positivity removes the absolute values
in the ratio for $z\ge2$.  For $z=1$, use
\eqref{measure17-product-ratio} and positivity at $1$.

For uniqueness, first relabel $\tau$ by $R(\tau)$.
It is a primitive twist at that modulus, including when the
modulus is empty.  Interpolation determines its value there.
Insert the remaining places of $Q\setminus R(\tau)$ one at
a time.  Both proposed families satisfy the same Euler rule,
so their values agree after each insertion.  The factors
commute, and no nonzero-factor hypothesis is needed.  In
particular a padded modulus can have $G_Q(\tau)=0$ at $z=1$
when a newly omitted factor at zero is $1-a=0$.
\proofcode{, formal context}{\rangeref{New/OneLift/HeckeValues/TwistedRatio}{L173-L189}{TwistedRatio},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\paragraph{The common period.}
Equation \eqref{measure17-uniqueness} leaves one scalar to determine.
For \(z\ge2\) it is the value at the trivial twist of the integral family in Theorem~\ref{measure18-geometric-fourier} (\texttt{integralAlgebraicPart} in Lean). The
\Slink{New/OneLift/HeckeValues/TwistedRatio}{L173-L189}
{formula for the common theta scale} expresses the family as a
constant times \(L_Q(z,\tau)\), independently of \(Q\) and \(\tau\).
At \(z=1\), let \(g_*\) be the product of group orders in
\eqref{inertia8-group-order-definition} with \(h=rt\). Suppose
\(N\in\mathbb C^\times\) and \(C_p\in\mathbb R^\times\) satisfy the
determinant-period comparison of \texttt{ClassSums},
\[
 F_Q(\tau)=|g_*N\Lambda_Q(\tau)|^2,\qquad
 C_p|\Lambda_Q(\tau)|^2=N_*NQ\,L_Q(1,\tau)^2
\]
at primitive twists.  Then the precise analytic product scale is
\begin{equation}
 F_Q(\tau)=
       \frac{g_*^2|N|^2N_*}{C_p\kappa_p}
                       L_Q(0,\tau)L_Q(1,\tau).
 \label{measure17-geometric-scale}
\end{equation}
The Euler rules extend this identity to padded moduli.
This identifies the scale if the geometric period theorem is
proved; it does not prove the integrality of that period.
An alternative construction of a measure may have another
common nonzero scalar, since \eqref{measure17-uniqueness} and
the cancellation in \S\ref{measure4-section} retain exactly
the same normalized special-value ratios.

\begin{checkpointlemma}[Fourier coefficients at a fixed modulus]
\label{measure17-fourier}
Let \(T\) be the norm-one torus and let
\(A_Q=T(F)\backslash T(\mathbb A)/(T(F\otimes\mathbb R)K_Q)\),
where \(K_Q\) consists of integral norm-one ideles congruent to one
at the places of \(Q\). This finite ray class group has as its
characters the weight-zero tame characters of labelled modulus \(Q\).
For \(h\in A_Q\), put
\begin{equation}
 b_Q(h)=|A_Q|^{-1}\sum_{\tau\in\widehat A_Q}G_Q(\tau)\tau(h)^{-1}.
 \label{measure17-fourier-coefficients}
\end{equation}
The group-ring element with character values \(G_Q\) is uniquely
\(\sum_h b_Q(h)[h]\). Write \(\mathrm{integralAway}(NQ)\) for the
set of complex numbers integral at every embedding into
\(\mathbb C_\ell\) for every prime \(\ell\nmid NQ\).
For \(C\in\mathbb C\), there is a sum of torus points with coefficients
integral away from \(NQ\) and character values \(CG_Q\) if and only if
\begin{equation}
       C b_Q(h)\in\mathrm{integralAway}(NQ)\qquad(h\in A_Q).
       \label{measure17-global-integrality}
\end{equation}
The same equivalence holds for integrality at a single embedding.
\end{checkpointlemma}

\begin{proof}
Finiteness is the class-number theorem for tori. Triviality on the
archimedean group and on \(K_Q\) is precisely the stated condition
on the characters. Orthogonality gives Fourier inversion
\eqref{measure17-fourier-coefficients}. Collecting the coefficients
of any sum of torus points by their classes then gives \(Cb_Q(h)\).
Conversely, take one representative of each class with coefficient
\(Cb_Q(h)\).
\proofcode{, comparison}{Lean uses representatives on the torus.
Fourier inversion here collects them in the finite quotient.
\rangeref{New/OneLift/HeckeValues/AlgebraicPartIntegrality}{L54-L64}{AlgebraicPartIntegrality}}
\end{proof}

\begin{checkpointtheorem}[A uniform bound for the Fourier coefficients]
\label{measure17-uniform-criterion}
Fix \(\ell\) and the coefficient isomorphism
\(\iota:\mathbb C\simeq\overline{\mathbb Q}_\ell\) of
\S\ref{measure4-section}.
Suppose that for all auxiliary moduli avoiding the bad places for
\(\ell\) and all \(h\in A_Q\) one has
\begin{equation}
       v_\ell(\iota(b_Q(h)))\ge -B
       \label{measure17-uniform-bound}
\end{equation}
with one constant \(B\), where \(v_\ell(\ell)=1\).
For any integer \(M\ge\max(0,B)\), the family
\begin{equation}
             F_Q(\tau)=\ell^M G_Q(\tau)
             \label{measure17-integral-family}
\end{equation}
is integral at \(\iota\) and satisfies the interpolation and Euler
relations of \S\ref{measure4-section}, with base value \(\ell^M\).
Conversely, the existence of such an integral family with any
nonzero base value implies \eqref{measure17-uniform-bound}.
\end{checkpointtheorem}

\begin{proof}
The coefficients \(\ell^Mb_Q(h)\) are integral at \(\iota\) by
\eqref{measure17-uniform-bound}. Lemma~\ref{measure17-fourier}
realizes \eqref{measure17-integral-family} at every modulus. The
scalar is independent of \(Q\), so Theorem~\ref{measure17-canonical-values}
gives the primitive values and the Euler rule at padded moduli,
including when an inserted factor vanishes. Conversely, the same
theorem identifies any such family with \(CG_Q\), where
\(C=F_\varnothing(1)\ne0\). The integrality of \(Cb_Q(h)\) gives
\eqref{measure17-uniform-bound} with \(B=v_\ell(\iota(C))\).
\proofcode{, comparison}{Lean constructs a family integral at every
coefficient prime away from the modulus. Here one power of \(\ell\)
clears all levels at the fixed embedding.
\rangeref{New/Congruences/Selmer/ClassSums}{L58-L77}{ClassSums},
\rangeref{New/Congruences/Selmer/ClassSums}{L358-L385}{ClassSums}}
\end{proof}

\begin{checkpointlemma}[Products and adjoints in the finite class group]
\label{measure17-convolution}
For \(U=\sum_h u_h[h]\in\mathbb C[A_Q]\), put
\(\|U\|_\iota=\max_h|\iota(u_h)|_\ell\),
\(U^*=\sum_h\bar u_h[h^{-1}]\), and
\(\widehat\iota=\iota\circ\overline{\phantom z}\).
For \(U,V\in\mathbb C[A_Q]\) and \(\tau\in\widehat A_Q\),
\[
 \|UV\|_\iota\le\|U\|_\iota\|V\|_\iota,\qquad
 \|U^*\|_\iota=\|U\|_{\widehat\iota},\qquad
 \tau(UU^*)=|\tau(U)|^2 .
\]
\end{checkpointlemma}

\begin{proof}
The coefficient of \([h]\) in \(UV\) is \(\sum_{ab=h}u_a v_b\);
apply the ultrametric inequality. Inversion permutes \(A_Q\), and
\(\tau(h^{-1})=\overline{\tau(h)}\), which gives the two identities.
\proofcode{, comparison}{Lean expands the squared norm as a double
sum over representatives. The product above groups its terms by
their class in \(A_Q\).
\rangeref{New/OneLift/HeckeValues/AlgebraicPartIntegrality}{L66-L84}{AlgebraicPartIntegrality}}
\end{proof}

\begin{checkpointcorollary}[The fixed-prime special-value bound]
\label{measure17-fixed-prime-system}
If \eqref{measure17-uniform-bound} holds for a critical pair at
\((\ell,\iota)\), Theorem~\ref{measure4-system-ratio} holds for
that pair and embedding with allowance
\(2v_\ell(1-b)+c/(m+1)\le4v_\ell(q_w-1)+c\).
\end{checkpointcorollary}

\begin{proof}
Apply the group-ring construction of
Lemmas~\ref{measure4-group-ring} and~\ref{measure4-norm-and-inertia}
to \eqref{measure17-integral-family}. It uses integrality only at
\(\iota\), for moduli prime to \(\ell\), and gives
\[
 A_0=\ell^M,\qquad \beta=M+2|\mathcal I|v_\ell(b-1),\qquad
\psi_\xi(\Theta_Q)=\ell^M(NQ)^m\iota(R_{p,\delta}(\xi))^{m+1}.
\]
The conductor factor \((NQ)^m\) is an \(\ell\)-adic unit.
If \(v_+(\psi_\xi(\Theta_Q))\le\beta+c\), Lemma~\ref{measure4-cancel}
cancels \(v_\ell(A_0)=M\), giving
\[
 (m+1)v_+\bigl(\iota(R_{p,\delta}(\xi))\bigr)
 \le 2|\mathcal I|v_\ell(b-1)+c\le4v_\ell(q_w-1)+c.
\]
\proofcode{}{\rangeref{New/Congruences/Selmer/LValueSystems}{L185-L230}{LValueSystems},
\rangeref{New/Congruences/Selmer/LValueSystems}{L367-L407}{LValueSystems}}
\end{proof}

\paragraph{Uniformity in the auxiliary conductor.}
The normalized values at every modulus use the same base value.
Corollary~\ref{measure18-positive-point-systems} obtains it from the
rank-one lift for \(z\ge2\). At \(z=1\) the determinant-period
comparison of Theorem~\ref{ep19-endpoint} supplies it.

For comparison, Kings and Sprang prove an integrality theorem for
smoothed partial Hecke values of critical infinity type
\cite[Definition~4.1 and Corollary~4.13]{kingssprang}. For the finite
conductor \(\mathfrak f_0\) of the initial character over \(E\), that
comparison applies at primes \(\ell\nmid |d_E|N\mathfrak f_0\).
Here the twist must be chosen at every coefficient prime.
The theta kernels give the required coefficients at all these
primes, including the primitive conductor factor at \(z=1\)
in Corollary~\ref{ep19-all-prime-measures}.

\subsection{Finite gluing and the exact denominator at the level prime}
\label{theta17-section}

We expand the finite part of the short lift and calculate the
denominator of its Fourier operator at the level prime \(N\).
Both calculations are homogeneous in the vacuum scalar. Integrality
of the normalized CM jets for this scalar follows from
Corollary~\ref{cm18-level-prime-jets} and
Theorem~\ref{vac20-original-bound}.

Write $m=2h$, $n_j=k+j(t+1)$, and $f=[E:\mathbb Q]/2$.
The level prime $N$ splits completely in $E$.
Let $S$ be the primes dividing $\pi_N$, where
$\pi_N\overline{\pi_N}=N$; hence $S$ contains one member of
each conjugate pair above $N$ and $|S|=f$.
A second such set, denoted $\Sigma$, will specify a
Schr\"odinger model.  In the $N$-adic application $\Sigma$ consists
of the conjugates of the primes induced by the chosen finite
embedding and the CM type.  Put
\[
 R_\Sigma=\prod_{w\in\Sigma}\mathbb F_N,\qquad
 O_\Sigma=\prod_{w\in\Sigma}\mathcal O_{E_w}.
\]
An overline on an integral local matrix in the formulas below
means residue reduction.  The bar on a place, on $\pi_N$, or
on an adelic pole vector means the CM conjugation.
Use the self-dual additive character of the fixed Weil data.
Its restriction at these places has conductor $O_\Sigma$.
For residues $c\in R_\Sigma$, our sign convention is
\[
 \psi_N(c)=\psi_0(-\widetilde c/N).
\]
The lift uses the Haar measure of volume $1$ on its specified source
level.  The finite residue sums below are ordinary sums.

\begin{checkpointlemma}[The local gluing function, with its scalar]
\label{theta17-local-gluing}
Let $T:E^a\longrightarrow E^b$ and
$R:E^b\longrightarrow E^c$, where the source of $T$ and target of
$R$ have distinguished last basis vectors.  Glue their standard
local vacua by
\[
 {\cal G}_S=\sum_{y\in(\mathbb F_N^b)^S}
 H_T(-\widetilde y/N\text{ in the last column at }S)
 \otimes
 H_R(-\overline{\widetilde y/N}\text{ in the last row at }\bar S).
\]
Here $H$ is the normalized finite Heisenberg action.  In the model
at $\Sigma$, set
\[
 T'=T\,d_{a,S},\qquad R'=d_{c,\Sigma\setminus S}R,
\]
where $d_{a,A}$ is $\operatorname{diag}(1,\ldots,1,N)$ at
$\Sigma\cap A$ and $1$ elsewhere.  The resulting local function is
exactly
\begin{equation}
 {\bf1}_{T',R'\ {\rm integral}}\,
       \psi_N\bigl((\overline{R'T'})_{c,a}\bigr)
 =
 \sum_{z\in R_\Sigma^b}
       P_z(T')\,C_z(R'),
 \label{theta17-local-function}
\end{equation}
where
\[
 P_z(U)={\bf1}_{U\ {\rm integral},\ \overline U e_a=z},
 \qquad
 C_z(V)={\bf1}_{V\ {\rm integral}}\,
                 \psi_N(e_c^{\,t}\overline Vz).
\]
There is no factor $N^{-fb}$ in this identity.
\end{checkpointlemma}

\begin{proof}
It suffices to compute at a pair of conjugate places.
At $w\in\Sigma\cap S$, a residue $y$ contributes only if
the last column of $T$ minus $\widetilde y/N$ is integral;
the last row of $R$ must be integral.  Such a residue exists
precisely when $T d_{a,S}$ and $R$ are integral, and is then
unique, with $y$ the reduction of $NT e_a$.
Its Heisenberg phase is
$\psi_0(-e_c^{\,t}R\widetilde y/N)$.
Modulo $O_{E_w}$ this is
$\psi_0(-e_c^{\,t}RT e_a)$.

At $w\in\Sigma\setminus S$, the two roles are exchanged:
$T$ is integral and the last row of $R$ has a possible simple pole.
The unique residue is the reduction of $Ne_c^{\,t}R$.
The same phase $\psi_0(-e_c^{\,t}RT e_a)$ results.
All other rows and columns are integral in both cases.
Since the last corner of $R'T'$ equals
$N e_c^{\,t}RT e_a$, these are exactly the phase and support
on the left of \eqref{theta17-local-function}.

No half-pairing contributes a further phase: each translation
has only one of its two isotropic coordinates, and a vector
supported on $S$ has zero product with its conjugate.
Multiplying these calculations over the $f$ pairs proves the
first equality.  For integral $T'$, exactly one summand on the
right has $z=\overline{T'}e_a$; for nonintegral $T'$ every
summand vanishes.  This proves the second equality, including
its scalar.
\proofcode{}{\src{New/UpperBound/Objects/Columns}{456}{sum_translate_eq_gluedDatum},
\src{New/UpperBound/Objects/Columns}{522}{doubleLiftGluing_eq_sum_schrodingerOpAt},
\src{New/UpperBound/Objects/LiftLawsModuloN}{283}{gluedDatum_eq_sum}}
\end{proof}

The same identity holds with arbitrary outside Schwartz factors,
after first projecting each local factor to its vacuum.
Indeed the local invariant space is one-dimensional, so a
projected factor is a scalar times its standard vacuum.
Both sides of \eqref{theta17-local-function} have the same
scalar and the same outside factors.  This also shows that
replacing a vacuum by the project's normalized integral vacuum
does not change the gluing coefficient.

\begin{checkpointlemma}[Projection removes the gluing]
\label{theta17-projection}
Let $v_j$ be a translated integral vacuum whose translation
is integral above $N$.  If $P_{N,j}$ denotes projection to the
vacuum at all places above $N$, then
\[
 (P_{N,2i}\otimes P_{N,2i+1})
       {\cal G}_S(v_{2i}\otimes v_{2i+1})
       =v_{2i}\otimes v_{2i+1}.
\]
Moreover these projectors commute with the actions of the
integral source and target levels.  Consequently, if a glued
chain tensor is jointly invariant under these levels, its
unglued tensor is jointly invariant too.
\end{checkpointlemma}

\begin{proof}
Normalize the Haar measure of the integral Heisenberg lattice
to mass $1$.  Its average is the vacuum projector.
For a translated vacuum $H(z)v_0$, the integral Heisenberg
lattice acts by the character given by pairing with $z$.
Character orthogonality and self-duality of the lattice give
\[
 P_NH(z)v_0=
 \begin{cases}H(z)v_0,&z\text{ integral},\\0,&z\text{ not integral}.
 \end{cases}
\]
This statement is unchanged if $v_0$ is multiplied by any fixed
scalar.  In the gluing sum the first last-column translation
is integral above $N$ only for $y=0$.  Thus precisely the
zero residue survives, and its coefficient is $1$.
Integral changes of bases preserve the Heisenberg lattice and
its probability measure, so they commute with its projector.
Apply the tensor product of these commuting projectors to
the joint-invariance equation.
\proofcode{}{\src{New/UpperBound/Divisibility/ChainDatumExpansion}{86}{vacuumProjFinPart_gluedDoubleLiftDatum},
\src{New/UpperBound/Divisibility/ChainDatumExpansion}{390}{IsChainDatum.isInvariant_plainTensor}}
\end{proof}

\begin{checkpointtheorem}[Exact expansion and coefficient bound]
\label{theta17-chain-expansion}
Let $\Psi$ be a chain datum as in
\texttt{Columns.IsChainDatum}.  Thus its support consists of
translation tuples $x$ supported above $Mq$ and with
$\overline{\pi_M}x$ integral away from $q$, where $(Mq,N)=1$.
Its coefficients are integral away from $q$; when the twist
is trivial they satisfy, for every $\sigma\in\operatorname{Aut}(\mathbb C)$,
\[
 \sum_x|\sigma\Psi(x)|\le M^{3fmn_m^2}.
\]
There is an explicit coefficient family $\Psi'$ such that
the glued tensor for $\Psi$ equals the plain tensor for
$\Psi'$.  Its translations have possible new denominators
only above $N$.  For the trivial twist, and more generally
whenever the displayed coefficient bound for $\Psi$ holds,
\begin{equation}
 \sum_z|\sigma\Psi'(z)|
 \le
 M^{3fmn_m^2}
 N^{\,f\sum_{i<h}n_{2i+1}}
 =
 M^{3fmn_m^2}N^{\,f(hk+(t+1)h^2)}
 \le M^{3fmn_m^2}N^{fmn_m/2}.
 \label{theta17-expansion-size}
\end{equation}
Every coefficient of $\Psi'$ is integral away from $q$.
For the constructed scales the right side is at most
$\exp(x^{60})$ for all sufficiently large $x$.
The corresponding composite lifts are identical, with the
same final restriction and with no additional normalization scalar.
\end{checkpointtheorem}

\begin{proof}
For each $i<h$ choose
$y_i\in(\mathbb F_N^{n_{2i+1}})^S$.
Let $z(y)$ be the tuple with the gluing pole-column in slot
$2i$, the conjugate pole-row in slot $2i+1$, and zero elsewhere.
Because $(Mq,N)=1$, the original $x$ vanishes above $N$,
whereas $z(y)$ is supported above $N$.  The two Heisenberg
translations therefore have disjoint support, so their cocycle
is $1$.  Distributing the tensor products of the gluing sums
gives the exact identity
\[
 {\rm Glue}\left(\sum_x\Psi(x)\bigotimes_{j<m}H(x_j)v_j\right)
 =
 \sum_x\sum_y\Psi(x)\bigotimes_{j<m}H(x_j+z_j(y))v_j.
\]
Define
\[
 \Psi'(u)=\sum_{(x,y):\,x+z(y)=u}\Psi(x).
\]
This is a finite sum.  Its coefficients remain in every
valuation ring in which the original coefficients lie.
The triangle inequality after $\sigma$ gives
\[
 \sum_u|\sigma\Psi'(u)|
 \le \#\{y\}\sum_x|\sigma\Psi(x)|.
\]
There are exactly
$\prod_{i<h}N^{fn_{2i+1}}$ choices of $y$.
The equality and inequalities in
\eqref{theta17-expansion-size} follow from
$\sum_{i<h}(2i+1)=h^2$ and $n_{2i+1}\le n_m$.
Grouping coincident translations can only improve the bound.

To compare the exponents, use the bounds
$f\le x^{13}$, $n_m\le x^6$, $m\le2\sqrt x$,
$\log M\le22\log b$, $\log N\le25m\log b$, and
$\log b=x^{o(1)}$ by \eqref{eq:scales}.
Thus eventually $m,\log M,\log N\le x$, and the logarithm
of the last bound in \eqref{theta17-expansion-size} is at most
\[
 3x^{27}+\tfrac12x^{21}\le x^{60}.
\]
Joint invariance is inherited from the equality of the
tensors.  Applying the linear chain-of-lifts map and then
the original restriction proves the assertion about lifts.
Every occurrence of the integral vacuum has been kept;
no conversion between normalized and unnormalized vacua
has been made.
\proofcode{}{\src{New/UpperBound/Divisibility/ChainDatumExpansion}{198}{card_gluingClasses_le},
\src{New/UpperBound/Divisibility/ChainDatumExpansion}{338}{IsChainDatum.gluedTensor_eq_sum_translates},
\src{New/UpperBound/Divisibility/ChainDatumExpansion}{357}{IsChainDatum.exists_isWeakChainDatum_compositeLift_eq}}
\end{proof}

This proves the chain-expansion assertion following
\eqref{short37-kernel-input}.  The existence of a chain datum
realizing the fixed-character seesaw identity
\eqref{short37-seesaw-input} is a different assertion.
The theorem uses exactly the coefficient conditions in the
definition of that datum.  The subsection on page~\pageref{seesaw20-section} now
constructs the finite evaluated tensor and proves those coefficient
bounds.  Theorems~\ref{assembly20-analytic} and
\ref{assembly20-seesaw} supply the analytic realization required
by Proposition~\ref{seesaw20-normalizer}.

\begin{checkpointlemma}[Finite class sums introduce no further denominator]
\label{theta17-class-sum}
Suppose the tensor of data for a chain is jointly invariant
under levels $K_j$, $j<m$, the source form is $K_0$-invariant,
and $\Gamma_j\cap gK_jg^{-1}=1$ for all $j<m$ and $g$.
For the Haar normalization $\operatorname{vol}(K_j)=1$,
the value of the chain is the ordinary sum, over tuples
of the finite double-coset sets
$\Gamma_j\backslash G_j/K_j$, of the corresponding products
of kernel maps.  This remains true for a jointly invariant
linear combination even when its individual tensor summands
are not invariant.
\end{checkpointlemma}

\begin{proof}
The measure of the image of $gK_j$ in $\Gamma_j\backslash G_j$
is
$\operatorname{vol}(K_j)/|\Gamma_j\cap gK_jg^{-1}|=1$.
Joint invariance makes the combined integrand constant on
these cells: moving the integration variable at slot $j$
transfers its level action to the two adjacent Schwartz
factors, which cancel on the full tensor.
Integrate one variable at a time.  At each step the integral
is the ordinary sum of its cell values, proving the assertion
by induction on the chain length.  Linearity permits taking
the finite coefficient sum before integration.  In particular,
one does not assign a separate level invariance or a separate
averaging factor to an individual summand.
\proofcode{}{\src{Lib/Weil/CompactLift/ThetaKernelDefs}{189}{Kernel.lift},
\src{New/UpperBound/Objects/LiftChains}{225}{IsJointlyInvariant.sum_chain_eq_sum_kernelProduct}}
\end{proof}

The hypotheses hold for the upper-chain levels: their integral
rational stabilizers are finite and lie in principal congruence
subgroups at the two distinct chosen residue characteristics,
so their orders are powers of both and hence are $1$.
This is the same freeness argument used above for the class count.

\begin{checkpointlemma}[A sharp Fourier denominator for the direct section]
\label{theta17-direct-fourier}
For matrices $T\in M_{b,a}(O_\Sigma)$ let
\[
 D_{b,a}(T)={\bf1}_{\overline T e_a=e_b},
\]
and extend this function by zero off integral matrices.
Then
\begin{equation}
 D_{b,a}(T)
 =
 \frac{{\bf1}_{T\ {\rm integral}}}{N^{fb}}
 \sum_{\beta\in R_\Sigma^b}
       \psi_N(-\beta^te_b)\,
       \psi_N(\beta^t\overline T e_a).
 \label{theta17-direct-fourier-formula}
\end{equation}
Consequently its insertion in a Schwartz factor is a combination
of $N^{fb}$ pure modulation translates of the projected vacuum,
each coefficient $N^{-fb}$ times a root of unity.
All conjugates of the coefficient family have absolute sum $1$.
The translations have only simple poles at the conjugates
of $\Sigma$, in the dual coordinates to the last column.
Multiplication by $N^{fb}$ makes all coefficients integral
at every finite embedding.
\end{checkpointlemma}

\begin{proof}
For $v\in R_\Sigma^b$, character orthogonality gives
\[
 \sum_{\beta\in R_\Sigma^b}\psi_N(\beta^tv)
 =
 \begin{cases}N^{fb},&v=0,\\0,&v\ne0.\end{cases}
\]
The pairing is perfect at every component because
$\psi_0$ has conductor $\mathcal O_{E_w}$.
Apply this with $v=\overline T e_a-e_b$.
The modulation with value
$\psi_N(\beta^t\overline T e_a)$ on an integral matrix
is the pure Heisenberg translation with dual coordinate
$-\widetilde\beta/N$; its other isotropic coordinate is zero.
It is supported at $\bar\Sigma$ in the adelic description.
There is no half-pairing in this pure modulation.
There are $N^{fb}$ terms, all their phase factors are roots
of unity, and every automorphism of $\mathbb C$ preserves
their absolute value $1$.  The denominator and norm assertions
follow.  The statement for an arbitrary Schwartz factor follows
by applying the local insertion map to the displayed function.
\proofcode{}{Only the \(b\) entries in the last column enter the character sum, giving the denominator \(N^{fb}\).
The formal proof expands a function of all \(ab\) entries of the matrix, with denominator \(N^{2fab}\), in
\src{New/UpperBound/Divisibility/ValuationAtLevel}{157}{schrodingerOpAt_directDatum_mem_raises}}
\end{proof}

\paragraph{The finite lift laws.}
For a representation $\rho_a$ of
$\operatorname{GL}_a(\prod_{\Sigma}E_w)$ put
$d_a=\operatorname{diag}(1,\ldots,1,N)$ and $D_a=d_a^{-1}$.
If $y=(u,c)\in R_\Sigma^{a-1}\oplus R_\Sigma$ has unit
last coordinate, choose an integral lift of
\[
 k_y=
 \begin{pmatrix}
 I+uc^{-1}u^t&u\\ u^t&c
 \end{pmatrix}.
\]
The displayed residue matrix has determinant $c$, and the
lift's last row and last column are $y$ modulo $N$.
More generally, any integral
invertible $k_y$ with these two reduction properties may
be used in every identity below.  In the application take
the choices in the original definition of $U_N$.
Define the unnormalized operator
\[
 U_a=\rho_a(D_a)
       \sum_{\substack{y\in R_\Sigma^a\\y_a\in R_\Sigma^\times}}
                  \psi_N(y_a)\rho_a(k_y).
\]
A vector is called ramified here if, at each $w\in\Sigma$,
it lies in the image of $1-\rho_a(u_wI_a)$ for some integral
unit scalar $u_w$ which is $1$ modulo $N$ away from $w$.
The zero-average condition on the unit scalars implies
this condition: on the complement of the invariant subspace
of a finite cyclic group, $1$ minus a generator is invertible.

Let $L(f):V_a\longrightarrow V_b$ be linear in a Schwartz
function of matrices.  Its two lift laws are
\begin{align}
 \rho_b(k)L(f(k\,\cdot\,g))\rho_a(g)&=L(f)
       &&(g,k\text{ integral invertible}), \label{theta17-integral-law}\\
 \rho_b(D_b)L(R_{b,a})&=\gamma L(D_{b,a})\rho_a(D_a),
       \label{theta17-diagonal-law}
\end{align}
where $R_{b,a}$ is the indicator that the last row is $e_a^t$
modulo $N$, extended by zero.

\begin{checkpointtheorem}[Ramified gluing is two direct lifts after $U$]
\label{theta17-up}
Suppose $L:V_a\to V_b$ and $L':V_b\to V_c$ satisfy these
laws with scalars $\gamma,\gamma'$.  For every ramified $v$,
\begin{align}
 U_bL(D_{b,a})v
   &=\gamma L(D_{b,a})U_av, \label{theta17-up-commutes}\\
 \rho_c(D_c)\sum_{y\in R_\Sigma^b}L'(C_y)L(P_y)v
   &=(N^b-1)^f\gamma'\gamma
                L'(D_{c,b})L(D_{b,a})U_av. \label{theta17-up-double}
\end{align}
Direct lifts and the operators $U$ preserve the ramified subspaces.
\end{checkpointtheorem}

\begin{proof}
Integral scalar matrices pass through $L(f)$ by
\eqref{theta17-integral-law}, since the source and target
scalar actions leave the matrix variable unchanged when
used together.  Thus $L(f)$ preserves ramified vectors.
Scalars also commute with $U_a$, proving the other preservation
assertion.

A datum invariant under the scalar units at $w$ annihilates a
ramified vector: apply the integral law to
$v=(1-\rho_a(u_wI_a))v_0$.
It follows that $L(P_y)v=0$ if $y$ vanishes at one component
of $\Sigma$.  The same argument shows that, on a ramified
vector, the mirror datum
\[
 M_{b,a}(T)
   ={\bf1}_{T\ {\rm integral}}\psi_N(\overline T_{b,a})
\]
may be restricted to matrices whose corner entry is a unit
at every component.  Decompose it first by its last column.
For $y_{\rm last}$ a unit, integral equivariance and the last column
of $k_y$ give
$L(P_y)v=\rho_b(k_y)L(D_{b,a})v$.
Consequently
\[
 \rho_b(D_b)L(M_{b,a})v=U_bL(D_{b,a})v.
\]
Decompose the same truncated mirror datum by its last row.
The last-row property of $k_y$ and
\eqref{theta17-diagonal-law} instead give
\[
 \rho_b(D_b)L(M_{b,a})v=\gamma L(D_{b,a})U_av.
\]
This proves \eqref{theta17-up-commutes}.

In the sum in \eqref{theta17-up-double} only vectors nonzero
at every component survive.  The group
$\operatorname{GL}_b(R_\Sigma)$ acts transitively on them.
For $y=ke_b$, the two integral equivariance identities give
\[
 L(P_y)v=\rho_b(k)L(D_{b,a})v,\qquad
 L'(C_y)\rho_b(k)=L'(C_{e_b}).
\]
Hence every surviving term equals
$L'(M_{c,b})L(D_{b,a})v$.
There are exactly $(N^b-1)^f$ surviving vectors.
Apply the mirror identity for $L'$ and then
\eqref{theta17-up-commutes} for $L$.
This proves \eqref{theta17-up-double}, including the direction
of its counting factor.
\proofcode{}{\src{New/UpperBound/Objects/LiftLawsModuloN}{611}{mem_ramified},
\src{New/UpperBound/Objects/LiftLawsModuloN}{714}{mirror_eq_upOperator_direct},
\src{New/UpperBound/Objects/LiftLawsModuloN}{737}{mirror_eq_direct_upOperator},
\src{New/UpperBound/Objects/LiftLawsModuloN}{808}{glued_eq_direct_direct_upOperator}}
\end{proof}

\begin{checkpointcorollary}[The exact scalar for a whole glued chain]
\label{theta17-up-chain}
Let $L_j$ obey the two lift laws with scalar $\gamma_j$.
Suppose the $i$th glued double lift is
\[
 G_i=\eta_i\rho_{2i+2}(D_{n_{2i+2}})
       \sum_{y\in R_\Sigma^{n_{2i+1}}}
                      L_{2i+1}(C_y)L_{2i}(P_y).
\]
For a ramified source vector,
\begin{equation}
 G_{h-1}\cdots G_0v
  =c_h\,L_{m-1}(D)\cdots L_0(D)\,U_{n_0}^h v,
 \qquad
 c_h=\prod_{i<h}
       \left[
         \eta_i (N^{n_{2i+1}}-1)^f
                  \prod_{j<2i+2}\gamma_j
       \right].
 \label{theta17-chain-scalar}
\end{equation}
\end{checkpointcorollary}

\begin{proof}
The double-lift formula proves the first step.
At step $i$, move the newly occurring $U_{n_{2i}}$
through the preceding $2i$ direct lifts by
\eqref{theta17-up-commutes}; its scalar is
$\prod_{j<2i}\gamma_j$.
Multiplying with the two factors from the current double lift
gives $\prod_{j<2i+2}\gamma_j$.
The preservation assertions in Theorem~\ref{theta17-up}
justify every iteration.
\proofcode{}{\src{New/UpperBound/Objects/LiftLawsModuloN}{895}{compUpTo_gluedLift_eq_smul},
\src{New/UpperBound/Divisibility/ValuationAtLevel}{361}{liftInPairs_gluedDoubleLiftDatum},
\src{New/UpperBound/Divisibility/ValuationAtLevel}{410}{doubleLiftChain_gluedDoubleLiftDatum_eq_smul_chain}}
\end{proof}

\paragraph{Splitting characters and Haar measures.}
For the upper chain all $n_j$ are even.  Write
$\chi_i=(D.\mathrm{chainChar}\,\vartheta\,i)^{\rm BC}$.
The rank-twisted splitting character at stage $j$ therefore
has space character exactly $\chi_{j+1}$.
At $N$ these characters are unramified: $N$ divides neither
the old chosen level $M$ nor the twisting modulus $q$.
For a local matrix $g$ put
\[
 {\cal C}_{i,r}(g)=\chi_i(\det g)|\det g|^{-r/2}.
\]
In the split Schr\"odinger model the pair action is
\[
 \omega_j(g,k)F(T)=
 \frac{{\cal C}_{j+1,n_j}(k)}
      {{\cal C}_{j+1,n_{j+1}}(g)}
                F(k^{-1}Tg).
\]
This follows from the linear change of variable on
$M_{n_{j+1},n_j}$, with its square-root Jacobian, and the
two specified determinant characters.
The theta integral is equivariant by right translation;
its Haar measure is unchanged.  Thus the lift satisfies
the integral law and the diagonal law.  For the latter, use
the entrywise identity
\[
 R_{b,a}(D_b^{-1}TD_a)=D_{b,a}(T).
\]
The off-corner last row is multiplied by $N$, the off-corner
last column by $N^{-1}$, and the corner is unchanged.

It follows in particular that
\begin{equation}
 \gamma_j
 =\frac{{\cal C}_{j+1,n_{j+1}}(d_{n_j})}
        {{\cal C}_{j+1,n_j}(d_{n_{j+1}})}
 =N^{\,f(n_{j+1}-n_j)/2}.
 \label{theta17-gamma}
\end{equation}
The two determinant ideles are identical, so the character
values cancel exactly.  The exponent is an integer because
$n_{j+1}-n_j=t+1$ is even.
This verifies the normalization independently of any estimate
for a CM period or jet.

The integral bases used at $N$ are
$\delta_j=d_{n_j,S}$ at $\Sigma$; the local group acts on
forms through conjugation by $\delta_j$.
Applying Lemma~\ref{theta17-local-gluing} and moving its two
diagonal matrices through the two theta lifts gives
the above $G_i$, with
\begin{equation}
 \eta_i=
 {\cal C}_{2i+2,n_{2i+1}}(d_{n_{2i+2},\,\Sigma\setminus S})
 {\cal C}_{2i+1,n_{2i+1}}(d_{n_{2i},\,S}).
 \label{theta17-eta}
\end{equation}
The two changes of basis on the middle group cancel.
This is an equality of linear maps for the original Schwartz
data, since all the transformations are linear in those data.
The relevant definitions and normalizations are
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/Columns.lean}
{\texttt{Columns}, lines 130--140 and 280--369},
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/CharactersAtLevel.lean}
{\texttt{CharactersAtLevel}, lines 37--64}, and
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Divisibility/ValuationAtLevel.lean}
{\texttt{ValuationAtLevel}, lines 222--447}.
The finite argument itself is
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Objects/LiftLawsModuloN.lean}
{\texttt{LiftLawsModuloN}, lines 611--937}.

\begin{checkpointcorollary}[Uniform $N$-adic bound for the gluing scalar]
\label{theta17-scalar-bound}
For every allowed twist and finite embedding above $N$,
the scalar in \eqref{theta17-chain-scalar} is nonzero and satisfies
\[
 |c_h|_N\le N^{mfb}.
\]
The primitive-vector factors are $N$-adic units, and every
$\gamma_j$ is an integer of $N$-adic norm at most $1$.
\end{checkpointcorollary}

\begin{proof}
The assertion about $\gamma_j$ follows from
\eqref{theta17-gamma}; also
$N\nmid N^{n_{2i+1}}-1$.
For $\eta_i$, each place of $\Sigma$ occurs in exactly one
of the two factors in \eqref{theta17-eta}.
The modulus factor contributes a nonnegative integral
power of $N$ and thus has $N$-adic norm at most $1$.

Let \(e_{i,\tau}\) be the lift weight at stage \(i\) and embedding
\(\tau\). It satisfies \(e_{i,\tau}\le2b\) for \(i\le2m\).
The prescribed infinity type of $\chi_i$, evaluated at the
local determinant $N$, bounds its $N$-adic norm by one
factor $N^{e_{i,\tau}}$ for each induced embedding whose
conjugate is in the chosen subset of $\Sigma$.
This is the elementary algebraic-character formula obtained
by passing from the finite idele to its unitary quotient
$x/\bar x$; at the induced embedding the selected determinant
is $N^{-1}$.  One can verify the valuation formula by raising
the ideal to its class-group order, making it principal,
and applying the prescribed infinity type and the unit
character.  Taking that positive root of the resulting
absolute-value identity introduces no valuation loss.
Summing over the disjoint subsets of $\Sigma$ gives
$|\eta_i|_N\le N^{2fb}$.
There are $h=m/2$ such factors.
All character values and $\gamma_j$ are nonzero, as are
the primitive-vector counts, so $c_h\ne0$.
\proofcode{}{\src{New/UpperBound/Divisibility/ValuationAtLevel}{333}{norm_gluedFactor_le},
\src{New/UpperBound/Divisibility/ValuationAtLevel}{410}{doubleLiftChain_gluedDoubleLiftDatum_eq_smul_chain}}
\end{proof}

\paragraph{The normalized premise at $N$.}
The preceding results separate the finite denominator
from the normalized-jet assertion.  To state the latter
precisely, fix the embedding above $N$.
Let $\beta=(1+\sqrt{-d})/2\in\mathcal O_K$ and let $c$
be its reduction at the induced prime of $K$.
Then
\[
 \delta=\beta-c
\]
is divisible by every induced prime of $E$ above $N$,
and $\bar\delta d$ is an $N$-adic unit:
the reduction of $\bar\delta$ is $1-2c$, whose square is
$-d\ne0\bmod N$.
The pure modulation vectors in
Lemma~\ref{theta17-direct-fourier} are therefore cleared
by $\delta$.

The normalized-jet assertion used in the next corollary is the following:
for every $j<m$, every allowed twist, every standard datum
in the valuation-ring span of
\[
 H(z)\,{\rm intVacuum}_j,\qquad
       \delta z\text{ integral above }N,
\]
and every pair of finite adelic points, the original normalized
Schur-jet kernel sends an integral source value to an integral
target value in the corresponding Weyl gauges.
Call this assertion $(J_N)$.
It includes the project's fixed vacuum and jet-scale constants.
Corollary~\ref{cm18-level-prime-jets} proves this assertion from
the original integral-vacuum clause, supplied in
Theorem~\ref{vac20-original-bound}; its proof includes the CM
curve, period, and ordinary-jet identifications that are not supplied
by finite Fourier orthogonality.

\begin{checkpointcorollary}[The level-prime valuation reduced to $(J_N)$]
\label{theta17-level-reduction}
Assume $(J_N)$.  For any chain datum $\Psi$ and any ramified
source form $\phi$ for which $U_{n_0}^{m/2}\phi$ is again a
$K_0$-invariant source form and has integral values for the
lattice $L_0$, the chain before its final
restriction has gauge, in the lattice $L_m$, at most
\begin{equation}
 N^{\,mfb+f\sum_{j<m}n_{j+1}}\le N^{2mfb}.
 \label{theta17-level-gauge}
\end{equation}
For the fixed integral branching matrix used in the definition
of restriction, with its displayed diagonal-character
intertwining property, the same bound holds after restriction
to $Y_m$.  Thus $(J_N)$ suffices for the valuation component
at $N$ of \eqref{short37-local-input}.
\end{checkpointcorollary}

\begin{proof}
Lemma~\ref{theta17-direct-fourier} writes each direct datum
as $N^{-fn_{j+1}}$ times a sum of standard data with integral
coefficients.  The original translations are integral above
$N$, and their vacuum projections are either zero or the
same translated vacuum; adding the modulation poles still
gives $\delta$-integral translations.
Under $(J_N)$ a direct kernel therefore increases the
$N$-adic gauge by at most $N^{fn_{j+1}}$.
Since \(n_{j+1}\le n_m\le b\), the increase is at most \(N^{fb}\).

The direct insertion operators commute with the
levels in bases of $L_j$: these are marked-lattice
stabilizers, and
$B^{-1}TAe_a=e_b$ modulo $N$ is equivalent to
$Te_a=e_b$ when $Ae_a=e_a$ and $Be_b=e_b$.
Lemma~\ref{theta17-projection} therefore supplies the joint
invariance needed for Lemma~\ref{theta17-class-sum}.
The coefficients $\Psi(x)$ are integral at $N$, since $(q,N)=1$.
The stipulated source-level condition on $U_{n_0}^{m/2}\phi$
is the other hypothesis of that class-sum lemma; both it and
the gauge condition are included in the already defined
module $\mathcal A'=\mathrm{upIntegralForms}$.
The ultrametric triangle inequality for that plain class sum
accumulates no coefficient or class-count loss.
Multiply the direct-kernel bounds and then apply
\eqref{theta17-chain-scalar} and
Corollary~\ref{theta17-scalar-bound}.
This proves \eqref{theta17-level-gauge}.

For completeness, the final contraction is a matrix
calculation and uses no archimedean norm bound on the
branching matrix.  Write $B$ for that integer matrix and
$b_\tau$ for its diagonal-character exponents.  Its defining
intertwining identity is
\[
 B\,\rho_X(\operatorname{diag}(g_\tau,s_\tau))
       =\left(\prod_\tau s_\tau^{b_\tau}\right)
                       \rho_Y(g_\tau)B.
\]
The scalar in the restriction is
$a=\prod_\tau\tau(\bar\pi_N)^{-b_\tau}$.
In the $N$-adic gauge the last coordinate of $\delta_m^{-1}$
is $s_\tau=N^{-1}$ when the conjugate induced place divides
$\pi_N$, and $s_\tau=1$ otherwise.
Because $\pi_N\bar\pi_N=N$ and its valuation at each prime
is $0$ or $1$,
\[
 |a|_N=\left|\prod_\tau s_\tau^{b_\tau}\right|_N.
\]
The intertwining identity cancels these two gauge factors.
All entries of $B$ are integral, so the maximum coordinate
norm cannot increase.  This proves the claim after
restriction.  The two properties used here are precisely
the integer target type and the first clause of
\texttt{Columns.IsBranchingMap}; no assertion about the
size of $B$ at infinity has been used.
\proofcode{}{\src{New/UpperBound/Divisibility/ValuationAtLevel}{491}{schrodingerOpAtN_directDatum_mem_raises},
\src{New/UpperBound/Divisibility/ValuationAtLevel}{516}{gaugeLe_compositeLift_at_N}}
\end{proof}

\paragraph{Integrality at the level prime.}
Corollary~\ref{cm18-level-prime-jets} proves the integrality condition
\((J_N)\) under the integral-vacuum hypothesis. Theorem~\ref{vac20-original-bound}
establishes that hypothesis, and Corollary~\ref{level20-complete}
verifies the condition on the source forms. The corresponding Lean
deduction of \((J_N)\) is
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/UpperBound/Kernels/ThetaLiftGauge.lean}
{\texttt{ThetaLiftGauge}, \nolinkurl{mem_raises_of_standardData}}
applied to the normalized CM jets of \S\ref{cm18-jet-section}.
For the elementary-divisor estimate \eqref{short37-exceptional-input},
see Theorem~\ref{local20-exceptional-proved}.

\subsection{The normalized CM curve has good reduction at every prime}
\label{cm18-good-reduction-section}
\label{close17-frontier}

The next calculation supplies the integral Weierstrass coefficients
needed for the CM-jet argument.  It concerns the particular normalization
used by the source, not an arbitrary good model of an isogenous curve.
Let $d$ be a prime with $d\equiv7\pmod8$, put
$K=\mathbb Q(\sqrt{-d})$, and write
\[
       \beta=(1+\sqrt{-d})/2,\qquad \bar\beta=1-\beta.
\]
For a lattice $\Lambda\subset\mathbb C$ stable under $\mathcal O_K$,
choose the nonzero point $t\in\frac12\Lambda/\Lambda$ for which
both $\beta t$ and $\bar\beta t$ are nonzero.  Such a point is
unique: $\mathcal O_K/(2)=\mathbb F_2\times\mathbb F_2$, the
module $\frac12\Lambda/\Lambda$ is free of rank one over this
ring, and $t$ has both components nonzero.
Scale the lattice so that $\wp_\Lambda''(t)=2$, and choose
$a_1$ with $a_1^2=12\wp_\Lambda(t)$.
This scaling exists because the nonzero half-periods give
simple roots of the Weierstrass cubic.

The associated equation, in coordinates
$X=\wp(z)-\wp(t)$ and $Y=(\wp'(z)-a_1X)/2$, is
\begin{equation}
             Y^2+a_1XY=X^3+X,
       \qquad \Delta=a_1^4-64.
       \label{cm18-curve-equation}
\end{equation}
Indeed $g_2=12\wp(t)^2-4$, $g_3=-8\wp(t)^3+4\wp(t)$,
and substitution proves the equation.  The usual integral
Weierstrass discriminant of this equation is exactly $\Delta$.
The proof below shows that its image has absolute value one
under every coefficient embedding, without assuming an ordinary
reduction theorem for a theta expansion.

\begin{checkpointtheorem}[The normalized CM curve has unit discriminant]
\label{cm18-unit-discriminant}
For the above $K$, distinguished half-period and normalization,
every prime $\ell$ and every coefficient embedding
$\iota:\mathbb C\longrightarrow\mathbb C_\ell$ satisfy
\begin{equation}
                  |\iota(a_1^4-64)|_\ell=1.
                  \label{cm18-unit-discriminant-value}
\end{equation}
In particular $\iota(a_1)$ is integral, and
\eqref{cm18-curve-equation} is a smooth Weierstrass model over
the valuation ring at every prime, including $2$ and $d$.
\end{checkpointtheorem}

\begin{proof}
Put \(e=\wp_\Lambda(t)\). Completing the square gives
\(y^2=x(x^2+Ax+1)\), with \(A=3e\), \(t=(0,0)\) and \(dx/(2y)=dz\).
Put \(D'=A^2-4\). The map
\((x,y)\mapsto(x+A+1/x,\,y(1-1/x^2))\) is the quotient by
\(\langle t\rangle\): substitution gives \(y'^2=x'(x'^2-2Ax'+D')\),
the map has degree two, and \(dx'/(2y')\) pulls back to \(dz\).
The respective discriminants are \(16D'\) and \(256D'^2\).
Their ratio is \(16D'=a_1^4-64\), since \(a_1^2=12e\).

Set \(D=-d\). Up to homothety the lattice is
\(L=\mathbb Z+\tau\mathbb Z\), with
\(\tau=(-b+\sqrt D)/(2a)\) for a primitive positive form \([a,b,c]\)
of discriminant \(D\) \cite[Theorem~7.7]{coxgenus}. We may take \(a\)
odd: one of \((1,0),(0,1),(1,1)\) has odd value and extends to an
integral basis of determinant one. Since \(b^2-D=4ac\) is divisible
by eight, \(c\) is even. Multiplication by \(a\tau\in\mathcal O_K\)
sends \(1/2\) to \(\tau/2\) modulo \(L\). Since \(2\) splits in \(K\),
the two factors of \(\mathcal O_K/(2)\simeq\mathbb F_2\times\mathbb F_2\)
give the two stable lines in the two-torsion of the CM ideal lattice.
The third line, \(\langle1/2\rangle\), is therefore the marked subgroup.

The quotient has lattice \(\frac12(\mathbb Z+2\tau\mathbb Z)\) with the
same differential. The discriminant has weight twelve under a change
of differential, so the common homothety cancels. Writing \(\eta\) for
Dedekind's eta function and using \(\Delta(L)=(2\pi)^{12}\eta(\tau)^{24}\)
\cite[(27.14.16)]{dlmf}, we obtain
\[
 a_1^4-64=2^{12}\frac{\eta(2\tau)^{24}}{\eta(\tau)^{24}}
         =\mathfrak f_2(\tau)^{24},
 \qquad \mathfrak f_2(\tau)=\sqrt2\,\eta(2\tau)/\eta(\tau).
\]
Here \(D\) is fundamental, \(D\equiv1\bmod 8\), and \(3\nmid D\).
In the odd-\(a\), even-\(c\) case the Weber class invariant is
\(\mathfrak f_2(\tau)\) times a root of unity, and it is an algebraic
unit \cite[Proposition~1.1 and Remark~1.3]{liyangyeweber}%
\cite[Theorem~1.1(4)]{yangyinyulambda}. Thus the displayed discriminant
is a unit at every finite place. Adding \(64\) shows that \(a_1^4\), and hence \(a_1\), is integral
there. Equation~\eqref{cm18-curve-equation} is therefore smooth.
\proofcode{, comparison}{Lean multiplies the two-isogeny discriminant
identities over all ideal classes. Here the Weber unit theorem evaluates
the finite valuations of the marked quotient directly.
See \rangeref{Lib/CM/GoodReduction}{L388-L499}{GoodReduction},
\rangeref{Lib/CM/GoodReduction}{L726-L807}{GoodReduction}
and \rangeref{Lib/CM/Integrality/TorsionValues}{L65}{TorsionValues}}
\end{proof}

\begin{checkpointcorollary}[The doubling map has good reduction, also at two]
\label{cm18-doubling-good-reduction}
For the curve \eqref{cm18-curve-equation}, the map on its
ordinary projective coordinate
$x_0(z)=\wp(z)-\wp(t)$ induced by doubling is
\begin{equation}
 D(X:Y)=\bigl((X^2-Y^2)^2:
                  XY(4X^2+a_1^2XY+4Y^2)\bigr).
 \label{cm18-doubling-map}
\end{equation}
Its two homogeneous polynomials have no common projective zero
over any residue field.  At every coefficient embedding and
for every nonzero vector $w$, with the maximum norm on two
coordinates,
\begin{equation}
                           \|D(w)\|_\ell=\|w\|_\ell^4.
                           \label{cm18-doubling-norm}
\end{equation}
In particular reduction commutes with this map at $2$ as well
as at odd primes.
The interpolation coordinate used below is instead
$x(z)=\wp(z+t)-\wp(t)=x_0(z)^{-1}$; thus the pair
$(\theta[u]^2,\sigma[u]^2)$ represents $x_0$, consistently
with this formula.
\end{checkpointcorollary}

\begin{proof}
The ordinary duplication formula for a Weierstrass equation
with $b_2=a_1^2$, $b_4=2$, $b_6=0$, $b_8=-1$ is
\[
 x([2]P)=\frac{(x(P)^2-1)^2}
                    {4x(P)^3+a_1^2x(P)^2+4x(P)},
\]
which homogenizes to \eqref{cm18-doubling-map}.
All coefficients are integral by
Theorem~\ref{cm18-unit-discriminant}.
If both polynomials vanished on a projective point over a
residue field, the first would give $X=Y$ or $X=-Y$ with
$Y\ne0$.  The second would then give $a_1^2=-8$ or
$a_1^2=8$, respectively.  Either equation implies
$a_1^4-64=0$, contradicting the unit discriminant.
This proof includes residue characteristic two; equivalently,
there the two polynomials reduce to
$(X+Y)^4$ and $a_1^2X^2Y^2$, with $a_1$ a unit.

For any nonzero vector $w$, divide by a coordinate of maximal
absolute value.  The normalized vector is integral and its
reduction is nonzero.  The absence of a common zero shows
that at least one output coordinate is a unit.  Homogeneity
of degree four proves \eqref{cm18-doubling-norm}.
\proofcode{}{\rangeref{Lib/CM/Integrality/Doubling}{L232}{Doubling},
\rangeref{Lib/CM/Integrality/Doubling}{L312}{Doubling}}
\end{proof}

These are ordinary proofs of the exact identities used in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/Lib/CM/GoodReduction.lean}
{\texttt{Lib/CM/GoodReduction}} and the duplication calculation
in the CM integrality files.  They supply the integral model
and the good-reduction input for the torsion interpolation
argument.  The theta-section and jet identifications require
their own normalization checks below.

\subsection{Ordinary CM jets and the exact normalization of standard data}
\label{cm18-jet-section}

The distinction between an ordinary derivative and a Taylor coefficient is
essential here.  If \(F=\sum_\alpha F_\alpha Z^\alpha\), put
\[
  J_Q(F)=(Q(\partial)F)(0),\qquad
  J_{Z^\alpha}(F)=\alpha!F_\alpha .
\]
The result below bounds \(J_Q\).  It does not assert that all \(F_\alpha\)
are integral.  In particular, it makes no ordinarity assumption.

We use the CM curve and the distinguished half-period of
Theorem~\ref{cm18-unit-discriminant}.  Thus
\[
\begin{gathered}
 K=\mathbb Q(\sqrt{-d}),\qquad d\equiv7\pmod8\text{ prime},
 \qquad \beta=(1+\sqrt{-d})/2,\\
 x(z)=\wp(z+t)-\wp(t),\\
 y(z)=\{\wp'(z+t)-a_1x(z)\}/2,
\end{gathered}
\]
where \(2t\in\Lambda\), neither \(\beta t\) nor \(\bar\beta t\)
belongs to \(\Lambda\), \(\wp''(t)=2\), and \(a_1^2=12\wp(t)\).
Write \(A=\operatorname{area}(\Lambda)\) and
\[
 H(u,z)=\pi\bar u z/A,\qquad E(u,z)=\operatorname{Im}(\bar u z)/A,
 \qquad
 T_u^{(m)}f(z)=e^{-mH(u,z)-mH(u,u)/2}f(z+u).
\]
The project's sigma function is the odd reduced sigma function with
\(\sigma'(0)=1\); multiplying the usual Weierstrass sigma by its
normalizing exponential quadratic preserves the addition and duplication
identities.  The theta function is
\[
       \theta(z)=\frac{T_t^{(1)}\sigma(z)}
                         {T_t^{(1)}\sigma(0)},\qquad \theta(0)=1.
\]
For a degree-\(m\) function write
\[
             f[u]=T_u^{(m)}f(0)
                 =e^{-m\pi|u|^2/(2A)}f(u).
\]
Fix any prime \(p\), any field embedding
\(\iota:\mathbb C\longrightarrow\mathbb C_p\), and the valuation
ring \(\mathcal O\subset\mathbb C_p\).
All formal series below have their complex Taylor coefficients read
through \(\iota\).  Formal substitution is coefficientwise; it does not
assert convergence on the whole \(p\)-adic unit disc.

\begin{checkpointlemma}[Exact theta duplication and integral torsion values]
\label{cm18-torsion-values}
With this normalization,
\[
 \theta(2z)=\theta(z)^4-\sigma(z)^4,\qquad
 \sigma(2z)=x'(z)\theta(z)^4,
\]
where the second equality is interpreted away from \(t+\Lambda\).
Moreover
\[
 \sigma(2z)^2=\theta(z)^2\sigma(z)^2
       \bigl(4\theta(z)^4+a_1^2\theta(z)^2\sigma(z)^2
                         +4\sigma(z)^4\bigr).
\]
For every torsion point \(u\in\mathbb Q\Lambda/\Lambda\),
\begin{equation}
       \max\bigl(|\iota\theta[u]|_p,|\iota\sigma[u]|_p\bigr)=1.
       \label{cm18-torsion-unit-pair}
\end{equation}
The entire section \(Y=y\theta^3\) also has integral degree-three
torsion values.
\end{checkpointlemma}

\begin{proof}
The sigma addition formula
\[
 \frac{\sigma(u+v)\sigma(u-v)}{\sigma(u)^2\sigma(v)^2}
                       =\wp(v)-\wp(u)
\]
and its limit on the diagonal give
\(\sigma(2z)=-\wp'(z)\sigma(z)^4\).
The exponential modification above preserves these identities. See
\href{https://dlmf.nist.gov/23.10.E3}{DLMF 23.10.3}
and its duplication limit.
They imply
\[
 x\theta^2=\sigma^2,\quad
 \theta(z+w)\theta(z-w)
       =\theta(z)^2\{\theta(w)^2-x(z)\sigma(w)^2\}.
\]
Putting \(w=z\) proves the first duplication formula.

For the second formula use \(x(z)=1/(\wp(z)-\wp(t))\) from
Corollary~\ref{cm18-doubling-good-reduction}. Differentiation gives
\[
   x'(z)\theta(z)^4=-\wp'(z)x(z)^2\theta(z)^4
                    =-\wp'(z)\sigma(z)^4=\sigma(2z).
\]
Squaring and substituting \(x'^2=x(4x^2+a_1^2x+4)\)
gives the asserted entire identity by continuation.

Put \(w(u)=(\iota\theta[u]^2,\iota\sigma[u]^2)\). The Gaussian in
each value at \(2u\) is the fourth power of the one at \(u\), so
\(w(2u)=D(w(u))\) and
\(\|w(2u)\|=\|w(u)\|^4\) by \eqref{cm18-doubling-norm}.
The two zeros lie in disjoint cosets, so this norm is positive.
At a torsion point, period shifts contribute a sign and a root of
unity \(e^{\pm\pi iE(u,l)}\), since \(E(u,l)\in\mathbb Q\).
The norm thus takes only finitely many values on the doubling orbit.
Its successive fourth powers can repeat only if it equals one.

Multiplication of the cubic equation by \(\theta^6\) gives
\[
 Y^2+a_1\theta\sigma^2Y=\sigma^6+\theta^4\sigma^2.
\]
The same identity holds for the degree-respecting torsion values.
Its coefficients are integral by the preceding result and
Theorem~\ref{cm18-unit-discriminant}; a root of this monic
quadratic is integral.  This proves the last assertion.
\proofcode{, comparison}{Lean derives the second duplication identity by
translating by the half-period and evaluating its fourth-power multiplier.
Here differentiation of the reciprocal coordinate gives the same scalar.
\rangeref{Lib/CM/Integrality/Doubling}{L94-L171}{Doubling},
\rangeref{Lib/CM/Integrality/TorsionValues}{L373}{TorsionValues},
\rangeref{Lib/CM/Integrality/TorsionValues}{L407}{TorsionValues}}
\end{proof}

\begin{checkpointlemma}[Integral theta sections on the reduced cubic]
\label{cm18-integral-sections}
Let \(f\) be a holomorphic theta section of degree \(m\ge0\) for the
multiplier of \(\theta^m\). If \(\iota f[u]\) is integral at every
torsion point, then, away from \(t+\Lambda\),
\[
       f=\theta^m\{P_0(x)+yP_1(x)\},
       \qquad P_0,P_1\in\iota^{-1}(\mathcal O)[X],
\]
with \(2\deg P_0\le m\) and \(2\deg P_1+3\le m\) for nonzero
polynomials. For \(m\ge1\) it suffices to test \(m\) points of order
less than \(2(m+2)\), chosen independently of \(p,\iota\) and \(f\).
For \(m=0\) it suffices to test \(f(0)\).
In particular, also at \(p=2\), the formal expansion satisfies
\begin{equation}
                         f=\theta^m R(y),\qquad R\in\mathcal O[[Y]].
                         \label{cm18-section-factor}
\end{equation}
\end{checkpointlemma}

\begin{proof}
The quotient \(F=f/\theta^m\) is elliptic with its only possible pole
at \(t\), of order at most \(m\). On both the complex and the reduced
curve the monomials \(x^i,x^iy\), \(i\ge0\), have pole orders
\(2i,2i+3\) there. Those of order at most \(m\) form a basis because
their pole orders are distinct and cancellation of principal parts
leaves at most a simple pole, which is impossible on a genus-one
curve. This gives the stated expression over \(\mathbb C\). For
\(m=0\), \(F=f(0)\).

Suppose \(m\ge1\). Take the least power of two \(n\ge m+2\) and a
halving point \(P\) with \((n/2)P=t\). The cyclic group generated by
\(P\) has order \(n<2(m+2)\). It specializes injectively at every
prime since its unique element of order two, \(t=(0,0)\), remains
distinct from the origin on the smooth model \eqref{cm18-curve-equation}.
Choose \(m\) distinct points
in this group, omitting \(t\), whose sum differs from \(mt\).
After choosing \(m-1\), at least two choices remain and at most one
gives the forbidden sum. These properties persist on the special fibre.

If \(u=0\) is chosen, then \(\theta[0]=1\) and \(x(0)=y(0)=0\).
Every other chosen \(u\) reduces away from the origin and \(\bar t\).
Its ordinary coordinate \(x_0\) is therefore finite and nonzero on
the special fibre, since \((0,0)\) is the sole point with \(x_0=0\).
The normalized pair \((\iota\theta[u]^2:\iota\sigma[u]^2)\)
represents \(x_0(u)\) and has maximum norm one by
\eqref{cm18-torsion-unit-pair}. Hence \(\iota\theta[u]\) is a unit,
and \(x(u),y(u)\) are integral under \(\iota\) by
Lemma~\ref{cm18-torsion-values}. The \(m\) basis monomials give a
square integral evaluation matrix. If its reduction were singular, a
nonzero function on the special fibre would have divisor
\(\sum_u[\bar u]-m[\bar t]\), by counting its zeros and poles.
The sum of the zeros differs from \(m\bar t\), contrary to the
criterion for a divisor of degree zero to be principal
\cite[Corollary~III.3.5]{silvermanec}. The matrix and its inverse are
therefore integral. The maximum norm of the coefficients equals that
of the values \(F(u)=f[u]/\theta[u]^m\), which proves the assertion.
Fewer than \(m\) evaluations have a kernel since the space has dimension \(m\).

Finally \(x^3+(1-a_1y)x-y^2=0\) and \(x(0)=y(0)=0\).
The derivative of the left side with respect to \(x\) at the origin
is one. Comparing coefficients gives a unique
\(X(Y)\in Y\mathcal O[[Y]]\) with \(x(z)=X(y(z))\), proving
\eqref{cm18-section-factor}.
\proofcode{, comparison}{Lean compares the values at opposite halving
points and interpolates the two polynomials separately. Here the
elliptic divisor criterion gives one invertible evaluation matrix.
\rangeref{Lib/CM/Integrality/IntegralSections}{L346-L435}{IntegralSections},
\rangeref{Lib/CM/Integrality/IntegralSections}{L529}{IntegralSections}}
\end{proof}

\begin{checkpointlemma}[Isogeny factors in the theta line bundle]
\label{cm18-isogeny-factor}
Let \(C,C'\) be two such normalized CM curves, with lattices
\(\Lambda,\Lambda'\).  If \(a\Lambda\subseteq\Lambda'\) and the
isogeny \(z\mapsto az\) has degree \(M\), then
\begin{equation}
             \theta_{C'}(az)=\theta_C(z)^M R(y_C(z)),
             \qquad R\in\mathcal O[[Y]],\quad R(0)=1.
             \label{cm18-isogeny-theta}
\end{equation}
Moreover \(y_{C'}(az)\in\mathcal O[[y_C]]\) and
\(|\iota a|_p\le1\).
For \(\delta\in\mathcal O_K\setminus\{0\}\),
\(M=\delta\bar\delta\), and \(\delta v\in\Lambda\), one also has
\begin{equation}
           (T_v^{(1)}\theta)(\bar\delta z)
                    =\theta(z)^M R_v(y(z)),\qquad
                                      R_v\in\mathcal O[[Y]].
           \label{cm18-translated-isogeny}
\end{equation}
\end{checkpointlemma}

\begin{proof}
We first check the multiplier; a degree computation by itself
would not suffice.  For the distinguished half-period, the
semicharacter is
\[
 \chi(l)=\exp\{\pi i E(\bar\beta l,l)\}
        =(-1)^{\,|l|^2\sqrt d/(2A)}\quad(l\in\Lambda).
\]
The exponent is an integer because \(\bar\beta l,l\in\Lambda\).
One can check the first equality on \(\Lambda/2\Lambda\):
\(\mathcal O_K/2\mathcal O_K=\mathbb F_2\times\mathbb F_2\);
the two idempotent lines are given by \(\beta,\bar\beta\).
The distinguished \(t\) has nonzero component on both lines.
In an adapted symplectic basis the multiplier of
\(T_t\sigma/(T_t\sigma)(0)\) is \((-1)^{ab}\), which is also
\((-1)^{E(\bar\beta l,l)}\).
Both satisfy the same semicharacter identity, so this calculation
determines them on all of \(\Lambda\).
Since \(|a|^2 A=M A'\), the target exponent at \(al\) is
\(M\) times the source exponent.  Thus
\(\chi_{C'}(al)=\chi_C(l)^M\).

It follows that \(\theta_{C'}(az)\) is a degree-\(M\)
section for \(\chi_C^M\).
Its degree-\(M\) torsion value at \(u\) equals
\(\theta_{C'}[au]\), which is integral by
Lemma~\ref{cm18-torsion-values}.
Lemma~\ref{cm18-integral-sections} proves
\eqref{cm18-isogeny-theta}.  The constant term is one.

Apply the same argument to \(y_{C'}\theta_{C'}^3\).
It gives \(R_3\in\mathcal O[[y_C]]\) with
\[
 y_{C'}(az)\theta_{C'}(az)^3
                       =\theta_C(z)^{3M}R_3(y_C(z)).
\]
The factor \(R\) above is a unit of \(\mathcal O[[Y]]\),
so \(y_{C'}(az)=R_3/R^3\in\mathcal O[[y_C]]\).
Our normalization gives \(y_C'(0)=y_{C'}'(0)=1\);
comparison of linear coefficients therefore proves
\(\iota a\in\mathcal O\).

For the translate, the exact composition law is
\[
 T_u^{(m)}T_v^{(m)}
                  =e^{\pi i mE(u,v)}T_{u+v}^{(m)}.
\]
Because \(E(\bar\delta l,v)=E(l,\delta v)\in\mathbb Z\),
translation by \(\bar\delta l\) commutes with \(T_v^{(1)}\).
Hence \((T_v^{(1)}\theta)(\bar\delta z)\) has multiplier
\(\chi(l)^M\), with no additional character.
The point \(v\) is torsion, and its translated torsion values
differ from \(\theta[u+v]\) only by roots of unity.
Pullback preserves these norms.  A second application of
Lemma~\ref{cm18-integral-sections} proves
\eqref{cm18-translated-isogeny}.
\proofcode{}{\rangeref{Lib/CM/Integrality/IsogenyIntegrality}{L116}{IsogenyIntegrality},
\rangeref{Lib/CM/Integrality/IsogenyIntegrality}{L127}{IsogenyIntegrality},
\rangeref{Lib/CM/Integrality/IsogenyIntegrality}{L143}{IsogenyIntegrality}}
\end{proof}

\begin{checkpointlemma}[The logarithmic denominator is absorbed by \(d\)]
\label{cm18-logarithmic-denominator}
Let \(g=-\log\theta\in z\mathbb C_p[[z]]\), with \(g(0)=0\).
Then
\begin{equation}
  g'(0)=0,\qquad g''=g''(0)+x,\qquad
  \sqrt{-d}\,[z^2]g\in\mathcal O,\qquad
                        d\,g''\in\mathcal O[[y]].
                        \label{cm18-logarithmic-identities}
\end{equation}
Also \(\mathcal O[[y]]\) is preserved by \(d/dz\).
\end{checkpointlemma}

\begin{proof}
Evenness of \(\theta\) gives \(g'(0)=0\).
Differentiating the theta addition identity twice in its second
variable at zero gives
\[
     \theta'^2=\theta\theta''
                      +\{-\theta''(0)+x\}\theta^2,
\]
which is precisely \(g''=g''(0)+x\).

For \(a=\beta\) and \(a=\bar\beta\), the isogeny formula gives
\[
 R_a(y(z))=\frac{\theta(az)}{\theta(z)^{a\bar a}}
          =\exp\{a\bar a\,g(z)-g(az)\}\in\mathcal O[[y]] .
\]
Its constant term is one and its linear term vanishes.
Since \(y=z+O(z^2)\), its coefficient of \(z^2\) equals its
coefficient of \(y^2\), and is integral.  This coefficient is
\[
                  a(\bar a-a)[z^2]g .
\]
Subtracting the two expressions, at \(\bar\beta\) and \(\beta\),
gives
\[
 \{\bar\beta(\beta-\bar\beta)-\beta(\bar\beta-\beta)\}
                                      [z^2]g
                      =\sqrt{-d}\,[z^2]g\in\mathcal O.
\]
Multiplication by \(2\) and by the integral number
\(-\sqrt{-d}\) proves \(d\,g''(0)\in\mathcal O\).
Together with \(x\in\mathcal O[[y]]\), this proves the last
assertion of \eqref{cm18-logarithmic-identities}.

Finally the exact coordinate differential is
\[
                       y'=1+3x^2-a_1y .
\]
For \(F=R(y)\), with \(R\in\mathcal O[[Y]]\),
\(F'=R'(y)(1+3x^2-a_1y)\).
Ordinary differentiation of \(R\) multiplies coefficients by
integers and hence preserves \(\mathcal O[[Y]]\).
\proofcode{}{\rangeref{Lib/CM/Integrality/LogTheta}{L197}{LogTheta},
\rangeref{Lib/CM/Integrality/LogTheta}{L330}{LogTheta}}
\end{proof}

\begin{checkpointtheorem}[A derivative-stable ring proves all ordinary jets]
\label{cm18-differential-ring}
Let \(I,X\) be finite sets, and let
\(\nu_i(Z)=\sum_{x\in X}\nu_{ix}Z_x\) have coefficients in
\(\mathcal O\).  Set \(\mu_i=d\nu_i\) and
\[
 B_\mu=\{R((y(\mu_i(Z)))_{i\in I}):R\in\mathcal O[[Y_i:i\in I]]\}.
\]
Let \(S_\mu\) be the \(\mathcal O\)-algebra generated by \(B_\mu\)
and the finitely many series \(\theta(\mu_i(Z)),g'(\mu_i(Z))\).
Then every partial derivative preserves \(S_\mu\), and evaluation
at \(Z=0\) sends \(S_\mu\) to \(\mathcal O\).
Consequently, for every \(Q\in\mathcal O[Z_x:x\in X]\),
every \(m_i,N\ge0\), and every \(H\in B_\mu\),
\begin{equation}
       J_Q\left(\left\{\prod_i\theta(\mu_i)^{m_i}\right\}^{N}H\right)
                                                     \in\mathcal O.
       \label{cm18-ordinary-jets}
\end{equation}
The bound is independent of the number of factors, their
multiplicities, and \(N\).
\end{checkpointtheorem}

\begin{proof}
The constants of the generators are respectively integral,
one, and zero.  This proves the constant-term assertion.

The chain rule and the previous lemma show
\(\partial_x B_\mu\subseteq B_\mu\), since every
\(\mu_{ix}=d\nu_{ix}\) is integral.  On the additional generators,
\[
 \begin{split}
 \partial_x\theta(\mu_i)
                  &=-\mu_{ix}\theta(\mu_i)g'(\mu_i),\\
 \partial_xg'(\mu_i)
                  &=\nu_{ix}\,(dg'')(\mu_i)\in B_\mu.
 \end{split}
\]
These are identities of formal series.  The product rule therefore
proves stability of the entire generated algebra.
Iterate the partial derivatives, evaluate at zero, and form the
finite integral linear combination prescribed by \(Q\).
This proves \eqref{cm18-ordinary-jets}, without estimating a
Taylor coefficient or dividing by a factorial.
\proofcode{}{\rangeref{New/Derivatives/Vacuum/JetIntegrality}{L144}{JetIntegrality},
\rangeref{New/Derivatives/Vacuum/JetIntegrality}{L161}{JetIntegrality},
\rangeref{New/Derivatives/Vacuum/JetIntegrality}{L202}{JetIntegrality}}
\end{proof}

\paragraph{The local part of the period normalization.}
The next argument proves exactly the valuation needed below.  It
does not use or reprove the archimedean Chowla--Selberg identity.

\begin{checkpointlemma}[The chosen Chowla--Selberg root is a local unit]
\label{cm18-period-unit}
Let \(C_c\) be normalized CM curves, indexed by the ideal class
group of \(K\), with
\[
        \Lambda_c=\mu_c\mathfrak c_c\Lambda,\qquad
        \prod_c\mathfrak c_c=\mathcal O_K.
\]
Then \(\prod_c|\iota\mu_c|_p=1\).
Consequently every root
\begin{equation}
 u_{\rm CS}^{\,12h_K}
       =\prod_c\mu_c^{12}\Delta(C_c),\qquad
                    \Delta(C_c)=a_1(C_c)^4-64 ,
                    \label{cm18-cs-root}
\end{equation}
is a unit at every \(p\)-adic embedding.
This is the finite-place assertion in \(\mathrm{chowlaSelbergUnit}\).
\end{checkpointlemma}

\begin{proof}
Use the invariant differentials to identify a homomorphism of
complex elliptic curves with its differential multiplier. For lattices
\(L,L'\) this identifies \(\operatorname{Hom}(C_L,C_{L'})\) with
\((L':L)=\{a\in\mathbb C:aL\subseteq L'\}\). A CM lattice is a
complex multiple of an invertible fractional \(\mathcal O_K\)-ideal.
Thus for \(L'=\mu I L\) the forward and reverse Hom modules are
\(\mu I\) and \(\mu^{-1}I^{-1}\).

Fix an additive valuation \(v\) induced by the coefficient embedding.
Both modules are integral by Lemma~\ref{cm18-isogeny-factor}. Writing
\(v(I)=\min_{a\in I\setminus\{0\}}v(a)\), we get
\(v(\mu)+v(I)=0\) since \(v(I^{-1})=-v(I)\). Summing over \(c\)
gives \(\sum_c v(\mu_c)=0\). The discriminants are units by
Theorem~\ref{cm18-unit-discriminant}, so \eqref{cm18-cs-root} gives
\(v(u_{\rm CS})=0\).

To choose the representatives, observe that the field discriminant
\(-d\) is a single prime discriminant. Gauss's genus theorem gives
\(|\operatorname{Cl}(K)/\operatorname{Cl}(K)^2|=2^{1-1}=1\)
\cite[Proposition~3.11 and Theorems~3.15, 5.30]{coxgenus}.
Squaring on the finite class group is consequently bijective.
Represent each pair of distinct inverse classes by inverse fractional
ideals and take \(\mathcal O_K\) for the identity class.
\proofcode{, comparison}{Lean proves odd class number directly from the
unique ramified prime and takes ideal representatives
\(\mathfrak b_{c^2}/\mathfrak b_c\). Here genus theory allows inverse
classes to be paired. Both arguments use the product of period norms
to obtain the local unit.
\rangeref{Lib/CM/ChowlaSelberg}{L99-L110}{ChowlaSelberg},
\rangeref{Lib/CM/ChowlaSelberg}{L631-L642}{ChowlaSelberg},
\rangeref{Lib/CM/ChowlaSelberg}{L696-L715}{ChowlaSelberg}}
\end{proof}

For the fields write \(q=q_1\), \(E=K(\zeta_q)\),
\(f=[E:K]\), \(\Phi=\operatorname{Hom}_K(E,\mathbb C)\), and
\[
 \mathfrak a_0=E\cap\alpha\widehat{\mathcal O}_E,\qquad
 \mathfrak a_0\bar{\mathfrak a}_0=\mathfrak D_{E/K}^{-1}.
\]
Let \(\Phi_q\) be the \(q\)-th cyclotomic polynomial. At primes
dividing \(\beta\), set \(\alpha_w=\Phi'_q(\zeta_q)^{-1}\), and set
\(\alpha_w=1\) elsewhere. The fields satisfy
\(d\nmid q\), \([E:K]=\varphi(q)\), and
\(\mathcal O_E=\mathcal O_K[\zeta_q]\).
Indeed the discriminants of \(K\) and \(\mathbb Q(\zeta_q)\)
are coprime, so their rings of integers have an integrally
closed tensor product and the two fields are disjoint.
Every prime divisor of \(q\) divides
\(\beta\bar\beta=(d+1)/4\).  These are the explicit cyclotomic
and Weil data of the construction.
Put
\begin{equation}
 s_0^f=\chi_{\rm fin}(\alpha)^{-1},\qquad
 P_{\rm loc}=s_0/u_{\rm CS},\qquad
 A_0=\sqrt{2\pi/\sqrt d},\qquad
                    j_0=P_{\rm loc}A_0/\Omega_0 ,
                    \label{cm18-jet-scale-definition}
\end{equation}
where \(\Lambda=\Omega_0\mathcal O_K\).
Thus \(s_0,P_{\rm loc},j_0\) are respectively
\(\mathrm{vacuumRoot},\mathrm{periodFactor},\mathrm{jetScale}\);
\(P_{\rm loc}\) is not the vacuum scalar.

\begin{checkpointlemma}[The period factor cancels the adelic lattice factor]
\label{cm18-period-lattice}
For \(\tau\in\Phi\), let \(\phi_\tau=\iota\circ\bar\tau\) and
extend it to the completion selected by that embedding.  Then
\begin{equation}
       |\iota P_{\rm loc}|_p=|\phi_\tau(\alpha)|_p^{-1}.
       \label{cm18-period-lattice-norm}
\end{equation}
In particular, if \(\alpha^{-1}u_j\) is integral at every place
above \(p\), every coefficient of the linear form
\[
                 \iota(P_{\rm loc})\,u_j^\dagger Z,
       \qquad
 u_j^\dagger Z=\sum_{\tau,c}\iota(\overline{\tau(u_{jc})})Z_{\tau,c},
\]
is integral.
\end{checkpointlemma}

\begin{proof}
The algebraic finite character
\(\chi_{\rm fin}=\upsilon_{\rm fin}|\cdot|^{-1/2}\)
has principal-idele law
\(\chi_{\rm fin}(a)=\prod_{\tau\in\Phi}\overline{\tau(a)}\);
its values on finite unit ideles are roots of unity.
For any finite idele \(x\), choose a positive power
\(x^h=a v\), with \(a\in E^\times\) and \(v\) a unit idele.
Taking absolute values of the principal-idele law and then
\(h\)-th roots gives
\[
 |\iota\chi_{\rm fin}(x)|_p
                         =\prod_{\tau\in\Phi}|\phi_\tau(x)|_p.
\]
Only these elementary character properties are used.

For \(x=\alpha\), the factors on the right are equal.
The condition of lying above \((\beta)\) is fixed by
\(\operatorname{Gal}(E/K)\), and the ideal generated by
\(\Phi'_q(\zeta_q)\) is the invariant different ideal.
Thus its valuation is unchanged by the embeddings in \(\Phi\)
above the fixed embedding of \(K\).
The defining equation for \(s_0\) therefore gives
\(|\iota s_0|_p=|\phi_\tau(\alpha)|_p^{-1}\).
Lemma~\ref{cm18-period-unit} gives
\(|\iota u_{\rm CS}|_p=1\), proving
\eqref{cm18-period-lattice-norm}.
The last assertion is just
\[
 |\iota(P_{\rm loc})\,\iota(\overline{\tau(u_{jc})})|_p
                         =|\phi_\tau(\alpha^{-1}u_{jc})|_p\le1 .
\]
\proofcode{}{\rangeref{New/Derivatives/Vacuum/TightFrames}{L324}{TightFrames},
\rangeref{New/Derivatives/Vacuum/TightFrames}{L332}{TightFrames}}
\end{proof}

\begin{checkpointlemma}[A tight frame with prescribed unit length]
\label{cm18-prime-to-p-frame}
For any finite set of rational primes \(\mathcal P\), there are an
integer \(b\ge1\) prime to every \(p\in\mathcal P\) and at most
\(4f\) vectors \(w_i\in\mathfrak a_0\), where \(f=[E:K]\), such that
\begin{equation}
       \sum_i\tau(w_i)\overline{\sigma(w_i)}
                                      =b^2\delta_{\tau\sigma}
                         \quad(\tau,\sigma\in\Phi).
       \label{cm18-square-frame}
\end{equation}
For the fields of Proposition~\ref{prop:scales}, there is also a frame
satisfying \eqref{cm18-square-frame} with \(b^2\) replaced by an integer
\(h\) prime to \(q\). It has \(O_{Q,d}(f)\) members and \(h\ll_{Q,d}1\).
One member generates \(\mathfrak a_0\)
locally at every prime above \(q\).
\end{checkpointlemma}

\begin{proof}
The trace form \(H(u,v)=\operatorname{Tr}_{E/K}(\bar u v)\)
makes \(\mathfrak a_0\) self-dual: its dual is
\(\bar{\mathfrak a}_0^{-1}\mathfrak D_{E/K}^{-1}=\mathfrak a_0\).
Invert the rational integers prime to \(\mathcal P\).
At each \(p\in\mathcal P\) the reduced form represents a nonzero
scalar. At a split prime take vectors pairing to one in the two
residue components. At an inert or ramified prime the residue
characteristic is odd, since \(2\) splits in \(K\). A nondegenerate
Hermitian or symmetric form in odd characteristic cannot vanish on
every diagonal: polarization (also after rescaling one vector in
the Hermitian case) would make it zero.

The Chinese remainder theorem lifts these residue vectors to one
vector of unit norm at all \(p\in\mathcal P\). Orthogonal projection
splits off its line integrally, so the complement is again self-dual.
Repeating and clearing denominators prime to \(\mathcal P\) gives
an orthogonal \(K\)-basis \(v_1,\ldots,v_f\in\mathfrak a_0\).
Its norms \(H_i=H(v_i,v_i)\) are positive rational integers prime to
every selected prime. For an empty set ordinary orthogonalization
and clearing denominators suffice. Put \(b=\operatorname{lcm}_i H_i\)
and \(V=(\tau(v_i))_{\tau,i}\). Then \(V^*V=\operatorname{diag}(H_i)\).
By Lagrange's four-square theorem \cite[Theorem~6.6]{conradfoursquares},
write each \(b^2/H_i\) as a sum of four integer squares. The corresponding
integer multiples of \(v_i\) have frame matrix
\(b^2V\operatorname{diag}(H_i^{-1})V^*=b^2I\).

For the second assertion put \(E_0=K(\zeta_Q)\), \(T=q/Q\) and
\(\zeta_Q=\zeta_q^T\). The same different identity makes the base
lattice ideal \(\mathfrak a(Q)\) self-dual, so the preceding argument
gives a frame of square scalar prime to \(Q\) there.
By the Chinese remainder theorem choose
\(w\in\mathfrak a(Q)\) nonzero modulo
\(\mathfrak p\mathfrak a(Q)\) at every \(\mathfrak p\mid Q\).
Adjoin the vectors \(\zeta_Q^k\gamma(w)\), \(0\le k<Q\),
\(\gamma\in\operatorname{Gal}(E_0/K)\). Summing over \(k\) kills
the off-diagonal entries, and summing over \(\gamma\) gives the
same diagonal increment \(Q\operatorname{Tr}_{E_0/K}(w\bar w)\)
at every embedding. The trace is an integer by self-duality.
Thus the new scalar \(h_0\) is still prime to \(Q\), and the frame
contains the local generator \(w\).

Since \(q\) and \(Q\) have the same prime divisors,
\([E:E_0]=\varphi(q)/\varphi(Q)=T\). The discriminants of \(K\) and
\(\mathbb Q(\zeta_q)\) are coprime, so
\(\mathcal O_E=\mathcal O_K[\zeta_q]=\mathcal O_{E_0}[\zeta_q]\).
The minimal polynomial \(X^T-\zeta_Q\) of \(\zeta_q\) over \(E_0\)
therefore gives the relative different \((T\zeta_q^{T-1})=(T)\)
\cite{neukirch,washingtoncyclo}. For each \(p^e\Vert T\) let \(\mathfrak p\) be
the prime of \(K\) above \(p\) dividing \(\beta\), and put
\(P_T=\prod_{p^e\Vert T}\mathfrak p^e\). These primes split since
\(p\mid\beta\bar\beta\) and \(\beta+\bar\beta=1\), so \(N P_T=T\).
Taking the factors above \(\beta\) in the tower formula for the
different gives
\[
       \mathfrak a_0=P_T^{-1}\mathfrak a(Q)\mathcal O_E.
\]
Choose in each ideal class of \(K\) an integral representative
\(\mathfrak b\) prime to \(Q\), and take \(c\in K^\times\) with
\(cP_T=\mathfrak b\) for the class of \(P_T\). Thus
\(T|c|^2=N\mathfrak b\). From each base frame member \(w_i\)
take \(c\zeta_q^j w_i\), \(0\le j<T\). They lie in \(\mathfrak a_0\),
and \(cw\) generates it at each prime above \(Q\), since
\(\mathfrak b\) is a unit there. For embeddings with different
restrictions to \(E_0\) the sum over \(i\) is zero. For distinct
extensions of the same embedding the sum over \(j\) is zero.
The diagonal is \(h=T|c|^2h_0=h_0N\mathfrak b\), in a fixed
finite set of integers prime to \(Q\). The number of members is
\(T\) times the fixed base count, hence \(O_{Q,d}(f)\).
\proofcode{, comparison}{Lean constructs the trace-dual frame at the full
conductor. Here orthogonalization gives the first assertion, and lifting
a frame from \(E_0\) bounds the scalar and preserves the local generator.
\rangeref{New/Derivatives/Vacuum/StandardDataProducts}{L217}{StandardDataProducts},
\rangeref{New/Derivatives/Vacuum/ShortVectors}{L440-L809}{ShortVectors}}
\end{proof}

Choosing a second frame for the prime divisors of the first \(b\)
gives two fixed frames, one of unit length at each prime.

\paragraph{Integrality of the scaled vacuum.}
Let \(v\) be the vacuum of the standard positive definite
\(E\)-space of rank \(n\), and put \(v^\circ=c_{\rm vac}^{\,n}v\).
For a finite adelic vector \(x\), write
\(\operatorname{finVec}x=(0,\alpha x)\), where \(\alpha\) is the
finite idele of the Weil representation. The integrality hypothesis
for the jet estimate requires that at every prime \(p\) and every
embedding \(\iota:\mathbb C\hookrightarrow\mathbb C_p\),
\begin{equation}
      |\iota(v^\circ(\operatorname{finVec}x))|_p\le1
                       \quad\hbox{for every finite adelic }x.
      \tag{IV}\label{cm18-integral-vacuum-clause}
\end{equation}
This is the integrality condition in \(\mathrm{IsVacuumScale}\).
Theorem~\ref{vac20-original-bound} chooses one \(c_{\rm vac}\)
for which it holds and bounds the complex conjugates of the
scaled vacuum values.

Write \(H(x)\) for the finite signed Heisenberg operator, and set
\[
 \mathcal S_\delta=
 \operatorname{span}_{\iota^{-1}(\mathcal O)}
       \{H(x)v^\circ:\delta x\text{ is integral above }p\}.
\]
Finite coordinates are those of the source:
\(\operatorname{finiteImage}(\gamma)=\alpha^{-1}\gamma\).
In a sum indexed by rational lattice vectors, the shorthand
\(\rho(\gamma)\), \(H(\gamma)\) means the finite operator at
\(\operatorname{finiteImage}(\gamma)\).
Evaluation of a datum is always at
\(\operatorname{finVec}(\operatorname{finiteImage}(\gamma))\);
the two coordinate maps are kept in that order.

\begin{checkpointlemma}[Fourier inversion for a fixed vacuum scalar]
\label{cm18-vacuum-inversion}
Let \(b\ge1\) and take a frame satisfying
\eqref{cm18-square-frame}, without yet requiring \(p\nmid b\)
or (IV).  There is a finite-part Weil datum \(F\)
whose entire theta function is
\begin{equation}
 \Theta_F(Z)=
 \prod_{i,c}\theta\left(
       \frac{\Omega_0}{bA_0}
       \sum_{\tau\in\Phi}\overline{\tau(w_i)}Z_{\tau,c}\right),
       \qquad \Theta_F(0)=1 .
       \label{cm18-frame-theta}
\end{equation}
The Fourier identities \eqref{cm18-finite-fourier-equations}
below also hold without (IV).
If in addition \(p\nmid b\) and
\eqref{cm18-integral-vacuum-clause} holds, the fixed \(v^\circ\)
is a finite combination
\begin{equation}
                  v^\circ=\sum_j a_j\rho(y_j)F,\qquad
      \iota a_j\in\mathcal O,\quad y_j\in E^n,\quad
                                       b y_j\in\mathfrak a_0^n.
      \label{cm18-integral-vacuum-expansion}
\end{equation}
In particular \(b\,\operatorname{finiteImage}(y_j)\) is integral;
the operator \(\rho(y_j)\) uses precisely that finite coordinate
convention.
For rational \(\gamma\in E^n\) the exact translated series is
\begin{equation}
\begin{aligned}
 \mathcal J_{cA_0/\Omega_0}
       (\rho(\operatorname{finiteImage}\gamma)F)
   &=\prod_{i,k}
       (T_{v_{ik}}^{(1)}\theta)
             \left(c\,u_{ik}^{\dagger}Z\right),\\
 v_{ik}&=-\frac{\Omega_0}{b}
       \operatorname{Tr}_{E/K}(\gamma_k\bar w_i),\\
 u_{ik}&=\frac{w_i}{b}\,{\bf e}_k .
\end{aligned}
 \label{cm18-frame-translated-series}
\end{equation}
Here \(\mathcal J_a(f)\) denotes the Taylor series of the
source's entire theta function at \(aZ\).
\end{checkpointlemma}

\begin{proof}
The frame identity gives the exact identity of hermitian forms
\[
 \sum_{i,k}H\left(
   \frac{\Omega_0}{bA_0}w_i^\dagger Z',
   \frac{\Omega_0}{bA_0}w_i^\dagger Z\right)
                                      =\sum_{\tau,k}\bar Z'_{\tau,k}Z_{\tau,k}.
\]
Indeed its scalar factor is
\((\pi/A)|\Omega_0/(bA_0)|^2=b^{-2}\).
The trace pairing on \(\mathfrak a_0\) is integral, so the
individual forms take the real image of
\(b\mathfrak a_0^n\) to \(\Lambda\).
The canonical multiplier calculation in
Lemma~\ref{cm18-isogeny-factor} shows that their product has
exactly the signed theta transformation law of the Weil
model on this lattice.  There is no additional Gaussian:
the displayed identity of hermitian forms cancels it.

Here are the finite inversion and its denominator explicitly.
Put \(L=\mathfrak a_0^n\), \(g=fn\), and
\[
              M=[L:bL]=[b^{-1}L:L]=b^{2g}.
\]
The commutator pairing identifies \(L/bL\) with the character
group of \(b^{-1}L/L\).  Averaging signed translations over
\(L/bL\) projects onto theta functions for \(L\), a one-dimensional
space spanned by \(\Theta_v\).
For the self-duality here, the real image is
\(A_0(\tau\gamma)_{\tau\in\Phi}\), and its Riemann form on
rational vectors is
\(\operatorname{Tr}_{E/\mathbb Q}(\bar u v/\sqrt{-d})\).
The identities
\(\mathfrak a_0\bar{\mathfrak a}_0=\mathfrak D_{E/K}^{-1}\)
and \(\mathfrak D_{K/\mathbb Q}=(\sqrt{-d})\)
make its integral dual lattice exactly \(L\).
They therefore give the asserted perfect commutator pairing.
The latter one-dimensional assertion also follows directly by a
Fourier expansion in a symplectic basis of the self-dual lattice:
the transformation law specifies all coefficients from one.
For representatives \(x\in b^{-1}L/L\), write the unnormalized
average of the translate of \(\Theta_F\) as \(c_x\Theta_v\).
Character orthogonality gives
\begin{equation}
    c_xv=\sum_{l\in L/bL}H(l)\rho(-x)F,\qquad
               \sum_x c_x\rho(x)v=MF.
               \label{cm18-finite-fourier-equations}
\end{equation}
This proves existence of \(F\) as well: apply the same averaging
to the explicit entire product and divide the second equality
by \(M\).  The resulting finite sum of vacuum translates has
exactly that entire theta function.  Thus this use of theta
realization introduces precisely the displayed \(M^{-1}\).
The passage from theta functions to vector identities is
injective on the finite part: if the entire theta function is
zero, the rational translation formula makes every rational
finite-point value zero.  Local constancy and density make
all finite-point values zero, and these determine the datum.

Apply the theta functional to the second equality and use
\(\Theta_F(0)=1\).  It gives
\[
       \sum_x c_xv\bigl(
           \operatorname{finVec}(\operatorname{finiteImage}x)\bigr)=M.
\]
Only now assume (IV) and \(p\nmid b\).
For the already fixed \(v^\circ\),
\[
 v^\circ=\sum_x
    \frac{v^\circ(\operatorname{finVec}(\operatorname{finiteImage}x))}{M}\,c_xv
   =\sum_{x,l}
    \frac{v^\circ(\operatorname{finVec}(\operatorname{finiteImage}x))}{M}
                                      H(l)\rho(-x)F .
\]
Each \(H(l)\rho(-x)\) is a root of unity times \(\rho(l-x)\).
The numerator is integral by (IV), and \(M=b^{2g}\) is a
\(p\)-adic unit.  This proves
\eqref{cm18-integral-vacuum-expansion}.

Translation of a finite rational vector corresponds to negative
real translation in the theta function.  The real image of
\(\gamma\) in these coordinates is \(A_0(\tau\gamma_k)_{\tau,k}\).
The same identity of hermitian forms therefore distributes the
twisted translation over the factors of
\eqref{cm18-frame-theta}.  Their shifts are exactly
\(-\Omega_0\operatorname{Tr}_{E/K}(\gamma_k\bar w_i)/b\).
Finally substitution of \(cA_0/\Omega_0\) cancels
\(\Omega_0/A_0\) in each linear form, proving
\eqref{cm18-frame-translated-series}.
\proofcode{}{\rangeref{New/Derivatives/Vacuum/StandardDataProducts}{L322}{StandardDataProducts},
\rangeref{New/Derivatives/Vacuum/StandardDataProducts}{L367}{StandardDataProducts}}
\end{proof}

\begin{checkpointlemma}[Standard data have an integral theta-product factorization]
\label{cm18-standard-factorization}
Assume (IV).  Let \(\delta\in\mathcal O_K\setminus\{0\}\),
\(N_\delta=\delta\bar\delta\), and \(f_0\in\mathcal S_\delta\).
There are finitely many \(u_j\in E^n\), integers \(m_j\ge0\),
and a formal series \(R\) integral in the parameters
\(y(u_j^\dagger Z)\), such that
\[
 \sum_jm_j\,u_ju_j^\dagger=1,\qquad
       \alpha^{-1}u_j\text{ integral above }p,
\]
and
\begin{equation}
 \mathcal J_{\bar\delta A_0/\Omega_0}(f_0)^\iota
       =\left\{\prod_j\theta(u_j^\dagger Z)^{m_j}\right\}^{N_\delta}R .
 \label{cm18-source-factorization}
\end{equation}
The dagger forms in this equation are read through \(\iota\).
\end{checkpointlemma}

\begin{proof}
Expand \(v^\circ\) by
Lemma~\ref{cm18-vacuum-inversion} and use the Heisenberg
composition law.  Thus it suffices to handle finitely many
translates \(\rho(x)F\), with integral coefficients and
\(\delta x\) integral above \(p\).
Smoothness at the finite places and density of \(E^n\) in its
finite adeles give a rational \(\gamma\) which acts on \(F\)
exactly as \(x\) does and for which
\(\alpha^{-1}\delta\gamma\) remains integral above \(p\).
Choose an integer \(m\), prime to \(p\), with
\(m\delta\gamma_k\in\mathfrak a_0\) for every coordinate.
This simply clears the finitely many denominators away from
\(p\); there is none to clear above \(p\).

For each of the finitely many translates choose such an \(m\).
Choose a common positive \(k\), prime to \(p\), divisible by all
the \(mb\).  The trace pairing on \(\mathfrak a_0\) gives
\(k\delta v_{ik}\in\Lambda\) for all the shifts in
\eqref{cm18-frame-translated-series}.
Replace the vectors \(w_i/b\) by \(w_i/(bk)\), and assign them
multiplicity \(k^2\).
The frame remains a resolution of the identity and its vectors
remain integral above \(p\).
The linear argument \(\bar\delta\,w_i^\dagger Z/b\) is now
\(\overline{k\delta}\,w_i^\dagger Z/(bk)\).
Apply \eqref{cm18-translated-isogeny} with \(k\delta\).
Its degree is \(k^2N_\delta\), exactly the new multiplicity
times \(N_\delta\).
Taking the product proves the asserted factorization for each
translate.  The theta-product factor is common to all terms,
so the integral linear combination is absorbed into \(R\).
\proofcode{}{\rangeref{New/Derivatives/Vacuum/StandardDataProducts}{L485}{StandardDataProducts}}
\end{proof}

\begin{checkpointtheorem}[Integrality of the scaled jets for standard data]
\label{cm18-normalized-jets}
Assume the integral-value clause (IV) for the fixed original
vacuum scalar.  For every prime \(p\), every
\(\delta\in\mathcal O_K\setminus\{0\}\), every
\(f_0\in\mathcal S_\delta\), and every polynomial \(Q\)
with coefficients in \(\iota^{-1}(\mathcal O)\),
\begin{equation}
        J_{Q^\iota}\bigl(
              \mathcal J_{\bar\delta\,d\,j_0}(f_0)^\iota\bigr)
                                                   \in\mathcal O .
        \label{cm18-normalized-integrality}
\end{equation}
If \(Q\) is homogeneous of degree \(L\), then for every
\(c\in\mathbb C\),
\begin{equation}
 \left|J_{Q^\iota}\bigl(
             \mathcal J_{c j_0}(f_0)^\iota\bigr)\right|_p
                     \le
                    \left|\iota\frac{c}{\bar\delta d}\right|_p^L .
 \label{cm18-normalized-scaled-bound}
\end{equation}
These statements concern the original \(j_0=\mathrm{jetScale}\);
they do not substitute a differently normalized period.
\end{checkpointtheorem}

\begin{proof}
Use \eqref{cm18-source-factorization}.
By Lemma~\ref{cm18-period-lattice}, the coefficients of
\(\nu_j=\iota(P_{\rm loc})u_j^\dagger\) are integral.
Rescale every variable by \(\iota(dP_{\rm loc})\).
The theta forms become \(\mu_j=d\nu_j\), and the integral
parameter series becomes an element of \(B_\mu\).
The scale on the left is exactly
\[
  (dP_{\rm loc})(\bar\delta A_0/\Omega_0)
                  =\bar\delta\,d\,j_0 .
\]
Theorem~\ref{cm18-differential-ring} now gives
\eqref{cm18-normalized-integrality}.
For a homogeneous polynomial,
\(J_Q(F(aZ))=a^LJ_Q(F)\); rescale by
\(a=c/(\bar\delta d)\) to obtain
\eqref{cm18-normalized-scaled-bound}.
This identity also covers \(c=0\), with the usual degree-zero
interpretation.

To match the differential operator in the source, its definition
is
\[
 [Z^\alpha]\mathcal J_a(f_0)
       =\frac{a^{|\alpha|}}{\alpha!}
                   \Theta(v_{Z^\alpha}\otimes f_0).
\]
Hence for homogeneous \(Q\) of degree \(L\),
\[
                 J_Q(\mathcal J_a(f_0))
                         =a^L\Theta(v_Q\otimes f_0).
\]
The factorial cancels exactly.  No further factorial, volume, or
CM-period scalar is present in this last identification.
\proofcode{}{\rangeref{New/Derivatives/Vacuum/Divisibility}{L57}{Divisibility},
\rangeref{New/Derivatives/Vacuum/Divisibility}{L100}{Divisibility}}
\end{proof}

\begin{checkpointcorollary}[One bounded denominator for any fixed vacuum scalar]
\label{cm18-arbitrary-vacuum-bound}
There is a nonzero scalar \(c_*\), independent of \(p\), such that
\(c_*v_1\), with \(v_1\) the rank-one vacuum, has integral
values at every finite point and every \(p\)-adic embedding.
No bound on its complex conjugates is asserted.

Consequently, for any fixed scalar \(c_{\rm vac}\), the statement
of Theorem~\ref{cm18-normalized-jets} for the rank-\(n\) vacuum
\(c_{\rm vac}^{\,n}v\) remains true with the right side of
\eqref{cm18-normalized-scaled-bound} multiplied by
\begin{equation}
                        |\iota(c_{\rm vac}/c_*)|_p^{\,n}.
                        \label{cm18-vacuum-ratio-bound}
\end{equation}
For each fixed pair \((p,\iota)\), one denominator therefore
bounds all these jets uniformly in the finite translates and
their finite integral combinations.
No rational integer denominator uniform over all primes and embeddings is
asserted for an arbitrary complex \(c_{\rm vac}\).
This does not give bound one for the prescribed scalar.
\end{checkpointcorollary}

\begin{proof}
Use the powers-of-\(\zeta_q\) frame, repeated \(q\) times, in
rank one, and the explicit product \(F\) of
\eqref{cm18-frame-theta}.  Its finite-point values are integral
at every embedding: every finite translate acts on \(F\) as a
rational translate, whose theta value is a product of torsion
values in \eqref{cm18-frame-translated-series}.
This uses Lemma~\ref{cm18-torsion-values}, not a denominator
bound for an inverse Fourier transform.

Since \(\Theta_F(0)=1\), not every coefficient \(c_x\) in
\eqref{cm18-finite-fourier-equations} is zero.
Choose a nonzero one, and set \(c_*=c_x\).
The first equality in those equations expresses \(c_*v_1\)
as a finite sum of translates of \(F\) with root-of-unity
coefficients.  It has no factor \(M^{-1}\).
Its finite-point values are therefore integral simultaneously
at all primes.  This choice is made once over \(\mathbb C\),
independently of \(p\).

The standard rank-\(n\) vacuum is the tensor product of the
rank-one vacua.  Thus \(c_*^n v\) satisfies (IV).
Every standard datum formed with \(c_{\rm vac}^n v\) equals
\((c_{\rm vac}/c_*)^n\) times the corresponding datum formed
with \(c_*^n v\).  Apply
Theorem~\ref{cm18-normalized-jets} to the latter and use linearity.
\proofcode{}{\rangeref{New/Derivatives/Vacuum/IntegralVacuum}{L228}{IntegralVacuum},
\rangeref{New/Derivatives/Vacuum/Divisibility}{L100}{Divisibility}}
\end{proof}

\begin{checkpointlemma}[From ordinary jets to transported Weyl gauges]
\label{cm18-schur-gauge}
Consider the theta kernel between the standard positive
definite ranks \(n,n'\), with fitting Weyl shape \(\kappa\),
its prescribed determinant twists, and scale \(c j_0\).
Let \(L\) be the degree of its polynomial Schur matrix
(\(L=\mathrm{boxes}(\kappa,n')\) in the source).
Assume (IV) for the fixed vacuum on the underlying rank-\(nn'\)
Weil space.  For every \(f_0\in\mathcal S_\delta\), every
finite pair \(g,h\), and every source vector \(\xi\),
\begin{equation}
 \|K_{f_0}(g,h)\xi\|_{h,\mathrm{Weyl}}
       \le
       \left|\iota\frac{c}{\bar\delta d}\right|_p^L
                                  \|\xi\|_{g,\mathrm{Weyl}} .
 \label{cm18-transported-gauge}
\end{equation}
The same statement for an arbitrary fixed vacuum scalar has the
additional factor
\(|\iota(c_{\rm vac}/c_*)|_p^{nn'}\).
\end{checkpointlemma}

\begin{proof}
In the integral standard-tableau bases, every Schur matrix entry
is an integral homogeneous polynomial of degree \(L\) in the
matrix variables.  This follows directly from the construction
of Weyl modules using tensor and exterior powers and integral
straightening: it is the matrix of the universal linear map
over \(\mathbb Z[Z]\).  No normalized Young symmetrizer is used.
Therefore Theorem~\ref{cm18-normalized-jets} bounds every entry
of the jet matrix by the displayed factor.  The supremum norm
of its action has the same bound, by the ultrametric inequality.

We spell out why this entrywise statement suffices for all
finite points.  First, standard data are preserved by
Heisenberg translations whose \(\delta\)-multiple is integral
above \(p\): composition adds the two supports and contributes
only a root of unity.
They are also preserved by a finite Weil point \(k\) integral
above \(p\).  In the standard lattice model the exact vacuum
formula is
\[
 \omega(k)H(x)v^\circ
   =\mathrm{finMultiplier}(k^{-1})^{-1}H(kx)
       \sum_{y\in L_f/(L_f\cap k^{-1}L_f)}
                                      H(ky)v^\circ ,
 \qquad L_f=\widehat{\mathcal O}_E^{\,nn'}.
\]
The quotient is finite; its local factor at every place above
\(p\) is trivial.  The multiplier has the exact definition
\(\mathrm{finMultiplier}(k)=\chi_{\rm fin}(\det u_k)\), where
\(u_kL_f=L_f\cap k^{-1}L_f\).
At places above \(p\) this intersection is \(L_f\), so
\(\det u_k\) is a unit there.
The principal-idele norm calculation in
Lemma~\ref{cm18-period-lattice} therefore gives
\(|\iota\mathrm{finMultiplier}(k)|_p=1\), and also the same
equality for \(k^{-1}\).
The vectors \(kx,ky\) have the required integrality above \(p\).
This proves stability, keeping the same \(v^\circ\).
The two twisting characters contribute units on such integral
points as well.

Second, rational points of these unitary groups approximate
any prescribed finite collection of local points.
For this specific group this is elementary weak approximation:
the Cayley map from skew-hermitian matrices is a rational
isomorphism onto a dense open subset of the unitary group;
that open subset is dense in each local topology, and weak
approximation on the underlying \(F\)-vector space supplies
the required rational matrices.
Thus choose rational \(\gamma,\eta\) so that
\(\gamma g\) and \(\eta h\) are integral at every place above
\(p\).  The datum translated by this integral pair remains
standard by the first step.

Rational equivariance of the theta kernel moves \(\gamma,\eta\)
to the corresponding algebraic Weyl actions on its two sides.
The transported gauge is, by definition, the supremum norm
after applying the inverse of that Weyl action at the finite
point.  It is unchanged by simultaneous rational translation
of the point and vector, and by right multiplication by a
\(p\)-integral point, whose Weyl matrix and inverse are integral.
Hence both gauges reduce to the supremum norms at the identity,
where the previously proved entrywise estimate applies.
The determinant twists cancel in precisely these transported
gauges; their values on the residual integral points are units.
This proves \eqref{cm18-transported-gauge}.
The last assertion follows from
Corollary~\ref{cm18-arbitrary-vacuum-bound}.
\proofcode{}{\src{New/UpperBound/Kernels/ThetaLiftGauge}{149}{pairWeil_mem_standardData},
\src{New/UpperBound/Kernels/ThetaLiftGauge}{186}{omega_mem_raises_of_schurJet_le},
\src{New/UpperBound/Kernels/ThetaLiftGauge}{298}{mem_raises_of_standardData}}
\end{proof}

\begin{checkpointcorollary}[Integrality of jets at the level prime]
\label{cm18-level-prime-jets}
At the level prime \(N\) of \S\ref{theta17-section}, assume (IV)
for the original scaled vacua used in the chain.
Then the normalized-jet assertion \((J_N)\) stated there holds.

More explicitly, let \(c_0\in\mathbb Z\) lift the reduction of
\(\beta\) at the chosen prime of \(K\) above \(N\), and put
\(\delta=\beta-c_0\).
Then \(\delta\ne0\), its valuations at the induced places are
positive, and
\[
                   |\iota(\bar\delta d)|_N=1.
\]
For every allowed twist and every standard datum with
\(\delta\)-cleared support, the original normalized Schur kernel
has transported gauge bound one at all finite pairs of points.
\end{checkpointcorollary}

\begin{proof}
The level-prime hypotheses give \(N\nmid d\) and splitting in
\(K\).  Since \(\bar\beta=1-\beta\), the reduction of
\(\bar\delta\) is \(1-2c_0\), whose square is \(-d\) modulo \(N\).
Thus \(\bar\delta d\) is a unit.
The induced CM embeddings all restrict to this chosen embedding
of \(K\), so \(\delta\) clears exactly the indicated poles.
Apply Lemma~\ref{cm18-schur-gauge} with the original scale
\(j_0\), hence \(c=1\).  The displayed factor is one.
The allowed twists affect only the unit factors already
included in that lemma.
\proofcode{}{\src{New/UpperBound/Kernels/ThetaLiftGauge}{298}{mem_raises_of_standardData},
\src{New/UpperBound/Divisibility/ValuationAtLevel}{133}{projOn_translateDatum_mem_standardData},
\src{New/UpperBound/Divisibility/ValuationAtLevel}{157}{schrodingerOpAt_directDatum_mem_raises}}
\end{proof}

\paragraph{The period of the fixed vacuum.}
For the chosen vacuum scalar, \((\mathrm{IV})\) implies \((J_N)\).
For an arbitrary fixed scalar, the construction with \(c_*\) gives a
uniform denominator bound. The determinant estimate uses the former
implication. Theorem~\ref{vac20-original-bound} proves (IV) and
bounds all complex conjugates of the scaled vacuum values.
Theorem~\ref{area20-same-root} gives the area formula for the same
period root.

\paragraph{Lean references for the CM calculations.}
\Slink{Lib/CM/Integrality/Doubling}{L115-L214}{Duplication and the fourth-root scalar};
\Slink{Lib/CM/Integrality/TorsionValues}{L286-L435}{Torsion integrality};
\Slink{Lib/CM/Integrality/IntegralSections}{L267-L445}{Halving interpolation};
\Slink{Lib/CM/Integrality/IsogenyIntegrality}{L43-L166}{Isogeny factors};
\Slink{Lib/CM/Integrality/LogTheta}{L330-L372}{The logarithmic quadratic coefficient};
\Slink{New/Derivatives/Vacuum/JetIntegrality}{L51-L209}{Ordinary-derivative ring};
\Slink{Lib/CM/ChowlaSelberg}{L454-L503}{Local product of isogeny multipliers};
\Slink{Lib/CM/ChowlaSelberg}{L696-L715}{The period root and its unit clause};
\Slink{New/Derivatives/Vacuum/ShortVectors}{L294-L529}{Dual-basis frame};
\Slink{New/Derivatives/Vacuum/StandardDataProducts}{L322-L548}{Vacuum expansion and the common clearing integer};
\Slink{New/Derivatives/Vacuum/Scale}{L36-L149}{Scale and ordinary-jet comparison};
\Slink{New/Derivatives/Vacuum/Divisibility}{L57-L139}{The original normalized jets};
\Slink{New/UpperBound/Kernels/ThetaLiftGauge}{L185-L325}{Transported Weyl gauges}.

\subsection{Bounded class-sum distributions at every coefficient prime}
\label{measure18-section}

For a fixed scalar, Corollary~\ref{cm18-arbitrary-vacuum-bound}
bounds the coefficients of the class-sum distributions uniformly
in the auxiliary modulus. This bound suffices for the fixed-prime
measure. For \(z\ge2\) the convergent rank-one norm calculation
identifies the distribution with the critical values. For \(z=1\)
we use the equal-rank period comparison of
Theorem~\ref{ep19-endpoint}.

Fix a ramified critical pair \(p=(\nu,z)\) as in
\S\ref{measure17-section}. Put \(f=[E:K]=[E:\mathbb Q]/2\), where
\(K=\mathbb Q(\sqrt{-d})\), and let \(M\) be the prescribed level
integer. The group order \(g_*\) of \eqref{inertia8-group-order-definition},
the vacuum scalar \(c_{\mathrm{vac}}\) of (IV), and the jet scale
\(j_0\) of \eqref{cm18-jet-scale-definition} are independent of
\(Q\). Since \(M\) lies in the product of the chosen prime ideals,
\begin{equation}
    NQ\,M^a\in\mathfrak m_{Q,a},\qquad
    \mathfrak m_{Q,a}
       =\left(\prod_{w\in S_{\mathrm{ch}}}\mathfrak p_w\right)^a
                           \prod_{w\in Q}\mathfrak p_w .
    \label{measure18-modulus-clearing}
\end{equation}
Fix any prime $\ell$, an embedding $\iota$, and moduli with
$\ell\nmid NQ$.  Put $\widehat\iota=\iota\circ\overline{\phantom z}$
and
\[
 e_\iota=|\iota(c_{\mathrm{vac}}/c_*)|_\ell,
 \qquad
 e_{\widehat\iota}
       =|\widehat\iota(c_{\mathrm{vac}}/c_*)|_\ell,
\]
where the single nonzero scalar $c_*$ is from
Corollary~\ref{cm18-arbitrary-vacuum-bound}.

\begin{checkpointtheorem}[Uniform Fourier bounds for the two geometric families]
\label{measure18-geometric-fourier}
At every fixed $(\ell,\iota)$, each of the following families has
finite Fourier coefficients with valuations bounded below by one
constant independent of $Q$ and of the coefficient index.

For $z\ge2$, put $n=2z$, $L=\sum_\sigma(c_\sigma-z)$ and
\[
 D_p=M^{2fn}(Md)^L,\qquad
 T_Q(\tau)=\frac{g_*D_p^2}{(NQ)^{n-1}}
                                  \|\phi_{Q,\tau}\|^2 .
\]
Here \(\phi_{Q,\tau}\) is the theta lift from the definite line to
the standard definite rank-\(n\) space, multiplied by
\(c_{\mathrm{vac}}^n(\overline{\pi_M}\,j_0)^L\). The algebraic
integer \(\overline{\pi_M}\) is \(\operatorname{star}(D.\mathrm{piMBar})\)
in Lean, and the resulting \(T\) is \(\mathrm{integralAlgebraicPart}\).

For $z=1$, put $L_1=2\sum_\sigma(c_\sigma-1)$ and
\begin{equation}
 C_1=M^{16f}c_{\mathrm{vac}}^4(M^2d j_0)^{L_1},\qquad
 T_Q(\tau)=|g_*C_1\Lambda_Q(\tau)|^2,
 \label{measure18-endpoint-family}
\end{equation}
where $\Lambda_Q(\tau)$ is the rank-two determinant period
of $\nu\tau\upsilon_{U(1)}$, with polynomial
$\prod_\sigma\det^{c_\sigma-1}$ and modulus
$\mathfrak m_{Q,2}$.  The displayed $C_1$ is the explicit
$\mathrm{modKernelScale}$ witness used in $\mathrm{ClassSums}$.
No assertion that $\Lambda_\varnothing(1)\ne0$ is needed for
this coefficient bound.
\end{checkpointtheorem}

\begin{proof}
By Lemma~\ref{measure17-fourier} it suffices to bound the
coefficients of a group-ring element giving each family.
For squared norms we use the product and adjoint of
Lemma~\ref{measure17-convolution} at \(\iota\) and
\(\widehat\iota\).

For a residue datum of integral values in Weil rank \(k\), Fourier
inversion on each coordinate has denominator dividing the order of the
residue module. If \(NQ\,\delta\in\mathfrak m\), the \(\ell\)-part of
the product of the denominators divides \(\delta^{2fk}\), the index
of \(\delta\widehat{\mathcal O}_E^k\), since \(\ell\nmid NQ\).
After multiplication by \(\delta^{2fk}\) the datum is an integral
combination of Heisenberg translates with \(\delta\)-multiples
integral above \(\ell\). The coefficients sum products of roots
of unity and the original residue values.

For \(z\ge2\) take \((k,\delta)=(n,M)\). The column indicator at the
old places and first-coordinate indicator at \(Q\) have integral
values. Their degree is \(L\). The factor \((Md)^L\) cancels the
jet denominator in Lemma~\ref{cm18-schur-gauge}, giving the
transported bound at every source point \(g\) and receiver point \(h\),
\begin{equation}
 \|D_p K_Q(g,h)\|_{\iota,h}\le
              e_\iota^n|\iota\overline{\pi_M}|_\ell^L\le e_\iota^n .
 \label{measure18-point-bound}
\end{equation}
The source class sum is
\(\phi_{Q,\tau}(h)=\sum_a \tau(\det g_{Q,a})^{-1}K_Q(g_{Q,a},h)\).
Its stabilizers are trivial by the norm bound following
\eqref{short37-evaluation}: the chosen-prime product divides
\(\eta-1\), while every archimedean conjugate of \(\eta-1\) has
modulus at most two. Thus each transported coordinate of \(D_p\phi\)
is the character evaluation of a group-ring element of norm at most
\(e_\iota^n\), and the same holds at \(\widehat\iota\).

Let \(H_Q(a,b)\) be the receiver class sum of the Gram pairings
of the kernels at \(b,a\). Expanding the receiver norm puts
\begin{equation}
          \frac{g_*D_p^2}{(NQ)^{n-1}}H_Q(a,b)
                     \quad\text{at }[\det(g_{Q,b}/g_{Q,a})].
          \label{measure18-norm-coefficients}
\end{equation}
The transported Gram matrix has a fixed coefficient bound \(B_\kappa\).
The receiver rank satisfies \(n=2z\le2t\le2n_m\), since
\(n_m=k+m(t+1)\) and \(m\ge1\). Its level preserves the integral
lattice. After conjugation into that level, reduction at the chosen
places embeds each class stabilizer in
\(\prod_{w\in S_{\mathrm{ch}}}\mathrm{GL}_n(k_w)\) by the trace
argument following \eqref{short37-evaluation}, since \(p_0>(2n)^2\)
on the constructed scales. Here \(k_w\) is the residue field at \(w\).
Since \(n\le2t\le rt\), the block diagonal inclusion into
\(\prod_{w\in S_{\mathrm{ch}}}\mathrm{GL}_{rt}(k_w)\) shows that
each stabilizer order divides \(g_*\). Also \(NQ\) is an \(\ell\)-adic
unit. The convolution estimate therefore bounds all
coefficients by \(B_\kappa e_\iota^n e_{\widehat\iota}^n\).

For \(z=1\) use \((k,\delta)=(4,M^2)\). Now
\eqref{measure18-modulus-clearing} gives \(\delta^{2fk}=M^{16f}\).
The determinant polynomial has integral coefficients and degree \(L_1\);
the scale \(M^2d j_0\) clears its jet denominator. Thus
\(C_1\theta_Q\), the scaled kernel for the identity residue matrix,
has bound \(e_\iota^4\) at points integral above \(\ell\).
Weak approximation as in Lemma~\ref{cm18-schur-gauge} moves every
receiver point into this set. The determinant weight cancels the
splitting character under this rational translation.

Expand the residue character on invertible matrices into point
indicators and absorb each matrix by an integral lift \(\widetilde y\).
The full-level class sum gives \(g_*C_1\Lambda_Q(\tau)=U_Q(\tau)\), where
\[
 U_Q=\sum_{x,y}\frac{g_*}{|\operatorname{Aut}(x)|}\,
        C_1\theta_Q(x\widetilde y)[\det(x\widetilde y)] .
\]
Here \(x\) runs over the rank-two classes and
\(y\in\mathrm{GL}_2(\mathcal O_E/\mathfrak m_{Q,2})\).
The same reduction in rank two makes the stabilizer quotient integral, so \(\|U_Q\|_\iota\le e_\iota^4\).
The coefficients of \(U_QU_Q^*\) have bound
\(e_\iota^4 e_{\widehat\iota}^4\), uniformly in \(Q\), as required.

\proofcode{, comparison}{The same two class-sum expansions in Lean give
the coefficients explicitly. Convolution here applies their common
ultrametric estimate to both squared norms. See
\rangeref{New/UpperBound/Objects/LiftChains}{L548-L565}{divisibility of stabilizer orders},
\rangeref{New/UpperBound/Kernels/ThetaLiftGauge}{L451-L478}{ThetaLiftGauge},
\rangeref{New/OneLift/HeckeValues/AlgebraicPartIntegrality}{L285-L391}{AlgebraicPartIntegrality},
\rangeref{New/Congruences/Selmer/ClassSums}{L226-L301}{ClassSums}}
\end{proof}

\begin{checkpointcorollary}[A common complex rescaling gives simultaneous integrality]
\label{measure18-common-scaling}
For the first family choose a positive integer $R_\kappa$ clearing
the fixed rational Gram matrix, with $R_\kappa=1$ in its integral
normalization, and put
\[
 r=\frac{c_*}{c_{\mathrm{vac}}},\qquad
 \widetilde T_Q=
 \begin{cases}
 R_\kappa(r\bar r)^n T_Q,&z\ge2,\\
 (r\bar r)^4 T_Q,&z=1.
 \end{cases}
\]
All finite Fourier coefficients of \(\widetilde T_Q\) belong to
\(\mathrm{integralAway}(NQ)\) as defined in
\eqref{measure17-global-integrality}. The rescaling of the measure is
nonzero and independent of \(Q\) and \(\tau\). The theta-chain height
estimate uses \(c_{\mathrm{vac}}\).
\end{checkpointcorollary}

\begin{proof}
Use \(c_*\) as vacuum scalar in the class sums of
Theorem~\ref{measure18-geometric-fourier}, where \(g_*\) clears the
stabilizer orders. Corollary~\ref{cm18-arbitrary-vacuum-bound} gives the integral-value
clause at this scalar for every embedding, so both factors
\(e_\iota,e_{\widehat\iota}\) become one. For \(z\ge2\), the lifts
are thereby multiplied by \(r^n\) and \(R_\kappa\) clears the
rational Gram matrix of the integral tableau basis. At the endpoint
the factor on the period including its scale is \(r^4\). Squaring
the two norms gives precisely \(\widetilde T_Q\). All remaining
denominators are supported on \(NQ\).

\proofcode{, formal context}{Lean scales the residue datum into the integral vacuum lattice.
Here a common vacuum scalar cancels the two conjugate factors before
evaluating the squared period. The integral datum is treated in \rangeref{New/UpperBound/Kernels/ThetaLiftGauge}{L455-L478}{ThetaLiftGauge},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointproposition}[The convergent rank-one norm at points at least two]
\label{measure18-positive-point-norm}
For $z\ge2$, let $\Xi_{Q,\tau}$ be the unscaled lift underlying
$\phi_{Q,\tau}$, let $H_\kappa=\prod_\sigma(c_\sigma-z)!$,
and let $d_\kappa$ be the dimension of its receiver Weyl module.
Then, in the quotient-measure conventions of this note,
\begin{equation}
 \|\Xi_{Q,\tau}\|^2
  =\frac{\operatorname{vol}[U(n)]\operatorname{vol}[U(1)]}
          {\zeta_F(2z)}
      H_\kappa d_\kappa
      \prod_{w\in S_{\mathrm{ch}}}(q_w-1)\,
      (NQ)^{n-1} L_Q(z,\tau).
 \label{measure18-rankone-norm}
\end{equation}
In particular the multiplier of $(NQ)^{n-1}L_Q(z,\tau)$ is
nonzero and independent of both $Q$ and $\tau$, including
characters whose labelled modulus is not minimal.
\end{checkpointproposition}

\begin{proof}
Apply the convergent graph-doubling identity
\eqref{theta-first-doubling} to the lift of the constant $1$
on the definite line.  Its rank condition is $2<n=2z$.
The source quotient is compact, so its constant form supplies
the decay condition; the prescribed nonzero column at a chosen
place supplies clean support.  These verify the hypotheses
of the stated classical identity.  At infinity the character
of the degree-$(c_\sigma-z)$ polynomial cancels the source
splitting weight.  Its matrix coefficient is constant, with
Fock norm $H_\kappa$.  The source pairing contributes
$\operatorname{vol}[U(1)]$ and the graph formula contributes
$\operatorname{vol}[U(n)]$.
Schur orthogonality on the compact receiver converts its
scalar Petersson norm to its Weyl class-sum norm by
$d_\kappa[K_{0,n}:K_{\mathrm{rec}}]$.
Conversion from the rank-one integral to the chosen-level
class sum contributes the square of
$[K_{0,1}:K_{\mathrm{old}}]=\prod_{w\in S_{\mathrm{ch}}}(q_w-1)$.

We compute the local factors with their level indices. A residue
column in \(\mathbb F_q^n\) has additive
mass $q^{-n}$, and the source subgroup congruent to $1$ has
multiplicative mass $(q-1)^{-1}$.  At an old chosen place
the test is the indicator of the prescribed nonzero column;
the receiver index is $q^n-1$.  Its contribution, including
the source class-sum conversion, is
\[
       (q-1)^2(q^n-1)q^{-n}(q-1)^{-1}
                       =(q-1)(1-q^{-n}).
\]
At a place of $Q$, the block datum is the tame
character $\psi(Y_1)$, extended by zero when $Y_1=0$.
Its mean square is $(q-1)/q$.  The splitting-character
factor cancels its action by source units, so its source
matrix coefficient is this constant on all units and zero
on nonunit scalars.  A receiver element preserving the
hyperplane $Y_1=0$ acts on this block through its residue
character on the one-dimensional quotient, together with
the prescribed determinant twist.  These factors have
complex modulus one, so this is exactly its receiver level
for the norm conversion.  The hyperplane-stabilizer index
is $(q^n-1)/(q-1)$.  Its local contribution is therefore
\[
 \frac{q^n-1}{q-1}\frac{q-1}{q}
                              =q^{n-1}(1-q^{-n}).
\]
At an old place, preservation of the prescribed column
forces the scalar's residue to be $1$; at a $Q$-place,
preservation of the unit first coordinate forces just its
valuation to be zero.  This latter argument also applies
when $\psi$ is the trivial multiplicative character, still
extended by zero at zero.  The point-datum expansion used
in the preceding theorem gives the same lift by summing
source translates; it need not equal this block as a finite
Weil vector.

At an unmarked split pair write
$u=(\nu\tau)^E(\varpi_w)$.  A source scalar of valuation
$a$ contributes $u^{-a}q^{-|a|z}$, by intersecting the two
integral boxes and multiplying by the oscillator half-density.
The two factors are respectively
$q^{n\min(a,0)}$ and $q^{-an/2}$.
Hence its integral, with units of volume one, is
\[
 \sum_{a\in\mathbb Z}u^{-a}q^{-|a|z}
       =\frac{1-q^{-2z}}{(1-uq^{-z})(1-u^{-1}q^{-z})}.
\]
The splitting-character power cancels the corresponding Weil
multiplier, leaving exactly this $u^{-a}$.
At a nonsplit finite place the norm-one source is compact
and fixes the vacuum, giving factor $1$.  The unramified
base-change character is trivial there, and $E/F$ is finite
unramified, so this too is the local ratio of $L(z)$ to
$\zeta_F(2z)$.
All products converge absolutely for $z\ge2$.
Multiplication over the unmarked places, followed by the
displayed marked factors, proves
\eqref{measure18-rankone-norm}.  This calculation uses the
unscaled vacuum and does not use an archimedean formula for
$j_0$ or $c_{\mathrm{vac}}$.
\proofcode{, formal context}{\rangeref{New/OneLift/HeckeValues/AlgebraicPartIntegrality}{L285-L391}{AlgebraicPartIntegrality},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointcorollary}[Fixed-prime special-value systems for every prime at $z\ge2$]
\label{measure18-positive-point-systems}
For every ramified critical pair with $z\ge2$, every coefficient
prime $\ell$, and every fixed $\iota$, the canonical values
$G_Q$ of Theorem~\ref{measure17-canonical-values} satisfy the
uniform Fourier bound of Theorem~\ref{measure17-uniform-criterion}.
They therefore give the integral systems and the ratio estimate of
Corollary~\ref{measure17-fixed-prime-system}.
In fact there is a common nonzero complex scalar $C$, independent
of $Q$ and $\tau$, for which the Fourier coefficients of $CG_Q$
are integral away from $NQ$ at every embedding simultaneously.
\end{checkpointcorollary}

\begin{proof}
The scaling from $\Xi$ to $\phi$ is the fixed nonzero scalar
$s_p=c_{\mathrm{vac}}^n(\overline{\pi_M}j_0)^L$.
Proposition~\ref{measure18-positive-point-norm} gives
$T_Q(\tau)=A_p L_Q(z,\tau)$, where
\[
 A_p=g_*D_p^2|s_p|^2
       \frac{\operatorname{vol}[U(n)]\operatorname{vol}[U(1)]}
          {\zeta_F(2z)}H_\kappa d_\kappa
                        \prod_{w\in S_{\mathrm{ch}}}(q_w-1)\ne0.
\]
Since $L_\varnothing(z,1)>0$, the number $T_\varnothing(1)$
is nonzero and $T_Q/T_\varnothing(1)=G_Q$ at every labelled
modulus.  Dividing the coefficient bound of
Theorem~\ref{measure18-geometric-fourier} by this one fixed
nonzero number preserves a uniform lower valuation bound.
The two cited measure results complete the construction.
No numerical bound for this fixed scalar is needed: its
valuation cancels in the ratio argument.
For the last assertion, use $\widetilde T$ from
Corollary~\ref{measure18-common-scaling} and take
$C=\widetilde T_\varnothing(1)\ne0$.
Its normalized values are still $G_Q$, so its explicitly constructed
coefficients give the stronger simultaneous integral family as well.
\proofcode{, formal context}{\rangeref{New/OneLift/HeckeValues/AlgebraicPartIntegrality}{L285-L391}{AlgebraicPartIntegrality},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointproposition}[Endpoint comparison and change of modulus]
\label{measure18-endpoint-boundary}
For $z=1$, Theorem~\ref{measure18-geometric-fourier} proves
the bounded-coefficient assertion for the determinant
period family at every coefficient prime.  To identify that
family with $G_Q$ it suffices to prove the single statement
\begin{equation}
 \exists C_p\in\mathbb R^\times\quad
 C_p|\Lambda_Q(\tau)|^2
       =N_*NQ\,L_Q(1,\tau)^2
       \quad\text{for every primitive }(Q,\tau).
 \tag{EP}\label{measure18-endpoint-comparison}
\end{equation}
The empty auxiliary modulus is included.  Under (EP), the fixed-prime
systems of Corollary~\ref{measure17-fixed-prime-system}
exist also for $z=1$ at every prime.  Theorem~\ref{ep19-endpoint}
proves (EP) below; its proof is separate from the jet estimates.
\end{checkpointproposition}

\begin{proof}
We verify the change-of-modulus rule independently of (EP).
Insert an unramified split place of norm $q$, put
$u=(\nu\tau)^E(\varpi)$, and put $a=qu$.
For a subspace $U\subseteq\mathbb F_q^2$, choose an
elementary-divisor representative $B_U$ with residue kernel
$U$, and put $\gamma_U=B_U^{\mathsf t}$.  Define the finite Hecke
operators, including their polynomial normalization, by
\[
 \mathcal T_j=q^{\binom j2}
       \sum_{\dim U=j}R(\gamma_U),\qquad
 \mathcal H(X)=\sum_{j=0}^2(-X)^j\mathcal T_j.
\]
The twisted Weil action of $\gamma_U$ on the vacuum
has scalar $a^{\dim U}$ and support
$U\subseteq\ker(\bar Y^{\mathsf t})$.
The identity $a=qu$ follows from
$(\nu\tau\upsilon_{U(1)})^E\upsilon^{-2}=(\nu\tau)^E$.
Consequently the pointwise multiplier of $\mathcal H(X)$ is
\[
 \sum_{U\subseteq\ker(\bar Y^{\mathsf t})}
       (-Xa)^{\dim U}q^{\binom{\dim U}{2}}
       =\prod_{j=0}^{1-\operatorname{rank}\bar Y}(1-q^jXa).
\]
In dimensions $0,1,2$ this is respectively $1$, $1-Xa$,
and $1-(q+1)Xa+q(Xa)^2$.
At $X=a^{-1}$ it is the indicator of invertible reduction,
which inserts exactly the required trivial-residue datum.
The full-level period is an integral and is invariant under
each right translation.  Thus its value on $\mathcal T_j$
is $q^{\binom j2}\#\{U:\dim U=j\}$ times its original
value: these three multipliers are $1,q+1,q$.
Its value on $\mathcal H(X)$ is consequently
$(1-X)(1-qX)$ times the original period.  Here the pointwise
factor $a^j$ belongs to the Weil action already being
translated; it does not multiply the invariant integral a
second time.  Evaluation at $X=a^{-1}$ gives
\[
 \Lambda_{Q\cup\{w\}}(\tau)
       =(1-q^{-1}u^{-1})(1-u^{-1})\Lambda_Q(\tau).
\]
Taking the squared modulus gives precisely the Euler factors
with exponents $\{0,1\}$.

If (EP) holds, its empty-modulus instance gives
$\Lambda_\varnothing(1)\ne0$.
Proposition~\ref{measure17-functional-equation} converts the primitive
instances to
\[
 T_Q(\tau)
    =\frac{g_*^2|C_1|^2N_*}{C_p\kappa_p}
                              L_Q(0,\tau)L_Q(1,\tau).
\]
The Euler rule just proved extends the identity to every
padded modulus, without dividing by possibly zero factors.
Divide by $T_\varnothing(1)$, apply
Theorem~\ref{measure18-geometric-fourier}, and then the
uniform criterion.  This proves the implication.
Statement (EP) compares an equal-rank determinant period to
a critical $L$-value.  The convergent calculation above has
strict rank inequality $2<n$ and cannot be applied at $n=2$.
Neither nonvanishing of this period nor its common analytic
normalization follows from its bounded coefficients or its
Euler insertion identity.
\proofcode{, formal context}{\rangeref{New/OneLift/HeckeValues/AlgebraicPartIntegrality}{L285-L391}{AlgebraicPartIntegrality},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\paragraph{Lean references for the theta lift and determinant period.}
The two coefficient expansions are
\Slink{New/OneLift/HeckeValues/AlgebraicPartIntegrality}{L285-L391}{the kernel-pairing expansion}
and \Slink{New/Congruences/Selmer/ClassSums}{L226-L301}{the determinant-period expansion}.
The fixed scale $C_1$ is
\Slink{New/UpperBound/Kernels/DefiniteKernelSize}{L119-L130}{the explicit kernel scale}.
The norm calculation agrees with
\Slink{New/OneLift/HeckeValues/CharacterLiftNorm}{L430-L598}{the rank-one formula}
and \Slink{New/OneLift/HeckeValues/TwistedRatio}{L66-L98}{its uniform multiplier}.
The endpoint statement (EP) has its source counterpart in
\Slink{New/Congruences/Selmer/ClassSums}{L169-L196}{the inverse determinant-period comparison}.
To establish (EP), we compute the determinant polynomial and the
modulus of the scalar in the exchange.

\subsection[Uniform normalization of the exchange at z = 1]{Uniform normalization of the exchange at \(z=1\)}
\label{ep19-section}

In Theorem~\ref{exchange38-identity} the real vector and the scalar
may depend on the finite character. For (EP) we must choose a real
vector before choosing that character and determine the modulus of
the scalar. Throughout the calculation we fix the real weight,
field, framed spaces, and Haar measures. The tame character and its
finite ramification set may vary.
This distinction is essential for a single comparison constant.

Write $\omega$ for a unitary character of the norm-one ideles of
positive integral weight $\mu=(\mu_\sigma)$, and let $S_\omega$ be
its nonempty split tame ramified set, disjoint from its conjugate.
Put
\[
 q(\omega)=\prod_{w\in S_\omega}q_w,\qquad
 \Pi_\omega(e)
   =q(\omega)^{e^2}\prod_{j=1}^{e}|L^{S_\omega}(j,\omega)|^2
       \quad(e\ge0),\qquad
 \Pi_\omega(-e)=\Pi_\omega(e)^{-1}.
\]
Here $\Pi_\omega(0)=1$, and the $L$-function is that of
the base change $a\mapsto\omega(a/\bar a)$.
The classical nonvanishing on $\operatorname{Re}s\ge1$ for these
nonzero-weight unitary Hecke characters, already used in
\S\ref{theta-plane-reconstruction}, makes every displayed
quantity positive.  No nonvanishing inside the critical strip
is asserted or used.

\begin{checkpointlemma}[The modulus of the ramified line factor]
\label{ep19-gauss-uniform}
Fix the adapted frames and measures of
Theorem~\ref{thm:theta-plane-constant-term}.  For each of its two
Poisson models there is a positive constant $b_\pm$, independent
of $\omega$ and $S_\omega$, such that the scalar in that theorem
can be written $\epsilon_\pm(\omega)$ with
\[
                         |\epsilon_\pm(\omega)|=b_\pm.
\]
Consequently the entire varying conductor contribution to the
absolute value of the line term at a real point $x\ge1$ is
\[
          q(\omega)^{x-1/2}|L^{S_\omega}(x,\omega)|.
\]
\end{checkpointlemma}

\begin{proof}
At a ramified place give $\mathcal O_w$ additive volume one and
use an additive character of conductor $\mathcal O_w$.
For the nontrivial residue character $\chi_w$, put
$f_w(t)=\mathbf1_{\mathcal O_w^\times}(t)\chi_w(t)^{-1}$.
Its Fourier transform is zero except at valuation $-1$ and is
there $\gamma_w\chi_w(\varpi_w a)$, where
\[
 \gamma_w=q_w^{-1}
       \sum_{u\in\mathbb F_{q_w}^{\times}}
                   \chi_w(u)^{-1}\psi_w(u/\varpi_w),
 \qquad |\gamma_w|^2=q_w^{-1}.
\]
For completeness, if $G=\sum_{u\ne0}\chi(u)^{-1}\psi(u)$,
then, on writing $u=tv$,
\[
 |G|^2
 =\sum_{t\ne0}\chi(t)^{-1}
                        \sum_{v\ne0}\psi((t-1)v)
 =(q-1)-\sum_{t\ne1}\chi(t)^{-1}=q.
\]
The support assertion follows by averaging on additive residue
cosets, and, for valuation less than $-1$, on the principal-unit
cosets.  Thus no character-dependent positive constant is hidden
in the Gauss sum.

The block-triangular calculation in the proof of
Theorem~\ref{thm:theta-plane-constant-term} leaves precisely one
such integral at each ramified place.  All other integrated
coordinates have factor $\mathbf1_{\mathcal O_w}$ and volume
one.  An integral change of frame contributes
$\chi_w(\det A)^{\pm1}$, of absolute value one.  Hence its
total Gauss factor $\gamma_\omega$, including these frame
phases, satisfies
\[
                         |\gamma_\omega|^2=q(\omega)^{-1}.
\]
The vacuum-slice factors $\lambda_\pm\ne0$ are fixed by the
global adapted splittings.  They do not acquire a new factor
when a ramified place is added: every such finite factor was
included in $\gamma_\omega$, with integral-coordinate volume one.

Let $a_0$ be the fixed scale idele, and choose the finite idele
$c_\omega$, supported on $\bar S_\omega$, that removes the
uniformizers from the finite line datum.  Then
$|c_\omega^{-1}|_f=q(\omega)$, and the translated idele
$K_\omega=a_0c_\omega^{-1}$ has
$|K_\omega|=|a_0|q(\omega)$.
The unshifted finite Tate integral is
$v_\pm L^{S_\omega}(x,\omega)$ for $x>1$, where $v_\pm>0$
is the volume of the \emph{full} finite unit-idele group for
the fixed product measure.  It is independent of the set
$S_\omega$.  Indeed the unit characters cancel at the ramified
places; elsewhere partition into valuation classes to obtain
the usual geometric Euler series.
If $c_{\rm unf}\ne0$ is the fixed orbit-unfolding measure
constant, the remaining scalar is exactly of the form
\[
 \epsilon_\pm(\omega)
  =c_{\rm unf}\lambda_\pm v_\pm
       \bigl(\gamma_\omega\sqrt{q(\omega)}\bigr)
                           \omega^E(K_\omega).
\]
Both factors in the final parentheses and the character value
have modulus one.  Therefore
$b_\pm=|c_{\rm unf}|\,|\lambda_\pm|v_\pm>0$ works
simultaneously for all the characters.

At $x=1$ we use continuity of the global unfolded Tate integral,
not absolute convergence of its Euler series.  The two Poisson
models give integrable Mellin majorants at $R$ and $1-R$ for
every $R>1$.  On a compact subinterval between them,
$t^x|\log t|^j$ is bounded by a fixed multiple of
$t^{R'}+t^{1-R'}$ for a slightly larger $R'>R$.
Since $|t^s|=t^{\operatorname{Re}s}$, these bounds also hold
uniformly on compact complex strips.  Dominated integration
of the entire functions $t^s$ proves holomorphy in each such
strip, hence continuity and real analyticity at $1$.
The real cone
integral is continuous there by the Schwartz seminorm estimate
already proved, and the Hecke $L$-function is continuous there.
The identity for $x>1$ consequently has the stated limit at $1$.
The full-rank datum kills the zero orbit in the constant-term
unfolding.  In the two line Poisson models the corresponding
zero summands vanish because $f_w(0)=\widehat f_w(0)=0$
at a ramified place.  Thus this passage has no residual
zero-term contribution.
\proofcode{}{\rangeref{Lib/SiegelWeil/Tower/LineGaussSums}{L436-L503}{LineGaussSums},
\rangeref{Lib/SiegelWeil/Tower/LargeSideConstantTerm}{L607-L680}{LargeSideConstantTerm},
\rangeref{Lib/SiegelWeil/Tower/LargeSideConstantTerm}{L730-L814}{LargeSideConstantTerm}}
\end{proof}

\begin{checkpointlemma}[Uniform one-plane descent, with its scalar size]
\label{ep19-plane-uniform}
Let $e=\dim V-\dim W/2$ be the lower plane parameter, an
integer.  There is a positive $d_e$, independent of $\omega$,
and a scalar $\gamma_e(\omega)\ne0$ such that the large
constant term is $\gamma_e(\omega)$ times the lower theta
integral and
\begin{equation}
 |\gamma_e(\omega)|^2\Pi_\omega(e)
             =d_e^2\Pi_\omega(e+1).
 \label{ep19-plane-ratio}
\end{equation}
Its lower real vector is $\mathcal C^+_{e+1}v^+$ if $e\ge0$,
and $\mathcal C^-_{-e}v^+$ if $e<0$.
Both operators depend only on the fixed real data and $\mu$.

Suppose an upper exchange, for real vectors chosen independently
of $\omega$, has scalar $a_\omega^+$ and satisfies
\[
 D^+|a_\omega^+|^2
                     =\Pi_\omega(e+1)R(\omega),
\]
where $D^+$ is independent of $\omega$.
After removing the plane, the new scalar and fixed coefficient are
\[
 a_\omega=\frac{\kappa_0a_\omega^+}{\gamma_e(\omega)},
 \qquad D=\frac{D^+d_e^2}{|\kappa_0|^2},
 \qquad D|a_\omega|^2=\Pi_\omega(e)R(\omega).
\]
Here $\kappa_0\ne0$ is the fixed small-side vacuum-slice factor.
The lower real vectors are still independent of $\omega$.
\end{checkpointlemma}

\begin{proof}
Put $x=e+1$ for $e\ge0$, and $x=-e$ for $e<0$; in both
cases $x\ge1$.  Lemma~\ref{ep19-gauss-uniform} and the plane
formula give
\[
 |\gamma_e(\omega)|
   =d_e q(\omega)^{x-1/2}|L^{S_\omega}(x,\omega)|,
 \qquad d_e=b_\pm|a_0|^x>0.
\]
For $e\ge0$, the identity
$(e+1)^2-e^2=2e+1$ proves
\eqref{ep19-plane-ratio} by canceling successive products.
For $e=-z-1<0$, the same calculation reads
\[
 \Pi_\omega(-z)
 =q(\omega)^{2z+1}|L^{S_\omega}(z+1,\omega)|^2
                         \Pi_\omega(-z-1).
\]
This is the inverse-product definition at negative indices;
it requires no evaluation of an Euler product at a nonpositive
integer.  In particular the crossing $e=-1$ uses the value at
$x=1$, covered by the preceding continuity argument.

Take the constant terms of the upper exchange.  Its two sides
give $\gamma_e(\omega)I$ and
$a_\omega^+\kappa_0J$, respectively.  Dividing by the
nonzero $\gamma_e(\omega)$ gives the claimed $a_\omega$.
Substitution in the norm relation proves the displayed formula
for $D$.  The cone, the dual cone and the zero slice are
archimedean linear maps determined by the fixed splittings,
the integer $e$ and $\mu$.  Thus their application never
makes a character-dependent choice of real vector.
Iterating preserves this quantifier order.
\proofcode{}{\rangeref{Lib/SiegelWeil/Tower/FiniteTateIntegral}{L42-L136}{FiniteTateIntegral},
\rangeref{New/Determinant/Exchange/RemovingPlanes}{L508-L610}{RemovingPlanes}}
\end{proof}

\begin{checkpointlemma}[Tame conductor versus the labelled modulus]
\label{ep19-modulus-inflation}
The determinant datum inflated from a nontrivial tame residue
character at $w$ is unchanged as a function on integral matrices
when $w$ in its labelled modulus is replaced by $w^a$, $a\ge1$.
Its line Gauss factor therefore still has squared modulus
$q_w^{-1}$.  The product in \eqref{ep19-plane-ratio} uses the
set of ramified primes, each once, rather than the norm of the
possibly larger labelled ideal.
For the endpoint modulus $\mathfrak m_{Q,2}$ and a primitive
twist, this product is exactly $q(\omega)=N_*NQ$.
\end{checkpointlemma}

\begin{proof}
A matrix over $\mathcal O_w$ is invertible modulo $w^a$ if
and only if its determinant is a unit.  On this set the inflated
character of its determinant reads only the reduction modulo
$w$.  Thus the two pullback functions on integral matrices
are identical, and both vanish on nonintegral matrices.
All their theta integrals and line Fourier transforms are
therefore identical; changing the presentation through a
finite quotient inserts no counting or volume factor.
In $\mathfrak m_{Q,2}$ the old primes appear to exponent two,
while the primitive auxiliary primes appear to exponent one.
The character is nontrivial exactly on $S_{\mathrm{ch}}\cup Q$, so its
squarefree norm is $N_*NQ$.  Even when $Q$ is empty,
$S_{\mathrm{ch}}$ remains nonempty.  The nonempty-ramification hypothesis
of the exchange therefore still holds.
\proofcode{, formal context}{\rangeref{New/Determinant/Exchange/RemovingPlanes}{L508-L610}{RemovingPlanes},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\paragraph{Calibration by two opposite exchanges.}
For an even-rank space \(Y\) of rank \(2d\) with an adapted hyperbolic
plane, write
\[
  R_Y(v,\omega)=|I_{Y,\omega}(v)|^2/\Pi_\omega(d).
\]
Here \(I_{Y,\omega}\) is the constant integral of
Lemma~\ref{exchange38-equalrank-constant}. Its finite datum is
\(\mathbf1_{\mathrm{GL}_{2d}(\mathcal O_{S_\omega})}
\chi_\omega^{-1}(\det)\) at the ramified places and the vacuum
elsewhere, where \(\chi_\omega\) is the tame part of \(\omega\).

\begin{checkpointlemma}[Uniform descent before calibrating the period]
\label{uniform20-uncalibrated}
Let $W,V,U$ have ranks $n,a,b$ with $n=a+b$ even and negative
sign counts satisfying $q_W=q_V+q_U$.  Fix a real Schwartz vector
$y$ for $(U,W)$ and a real Schwartz vector $z$ for
$(H\perp W,H\perp W)$.  There are a real Schwartz vector $x$
for $(W,V)$ and $A>0$, chosen independently of $\omega$, such that
for every $\omega$ there is a scalar $c_\omega$ satisfying
\begin{equation}
 A|c_\omega|^2
    =\Pi_\omega(a-n/2)R_{H\perp W}(z,\omega).
 \label{uniform20-uncalibrated-size}
\end{equation}
For every matched pair of locally constant finite data, the theta
integral with real vector $x$ over $U(V)$ equals $c_\omega$ times
the theta integral with real vector $y$ over $U(U)$, with the
rank-normalized splitting characters of
\eqref{theta-square-exchange-input}.  The scalar may vanish at this
stage.  The same $x$ and $A$ work for every finite ramified set.
\end{checkpointlemma}

\begin{proof}
First pass from $U$ to its opposite, using the adjoint oscillator
identification.  This replaces $y$ by a fixed real vector; its
finite character factor has absolute value one.  Extend this vector
through one plane with prescribed zero slice, by tensoring in the
mixed model with a fixed Schwartz function having that slice equal
to one.  Put $W_0=H\perp W$.  The top configuration has spaces
\[
          H^b\perp W_0,\qquad U^-\perp W_0,
\]
and top parameter $n/2+1$.  The real Witt section, compact bump,
quotient weight and vacuum slices in
Theorem~\ref{thm:theta-top-standard-exchange} use only the ranks,
signs, fixed weight and the two supplied real vectors.  They can
therefore all be chosen before $\omega$.

The scalar in that theorem is the product of the equal-rank
period $I_{W_0,\omega}(z)$, a fixed nonzero quotient and vacuum
factor, and unit-modulus character values.  Thus, for a fixed
$A_0>0$, its squared modulus satisfies
\[
 A_0|c_{\rm top,\omega}|^2
       =\Pi_\omega(n/2+1)R_{W_0}(z,\omega).
\]
This equality remains valid if the period is zero.  No division
by that period is made.

Remove $b+1$ planes.  The last parameter is
$n/2+1-(b+1)=a-n/2$.  At every step
Lemma~\ref{ep19-plane-uniform} replaces the scalar and positive
coefficient by
\[
 c\longmapsto c\kappa_0/\gamma_e(\omega),\qquad
 A\longmapsto A d_e^2/|\kappa_0|^2.
\]
The cone or dual-cone operator and the small zero-slice operator
are fixed real operators.  Their successive application gives
one vector $x$, independent of all finite character data.  The
squared factors telescope exactly to
\eqref{uniform20-uncalibrated-size}; crossing $e=-1$ uses the
proved $L(1)$ formula, not a nonpositive Euler-product value.
All divisions are by the nonzero $\gamma_e(\omega)$.

This first proves the exchange on standard row and column data.
Lemma~\ref{exchange38-generator} expresses any matched locally
constant datum as a finite linear combination of their integral
translates.  The covariance calculation
\eqref{exchange38-target-covariance} multiplies both theta maps
by the same character.  It consequently extends the identity
with the same scalar.  Returning from $U^-$ to $U$ multiplies
the scalar by a number of absolute value one.  Full-rank support
and the convergence theorem already proved for this exchange
justify the theta integrals throughout.
\proofcode{}{\rangeref{New/Determinant/Exchange/TheoremForPartners}{L275-L365}{TheoremForPartners}}
\end{proof}

\begin{checkpointproposition}[Reciprocal calibration in even definite rank]
\label{uniform20-definite-calibration}
\label{ep19-weighted-exchange}
Let \(J\) be the standard positive definite space of rank \(2k\), \(k\ge1\),
let \(Y=H\perp J\), and suppose \(\mu_\tau\ge k\) at every infinite
place. For every fixed real Schwartz vector \(v\) for \((Y,Y)\) there
are \(B,C>0\), a real Schwartz vector \(y\) for \((J,J)\), and
\(\xi\in\mathbb C\), all independent of \(\omega\), with the following
property. For every split tame character \(\omega\) of weight \(\mu\)
and nonempty ramified set there are scalars \(c_1,c_2\) such that
\begin{align}
 B|c_1|^2&=\Pi_\omega(k)R_Y(v,\omega),&
 \int_{[U(J)]}K_{\omega,y}(g,h)\,dh&=c_1 V_0,
                      \label{ep19-first-exchange}\\
 C|c_2|^2&=\Pi_\omega(-k)R_Y(v,\omega),&
 V_0\xi&=c_2\int_{[U(J)]}K_{\omega,y}(h,g)\,dh .
                      \label{ep19-second-exchange}
\end{align}
Here \(V_0=\operatorname{vol}[U(0)]>0\). The kernel
\(K_{\omega,y}\) has both splitting characters
\(\gamma_\omega=\omega^{-1}\upsilon_{U(1)}^k\) and the finite
inverse-determinant datum on integral invertible \(2k\)-by-\(2k\)
matrices at \(S_\omega\). The identities hold for every \(g\).
The ratio \(R_Y(v,\omega)\) is independent of \(\omega\). If the
character family is nonempty, some \(v\) has positive common ratio.
\end{checkpointproposition}

\begin{proof}
Apply Lemma~\ref{uniform20-uncalibrated} with
\((W,V,U)=(J,J,0)\), using the unit vector on the rank-zero side.
Use its output \(y\) as the prescribed vector for the opposite
exchange \((J,0,J)\), with the same auxiliary \(v\).
The new real vector in the second exchange is a scalar \(\xi\).
The two size formulas follow from \(a-n/2=k,-k\), respectively.

For standard row and column data, both edges over \(J\) carry
\(\chi_\omega^{-1}(\det)\) on invertible integral matrices. At
rank zero the finite datum has value one. In the first exchange,
changing the second splitting character from \(1\) to
\(\gamma_\omega\) contributes the external factor
\(\gamma_\omega(\det g)\) to the integral with the original characters
\((\gamma_\omega,1)\). The rank-zero partner has the same factor
times \(V_0\); cancelling it gives \eqref{ep19-first-exchange}.
In the second exchange the rank-zero side has value \(V_0\xi\)
and the other side already has both characters \(\gamma_\omega\).
Thus \eqref{ep19-second-exchange} uses the same kernel with the
two arguments interchanged. The unit phases of the adjoint
identification are included in \(c_1,c_2\).

The quotient \([U(J)]\) is compact. Integrating both identities
in \(g\) and interchanging the order of integration gives
\(\xi=c_1c_2\), since \(V_0\operatorname{vol}[U(J)]>0\).
As \(\Pi_\omega(k)\Pi_\omega(-k)=1\), it follows that
\begin{equation}
             R_Y(v,\omega)^2=BC|\xi|^2 .
             \label{ep19-ratio-square}
\end{equation}
The right side is independent of \(\omega\), and \(R_Y\) is
nonnegative. Fix any one character \(\omega_0\) in a nonempty family.
Lemma~\ref{exchange38-equalrank-nonzero} with \(W=J\) and \(q=0\)
gives \(v\) for which \(I_{Y,\omega_0}(v)\ne0\). This \(v\) has
positive ratio for every character.
\proofcode{, comparison}{The two standard-data identities and
the common ratio are
\src{New/Determinant/Exchange/TheoremForPartners}{598}{exists_thetaLarge_eq_mul_quotMeasure},
\src{New/Determinant/Exchange/TheoremForPartners}{642}{exists_quotMeasure_mul_eq_mul_integral_pairTheta},
\src{New/Determinant/Exchange/TheoremForPartners}{686}{exists_equalRankThetaRatio_sq_eq}
and \src{New/Determinant/Exchange/TheoremForPartners}{719}{exists_equalRankThetaRatio_const_ne_zero}.
The fixed-character descent needed for positivity was proved in
Lemma~\ref{exchange38-equalrank-nonzero}}
\end{proof}

\begin{checkpointcorollary}[The normalized rank-two period]
\label{ep19-reciprocal-calibration}
Put \(J=I_2\) and assume that the family of split tame characters of
weight \(\mu\) is nonempty. There are a real Schwartz vector \(y\) for
\((J,J)\) and \(A>0\) such that, for each character \(\omega\),
\begin{equation}
 \int_{[U(J)]}K_{\omega,y}(g,h)\,dh=c_\omega,\qquad
 |c_\omega|^2=A\Pi_\omega(1)>0 \quad\text{for every }g .
 \label{ep19-calibrated-exchange}
\end{equation}
\end{checkpointcorollary}

\begin{proof}
In Proposition~\ref{uniform20-definite-calibration} take \(k=1\)
and a vector \(v\) with common ratio \(R_0>0\).
Equation~\eqref{ep19-first-exchange} gives the assertion with
\(c_\omega=V_0c_1\) and \(A=V_0^2R_0/B\).
\proofcode{}{\rangeref{New/Determinant/Exchange/TheoremForPartners}{L598-L632}{TheoremForPartners},
\rangeref{New/Determinant/Exchange/TheoremForPartners}{L675-L736}{TheoremForPartners}}
\end{proof}

\begin{checkpointlemma}[The rank-two determinant projection]
\label{ep19-determinant-line}
Put $k_\sigma=\mu_\sigma-1$ and
$P_k(Z)=\prod_\sigma\det(Z_\sigma)^{k_\sigma}$.
For each real Schwartz Fock vector $y$ for $(J,J)$, averaging the
receiver action with splitting weight $-k$ projects $y$
onto $aP_k$ times the Gaussian, where $a\in\mathbb C$
depends on $y$ and $k$ alone.  Its theta integral over the
receiver is unchanged by this averaging.

For the calibrated $y$ in
Lemma~\ref{ep19-reciprocal-calibration}, this coefficient
$a$ is nonzero.  There is a fixed positive measure factor
$\kappa$, equal to one in the source normalization, such
that the determinant class sum $\Lambda_\omega(g)$ with
characters $(\gamma_\omega,\gamma_\omega)$ and the same
finite datum satisfies
\begin{equation}
                  \kappa a\Lambda_\omega(g)=c_\omega
                  \quad\text{for every }\omega,g.
 \label{ep19-determinant-projection}
\end{equation}
\end{checkpointlemma}

\begin{proof}
The definite Fock model consists of holomorphic functions on
$\prod_\sigma M_2(\mathbb C)$ with the Gaussian factor
understood.  For $u=(u_\sigma)\in\prod_\sigma U(2)$ the
receiver action on that holomorphic function is
\[
       F(Z)\longmapsto
           \prod_\sigma\det(u_\sigma)^{-k_\sigma}
                            F((u_\sigma^{\mathsf t}Z_\sigma)_\sigma).
\]
Its formula uses only the infinite weight of
$\gamma_\omega=\omega^{-1}\upsilon_{U(1)}$, which is
$1-\mu=-k$.  In particular it has no dependence on the
finite character.
Average this action with probability Haar measure.  The
central circles force degree $2k_\sigma$ in the matrix
variables at each $\sigma$, so an invariant entire function
is a polynomial.  Transposition permutes $U(2)$ and
preserves the determinant, so invariance is equivalently
$F(uZ)=\prod_\sigma\det(u_\sigma)^{k_\sigma}F(Z)$.
Differentiating and complexifying the Lie algebra extends
this identity from $U(2)^f$ to $\mathrm{GL}_2(\mathbb C)^f$.
On the dense set of invertible matrices it gives
$F(Z)=F(I)P_k(Z)$, and polynomial continuity gives the
same identity everywhere.  Thus the invariant line is
exactly $\mathbb C P_k$, including $P_k=1$ when every
$k_\sigma=0$.

The compact averaging operator preserves the Schwartz
space.  A change of the receiver integration variable shows
that the integral of the theta kernel at each translated
real vector equals its original integral.  Compact averaging
and the theta integral commute by the continuous Schwartz
estimate, or directly by absolute convergence on the compact
receiver quotient.  It follows that the integral at $y$
is $a$ times the integral at $P_k$ times the Gaussian.

It remains to identify the latter integral with the
class sum; using a smaller congruence level here would
introduce a spurious varying index.  The polynomial vector
is fixed by the full receiver compact group at infinity.
At a finite ramified place write
$\psi=\chi_\omega^{-1}$, so the determinant datum is
$\Phi(X)=\mathbf1_{\mathrm{GL}_2(\mathcal O)}(X)
\psi(\det X)$.  For an integral unitary receiver element
$h$, the splitting factor is $\psi(\det h)$ and
\[
          \Phi(h^{-1}X)=\psi(\det h)^{-1}\Phi(X).
\]
These factors cancel.  The vacuum and unramified splitting
character are fixed by the integral level at every other
place.  The whole integrand is therefore invariant under
the full fixed finite level $K_0$, independently of the
ramified set and the modulus exponents.
Integrating over rational double cosets now gives
\[
 \int_{[U(J)]}K_{\omega,P_k}(g,h)\,dh
   =\kappa\sum_{[h]\in U(J)(F)\backslash U(J)(\mathbb A_f)/K_0}
       \frac{K_{\omega,P_k}(g,(1,h))}{|\operatorname{Aut}(h)|}
   =\kappa\Lambda_\omega(g).
\]
The compact-group volumes form the same positive $\kappa$
for every character.  The source Haar convention gives
$\kappa=1$.
Substituting \eqref{ep19-calibrated-exchange} proves
\eqref{ep19-determinant-projection}.  Since
$c_{\omega_0}\ne0$, that equation also proves $a\ne0$;
there is no separate unproved assertion that a selected
determinant projection is nonzero.
\proofcode{}{\rangeref{New/Determinant/Exchange/ExplicitMatching}{L180-L204}{ExplicitMatching},
\rangeref{New/Determinant/Exchange/ExplicitMatching}{L553-L611}{ExplicitMatching}}
\end{proof}

\begin{checkpointtheorem}[The primitive endpoint period comparison]
\label{ep19-endpoint}
For every ramified critical pair $p=(\nu,1)$ there
is a positive real number $C_p$, independent of the primitive
auxiliary twist $(Q,\tau)$, such that
\[
             C_p|\Lambda_Q(\tau)|^2
                =N_*NQ\,L_Q(1,\tau)^2.
\]
Here $\Lambda_Q(\tau)$ is exactly the determinant period
in \eqref{measure18-endpoint-family}.  The assertion includes
all allowed unramified twists at $Q=\varnothing$, in
particular the trivial twist.  Every displayed period is
nonzero.  Thus \eqref{measure18-endpoint-comparison} holds.
\end{checkpointtheorem}

\begin{proof}
Set
\[
 \omega=(\nu\tau)^{-1},\qquad
 \mu_\sigma=c_\sigma,\qquad k_\sigma=c_\sigma-1,
 \qquad \gamma_\omega=\nu\tau\upsilon_{U(1)}.
\]
These equalities check both the infinite weight $-k$ of
the determinant-period character and the inverse on the
Hecke character in the $L$-function.
The nontrivial tame part at every old chosen place persists
under an auxiliary twist.  Primitivity makes the ramified
set exactly $S_{\mathrm{ch}}\cup Q$, whose squarefree norm is $N_*NQ$.
The source determinant datum at
$\mathfrak m_{Q,2}$ is the inflation of
$\chi_\omega^{-1}\circ\det$; by
Lemma~\ref{ep19-modulus-inflation}, the exponent two at
the old primes changes neither this function nor its
conductor factor.  The two characters, polynomial, modulus,
full level and automorphism weights in
Lemma~\ref{ep19-determinant-line} are therefore precisely
those defining $\Lambda_Q(\tau)$ at $g=1$.

There is at least one character for the calibration:
take $\omega_0=\nu^{-1}$ and $Q=\varnothing$.
Its ramified set is $S_{\mathrm{ch}}\ne\varnothing$, and
$c_\sigma\ge1$ verifies the nonvanishing lemma's weight
condition.  Consequently the preceding lemmas supply
$A>0$ and $\kappa a\ne0$, common to every auxiliary twist,
and give
\[
 |\kappa a|^2|\Lambda_Q(\tau)|^2
       =|c_\omega|^2
       =A\Pi_\omega(1)
       =A N_*NQ\,|L_Q(1,\tau)|^2.
\]
Lemma~\ref{measure17-root-number} gives
$L_Q(1,\tau)>0$, so its absolute square is its square.
Take $C_p=|\kappa a|^2/A>0$.
The right side is strictly positive, proving nonvanishing
also at the empty auxiliary modulus.  This argument uses
the two convergent exchanges and their plane Mellin
identities; it does not apply the strict-rank norm formula
at an equal-rank endpoint.
\proofcode{}{\rangeref{New/Determinant/Exchange/ExplicitMatching}{L788-L849}{ExplicitMatching},
\rangeref{New/OneLift/ComparisonOperator/ThreeExchanges}{L216-L248}{ThreeExchanges},
\rangeref{New/Congruences/Selmer/ClassSums}{L152-L196}{ClassSums}}
\end{proof}

\begin{checkpointcorollary}[The exact inverse period and its norm]
\label{ep19-period-inverse}
With $C_p$ as above, every primitive $(Q,\tau)$ has
$\gamma_{Q,\tau}\ne0$ such that, for every source point $g$,
\[
 \gamma_{Q,\tau}\Lambda_Q(\tau;g)=1,
 \qquad
 |\gamma_{Q,\tau}|^2
       =\frac{C_p}{N_*NQ\,L_Q(1,\tau)^2}.
\]
The source-point notation denotes the same full-level
determinant class sum before evaluation at $g=1$.
\end{checkpointcorollary}

\begin{proof}
Equation~\eqref{ep19-determinant-projection} holds at every
$g$ and has $c_\omega\ne0$.  Set
$\gamma_{Q,\tau}=\kappa a/c_\omega$.
The first identity follows immediately; taking its squared
absolute value and using
\eqref{ep19-calibrated-exchange} gives the second.
In particular the scalar is the inverse of the
period, not an independently chosen normalization at each
modulus.  Its squared norm has the same $C_p$ for all twists.
\proofcode{, formal context}{\rangeref{New/Congruences/Selmer/ClassSums}{L152-L196}{ClassSums},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\begin{checkpointcorollary}[The endpoint special-value system at every prime]
\label{ep19-all-prime-measures}
For each ramified critical pair $p=(\nu,1)$, the
determinant-period construction supplies the required special-value
system at every coefficient prime, with the original ratio allowance.
In fact there is one nonzero complex normalization whose finite
Fourier coefficients are integral away from $NQ$, simultaneously
at all coefficient embeddings and for every labelled modulus $Q$.

More precisely, retain $L_1=2\sum_\sigma(c_\sigma-1)$ and put
\[
 B_p=g_*M^{16f}c_*^4(M^2d j_0)^{L_1},\qquad
 F_Q(\tau)=|B_p\Lambda_Q(\tau)|^2,
\]
where $c_*$ is the single integral vacuum scalar of
Corollary~\ref{cm18-arbitrary-vacuum-bound}.
Then $B_p\ne0$, $F_\varnothing(1)>0$, and, at every labelled
modulus, including padded ones,
\begin{equation}
 \frac{F_Q(\tau)}{F_\varnothing(1)}
 =\frac{|\Lambda_Q(\tau)|^2}{|\Lambda_\varnothing(1)|^2}
 =\frac{L_Q(0,\tau)L_Q(1,\tau)}
        {L_\varnothing(0,1)L_\varnothing(1,1)}
 =G_Q(\tau).
 \label{ep19-full-normalized-period}
\end{equation}
For primitive twists this common value is
\[
                NQ\left(\frac{L_Q(1,\tau)}
                                  {L_\varnothing(1,1)}\right)^2.
\]
\end{checkpointcorollary}

\begin{proof}
The family $F$ is exactly the endpoint family $\widetilde T$
of Corollary~\ref{measure18-common-scaling}: multiplying
$|g_*C_1\Lambda_Q|^2$ by
$((c_*/c_{\rm vac})\overline{(c_*/c_{\rm vac})})^4$
replaces the fourth power of the vacuum scalar in $C_1$ by
$c_*^4$.  The construction there therefore gives its Fourier
coefficients integral away from $NQ$ at all embeddings at once.

Theorem~\ref{ep19-endpoint} and the exact functional equation
\eqref{measure17-zero-one} give, for every primitive twist,
\[
 F_Q(\tau)
 =\frac{|B_p|^2}{C_p}N_*NQ L_Q(1,\tau)^2
 =\frac{|B_p|^2N_*}{C_p\kappa_p}
                         L_Q(0,\tau)L_Q(1,\tau).
\]
The multiplier is positive and independent of $Q,\tau$.
The case $Q=\varnothing$, $\tau=1$ of that theorem makes
the base period nonzero, so $F_\varnothing(1)>0$.

To pass to an arbitrary labelled modulus, first replace it by
the tame ramification set $R(\tau)$, where the
comparison just proved applies.  Insert the places in
$Q\setminus R(\tau)$ one at a time.  The determinant-period
Euler identity in Proposition~\ref{measure18-endpoint-boundary}
multiplies its squared modulus by exactly
\[
 \prod_{j\in\{0,1\}}(1-uq^{-j})(1-u^{-1}q^{-j}),
 \qquad u=(\nu\tau)^E(\varpi).
\]
The analytic product $L_Q(0,\tau)L_Q(1,\tau)$ has the same
insertion rule by Theorem~\ref{measure17-canonical-values}.
Multiplying these identities proves
\eqref{ep19-full-normalized-period}, even if an inserted factor
is zero. For \((I,m)=(\{0,1\},1)\), the base value of \(F\) is
nonzero, its coefficients are integral, and it satisfies primitive
interpolation and Euler insertion as required in \S\ref{measure4-section}.
The uniform criterion and Corollary~\ref{measure17-fixed-prime-system}
give the fixed-prime systems. Division by the fixed base value
contributes a constant valuation, which cancels in the ratio.
\proofcode{, formal context}{\rangeref{New/Congruences/Selmer/ClassSums}{L152-L196}{ClassSums},
\rangeref{New/Congruences/FitTwistsExist}{L377}{FitTwistsExist}}
\end{proof}

\paragraph{Critical values at all coefficient primes.}
Together with Corollary~\ref{measure18-positive-point-systems}, the
preceding corollary constructs the special-value systems at every
required critical point and coefficient prime. Equation
\eqref{ep19-full-normalized-period} holds for every allowed modulus.
At primitive moduli it reduces to \(NQ\) times a square.
Corollary~\ref{ep19-period-inverse} gives the nonvanishing and the
modulus of the scalar for the first equal-rank exchange.
The measure may be rescaled by \(c_*\). The theta-chain height estimate
uses \(c_{\rm vac}\), whose integrality and archimedean bounds are
proved in the next section.

\section{The CM theta kernels and their periods}\label{full:vacuum}
The CM area formula relates the finite integrality and the complex
size of the vacuum theta values for the same choice of period.

\label{vac20-section}

For each field \(E=K(\zeta_q)\) we choose a single scalar
\(c_{\rm vac}\) satisfying \(\mathrm{IsVacuumScale}\). A finite
Fourier coefficient gives this scalar. If \(v_1\) is the rank-one
vacuum, the quantities \(c_{\rm vac}v_1(\operatorname{finVec}x)\)
are integral at every finite embedding, and their complex
conjugates satisfy a common bound. We use this choice in every
rank and in all jet and height estimates.

Retain the normalized CM curves of
\S\ref{cm18-jet-section}.  If \(C\) is one of them, write
\(\Lambda_C,A_C,t_C,a_1(C),\theta_C,\sigma_C\) for its lattice,
area, marked half-period, coefficient, theta function and reduced
sigma function.  In this subsection \(\sigma\) without a subscript
denotes a field automorphism, not a sigma function.  For an entire
function \(f\), write \(\widehat f\) for its Taylor series at zero,
and \(\widehat f^{\sigma}\) for coefficientwise conjugation.

\begin{checkpointlemma}[Finitely many normalized CM lattices and a uniform theta bound]
\label{vac20-finite-cm}
For the fixed prime \(d\equiv7\pmod8\), only finitely many
lattices in \(\mathbb C\) underlie the normalized CM curves.
There is consequently a real number \(M\ge1\), depending only
on \(K=\mathbb Q(\sqrt{-d})\), such that
\begin{equation}
 e^{-\pi|u|^2/(2A_C)}|\theta_C(u)|
       =|(T_u^{(1)}\theta_C)(0)|\le M
       \qquad(C\text{ normalized},\ u\in\mathbb C).
 \label{vac20-uniform-torsion-modulus}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Every CM lattice is a complex multiple of a fractional ideal of
\(K\).  There are finitely many ideal classes.  Fix one normalized
lattice in each class.  If multiplication by \(a\ne0\) takes
one normalized lattice onto another, it takes their distinguished
half-periods to each other modulo the target lattice: on
\(\mathcal O_K/2\mathcal O_K\simeq\mathbb F_2\times\mathbb F_2\)
the distinguished nonzero point is the one with both components
nonzero.  The scaling rule for the Weierstrass function gives
\[
 2=\wp''_{a\Lambda}(at)=a^{-4}\wp''_\Lambda(t)=2a^{-4}.
\]
Thus \(a^4=1\).  Each ideal class supplies at most four
lattices under this normalization.

The theta function depends only on this lattice.  Indeed its
multiplier was determined from the lattice in
Lemma~\ref{cm18-isogeny-factor}; its degree-one section space is
one-dimensional, and its value at zero is one.  For a fixed
lattice the function
\(u\mapsto e^{-\pi|u|^2/(2A_C)}|\theta_C(u)|\) is continuous
and lattice-periodic, by the theta transformation law.  It is
bounded on the compact complex torus.  Taking the maximum over
the finitely many lattices proves the assertion; the value at
\(u=0\) shows that the maximum is at least one.
\proofcode{}{\rangeref{Lib/CM/FiniteLattices}{L93-L189}{FiniteLattices}}
\end{proof}

\begin{checkpointlemma}[Conjugating normalized CM sections]
\label{vac20-section-conjugation}
Let \(\sigma\in\operatorname{Aut}(\mathbb C/K)\), and let
\(C\) be a normalized CM curve.  There is a normalized CM curve
\(D=C^\sigma\) with \(a_1(D)=\sigma(a_1(C))\).  Coefficientwise
conjugation identifies the Taylor series of its normalized theta
function with that of \(C\):
\begin{equation}
                    \widehat\theta_D=\widehat\theta_C^{\sigma}.
 \label{vac20-theta-series}
\end{equation}
It identifies the graded spaces of sections as well.  Moreover,
for each \(w\in\mathbb C\) there are \(w'\in\mathbb C\) and
\(\mu\ne0\) such that, for every degree-\(m\) section \(f\)
of \(D\), its conjugate section \(g\) on \(C\) satisfies
\begin{equation}
 \widehat g=\widehat f^{\sigma^{-1}},\qquad
                  g(w)=\mu^m\sigma^{-1}(f(w')).
 \label{vac20-section-point-transport}
\end{equation}
The same \(w',\mu\) work for every degree and every section.
\end{checkpointlemma}

\begin{proof}
Conjugate the nonsingular cubic
\(y^2+a_1xy=x^3+x\), together with its marked points and its
CM endomorphisms.  Its group origin here is the point
\((x,y)=(0,0)\) corresponding to \(z=0\); the marked
half-period is the point at infinity in these translated
coordinates.  This pointed convention is retained under
conjugation.  The invariant differential is
\(dx/(2y+a_1x)\).  Uniformizing the conjugate cubic with this
differential gives \(D\).  The conjugate of the endomorphism
with differential \(a\in\mathcal O_K\) still has differential
\(a\), since \(\sigma\) fixes \(K\); on its universal cover
it is multiplication by \(a\).  Thus \(\Lambda_D\) is
\(\mathcal O_K\)-stable.  The distinguished point and the
normalization \(\wp''(t)=2\) are preserved: the latter is
equivalent to the displayed normalized cubic and differential.
This verifies the asserted CM datum, including the conditions
on the two factors of \(2\).

The coordinate functions satisfy the initial-value system
\[
 x'=2y+a_1x,\qquad y'=1+3x^2-a_1y,\qquad x(0)=y(0)=0.
\]
Coefficient recursion therefore proves
\(\widehat x_D=\widehat x_C^\sigma\) and
\(\widehat y_D=\widehat y_C^\sigma\).
The section basis proved in Lemma~\ref{cm18-integral-sections}
does not need its integrality hypothesis for the spanning
assertion: every degree-\(m\) section is
\(\theta_C^m(P_0(x_C)+y_CP_1(x_C))\), with the pole-order
bounds there.  Hence the graded conjugation map is obtained by
conjugating the coefficients of \(P_0,P_1\).  Initially its
Taylor series is
\[
     R_\sigma(Z)^m\widehat f^\sigma,
 \qquad R_\sigma=\widehat\theta_D/\widehat\theta_C^\sigma,
 \qquad R_\sigma(0)=1.
\]

We show that \(R_\sigma=1\).  Put
\(\beta=(1+\sqrt{-d})/2\), \(N=\beta\bar\beta\).
The pullback \(\theta_C(\beta Z)\) is a degree-\(N\)
section for exactly the multiplier of \(\theta_C^N\), by
Lemma~\ref{cm18-isogeny-factor}.  Its algebraic conjugate
has the same zero divisor as \(\theta_D(\beta Z)\), since
conjugation preserves this CM endomorphism and the marked
point.  Two sections of the same degree with this divisor
differ by a constant; their value at zero is one.  Comparing
their Taylor series and cancelling the unit series
\(\widehat\theta_C(\beta Z)^\sigma\) gives
\[
                   R_\sigma(\beta Z)=R_\sigma(Z)^N.
\]
If \(R_\sigma-1\) had a first nonzero coefficient in degree
\(r\ge1\), this identity would give \(\beta^r=N\).
Since \(|\beta|>1\), absolute values force \(r=2\), and
then \(\beta^2=\beta\bar\beta\) would make \(\beta\)
real.  This contradiction proves \eqref{vac20-theta-series}
and the assertion about all sections.

For \eqref{vac20-section-point-transport}, take \(w'\) above the conjugate
of the point represented by \(w\). The basis in
Lemma~\ref{cm18-integral-sections} identifies the degree-\(m\) sections
with those of \(\mathcal O(m[t])\), compatibly with multiplication.
Conjugation identifies the degree-one fibres at these points since it
takes \([t_C]\) to \([t_D]\). In the analytic trivializations at \(w,w'\)
this identification gives a nonzero scalar \(\mu\) in the direction
from \(D\) back to \(C\). Its \(m\)-th tensor power gives
\eqref{vac20-section-point-transport}, also over the marked point.
\proofcode{, comparison}{Lean compares the values of generators of the
section ring. The fibre of \(\mathcal O(m[t])\) is the \(m\)-th tensor
power of the degree-one fibre.
\rangeref{Lib/CM/ConjugateCurve}{L73-L116}{ConjugateCurve},
\rangeref{Lib/CM/ConjugateCurve}{L471-L519}{ConjugateCurve}}
\end{proof}

\begin{checkpointlemma}[One finite adelic parameter for all translated Taylor series]
\label{vac20-cm-taylor}
Suppose \(\Lambda_C=\Omega_0\mathcal O_K\).  For every
\(\sigma\in\operatorname{Aut}(\mathbb C/K)\), there are
\(\Omega_\sigma\in\mathbb C^\times\), a nonzero integral
ideal \(\mathfrak c_\sigma\), an integer \(e\ge1\), and
a finite idele \(b_\sigma\in\mathbb A_{K,f}^{\times}\) such that
\begin{equation}
 \Lambda_{C^\sigma}
   =\Omega_\sigma\mathfrak c_\sigma^2/N\mathfrak c_\sigma,
 \quad A_{C^\sigma}=|\Omega_\sigma|^2\sqrt d/2,
 \quad e\Omega_\sigma\in\Lambda_{C^\sigma}.
 \label{vac20-conjugate-lattice}
\end{equation}
Moreover \(b_\sigma\bar b_\sigma=\chi_{\rm cyc}(\sigma)\), where
\(\chi_{\rm cyc}(\sigma)\in\widehat{\mathbb Z}^{\times}\) describes the
action on roots of unity. For each \(x\in K\) there is a finite-adelic neighborhood
\(U_x\) of \(b_\sigma x\) such that every \(x'\in K\cap U_x\)
satisfies the full coefficientwise identity
\begin{equation}
 \widehat{T_{x\Omega_0}^{(1)}\theta_C}^{\sigma}
       =\widehat{T_{x'\Omega_\sigma}^{(1)}\theta_{C^\sigma}}.
 \label{vac20-translated-cm-series}
\end{equation}
In particular, all conjugates over \(K\) of the degree-one
torsion values of \(C\) have absolute value at most the
constant \(M\) of Lemma~\ref{vac20-finite-cm}.
\end{checkpointlemma}

\begin{proof}
Write \(D=C^\sigma\). The ideal class group of \(K\) has odd order
by Lemma~\ref{cm18-period-unit}. Write \(\Lambda_D=w_0\mathfrak c^2\)
for an integral ideal \(\mathfrak c\), and put \(e=N\mathfrak c\),
\(\Omega_\sigma=ew_0\), \(J=\mathfrak c^2/e\). Then \(J\bar J=\mathcal O_K\)
and \(e\in J\), proving the area and lattice identities in
\eqref{vac20-conjugate-lattice}.

In the coordinates \(\Lambda_C=\Omega_0\mathcal O_K\) and
\(\Lambda_D=\Omega_\sigma J\), the full Tate modules are
\(\widehat{\mathcal O}_K\) and \(\widehat J=J\otimes\widehat{\mathbb Z}\).
Conjugation on torsion commutes with every CM endomorphism, as in
Lemma~\ref{vac20-section-conjugation}. It gives an
\(\widehat{\mathcal O}_K\)-linear isomorphism between these modules,
hence multiplication by a finite idele \(b_\sigma\), the image of \(1\).
The Riemann form in both ideal coordinates is
\(2\operatorname{Im}(\bar x y)/\sqrt d\), by the area formula.
Multiplication by \(b_\sigma\) scales this alternating form locally by
\(b_\sigma\bar b_\sigma\). On \(M\)-torsion the Weil pairing is the
exponential of \(2\pi i/M\) times the integral lattice pairing.
Its equivariance under conjugation and its perfectness give
\(b_\sigma\bar b_\sigma\equiv\chi_{\rm cyc}(\sigma)\bmod M\)
for every \(M\) \cite[Ch.~III, \S8 and Ch.~VI]{silvermanec}.

For \(x\in K\) take \(n\ge1\) with \(nx\in\mathcal O_K\).
For finitely many \(x\), choose a common \(n\).
By the Chinese remainder theorem choose \(v\in J\) congruent to
\(b_\sigma\bmod 2n^2\widehat J\). Set \(u=x\Omega_0\) and
\(u'=xv\Omega_\sigma\). Conjugation takes the classes of \(u\) and
\(-u/(2n)\) to those of \(u'\) and \(-u'/(2n)\), respectively,
by the action on \(2n^2\)-torsion. Consider the elliptic function
\[
 R_u(Z)=\frac{(T_u^{(1)}\theta_C)(nZ)}{\theta_C(nZ)}.
\]
The multipliers cancel since \(nu\in\Lambda_C\). Its divisor is
\([n]^*([t_C-u]-[t_C])\). At \(Z=-u/(2n)\) it has value
\((-1)^{\operatorname{ord}_{u/2}\theta_C}\), even if the numerator
and denominator both vanish. Indeed at \(nZ=-u/2+s\) it equals
\(e^{-H(u,s)}\theta_C(u/2+s)/\theta_C(u/2-s)\) by evenness.
The order is one when \(u/2\) represents the marked point and zero
otherwise. This condition is preserved by conjugation since \(u/2\)
is the multiple \(-n\) of \(-u/(2n)\).
The corresponding rational function on \(D\), formed with \(u'\),
has the conjugate divisor and the same nonzero value at the conjugate
point. These determine a rational function uniquely on a complete
curve. Its germ in the parameter of the conjugate invariant
differential is therefore the coefficientwise conjugate of the germ of
\(R_u\). Multiplying by the unshifted germ in \eqref{vac20-theta-series}
and cancelling the substitution \(Z\mapsto nZ\) gives
\begin{equation}
 \widehat{T_{x\Omega_0}^{(1)}\theta_C}^{\sigma}
       =\widehat{T_{xv\Omega_\sigma}^{(1)}\theta_D}.
 \label{vac20-finite-set-transport}
\end{equation}

Take \(U_x=xb_\sigma+2n\widehat J\). Since
\(x(b_\sigma-v)\in2n\widehat J\), every \(x'\in K\cap U_x\) satisfies
\(x'-xv\in2nJ\). Thus \(x'\Omega_\sigma-u'\) is \(2n\) times a
period, while \(nu'\) is a period. In the translation law the
semicharacter of this period difference is one, and its pairing
with \(u'\) is an even integer. The two translated sections on \(D\)
coincide, proving \eqref{vac20-translated-cm-series}. Density gives
such a rational \(x'\). Taking constant terms and applying
\eqref{vac20-uniform-torsion-modulus} gives the bound.
\proofcode{, comparison}{The formal proof matches finite sets of
translates and passes to an adelic limit. Here conjugation on the Tate
module gives one idele. The divisor and one signed value fix the scalar.
\rangeref{Lib/CM/ConjugateCurve}{L519-L759}{ConjugateCurve},
\rangeref{Lib/CM/ChowlaSelberg}{L278-L395}{ChowlaSelberg}}
\end{proof}

\begin{checkpointtheorem}[An integral vacuum with a bound at every complex embedding]
\label{vac20-original-bound}
There is an integer \(C\ge1\), depending only on the fixed
quadratic field, with the following property.  For every
field \(E=K(\zeta_q)\) in the family, there is a scalar
\(c_{\rm vac}\ne0\) such that, for the standard rank-\(n\) vacuum
\(v\) and
\(v^\circ=c_{\rm vac}^{\,n}v\),
\begin{align}
 |\iota(v^\circ(\operatorname{finVec}x))|_p&\le1
       &&\text{for every }p,\iota,x,\label{vac20-all-finite-values}\\
 |\sigma(v^\circ(\operatorname{finVec}x))|
        &\le\exp(Cfn)
       &&\text{for every }\sigma\in\operatorname{Aut}(\mathbb C),x.
       \label{vac20-all-conjugate-values}
\end{align}
The single chosen scalar works for all ranks and finite points.
Since \(f\le q\), these bounds imply the simultaneous clauses of
\(\mathrm{IsVacuumScale}\) in every rank.
They prove (IV) for the original construction.
\end{checkpointtheorem}

\begin{proof}
Take the frame of scalar \(h\) from Lemma~\ref{cm18-prime-to-p-frame}
and repeat each member \(h\) times. This gives scalar \(h^2\) with
\(J\ll_{Q,d}f\) members, since \(h\ll_{Q,d}1\). Use this square frame
in Lemma~\ref{cm18-vacuum-inversion} with \(b=h\). Every finite-point
value of its rank-one product \(F\) is a product of \(J\) degree-one
CM theta torsion values, by \eqref{cm18-frame-translated-series} and
local constancy. These values are integral by
Lemma~\ref{cm18-torsion-values}. For the archimedean bound let
\(w(u)=(\theta_C[u]^2,\sigma_C[u]^2)\). The same lemma gives the
homogeneous duplication identity \(w(2u)=D(w(u))\) of
\eqref{cm18-doubling-map}. The coefficients of \(D\) have only
finitely many conjugates for fixed \(d\), since the normalized curves
have finitely many CM \(j\)-invariants, which are algebraic, and
\(j=(a_1^4-48)^3/(a_1^4-64)\). The unit discriminant makes every
conjugate map nonvanishing on the complex unit sphere for the maximum
norm. By compactness and homogeneity, one \(c>0\) gives
\(\|D^\sigma(z)\|_\infty\ge c\|z\|_\infty^4\) for all \(\sigma,z\).
For torsion \(u\) the norms of \(\sigma w(2^ju)\) are bounded in \(j\), since
the classes form a finite set, and period changes only multiply the
coordinates by roots of unity. Iterating gives
\(\|\sigma w(u)\|_\infty\le c^{-1/3}\), since otherwise the norms
would grow without bound. Thus every conjugate of the product is
bounded by \(M^J\) with \(M=\max(1,c^{-1/6})\).

Equation~\eqref{cm18-finite-fourier-equations} expresses \(c_xv_1\)
as a sum of \(h^{2f}\) signed translates of \(F\), with coefficients
of absolute value one at every place. The inverse identity and
\(\Theta_F(0)=1\) give some \(c_x\ne0\). Fix \(c_{\rm vac}=c_x\)
once for all ranks and embeddings. The ultrametric inequality gives
the finite bound in rank one, and the archimedean bound is
\(h^{2f}M^J\le\exp(Cf)\). The constant may depend only on \(d\):
there are finitely many admissible \(Q\) for this \(d\), since
\(d\equiv Q/2-1\bmod Q\) gives \(Q\mid2(d+1)\).

Finally the standard rank-\(n\) vacuum is the tensor product
of the rank-one vacua, and at finite points
\[
 v^\circ(\operatorname{finVec}x)
   =\prod_{i=1}^n
       c_{\rm vac}v_1(\operatorname{finVec}x_i).
\]
Taking products proves both assertions in every rank.
\proofcode{, comparison}{Lean uses \(q^2\) factors for the power frame.
The lifted frame gives \(O_{Q,d}(f)\) factors in the Fourier sum,
and duplication bounds their values directly.
\rangeref{New/Derivatives/Vacuum/IntegralVacuum}{L209-L278}{IntegralVacuum},
\rangeref{New/Derivatives/Vacuum/IntegralVacuum}{L294-L403}{IntegralVacuum}}
\end{proof}

\begin{checkpointcorollary}[Integral vacuum values, their heights, and the jet bound]
\label{vac20-values-jets}
Every value of the original \(v^\circ\) at a finite point is
an algebraic integer.  Its absolute logarithmic Weil height
is at most \(Cfn\).  The same assertions hold for its
finite signed Heisenberg translates.  Also
\[
                \langle v^\circ,v^\circ\rangle
                                    \le\exp(2Cfn)
\]
with the normalized theta-data inner product.
The conclusions of Theorem~\ref{cm18-normalized-jets} and
Corollary~\ref{cm18-level-prime-jets} now apply to this
original vacuum without retaining (IV) as an additional
hypothesis.
\end{checkpointcorollary}

\begin{proof}
A complex number whose orbit under all automorphisms of
\(\mathbb C\) is bounded is algebraic: if it were
transcendental, an isomorphism between the rational function
fields that sends it to an arbitrarily large transcendental
number extends, using transcendence bases and algebraic
closures, to an automorphism of \(\mathbb C\).
Apply this observation to
\eqref{vac20-all-conjugate-values}.  The finite inequalities
then make the algebraic value an integer.  Its logarithmic
height is the average of the logarithms of the archimedean
maxima with one, hence is bounded by \(Cfn\).
Finite signed Heisenberg translation changes a finite-point
value by a root of unity and a translation of its argument,
so the same bounds apply.

The inner product is the mean of \(|v^\circ|^2\) on the
adelic quotient.  At a point with rational archimedean
coordinate, translation by the negative of that rational
vector gives a finite point and changes the value by a
unit-modulus Heisenberg factor.  Rational points are dense
at infinity, so continuity extends the identity-automorphism
bound to all points.  Taking the mean proves the displayed
norm bound.  Finally \eqref{vac20-all-finite-values} is
precisely (IV), so the two previously proved jet results
apply to the same original scalar.
\proofcode{, formal context}{\rangeref{New/Derivatives/Vacuum/IntegralVacuum}{L294-L403}{IntegralVacuum},
\rangeref{New/UpperBound/Size/ArchimedeanSize}{L436}{ArchimedeanSize}}
\end{proof}

Subsequent height estimates apply the bound of
Theorem~\ref{vac20-original-bound} to the algebraic values of the
scaled vacuum and to the transported theta data.

\paragraph{The area formula for the CM period.}
\label{area20-section}
Retain \(K=\mathbb Q(\sqrt{-d})\), with \(d\) prime and
\(d\equiv7\pmod8\), and write \(h_K\) for its class number.
Let \(\chi_d\) be its quadratic Dirichlet character and put
\[
 \mathcal C_d=\gamma_{\!E}
       -\frac{L'(1,\chi_d)}{L(1,\chi_d)},
\]
where \(\gamma_{\!E}\) is Euler's constant.  The quotient is
real, since \(\chi_d\) is real and \(L(1,\chi_d)>0\).
We now prove the area identity for the root
\(u_{\rm CS}\) in \eqref{cm18-cs-root}.  Its finite unit
property is already Lemma~\ref{cm18-period-unit}.

\begin{checkpointtheorem}[Both normalizations of the same period root]
\label{area20-same-root}
Take the curves, ideals, and root \(u_{\rm CS}\) of
Lemma~\ref{cm18-period-unit}.  For every
\(\sigma\in\operatorname{Aut}(\mathbb C/K)\), let
\(\Lambda^\sigma\) be the period lattice of the algebraic
conjugate of the normalized cubic \(C\), using its
conjugate invariant differential.  Then
\begin{equation}
 \operatorname{area}(\Lambda^\sigma)
                  |\sigma(u_{\rm CS})|^2
     =\frac{2\pi^2}{\sqrt d}\exp(\mathcal C_d).
 \label{area20-all-conjugates}
\end{equation}
The same root satisfies
\( |\iota_p(u_{\rm CS})|_p=1\) at every finite embedding.
Thus the finite and archimedean assertions concern a
single choice of \(u_{\rm CS}\).
\end{checkpointtheorem}

\begin{proof}
Put \(I_c=\mathfrak c_c\), \(h=h_K\), and use the Hom modules
of Lemma~\ref{cm18-period-unit}. Conjugating the algebraic maps
and their invariant differentials carries every multiplier to its
\(\sigma\)-image. As \(\sigma\) fixes \(K\), the multiplier module
from \(C^\sigma\) to \(C_c^\sigma\) is \(\sigma(\mu_c) I_c\).
The conjugate lattices still have CM by \(\mathcal O_K\), since its
endomorphisms conjugate with the same differential multipliers.
For two such isogenous lattices \((L':L)L=L'\) by invertibility.
Consequently
\[
          \Lambda_c^\sigma=\sigma(\mu_c) I_c\Lambda^\sigma.
\]

Write \(\Delta(L)=g_2(L)^3-27g_3(L)^2\) for the discriminant
relative to the uniformizing differential. For the normalized cubic
it is \(a_1^4-64\). Write \(\Delta_c=\Delta(\Lambda_c)\).
Homogeneity gives
\(\sigma(\mu_c)^{12}\sigma(\Delta_c)=\Delta(I_c\Lambda^\sigma)\).
Define the homothety invariant \(B(L)=\operatorname{area}(L)|\Delta(L)|^{1/6}\).
Taking absolute values in the defining equation \eqref{cm18-cs-root},
using \(\operatorname{area}(I_c L)=NI_c\,\operatorname{area}(L)\)
for a CM lattice and \(\prod_c NI_c=1\), gives the exact identity
\[
   \left(\operatorname{area}(\Lambda^\sigma)|\sigma(u_{\rm CS})|^2\right)^h
                         =\prod_c B(I_c\Lambda^\sigma).
\]
The classes on the right run through \(\operatorname{Cl}(K)\) once:
writing \(\Lambda^\sigma=bJ\) with a fractional ideal \(J\), they
are \([I_cJ]\).

For the constant, let \(\Delta_0=(2\pi)^{-12}\Delta\), the modular
discriminant with first Fourier coefficient one. In the logarithmic
form of the Chowla--Selberg formula \cite{scperiod}\cite[Theorem~2.1.1
and (2.1.1)]{howardcm},
\[
 \frac1{12h}\sum_{[I]}\log|\Delta_0(I)\Delta_0(I^{-1})|
              =\frac{L'(0,\chi_d)}{L(0,\chi_d)}-\log(2\pi).
\]
Since \(I^{-1}=\bar I/NI\), \(\Delta(\bar I)=\overline{\Delta(I)}\),
and \(\operatorname{area}(I)=NI\sqrt d/2\), the conversion is
\[
 B(I)^{12}=(\sqrt d/2)^{12}(2\pi)^{24}
                       |\Delta_0(I)\Delta_0(I^{-1})|.
\]
Thus the mean of \(\log B(I)\) equals
\(\log(\pi\sqrt d)+L'(0,\chi_d)/L(0,\chi_d)\).
The functional equation for the odd primitive character \(\chi_d\)
has completion \((d/\pi)^{(s+1)/2}\Gamma((s+1)/2)L(s,\chi_d)\).
Logarithmic differentiation at \(0,1\), using
\(\psi(1)=-\gamma_{\!E}\) and \(\psi(1/2)=-\gamma_{\!E}-2\log2\)
for \(\psi=\Gamma'/\Gamma\), gives
\[
 \frac{L'(0,\chi_d)}{L(0,\chi_d)}
       =\mathcal C_d+\log(2\pi/d).
\]
The positive \(h\)-th root in the product identity now gives
\eqref{area20-all-conjugates}. Lemma~\ref{cm18-period-unit} applies
to this same \(u_{\rm CS}\); changing its chosen root multiplies it
by a root of unity.
\proofcode{, comparison}{Lean derives the class product from the
Kronecker limit formula and partial zeta functions, then transports
isogenies and their degrees. Here the published Chowla--Selberg
product supplies the class constant, and algebraic conjugation of
the Hom modules identifies its value for each specified period.
\rangeref{Lib/CM/ChowlaSelberg}{L510-L535}{ChowlaSelberg},
\rangeref{Lib/CM/ChowlaSelberg}{L537-L632}{ChowlaSelberg},
\rangeref{Lib/CM/ChowlaSelberg}{L647-L757}{ChowlaSelberg}}
\end{proof}

\begin{checkpointcorollary}[The absolute value of the jet scale]
\label{area20-jet-scale}
In the notation of \eqref{cm18-jet-scale-definition},
\begin{equation}
 |u_{\rm CS}\Omega_0|^2
        =\frac{4\pi^2}{d}\exp(\mathcal C_d),
 \qquad
 |j_0|^2=|s_0|^2\frac{\sqrt d}{2\pi}
                                  \exp(-\mathcal C_d).
 \label{area20-jet-modulus}
\end{equation}
These are identities for the already chosen period and
jet scale.
\end{checkpointcorollary}

\begin{proof}
For \(\Lambda=\Omega_0\mathcal O_K\), its area is
\(|\Omega_0|^2\sqrt d/2\).  Use
\eqref{area20-all-conjugates} with \(\sigma=1\), then
substitute \(j_0=s_0A_0/(u_{\rm CS}\Omega_0)\) and
\(A_0^2=2\pi/\sqrt d\).
\proofcode{, formal context}{\rangeref{Lib/CM/ChowlaSelberg}{L647-L757}{ChowlaSelberg},
\rangeref{New/UpperBound/Size/ArchimedeanSize}{L436}{ArchimedeanSize}}
\end{proof}

\subsection{Normalized conjugate kernels and the final restriction}
\label{analytic20-section}

Let \(q=q_1(s)\), \(E=K(\zeta_q)\), and \(f=[E:K]\). Use the jet
scale \(j_0\) of \eqref{cm18-jet-scale-definition} and put
\[
 \Omega=\frac{2\pi}{\operatorname{rd}_E}e^{\mathcal C_d}>0,
\]
where \(\operatorname{rd}_E\) is the root discriminant of \(E\)
and \(\mathcal C_d\) is the constant of \S\ref{area20-section}.
This is \(\texttt{bigOmega}(s)\) in Lean. In each complex coordinate
of the definite oscillator representation use the Gaussian
\(e^{-|z|^2/2}\) and the measure \(\pi^{-1}\,d\Re z\,d\Im z\).
For the Weyl modules use the Gram norms in integral standard-tableau
coordinates. The restriction calculation below keeps their Gram matrices.

\begin{checkpointlemma}[Conjugates of the algebraic root and jet scale]
\label{analytic20-root-norm}
For the original root \(s_0\) in
\eqref{cm18-jet-scale-definition}, every complex automorphism
satisfies
\begin{equation}
             |\sigma(s_0)|^2=\operatorname{rd}_E/\sqrt d.
 \label{analytic20-vacuum-root-modulus}
\end{equation}
If \(\sigma\) fixes \(K\) and \(\Omega_\sigma\) is the
period representative in \eqref{vac20-conjugate-lattice}, then
\begin{equation}
 t_\sigma=\frac{\sigma(s_0/u_{\rm CS})}{\Omega_\sigma}
                   \sqrt{\frac{2\pi}{\sqrt d}}
       \quad\hbox{satisfies}\quad |t_\sigma|^2=\Omega^{-1}.
 \label{analytic20-conjugate-scale-modulus}
\end{equation}
\end{checkpointlemma}

\begin{proof}
The finite character has principal-idele law
\(\chi_{\rm fin}(a)=N_{E/K}(\bar a)\), and its values on
finite unit ideles are roots of unity.  Raise the ideal of
\(\alpha\) to a power that is principal, and then kill the
resulting unit character value by another positive power.
This proves \(\chi_{\rm fin}(\alpha)^h\in K^\times\)
for some \(h\ge1\).  Since
\(s_0^f=\chi_{\rm fin}(\alpha)^{-1}\), a positive power
of \(s_0\) belongs to \(K^\times\).  Every automorphism
fixing \(K\) therefore preserves \(|s_0|\).

Use the finite-idele norm normalized by the product formula.
For \(\mathfrak a_0=E\cap\alpha\widehat{\mathcal O}_E\),
we have \(|\alpha|=(N\mathfrak a_0)^{-1}\) and
\(\mathfrak a_0\bar{\mathfrak a}_0=\mathfrak D_{E/K}^{-1}\).
Consequently
\[
 |\alpha|^2=N\mathfrak D_{E/K}
        =\frac{|D_E|}{d^f}
        =\left(\frac{\operatorname{rd}_E}{\sqrt d}\right)^{2f}.
\]
The unitary splitting character in
\(\chi_{\rm fin}(\alpha)=\upsilon_{\rm fin}(\alpha)
|\alpha|^{-1/2}\) has modulus one.  Taking squared absolute
values of the defining equation for \(s_0\) gives
\[
                     (|s_0|^2)^f=|\alpha|.
\]
Positive real roots give \eqref{analytic20-vacuum-root-modulus}
for automorphisms over \(K\).  For an arbitrary automorphism,
compose on the output with complex conjugation if necessary
to fix \(K\); this changes no absolute value.

Set \(A_\sigma=\operatorname{area}(\Lambda_{C^\sigma})\).
By \eqref{vac20-conjugate-lattice} and
Theorem~\ref{area20-same-root},
\[
 |t_\sigma|^2
 =\frac{|\sigma s_0|^2\pi}
              {A_\sigma|\sigma u_{\rm CS}|^2}
 =\frac{(\operatorname{rd}_E/\sqrt d)\pi}
              {(2\pi^2/\sqrt d)e^{\mathcal C_d}}
 =\frac{\operatorname{rd}_E}{2\pi}e^{-\mathcal C_d}
 =\Omega^{-1}.
\]
This computation uses the original algebraic root, period root
and theta normalization simultaneously.
\proofcode{}{\rangeref{New/Derivatives/Field/WeilData}{L478-L541}{WeilData},
\rangeref{New/Derivatives/Vacuum/IntegralVacuum}{L467-L485}{IntegralVacuum}}
\end{proof}

\begin{checkpointlemma}[Conjugation on the finite oscillator space]
\label{analytic20-conjugation}
For every $\sigma\in\operatorname{Aut}(\mathbb C/K)$ and every
standard definite space $V$ over $E$, there are a finite idele $b$,
a nonzero complex number $t$, and a $\sigma$-semilinear map
$\mathcal L$ on the span of the finite Heisenberg translates of the
vacuum such that
\[
 |t|^2=\Omega^{-1},\qquad
 \sigma\bigl(\operatorname{jet}_{j_0}F\bigr)
   =\operatorname{rename}_{\sigma}
                       \operatorname{jet}_t(\mathcal L F),
\]
\[
 \mathcal L\rho(x)F=\rho(bx)\mathcal L F,
 \qquad \sigma\psi(z)=\psi(b\bar b z).
\]
The map is injective.  There are $a\ne0$ and a finite unitary
scalar $u$ such that
\[
 \mathcal L v=a\,\omega(u)v,
 \qquad
 \mathcal L\omega(g)F=\varepsilon_{\sigma,g}\,
                       \omega(g)\mathcal L F,
 \quad |\varepsilon_{\sigma,g}|=1,
\]
where $v$ is the unscaled vacuum and $g$ is any finite unitary
point.  These statements concern coefficientwise conjugation of
Taylor series; no discontinuous automorphism is interchanged with
an analytic integral.
\end{checkpointlemma}

\begin{proof}
Lemma~\ref{vac20-cm-taylor} gives one scalar $\Omega_\sigma$ and
one finite adele $\beta_\sigma$ of $K$, compatible with every
finite set of rational translates.  Take
$b=\beta_\sigma$ through $\mathbb A_{K,f}\to\mathbb A_{E,f}$.
Use the theta-product vector $F_0$ in the proof of
Theorem~\ref{vac20-original-bound}, and the same product on the
conjugate CM lattice to obtain $F_0'$.  A fixed positive integer
clears the denominator of $\Omega_\sigma$ in that lattice, so
$F_0'$ belongs to the same finite oscillator space.  The linear forms use the chosen frame members in \(E\).
Conjugation permutes their embeddings over \(K\). Applying the CM
Taylor identity to each factor gives
\[
 \sigma\bigl(\operatorname{jet}_{j_0}(\rho(x)F_0)\bigr)
 =\operatorname{rename}_{\sigma}
       \operatorname{jet}_t(\rho(bx)F_0'),
 \qquad
 t=\frac{\sigma(s_0/u_{\rm CS})}{\Omega_\sigma}
                       \sqrt{\frac{2\pi}{\sqrt d}}.
\]
Here $s_0/u_{\rm CS}$ is the original period factor.
Lemma~\ref{analytic20-root-norm} gives $|t|^2=\Omega^{-1}$.
Initially the equality is at rational $x$.  For a given rational
vector only finitely many $K$-coordinates occur; weak approximation
chooses a single rational multiplier in all the neighborhoods of
$\beta_\sigma$ specified by the CM lemma.  Finite translation of
each of $F_0,F_0'$ is locally constant.  Density of $E$ in
$\mathbb A_{E,f}$ therefore extends the equality to every finite
$x$, without taking an analytic limit of $\sigma$.

The finite translates of $F_0$ span the finite oscillator space:
the nonzero Fourier coefficient extracted in the vacuum
construction expresses a nonzero multiple of $v$ as a finite
combination of these translates.  Define
$\mathcal L(\rho(x)F_0)=\rho(bx)F_0'$ and extend
$\sigma$-semilinearly.  This is well defined because Taylor series
at nonzero scale determine a vector in the finite oscillator
space: a relation among the source translates gives the zero
conjugate series, and hence the zero vector on the target side.
The same observation proves injectivity and the asserted jet
identity.

By Lemma~\ref{vac20-cm-taylor}, \(b\bar b=\chi_{\rm cyc}(\sigma)\).
The finite additive character takes values in roots of unity, so
\(\sigma\psi(z)=\psi(b\bar b z)\). The Heisenberg multiplication law
therefore gives \(\mathcal L\rho(x)=\rho(bx)\mathcal L\) on the
spanning translates. In particular \(b\bar b\) is a unit everywhere.
Place by place write $b=u a_0$, where $u\bar u=1$ and
$a_0\in\widehat{\mathcal O}_E^{\times}$.  At a self-conjugate
place $b$ is already a unit; at a conjugate pair choose the two
components of $u$ reciprocally.  Set
$\mathcal L_0=\omega(u)^{-1}\mathcal L$.
The lattice Heisenberg operators fix $v$ and, since multiplication
by $a_0$ permutes their parameters, also fix $\mathcal L_0v$.
Their invariant space is the one-dimensional vacuum line.  This
last assertion follows in a finite Schr\"odinger model by imposing
successively invariance under translations and under the dual
characters.  Hence $\mathcal L_0v=av$, with $a\ne0$ by
injectivity.

For completeness, the Weil intertwining scalar is also controlled.
The expansion of $\omega(g)v$ over the finite quotient of the
standard lattice by its intersection with $g^{-1}$ of that lattice
is a sum of Heisenberg translates, multiplied by the finite Weil
multiplier.  Multiplication by $a_0$ permutes this quotient.
Applying $\mathcal L_0$ to the sum gives the same sum times $a$,
with the multiplier conjugated.  The quotient of the conjugated
multiplier by the original one has modulus one: its square is the
quotient of the associated unitary character values.  For the
original splitting character these values retain modulus one under
\(\sigma\): a positive power of its value on a norm-one finite
idele lies in \(K\), by the same principal-idele argument as in
Lemma~\ref{analytic20-root-norm}, and that power has modulus one.
The formula
extends from $v$ to its translates by Heisenberg covariance.
Finally scalar $u$ commutes with $g$, so the formula holds for
$\mathcal L$ as well.
\proofcode{, comparison}{The Weil pairing gives the central character
before the oscillator intertwiner is defined.
\rangeref{New/Derivatives/Vacuum/IntegralVacuum}{L595-L655}{IntegralVacuum},
\rangeref{New/UpperBound/Kernels/JetConjugatesAndBounds}{L147-L204}{JetConjugatesAndBounds},
\rangeref{Lib/Weil/DualPair/GaloisLaw}{L234-L305}{GaloisLaw}}
\end{proof}

\begin{checkpointlemma}[A uniform bound for a moved vacuum]
\label{analytic20-vacuum-packing}
For a definite space of rank $r$, every adelic unitary point $g$
and every adelic argument $y$, the unscaled vacuum satisfies
\[
 |\omega(g)v(y)|\le
 \left(1-e^{-\pi/(4\sqrt d)}\right)^{-(2fr+1)/2}.
\]
\end{checkpointlemma}

\begin{proof}
Move the pointed space by $g$.  The matrix-coefficient formula
for the oscillator representation writes
$|\omega(g)v(y)|^2$ as a theta series whose terms, in absolute
value, are bounded by
\[
 \exp\left(-\frac{\pi}{\sqrt d}|\lambda|^2\right),
 \qquad \lambda\in\Gamma.
\]
The finite support defines a lattice $\Gamma$ in a real Euclidean
space of dimension $D=2fr$.  Its nonzero vectors have squared
length a positive integer.  Indeed their Hermitian value belongs
to the inverse different of $E/K$, because the fixed finite scale
satisfies $\alpha\bar\alpha\mathfrak D_{E/K}\subseteq
\widehat{\mathcal O}_E$.  Its trace to $K$ is integral and is the
sum of the positive real squared lengths.  The real elements of
$\mathcal O_K$ are integers.

On the shell \(S_k=\{\lambda\in\Gamma:|\lambda|^2=k\}\) the nonzero
squared distances are integers at most \(4k\). Thus
\(|S_k|\le\binom{D+4k}{4k}\), a special case of the few-distance
bound of Bannai, Bannai and Stanton \cite{bbsdistances}. Indeed the
polynomial
\[
  \prod_{i=1}^{4k}\bigl(2k-2\langle\lambda,X\rangle-i\bigr)
\]
vanishes at every other point of \(S_k\) and is nonzero at \(\lambda\).
These polynomials are linearly independent in the space of polynomials
of degree at most \(4k\) in \(D\) variables. With \(u=e^{-\pi/(4\sqrt d)}\)
the binomial series gives
\[
 |\omega(g)v(y)|^2\le
 \sum_{k\ge0}\binom{D+4k}{4k}u^{4k}
 \le\sum_{j\ge0}\binom{D+j}{j}u^j=(1-u)^{-D-1}.
\]
\proofcode{, comparison}{Lean compares disjoint balls with a radial integral.
Counting integral distances on each shell gives a bound linear in \(fr+1\)
for the logarithm.
\rangeref{New/UpperBound/Kernels/JetConjugatesAndBounds}{L302-L432}{JetConjugatesAndBounds}}
\end{proof}

\begin{checkpointlemma}[Conjugate translates of the integral vacuum]
\label{analytic20-original-conjugate}
Let $v_{\rm int}=c_{\rm vac}^{\,r}v$ use the same original scalar
as Theorem~\ref{vac20-original-bound}.  There is a constant $C$,
depending on the fixed parameters only, such that the conjugation
map of Lemma~\ref{analytic20-conjugation} satisfies
\[
 |\mathcal L(\rho(x)\omega(g)v_{\rm int})(y)|
                  \le \exp\bigl(C(fr+1)\bigr)
\]
for every finite $x,g$ and every adelic $y$.
\end{checkpointlemma}

\begin{proof}
Write $\mathcal L v_{\rm int}=A\omega(u)v$.
Taking constant terms of the translated jet identity gives
\[
 \mathcal L v_{\rm int}(bx)=\sigma(v_{\rm int}(x)).
\]
Multiplication by $b$ is bijective.  The finite-value bound from
Theorem~\ref{vac20-original-bound} therefore bounds every finite
value of $\mathcal L v_{\rm int}$ by $\exp(C_0fr)$.
The invariant inner product is the mean square on the compact
adelic quotient, with probability measure.  Rational
archimedean coordinates can be moved to finite points by a
rational Heisenberg translation, which changes only a unit
phase.  Their density and continuity extend the finite-point
bound to every point of this quotient.  Hence
$|A|\le\exp(C_0fr)$, since $\omega(u)v$ has norm one.
The normalized mean introduces no volume or dimension factor.

The intertwining identities of Lemma~\ref{analytic20-conjugation}
express the vector in the statement, up to a unit scalar, as
$A\rho(bx)\omega(gu)v$.  Apply
Lemma~\ref{analytic20-vacuum-packing}. Its logarithmic bound is
\(\tfrac12(2fr+1)\log\bigl(1/(1-e^{-\pi/(4\sqrt d)})\bigr)\).
Since \((1-e^{-u})^{-1}\le1+u^{-1}\) for \(u>0\), the logarithm
here is at most \(\log(1+4\sqrt d/\pi)\le2d+6\).
Adding \(C_0fr\) proves the assertion with \(C=C_0+2d+6\), hence
also with the parameter bound \(C_{\rm par}\).
\proofcode{, comparison}{The Fourier normalization and the moved lattice
now both contribute \(O_{Q,d}(fr+1)\) to the logarithm.
\rangeref{New/UpperBound/Kernels/JetConjugatesAndBounds}{L446-L487}{JetConjugatesAndBounds}}
\end{proof}

\begin{checkpointlemma}[The Gaussian jet bound]
\label{analytic20-gaussian-jet}
Let the complex dimension be $D=fn'n$, and let $F$ be a finite
combination of Heisenberg translates of the original integral
vacuum on the rank-$n'n$ hom space.  Suppose the sum of the
absolute values of its coefficients is at most $B$ after every
complex automorphism.  For a polynomial $Q$, assume
\[
 |\sigma Q(z)|\le A e^{w+\ell R}
 \quad\hbox{whenever}\quad
 \sum_i|\sigma z_i|^2\le T(2\ell+2)R,
 \qquad A\ge0,
\]
where $\ell\ge0$ and $|\sigma c|^2/\Omega\le T$.
Then the conjugate of the jet of the translated dual-pair kernel
at scale $cj_0$ is bounded by
\[
 B A\exp\bigl(C(D+1)+w\bigr)(2\ell+2)^D.
\]
\end{checkpointlemma}

\begin{proof}
It suffices first to take one translate and an automorphism over
$K$.  Lemma~\ref{analytic20-conjugation} identifies its conjugated Taylor
coefficients with those of a vector $F'$. By Lemma~\ref{analytic20-original-conjugate},
the full translated vacuum satisfies $|F'(z)|\le\exp(C(D+1))$.
In commuting conjugation past the finite Weil action, the multiplier
enters through the ratio of its conjugate to its original value.
This ratio has absolute value one by Lemma~\ref{analytic20-conjugation}.
The finite Heisenberg phases are roots of unity.  The Fock reproducing identity, checked on
monomials, expresses the conjugated jet as
\[
 \int_{\mathbb C^D}Q_\sigma(t\bar z)\,
                  e^{-|z|^2/2}F'(z)\,\frac{dz}{\pi^D}.
\]
The polynomial $Q_\sigma$ incorporates coefficient conjugation,
the factor $c$, and the permutation of places.  Its argument has
squared length $|\sigma c|^2\Omega^{-1}|z|^2$.
Set $R=|z|^2/(2\ell+2)$ in the growth assumption.  Multiplication
by the vacuum leaves the integrable majorant
\[
 A\exp\bigl(C(D+1)+w\bigr)
                   e^{-|z|^2/(2\ell+2)}.
\]
Its integral is the displayed bound with $B=1$.
The sum of the absolute values of the conjugated coefficients is at most
$B$, so the triangle inequality gives the asserted bound for $F$.
Every automorphism of $\mathbb C$ either fixes $K$ or becomes one
that fixes $K$ after composition with complex conjugation; this
composition preserves all absolute values.  The estimate
therefore holds for every $\sigma$.
\proofcode{}{\src{Lib/Weil/DualPair/GaloisLaw}{279}{map_omega_of_unit},
\rangeref{New/UpperBound/Kernels/JetConjugatesAndBounds}{L540-L655}{JetConjugatesAndBounds},
\rangeref{New/UpperBound/Kernels/JetConjugatesAndBounds}{L731-L777}{JetConjugatesAndBounds}}
\end{proof}

\begin{checkpointlemma}[Schur growth with the row factorials]
\label{analytic20-schur-growth}
Fix $\sigma\in\operatorname{Aut}(\mathbb C)$.
Let $l_{\tau,i}$ be the row lengths of a fitting lift shape,
and let $\ell>0$.  Write a complex-linear covector as its
coefficient row $y$, so its value on $\eta$ is $y\eta$,
and put
\[
                 Q_{y,\xi}(Z)=yS_\kappa(Z)\xi.
\]
All Weyl norms below are the ordinary Hermitian Gram norms
on the target complex coordinate spaces, computed after
applying $\sigma$ coefficientwise.  The dual norm is
\[
       \|y_0\|_{{\rm Weyl},*}
          =\sup_{\|\eta_0\|_{\rm Weyl}\le1}|y_0\eta_0|.
\]
For arbitrary $y$ and $\xi$, the polynomial $Q_{y,\xi}$
satisfies the preceding growth hypothesis with
\[
 \begin{gathered}
 A=\|\sigma y\|_{{\rm Weyl},*}\,
                         \|\sigma\xi\|_{\rm Weyl},
 \qquad T=e^u,\\
 w=\frac12\sum_{\tau,i}
       \left(\frac{l_{\tau,i}}\ell+
                    \log(l_{\tau,i}!)+l_{\tau,i}u\right).
 \end{gathered}
\]
In particular one may take $A=\|\sigma\xi\|_{\rm Weyl}$
when $\|\sigma y\|_{{\rm Weyl},*}\le1$.  This condition
is equivalent to
\[
       |\sigma(y\eta)|\le\|\sigma\eta\|_{\rm Weyl}
                         \qquad\hbox{for every }\eta.
\]
The condition is on the conjugated covector.
\end{checkpointlemma}

\begin{proof}
The polynomial matrices of $S_\kappa$ have integer
coefficients.  Consequently their compatibility with
coefficientwise conjugation gives the algebraic identity
\[
 \sigma\bigl(Q_{y,\xi}(Z)\bigr)
       =(\sigma y)S_\kappa(\sigma Z)(\sigma\xi).
\]
This identity involves complex-linear covectors and field
operations.  Every absolute value and Hermitian norm in the
following estimate is taken afterwards in the target copy
of $\mathbb C$.

Let $\rho_{\tau,i}$ be the squared singular values of
$\sigma Z_\tau$, in decreasing order.  The exterior-power
realization of the Schur module, with its inherited Gram norm,
gives
\[
 \|S_\kappa(\sigma Z)\eta_0\|_{\rm Weyl}^2
       \le\prod_{\tau,i}\rho_{\tau,i}^{l_{\tau,i}}
                            \|\eta_0\|_{\rm Weyl}^2,
 \qquad
 \sum_{\tau,i}\rho_{\tau,i}=\sum_j|\sigma z_j|^2.
\]
Indeed a column of height $h$ has operator norm the product of
the first $h$ singular values; tensoring the columns gives the
row exponents, and restriction to the Schur module preserves
the upper bound.

For $l\in\mathbb N$, $\rho\ge0$, and real $v$, the exponential
series gives
\[
 \rho^l\le l!\exp(lv+\rho e^{-v}).
\]
Take $v=u+1/\ell$.  If
$\sum\rho\le e^u(2\ell+2)R$, then
\[
 e^{-v}\sum\rho
       \le(2\ell+2)e^{-1/\ell}R\le2\ell R,
\]
using $e^{1/\ell}\ge1+1/\ell$.
Multiply the monomial estimates and take square roots.
Applying the target dual norm to the algebraic identity above
therefore gives
\[
 \bigl|\sigma(Q_{y,\xi}(Z))\bigr|
   \le \|\sigma y\|_{{\rm Weyl},*}
        \|\sigma\xi\|_{\rm Weyl}\,e^{w+\ell R}.
\]
Surjectivity of coefficientwise $\sigma$ proves the stated
equivalence of the two conditions on the covector.  The
argument uses no preservation of Hermitian norms or of
complex conjugation by a general automorphism of $\mathbb C$.
\proofcode{}{\rangeref{New/UpperBound/Kernels/JetConjugatesAndBounds}{L780-L854}{JetConjugatesAndBounds},
\rangeref{Lib/GLn/SchurModule/SchurMatrix}{L532-L546}{SchurMatrix},
\rangeref{Lib/GLn/SchurModule/SchurNorm}{L207-L271}{SchurNorm}}
\end{proof}

\begin{checkpointtheorem}[The norm of a single theta kernel]
\label{analytic20-one-kernel}
For the trivial-twist chain, let $J$ be the matrix of
a translated normalized vacuum kernel at stage $j<m$, at any
finite pair of source and receiver points.  For every
$\sigma\in\operatorname{Aut}(\mathbb C)$, its coefficientwise
conjugate $\sigma J$, acting between the original Weyl
coordinate spaces with their ordinary Hermitian Gram norms,
has operator norm at most
\[
                 \exp(x^{26}+r_j/2),
 \qquad r_j=\sum_{\tau,i}
 \left(\log(l_{j,\tau,i}!)+l_{j,\tau,i}\log(M/\Omega)\right).
\]
Thus \eqref{short37-kernel-input} holds with the same vacuum and
jet normalization as the finite-place calculations.
\end{checkpointtheorem}

\begin{proof}
Fix $\sigma$ and a source vector $\xi$.  To test
$\sigma(J\xi)$, take any target covector $y_0$ of dual Weyl
norm at most one and put $y=\sigma^{-1}y_0$ coefficientwise.
Then $\|\sigma y\|_{{\rm Weyl},*}\le1$ and
\[
                 \sigma(yJ\xi)=y_0\,\sigma(J\xi).
\]
The left side is the conjugated jet for the polynomial
$Q_{y,\xi}$.  Lemmas~\ref{analytic20-gaussian-jet} and
\ref{analytic20-schur-growth} apply with
$A=\|\sigma\xi\|_{\rm Weyl}$, independently of the
unconjugated norm of $y$.

Here \(B=1\), \(\ell=a+1\), and \(\pi_M\bar\pi_M=M\). Both
embeddings of \(K\) thus give the same squared modulus \(M\) of the jet
multiplier. Taking \(u=\log(M/\Omega)\) and writing \(D=fn_{j+1}n_j\),
the exponent in the two lemmas is
\[
             C(D+1)+D\log(2a+4)
        +\frac12\sum_{\tau,i}\frac{l_{j,\tau,i}}{a+1}+\frac12r_j .
\]
The parameter bound \(C\) includes the vacuum constant. Admissibility
gives \(x\ge10^4\), \(C\le x\), \(f\le x^{12}\), and
\[
 n_j,n_{j+1}\le k+m(5r+1)
 \le3x^5+2\sqrt x(15x^5+1)\le x^6 .
\]
Thus \(D\le x^{24}\). Since \(a=xb\) and \(\log b\le x^{1/100}\),
we have \(\log(2a+4)\le\log6+\log x+\log b\le x\).
There are at most \(x^{18}\) rows over all places and each has length
at most \(2a\). The first three terms together are therefore at most
\(3x^{25}+x^{18}\le x^{26}\).
\Slink{New/Reduction/Data/AdmissibleData}{L46-L52}{The specified vacuum constant inside the parameter bound};
\Slink{New/Reduction/Data/Magnitudes}{L53-L85}{The forced lower bound for the scale};
\Slink{New/Reduction/Data/Sizes}{L121-L141}{The field-size bound}.
Taking the supremum over \(y_0\) proves the operator bound since
\(\sigma(J\xi)=(\sigma J)(\sigma\xi)\) and \(\sigma\xi\) ranges
over the source. The weaker exponent \(x^{50}\) used in the determinant
estimate follows since \(x^{26}\le x^{50}\).
\Slink{New/UpperBound/Kernels/JetConjugatesAndBounds}{L856-L894}{Duality after conjugation for Schur jets};
\Slink{New/UpperBound/Size/Estimates}{L208-L220}{The two quadratic-field embeddings of the jet multiplier};
\Slink{New/UpperBound/Size/ArchimedeanSize}{L217-L258}{The same jet multiplier and one-kernel exponent}.
\proofcode{, comparison}{The linear logarithmic bound for the vacuum
from Lemma~\ref{analytic20-original-conjugate} lowers the error exponent
in the original one-kernel estimate.
\rangeref{New/Reduction/Data/AdmissibleData}{L46-L52}{AdmissibleData},
\rangeref{New/Reduction/Data/Magnitudes}{L53-L85}{Magnitudes},
\rangeref{New/UpperBound/Size/ArchimedeanSize}{L217-L258}{ArchimedeanSize}}
\end{proof}

\begin{checkpointlemma}[Integral branching with a small tail denominator]
\label{analytic20-small-tail-branching}
Consider an interlacing pair from $\mathrm{GL}_{n+1}$ to
$\mathrm{GL}_n$.  Of the columns of height $h$, let
$\gamma_{\tau,h}$ lose a box and $\kappa'_{\tau,h}$ keep it
at the embedding $\tau$. The target Weyl diagram has
$\kappa^0_{\tau,h}=\kappa'_{\tau,h}+\gamma_{\tau,h+1}$ columns
of each height $0<h<n$. The kept columns of height $n$ contribute
$\kappa'_{\tau,n}$ to the exponent of the determinant character.
Suppose that $k\in\mathbb N$ and no column of height below $k$ is kept. Take
\[
 L\ge\sum_\tau\sum_{k\le h<n}h\kappa^0_{\tau,h},
 \qquad L\in\mathbb N.
\]
The original integral branching construction admits an integer
matrix $B$ with its prescribed diagonal-character intertwining
identity and
\[
              \|B\xi\|_{\rm Weyl}^2
                   \le (L!)^2\|\xi\|_{\rm Weyl}^2.
\]
For an empty tail the right multiplier is one.
\end{checkpointlemma}

\begin{proof}
At each embedding, factor off the determinant character of the target.
Indeed, $\bigwedge^n\mathbb Z^n$ is the determinant line, generated
over $\mathbb Z$ by the wedge of the standard basis. Each kept
height-$n$ column thus contributes a determinant without an integral
denominator. Only the columns of heights $0<h<n$ enter the Weyl
diagram used to compute the hook number.

Put $p=\min(k-1,n-1)$, with subtraction truncated at zero.
The branching highest polynomial uses leading minors with the new row
first for a shortened column and last for a kept column. Expanding along
that row gives two row orders differing by a cyclic shift. Since no
column below $k$ is kept, one row permutation puts the same $p$ leading
rows in each column of height greater than $p$ and the first $h$ of
these rows in each column of height $h\le p$, up to signs of minors.
Delete these leading rows from the Weyl diagram. Its remaining number
of boxes is
\[
 d_0=\sum_\tau\sum_{0<h<n}(h-p)_+\,\kappa^0_{\tau,h}
       \le \sum_\tau\sum_{k\le h<n}h\,\kappa^0_{\tau,h}\le L .
\]
Indeed, every $0<h<n$ with $h<k$ satisfies $h\le p$, and
$(h-p)_+\le h$ for the other columns. In particular, if all target
columns have height $n$, the Weyl diagram is empty and its hook number
is one.

For an integral Schur module, let $E$ be its filling matrix
into column tensors and $G=E^{\mathsf t}E$.  If $b_i$ are the
standard-tableau minor products, the polynomial map is
\(\operatorname{toPoly}(\xi)=\sum_i(G\xi)_i b_i\).
Put \(H_{ij}=b_i(\partial)b_j(0)\); in particular $H$ is
the Fock matrix of the $b_i$, not of the polynomials
$\operatorname{toPoly}(e_i)$.  Then
\[
                         GH=hI,
\]
where $h$ is the Fock square of the product $P$ of the leading
minors.  To see this identity, both pairings intertwine the
Schur action, so their ratio is a scalar on the irreducible
module.  Evaluation on the leading-minor vector, whose Gram
norm is one, identifies that scalar as $P(\partial)P(0)$.
This also proves the identity integrally, since both matrices
have integer entries.  Consequently multiplying any integral
minor-product polynomial by $h$ puts it in the polynomial
image of an integral Weyl vector.

Apply this observation to the remaining $d_0$ boxes of the
determinant-free diagram.  Inserting fixed leading exterior
vectors into every column carries its integral Weyl module
into the original integral module.  This can be checked on
evaluation tensors at the block arrays $\operatorname{diag}(I,y)$;
these tensors span over $\mathbb Q$, and the standard-tableau
embedding has an integral left inverse $Q$ by unitriangular
straightening.  If $W$ denotes leading-wedge insertion composed
with the smaller filling matrix, evaluation on these tensors
gives $EQW=W$.  Thus $QW$ is an integral lift of the insertion.
For an arbitrary array with invertible leading blocks, the
Schur-complement formula expresses each inserted minor product
as its common leading determinant factor times the corresponding
smaller minor product.  The smaller polynomial identity therefore
gives the desired larger one on this dense open set, and hence
as an identity of integral polynomials.  It follows that the
same small-tail $h$ clears the target polynomial of the
branching highest vector, with no further division in the
integral coordinates.

This produces the integer branching matrix without another
denominator.  One explicit verification is to evaluate the
branching polynomial at $\operatorname{diag}(x^{\mathsf t},1)y$.
At a generic $y$, clear every entry of its new row except its
first by the column operations
$\operatorname{col}_j\mapsto y_0\operatorname{col}_j-y_j
\operatorname{col}_0$.  The resulting identity is the one
already proved at a row $(t,0,\ldots,0)$, multiplied by a
monomial in the $y_i$.  Comparing polynomial coefficients
cancels this monomial integrally.  Expansion in the integral
standard-tableau basis then gives the columns of $B$.
The substitutions $y\mapsto\operatorname{diag}(g,s)y$ and
$x\mapsto g^{\mathsf t}x$ give the required intertwining
identity, including the powers of $s$ and the determinant
twist.

The norm calculation uses contraction in the tensor model.
Insert the new unit basis vector into the shortened columns
and use the inclusion of the other columns.  To account for
the full determinant columns, put
\[
 d(y)=\prod_\tau\det(Y_\tau)^{\kappa'_{\tau,n}},
 \qquad m_y=d(y)^{-1}\operatorname{extendedTensor}(Y^{\mathsf t}),
\]
where $Y_\tau$ is the square part of the target array $y$,
and restrict for the moment to $d(y)\ne0$.
Cauchy--Binet gives
\[
 \langle m_y,m_z\rangle
       =\langle\operatorname{ev}_y,\operatorname{ev}_z\rangle_G,
 \qquad
 \langle\operatorname{ev}_y,B\xi\rangle_G
       =h\langle m_y,E\xi\rangle.
\]
Here the first identity follows because the full determinant
factor in the unnormalized tensor pairing is
$\prod_\tau\det(Y_\tau^{\mathsf t}Z_\tau)^{\kappa'_{\tau,n}}
=d(y)d(z)$, which is cancelled by the two denominators;
conjugating the first array gives the Hermitian identity
displayed.  The second follows from the highest-vector
normalization and the block intertwining identity of $B$.
Evaluation vectors on $d(y)\ne0$ still span: a linear
functional annihilating them gives a polynomial vanishing
on a dense open set, hence the zero polynomial.  Thus $B/h$ is the adjoint of
this isometry followed by the original tensor embedding;
its operator norm is at most one.  In particular
$\|B\xi\|^2\le h^2\|\xi\|^2$.

It remains to bound \(h=P(\partial)P(0)\). For a real homogeneous
polynomial \(F=\sum_{|\alpha|=d}c_\alpha X^\alpha\), its symmetric
coefficient tensor has squared norm
\(\sum_\alpha c_\alpha^2/\binom d\alpha=F(\partial)F(0)/d!\), since
each ordered entry for \(\alpha\) is \(c_\alpha/\binom d\alpha\).
The tensor norm is the Bombieri norm \cite[p.~274]{borweinerdelyi}.
Multiplication of polynomials symmetrizes the tensor product.
Symmetrization is an orthogonal projection, so this norm is
submultiplicative. Each leading minor of size \(j\) has norm one,
since its determinant has \(j!\) distinct squarefree monomials of degree
\(j\), each with coefficient \(\pm1\). Thus their product \(P\),
of total degree \(d_0\) across all embeddings, has norm at most one,
including the empty product. It follows that \(h\le d_0!\le L!\).
\proofcode{, comparison}{Lean estimates the coefficients and factorials
separately. Symmetrizing the product of the minor tensors bounds the
same Gram--Fock scalar directly.
\rangeref{Lib/GLn/Branching/NormBound}{L295-L362}{NormBound},
\rangeref{Lib/GLn/SchurModule/GramMatrix}{L95-L180}{GramMatrix},
\rangeref{Lib/GLn/SchurModule/LeadingRows}{L431-L502}{LeadingRows},
\rangeref{Lib/GLn/Branching/IntegralMap}{L469-L525}{IntegralMap}}
\end{proof}

\begin{checkpointtheorem}[The final restriction with its exact level gain]
\label{analytic20-restriction}
For the restriction from $X_m$ to $Y_m$, every form
$\phi$, every finite point $h$, and every complex automorphism
$\sigma$ satisfy
\[
 \|\sigma(\operatorname{res}\phi)(h)\|_{\rm Weyl}^2
 \le
 \exp\left(x^{70}-(|\Phi_a|a-fm\Delta_0)\log N\right)
       \|\sigma\phi(\operatorname{diag}(h,1))\|_{\rm Weyl}^2.
\]
The branching matrix and scalar are the same ones used in the
level-prime gauge calculation.
\end{checkpointtheorem}

\begin{proof}
Write $b_\tau$ for the branching exponents.  In the exact
source coordinates the restriction is
\[
 (\operatorname{res}\phi)(h)
  =c_NB\phi(\operatorname{diag}(h,1)),
 \qquad
 c_N=\prod_\tau\tau(\bar\pi_N)^{-b_\tau}.
\]
The matrix $B$ has integer entries, so it commutes with
coefficientwise conjugation.  The target column counts at
heights $h\ge k$ are at most $\Delta=2r^8$, and the kept
columns vanish below $k$.  Lemma~\ref{analytic20-small-tail-branching}
therefore applies with $L=f n_m^2\Delta$.
The bounds $f\le q\le x^{12}$, $n_m\le x^6$, and
$r<3x^5$ give $L\le x^{65}$ eventually.  Thus
$2L\log L\le x^{70}$ eventually, and
$\|B\xi\|^2\le e^{x^{70}}\|\xi\|^2$.

Every embedding of the CM field commutes with its complex
conjugation.  Since $\pi_N\bar\pi_N=N$, we have
$|\sigma\tau(\bar\pi_N)|^2=N$, including for arbitrary
$\sigma\in\operatorname{Aut}(\mathbb C)$.  Consequently
\[
 |\sigma c_N|^2=N^{-\sum_\tau b_\tau}.
\]
The weight sums telescope to
$b_\tau=\mathbf1_{\Phi_a}(\tau)a-m\Delta_0$; hence
$\sum_\tau b_\tau=|\Phi_a|a-fm\Delta_0$.
Multiplication of these two bounds proves the theorem.
\proofcode{}{\rangeref{New/UpperBound/Objects/Columns}{L675-L742}{Columns},
\rangeref{New/UpperBound/Divisibility/ChainValuation}{L353-L393}{ChainValuation}}
\end{proof}

\paragraph{The norm of the restricted chain.}
Theorems~\ref{analytic20-one-kernel} and \ref{analytic20-restriction}
give the analytic bounds in \eqref{short37-kernel-input} and the
display following it. The bound \(e^{x^{60}}\) for the sum of the
coefficients, the class bound, and the row sizes then give the stated
squared-norm bound for the restricted chain. The scalar is the one in
Theorem~\ref{vac20-original-bound}, with the CM Taylor and area
normalizations used there.

\subsection{Uniform normalization of the complementary-rank exchange}
\label{uniform20-section}
We use the normalized equal-rank period \(R_Y(v,\omega)\), with
the framed spaces and measures of Section~\ref{ep19-section}.

\begin{checkpointlemma}[Calibrated periods with additional hyperbolic planes]
\label{uniform20-calibrated-period}
Let $W$ have rank $2k+2q$ and $q$ negative signs, with
$k\ge1$ and $\mu_\tau\ge k$.  There are one real Schwartz
vector $z$ for $(H\perp W,H\perp W)$ and one $C_0>0$ such
that
\begin{equation}
                R_{H\perp W}(z,\omega)=C_0
                    \quad\hbox{for every }\omega.
 \label{uniform20-period-value}
\end{equation}
The vector and constant are chosen before the ramified set and
finite character.
\end{checkpointlemma}

\begin{proof}
For an empty family of characters any $z$ and $C_0>0$ suffice.
Otherwise start with the vector on $H\perp J$ supplied by
Proposition~\ref{uniform20-definite-calibration}, where
$\dim J=2k$.  Suppose a calibrated vector $v$ has been
constructed on a space $Y$ of rank $2d$ containing an adapted
plane.  Add a plane to obtain $Y^+$.
Lemma~\ref{lem:theta-cone-image}, at the positive parameter
$d+1$, gives one Schwartz $v^+$ whose cone has exactly the
theta integrals of $v$ for every finite datum.  The construction
uses a compact real annulus and the fixed weight; its positive
Mellin factor is independent of $\omega$ and can be divided
out once.

The equal-rank integral on $Y^+$ is constant, so it equals its
constant term along the added plane.  That term is
$\gamma_d(\omega) I_{Y,\omega}(v)$.  Consequently
Lemma~\ref{ep19-plane-uniform} gives
\[
 R_{Y^+}(v^+,\omega)
 =\frac{|\gamma_d(\omega)|^2|I_{Y,\omega}(v)|^2}
                  {\Pi_\omega(d+1)}
 =d_d^2 R_Y(v,\omega).
\]
The multiplier $d_d^2$ is fixed and positive.  Repeating this
step $q$ times supplies the required vector on the framed
model $H^{q+1}\perp J$.

To pass to the specified representative, put
$Y=H^{q+1}\perp J$ and $Y_1=H\perp W$, with rational Gram
matrices $J_Y,J_{Y_1}$ and specified adelic frames $a,a_1$.
Both finite local forms are the prescribed standard form,
and the infinite signatures coincide.  Landherr's theorem,
already among the classical inputs to this note, gives
$c\in\mathrm{GL}(E)$ with $c^*J_Yc=J_{Y_1}$.
Set $k=a^{-1}ca_1$.  This belongs to the common adelic
unitary group, and
\[
 a_1=c^{-1}ak,\qquad
               \Gamma_Y=k\Gamma_{Y_1}k^{-1}.
\]
Conjugating rational matrices by $c$ identifies the rational
theta summands.  In the common oscillator coordinates the
real vector and the ramified determinant datum are unchanged;
covariance gives
\[
 \Theta_{Y_1,Y_1,\omega}(v;g,h)
       =u_\omega\Theta_{Y,Y,\omega}(v;kg,kh),
       \qquad |u_\omega|=1 .
\]
Indeed the possible factor is a quotient of the two unitary
splitting-character values at $\det k$; for identical changes
and identical equal-rank splitting characters they cancel.
The map $h\mapsto kh$ identifies the quotients, by the displayed
conjugacy of their rational subgroups, and preserves their
specified quotient measures by left invariance of the ambient
adelic Haar measure.  Hence
$I_{Y_1,\omega}(v)(g)=u_\omega I_{Y,\omega}(v)(kg)$.
The model integral is constant, so its squared absolute value
is unchanged.  The same vector in their common real Fock
coordinates therefore satisfies \eqref{uniform20-period-value}.
No invariance of the finite datum under $k$ is needed:
$k$ translates the group argument, while the datum stays fixed.
\proofcode{}{\rangeref{New/Determinant/Exchange/RemovingPlanes}{L107-L217}{RemovingPlanes},
\rangeref{New/Determinant/Exchange/TheoremForPartners}{L740-L858}{TheoremForPartners}}
\end{proof}

\begin{checkpointtheorem}[The exchange with a uniform scalar modulus]
\label{uniform20-exchange}
In the complementary-rank configuration of
\eqref{theta-square-exchange-input}, suppose
\[
 n=a+b,\qquad a=b+2e,\qquad q_W=q_V+q_{V'},
 \qquad 2q_W+2\le n\le2\mu_\tau+2q_W,
 \qquad e\in\mathbb Z_{\ge0}.
\]
For every prescribed real Schwartz vector $v$ for $(V',W)$,
there are one real Schwartz vector $w$ for $(W,V)$ and one
constant $C>0$, both independent of the finite character and
modulus, such that every allowed tame character $\omega$ has
a nonzero exchange scalar $c_\omega$ with
\begin{equation}
 |c_\omega|^2
   =Cq(\omega)^{e^2}
                  \prod_{j=1}^e|L^{S_\omega}(j,\omega)|^2.
 \label{uniform20-exchange-modulus}
\end{equation}
The exchange identity holds for all matched finite data with
these same vectors and scalar, and for all splitting characters
satisfying the product condition of
\eqref{theta-square-exchange-input}.
\end{checkpointtheorem}

\begin{proof}
Put $k=n/2-q_W$.  The assumptions give $k\ge1$ and
$k\le\mu_\tau$.  Choose $z$ and $C_0>0$ from
Lemma~\ref{uniform20-calibrated-period}, and apply
Lemma~\ref{uniform20-uncalibrated} with prescribed vector $v$.
Since $a-n/2=e$, its scalar equation becomes
\[
                   A|c_\omega|^2=C_0\Pi_\omega(e).
\]
Take $C=C_0/A>0$.  Positivity of $\Pi_\omega(e)$ also
proves $c_\omega\ne0$.

For data modulo the finite modulus, lift the functions by
reduction on integral matrices and extend them by zero.
The reduction map is surjective and detects units.  Hence a
matrix completes to an invertible integral matrix exactly
when its reduction does, and the two determinant characters
agree on units.  The lifted functions are matched and locally
constant and produce exactly the original adelic data.
Thus the semilocal exchange gives the claimed finite-modulus
identity with no additional scalar.

The base splitting characters on the two sides are
$(\gamma,1)$ and $(\gamma,\gamma)$, where
$\gamma=\omega^{-1}\upsilon_{U(1)}^{n/2}$.
Under the given product condition, replacing them by
$(\gamma,\alpha)$ and $(\alpha',\gamma)$ multiplies both
functions on $U(W)$ by $\alpha(\det g)^{-1}$.
It neither changes the real vectors nor the scalar modulus.
This proves the full assertion on the original framed datum.
\proofcode{}{\rangeref{New/Determinant/Exchange/TheoremForPartners}{L875-L974}{TheoremForPartners},
\rangeref{New/Determinant/Exchange/TheoremForPartners}{L975-L1105}{TheoremForPartners}}
\end{proof}

\paragraph{Application to the theta lifts.}
In each square of the triangle, \(e=t\) and the character is
\(\nu_{n,\xi}\) of \eqref{theta-square-exchange-input}. Its rank,
sign, and weight satisfy the hypotheses checked there. By
Theorem~\ref{uniform20-exchange} the vector can be chosen
independently of \(\xi\), and the scalar \(c\) satisfies
\[
 |c|^2=Cq^{t^2}\prod_{j=1}^t|L^{\mathfrak m}(j,\nu_{n,\xi})|^2 .
\]
For the fields of Proposition~\ref{prop:scales}, the factors with \(j\ge2\)
have product \(1+O_Q(q_1^{-1})\), uniformly in \(t\) and the character.
Indeed summing the absolute Euler logarithms first over \(j\ge2\) costs
at most \(4\log\zeta_E(2)\), including the squares: for each prime power
norm \(A\ge2\), \(\sum_{j\ge2}A^{-j}\le2A^{-2}\).

\paragraph{The zeta value of the auxiliary field.}\label{auxiliary-field-zeta-two}
Put \(q=q_1=3l_0\,2^s Q\) as in Proposition~\ref{prop:scales} and
\(F=\Q(\zeta_q)\). Since \([E:F]=2\), the Euler factors give
\(\log\zeta_E(2)\le2\log\zeta_F(2)\). By the cyclotomic decomposition law
\cite[Ch.~2]{washingtoncyclo}, the contribution from \(p\nmid q\) is
\[
 \varphi(q)\sum_{\substack{p\nmid q,\ a\ge1\\p^a\equiv1\bmod q}}
             \frac{p^{-2a}}a
 \le\varphi(q)\sum_{h\ge1}(1+hq)^{-2}\le\zeta(2)/q .
\]
For \(p\mid q\), write \(q'=q/p^{v_p(q)}\), \(u=\ord_{q'}(p)\).
There are \(\varphi(q')/u\) primes of norm \(p^u\), so their total
contribution is \(O(q'p^{-2u})\). If \(p\ne2,3\), then \(q'\gg_Q q\)
and \(p^u\ge q'+1\). At \(2\) one has \(u\ge2l_0\), by the order
of \(2\) modulo \(3l_0\); at \(3\) one has \(u\ge2^{s-2}\), by the
order of \(3\) modulo \(2^s\). Since \(27s<l_0\le81s\), in both
cases \(p^u\ge q^2\) eventually. Summing over the fixed primes dividing
\(6Q\) proves \(\log\zeta_E(2)\ll_Q q_1^{-1}\).
\leanref{The exact exchange scalar is in
\rangeref{New/Determinant/Exchange/TheoremForPartners}{L975-L1105}{TheoremForPartners}.
The estimate for its convergent Euler factors uses the cyclotomic conductor}

\clearpage
\section{Frobenius, theta derivatives and all-prime divisibility}\label{full:jets}
The elementary factorial estimate of Lemma~\ref{lem:factorial} applies after a change of local coordinates. We compute the elementary divisors, count collisions in the Frobenius orbit, and pass the resulting valuation through the Hecke operator on the ramified source.

\paragraph{Frobenius collisions, marked primes, and the exceptional Hecke matrix.}
\label{local20-section}
We use the fixed field notation
$E=K(\zeta_{q_1})$, $K=\mathbb Q(\sqrt{-d})$ and
$\Phi=\operatorname{Gal}(E/K)\simeq(\mathbb Z/q_1\mathbb Z)^\times$.
Here $q_0\mid q_1$, $18480\mid q_0$,
$d\equiv q_0/2-1\pmod {q_0}$, and
$\Phi_a=\{\tau\in\Phi:\tau\equiv1\pmod {q_0}\}$.
Write $f=|\Phi|$, $m=2^h$ for the number of lifts, and $L=\log b$.
The constructed conductor satisfies $2^{22h}\mid q_1$.
An integer coprime to $q_1$ acts on $\Phi$ through its residue
class; brackets indicate this action.

For a small nonsplit prime $p$ let $r_p$ be the least integer
with $m\le p^{r_p}$.  A collision outside $S\subset\Phi$ is
a pair $(\tau,e)$ with $e>0$, with $e$ odd when $p$ is inert,
and
\[
 \tau,[-p^e]\tau\in\Phi_a\setminus S.
\]
Put
\[
 \mathcal D_p(S)=
   \sum_{(\tau,e)\ \mathrm{a\ collision\ outside}\ S}
                                      \frac a{p^e}.
\]
At $p=d$ all positive exponents are allowed in this definition.
There is nevertheless no collision at that prime.

\begin{checkpointlemma}[The collision loss away from exceptional primes]
\label{local20-collision}
For an inert prime put $o_0=\operatorname{ord}_{q_0}(-p)$.
Every collision has odd exponent divisible by $o_0$.
There are no collisions at $p=d$.
If every collision outside $S$ has exponent at least $r$, then
\[
                  \mathcal D_p(S)\le\frac{2fa}{p^r}.
\]
Consequently, at a small nonsplit prime which is not exceptional,
\[
 m\mathcal D_p(\varnothing)\le\lambda_p,
 \qquad
 \lambda_p=\frac{16fa}{p}
       \begin{cases}m,&p\equiv\pm1\pmod m,\\1,&\text{otherwise}.
       \end{cases}
\]
Here exceptional means inert, $p\not\equiv\pm1\pmod m$,
and $o_0$ odd with $o_0\le r_p$.
\end{checkpointlemma}

\begin{proof}
For odd $e$, $[-p^e]=[-p]^e$.  Since $\tau\equiv1\pmod {q_0}$,
the partner lies in $\Phi_a$ exactly when $o_0\mid e$.
At $p=d$, the congruence for $d$ gives $d^2\equiv1\pmod {q_0}$.
Its powers are $1$ and $q_0/2-1$, neither of which is $-1$
modulo $q_0$.  Thus $-d^e\not\equiv1\pmod {q_0}$.

At each of the $f$ possible starts the sum is bounded by
$a\sum_{e\ge r}p^{-e}\le2ap^{-r}$, proving the tail estimate.
If $p\equiv\pm1\pmod m$, use $r=1$.
In the remaining nonexceptional inert case, a collision forces
$o_0$ to be odd.  Nonexceptionality therefore gives $o_0>r_p$,
and every collision has $e\ge r_p+1$.  It follows that
\[
 m\mathcal D_p(\varnothing)
   \le\frac{2mfa}{p^{r_p+1}}
   \le\frac{2fa}{p}\le\lambda_p.
\]
This is an arithmetic bound for the loss appearing in the
nonsplit jet calculation; it makes no additional assertion
about the normalized theta jets themselves.
\proofcode{}{\rangeref{New/UpperBound/Divisibility/JetExponent}{L126-L183}{JetExponent}}
\end{proof}

Fix a coefficient embedding into a field over $\mathbb Q_p$,
and write $w_\tau$ for the prime of $E$ induced by $\tau$.
At an exceptional prime a full mark is a set $\Lambda$ of
primes induced by $\Phi_a$, disjoint from its complex conjugate,
which contains one prime from each conjugate pair that occurs.

\begin{checkpointproposition}[Full marks and their Frobenius cycles]
\label{local20-cycle}
Let $p$ be exceptional, put
$o=\operatorname{ord}_{q_1}(-p)$, and $o_0=\operatorname{ord}_{q_0}(-p)$.
Then $m\mid o$, every prime above $p$ differs from its conjugate,
and full marks exist.  For
$S_\Lambda=\{\tau:w_\tau\in\Lambda\}$ one has
\[
                    \mathcal D_p(S_\Lambda)=0.
\]
For $w\in\Lambda$, the set
\[
 \{\tau\in\Phi_a:w_\tau=w\text{ or }w_\tau=\bar w\}
\]
is one cycle under $[-p]^{o_0}$.  Its length
$\nu=o/o_0$ is even and divisible by $m$, and exactly $\nu/2$
of its members induce $w$.
Put $P=p^{o_0}$.  The residue cardinality at $w$ is
$Q=p^o=P^\nu$.
After conjugating the embeddings inducing $\bar w$, the
successive maps $\iota_s:\mathcal O_{E,w}\longrightarrow R$
into the coefficient valuation ring satisfy
\[
                 \iota_{s+1}(z)\equiv\iota_s(z)^P\pmod p.
\]
In particular the arithmetic Frobenius cycle needed for the
exceptional edge operator is realized on the field.
\end{checkpointproposition}

\begin{proof}
The prime is odd and coprime to $q_1d$.  Since
$p\not\equiv\pm1\pmod {2^h}$, both $v_2(p-1)$ and
$v_2(p+1)$ are smaller than $h$.
If $o$ were odd, lifting the exponent in
$(-p)^o\equiv1\pmod {2^{22h}}$ would give
$22h\le v_2(p+1)<h$, a contradiction.
For even $o$, the same formula gives
\[
 22h\le v_2(p-1)+v_2(p+1)+v_2(o)-1.
\]
Thus $v_2(o)\ge20h+3\ge h$, and $m\mid o$.

The fields $K$ and $\mathbb Q(\zeta_{q_1})$ are linearly
disjoint in the fixed construction.  Arithmetic Frobenius
at $p$ acts by conjugation on $K$ and by $p$ on roots of unity.
Complex conjugation acts by conjugation on $K$ and by $-1$
on roots of unity.  It follows that even powers of $[-p]$
fix an induced prime and odd powers send it to its conjugate.
If a prime equalled its conjugate, complex conjugation would
be an odd power of arithmetic Frobenius.  This would give
$(-p)^j\equiv1\pmod {q_1}$ for an odd $j$, contrary to
the even order $o$.  The decomposition-group calculation
also gives residue degree $\operatorname{lcm}(2,o)=o$.

Two embeddings induce the same prime or conjugate primes
exactly when they differ by a power of $[-p]$.
Starting in $\Phi_a$, the powers which return to $\Phi_a$
are precisely the multiples of $o_0$.  Their cycle therefore
has length $\nu=o/o_0$.  As $o_0$ is odd, $m\mid\nu$,
and each successive step interchanges the two induced primes.
The cycle contains each prime equally often.  In particular,
the set of induced primes is closed under conjugation; choosing
one member of each pair gives $\Lambda$.

If a collision started outside $S_\Lambda$, its induced prime
would be the unmarked member of its pair.  Its odd-exponent
partner would induce the marked member, and hence would lie
in $S_\Lambda$.  This is impossible.

Number the cycle by $\tau_s=[-p]^{o_0s}\tau_0$, beginning
at a member inducing $w$.  Use $\tau_s$ at even $s$ and
$\tau_s\circ\mathrm{conj}$ at odd $s$ to define $\iota_s$.
The step between these maps is the $o_0$-th power of
arithmetic Frobenius after the conjugations cancel.
Since $E_w/\mathbb Q_p$ is unramified, $p$ is a uniformizer
at $w$, and reduction of arithmetic Frobenius gives the displayed
congruence on global integers. It extends to the localization
$(\mathcal O_E)_w$ because the denominators map to units. For
$z\in\mathcal O_{E,w}$ choose an element of $(\mathcal O_E)_w$ with
the same residue modulo $p$ in the completion. Its images under
both integral embeddings agree modulo $pR$ with the corresponding
images of $z$, giving the required congruence in $R/pR$.
\proofcode{}{\rangeref{New/UpperBound/Divisibility/MarkedPrimes}{L140-L312}{MarkedPrimes},
\rangeref{New/UpperBound/Divisibility/MarkOperator}{L213-L333}{MarkOperator}}
\end{proof}

\begin{checkpointproposition}[The scaled Hecke matrix on the source lattice]
\label{local20-edge-matrix}
Let $p$ be exceptional, $w\in\Lambda$, $r=r_p$, and
\[
 A_w=a\#\{\tau\in\Phi_a:w_\tau=w\}=a\nu/2,
 \qquad Y_w=p^{A_w}T_{w,r}.
\]
Then $Y_w\mathcal M_p\subseteq\mathcal M_p$ for the original
integral source lattice.
More explicitly, let $X$ be its class set, let
$W=\mathcal O_{E,w}$, $K_w=\mathrm{GL}_k(W)$, and put
\[
 D=\operatorname{diag}(pI_r,I_{k-r}),\qquad
 \mathcal P=K_w\cap DK_wD^{-1}.
\]
Choose class representatives integral above $p$.
For an edge $e=(x,\beta\mathcal P)$ into $x$, write its
rational part $\gamma_e$ and its origin $x_e$ so that
\[
                 \gamma_e^{-1}=G_eD^{-1}\beta^{-1},
                 \qquad G_e\in K_w.
\]
The map
\[
                e\longmapsto(x_e,G_e^{-\mathsf t}\mathcal P)
\]
is a bijection of $X\times K_w/\mathcal P$.

Let $\rho_{\rm cyc}$ be the tensor product of the degree-$a$
symmetric-power representations of $G$ in the even embeddings
$\iota_s$, and of $G^{-\mathsf t}$ in the odd embeddings.
For a monomial $\alpha$ put
\[
 d(\alpha)=
   \sum_{s\ {\rm even}}\sum_{i\ge r}\alpha_{i,s}
    +\sum_{s\ {\rm odd}}\sum_{i<r}\alpha_{i,s}.
\]
In the original monomial evaluation coordinates, the contribution
from $x_e$ to $x$ is
\begin{equation}
 U_e\otimes
 \left[\rho_{\rm cyc}(G_e)
       \operatorname{diag}_{\alpha}(p^{d(\alpha)})
       \rho_{\rm cyc}(\beta^{-1})\right]^{\mathsf t},
 \qquad U_e\in\mathrm{GL}_H(R),
 \label{local20-actual-matrix}
\end{equation}
where $H$ indexes the Weyl factors outside the cycle.
\end{checkpointproposition}

\begin{proof}
The source level is free by the argument preceding
\eqref{short37-source}.  Evaluation at class representatives
therefore identifies $\mathcal M_p$ with $\prod_{x\in X}R^I$
in the transported original Weyl bases.
At $w$, right cosets in $K_wDK_w$ are $\beta D K_w$,
indexed by $\beta\mathcal P$.  Replacing the $w$-component
of the class representative by $\beta D$, and its conjugate
component by the inverse transpose, gives a point
$\gamma_e g_{x_e}k_e$.  Integrality of $g_{x_e}$ and $k_e$
at $w$ gives $\gamma_e^{-1}\beta D=G_e\in K_w$.

Suppose two edges have the same origin and the same displayed
origin coset.  Then
$G_e^{\mathsf t}G_{e'}^{-\mathsf t}\in\mathcal P$.
The definition of $\mathcal P$ gives
$DG_e^{-1}G_{e'}D^{-1}\in K_w$ by inverse transposition.
Thus $\gamma_e\gamma_{e'}^{-1}$ is integral at $w$ and
$\bar w$; away from that pair, the edge decompositions show
that it carries the representative of one terminus to the
other modulo the original level.  The termini coincide,
and freeness forces $\gamma_e\gamma_{e'}^{-1}=1$.
The same displayed factorization now gives
$\beta^{-1}\beta'\in\mathcal P$, so the edges agree.
Injectivity between the finite sets of equal cardinality
proves bijectivity.  This is the two-sided coset coverage
used in the finite-dimensional argument.

At a cycle embedding the initial highest weight consists of
one row of length $a$.  Its integral Schur basis is the
monomial evaluation basis, whose matrix is the transpose
of the symmetric-power matrix on polynomials.
On an even letter, unitarity and the displayed inverse of
$\gamma_e$ show that multiplying the variable action by
$p$ replaces $D^{-1}$ with $pD^{-1}$: the deep coordinates
are $i\ge r$.  On an odd letter, the variable action is
the inverse transpose and the diagonal is $D$: the deep
coordinates are $i<r$.  Taking symmetric powers and then
the tensor product multiplies the whole action by
$p^{a\nu/2}=p^{A_w}$ and gives the bracket in
\eqref{local20-actual-matrix}.
At every other prime above $p$, the rational part is integral
invertible.  All remaining nonzero-degree Weyl factors
therefore give the matrix $U_e\in\mathrm{GL}_H(R)$.
Summing the contributions is exactly the original Hecke
double-coset sum.  Every matrix in the sum is integral,
which proves the asserted lattice preservation.
\proofcode{}{\rangeref{New/UpperBound/Divisibility/HeckeEdges}{L290-L478}{HeckeEdges},
\rangeref{New/UpperBound/Divisibility/HeckeEdges}{L512-L694}{HeckeEdges},
\rangeref{New/UpperBound/Divisibility/HeckeEdges}{L769-L868}{HeckeEdges}}
\end{proof}

\paragraph{Elementary divisors of the edge matrix.}
For a finite free module $M$ of rank $d_X$ over a valuation ring
$R\subset\mathbb C_p$, normalized by $v(p)=1$, and an integral
endomorphism $T$, define
\[
 \delta_j(T)=\min v\bigl(\text{maximal minors of }[T\mid p^jI]\bigr).
\]
This is a determinant valuation, defined over nondiscrete valuation
rings as well.  A nonzero minimizing minor gives a full sublattice
of $TM+p^jM$ whose determinant has this valuation.

\begin{checkpointlemma}[An approximate inverse with few extra directions]
\label{local20-near-inverse}
Let $Q:R^{d_X}\to R^n$ have a left inverse $R_0$, let
$A:R^n\to R^{d_X}$ and $B:R^{d_X}\to R^n$ be integral,
and let $\eta,u\in R\setminus\{0\}$ with $u\in\eta\mathfrak m_R$.
Suppose
\[
 AB\equiv\eta I\pmod u,
 \qquad Q(R^{d_X}),B(R^{d_X})\subseteq C\subseteq R^n,
\]
where $C$ is an $R$-submodule.  Suppose a residue subspace
$S\subseteq(R/\mathfrak m_R)^n$ satisfies
\[
     uh\in C\ \Longrightarrow\ \bar h\in S,
 \qquad \dim S\le d_X+t.
\]
Then there are at most $t$ vectors $z_i\in R^{d_X}$ such that
\[
                \eta R^{d_X}\subseteq AQ(R^{d_X})+\sum_iRz_i.
\]
In particular, if $\eta=p^c$ with $c\ge0$ an integer, then
\[
 \delta_j(AQ)\le d_X\min(j,c)+t(j-c)_+\le cd_X+jt
                         \qquad(j\ge0).
\]
\end{checkpointlemma}

\begin{proof}
Project $B$ to the direct summand $\ker R_0$ by
$B'=(1-QR_0)B$.  Smith reduction of this finite matrix over
the valuation ring gives generators $t_i u_i$, with the
nonzero $u_i$ part of a basis of $\ker R_0$.
Let $J=\{i:0\ne t_i\mid u\}$.  For $i\in J$,
$uu_i\in C$, because $t_iu_i\in C$.
Also $uQ(R^{d_X})\subset C$.
The residue classes of the columns of $Q$ together with
the $u_i$, $i\in J$, are independent: apply the reduction
of $R_0$ first, and then use the basis of its kernel.
They all belong to $S$.  Hence $|J|\le t$.

If $i\notin J$, then $u\mid t_i$ (including $t_i=0$),
since divisibility in a valuation ring is total.  Thus
\[
 B(R^{d_X})\subseteq Q(R^{d_X})+
                \sum_{i\in J}Rt_i u_i+uR^n.
\]
Apply $A$ and the congruence for $AB$.
With $G=AQ(R^{d_X})+\sum_{i\in J}RAt_i u_i$ this gives
$\eta R^{d_X}\subseteq G+uR^{d_X}$.
The image of $\eta R^{d_X}$ in $R^{d_X}/G$ is finitely generated
and equals a multiple of itself by an element of
$\mathfrak m_R$.  Nakayama's lemma makes it zero.

In Smith coordinates for $AQ$, project onto the coordinates whose
diagonal entries lie in $p^c\mathfrak m_R$, including the zero entries.
If there were more than $t$ of them, a nonzero row over the fraction
field would kill all the projected $z_i$. Divide the row by an entry
of largest absolute value. Its image on the projected free module
is now $R$, so the inclusion just proved would give
$p^cR\subseteq p^c\mathfrak m_R$. Thus at most $t$ Smith valuations
exceed $c$. In Smith coordinates $\delta_j(AQ)$ is the sum of the
Smith valuations truncated at $j$, since a minimizing minor may
choose the diagonal entry or $p^j$ in each row. This gives the bound.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem}{L64-L226}{ElementaryDivisorTheorem},
\src{New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem}{232}{colengthDvd_mul_mul_of_smul_top_le}.
The formal proof bounds the determinant by adjoining the extra columns.
Counting the exceptional Smith valuations gives the truncated bound}
\end{proof}

\paragraph{The depth estimate by finite interpolation.}
The next calculation supplies the determinant losses at both
ends of the edge factorization.  It is independent of the
construction of the approximate inverse.

\begin{checkpointlemma}[A weighted interpolation bound for multiple zeros]
\label{local20-fat-points}
Let $F$ be a field, let $z^{(1)},\ldots,z^{(q)}\in F^d$
be distinct, and choose positive integers $\kappa_1,\ldots,\kappa_d$
with $q=\prod_i\kappa_i$.
Give $X^\alpha$ the weight $\sum_i\alpha_i/\kappa_i$.
Suppose, for every $i$, there is a polynomial $G_i$ all of
whose monomials have weight strictly less than one and such that
\[
       (z_i^{(u)})^{\kappa_i}=G_i(z^{(u)})
                         \quad(1\le u\le q).
\]
If a nonzero polynomial vanishes to order at least $t$ at
every $z^{(u)}$, it has a monomial of weight at least $t$.
Vanishing to order $t$ means membership in the $t$-th power
of the corresponding maximal ideal; no characteristic-zero
interpretation of derivatives is needed.
\end{checkpointlemma}

\begin{proof}
Write \(B_i=X_i^{\kappa_i}-G_i\). The products \(X^rB^a\) with
\(0\le r_i<\kappa_i\) and \(a\in\mathbb N^d\) form a basis of
\(F[X]\). Indeed, their leading monomials for the given weight are
\(X^{r+\kappa a}\), with \((\kappa a)_i=\kappa_i a_i\). Each occurs
once, and all remaining terms have strictly smaller weight. Induction
on the weight, after clearing its fixed denominator, gives spanning
and independence.

For \(I=(B_1,\ldots,B_d)\), the products with \(|a|\ge t\) form a
basis of \(I^t\), by multiplying this basis by the generators of
\(I^t\). In particular \(\dim_F F[X]/I=\prod_i\kappa_i=q\).
Evaluation at the \(q\) points is onto \(F^q\) by the Chinese
remainder theorem, so \(I\) is the product of their maximal ideals.
Their powers are pairwise comaximal. Hence vanishing to order \(t\)
at every point is equivalent to membership in \(I^t\).
A nonzero element of that ideal has a surviving leading monomial
of weight at least \(t\), as required.
\proofcode{}{\src{Lib/General/Algebra/MultivariatePolynomials}{186}{New.exists_le_weight_of_mem_vanishingIdeal_pow},
\rangeref{New/UpperBound/ElementaryDivisors/Depth}{L612-L654}{Depth}.
Lean counts truncated jets. The triangular basis computes all ideal powers at once}
\end{proof}

\begin{checkpointtheorem}[The total depth of a Frobenius-cycle representation]
\label{local20-depth-count}
Let $\nu>0$ be even and let a Frobenius cycle over a residue
field $K$ of characteristic $p$ have multiplier $P$ and
residue cardinality $Q=P^\nu$.
Let $V$ be the forms of degree $a$ in each of $\nu$ letters,
with $k$ variables in each letter, and let $0<2r\le k$.
The variable $X_{b,s}$ is deep if $s$ is even and $b\ge r$,
or if $s$ is odd and $b<r$.
Let $V_t$ be the subspace of forms whose translates by
$\mathrm{GL}_k(\mathcal O_{E,w})$ have only monomials of
total deep degree at least $t$.
Then, for every integer $T\ge1$,
\begin{equation}
 \sum_{t=1}^{T}\dim_K V_t
 \le \nu a\left(P^{-2r}+\frac{r^2}{kP}\right)
          \binom{a+k-1}{k-1}^{\nu}.
 \label{local20-depth-sum}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Give a deep variable with $b<2r$ the cost $P^{-1}$ and
a deep variable with $b\ge2r$ the cost $P^{-2r}$;
give the shallow variables cost zero.
We first prove that every nonzero $F\in V_t$ has a monomial
of cost at least $t$.

Regard the shallow variables as algebraically independent
scalars, and let $K'$ be their rational-function field over
$K$.  This preserves a nonzero $F$ as a polynomial in the
deep variables.  Consider matrices $A$ supported in the
upper right block with precisely the permitted positions
\[
 (b,b+r)\quad(0\le b<r),
 \qquad (b,j)\quad(0\le b<r, 2r\le j<k).
\]
Their entries range independently over the residue field
$\mathbf F_Q$ of $\mathcal O_{E,w}$; lift each entry to
$\mathcal O_{E,w}$ when applying the group action.
Since $A^2=0$, the action of $(1+A)^{-1}$ fixes the shallow
variables and translates the deep variables.  Its translation
point has coordinates
\[
 z_{j,s}(A)=\sum_{b<r}\iota_s(A_{bj})X_{b,s}
                          \quad(s\text{ even},\ j\ge r),
\]
\[
 z_{b,s}(A)=-\sum_{j\ge r}\iota_s(A_{bj})X_{j,s}
                          \quad(s\text{ odd},\ b<r),
\]
with zero entries at the nonpermitted positions understood.
The two signs are the ordinary and inverse-transpose actions
on successive letters.  By the definition of $V_t$, the
specialized polynomial vanishes to order at least $t$ at
every one of these points.

Write $\kappa_{b,s}=P$ or $P^{2r}$ according to the two
kinds of deep variable.  We claim that the points are
distinct and that each $z_{b,s}(A)^{\kappa_{b,s}}$ is a
polynomial of cost less than one in their coordinates,
with coefficients in $K'$ independent of $A$.

Fix a letter $i$ and a high column $j\ge2r$.
For $u=0,\ldots,r-1$, choose
$J_u\in\{2u,2u+1\}$ so that $i-J_u$ is even.
Frobenius gives
\[
 z_{j,i-J_u}(A)^{P^{J_u}}
       =\sum_{b<r}X_{b,i-J_u}^{P^{J_u}}\iota_i(A_{bj}).
\]
The coefficient matrix
$\bigl(X_{b,i-J_u}^{P^{J_u}}\bigr)_{u,b}$ is invertible
over $K'$.  Indeed the $J_u$ are distinct; in its determinant
expansion each term records, for each column $b$, both the
letter and the exponent assigned to it.  Distinct permutations
give distinct monomials, even if a letter repeats modulo
$\nu$, so the determinant is nonzero.
Since $J_u<2r$, every read on the left has cost
$P^{J_u-2r}<1$.  Thus all $\iota_i(A_{bj})$, $j\ge2r$,
are linear combinations of coordinate powers of cost less
than one.

The matched entry $\iota_i(A_{b,b+r})$ is then recovered
from $z_{b+r,i}(A)$ if $i$ is even.  If $i$ is odd, recover
it from $z_{b,i}(A)$ after subtracting the high-column terms.
The remaining shallow coefficient is a nonzero variable,
hence invertible in $K'$.  These additional reads have cost
$P^{-1}<1$.
This recovers every parameter of $A$ in every embedding;
in particular the points are distinct.

Finally, raising a displayed coordinate formula to
$\kappa_{b,s}=P^e$ replaces the embedded entries by those
at $s+e$.  Substituting the recovery formulas just proved
expresses the result as a polynomial of cost less than one.
There are $Q^{r(k-2r+1)}$ parameter choices.  There are
$\nu r$ deep variables of order $P$ and
$\nu(k-2r)/2$ of order $P^{2r}$, so
\[
 \prod_{(b,s)\ {\rm deep}}\kappa_{b,s}
   =P^{\nu r(k-2r+1)}=Q^{r(k-2r+1)}.
\]
Lemma~\ref{local20-fat-points} proves the claimed costly
monomial.  Returning from $K'$ to $K$ preserves its cost,
because only shallow variables entered the coefficient field.

It follows that the projection from $V_t$ to the coefficients
of monomials of cost at least $t$ is injective.  Sum these
dimension bounds over $t\ge1$.  A monomial of cost $c$ is
counted at most $\lfloor c\rfloor\le c$ times.
Over all monomials of degree $a$ in each letter, symmetry
makes the mean exponent of each variable equal to $a/k$.
Their mean cost is consequently
\[
 \frac ak\left(\frac{\nu r}{P}
          +\frac{\nu(k-2r)}{2P^{2r}}\right)
 \le\nu a\left(P^{-2r}+\frac{r^2}{kP}\right),
\]
where $r\ge1$ was used in the last inequality.
Multiplying by $\dim V=\binom{a+k-1}{k-1}^{\nu}$ proves
\eqref{local20-depth-sum}.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/Depth}{L246-L665}{Depth},
\rangeref{New/UpperBound/ElementaryDivisors/Depth}{L687-L796}{Depth}}
\end{proof}

\begin{checkpointcorollary}[The integral determinant losses at both ends]
\label{local20-depth-factors}
In the edge construction of Proposition~\ref{local20-edge-matrix},
choose $\varpi\in R$ with $\varpi^2=p$, and let
$D_{\varpi}=\operatorname{diag}_{\alpha}(\varpi^{d(\alpha)})$.
Form either stack of matrices $D_{\varpi}\rho_{\rm cyc}(g_e)$,
with the untouched factors included, using
$g_e=G_e^{\mathsf t}$ at origins or $g_e=\beta^{-1}$ at termini of the edges.
Each stack has a factorization $Q_iD_i$, with $Q_i$ admitting
an integral left inverse and $D_i$ square of full rank.
Moreover, for one integer $e_0\ge0$,
\[
 \det D_1\det D_2\mid p^{e_0},
 \qquad e_0\le c_{\rm div}D_X,
 \quad c_{\rm div}=\nu a\left(P^{-2r}+\frac{r^2}{kP}\right).
\]
These factorizations use the original source lattices.
\end{checkpointcorollary}

\begin{proof}
Finite Smith reduction over a valuation ring factors a full
column-rank matrix as a primitive matrix with an integral
left inverse times a square full-rank matrix.  Apply this to
each stack.  Full column rank follows from the coset coverage
in Proposition~\ref{local20-edge-matrix} and invertibility
of $\rho_{\rm cyc}(g)$ over $R$ before the depth scaling.

For $h\in\mathcal P$, the matrix
$D_{\varpi}\rho_{\rm cyc}(h)D_{\varpi}^{-1}$ and its
inverse are integral.  At the variable level an entry which
would lower depth has the factor $p=\varpi^2$ from the
upper right block of $h$; the inverse-transpose action on
odd letters has the corresponding opposite block.
Taking symmetric powers preserves this integrality.
Thus divisibility of the stack implies the same divisibility
in every frame, by its parahoric-coset coverage.

Write the Smith valuations of one stack in the normalization
$v_{\varpi}(\varpi)=1$ as $\lambda_i\ge0$.
They are at most $M=\nu a$: after adjoining the identity
frame, every input coefficient is multiplied by a power
of $\varpi$ of exponent at most $M$.
For an integer $d\ge0$, the reductions of input vectors
whose stack values have valuation strictly greater than $d$
form a space of dimension $\#\{i:\lambda_i>d\}$.
Such a reduction belongs, in every class and every untouched
coefficient, to $V_{d+1}$: every coefficient of depth at most
$d$ vanishes modulo the maximal ideal in every frame.
The values $\lambda_i$ need not be integers.  What is used is
the valid inequality
\[
 \sum_i\lambda_i\le
       \sum_{d=0}^{M-1}\#\{i:\lambda_i>d\},
\]
since the right side counts $\lceil\lambda_i\rceil$ for each
$0\le\lambda_i\le M$.  Thus this argument does not assume that
$R$ is a discrete valuation ring.

Put $n_0=\binom{a+k-1}{k-1}^{\nu}$ and let $h_0$ be the
number of untouched coefficient indices.  Both stacks have
$D_X=|X|h_0n_0$ input coordinates.  Therefore
\[
 v_{\varpi}(\det D_i)
   =\sum_j\lambda_j
   \le |X|h_0\sum_{d=0}^{M-1}\dim V_{d+1}
   =e_0.
\]
The number $e_0$ on the right is an integer and is the same
for the two stacks.  Since $v_p=v_{\varpi}/2$, their
determinants have product valuation at most $e_0$, giving
the divisibility by $p^{e_0}$ over the valuation ring.
Theorem~\ref{local20-depth-count} gives
$e_0\le c_{\rm div}D_X$.
No rounding upwards of $c_{\rm div}D_X$ is needed: the
integer is obtained from the sum of residue-space dimensions.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem}{L250-L476}{ElementaryDivisorTheorem}}
\end{proof}

\begin{checkpointlemma}[The quantitative hypotheses for the edge construction]
\label{local20-large-degree}
Put $\nu=2\ell$, $Q=P^\nu$, and
\[
 c_0=k^2\log_p Q,\qquad
 c_{\rm prec}=5\nu c_0,\qquad
 c_{\rm inv}=2\nu c_0 .
\]
Here $\log_p Q=o_0\nu$ is an integer.
Suppose $P\ge5$, $r\ge1$, $2r\le k$, $0<\theta\le1$, and
\[
       a^4\le Q,\qquad
       (\nu k\log Q/\theta)^5P^{3r}\le a.
\]
Then the following precise inequalities hold:
\[
 \begin{gathered}
  1<a<Q,\qquad
  \nu k(\ell+2)a+a+k<P^\ell,\\
  24\nu k^2c_{\rm prec}P^{2r}\le\theta a,\qquad
  c_0P^{2r}\le a,\qquad c_{\rm inv}\le2c_{\rm div}.
 \end{gathered}
\]
The threshold $u=\varpi^{c_{\rm prec}-1}$, with
$\varpi^2=p$, satisfies $u\in p^{c_{\rm inv}}\mathfrak m_R$.
\end{checkpointlemma}

\begin{proof}
Write $L=\log Q$ and $v=\nu kL$.
Since $Q\ge5$ and $\theta\le1$, the degree assumption gives
$a\ge(\nu k)^5$.  Both $\nu,k$ are at least two.
Consequently $Q\ge a^4\ge2^{40}$, so $L>27$.
We have $\ell+2\le\nu k$ and
$a\ge(\nu k)^2+2$.  Since $k<a$,
\[
 \nu k(\ell+2)a+a+k
 <((\nu k)^2+2)a\le a^2\le P^\ell.
\]
Also $1<a<a^4\le Q$.

The inequality $\log p>\tfrac23$ gives
\[
 c_0\le\tfrac32 k^2L,\qquad
 c_{\rm prec}\le\tfrac{15}2kv.
\]
The degree assumption, multiplied by $\theta^5$, implies
$v^5P^{3r}\le\theta a$.
Since $v\ge27\nu k$ and $\nu,k\ge2$, one has
$180\nu k^3\le v^4$.  Hence
\[
 24\nu k^2c_{\rm prec}P^{2r}
 \le180\nu k^3vP^{2r}
 \le v^5P^{3r}\le\theta a .
\]
Similarly $c_0\le v^2$, and therefore
$c_0P^{2r}\le v^5P^{3r}\le a$.
This gives
$\nu c_0\le\nu aP^{-2r}\le c_{\rm div}$.

Finally $\nu c_0\ge2$, so
$c_{\rm prec}-1=5\nu c_0-1\ge4\nu c_0+1
=2c_{\rm inv}+1$.
Thus $\varpi^{c_{\rm prec}-1}$ is divisible by
$p^{c_{\rm inv}}\varpi$; since $\varpi\in\mathfrak m_R$,
this is the claimed strict valuation inequality.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem}{L382-L607}{ElementaryDivisorTheorem}}
\end{proof}

\begin{checkpointcorollary}[What suffices for the exact exceptional constant]
\label{local20-exact-criterion}
For the cycle in Proposition~\ref{local20-cycle}, put
\[
 c_{\rm div}=\nu a\left(P^{-2r_p}+\frac{r_p^2}{kP}\right),
 \qquad \theta=\frac1{m^2f}.
\]
Suppose the matrix in \eqref{local20-actual-matrix}
has an integral pairing factorization
\[
         Y_w B_0=D_2^{\mathsf t}(AQ)D_1
\]
with $D_1,D_2$ of full rank,
\[
 \det D_1\det D_2\mid p^{e_0},\qquad
 e_0\in\mathbb Z_{\ge0},\qquad e_0\le c_{\rm div}D_X,
\]
and with the hypotheses of Lemma~\ref{local20-near-inverse}
holding for $\eta=p^c$, $c\le2c_{\rm div}$, and a residue
space of dimension at most $(1+\theta)D_X$.
Then, for every integer $j\ge0$,
\[
 \delta_j(Y_w)\le
       \left(\frac{12A_w}{mp}+\frac j{m^2f}\right)D_X.
\]
More precisely, there is an integer $e\ge0$ at most the displayed
right side such that
\[
 \operatorname{ColengthDvd}(\mathcal M_p,Y_w\mathcal M_p+
                                  p^j\mathcal M_p,p^e).
\]
The endpoint determinant bounds in this criterion are proved in
Corollary~\ref{local20-depth-factors}.  The integral average and
residue condition are supplied by
Theorem~\ref{average20-edge-condition}; their assembly on the
source lattice is proved below.
\end{checkpointcorollary}

\begin{proof}
For integral square matrices $D,D'$ of full rank,
\[
 \delta_j(D'TD)\le\delta_j(T)+v(\det D)+v(\det D').
\]
For right multiplication, use Smith bases for $D$ and multiply
the selected columns of a minimizing minor by their diagonal
entries; the cost is at most $v(\det D)$.  Left multiplication
multiplies a selected determinant by $\det D'$ and sends its
congruence columns into $p^jR^{D_X}$.
The inclusion $Y_wB_0M\subseteq Y_wM$ and the preceding lemma
therefore give an integer colength exponent
$e=e_0+cD_X+j|J|$, where $|J|\le\theta D_X$ is the number
of additional directions in that lemma.  Hence
$e\le(3c_{\rm div}+\theta j)D_X$, and the same bound holds
for $\delta_j(Y_w)$.

The source scales give $k\ge mr_p^2$.
Since $P\ge p$, $p^{r_p}\ge m$, and $r_p\ge1$,
\[
 P^{-2r_p}\le\frac1{mp},\qquad
 \frac{r_p^2}{kP}\le\frac1{mp}.
\]
As $A_w=a\nu/2$, this gives
$3c_{\rm div}\le6\nu a/(mp)=12A_w/(mp)$.
The large-degree conditions imposed in the formal finite-field
construction are explicitly
\[
 0<2r_p\le k,\quad 0<\theta\le1,\quad a^4\le Q,
 \quad(\nu k\log Q/\theta)^5P^{3r_p}\le a.
\]
Lemma~\ref{local20-large-degree} verifies the precise numerical
requirements of that construction.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem}{L1040-L1214}{ElementaryDivisorTheorem},
\rangeref{New/UpperBound/Divisibility/MarkOperator}{L50-L151}{MarkOperator}}
\end{proof}

\begin{checkpointtheorem}[The exceptional-prime estimate on the source lattice]
\label{local20-exceptional-proved}
For every exceptional prime $p<x_1$, every marked
$w\in\Lambda$, and every integer $j\ge0$, the original
scaled operator $Y_w=p^{A_w}T_{w,r_p}$ preserves
$\mathcal M_p$ and admits an integer $e\ge0$ such that
\[
 e\le\left(\frac{12A_w}{mp}+\frac{j}{m^2f}\right)D_X,
 \qquad
 \operatorname{ColengthDvd}
   (\mathcal M_p,Y_w\mathcal M_p+p^j\mathcal M_p,p^e).
\]
This holds for all sufficiently large data in
\S\ref{data-existence-human}, uniformly in $p,w,j$ and
the allowed twists.  More generally, for any fixed tuple
the exact sufficient size conditions are
\[
 k\ge mr_p^2,\quad 2r_p\le k,\quad
 a^4\le P^\nu,\quad
       (\nu k m^2f\log(P^\nu))^5P^{3r_p}\le a,
 \qquad P=p^{o_0},\quad \nu=o/o_0 .
\]
Thus this proves the original
\eqref{short37-exceptional-input}, including its integer
exponent and the coefficient $12$.
\end{checkpointtheorem}

\begin{proof}
Let $n_0=\binom{a+k-1}{k-1}^{\nu}$, and write
$h_0=|H|$, so $D_X=|X|h_0n_0$.
Keep the original vertex and edge coordinates of
Proposition~\ref{local20-edge-matrix}.
Use the integral diagonal weights $b,b'$ of
Lemma~\ref{average20-multinomial}, with degree $a$
and $\nu$ letters.  On the cycle put
$B_{\rm cyc}=\operatorname{diag}(b)$; it is integral,
and $B_{\rm cyc}B'_{\rm cyc}=p^{\nu c_0}I$.
Let $B_0$ be this same diagonal matrix at every vertex
and every untouched coefficient.  We do not invert $B_0$
as an integral change of basis.

Put $\Delta=\operatorname{diag}(\varpi^{d(\alpha)})$
with $\varpi^2=p$, and form the two edge stacks
\[
 F_1(v)_e=(1_H\otimes\Delta\rho(G_e^{\mathsf t}))v_{x_e},
 \qquad
 F_2(v)_e=(1_H\otimes\Delta\rho(\beta_e^{-1}))v_x.
\]
Let $\mathcal U$ be block diagonal with block
$U_e\otimes1$, and let $\mathcal B,\mathcal B'$
be the edgewise copies of $1_H\otimes B_{\rm cyc}$
and $1_H\otimes B'_{\rm cyc}$.
The exact adjoint identity
$\rho(G)^{\mathsf t}B_{\rm cyc}
       =B_{\rm cyc}\rho(G^{\mathsf t})$
and the diagonal commutation with $\Delta$ give
\begin{equation}
               Y_wB_0=F_2^{\mathsf t}\mathcal U
                                      \mathcal B F_1 .
 \label{local20-final-edge-factorization}
\end{equation}
Indeed its block on an edge is
$U_e\otimes\rho(\beta_e^{-1})^{\mathsf t}
 \Delta^2\rho(G_e)^{\mathsf t}B_{\rm cyc}$,
which is precisely \eqref{local20-actual-matrix}
multiplied on the right by $B_0$.
This checks the transpose and the inverse at both ends.

By Corollary~\ref{local20-depth-factors}, write
$F_i=Q_iD_i$ with integral left inverses $R_iQ_i=1$
and one integer $e_0\le c_{\rm div}D_X$ satisfying
$\det D_1\det D_2\mid p^{e_0}$.
Every value of every column of $Q_i$ belongs to the
halfway all-edge module $\mathcal M$ in
\eqref{average20-all-edges}.
To see this explicitly, clear the finitely many
denominators of its preimage in $D_i^{-1}R^{D_X}$
by a power of $\varpi$.
The resulting integral vertex form is divisible by
that power in every frame, by the two coset-covering
bijectivities.  At any chosen edge it is exactly the
definition of $\mathcal M$.

Apply Theorem~\ref{average20-edge-condition} with
\[
 \theta=(m^2f)^{-1},\quad c_{\rm prec}=5\nu c_0,
 \quad c_{\rm inv}=2\nu c_0,\quad
 u=\varpi^{c_{\rm prec}-1}.
\]
Write $\mathcal{Av}$ for the edgewise average, acting
separately on each untouched coefficient.
Define the two integral rectangular maps
\[
 A=Q_2^{\mathsf t}\mathcal U\mathcal B,\qquad
 B=\mathcal U^{-1}\mathcal{Av}\mathcal B'R_2^{\mathsf t}.
\]
The pairing congruence of that theorem, applied to
the columns of $Q_2$, gives
\[
 AB\equiv p^{\nu c_0}Q_2^{\mathsf t}
          \mathcal B\mathcal B'R_2^{\mathsf t}
     =p^{2\nu c_0}I\pmod{\varpi^{c_{\rm prec}}}.
\]
The matrices on the untouched factors commute with
the cyclic matrices, which is why $\mathcal U$
cancels exactly here.

Let $\mathcal C$ and $\mathcal S$ be the direct sums
of the local condition $C$ and residue space $S$
over the edges and the $h_0$ coefficients.
Both $Q_1(R^{D_X})$ and $B(R^{D_X})$ lie in
$\mathcal C$: the first by the all-edge property,
the second by the image property of the average.
Also $uh\in\mathcal C$ implies $\bar h\in\mathcal S$.
The number of edges is
$|X|[K_w:\mathcal P]$, so
\[
 \begin{split}
 \dim\mathcal S
 &=|X|h_0[K_w:\mathcal P]\dim S\\
 &\le(1+\theta)|X|h_0n_0=(1+\theta)D_X.
 \end{split}
\]
Lemma~\ref{local20-large-degree} gives
$u\in p^{c_{\rm inv}}\mathfrak m_R$ and
$c_{\rm inv}\le2c_{\rm div}$.
All hypotheses of Lemma~\ref{local20-near-inverse}
therefore hold for $Q=Q_1$.

Equation~\eqref{local20-final-edge-factorization}
is now
$Y_wB_0=D_2^{\mathsf t}(AQ_1)D_1$.
Corollary~\ref{local20-exact-criterion} gives the
required integer
$e=e_0+c_{\rm inv}D_X+j|J|$,
where $|J|\le\theta D_X$.
The integral inclusion $Y_wB_0M\subseteq Y_wM$
keeps the bound on the original lattice.
No ceiling of a real determinant estimate has been used.

We finally verify uniform availability of the displayed
size conditions; this is the needed condition on the
field size, not a hypothesis about zeros.
The cycle construction gives $o_0\le r_p$,
$\nu\le f$, and $o_0\nu=o\ge m$.
For the data of \S\ref{data-existence-human},
$m\asymp\sqrt x$, $k\asymp x^5$, $f\le x^{13}$,
$r_p\le1+\log_2m=O(\log x)$, and
\[
 W=\log x_1,\qquad \log x\ll W\ll_{Q,d}(\log x)^2,\qquad \log b\asymp W^6.
\]
The bounds are independent of $p<x_1$.
Thus $k\ge mr_p^2$ and $2r_p\le k$ eventually.
Also
$\log(P^\nu)\ge m\log13>4\log a$ eventually,
so $a^4\le P^\nu$.
For the other size condition use
\[
 \nu k m^2f\log(P^\nu)
     \le r_p k m^2 f^3\log x_1,\qquad
 P^{3r_p}\le x_1^{3r_p^2}.
\]
The logarithm of their product in the stated
fifth-power expression is
$O(\log x+(\log x)^2W)=O(W^3)=o(\log b)$.
It is therefore at most $\log a$ for every sufficiently
large $x$, uniformly over every exceptional prime
and every marked cycle.  All finite row and character
choices are independent of these estimates.
This proves the promised quantifiers.
\proofcode{, formal context}{\rangeref{New/UpperBound/Divisibility/MarkOperator}{L50-L151}{MarkOperator},
\rangeref{New/UpperBound/Divisibility/LocalDivisibility}{L494}{LocalDivisibility}}
\end{proof}

\paragraph{The scalar in the marked Hecke identity.}
We next prove the transfer identity itself, including the
uniform power of $p$ paid when it is iterated.

\begin{checkpointlemma}[Balance at a marked pair]
\label{local20-mark-balance}
If $w$ belongs to a marked set above an exceptional prime,
no embedding inducing $w$ or $\bar w$ is a $b$-place.
The multisets of lift-character weights on those two sets
of embeddings agree.  Consequently the base-change value
$\chi_w$ of every lift character at a uniformizer of $w$
is a $p$-adic unit, and the determinant twists in a marked
neighbor contribute valuation zero.
\end{checkpointlemma}

\begin{proof}
A $b$-place has class $-1$ modulo $q_0$, whereas an $a$-place
has class $1$.  Every embedding inducing $w$ or $\bar w$
is on the $[-p]$-orbit of an $a$-place.
If one of them were a $b$-place, then the cyclic group
generated by $-p$ modulo $q_0$ would contain $-1$.
Its order $o_0$ is odd, while $-1$ has order two because
$q_0>2$.  This is impossible.

The underlying weight is therefore $a/x_1$ at every such
embedding.  The lift weight adds the same
$(j+\tfrac12)\operatorname{gap}$ at all embeddings.
Multiplication by $[-p]$ is a bijection between those
inducing $w$ and those inducing $\bar w$, proving equality
of the two weight multisets.  The $p$-adic avatar formula
for an algebraic character evaluates the uniformizer
valuation as the difference of the sums of its weights
on these two sets.  The difference is zero.
The last diagonal weight of a Weyl representation is
likewise a fixed affine function of the lift weight, so
its sums agree.  This proves the assertion about determinant
twists as well.
\proofcode{}{\rangeref{New/UpperBound/Divisibility/MarkedPrimes}{L343-L428}{MarkedPrimes},
\rangeref{New/UpperBound/Divisibility/ValuationAtNonSplitPrimes}{L414-L446}{ValuationAtNonSplitPrimes}}
\end{proof}

\begin{checkpointtheorem}[The marked Hecke polynomial passes through one lift]
\label{local20-hecke-transfer}
Let $w$ be marked, $q=Nw=z^2$, and let a lift
$\Theta_x$ go from rank $n$ to rank $n+d_0$.
Its datum is the original translated vacuum, with translation
$x$ occurring in a weak chain datum of level prime to $p$.
Write
\[
 \mathcal T_N(U)=
       \sum_{i=0}^N(-U)^i q^{\binom i2}T_{w,i}^{(N)} .
\]
Then $\Theta_x$ preserves the $w$-spherical subspaces, and
\begin{equation}
 \mathcal T_{n+d_0}(U)\Theta_x
  =R_w(U)\Theta_x\mathcal T_n(z^{d_0}U),\qquad
 R_w(U)=\prod_{j=0}^{d_0-1}
              (1-q^jz^n\chi_wU).
 \label{local20-hecke-polynomial}
\end{equation}
Every coefficient of $R_w$ is $p$-integral, its constant
term is one, and it is independent of $x$.
\end{checkpointtheorem}

\begin{proof}
We give the finite calculation, to specify both the
normalization and the conjugate place appearing before
the operator is moved across the lift.
Let $F=E_w$, let $W$ be its integer ring, and let its
residue field be $\mathbb F_q$.
For a subspace $U_0\subset\mathbb F_q^N$, choose an integral
matrix $\gamma_{U_0}$ with elementary divisors $p$ on
$U_0$ and one on a complement.  It has kernel $U_0$
after reduction and determinant valuation $\dim U_0$.
For any matrix $Y$ with $N$ columns,
\[
 Y\gamma_{U_0}^{-1}\text{ is integral}
 \quad\Longleftrightarrow\quad
 Y\text{ is integral and }U_0\subseteq\ker\bar Y.
\]
This follows first in a basis adapted to $U_0$, and then
by integral changes of basis.

If a vector space over $\mathbb F_q$ has dimension $d$,
counting its subspaces gives
\[
 \sum_{U_0}(-X)^{\dim U_0}q^{\binom{\dim U_0}{2}}
                         =\prod_{j=0}^{d-1}(1-q^jX).
\]
For completeness, if $g(d,i)$ counts the $i$-planes,
intersecting with a fixed hyperplane gives
$g(d,i)=g(d-1,i)+q^{d-i}g(d-1,i-1)$.
After the displayed weighting, this recurrence multiplies
the polynomial of dimension $d-1$ by $1-q^{d-1}X$.
Its initial value in dimension zero is one.

In the local Schr\"odinger realization the vacuum is the
indicator of integral matrices.  A target representative
$\gamma_{U_0}^{\mathsf t}$ acts by
\[
 \alpha^{\dim U_0}
       {\bf1}_{\,Y^{\mathsf t}\gamma_{U_0}^{-1}\ {\rm integral}},
\]
and a source representative $\gamma_{U_0}^{-1}$ acts by
\[
 \beta^{\dim U_0}
       {\bf1}_{\,Y\gamma_{U_0}^{-1}\ {\rm integral}}.
\]
Here $\alpha$ is the value of the target splitting character
at a uniformizer times $q^{n/2}$, and $\beta$ is the
corresponding source value times $q^{(n+d_0)/2}$.
These scalars follow directly from the determinant character
and the square root of the change in additive Haar measure
in the Weil action.  The chosen measures give the integral
matrix lattice volume one.  Thus neither a coset-count
denominator nor an additional volume scalar is present.

For integral $Y$ of residual rank $s$, the target Hecke
polynomial on the vacuum is the multiplier
$\prod_{j<n+d_0-s}(1-q^j\alpha U)$.
The source polynomial at the conjugate place is the
multiplier $\prod_{j<n-s}(1-q^j\beta V)$.
Both are zero off the integral matrices.  Splitting the
first product after $d_0$ factors proves the identity on
the vacuum with
$V=q^{d_0}\alpha\beta^{-1}U$.
It holds on every datum fixed by the local vacuum
projection, since all other factors of such a datum
are left untouched by this calculation.

The chain data have that projection property: $w,\bar w$
avoid the twist conductor and the chosen primes dividing
$MN$, and their allowed translations are integral there.
Both rank-twisted characters are unramified there for the
same reason.  Their rank twists cancel their respective
splitting characters, so
\[
        \alpha=z^n\chi_w,\qquad
        \beta=z^{n+d_0}\chi_w,\qquad
        q^{d_0}\alpha/\beta=z^{d_0}.
\]
The vacuum is fixed by both maximal compact subgroups.
Equivariance of the theta kernel therefore preserves
sphericity.  Apply the equivariant bilinear theta pairing
to the vacuum identity.  A source Hecke sum at $\bar w$
on the datum becomes the Hecke sum at $w$ on the input:
invariance replaces each representative by its inverse,
and these inverse cosets are precisely the cosets at $w$.
The Haar normalization of the compact subgroup is one,
so this passage introduces no scalar.  We obtain
\eqref{local20-hecke-polynomial}.

Finally Lemma~\ref{local20-mark-balance} gives
$\chi_w\in R^\times$.  Since $q,z$ are integers,
$R_w\in R[U]$ and $R_w(0)=1$.  Its displayed formula
depends on the stage and character but not on the
supported translation $x$.
\proofcode{}{\rangeref{Lib/Weil/Unramified/HeckeTransfer}{L166-L439}{HeckeTransfer},
\rangeref{Lib/Weil/Unramified/HeckeTransfer}{L488-L547}{HeckeTransfer},
\rangeref{New/UpperBound/Divisibility/ValuationAtNonSplitPrimes}{L372-L526}{ValuationAtNonSplitPrimes}}
\end{proof}

\begin{checkpointcorollary}[Exact integral transfer cost along the chain]
\label{local20-transfer-cost}
Let $d_0=t+1$ and $r=r_p\le t$.  For every $0\le i\le r$,
there are $p$-integral coefficients, independent of $x$,
such that
\[
 p^{frt}\Theta_xT_{w,i}^{(n)}
        =\sum_{i'=0}^{i}c_{ii'}T_{w,i'}^{(n+t+1)}\Theta_x.
\]
If $F_x^{(j)}$ is the first $j$ lifts, then
\[
 p^{jfrt}F_x^{(j)}T_{w,r}^{(k)}
       =\sum_{i=0}^r c_i^{(j)}
                      T_{w,i}^{(n_j)}F_x^{(j)}.
\]
For \(j\le m\) the exponent is at most \(rf(n_m+r)\)
(\(\operatorname{transferExponent}\) in Lean).
The same identities hold for the jointly invariant finite
sum defining the weak chain.
\end{checkpointcorollary}

\begin{proof}
Write $R_w(U)^{-1}=\sum_{h\ge0}b_hU^h$ formally.
Its coefficients lie in $R$, because $R_w(0)=1$.
Taking the coefficient of $U^i$ after multiplying
\eqref{local20-hecke-polynomial} by this inverse gives
\[
 z^{(t+1)i}q^{\binom i2}\Theta_xT_{w,i}
   =\sum_{i'=0}^i
      (-1)^{i+i'}b_{i-i'}q^{\binom{i'}2}
                          T_{w,i'}\Theta_x .
\]
Only $i'\le i$ occur and all coefficients on the right
are integral and independent of $x$.

Proposition~\ref{local20-cycle} gives
$q=p^{2h}$ with $2h\le f$.  The scalar on the left is
$p^{hi(t+i)}$.  Since $i\le r\le t$,
\[
         hi(t+i)\le2hrt\le frt .
\]
Multiply by the remaining integral power of $p$.
Iteration multiplies the triangular coefficient matrices,
so their entries remain integral and independent of $x$.
It also preserves sphericity, and proves the assertion
for $j$ stages.  Finally $jt\le n_m$ for $j\le m$, hence
$jfrt\le rf(n_m+r)$.
Independence of $x$ permits summing the same identity
against every coefficient of the weak chain datum.
\proofcode{}{\rangeref{New/UpperBound/Divisibility/ValuationAtNonSplitPrimes}{L528-L734}{ValuationAtNonSplitPrimes}}
\end{proof}

\begin{checkpointlemma}[Box charges at a marked neighbor]
\label{local20-neighbor-charge}
Let $J_w$ be any set of at most $r_p$ row indices at
each $w\in\Lambda$.  At embeddings inducing $w$, put
$\varepsilon_\tau(b)={\bf1}_{b\in J_w}$; at those
inducing $\bar w$, put
$\varepsilon_\tau(b)=-{\bf1}_{b\in J_w}$; elsewhere put zero.
For a box in a column of height $h$, assign charge one
precisely in either of the cases
\[
 \tau\mid w,\quad h=1,\quad b\notin J_w;
 \qquad
 \tau\mid\bar w,\quad b\in J_w .
\]
Erasing a height-one column at \(S_\Lambda\) exempts a coupling
only if at least one of its two boxes has charge one. Let
\(\operatorname{lowColumns}_j(\tau)\) count the columns of heights
\(2,\ldots,n_{j+1}-1\) in the diagram at \(\tau\).
On every column-strict tableau \(T\), the sum of exponents and charges is at most
\[
       \sum_{w\in\Lambda}A_w+
                 r_p\sum_{\tau\in S_\Lambda}
                                      \operatorname{lowColumns}_j(\tau).
\]
The determinant-character contribution is zero.
\end{checkpointlemma}

\begin{proof}
An odd Frobenius partner exchanges $w$ and $\bar w$ and
preserves the set $J_w$.  At a removed height-one box
over $w$, an index outside $J_w$ is charged there.
An index in $J_w$ is charged at the other end over
$\bar w$.  This proves the first assertion, and its
version with the ends reversed.

At an embedding over $w$, every height-one box has
exponent plus charge one.  Each higher column contributes
at most $|J_w|\le r_p$, because its row indices are
distinct.  At an embedding over $\bar w$, negative
exponents and positive charges cancel box by box.
Elsewhere both are zero.  Summing gives the displayed
bound, since the number of height-one boxes over the
marked primes is $\sum_wA_w$.
Lemma~\ref{local20-mark-balance} cancels the remaining
determinant twist.
\proofcode{}{\rangeref{New/UpperBound/Divisibility/ValuationAtNonSplitPrimes}{L77-L286}{ValuationAtNonSplitPrimes}}
\end{proof}

\paragraph{Divisibility at the exceptional and nonsplit primes.}
Theorem~\ref{local20-depth-count} counts the depths and
Corollary~\ref{local20-depth-factors} gives the two determinant factors.
The residue-space bound of Theorem~\ref{defect20-dimension} and the
integral average of Theorem~\ref{average20-edge-condition} give
Theorem~\ref{local20-exceptional-proved}, hence the exponent with
coefficient \(12\) in \eqref{short37-exceptional-input}.
At nonsplit primes, Theorem~\ref{local20-hecke-transfer} and
Corollary~\ref{local20-transfer-cost} give the Hecke action on the
theta chain. Lemma~\ref{local20-neighbor-charge} bounds the
contributions from the marked columns. The valuation estimate
\eqref{jet20-predicted-bound} of \S\ref{jet20-section} and the
collision estimate of Lemma~\ref{local20-only-collisions} then give
Theorem~\ref{local20-nonsplit-module}.

\subsection{The weighted root lemma and the residue defect count}
\label{sec:defect20}

We determine the least weighted term along a Frobenius cycle and bound
the dimension of the residue subspace defined by the averaging
congruences. The dimension bound uses the volume of a cone, computed
below. These are the statements \texttt{RootLemma} and
\texttt{DefectCount} in Lean.

\paragraph{The Frobenius cycle and the exact defect.}
Let \(W\) be a commutative local ring with residue field of cardinality
\(Q=P^N\), where \(P=p^e\geq5\), \(p\) is prime, and \(N>0\).
The letters \(s\in\mathbb Z/N\mathbb Z\) are marked alternately even and odd;
in particular \(N\) is even.  Let \(R\) be a commutative ring, let \(w\in R\)
satisfy \(w^2=p\), and let
\(\iota_s:W\longrightarrow R\) be ring homomorphisms satisfying
\[
 p\mid\iota_{s+1}(z)-\iota_s(z)^P\qquad(z\in W).
\]
On the polynomial ring in \(x_{b,s}\), \(0\leq b<k\), use the action
\(\rho(g)\) whose substitution matrix in letter \(s\) is
\(\iota_s(g)\) for even \(s\), and \(\iota_s(g^{-T})\) for odd \(s\).
Thus \(x_{b,s}\) is sent to
\(\sum_c(\iota_s(g))_{cb}x_{c,s}\), with the indicated inverse transpose
in an odd letter.

For a root \((a,a')\), \(a\ne a'\), write
\[
 Y_s=x_{a',s},\quad X_s=x_{a,s}\quad(s\ {\rm even}),\qquad
 Y_s=x_{a,s},\quad X_s=x_{a',s}\quad(s\ {\rm odd}).
\]
At a specified letter \(i\), put \(d_s=P^{[s-i]_N}\), where
\([s-i]_N\in\{0,\ldots,N-1\}\).  For an exponent vector \(\alpha\), define
\begin{equation}
 \delta_i(\alpha;a,a')
 =\alpha_{Y_i}
   +\frac{\sum_s d_s(\alpha_{Y_s}-\alpha_{X_s})}{Q-1}
 =\frac{\nu-\nu'}{Q-1},
 \quad
 \begin{cases}
 \nu=Q\alpha_{Y_i}+\sum_{s\ne i}d_s\alpha_{Y_s},\\
 \nu'=\sum_s d_s\alpha_{X_s}.
 \end{cases}
 \label{defect20-definition}
\end{equation}
The same notation denotes its real-linear extension to real exponent
vectors.  This is the source's \texttt{defectWeight}.  An excess divided
by \(Q\), rather than by \(Q-1\), is a different normalization and must
not be substituted for \eqref{defect20-definition} in the thresholds below.

\begin{checkpointlemma}[Weighted root lemma]
\label{defect20-weighted-root}
Fix real weights \(c_z\) on all variables with
\[
 \frac12\leq c_{Y_s}-c_{X_s}\leq1\qquad\hbox{for every }s.
\]
Let \(f\in R[x_{b,s}]\), \(\alpha\) an exponent, and \(\ell\geq0\) an
integer.  Suppose \(w^{\ell+1}\nmid [x^\alpha]f\), and suppose that for
every \(g\in\mathrm{SL}_2(W)\) placed in the rows \(a,a'\), and every
exponent \(\beta\),
\begin{equation}
 w^{\,\max(0,\lceil\ell+c\cdot\alpha-c\cdot\beta\rceil)}
       \mid [x^\beta]\rho(g)f.
 \label{defect20-least-hypothesis}
\end{equation}
Then \(\delta_i(\alpha;a,a')\leq0\) for every letter \(i\).
In a valuation ring, \eqref{defect20-least-hypothesis} says that
\(\ell+c\cdot\alpha\) is a lower bound for the integer \(w\)-divisibility
order plus weight of every term in every such translate.
\end{checkpointlemma}

\begin{proof}
We prove the assertion at \(i\).  Set
\(\rho_0=(c_{Y_i}-c_{X_i})/Q>0\), and put
\(\epsilon_s=-1\) when \(s\) has the parity of \(i\), and \(+1\)
otherwise.  To avoid a collision between old and new polynomial
variables, the following substitutions are understood as maps from
the old \(X_s,Y_s\) to new symbols of the same names, together with a
new variable \(T\):
\begin{equation}
 \begin{array}{ll}
 X_i\longmapsto X_iT^Q,\quad Y_i\longmapsto X_i,\\[2pt]
 X_s\longmapsto X_sT^{Qd_s}-\epsilon_sY_sT^{d_s},\quad
 Y_s\longmapsto Y_s-\epsilon_sX_s &(s\ne i).
 \end{array}
 \label{defect20-stepanov-substitution}
\end{equation}
Variables off the root are fixed.  Let \(F(T)\in R[T]\) be the
coefficient of the monomial obtained from \(x^\alpha\) by merging
\(Y_i\) into \(X_i\), after this substitution.  Work in
\(\overline R=R/(w^{\ell+1})\).

We first estimate the degree of \(\overline F\).  Give \(T\) weight
\(-\rho_0\), give the new \(X_s\) weight \(c_{X_s}+Qd_s\rho_0\),
and give \(Y_s\), \(s\ne i\), weight \(c_{Y_s}\).  The main terms
of \eqref{defect20-stepanov-substitution} have the old weights.
The two old variables that are merged have equal resulting weights,
since \(c_{X_i}+Q\rho_0=c_{Y_i}\).  Every correction has weight
strictly greater than the corresponding old variable.  Indeed,
\[
 d_s\rho_0\leq\frac15\quad\hbox{for all }s,\qquad
 Qd_s\rho_0\geq\frac52\quad(s\ne i),
\]
because \(d_s\leq Q/P\), \(d_s\geq P\) for \(s\ne i\), and
the increments of \(c\) lie in \([1/2,1]\).
Thus the gains are at least \(1/2-1/5=3/10\) and \(5/2-1=3/2\);
we may use the common weaker gain \(1/20\).

For precision, a polynomial has Gauss level \(b\) if its coefficient
at a monomial of variable-weight \(u\) is divisible by
\(w^{\max(0,\lceil b-u\rceil)}\).  Products add levels and sums
preserve their minimum.  The main substitution preserves the level
of a polynomial, and changing at least one main factor to a correction
raises the level by \(1/20\).  These statements follow by expanding
monomials and using
\(\lceil x+y\rceil\leq\lceil x\rceil+\lceil y\rceil\), with
nonnegative exponents throughout.

The merged monomial has weight \(c\cdot\alpha+Q\nu'\rho_0\).
Consequently, the coefficient of \(T^j\) in \(F\) is divisible by
\(w^{\ell+1}\) when \(j>Q\nu'\).  At \(j=Q\nu'\), every correction
is also divisible by \(w^{\ell+1}\).  The main substitution contributes
exactly \([x^\alpha]f\) there: the merged exponent records every
exponent except the split between \(X_i,Y_i\), and the power \(Q\nu'\)
records that split uniquely.  It follows that
\begin{equation}
 \overline F\ne0,\qquad \deg\overline F\leq Q\nu'.
 \label{defect20-degree}
\end{equation}

We next obtain a zero at each residue class of \(W\).  Let \(z\in W\).
In the rows \(a,a'\), take
\[
 g_z=
 \begin{pmatrix}0&1\\-1&\eta z\end{pmatrix},
 \qquad
 \eta=-1\ (i\ {\rm even}),\quad
 \eta=1\ (i\ {\rm odd}).
\]
This matrix has determinant one.  Apart from fixed signs on the
variables, its action sends
\[
 X_s\longmapsto Y_s,\qquad
 Y_s\longmapsto X_s+\epsilon_s\iota_s(z)Y_s .
\]
Apply \eqref{defect20-stepanov-substitution} after this action and
replace \(T\) by \(T+\iota_i(z)\).  Up to the same signs,
the result on each old variable is its swapped substitution, with
errors built from
\begin{equation}
 E_j(T,z)=(T+\iota_i(z))^{P^j}-T^{P^j}-\iota_{i+j}(z).
 \label{defect20-frobenius-error}
\end{equation}
Every coefficient of \(E_j\) is divisible by \(p=w^2\).
This follows first for \(j=1\) from the binomial theorem modulo \(p\)
and the Frobenius congruence, and then by iteration.
Explicitly, on \(Y_s\) the errors multiply \(X_s\) and \(Y_s\)
and use \(j=N+[s-i]_N\) and \(j=[s-i]_N\), respectively.
On \(X_s\) there is no error.

Now give \(T\) weight \(+\rho_0\), \(X_s\) weight \(c_{X_s}\),
and \(Y_s\) weight \(c_{Y_s}-e_s\rho_0\), where
\(e_i=Q\), \(e_s=d_s\) for \(s\ne i\).
The swapped substitutions have weight at least the old weight:
at \(i\) this uses \(Q\rho_0=c_{Y_i}-c_{X_i}\);
at \(s\ne i\) it uses
\[
 c_{Y_s}-d_s\rho_0\geq c_{X_s},\qquad
 c_{X_s}+Qd_s\rho_0\geq c_{Y_s}.
\]
Each error has an additional \(w\)-order at least \(2\).  Since
\(d_s\rho_0\leq1/5\) and \(c_{Y_s}-c_{X_s}\leq1\),
its total level is at least the old weight, in fact at least that
weight plus \(1/20\).  The same direct check at \(i\) uses
\(c_{X_i}+2\geq c_{Y_i}+1\).

Apply these statements to \(\rho(g_z^{-1})f\), whose level is
at least \(\ell+c\cdot\alpha\) by hypothesis.  The composed action
gives the substituted \(f\) with \(T\) shifted by \(\iota_i(z)\).
In this grading the merged monomial has weight
\(c\cdot\alpha-\nu\rho_0\).  The coefficient of \(T^j\) in
\(F(T+\iota_i(z))\) is therefore divisible by
\(w^{\ell+1}\) whenever \(j<\nu\).
Thus
\[
 (T-\overline{\iota_i(z)})^\nu\mid\overline F(T)
 \quad\hbox{in }\overline R[T]\quad\hbox{for every }z\in W.
\]
Choose representatives of the \(Q\) residue classes of \(W\).
Their distinct differences are units in \(W\), hence remain units
under \(W\longrightarrow\overline R\).  The corresponding monic
linear polynomials, and their \(\nu\)-th powers, are pairwise
coprime.  Their product divides the nonzero \(\overline F\).
A monic divisor of degree \(Q\nu\) cannot divide a nonzero polynomial
of smaller degree, even over a ring with zero divisors.
Together with \eqref{defect20-degree} this gives
\(Q\nu\leq Q\nu'\), and \eqref{defect20-definition} gives the result.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/RootLemma}{L942}{RootLemma}}
\end{proof}

\begin{checkpointcorollary}[The depth-minus-defect filtration]
\label{defect20-depth-defect}
In the setting of Lemma~\ref{defect20-weighted-root}, let the
variable weights \(D_z\) satisfy \(D_{Y_s}-D_{X_s}=1\) for all \(s\).
Suppose that every root \(\mathrm{SL}_2(W)\) translate of \(f\) has
Gauss level at least \(v_0\) for these weights and the \(w\)-adic
filtration.  Then \(f\) has level at least \(v_0\) for the weights
\[
 \omega_z=D_z-\frac{\delta_i(z;a,a')}{3}.
\]
Equivalently, for every exponent \(\beta\),
\begin{equation}
 w^{\,\max(0,\lceil v_0-D\cdot\beta+
                         \delta_i(\beta;a,a')/3\rceil)}
       \mid [x^\beta]f .
 \label{defect20-depth-defect-divisibility}
\end{equation}
\end{checkpointcorollary}

\begin{proof}
The rise of the defect weight from \(X_s\) to \(Y_s\) is
\[
 \delta_i(Y_s;a,a')-\delta_i(X_s;a,a')
   =\begin{cases}1+2/(Q-1),&s=i,\\2d_s/(Q-1),&s\ne i.\end{cases}
\]
It lies in \([0,3/2]\), since \(P\geq5\), \(Q\geq5\), and
\(d_s\leq Q/P\).  Hence the increments of \(\omega\) lie in
\([1/2,1]\).

We give the minimum argument in a form that does not assume that
every element has a finite \(w\)-adic order.  Consider pairs
\((\beta,\ell)\), \(\ell\) a nonnegative integer, for which some
root translate \(h=\rho(g)f\) has
\begin{equation}
 w^{\ell+1}\nmid[x^\beta]h,\qquad
                 \ell+\omega\cdot\beta<v_0.
 \label{eq:local-d20-0}
\end{equation}
There are only finitely many such pairs: \(\deg\beta\) is bounded
by \(\deg f\), and then the displayed inequality bounds \(\ell\).
If any pair exists, choose one minimizing
\(\lambda=\ell+\omega\cdot\beta\), and let \(h\) be a translate attaining this level.  Every root translate has Gauss level at least \(\lambda\)
for \(\omega\).  Otherwise a coefficient failing that level gives
\(\ell'=\lceil\lambda-\omega\cdot\beta'\rceil-1\geq0\);
it yields another pair in \eqref{eq:local-d20-0} of strictly smaller
weight.  Root translates of \(h\) are still translates of \(f\),
so Lemma~\ref{defect20-weighted-root} applies and gives
\(\delta_i(\beta;a,a')\leq0\).
Consequently
\[
 \ell+D\cdot\beta
       \leq\ell+\omega\cdot\beta<v_0,
\]
contradicting the hypothesized depth level of \(h\), which makes
its coefficient divisible by \(w^{\ell+1}\).
Thus no pair exists.  A failure of
\eqref{defect20-depth-defect-divisibility} would give such a pair
by the same ceiling argument, proving the corollary.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/RootLemma}{L991}{RootLemma}}
\end{proof}

\paragraph{Residue specialization and flags.}
For the rest of this subsection let the coefficient ring be a field
\(\kappa\) of characteristic \(p\).  Then \(w=0\), and the cyclic
Frobenius relations imply \(\iota_s(z)^Q=\iota_s(z)\).
The image of \(W\) is a finite field: it is a finite integral domain
contained in the roots of \(X^Q-X\).  The kernel is therefore the
unique maximal ideal of \(W\), and the induced map from its residue
field is an embedding of \(\mathbb F_Q\).  The action factors through
\(\mathrm{GL}_k(\mathbb F_Q)\); different letters use the prescribed
Frobenius embeddings.  Reduction
\(\mathrm{GL}_k(W)\longrightarrow\mathrm{GL}_k(\mathbb F_Q)\) is
surjective, since an arbitrary entrywise lift of an invertible matrix
has unit determinant.

Write
\[
 \mathcal F_j(Q)=\prod_{b=1}^j\frac{Q^b-1}{Q-1},\qquad
 \mathcal F_0(Q)=1 .
\]
This is the number of complete flags in \(\mathbb F_Q^j\):
choose the first line in \((Q^j-1)/(Q-1)\) ways and recurse on
the quotient.  If \(1\leq r<k\), let \(L_r\) be the block diagonal
Levi of sizes \(r,k-r\), and let \(\mathcal P_r\subset\mathrm{GL}_k(W)\)
be the parahoric whose upper right \(r\)-by-\((k-r)\) block is
in the maximal ideal.  Its index counts \((k-r)\)-dimensional
subspaces, while the number of right cosets of a lower Borel in
the residue Levi is
\(\mathcal F_r(Q)\mathcal F_{k-r}(Q)\).  Counting a full flag by
its \((k-r)\)-dimensional member gives
\begin{equation}
 [\mathrm{GL}_k(W):\mathcal P_r]\,
       \mathcal F_r(Q)\mathcal F_{k-r}(Q)=\mathcal F_k(Q).
 \label{defect20-flags}
\end{equation}

\begin{checkpointlemma}[A least term in a Levi flag representative]
\label{defect20-least-residue}
Let \(f\ne0\) be a polynomial over \(\kappa\), and fix representatives
\(\mathcal R\) for the right cosets of the lower Borel in the residue
Levi \(L_r(\mathbb F_Q)\).  There are \(g\in\mathcal R\) and a nonzero
coefficient \([x^\alpha]\rho(g)f\) such that
\[
 \delta_i(\alpha;b,b+1)\leq0
 \quad\hbox{for every }i
 \quad\hbox{and every }b\ne r-1.
\]
\end{checkpointlemma}

\begin{proof}
Give \(x_{b,s}\) height \(b\) at even letters and \(-b\) at odd
letters.  Choose a term of least height among all Levi translates
of \(f\); a minimum exists, since all these polynomials have bounded
total degree.  A lower triangular matrix acts on a variable by a
nonzero diagonal multiple of itself plus terms of strictly greater
height, including at odd letters where the inverse transpose reverses
triangularity.  Thus its action on a polynomial of minimum height
\(H\) multiplies each coefficient of height \(H\) by its nonzero
diagonal character.  Writing the chosen Levi element as a lower
triangular element times a right-coset representative shows that
the chosen term also occurs at that representative.
For a simple root inside either block, the height increment
from \(X_s\) to \(Y_s\) is \(1\), and every root
\(\mathrm{SL}_2(\mathbb F_Q)\) translate is still a Levi translate.
Apply Lemma~\ref{defect20-weighted-root} with \(w=0\) and \(\ell=0\).
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/DefectCount}{L455}{DefectCount}}
\end{proof}

\paragraph{The cone and its exact volume.}
In \(\mathbb R^{kN}\) let \(\mathcal C_h\) be the cone with
\(\delta_i(\beta;b,b+1)\leq0\) for \(b\ne r-1\), and
\(\delta_i(\beta;r-1,r)\leq h\), at every letter \(i\).
The condition \(\beta\geq0\) is not included in this definition.
Let \(B\) take the sum in each letter. For \(D=(D_s)_s\in\mathbb R^N\), put
\begin{equation}
 \Sigma(D)=\{\beta\ge0:B\beta=D\}.
 \label{eq:local-d20-1}
\end{equation}
On each affine fiber of \(B\), use Lebesgue measure in the coordinates
obtained by omitting the last entry in each letter. Thus the lattice
\(\ker B\cap\mathbb Z^{kN}\) has covolume one. This is the relative
volume of \cite[\S5.4]{beckrobins}.

\begin{checkpointlemma}[Pieri cone-volume identity]
\label{defect20-cone-volume}
For every \(D\),
\begin{equation}
 \mathcal F_k(Q)\,
     \operatorname{vol}(\mathcal C_0\cap\Sigma(D))
       =\operatorname{vol}(\Sigma(D)).
 \label{defect20-volume-identity}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Set \(\varepsilon_s=(-1)^s\) and
\((A_\sigma v)_{b,s}=\varepsilon_s(Pv_{b,s+1}-v_{\sigma_s(b),s})\).
With \(\beta=A_1v\) and \(u_s=v_{b,s}-v_{b+1,s}\), the cyclic sum
\(\sum_s d_s(u_s-Pu_{s+1})=-(Q-1)u_i\) gives
\begin{equation}
 \delta_i(\beta;b,b+1)=\beta_{Y_i}-(v_{b,i}-v_{b+1,i}).
 \label{defect20-telescope}
\end{equation}
Thus the cone condition together with nonnegativity reads
\begin{equation}
 \begin{array}{ll}
 Pv_{b,s+1}\ge v_{b,s}\ge Pv_{b+1,s+1}&(s\ {\rm even}),\\
 v_{b,s}\ge Pv_{b,s+1}\ge v_{b+1,s}&(s\ {\rm odd}),
 \end{array}
 \label{eq:local-d20-2}
\end{equation}
with each second inequality imposed for \(b<k-1\).
For decreasing \(x,y\), the matrix \((\mathbf1_{\{y_c<x_b\}})_{b,c}\)
has rows of terminal ones. Its determinant is zero unless their
numbers of leading zeros are \(0,1,\ldots,k-1\), when it is one.
It therefore detects the interlacing
\begin{equation}
 x_0>y_0\ge x_1>y_1\ge\cdots>x_{k-1}>y_{k-1}.
 \label{eq:local-d20-3}
\end{equation}
The equality hyperplanes have measure zero on any fiber of \(B\):
since \(k\ge2\), an entry can vary against another in its letter,
and adjacent letters are distinct.
Let \(\mathcal I\) collect the second inequalities in
\eqref{eq:local-d20-2} and set \(v^\tau_{b,s}=v_{\tau_s(b),s}\).
Multiply the interlacing determinants for successive letters. Sorting
the \(v_{b,s}\) at a letter contributes the same sign twice, once at
each neighbor. Exactly one sorting can interlace when the coordinates
are distinct. Expanding the determinants consequently gives
\begin{equation}
 \sum_{\tau\in(S_k)^N}\mathbf1_{\{A_1 v^\tau>0,\ v^\tau\in\mathcal I\}}
  =\sum_{\sigma\in(S_k)^N}\operatorname{sgn}(\sigma_0\cdots\sigma_{N-1})
                 \mathbf1_{\{A_\sigma v>0\}} .
 \label{eq:local-d20-4}
\end{equation}
The letter sums satisfy \(BA_\sigma=CB\) for every \(\sigma\), where
\((Cz)_s=\varepsilon_s(Pz_{s+1}-z_s)\). Since \(P^N=Q>1\), \(C\)
is invertible. Integrate \eqref{eq:local-d20-4} on \(Bv=C^{-1}D\).
A permutation within a letter preserves the lattice measure there.
In coordinates consisting of the retained entries and the letter sums,
\(A_\sigma\) is block triangular with quotient block \(C\); its
Jacobian between the fibers is \(|\det A_\sigma|/|\det C|\).
The common denominator cancels.
The determinant of the cyclic step equations satisfies
\begin{equation}
 |\det A_\sigma|=|\det(QI-\sigma_0\cdots\sigma_{N-1})|.
 \label{eq:local-d20-5}
\end{equation}
Indeed, relabeling the successive blocks by cumulative permutations
places the product in the last equation. Eliminating the intervening
blocks at their unit pivots leaves \(P^NI-\sigma_0\cdots\sigma_{N-1}\),
up to signed permutations. In particular \(|\det A_1|=(Q-1)^k\).
The preimages of the bounded simplex product \(\Sigma(D)\) are bounded.
The left side of the integral has \((k!)^N\) equal terms, while each
product permutation occurs \((k!)^{N-1}\) times on the right. Changing
variables on both sides yields
\begin{equation}
 \operatorname{vol}(\mathcal C_0\cap\Sigma(D))
  =c_k(Q)\operatorname{vol}(\Sigma(D)),\qquad
 c_k(Q)=\frac{(Q-1)^k}{k!}\sum_{\sigma\in S_k}
             \frac{\operatorname{sgn}(\sigma)}{|\det(QI-\sigma)|}.
 \label{defect20-signed-volume}
\end{equation}
Put \(z=Q^{-1}\). The Molien formula for the sign character
\cite[Theorem~2.1]{stanleyinvariants} evaluates the sum directly:
\[
 \frac1{k!}\sum_{\sigma\in S_k}
      \frac{\operatorname{sgn}\sigma}{\det(I-z\sigma)}
       =\frac{z^{\binom{k}{2}}}{\prod_{j=1}^k(1-z^j)}.
\]
Indeed, the average on the left gives the graded trace of projection
onto the alternating polynomials, by diagonalizing each permutation.
Every alternating polynomial is divisible by the Vandermonde product,
and its quotient is symmetric. The elementary symmetric functions
have degrees \(1,\ldots,k\), which gives the displayed series.
Since \(\det(QI-\sigma)>0\), substitution in
\eqref{defect20-signed-volume} gives
\(c_k(Q)=(Q-1)^k/\prod_{j=1}^k(Q^j-1)=1/\mathcal F_k(Q)\).
\proofcode{, comparison}{Lean integrates over a slab of letter degrees.
Here the common map on letter sums gives the identity on each fiber.
\rangeref{New/UpperBound/ElementaryDivisors/DefectCount}{L915}{DefectCount},
\rangeref{New/UpperBound/ElementaryDivisors/PieriCone}{L440-L499}{PieriCone}.
The graded trace replaces the evaluation using the one-letter cone}
\end{proof}

\begin{checkpointlemma}[An integral inward shift]
\label{defect20-shift}
There is an integral vector \(\sigma\geq0\) in \(\mathcal C_{-1}\)
such that
\[
 \sum_b\sigma_{b,s}\leq P^{2r}-1\qquad\hbox{for every }s.
\]
Consequently \(h\sigma+\mathcal C_h\subset\mathcal C_0\)
for \(h\geq0\), and adding \(h\sigma\) increases the letter
degrees by \(h\sum_b\sigma_{b,s}\).
\end{checkpointlemma}

\begin{proof}
Put \(a=r-1\), and set
\[
 \mu_b=\begin{cases}P^{2(a-b)},&b\leq a,\\0,&b>a,\end{cases}
 \qquad
 v_{b,s}=\begin{cases}\mu_b,&s\ {\rm even},\\P\mu_b,&s\ {\rm odd}.
            \end{cases}
\]
Let \(\sigma\) be its step vector.  Then
\(\sigma_{b,s}=(P^2-1)\mu_b\) at even letters and \(0\) at odd
letters, so it is integral and nonnegative.  Its degree at an even
letter is \(P^{2r}-1\).  Since
\(\mu_b=P^2\mu_{b+1}+\mathbf1_{\{b=a\}}\),
\eqref{defect20-telescope} gives the simple-root defects
\[
 P^2\mu_{b+1}-\mu_b=-\mathbf1_{\{b=a\}}
 \quad(s\ {\rm even}),\qquad
 P(\mu_{b+1}-\mu_b)\leq-\mathbf1_{\{b=a\}}
 \quad(s\ {\rm odd}).
\]
The last assertion follows by linearity of each defect and degree.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/DefectCount}{L529}{DefectCount},
\rangeref{New/UpperBound/ElementaryDivisors/DefectCount}{L581}{DefectCount}}
\end{proof}

\paragraph{The residue condition used by averaging.}
Let \(V_n\) be the space of polynomials homogeneous of degree \(n\)
in each of the \(N\) letters, over \(\kappa\).  Its dimension is
\[
 M_n=\binom{n+k-1}{k-1}^{N}.
\]
For \(h\geq0\) define the subspace
\begin{equation}
 S_h=\{f\in V_n:
     [x^\alpha]\rho(g)f=0
     \text{ whenever }g\in L_r(W)
     \text{ and }\delta_i(\alpha;r-1,r)>h
     \text{ for some }i\}.
 \label{defect20-residue-space}
\end{equation}
All Levi translates are required in this definition.

\begin{checkpointtheorem}[Residue defect dimension bound]
\label{defect20-dimension}
Let \(1\leq r<k\), \(n,t\) be positive integers, and let
\(0<\theta\leq1\).  If
\begin{equation}
 2(k+1)\leq t,\qquad
 3NktP^{2r}\leq\theta n,
 \label{defect20-size-hypotheses}
\end{equation}
then
\begin{equation}
 [\mathrm{GL}_k(W):\mathcal P_r]\,\dim_\kappa S_{3t}
      \leq(1+\theta)\binom{n+k-1}{k-1}^{N}.
 \label{defect20-dimension-bound}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Put \(d=(k-1)N\). For \(m=Q^j\), choose \(u_{b,s}\in\{0,\ldots,m-1\}\)
independently for \(0\le b<k-1\). In letter \(s\) take
\(\gamma(u)_{b,s}=u_{b,s}\) for these \(b\) and
\(\gamma(u)_{k-1,s}=m(k-1)-\sum_{b<k-1}u_{b,s}\).
All entries are nonnegative and the sum in each letter is \(m(k-1)\).
For \(f_u\in S_{3t}\), put
\begin{equation}
 F(x)=\sum_u f_u(x^m)x^{\gamma(u)}.
 \label{defect20-packing}
\end{equation}
The first \(k-1\) exponent residues in each letter recover \(u\), and then
subtraction of \(\gamma(u)\) recovers the exponent in \(f_u\). This linear
map is therefore injective, with domain dimension \(m^d\dim_\kappa S_{3t}\).

The Levi matrices have entries in \(\mathbb F_Q\), so Frobenius substitution
commutes with their action. In a Levi translate, each term has exponent
\(m\beta+\epsilon\), with \(\beta\) from the corresponding translate of
some \(f_u\) and \(\epsilon\) of degree \(m(k-1)\) at every letter.
For any nonnegative exponent \(\epsilon\) with letter degrees at most \(b_0\),
the definition of the defect gives
\begin{equation}
 |\delta_i(\epsilon;a,a')|
 \le b_0\left(1+\frac{\sum_s d_s}{Q-1}\right)
 =b_0\left(1+\frac{1}{P-1}\right)\le 2b_0 .
 \label{eq:local-d20-6}
\end{equation}
Thus the distinguished defects of every such term are at most
\(m(3t+2(k-1))\le4tm\).

Put \(B_0=n+k-1\), and use the vector \(\sigma\) of
Lemma~\ref{defect20-shift} to define
\begin{equation}
 D_s=B_0+4t\sum_b\sigma_{b,s},\qquad Y=\mathcal C_0\cap\Sigma(D).
 \label{eq:local-d20-7}
\end{equation}
Each term has degree \(mB_0\) in every letter. For \(F\ne0\),
Lemma~\ref{defect20-least-residue} gives a flag representative \(g\)
and a nonzero coefficient of \(\rho(g)F\) at \(\alpha\) with
all nondistinguished defects nonpositive. The shift therefore gives
\begin{equation}
 y=4t\sigma+\alpha/m\in Y\cap m^{-1}\mathbb Z^{kN}.
 \label{eq:local-d20-8}
\end{equation}
For each flag representative and each such grid point, record the
coefficient at \(m(y-4t\sigma)\), taking it to be zero if an entry
is negative. Equation~\eqref{eq:local-d20-8} proves injectivity, hence
\begin{equation}
 m^d\dim_\kappa S_{3t}\le
 \mathcal F_r(Q)\mathcal F_{k-r}(Q)\,\#(Y\cap m^{-1}\mathbb Z^{kN}).
 \label{defect20-grid-count}
\end{equation}
Each \(D_s\) is integral, so omitting the last entry in each letter
identifies the grid on \(B\beta=D\) with \(m^{-1}\mathbb Z^d\).
In these coordinates \(Y\) is a bounded polytope. Its indicator is
Riemann integrable, so division by \(m^d\) and passage to the limit
gives its volume. By \eqref{defect20-flags} and Lemma~\ref{defect20-cone-volume},
\begin{equation}
 [\mathrm{GL}_k(W):\mathcal P_r]\dim_\kappa S_{3t}
 \le \operatorname{vol}(\Sigma(D)).
 \label{defect20-dimension-volume}
\end{equation}

Put \(J=4t(P^{2r}-1)\). The shift has \(D_s=B_0+J\) on the even
letters and \(D_s=B_0\) on the odd ones. Each letter contributes a
simplex of volume \(D_s^{k-1}/(k-1)!\). Since \(N\) is even,
\begin{equation}
 \operatorname{vol}(\Sigma(D))=
 \left(\frac{[B_0(B_0+J)]^{(k-1)/2}}{(k-1)!}\right)^N .
 \label{eq:local-d20-9}
\end{equation}
To compare with \(M_n=\binom{n+k-1}{k-1}^N\), use
\(\log(B_0/(n+i))\le(k-1-i)/n\) for \(1\le i<k\)
and \(\log(1+J/B_0)\le J/n\). This gives
\[
 \log\frac{\operatorname{vol}(\Sigma(D))}{M_n}
 \le \frac{N(k-1)}{2n}(k-2+J)
 \le \frac{2NktP^{2r}}{n}
 \le \tfrac23\theta\le\log(1+\theta).
\]
The last inequality follows from concavity on \([0,1]\) and
\(\log 2\ge2/3\). This proves \eqref{defect20-dimension-bound}.
\proofcode{, comparison}{Lean packs all \(kN\) residues and counts a
slab. Fixing the total degree of each tag leaves \((k-1)N\) free
residues and gives the simplex volume \eqref{eq:local-d20-9}.
\rangeref{New/UpperBound/ElementaryDivisors/DefectCount}{L939}{DefectCount}}
\end{proof}

\paragraph{Reduction of the averaging congruence.}
At precision \(w^c\), the averaging construction uses
\(t=3kc\) (\(\texttt{defectThreshold}(k,c)\) in Lean).
Its image satisfies
\[
 [x^\alpha]\rho(g)f\in(w^c)
 \quad\hbox{if }\delta_i(\alpha;r-1,r)>3t,
 \qquad g\in L_r(W).
\]
Its reduction lies in precisely \(S_{3t}\) of
\eqref{defect20-residue-space}, provided \(c\geq1\).
Thus the hypotheses for the dimension part of that construction are
\begin{equation}
 3kc\geq2(k+1),\qquad
 9Nk^2cP^{2r}\leq\theta n,\qquad 0<\theta\leq1.
 \label{eq:local-d20-10}
\end{equation}
In particular \(\theta=1/(m^2f)\) is admissible once these numerical
inequalities are checked for the marking parameters.
Suppose the number of edge fibers is the number of vertices times
the parahoric index, as in the coverage hypothesis. Multiplying the
local dimension bound by the number of fibers then bounds the global
edge dimension by \(1+\theta\) times the vertex dimension.
The construction below gives the integral averaging operator and
its pairing divisibility. We apply \eqref{eq:local-d20-10} with the
chosen global parameter \(y\).

\subsection{An integral average at the prescribed Frobenius precision}
\label{average20-section}

This subsection constructs the average used in the exceptional
elementary-divisor argument.  All constants refer to the original
cyclic datum.  Let \(N=2\ell\ge2\) be the number of letters,
\(P=p^e\ge5\), and \(Q=P^N\).  The local ring \(W\) has
residue field of cardinality \(Q\).  The coefficient ring \(O\)
is a valuation domain of characteristic zero in which \(p\) is
not a unit; it contains \(w\) with \(w^2=p\).  The maps
\(\iota_s:W\to O\), \(s\in\mathbb Z/N\), satisfy
\(\iota_{s+1}(x)\equiv\iota_s(x)^P\pmod p\).
Parity alternates around the cycle.

Let \(V\) have the monomial basis indexed by
\[
 \mathcal B=\{\beta=(\beta_s)_s:
          \beta_s\in\mathbb N^k,\ |\beta_s|=n\},
 \qquad D_V=|\mathcal B|=\binom{n+k-1}{k-1}^{N}.
\]
The representation \(\rho(g)\) is the tensor product of the
degree-\(n\) symmetric powers of \(\iota_s(g)\) at even
letters and \(\iota_s(g)^{-\mathsf t}\) at odd letters.
Fix \(1\le r\le k/2\), put \(a=r-1\), and write
\(L=\mathrm{GL}_r(W)\times\mathrm{GL}_{k-r}(W)\).
The root vector is \(\varrho=e_r-e_a\), with indices starting
at zero.  In an even letter set \(Y_s=(r,s)\), \(X_s=(a,s)\);
in an odd letter interchange them.  The defect is
\begin{equation}
 \delta_i(\beta)=\beta(Y_i)+
    \frac{1}{Q-1}\sum_sP^{[s-i]}
                   \bigl(\beta(Y_s)-\beta(X_s)\bigr),
 \label{average20-defect}
\end{equation}
where \([s-i]\in\{0,\ldots,N-1\}\).  This is the source
defect, including the denominator \(Q-1\).

Write \(d(\beta)\) for the total degree in the deep variables:
\(b\ge r\) at even letters and \(b<r\) at odd letters.
Let \(\Delta=\operatorname{diag}(w^{d(\beta)})\), and define
the halfway module at all edges from the origin by
\begin{equation}
 \mathcal M=\{v\in O^{\mathcal B}:\ \exists m\ge0,F\in O^{\mathcal B},
 \quad w^m v=\Delta F,\quad
       \Delta\rho(g)F\in w^mO^{\mathcal B}
                  \text{ for every }g\in\mathrm{GL}_k(W)\}.
 \label{average20-all-edges}
\end{equation}
The Levi action commutes with \(\Delta\).

\begin{checkpointlemma}[Integral multinomial duality]
\label{average20-multinomial}
Suppose \(n<Q\), and put \(c_0=k^2eN=k^2\log_pQ\).
There are \(b_\beta,b'_\beta\in O\) such that
\begin{equation}
 b_\beta b'_\beta=p^{Nc_0},\qquad
 \langle\rho(g)h,h'\rangle_b
       =\langle h,\rho(g^{\mathsf t})h'\rangle_b,
 \quad
 \langle h,h'\rangle_b=\sum_\beta h'_\beta b_\beta h_\beta.
 \label{average20-edge-pairing}
\end{equation}
One can take
\[
 b'_\beta=\prod_s\binom n{\beta_s},\qquad
 b_\beta=\prod_s\frac{p^{c_0}}{\binom n{\beta_s}}.
\]
\end{checkpointlemma}

\begin{proof}
A binomial coefficient of upper index less than \(p^f\)
has \(p\)-adic valuation at most \(f\): in the factorial
formula the difference at each power of \(p\) is zero or one,
and no power above \(p^f\) contributes.  Expressing a
multinomial with \(m\) parts as a product of at most \(m\)
such binomials gives valuation at most \(mf\).
An integer prime to \(p\) is a unit of \(O\), since its
Bezout relation with \(p\) excludes membership in the maximal
ideal.  Thus these valuation bounds are divisibilities in
\(O\).  Apply them with \(f=eN\) and \(m=k\le k^2\)
to obtain the asserted integral quotients.

In one letter, substitution by a matrix and its transpose
are adjoint for the diagonal form with monomial weights
\(\beta_s!\).  This follows by expanding the multinomial
theorem, or by moving the substitution through
\(f(\partial)g(0)\).  Dividing all weights in degree \(n\)
by \(n!\), and multiplying by \(p^{c_0}\), gives the
weights \(p^{c_0}/\binom n{\beta_s}\).
The same identity applies to the inverse-transpose action
at odd letters.  Tensoring proves
\eqref{average20-edge-pairing}.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/InvariantAverage}{L63-L155}{InvariantAverage},
\rangeref{New/UpperBound/ElementaryDivisors/Edges}{L419-L491}{Edges}}
\end{proof}

\begin{checkpointlemma}[Finite-field interpolation for the integral Schur algebra]
\label{average20-schur-spanning}
Let \(d\le Q-2\). On \(U_d=(O^k)^{\otimes d}\), the
coefficient matrices of the tensor power of a generic block
matrix are in the \(O\)-span of \(\iota(g)^{\otimes d}\),
\(g\in L\), for any ring map \(\iota:W\to O\).
Consequently this span is an algebra, and the submodule it
generates from any finite collection of basis tensors is
stable under all its coefficient matrices.
\end{checkpointlemma}

\begin{proof}
Over \(W\), form the vector of all degree-\(d\) monomials in the
entries of the two diagonal blocks. If its values on \(L\) did not
span the free module on these monomials, Nakayama's lemma would give a
nonzero linear functional on the quotient modulo the maximal ideal.
Its coefficients define a nonzero polynomial \(F\) of degree \(d\) over
\(\mathbb F_Q\). Every invertible pair over \(\mathbb F_Q\) lifts to
\(L\), so \(F\) vanishes on these pairs. Let \(\Delta\) be the product
of the two block determinants. Then \(F\Delta\) vanishes at every
matrix pair. Each entry has degree at most one in \(\Delta\), so
\(F\Delta\) has individual degrees at most \(d+1<Q\). One-variable
interpolation in each entry gives \(F\Delta=0\), contrary to
\(F\ne0\) and \(\Delta\ne0\).

Applying the linear map sending each monomial basis vector to its
coefficient matrix gives the assertion over \(W\). Applying \(\iota\)
gives it over \(O\). The evaluated tensor powers multiply by the
group law, hence their span is an algebra and preserves the indicated
submodule.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/InvariantAverage}{L287-L348}{InvariantAverage},
\rangeref{New/UpperBound/ElementaryDivisors/InvariantAverage}{L628-L705}{InvariantAverage}.
Lean uses the homogeneous degree bound \(d+k\le Q\). The block
determinants have individual degree at most one, which suffices here}
\end{proof}

\begin{checkpointlemma}[An integral invariant average in one matrix]
\label{average20-one-matrix}
Let \(D<Q\) and \(D+k\le Q\).  For a weight
\(\varrho\in\mathbb Z^k\), a real threshold \(T\)
and a map \(\iota:W\to O\), there is an \(O\)-linear
functional \(I\) on \(O[X_{bc}]\) such that:
\begin{align}
 I(\psi(\iota(g)^{-1}X\iota(g)))&=I(\psi)
                      &&(g\in L),\label{average20-invariance}\\
 I(X^\alpha)&=0
    &&\left(\sum_{b,c}\alpha_{bc}\varrho_b>T\right),
                      \label{average20-kill-bad}\\
 I(\psi)&\equiv p^{c_0}\psi(1)\pmod J.
                      \label{average20-congruence}
\end{align}
The last assertion holds for every ideal \(J\subset O\)
and every \(\psi\) of degree at most \(D\) for which,
in every Levi conjugate, all monomials of row weight above
\(T\) have coefficients in \(J\).
\end{checkpointlemma}

\begin{proof}
For \(|\alpha|<Q\) set
\(\eta_\alpha=p^{c_0}/\binom{|\alpha|}{\alpha}\);
for larger degree set \(\eta_\alpha=0\).  The proof of
Lemma~\ref{average20-multinomial}, now with \(k^2\)
variables, proves integrality.  These diagonal weights
make every linear substitution adjoint to its transpose:
in a fixed degree they are a common scalar times
\(\alpha!\), and substitutions preserve degree.

For \(d\le D\), take the generic block matrix with entry
\(X_{cb}\) at \((b,c)\), and its \(d\)-fold tensor
power.  Apply to its entries the functional
\(X^\alpha\mapsto\eta_\alpha[X^\alpha]\psi\), obtaining
an integral operator \(\psi_d^\sharp\) on \(U_d\).
For tensor indices \(i,j:\{1,\ldots,d\}\to\{0,\ldots,k-1\}\),
its \((i,j)\)-entry is
\[
  \eta_\alpha[X^\alpha]\psi,
       \qquad \alpha=\sum_{v=1}^d e_{(j(v),i(v))},
\]
provided each \((i(v),j(v))\) lies in a common Levi block;
otherwise it is zero.  Adjointness of the \(\eta\)-pairing
gives the covariance identity
\begin{equation}
  \bigl(\psi(\iota(g)^{-1}X\iota(g))\bigr)_d^\sharp
       =\iota(g)^{\otimes d}\psi_d^\sharp
                         (\iota(g)^{-1})^{\otimes d}.
 \label{average20-sharp-covariance}
\end{equation}
It can also be checked on a monomial: moving the linear
substitution to the coefficients of the generic tensor
matrix transposes its matrix, and turns that generic
matrix into \(\iota(g)X^{\mathsf t}\iota(g)^{-1}\).

Let \(U_d^+\) be the submodule generated, under the
coefficient algebra, by the basis tensors \(e_j\) with
\(\sum_v\varrho_{j(v)}>T\).  It is finitely generated,
torsion-free and therefore free over the valuation domain.
Lemma~\ref{average20-schur-spanning} shows that it is
stable, and that the vectors \(\iota(g)^{\otimes d}e_j\)
with such \(j\) already span it.  Define
\begin{equation}
 I(\psi)=\sum_{d=0}^{D}
    \left(\operatorname{tr}_{U_d}\psi_d^\sharp
              -\operatorname{tr}_{U_d^+}\psi_d^\sharp\right).
 \label{average20-trace-average}
\end{equation}
This is an integral linear functional.  Conjugation
invariance of both traces proves
\eqref{average20-invariance}.

For a bad monomial \(X^\alpha\), its sharp operator
kills every basis tensor whose weight differs from the
row weight of \(\alpha\).  On the remaining basis
tensors its image lies in \(U_d^+\), by definition of
that module.  The whole image is therefore in \(U_d^+\).
The trace of its restriction to \(U_d^+\) equals its
trace on \(U_d\): write it as the composition of a map
\(U_d\to U_d^+\) and the inclusion, and use
\(\operatorname{tr}(AB)=\operatorname{tr}(BA)\) for
finite free modules.  This proves
\eqref{average20-kill-bad}; no direct-summand assertion
about \(U_d^+\) is used.

Finally suppose the bad coefficients of every conjugate
of \(\psi\) are in \(J\).  For a high-weight basis
tensor \(e_j\), expanding \(\psi\) in monomials shows
\(\psi_d^\sharp e_j\in JU_d^+\): the good monomials
kill it, and each bad coefficient is in \(J\).
Use \eqref{average20-sharp-covariance} to apply the same
argument to \(\iota(g)^{\otimes d}e_j\).  These vectors
span \(U_d^+\), so
\(\psi_d^\sharp U_d^+\subset JU_d^+\), and its trace
there belongs to \(J\).
The multinomial theorem gives
\[
 \operatorname{tr}_{U_d}(X^\alpha)_d^\sharp
   =\begin{cases}
      \binom d\alpha\eta_\alpha X^\alpha(1),&|\alpha|=d,\\
      0,&|\alpha|\ne d.
     \end{cases}
\]
Thus the whole-space traces sum to \(p^{c_0}\psi(1)\)
for degree at most \(D\).  Subtracting the traces in
\(J\) proves \eqref{average20-congruence}.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/InvariantAverage}{L488-L601}{InvariantAverage},
\rangeref{New/UpperBound/ElementaryDivisors/InvariantAverage}{L717-L969}{InvariantAverage}}
\end{proof}

\begin{checkpointlemma}[Large defect in the all-edge module]
\label{average20-edge-defect}
If \(v\in\mathcal M\), \(g\in L\), and
\(\delta_i(\beta)\ge3j\) for an integer \(j\ge0\),
then
\begin{equation}
                 w^j\mid(\rho(g)v)_\beta.
 \label{average20-depth-divisibility}
\end{equation}
For the pairing in \eqref{average20-edge-pairing}, the
same condition implies
\(w^j\mid\langle\rho(g)e_\beta,v\rangle_b\).
\end{checkpointlemma}

\begin{proof}
Take \(m,F\) as in \eqref{average20-all-edges}.
All root translates of \(\rho(g)F\) have Gauss
\(w\)-adic level at least \(m\) for the depth weight.
This weight increases by one from \(X_s\) to \(Y_s\)
at every letter.  Corollary~\ref{defect20-depth-defect}
therefore lowers this
weight by \(\delta_i/3\):
\[
 w^{\lceil m-d(\beta)+\delta_i(\beta)/3\rceil_+}
                         \mid(\rho(g)F)_\beta.
\]
Multiplying by \(w^{d(\beta)}\) shows that
\(w^{m+j}\mid(\Delta\rho(g)F)_\beta\).
Since \(g\in L\), it commutes with \(\Delta\), and
\(\Delta\rho(g)F=w^m\rho(g)v\).  Cancel the nonzero
\(w^m\) in the domain \(O\) to get
\eqref{average20-depth-divisibility}.
The adjoint identity makes the last pairing
\(b_\beta(\rho(g^{\mathsf t})v)_\beta\), so the same
argument proves its divisibility.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/Edges}{L709-L812}{Edges}}
\end{proof}

We next use one generic \(k\times k\) matrix \(X_j\)
for each letter.  For a family of factors \(\psi_{s,d}\),
form at letter \(s\) the following matrix: its row \(b\)
is row \(b\) of
\[
  \psi_{s,m-1}\cdots\psi_{s,0},\qquad
       m=\ell+\mathbf1_{\text{deep}}(b,s),
\]
at an even letter, and row \(b\) of the transposed
adjugate of that product at an odd letter.
Take the tensor product of their degree-\(n\) symmetric
powers; denote this matrix of polynomials by \(\mathcal S(\psi)\).
For the original factors use
\(\psi_{s,d}=X_{s-d}^{[P^d]}\), where brackets mean
entrywise power.  The factors in the frame \(g\) are
\begin{equation}
 \psi^g_{s,d}=\iota_s(g)
   \left(\iota_{s-d}(g)^{-1}X_{s-d}\iota_{s-d}(g)\right)^{[P^d]}
                       \iota_s(g)^{-1}.
 \label{average20-frame-factors}
\end{equation}
Write \(\mathcal S_g=\mathcal S(\psi^g)\).

\begin{checkpointlemma}[The coefficient comparison for the cyclic substitution]
\label{average20-copy-defect}
Assume
\begin{equation}
               Nnk(\ell+2)\le P^\ell,\qquad \ell\le N.
 \label{average20-product-size}
\end{equation}
For a monomial \(\nu\) in all the matrix entries, set
\[
 \operatorname{cw}_i(\nu)=\frac1{P^\ell}
 \left(\operatorname{rw}(\nu_i)+
   \sum_{j\ne i}\frac{P^{[j-i]}}Q
        (\operatorname{rw}(\nu_j)-\operatorname{colw}(\nu_j))\right),
\]
where row and column weights use \(\varrho\).
If the coefficient of \(X^\nu\) in
\((\mathcal S_g)_{\beta\gamma}\) is not divisible by
\(w^c\), then
\begin{equation}
       |\operatorname{cw}_i(\nu)-\delta_{i+\ell}(\beta)|
                                                    \le3kc.
 \label{average20-copy-bound}
\end{equation}
Every entry of \(\mathcal S_1\) has degree in any one
matrix copy at most
\(D=Nnk(\ell+2)P^\ell\).
\end{checkpointlemma}

\begin{proof}
For an entry variable \((j,b,c)\), give it weight
\[
 \omega_i(j,b,c)=\begin{cases}
   \varrho_b/P^\ell,&j=i,\\
   P^{[j-i]}(\varrho_b-\varrho_c)/(QP^\ell),&j\ne i.
  \end{cases}
\]
Its sum on \(\nu\) is \(\operatorname{cw}_i(\nu)\),
and \(|\omega_i|\le2/P^\ell\).
For \(\epsilon=1/2\) or \(-1/2\), use the Gauss
filtration in which a coefficient of a monomial \(\mu\)
at level \(h\) must be divisible by
\(w^{\lceil h-\epsilon\omega_i(\mu)\rceil_+}\).
Products add levels and sums preserve a common level.

The framed factor in \eqref{average20-frame-factors}
is congruent modulo \(p\) to \(X_{s-d}^{[P^d]}\).
Indeed modulo \(p\), the \(P^d\)-power map is a ring
map and takes \(\iota_{s-d}\) to \(\iota_s\), so the
two conjugations cancel.  Each entry is homogeneous of
degree \(P^d\).  For \(d\le\ell\), every variable
has \(|\epsilon\omega_i|\le1/P^d\), so all its
monomials have weights between \(-1\) and \(1\).
The error coefficients are divisible by \(p=w^2\).
It follows that the framed entry has at least the Gauss
level of its unframed leading monomial,
\(\epsilon P^d\omega_i(s-d,b,c)\).
This is the precise reason that changing the frame costs
no extra power of \(w\) here.

Define potentials
\[
 A_{s,d}(b)=\frac{\epsilon\varrho_b}{P^\ell}
                       \frac{P^{d+[s-d-i]}}Q,
        \qquad u=\frac1{2P^\ell}.
\]
They have sum zero over \(b\), and
\(|A_{s,0}(b)|\le u\).  The cyclic exponent identity
\[
 d+1+[s-d-1-i]=d+
       \begin{cases}N,&s-d=i,\\ [s-d-i],&s-d\ne i\end{cases}
\]
gives
\[
 |A_{s,d+1}(b)-A_{s,d}(c)
               -\epsilon P^d\omega_i(s-d,b,c)|\le u
                       \qquad(d\le\ell\le N).
\]
Thus an entry of \(\psi^g_{s,d}\) has level at least
\(A_{s,d+1}(b)-A_{s,d}(c)-u\).
Along a product of at most \(\ell+1\) factors the
intermediate potentials cancel.  The resulting row has
level at least \(A_{s,m}(b)-(\ell+2)u\).
For an odd letter, expand a transposed adjugate entry as
a determinant of \(k-1\) rows.  The zero sum of the
potentials changes the main term to \(-A_{s,m}(b)\),
and the loss is at most \(k(\ell+2)u\).

The endpoint potentials are exactly the defect weights:
for \(m=\ell+\mathbf1_{\text{deep}}(b,s)\),
\[
  (-1)^{\mathbf1_{s\text{ odd}}}A_{s,m}(b)
     =\epsilon(1-1/Q)
         [\text{coefficient of }\beta(b,s)
                      \text{ in }\delta_{i+\ell}].
\]
This follows by the same cyclic exponent identity; at
\(s=i+\ell\) its wrap contributes the extra \(\beta(Y_s)\)
in \eqref{average20-defect}.
Passing to symmetric powers and tensoring over the letters
therefore shows that each coefficient \(a_\nu\) in row
\(\beta\) satisfies
\begin{equation}
 w^{\lceil\epsilon((1-1/Q)\delta_{i+\ell}(\beta)
                   -\operatorname{cw}_i(\nu))-L_0\rceil_+}
          \mid a_\nu,\qquad
 L_0=\frac{Nnk(\ell+2)}{2P^\ell}\le\frac12.
 \label{average20-gauss-product}
\end{equation}
If \(w^c\nmid a_\nu\), apply both signs of \(\epsilon\)
to obtain
\[
 |(1-1/Q)\delta_{i+\ell}(\beta)
                   -\operatorname{cw}_i(\nu)|\le2c+1.
\]
The geometric sum in \eqref{average20-defect} gives
\(|\delta_i(\beta)|\le2n\).  The size assumption implies
\(2n\le Q\), so
\(|\delta_i-(1-1/Q)\delta_i|\le1\).
Moreover \(c\ge1\), because a coefficient is always
divisible by \(w^0\), and \(k\ge2\).
Thus \(2c+2\le3kc\), proving
\eqref{average20-copy-bound}.

For the degree assertion, each factor has degree at most
\(P^\ell\) in a given copy.  The product uses at most
\(\ell+1\) factors, an adjugate uses at most \(k-1\)
entries, each symmetric power uses \(n\) entries, and
there are \(N\) letters.  This gives the stated larger
bound \(Nnk(\ell+2)P^\ell\).
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/FrobeniusFactors}{L470-L576}{FrobeniusFactors},
\rangeref{New/UpperBound/ElementaryDivisors/FrobeniusFactors}{L579-L786}{FrobeniusFactors},
\rangeref{New/UpperBound/ElementaryDivisors/FrobeniusFactors}{L793-L816}{FrobeniusFactors}}
\end{proof}

\begin{checkpointlemma}[Contracting all copies except one]
\label{average20-contraction}
Let each \(l_j:O[X_{bc}]\to O\) be an integral linear
form invariant under Levi conjugation through \(\iota_j\).
Contract \(\mathcal S_g\rho(g)h\) by \(l_i\) in
every copy except \(j\), obtaining a vector of polynomials
\(F_g(X_j)\).  Under \eqref{average20-product-size}, if
\(w^c\nmid[X^\alpha](F_g)_\beta\), then
\begin{equation}
 \left|\frac{\operatorname{rw}(\alpha)}{P^\ell}
                              -\delta_{j+\ell}(\beta)\right|
                              \le t,\qquad t=3kc.
 \label{average20-contracted-bound}
\end{equation}
For \(g\in L\), changing the frame gives
\begin{equation}
 F_1(\iota_j(g)^{-1}X\iota_j(g))
                             =\rho(g)^{-1}F_g(X).
 \label{average20-frame-identity}
\end{equation}
Each entry of \(F_1\) has degree at most
\(D=Nnk(\ell+2)P^\ell\).
\end{checkpointlemma}

\begin{proof}
An invariant linear form kills any monomial whose row
and column weights differ.  To see this, conjugate by
the diagonal matrix with entries \((1+p)^{\varrho_b}\).
The element \(1+p\) is a unit of \(W\), since \(p\)
cannot be a unit there and \(W\) is local.  In \(O\)
it has infinite multiplicative order by characteristic
zero.  The monomial is multiplied by a nontrivial power
of \(1+p\); invariance and cancellation in the domain
force its image to be zero.

Expand the contracted coefficient as a finite sum.
If it is not divisible by \(w^c\), at least one
contributing full monomial \(\nu\) has a coefficient
not divisible by \(w^c\), has part \(\nu_j=\alpha\),
and has nonzero \(l_i(X^{\nu_i})\) in every other
copy.  Those other parts have equal row and column
weights, so
\(\operatorname{cw}_j(\nu)=\operatorname{rw}(\alpha)/P^\ell\).
Lemma~\ref{average20-copy-defect} proves
\eqref{average20-contracted-bound}.

For the frame identity, substitute
\(X_i\mapsto\iota_i(g)^{-1}X_i\iota_i(g)\) in the
original operator.  Moving the outer conjugations of
\eqref{average20-frame-factors} through each product
conjugates the even letter by \(\iota_s(g)\), and
the odd letter by \(\iota_s(g)^{-\mathsf t}\).
The Levi matrices preserve the deep and shallow rows,
so the two product lengths are respected.  Hence the
resulting operator is \(\rho(g)^{-1}\mathcal S_g\rho(g)\).
Contract in all copies other than \(j\); invariance of
their \(l_i\) removes their conjugations and proves
\eqref{average20-frame-identity}.  The degree assertion
follows from the last part of
Lemma~\ref{average20-copy-defect}, since contraction
cannot increase degree in the remaining copy.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/AveragingMap}{L234-L368}{AveragingMap},
\rangeref{New/UpperBound/ElementaryDivisors/AveragingMap}{L381-L449}{AveragingMap}}
\end{proof}

\begin{checkpointtheorem}[The cyclic averaging map]
\label{average20-cyclic-average}
Suppose
\begin{equation}
               Nk(\ell+2)n+n+k<P^\ell.
 \label{average20-average-size}
\end{equation}
For every positive integer \(c\), set \(t=3kc\) and
\[
 C_{c,t}=\{v\in O^{\mathcal B}:\quad
      (\rho(g)v)_\beta\in(w^c)\quad\text{whenever }g\in L
           \text{ and some }\delta_i(\beta)>3t\}.
\]
There is an integral matrix \(\mathrm{Av}\) on \(V\)
such that
\begin{equation}
 \mathrm{Av}(V)\subset C_{c,t},\qquad
 \langle\mathrm{Av}h,h'\rangle_b
     \equiv p^{Nc_0}\langle h,h'\rangle_b\pmod{w^c}
                  \quad(h\in V,\ h'\in\mathcal M).
 \label{average20-average-properties}
\end{equation}
Also \(\mathcal M+w^cV\subset C_{c,t}\).
\end{checkpointtheorem}

\begin{proof}
Take \(D=Nnk(\ell+2)P^\ell\).  Since \(N=2\ell\),
\eqref{average20-average-size} implies
\[
 D+k<(Nnk(\ell+2)+1)P^\ell\le P^{2\ell}=Q.
\]
Lemma~\ref{average20-one-matrix} gives a functional
\(I_j\) in each copy, for threshold \(2tP^\ell\)
and common multiplier \(z=p^{c_0}\).
For \(J\subset\mathbb Z/N\), let \(\mathrm{Av}_J\)
be obtained by contracting every entry of \(\mathcal S_1\)
with \(I_j\) for \(j\in J\) and with
\(z\operatorname{ev}_1\) for \(j\notin J\).
At the identity matrices the substitution is the identity,
so
\[
              \mathrm{Av}_{\varnothing}=p^{Nc_0}I_V.
\]
Put \(\mathrm{Av}=\mathrm{Av}_{\mathbb Z/N}\).

Fix \(g\in L\) and \(\beta\) with
\(\delta_i(\beta)>3t\), and choose \(j=i-\ell\).
The \(\beta\)-coefficient of \(\rho(g)\mathrm{Av}h\)
is \(I_j((F_g)_\beta)\), with all the other copies
contracted by their averages.  If a coefficient of
\((F_g)_\beta\) is not divisible by \(w^c\),
\eqref{average20-contracted-bound} forces its row weight
to exceed \(2tP^\ell\).  Such a monomial is killed by
\(I_j\).  All other coefficients already belong to
\((w^c)\).  This proves \(\mathrm{Av}(V)\subset C_{c,t}\).

To prove the pairing congruence, add one new copy
\(j\notin J\).  Use the family of forms for
\(\mathrm{Av}_J\) in all other copies and put
\[
                  \psi(X)=\sum_\beta h'_\beta b_\beta
                                                  (F_1)_\beta(X).
\]
This polynomial has degree at most \(D\).  Replacing
\(z\operatorname{ev}_1\) by \(I_j\) changes the
pairing by \(I_j(\psi)-z\psi(1)\).
For \(g\in L\), \eqref{average20-frame-identity}
expresses its conjugate coefficient as
\begin{equation}
 [X^\alpha]\psi(\iota_j(g)^{-1}X\iota_j(g))
  =\sum_\beta [X^\alpha](F_g)_\beta\,
                         \langle\rho(g)^{-1}e_\beta,h'\rangle_b.
 \label{average20-paired-coefficient}
\end{equation}
If \(\alpha\) has row weight above \(2tP^\ell\)
and a coefficient in this sum is not divisible by
\(w^c\), \eqref{average20-contracted-bound} gives
\(\delta_{j+\ell}(\beta)>t=3kc\ge3c\).
Lemma~\ref{average20-edge-defect} then makes the paired
factor divisible by \(w^c\).  Every summand of
\eqref{average20-paired-coefficient} is therefore
divisible by \(w^c\).
The congruence property of the one-matrix average applies
with \(J=(w^c)\), proving that this one-copy change
preserves the pairing modulo \(w^c\).
Telescope over a chain from the empty subset to all
copies to obtain \eqref{average20-average-properties}.

Finally \(w^cV\subset C_{c,t}\) by integrality of
\(\rho(g)\).  If \(v\in\mathcal M\) and
\(\delta_i(\beta)>3t\), then \(\delta_i(\beta)>3c\);
Lemma~\ref{average20-edge-defect} proves the other inclusion.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/AveragingMap}{L457-L503}{AveragingMap},
\rangeref{New/UpperBound/ElementaryDivisors/AveragingMap}{L512-L619}{AveragingMap}}
\end{proof}

\begin{checkpointtheorem}[An integral operator satisfying the edge congruences]
\label{average20-edge-condition}
Assume that the degree \(n\) satisfies
\begin{equation}
  0<\theta\le1,\qquad n^4\le Q,\qquad
       (Nk\log Q/\theta)^5P^{3r}\le n.
 \label{average20-large-degree}
\end{equation}
Take the same \(b,b'\) as in
Lemma~\ref{average20-multinomial}, and put
\[
  c=5Nc_0,\qquad t=3kc,\qquad C=C_{c,t}.
\]
Let \(\kappa=O/\mathfrak m_O\), and let \(S\)
be the subspace of \(\kappa^{\mathcal B}\) whose every
Levi translate has zero \(\beta\)-coefficient whenever
some \(\delta_i(\beta)>3t\).
Then the integral average above satisfies all the
original edge conditions:
\begin{gather}
 \mathcal M\subset C,\qquad w^cV\subset C,
                    \qquad\mathrm{Av}(V)\subset C,\label{average20-edge-images}\\
 \langle\mathrm{Av}h,h'\rangle_b
       \equiv p^{Nc_0}\langle h,h'\rangle_b\pmod{w^c}
                         \quad(h'\in\mathcal M),\label{average20-edge-congruence}\\
 w^{c-1}h\in C\ \Longrightarrow\ \bar h\in S,\label{average20-edge-residue}\\
 [\mathrm{GL}_k(W):\mathcal P_r]\dim_\kappa S
                               \le(1+\theta)D_V.\label{average20-edge-dimension}
\end{gather}
Here \(\mathcal P_r\) is the same block parahoric as
in the edge operator.
\end{checkpointtheorem}

\begin{proof}
The numerical consequences of
\eqref{average20-large-degree}, proved in
Lemma~\ref{local20-large-degree}, are
\[
 n<Q,\quad Nk(\ell+2)n+n+k<P^\ell,\quad
 2(k+1)\le t,\quad 3NktP^{2r}\le\theta n.
\]
Indeed \(t=3kc\), and Lemma~\ref{local20-large-degree} gives the
stronger inequality \(24Nk^2cP^{2r}\le\theta n\).
Theorem~\ref{average20-cyclic-average} gives
\eqref{average20-edge-images} and
\eqref{average20-edge-congruence}.

If \(w^{c-1}h\in C\), each prohibited coefficient
\(z=(\rho(g)h)_\beta\) satisfies
\(w^c\mid w^{c-1}z\).  Cancel \(w^{c-1}\ne0\)
to get \(w\mid z\).  Since \(w^2=p\) is not a unit,
\(w\in\mathfrak m_O\).  Reducing gives exactly the
defining conditions of \(S\), proving
\eqref{average20-edge-residue}.
Theorem~\ref{defect20-dimension}, applied
with threshold \(3t\) and the numerical inequalities
above, proves \eqref{average20-edge-dimension}.

The pairing multiplier here is \(p^{Nc_0}\); its
composition with the duality multiplier
\(b_\beta b'_\beta=p^{Nc_0}\) gives the near-inverse
scale \(p^{2Nc_0}\).  The congruence precision remains
\(w^{5Nc_0}\), and the residue test uses
\(w^{5Nc_0-1}\).  Moreover
\(w^{5Nc_0-1}\in p^{2Nc_0}\mathfrak m_O\), since
\(Nc_0\ge2\).  These are the original scales used
by the primitive edge factorization and the
elementary-divisor estimate.
\proofcode{}{\rangeref{New/UpperBound/ElementaryDivisors/ElementaryDivisorTheorem}{L617-L735}{ElementaryDivisorTheorem}}
\end{proof}

\subsection{The CM parameter and the valuation of nonsplit jets}
\label{jet20-section}

We retain the normalized CM curve, theta function and parameter
$y$ used in Theorem~\ref{cm18-differential-ring}.  Write
$x=\wp(z+t)-\wp(t)$, $g=-\log\theta$, and
$\mathcal A=R[[y(z)]]$, where $R=\mathcal O_{\mathbb C_p}$.
Thus
\[
 y^2+a_1xy=x^3+x,\quad
 x'=2y+a_1x,\quad y'=1+3x^2-a_1y,\quad
 g''=g''(0)+x .
\]
All these identities use the original analytic coordinate.
For a nonsplit prime put
\[
 (e,\nu,q,\rho)=
 \begin{cases}
 (2,1,p^2,(p^2-1)^{-1}),&p\text{ inert},\\
 (1,\tfrac12,p,(2p-2)^{-1}),&p=d.
 \end{cases}
\]
Every prime dividing $q_1$, and every prime below $13$, splits
in the quadratic field \(K\) by the choice of \(Q,d\).
Consequently the nonsplit primes considered here satisfy
$p\ge13$ and $p\nmid q_1$.

\begin{checkpointlemma}[A nonsplit parameter with an explicit theta exponent]
\label{jet20-cm-normal}
There are $\varpi,\pi\in R$ of valuations $\rho,\nu$,
and $S,\psi\in XR[[X]]$, such that
\begin{equation}
 S-S^q\equiv X,\qquad
 \psi\equiv u_0X^2+u_1S^{p+1}+u_2S^{p+q}\pmod{\pi}.
 \label{jet20-normal-congruences}
\end{equation}
In the inert case $u_0=0$ and $u_1$ is a unit.
For every integer $n\ge1$ prime to $p$ there are a unit
$N_p\in R^\times$ and $\kappa\in\mathbb C_p$ with
\[
                     v_p(\kappa)=\frac1{p-1}-\nu
\]
such that, simultaneously for every $ny_0\in\Lambda$,
\begin{equation}
       (T_{y_0}^{(1)}\theta)(\varpi X)
        =\exp\{\kappa\psi(N_pX)\}\,V_{y_0}(N_pX),
                 \qquad V_{y_0}\in R[[X]].
 \label{jet20-translated-normal}
\end{equation}
The same $\varpi,S,\psi,N_p,\kappa$ works for all those
translates.  The assertion is coefficientwise in formal
series and requires no convergence on the unit disc.
\end{checkpointlemma}

\begin{proof}
Put $Q=q-1$ in this proof only.
By Lemmas~\ref{cm18-isogeny-factor} and
\ref{cm18-logarithmic-denominator}, the integral ring
$\mathcal A$ is preserved by every CM endomorphism and by
$d/dz$.  Its endomorphism and isogeny-factor identities
extend from $\mathcal O_K$ to its completion at $p$:
each coefficient is a polynomial in the multiplying scalar
and its conjugate, and $R$ is closed.
For a $Q$-th root of unity $\zeta$ the norm is
$\zeta^{p+1}$.  This is the unramified quadratic norm
in the inert case.  In the ramified case $\zeta\in\mathbb Q_p$
and $\zeta^{p+1}=\zeta^2$.

Average the original parameter to obtain
\[
        T(z)=Q^{-1}\sum_{\zeta^Q=1}\zeta^{-1}y(\zeta z).
\]
It belongs to $\mathcal A$ and has linear coefficient one
as a series in $y$.  Hence $\mathcal A=R[[T]]$.
Also $T'$ is an $\mathcal A$-unit.  Its inverse series
has the form
\[
 Z(T)=T+\sum_{j\ge1}z_{1+jQ}T^{1+jQ},\qquad Z'\in R[[T]],
 \tag{*}
\]
by $\mu_Q$-equivariance and $Z'=1/T'(Z)$.

Let $\alpha=p$ in the inert case and
$\alpha=\sqrt{-d}$ in the ramified case.
The reduction of this endomorphism on the good elliptic
curve is purely inseparable of degree $q$.
For the ramified degree-$p$ isogeny this follows from its
zero tangent map.  In the inert case an ordinary reduction
would have an \'{e}tale $p$-torsion quotient of order $p$;
the unital action of $\mathcal O_K/p=\mathbb F_{p^2}$
on that quotient would give a unital homomorphism
$\mathbb F_{p^2}\to\mathbb F_p$, which is impossible.
Thus $[p]$ has inseparable degree $p^2$.
In the integral $T$-coordinate the coefficient $f_q$ at
degree $q$ of its formal endomorphism is consequently a unit.
Equivariance excludes intermediate degrees, so comparison
of degree $q$ in $Z(F_\alpha(T))=\alpha Z(T)$ gives
\[
                  (\alpha-\alpha^q)z_q=f_q,\qquad
                  v_p(z_q)=-\nu .
\]
Choose $\varpi^Q=-1/z_q$ and put $\pi=\varpi^Q$.
Then $v_p(\varpi)=\nu/Q=\rho$.

The integral derivative in (*) gives
$v_p(z_{1+jQ})\ge-v_p(1+jQ)$.
For $j\ge2$ one has
$v_p(1+jQ)\le(j-1)\nu$.
For $e=2$, the case $j=2$ is a unit and
$1+j(p^2-1)<p^j$ for $j\ge3$.
For $e=1$, $j=2,3$ give units, while
$1+j(p-1)<p^{1+\lfloor(j-1)/2\rfloor}$ for $j\ge4$.
These inequalities give the stated valuation bound in each
case.  Therefore
\[
       \varpi^{-1}Z(\varpi X)\equiv X-X^q\pmod\pi
\]
and this series is integral.  Its compositional inverse
is $S(X)=T(\varpi X)/\varpi\in XR[[X]]$.
This proves the first congruence in
\eqref{jet20-normal-congruences}.

Let $\mathcal P$ retain the degrees congruent to $p+1$
modulo $Q$, and set
\[
       \kappa_0=\varpi^{p+1}/p,\qquad
       \psi(X)=\kappa_0^{-1}(\mathcal P g)(\varpi X).
\]
Here is an explicit bound on every coefficient of this
series.  Set
\[
 M=(g-g''(0)z^2/2)\circ Z,\qquad
 A=(g'-g''(0)z)\circ Z.
\]
Then $M'=AZ'$, $A(0)=0$, and
$A'=(x\circ Z)Z'\in R[[T]]$.
For $D_j=p+1+jQ$ with $j\ge0$, a contribution to
$[T^{D_j}]M$ uses $[T^i]A$ and $[T^{hQ}]Z'$,
where $i=p+(j-h)Q>0$.
After division by $D_j$ and the scaling, its valuation
is at least
\begin{equation}
 1+j\nu-v_p(D_j)-v_p(i)+v_p([T^{hQ}]Z').
 \label{jet20-coefficient-bound}
\end{equation}
The last summand is nonnegative, and for $h=1$ it is
$v_p(qz_q)=\nu$.
If $e=1$ the additional possibility $h=j+1$ has $i=1$;
its coefficient is zero because $A$ starts in degree three.
All other terms have $0\le h\le j$.

For $j=0$ the bound is nonnegative.
For $j=1$, $v_p(D_j)=1$; the only positive valuation of
$i$ occurs at $h=1$, when $i=p$, and the extra $\nu$
in $[T^Q]Z'$ makes the bound nonnegative again.
For $2\le j\le7$, $D_j$ is a unit and $i$ is divisible
by $p$ only when $i=p$.  The bound is then at least
$j\nu\ge\nu$.
For $j\ge8$, both $D_j$ and $i$ are at most $(j+2)q$,
so the bound is at least
\[
 1+j\nu-2\log_p((j+2)q)\ge\nu .
\]
To check the last inequality uniformly, its weakest case
is $p=13,\nu=\tfrac12$; at $j=8$ it is strict, and
the derivative of
$1+(j-5)/2-2\log_{13}(j+2)$ is positive for $j\ge8$.
Thus only degrees $p+1$ and $p+q$ can remain modulo
$\pi$ in $\kappa_0^{-1}(\mathcal P M)(\varpi X)$.

The equivariance of $Z$ means that projection by
$\mathcal P$ commutes with substitution by $Z$ or $T$.
Substituting $S$ therefore gives the two displayed
nonquadratic terms in \eqref{jet20-normal-congruences}.
The original quadratic term is retained only in the
ramified case.  Its coefficient is integral because
$v_p(g''(0))\ge-\nu$, by
Lemma~\ref{cm18-logarithmic-denominator}, and
$v_p(\kappa_0^{-1}\varpi^2)=\nu$ in that case.
This proves integrality of $\psi$ and its claimed shape.

For inert $p$, the coefficient of $S^{p+1}$ is
\[
                     u_1=[z^{p-1}]x/(p+1).
\]
It is a unit.  Indeed $Z=T+O(T^{p^2})$, so the functional
$\lambda(f)=[z^{p-1}]f\bmod\mathfrak m_R$ annihilates
$f'$ for every $f\in\mathcal A$: below degree $p^2$ the
coordinate change is the identity, and differentiation
in degree $p$ supplies the factor $p$.
The cubic gives
\[
 (x^a x')'=(4a+6)x^{a+2}
          +(a+1)a_1^2x^{a+1}+(4a+2)x^a .
\]
If $\lambda(x)=0$, starting with $\lambda(1)=0$ and using
$0\le a\le(p-5)/2$ would imply
$\lambda(x^{(p-1)/2})=0$.  Each $4a+6$ is a unit in
this range: it is an even positive integer smaller than
$2p$, and cannot equal the odd integer $p$.
But $x=z^2+O(z^4)$ makes this last coefficient equal to
one, a contradiction.

It remains to recover the original translated theta,
without changing its scalar.  The endomorphism factor
for $\zeta^{-1}$, evaluated at $\zeta z$, shows that
\[
 \prod_{\zeta^Q=1}
 \exp\{\zeta^{-(p+1)}g(\zeta z)-g(z)\}
       =\exp\{Q(\mathcal P g-g)(z)\}
                         \in\mathcal A^\times .
\]
Put $n_0=nQ$.  The translated isogeny identity
\eqref{cm18-translated-isogeny} gives
$(T_{y_0}^{(1)}\theta)(n_0z)=\theta(z)^{n_0^2}R_{y_0}(z)$
with $R_{y_0}\in\mathcal A$.
Raise the preceding unit to the integer $n_0^2/Q$.
It replaces $\theta(z)^{n_0^2}$ by
$\exp(-n_0^2\mathcal P g(z))$ times an $\mathcal A$-unit.
Every element of $\mathcal A$ becomes integral at
$z=\varpi X$, because $T(\varpi X)=\varpi S(X)$.
With
$N_p=n_0^{-1}$ and $\kappa=-n_0^2\kappa_0$ this proves
\eqref{jet20-translated-normal}.
Finally
\[
 v_p(\kappa)=v_p(\kappa_0)
   =(p+1)\nu/(q-1)-1=1/(p-1)-\nu .
\]
The choices $n_0,N_p,\kappa$ depend only on the common
prime-to-$p$ torsion order, not on the translate.
\proofcode{, formal context}{\rangeref{New/Derivatives/FormalGroup/ThetaProducts}{L105-L288}{ThetaProducts},
\rangeref{New/UpperBound/Divisibility/LocalDivisibility}{L494}{LocalDivisibility}}
\end{proof}

\begin{checkpointlemma}[Cancellation of the Frobenius terms]
\label{jet20-couplings}
Let $u_a\in E$ be integral above $p$ and satisfy
\[
       \sum_a\tau(u_a)\overline{\sigma(u_a)}
                              =M\delta_{\tau\sigma},
                       \qquad p\nmid M .
\]
Multiplicities are allowed by repeating the vectors.
For $\beta\in R$, put
$z_{\tau,a}=\beta\,\iota(\overline{\tau(u_a)})$.
Let $I_p^\circ$ be the odd nonnegative integers if $p$ is
inert and all nonnegative integers if $p=d$.
Then, in $R/(\pi)$,
\begin{equation}
 \sum_a z_{\tau,a}^{p^j}z_{\sigma,a}
     =\beta^{p^j+1}M\,{\bf1}_{\,\sigma=[-p^j]\tau}
                       \qquad (j\in I_p^\circ).
 \label{jet20-frame-coupling}
\end{equation}
For matrix variables define
\[
 L_{a,c}(X)=\sum_\tau z_{\tau,a}X_{\tau,c},
 \qquad \Psi(X)=\sum_{a,c}\psi(L_{a,c}(X)).
\]
If integral series $Z_{\tau,c}$ have zero constant term
and satisfy, modulo $\pi$ and terms of degree $>B$,
\[
 \Gamma_j(Z):=\sum_{\tau,c}
          Z_{\tau,c}^{p^j}Z_{[-p^j]\tau,c}=0
       \quad(j\in I_p^\circ,\ p^j\le B),
\]
then $\exp(\kappa\Psi(Z))$ is integral through degree $B$.
For inert $p$ and unit $\beta$, the reduction modulo
$\mathfrak m_R$ of $\partial_{X_{\sigma,c}}\Psi$ has
nonzero coefficients exactly at the monomials
$X_{\tau,c}^{p^j}$ with $j$ odd and
$\sigma=[-p^j]\tau$, and all of those coefficients are units.
\end{checkpointlemma}

\begin{proof}
On the cyclotomic generator, Frobenius applied to the
conjugate embedding multiplies its exponent by $-p^j$.
On $\mathcal O_K$, odd Frobenius in the inert case
cancels conjugation.  At $p=d$, conjugation is trivial
modulo $\pi$, and the image of $\mathcal O_K$ is the
prime field.  These identities extend to all elements
integral above $p$: the extension by the cyclotomic root
is unramified there, and any clearing integer can be
chosen prime to $p$.
Thus
$\iota(\overline{\tau(u_a)})^{p^j}
\equiv\iota(([-p^j]\tau)(u_a))\pmod\pi$.
The frame identity proves \eqref{jet20-frame-coupling}.

Work in the ring truncated above degree $B$, modulo
$\pi$.  It has characteristic $p$, and series of
positive order are nilpotent.  Thus
$S(L)=\sum_{i\ge0}L^{q^i}$ is a finite sum in this ring.
Equation~\eqref{jet20-frame-coupling} and the hypotheses
give $\sum_{a,c}L_{a,c}(Z)^{p^j+1}=0$ for every required
$j$; terms with $p^j>B$ vanish by degree.
Every summand in
$\sum_{a,c}S(L_{a,c}(Z))^{p+1}$ is a Frobenius power
of one of these expressions.
The difference of its two Frobenius exponents is odd
when $e=2$, and unrestricted when $e=1$.
The same holds for the exponent $p+q$.
The quadratic term is absent in the inert case and is
covered by $j=0$ in the ramified case.
Therefore $\Psi(Z)$ is divisible by $\pi$ through the
required degree.  The $n$-th term of its exponential has
valuation at least
$n/(p-1)-v_p(n!)\ge0$, since
$v_p(\kappa\pi)=1/(p-1)$.  This proves integrality.

In the inert residue field $S'=1$, and differentiation
kills $S^{p+p^2}$.  Hence
\[
 \partial_{X_{\sigma,c}}\Psi
   =u_1\sum_{\substack{j\ge1\\j\ {\rm odd}}}
       \sum_\tau\Bigl(\sum_a
           z_{\sigma,a}z_{\tau,a}^{p^j}\Bigr)X_{\tau,c}^{p^j}.
\]
The displayed monomials are distinct.
Their asserted supports and unit coefficients follow
from \eqref{jet20-frame-coupling} and the unit $u_1$.
\proofcode{}{\rangeref{New/Derivatives/FormalGroup/ThetaProducts}{L105-L288}{ThetaProducts},
\rangeref{New/Derivatives/Divisibility/NormalForm}{L211-L300}{NormalForm}}
\end{proof}

\begin{checkpointcorollary}[The coupled condition for the standard data]
\label{jet20-original-data}
For a small nonsplit prime $p$, every level-one standard
datum of the original theta kernel, at its prescribed
$\operatorname{jetScale}$ and its extra scalar
$\bar\pi_M$, satisfies the bounded-degree integrality
conclusion of Lemma~\ref{jet20-couplings}.
In any other integral bases of the same source and target lattices, the
conclusion holds with the Hermitian pairing, the polynomials $\Gamma_j$
of Lemma~\ref{jet20-couplings}, and the Weyl lattices expressed in the
new coordinates.
Here level one means membership in $\mathcal S_1$ in the
notation of Lemma~\ref{cm18-vacuum-inversion}.  Since $p\nmid M$, one
equivalently may use the prescribed
$\mathcal S_{\pi_M}$ or any $\mathcal S_\delta$ with
$\delta$ a unit above $p$.
\end{checkpointcorollary}

\begin{proof}
Apply the integrality in Theorem~\ref{vac20-original-bound} and
the finite inversion of Lemma~\ref{cm18-vacuum-inversion}.
Because $p\nmid q_1$, the lattice $\mathfrak a_0$ and
its inverse different are integral units above $p$.
Choose the square frame with $p\nmid b$ and put
$u_a=w_a/b$, giving $M=1$.
The original finite theta series is an integral linear
combination of products in
\eqref{cm18-frame-translated-series}.
Every shift has a common torsion order prime to $p$:
its finite rational translation and the frame vectors
are integral above $p$, so their trace denominators
can be cleared by such an integer.

Apply Lemma~\ref{jet20-cm-normal} with that common order.
It gives the same exponential part for every product;
the translated factors contribute only integral series.
The scale conversion in Theorem~\ref{cm18-normalized-jets}
is exact:
$j_0=(A_0/\Omega_0)P_{\rm loc}$.
At these primes $P_{\rm loc}$ is a unit, since the
relative different is a unit and the normalized period
root is a unit by Lemma~\ref{cm18-period-lattice}.
The extra scalar $\bar\pi_M$ is a unit because $p\nmid M$.
Thus the coefficient $\beta=P_{\rm loc}\bar\pi_M N_p$
is a unit, and Lemma~\ref{jet20-couplings} applies in
precisely the original variables.  The integral
coefficients from finite inversion preserve the bound.

To see the coordinate assertion, let $T$ carry the new coordinates
to the standard coordinates on the matrix variables. In the new
coordinates the coupling is $\Gamma_j\circ T$. Thus a tuple $Z$ in
these coordinates satisfies the required equations precisely when
$TZ$ satisfies them in the standard frame. Substitution by $T$ and by
$T^{-1}$ preserves integrality through each degree, since both matrices
are integral. For changes of finite unitary point,
Lemma~\ref{cm18-schur-gauge} transports the data and the Weyl gauges
by equivariance. This gives the bound at the points used below.
\proofcode{}{\src{New/Derivatives/Vacuum/Divisibility}{170}{exists_hasNormalForm_jetSeries},
\src{New/UpperBound/Kernels/ThetaLiftGauge}{186}{omega_mem_raises_of_schurJet_le}}
\end{proof}

\begin{checkpointtheorem}[The charged Schur jet bound]
\label{jet20-schur-bound}
Let $\kappa_{\tau,h}$ count columns of height $h<N$,
where $N$ is the target rank and $\kappa_{\tau,0}=0$.
Assume the original fitting condition with the source
rank $n$: every polynomial column has height at most
$n$, with its determinant column included, and the
common determinant twist is factored out.
Put $B=\sum_{\tau,h}h\kappa_{\tau,h}$.
Choose a set $S$ of embeddings whose height-one columns
are to be erased, and define
\[
 t_\tau={\bf1}_{\tau\notin S}\kappa_{\tau,1},
 \qquad r_\tau=\sum_{h\ge2}\kappa_{\tau,h},
 \qquad B_\tau=\sum_{h\ge2}h\kappa_{\tau,h}.
\]
For $\tau_j=[-p^j]\tau$ set
\[
 C_{j,\tau}
 =\min(t_\tau/p^j,r_{\tau_j}+t_{\tau_j})
       +r_\tau/p^j+\min(B_\tau/p^j,B_{\tau_j}).
\]
Let $g_{\tau,h,b}\ge0$ be integer row charges, with a
positive charge at one end of every pair exempted by
erasing height-one columns: a pair of heights $1,h$
at $\tau,\tau_j$ is exempt if
$\tau\in S$, or if $h=1$ and $\tau_j\in S$.
For a column-strict target tableau $T$ put
$m_T=\sum_{\text{boxes of }T}g_{\tau,h,b}$.
Every corresponding entry of the original Schur jet
matrix has valuation at least
\begin{equation}
 \gamma_p B-\nu
       \sum_{\substack{j\in I_p^\circ\\p^j\le B}}
                              \sum_\tau C_{j,\tau}
       -fN^3(1+\lfloor\log_p B\rfloor)-m_T ,
 \label{jet20-charged-raw}
\end{equation}
where $\gamma_p=1/(p-1)-\rho$.
For $B=0$ the assertion is interpreted with zero
determinant cost and the logarithmic error
$fN^3$, and follows from integral constant values.
\end{checkpointtheorem}

\begin{proof}
Fix integral auxiliary entries $Y_{\tau,a,i}$.
For each height $h$ replace the first $h$ directions
by their product with one matrix $M_{\tau,h}\in M_h(R)$.
We can choose these matrices of nonzero determinant
so that every nonexempt pairing
$\sum_a m_a^{p^j}m'_a$ is divisible by $\pi$ and
\begin{equation}
 \sum_{\tau,h}\kappa_{\tau,h}v_p(\det M_{\tau,h})
       \le\nu\sum_{\substack{j\in I_p^\circ\\p^j\le B}}
                                      \sum_\tau C_{j,\tau}.
 \label{jet20-direction-cost}
\end{equation}
Here is the elimination and its cost.
An integral linear functional on $h$ directions can be
made divisible by a scalar $c\in R$ at determinant cost
at most $v_p(c)$: choose an entry of smallest valuation,
eliminate the other entries by unimodular row operations,
and multiply that one remaining row by $c$.
The zero functional needs no change.

For fixed $(j,\tau)$ write $P_j=p^j$ and choose
$\pi_j^{P_j}=\pi$.
For a height-one source outside $S$, either scale that
direction by $\pi_j$, or impose one $\pi$-divisibility
condition on every target height not exempted.
The weighted determinant costs are respectively
$\nu t_\tau/P_j$ and
$\nu(r_{\tau_j}+t_{\tau_j})$; choose the cheaper.
For source height at least two against target height
one, take $P_j$-th roots in $R$ of the coefficients of
the original target direction and impose one
$\pi_j$-divisibility condition on each source height.
Raising it to $P_j$ in $R/(\pi)$ gives the desired
pairing.  A later change of a height-one target is
only a scalar, so it preserves this condition.
The total cost is at most $\nu r_\tau/P_j$.
For two heights at least two, scale all source
directions by $\pi_j$ or all target directions by
$\pi$, whichever is cheaper; this costs
$\nu\min(B_\tau/P_j,B_{\tau_j})$.
These choices cover every nonexempt pair.
Previously imposed congruences survive subsequent
integral changes of directions, since Frobenius is
additive in $R/(\pi)$.  There are only finitely many
required pairs.  Composing the changes proves
\eqref{jet20-direction-cost}.

Introduce variables $X_{\tau,b,h,i}$, $i<h<N$, and set
\[
 Z_{\tau,b,a}
   =\sum_{h,i<h}X_{\tau,b,h,i}\,
        p^{g_{\tau,h,b}}(M_{\tau,h}Y_{\tau,a,\bullet})_i.
\]
Every coefficient of every required coupling
$\Gamma_j(Z)$ is either a cancelled nonexempt pairing,
or contains a factor $p$ because one end is charged.
Since $\pi\mid p$, all couplings vanish modulo $\pi$.
Corollary~\ref{jet20-original-data} therefore says that
the substituted theta series at $\varpi Z$ is integral
through degree $B$.

Apply to it the product of the column-minor differential
operators of $T$, using the $h$-th family for columns
of height $h$.  It is homogeneous of degree $B$ with
integer coefficients, in at most $fN^3$ variables.
For each differential monomial of degree $B$,
Legendre's formula gives
\[
 \sum_u v_p(d_u!)
   =\frac{B-\sum_us_p(d_u)}{p-1}
   \ge\frac B{p-1}-fN^3(1+\lfloor\log_p B\rfloor).
\]
Thus its value on the integral substituted series has
at least this valuation.

The chain rule identifies that value with the jet
along the product of minors of $zY$, times exactly
\[
       \varpi^B p^{m_T}
          \prod_{\tau,h}(\det M_{\tau,h})^{\kappa_{\tau,h}}.
\]
Each column contributes its determinant, and each
chosen row contributes its stated charge.
Constant-coefficient differential operators commute,
so repeated auxiliary variables do not alter the
identity.  Division by this factor and
\eqref{jet20-direction-cost} give
\eqref{jet20-charged-raw} for every integral $Y$.

The coefficients of a polynomial over $\mathbb C_p$
have the same valuation lower bound if all integral
evaluations do: otherwise divide by a coefficient of
least valuation and reduce modulo $\mathfrak m_R$;
the resulting nonzero polynomial is nonzero at some
point of the infinite residue field.
Expand the product of minors of $zY$ in the standard
tableau polynomials in $Y$.  These have distinct
diagonal leading monomials with leading coefficient
one.  Indeed those monomials record the multiset in
each tableau row, and weak increase in each row
recovers the tableau from these multisets.
Successive leading-term subtraction therefore
extracts each tableau coefficient integrally.
Those coefficients are precisely the Schur matrix
entries.  This proves the asserted bound without a
Young-symmetrizer denominator.
If the chosen Weyl basis is written as the standard
tableau polynomial times its common determinant power,
that common factor has monic leading term as well.
Multiplication by it preserves distinct leading monomials
and the same integral extraction argument; no determinant
power is divided out inside the coefficient ring.
\proofcode{}{\rangeref{New/Derivatives/Divisibility/NullFrames}{L113-L444}{NullFrames},
\rangeref{New/Derivatives/Divisibility/Count}{L571-L743}{Count}}
\end{proof}

\begin{checkpointcorollary}[A valuation bound for the Schur jets]
\label{jet20-predicted}
Let $\kappa^\circ$ be $\kappa$ with its height-one
columns at $S$ removed, and let $B^\circ$ be its box
count.  Put $\tau_j=[-p^j]\tau$ and
$I_p=I_p^\circ\cap\mathbb Z_{>0}$.
Define
\[
 \begin{split}
 \operatorname{Pred}_p(\kappa^\circ)
 ={}&\nu\sum_{j\in I_p}\sum_\tau
   \left[
     (t_\tau/p^j-t_{\tau_j}-r_{\tau_j})_+
     +(B_\tau/p^j-B_{\tau_j})_+-r_\tau/p^j
   \right]\\
 &-{\bf1}_{p=d}\frac12
       \sum_\tau\left[
          \min(t_\tau,t_{\tau_0}+r_{\tau_0})
                 +r_\tau+\min(B_\tau,B_{\tau_0})\right].
 \end{split}
\]
Every charged Schur jet entry has valuation at least
\begin{equation}
 \operatorname{Pred}_p(\kappa^\circ)
       +\gamma_p(B-B^\circ)
       -fN^3\{1+\log_p\max(B,1)\}-m_T .
 \label{jet20-predicted-bound}
\end{equation}
Denote the sum of the first three terms of
\eqref{jet20-predicted-bound} by
\(\operatorname{divisibilityBound}(p,j,S)\), where \(S\) specifies
the embeddings at which height-one columns are removed. For the
unmarked kernel, take \(S=\varnothing\) and \(m_T=0\). Its
valuation increases by at least
\(\operatorname{divisibilityBound}(p,j,\varnothing)\).
At a marked neighbor the loss is at most
\[
 \sum_{w\in\Lambda}A_w+
 r_p\sum_{\tau\in S_\Lambda}\operatorname{lowColumns}_j(\tau)
       -\operatorname{divisibilityBound}(p,j,S_\Lambda),
\]
with the original transported Weyl gauges.
\end{checkpointcorollary}

\begin{proof}
All $C_{j,\tau}$ are nonnegative and are dominated by
$(t_\tau+r_\tau+B_\tau)/p^j$, so their sums converge.
For positive $j$ the identity
$u-\min(u,v)=(u-v)_+$ gives, term by term,
\[
 \frac{t_\tau+B_\tau}{p^j}-C_{j,\tau}
   =(t_\tau/p^j-t_{\tau_j}-r_{\tau_j})_+
     +(B_\tau/p^j-B_{\tau_j})_+-r_\tau/p^j.
\]
Moreover
$\gamma_p=\nu\sum_{j\in I_p}p^{-j}$.
The additional $j=0$ deduction occurs only when
$p=d$, where $\nu=\tfrac12$.
Summing proves the exact identity
\[
       \gamma_p B^\circ-\nu
              \sum_{j\in I_p^\circ}\sum_\tau C_{j,\tau}
                         =\operatorname{Pred}_p(\kappa^\circ).
\]
Replace the finite deduction in
\eqref{jet20-charged-raw} by this larger infinite one,
and bound the integer logarithm by
$\log_p\max(B,1)$.  This proves
\eqref{jet20-predicted-bound}.

For the unmarked kernel take \(S=\varnothing\) and all charges
zero. For a marked neighbor apply
Lemma~\ref{local20-neighbor-charge}; the sum of its
charges and diagonal weight exponents is bounded there
by $\sum_wA_w+r_p\sum_{\tau\in S_\Lambda}
\operatorname{lowColumns}_j(\tau)$.
The determinant twists cancel by
Lemma~\ref{local20-mark-balance}.
Apply Corollary~\ref{jet20-original-data} in the standard frame.
Under changes of frame use its transported coupling polynomials.
Lemma~\ref{cm18-schur-gauge} then carries the entrywise bounds to the
Weyl gauges at the finite points.
\Slink{New/Derivatives/Divisibility/Count}{L405-L568}{The exact predicted-divisibility formula};
\Slink{New/Derivatives/Vacuum/Divisibility}{L202-L270}{The prescribed normalized Schur jets};
\Slink{New/UpperBound/Divisibility/ValuationAtNonSplitPrimes}{L59-L76}{The unmarked gain};
\Slink{New/UpperBound/Divisibility/ValuationAtNonSplitPrimes}{L289-L365}{The marked-neighbor gauge}.
\proofcode{}{\rangeref{New/Derivatives/Divisibility/Count}{L405-L568}{Count},
\rangeref{New/Derivatives/Vacuum/Divisibility}{L202-L270}{Divisibility},
\rangeref{New/UpperBound/Divisibility/ValuationAtNonSplitPrimes}{L289-L365}{ValuationAtNonSplitPrimes}}
\end{proof}

\paragraph{The coefficient in the original coordinate.}
A related parameter calculation appears in the
\href{https://github.com/yuiyuiui/Natural-Language-Proof-Generalized-Riemann-Hypothesis/blob/163ad1f1289299b14dad7f48aa292cd5f85c69ca/sections/derivatives.tex}
{coupled-derivatives reconstruction}. In the coordinate of
Lemma~\ref{jet20-couplings}, let $p$ be inert and $\beta$ a unit.
For odd $j\ge1$ and $\sigma=[-p^j]\tau$, the coefficient of
$X_{\tau,c}^{p^j}$ in the derivative $\partial_{X_{\sigma,c}}\Psi$
of the normalized exponent reduces to $u_1\beta^{p^j+1}M$ in
$R/\mathfrak m_R$. This is nonzero by \eqref{jet20-frame-coupling}
and the unit property of $u_1$.

\paragraph{From the nonsplit jet estimate to the local modules.}
\label{local20-chain-section}
We apply \eqref{jet20-predicted-bound} with the Weyl gauges and Hecke
operators of \eqref{short37-local-input}. At stage \(0\le j<m\) put
\(N=n_{j+1}\). In the diagram at \(\tau\), let \(c_\tau\) count
the columns of heights \(2,\ldots,N-1\) and let \(l_\tau\) count
their boxes (\(\operatorname{lowColumns}_j(\tau)\) and
\(\operatorname{lowBoxes}_j(\tau)\) in Lean). Put
\[
 w_\tau=\begin{cases}a/x,&\tau\in\Phi_b,\\a/x_1,&\tau\notin\Phi_b.
             \end{cases}
\]
Put $I_p=\{1,3,5,\ldots\}$ when $p$ is inert, and
$I_d=\{1,2,3,\ldots\}$.  Let $v_p^\circ=1$ in the
inert case and $v_d^\circ=1/2$, and write
$\tau_e=[-p^e]\tau$ and
$\gamma_p=v_p^\circ\sum_{e\in I_p}p^{-e}$.
The original gain is
\[
 \frac{g_p}{m}
   =\sum_{\tau\in\Phi_a}s_p(a,\tau)
        +k\sum_{\tau\in\Phi}s_p(w_\tau,\tau),\qquad
 s_p(y,\tau)=v_p^\circ\sum_{e\in I_p}
                            (y/p^e-w_{\tau_e})_+.
\]
For $S\subset\Phi$ set $t_\tau=a1_{\Phi_a\setminus S}(\tau)$.
The divisibility bound $D_{p,j}(S)$ is the expression in
\eqref{jet20-predicted-bound}, before the neighbor charge:
the predicted divisibility for the diagrams with these
height-one columns, plus $\gamma_pa|\Phi_a\cap S|$, minus
$fN^3(1+\log_p\max(B,1))$.  Here $B$ counts all original
boxes below height $N$.

\begin{checkpointlemma}[The arithmetic comparison loses only collisions]
\label{local20-only-collisions}
For every sufficiently large datum in
\S\ref{data-existence-human}, uniformly for every small
nonsplit prime $p<x_1$, every stage $j<m$, and every
$S\subset\Phi$,
\[
 D_{p,j}(S)\ \ge\ \frac{g_p}{m}-\mathcal D_p(S)
       +v_p^\circ|\Phi_a\cap S|\frac a{x_1}
       -\frac{5fa}{mp}.
\]
\end{checkpointlemma}

\begin{proof}
Put $E_0=x^{60}$ and $u=a/(mp)$.  The original diagrams
satisfy
\begin{equation}
 kw_\tau\le l_\tau\le kw_\tau+E_0,
       \qquad c_\tau\le w_\tau+E_0.
 \label{local20-diagram-errors}
\end{equation}
Indeed the columns of least low height $k$ have count at
least $w_\tau$ and at most the first lift weight.  This
weight differs from $w_\tau$ by a fixed multiple of the
gap $2R^8=O(x^{40})$, where $R\asymp x^5$ is the final
rank parameter.  At every other low height the count is
at most that gap.  There are at most $N\le x^6$ heights;
summing their counts and their height-weighted counts
gives errors $O(x^{52})\le E_0$.  Also
$B=a|\Phi_a|+\sum_\tau l_\tau$.

The following elementary estimates all hold uniformly:
\begin{equation}
 \gamma_pc_\tau\le u,\qquad
 2v_p^\circ hE_0\le u,\qquad
 N^3(1+\log_p\max(B,1))\le u,
 \label{local20-five-errors}
\end{equation}
where $h=\lceil\log_p x_1\rceil$.
For the first, use $\gamma_p\le2/p$ and
$2m(a/x+E_0)\le a$.  For the second use
$h\le1+\log_2x_1$, $p<x_1$, and
$2m x_1(1+\log_2x_1)E_0=o(a)$.
For the third, \eqref{local20-diagram-errors} gives
$\log\max(B,1)=O(L+\log x)$, uniformly in the stage;
therefore $m x_1N^3(1+\log_2\max(B,1))=o(a)$.
For either choice of cutoff the logarithms of these two numerators
are $O(\log x_1+\log x+\log(1+L))=o(L)$, since $m,N,E_0$ grow
at most polynomially in $x$ and $L\asymp(\log x_1)^6$.
As $\log a\ge L$, the estimates are uniform in $p,j,S$.

For each $e\in I_p$ put $A=a/p^e$.  The
one-Lipschitz property of $z\mapsto z_+$ and
\eqref{local20-diagram-errors} give
\begin{align*}
 &1_{\Phi_a}(\tau)(A-w_{\tau_e})_+
       +1_{\{e=1,\,\tau\in\Phi_a\cap S\}}a/x_1\\
 &\hspace{1em}\le
 (t_\tau/p^e-t_{\tau_e}-c_{\tau_e})_+
   +1_{\Phi_a\cap S}(\tau)A
   +1_{\{(\tau,e)\text{ is a collision outside }S\}}A+E_0,\\
 &k(w_\tau/p^e-w_{\tau_e})_+
       \le(l_\tau/p^e-l_{\tau_e})_++E_0.
\end{align*}
For the first inequality, a removed row is paid by $A$;
when $e=1$, its extra $a/x_1$ is at most both $A$ and
$w_{\tau_e}$.  A row that remains either meets a
collision, also paid by $A$, or has $t_{\tau_e}=0$,
where the Lipschitz estimate applies.  The second
inequality uses $kw_\tau\le l_\tau$ at the starting
place and $l_{\tau_e}\le kw_{\tau_e}+E_0$ at its partner.
For $e\ge h$ the two gain terms vanish because
$p^e\ge x_1$ and every weight is at least $a/x_1$;
the error $2E_0$ is needed at most $h$ times.

Add these inequalities with weight $v_p^\circ$, then
subtract the term $c_\tau/p^e$ in the exact predicted
formula.  Its total deduction is $\gamma_pc_\tau\le u$.
The finite error is at most $u$, and the collision
coefficient $v_p^\circ$ is at most one.  Hence, at
each place, the gain and the stated removed-row surplus
are at most its positive-exponent predicted contribution,
plus the removed-box term, its collision sum, and $2u$.
All series are absolutely convergent, being bounded by
constant multiples of $p^{-e}$.

At $p=d$ the zero-exponent correction in
\eqref{jet20-predicted-bound} is
\[
 \tfrac12\sum_\tau
  \{\min(t_\tau,t_{-\tau}+c_{-\tau})+c_\tau
                                      +\min(l_\tau,l_{-\tau})\}.
\]
The places $\tau,-\tau$ are neither both in $\Phi_a$
nor both in $\Phi_b$, since their classes modulo $q_0$
differ by $-1$.  Uniformly for this fixed prime $d$,
\eqref{local20-diagram-errors} gives $c_\tau\le u$,
and $l_\tau\le u$ at any non-$b$ place: use
$dm/x\to0$ and $dmk/x_1\to0$.  Each brace is at
most $3u$, so the correction is at most $2fu$.
It is zero at an inert prime.  Finally the logarithmic
jet error is at most $fu$ by
\eqref{local20-five-errors}.  The total noncollision
loss is at most $5fu$, proving the lemma.
\proofcode{, comparison}{Lean enlarges the five error terms to \(fL^2u\). We retain \(5fu\). See \rangeref{New/UpperBound/Divisibility/JetExponent}{L185-L551}{JetExponent}}
\end{proof}

\begin{checkpointlemma}[The transfer bound for the marked low columns]
\label{local20-marked-budget}
Let $p$ be exceptional and $\Lambda$ marked.  Put
$T_p=r_pf(n_m+r_p)$.  Uniformly in $j<m$,
\[
 |\Lambda|T_p+r_p\sum_{\tau\in S_\Lambda}c_\tau
       \le\frac{\lambda_p}{m}
                        +|\Phi_a\cap S_\Lambda|\frac a{x_1}.
\]
\end{checkpointlemma}

\begin{proof}
Every place in $S_\Lambda$ has weight $a/x_1$ by
Lemma~\ref{local20-mark-balance}.  If $p\le m$, then
$r_p(a/x_1+E_0)\le a/(mp)$ eventually: the worst
ratio is bounded by
$m^2(1+\log_2m)(x_1^{-1}+E_0/a)=o(1)$.
If $p>m$, then $r_p=1$, and the odd integer
$o_0\le r_p$ is one.  Every place inducing a marked
prime is then an $a$-place, by the cycle calculation
of Proposition~\ref{local20-cycle}; in this case
$r_pc_\tau\le a/x_1+E_0\le a/x_1+a/(mp)$.
Consequently, in both cases,
\[
 r_pc_\tau\le a/(mp)
                         +1_{\Phi_a}(\tau)a/x_1
       \quad(\tau\in S_\Lambda).
\]
The sum of the first terms is at most $fa/(mp)$.
Also $|\Lambda|T_p\le f^2r_p(n_m+r_p)$, and
\[
 \frac{mp\,f^2r_p(n_m+r_p)}{fa}
       \le\frac{m x_1 f r_p(n_m+r_p)}a=o(1).
\]
The excess over the removed-row term is therefore at most
\((1+o(1))fa/(mp)\le\lambda_p/m\), uniformly in \(p,j\).
\proofcode{}{\rangeref{New/UpperBound/Divisibility/MarkedPrimes}{L512-L560}{MarkedPrimes}}
\end{proof}

\begin{checkpointtheorem}[The local module at a nonsplit prime]
\label{local20-nonsplit-module}
For every sufficiently large constructed datum, every
small nonsplit prime $p<x_1$, every permitted twist,
and every allowed jointly invariant integral chain datum,
there is a submodule $\mathcal S_p\subseteq\mathcal M_p$
and an integer $e_p\ge0$ such that
\[
 \operatorname{ColengthDvd}(\mathcal M_p,\mathcal S_p,p^{e_p}),
 \qquad e_p\le\lambda_pD_X,
 \qquad v_p(B_{\xi,\Psi}\phi)\ge g_p-2\lambda_p
                          \quad(\phi\in\mathcal S_p).
\]
At a nonexceptional prime one may take
$\mathcal S_p=\mathcal M_p$ and $e_p=0$.
At an exceptional prime choose a full mark $\Lambda$ and put
\[
 s=\lceil2mfa/p\rceil,\qquad
 Z=\prod_{w\in\Lambda}Y_w,\qquad
 \mathcal S_p=Z^m\mathcal M_p+p^s\mathcal M_p.
\]
These are the modules and indices in \eqref{short37-local-input}.
\end{checkpointtheorem}

\begin{proof}
The finite class expansion in Lemma~\ref{theta17-class-sum}
applies to the jointly invariant tensor itself.  At the
present primes its coefficients are integral and its
measures give ordinary finite sums; thus kernel valuations
add through the chain, with no denominator or cardinality
loss.  The original restriction at $p\ne N$ is integral.
Corollary~\ref{jet20-predicted} and
Lemma~\ref{local20-only-collisions} therefore give, on
the whole original module,
\[
 v_p(B_{\xi,\Psi}\phi)
       \ge g_p-\lambda_p-m\mathcal D_p(\varnothing).
\]
Lemma~\ref{local20-collision} proves the claimed
nonexceptional conclusion.  It also gives
$\mathcal D_p(\varnothing)\le2fa/p$ at every small
nonsplit prime, so $p^s\mathcal M_p$ has valuation at
least $g_p-\lambda_p$.

At an exceptional prime take a full mark.  For stage
$j$, transfer $T_{w,r_p}$ through the first $j+1$
lifts by Theorem~\ref{local20-hecke-transfer} and
Corollary~\ref{local20-transfer-cost}.  The result is
an integral linear combination, independent of every
finite translation, of target neighbors with index
at most $r_p$, multiplied by $p^{-T_p}$.
To transfer $Y_w$ multiply this combination by
$p^{A_w-T_p}$.  Apply these operators for all $w$
to the datum of stage $j$.
Their different local supports commute.  At a marked
prime the Hecke combination is bi-invariant under
the original maximal compact subgroup, and its action
on the source commutes with its action on the target;
elsewhere the operator is the identity.  The changed
tensor therefore retains the original joint invariance
needed by the finite class expansion.

Induction on the stage, using the transfer identity,
identifies the changed chain of length $j$ with the
original chain evaluated on $Z^j\phi$.  This assertion
holds for the jointly invariant sum; it does not
require each pure tensor in a decomposition to be
separately invariant.  Each neighbor in a stage has,
by Corollary~\ref{jet20-predicted}, valuation at least
\[
 D_{p,j}(S_\Lambda)-\sum_wA_w
                        -r_p\sum_{\tau\in S_\Lambda}c_\tau.
\]
The prefactors $p^{A_w-T_p}$ cancel the terms $A_w$.
The resulting stage bound is
\[
 D_{p,j}(S_\Lambda)-|\Lambda|T_p
                        -r_p\sum_{\tau\in S_\Lambda}c_\tau
                           \ge\frac{g_p-2\lambda_p}{m}.
\]
Here use $v_p^\circ=1$,
$\mathcal D_p(S_\Lambda)=0$, and the exact surplus
in Lemmas~\ref{local20-only-collisions} and
\ref{local20-marked-budget}.  Adding over the $m$
stages gives the claimed bound on $Z^m\mathcal M_p$.
Together with the scalar-module bound, the ultrametric
inequality proves it on $\mathcal S_p$.

Finally apply Theorem~\ref{local20-exceptional-proved}
with $j=s$ to each $Y_w$.  The integer colength
exponents add under products of integral endomorphisms:
the successive quotient for a product is an image of
the corresponding quotient for its last factor, even
after adjoining $p^s\mathcal M_p$.
The sum over $m$ repetitions is at most
\[
 m\sum_w\left(\frac{12A_w}{mp}+\frac{s}{m^2f}\right)D_X
       \le\left(\frac{12fa}{p}+\frac{s}{m}\right)D_X
       \le\frac{14fa+p/m}{p}D_X\le\lambda_pD_X.
\]
The last inequality uses $p<x_1\le a$ and $\lambda_p=16fa/p$ at an exceptional prime.
Every exponent being added is an integer supplied by
that theorem; no ceiling of the final real bound is
taken.  All estimates used one sufficiently large
threshold and hold for all the specified primes,
twists, stages and jointly invariant data.
\proofcode{}{\rangeref{New/UpperBound/Divisibility/ChainValuation}{L1-L286}{ChainValuation},
\rangeref{New/UpperBound/Divisibility/LocalDivisibility}{L45-L355}{LocalDivisibility}}
\end{proof}

\subsection{The vacuum and source module at the level prime}
\label{level20-section}

Fix an embedding into \(\mathbb C_N\).  Let
\(\Sigma\) be the noninduced places above \(N\),
\(\delta_j=d_{n_j,\Sigma\cap\{w:w\mid\pi_N\}}\),
and \(\delta_j^\vee=\delta_jd_{n_j,\Sigma}^{-1}\).
Thus these points give the original marked lattice \(L_j\)
and its dual.  Put \(h=m/2\).  We retain the original source
space \(\mathcal H_0\), its ramified subspace, and its three
valuation-ring lattices
\[
 \mathcal A_0=\{\phi:\operatorname{Gauge}_1(\phi)\le1\},\quad
 \mathcal A_L=\{\phi:\operatorname{Gauge}_{\delta_0}(\phi)\le1\},\quad
 \mathcal A_\vee=\{\phi:\operatorname{Gauge}_{\delta_0^\vee}(\phi)\le1\}.
\]
Every form in these modules belongs to \(\mathcal H_0\).

\begin{checkpointlemma}[The Fourier operator preserves the source module]
\label{level20-up-source}
The operator \(U=U_{n_0}\) of Theorem~\ref{theta17-up}
preserves \(\mathcal H_0\) and its ramified subspace.
Moreover \(U\mathcal A_L\subseteq\mathcal A_\vee\).
Consequently the source-form clause in the definition of
\(\mathrm{upIntegralForms}\), restricted to \(\mathcal H_0\),
is automatic:
\[
 \mathcal A'_N:=\mathcal H_0\cap\mathrm{upIntegralForms}
       =\{\phi\in\mathcal H_0:U^h\phi\in\mathcal A_L\}.
\]
\end{checkpointlemma}

\begin{proof}
We check the finite group assertion behind the source invariance.
Over \(\prod_{w\in\Sigma}\mathcal O_{E_w}\), write
\(e=e_{n_0}\), \(D=\operatorname{diag}(1,\ldots,1,N^{-1})\),
and
\[
 H=\{g\in\operatorname{GL}_{n_0}(\mathcal O_\Sigma):
                                  ge\equiv e\pmod N\}.
\]
In the basis of \(L_0\), the part of the source level supported
above \(N\) is exactly \(H\).
For \(w\mid\pi_N\), conjugation by \(\delta_0\) changes
the last-row congruence of the original level into this
last-column congruence.  At the other places of \(\Sigma\),
the last-row congruence at \(\bar w\), applied also to the
inverse, is the last-column congruence at \(w\) by the unitary
identity \(g_{\bar w}^{-1}=\bar g_w^{\mathsf t}\).
Conversely these two calculations show that the embedded
\(\delta_0H\delta_0^{-1}\), supported above \(N\), is in
the source level; away from \(N\) it is the identity.

If \(g\in H\), then \(k=D^{-1}gD\) is integral invertible
and \(e^tk\equiv e^t\pmod N\).  Indeed a matrix in \(H\)
has block form
\[
 g=\begin{pmatrix}A&Nv\\c&1+Nd\end{pmatrix},\qquad
 k=\begin{pmatrix}A&v\\Nc&1+Nd\end{pmatrix},
\]
and the same calculation for \(g^{-1}\) proves invertibility
over the integer ring.  For every residue vector \(y\) with
unit last entry, let \(k_y\) be the original integral choice
having last row and last column equal to \(y\) modulo \(N\).
Since \(\bar k\) has last row \(e^t\), the permutation
\(y\mapsto\bar k y\) preserves its last coordinate and
the coefficient \(\psi_N(y_{n_0})\).  Also
\[
 k_{\bar k y}^{-1}k k_y\in H,
\]
because its last column reduces to \(e\).
Thus, on an \(H\)-fixed vector,
\(\rho(g)\rho(Dk_y)\phi=\rho(Dk_{\bar k y})\phi\).
Summing proves that the exact unnormalized operator
\(U=\sum_y\psi_N(y_{n_0})\rho(Dk_y)\) preserves
\(H\)-fixed vectors, without a denominator.

An arbitrary source-level point factors into its part supported
above \(N\) and its part away from \(N\); both remain in
the source level by the preceding identification.  The latter
commutes with every term of \(U\), while the former fixes
\(U\phi\) by the just-proved assertion.  Hence \(U\phi\)
is a source form.  Integral central scalings commute termwise
with \(U\), so the ramified subspace is preserved as well.

In the transported coordinates the exact value formula is
\[
 (U\phi)(g)=\sum_y\psi_N(y_{n_0})\,
                    \phi(g\delta_0^\vee k_y\delta_0^{-1}).
\]
If \(\phi\in\mathcal A_L\), each displayed term has gauge
at most one at \(g\delta_0^\vee\), since
\[
 g\delta_0^\vee k_y
       =g(\delta_0^\vee k_y\delta_0^{-1})\delta_0
\]
and the Weyl action of \(k_y\) and its inverse is integral.
The coefficients are roots of unity.  The ultrametric inequality
proves \(U\mathcal A_L\subseteq\mathcal A_\vee\).
Iteration of source invariance proves the statement about
\(\mathcal A'_N\).
\proofcode{}{\rangeref{New/UpperBound/Objects/LiftLawsModuloN}{L431-L540}{LiftLawsModuloN},
\rangeref{New/UpperBound/Divisibility/SetupAtLevel}{L277-L333}{SetupAtLevel}}
\end{proof}

\begin{checkpointcorollary}[The full level-prime valuation and colength]
\label{level20-complete}
For the original simultaneous vacuum of
Theorem~\ref{vac20-original-bound}, the normalized-jet assertion
\((J_N)\) holds at every embedding above \(N\), for every
allowed twist.  If \(\Psi\) is an original chain datum and
\(\phi\in\mathcal A'_N\) is ramified, its final restricted
chain has gauge at most
\[
       N^{mfb+f\sum_{j<m}n_{j+1}}\le N^{2mfb}.
\]
The same module satisfies the previously required colength bound
\[
 \operatorname{ColengthDvd}
   (\mathcal A_0,\mathcal A'_N,N^{(h+1)d_{\rm tot}}),\qquad
       (h+1)d_{\rm tot}\le mfbD_X.
\]
This gives the level-prime implication in \eqref{short37-local-input}
with the specified source module and vacuum scalar.
\end{checkpointcorollary}

\begin{proof}
Theorem~\ref{vac20-original-bound} proves (IV) for the same
\(c_{\rm vac}\) and all finite embeddings simultaneously.
Apply Corollary~\ref{cm18-level-prime-jets} with this scalar
and the unchanged jet scale.  Its \(\delta=\beta-c_0\)
is divisible at every induced place, while
\(|\bar\delta d|_N=1\), because \((1-2c_0)^2=-d\)
in the residue field and \(N\nmid d\).  It follows that all
standard data used by the direct Fourier expansion have gauge
bound one.  This is exactly \((J_N)\), including transport
to arbitrary finite pairs and the prescribed twists.

For \(\phi\in\mathcal A'_N\),
Lemma~\ref{level20-up-source} supplies the source-level
condition on \(U^h\phi\), while membership in the stated
preimage supplies its integral \(L_0\)-values.
All hypotheses of Corollary~\ref{theta17-level-reduction}
are therefore satisfied.  Its direct-section Fourier denominator
is \(N^{fn_{j+1}}\) at stage \(j\); its gluing scalar costs
at most \(N^{mfb}\); the original integral branching map
does not increase the transported gauge.  This proves the
displayed valuation without a new scalar or normalization.

Finally the earlier coordinate-congruence proof gives
\(\mathcal A_0\subseteq\mathcal A_\vee\) and
\(\operatorname{ColengthDvd}
(\mathcal A_\vee,\mathcal A_L,N^{d_{\rm tot}})\).
Starting from any finite family in \(\mathcal A_0\), impose
these coordinate congruences first on the family, and then on
its images under \(U,U^2,\ldots,U^h\).
Lemma~\ref{level20-up-source} places each next image in
\(\mathcal A_\vee\).  At every step the integral
change-of-family matrix has determinant \(N^{d_{\rm tot}}\);
later changes preserve all previously imposed congruences.
Their product has determinant \(N^{(h+1)d_{\rm tot}}\)
and sends the original family into \(\mathcal A'_N\).
This argument is valid over the original nondiscrete valuation
ring and does not require a basis of its whole module.
The inequality is \eqref{short37-level-colength}.
One imposes integrality after \(U^h\) by this preimage
construction; no invariance of \(\mathcal A_L\) under \(U\)
is asserted or needed.
\proofcode{}{\rangeref{New/UpperBound/Divisibility/ColengthAtLevel}{L217-L288}{ColengthAtLevel},
\rangeref{New/UpperBound/Divisibility/ValuationAtLevel}{L505-L550}{ValuationAtLevel}}
\end{proof}

\clearpage

\part{Global pairings and the height of the determinant}\label{part:height}
The Rallis inner product formula for a single lift, together with the
exchange identities for consecutive lifts, expresses the Gram operator
of the iterated lift as a product of Hecke operators. We compare its
determinant on the inner forms by their Hecke traces. Local theta
coefficients give the lower bounds for the global pairings, and a
seesaw identity fixes the scalar in the upper bound. We then complete
the independent columns to a basis and apply the product formula to
its Gram determinant.
\medskip

\section{Hecke traces, global gluing and the lift image}\label{full:gluing}
Two realizations of the same theta kernel define the comparison
operator of Lemma~\ref{lem:compress}. To determine its restriction to
the image of the lift, we compare Hecke operators on the inner forms
and prove the vanishing of the complementary periods.

\label{trace21-section}

\subsection{The Gram operator of the iterated theta lift}
\label{chain20-section}
Equip the spaces of forms at the fixed principal level with the
class-sum inner products. We first compare the determinants of the
finite Rallis operators on the inner forms. The exchange identities
for the ascents and descents then give the Gram operator of their
composition. We use the Haar measures of
\eqref{theta-first-doubling} and \eqref{theta-terminal-normalization}.

\begin{checkpointproposition}[Transport of finite Hecke operators]
\label{chain20-hecke-transport}
Let $S,S'$ be any two of $Y_0,W_1,\ldots,W_m$. Write
$\operatorname{goodForms}(S)$ for the image of the central idempotent
$e_0$ on forms at the common principal level. It is the sum of the
images of the finite type projectors in
\eqref{target-dimension26-local-projector}. For every compactly
supported finite Hecke operator $H$ away
from the chosen places, acting at the common principal level,
\[
\begin{aligned}
 \operatorname{tr}(H\mid\operatorname{goodForms}(S))
 &=\operatorname{tr}(H\mid\operatorname{goodForms}(S')),\\
 \det(H\mid\operatorname{goodForms}(S))
 &=\det(H\mid\operatorname{goodForms}(S')) .
\end{aligned}
\]
The characteristic polynomials also agree.
\end{checkpointproposition}

\begin{proof}
The correspondence in Section~\ref{full:traces} identifies the two
good spaces as modules for finite Hecke operators away from the
chosen places. In particular the two actions of \(H\) are conjugate,
so their characteristic polynomials, traces and determinants agree.
\proofcode{, comparison}{The finite-module identification replaces the
comparison of traces in
\rangeref{New/Spanning/Multiplicities/EqualMultiplicities}{L232-L292}{EqualMultiplicities}}
\end{proof}

\begin{checkpointlemma}[A common finite Hecke operator for the Rallis series]
\label{chain20-rallis-transport}
Let $\mathcal R_{j,\vartheta}$ be the absolutely convergent
unramified Rallis operator for the first lift of row $j-1$ with tame twist $\vartheta$.
It preserves the good forms, and its determinants on
$\operatorname{goodForms}(Y_0)$ and
$\operatorname{goodForms}(W_j)$ are equal.
\end{checkpointlemma}

\begin{proof}
Each coefficient of the series is a fixed vacuum coefficient
times a right translation by a finite point $g$ supported
away from the modulus, hence away from the chosen places.
Let $K$ be the integral subgroup away from those places and
$K_g=K\cap gKg^{-1}$.
The mean
\[
       H_g=\frac1{[K:K_g]}
                    \sum_{u\in K/K_g}R(ug)
\]
has the same matrix coefficients as $R(g)$ between
principal-level forms: move $R(u)$ to the first argument,
where it fixes that form.  Left translation by $K$ permutes
the summands, so $H_g$ preserves the level.  This is the
same finite Hecke operator on every inner form.  It commutes
with the good projector, supported at the chosen places.

Consider the linear map from this universal finite Hecke
algebra to the direct sum of the two finite-dimensional
endomorphism spaces on the principal forms of $Y_0,W_j$.
Its image is a vector subspace of a finite-dimensional space,
and is therefore closed.  All finite partial sums of the
Rallis series lie in this image.  Absolute convergence of
the series, already proved in the first-lift argument,
gives convergence of every matrix entry on both spaces.
The limiting pair is consequently the image of one finite
Hecke operator $H$ as well.  This assertion concerns its
action on the two spaces; it does not assert that the
infinite adelic series has finite support.
The good projector commutes with $H$, and
Proposition~\ref{chain20-hecke-transport} gives equality of
the two determinants of its restrictions.
\proofcode{}{\rangeref{New/Spanning/Multiplicities/EqualMultiplicities}{L67-L207}{EqualMultiplicities},
\rangeref{New/Spanning/Multiplicities/EqualMultiplicities}{L294-L346}{EqualMultiplicities}}
\end{proof}

Fix an $m$-fold twist $\xi$ of conductor $Q$. By definition,
$\operatorname{cond}(\xi^a)=Q$ for $1\le a\le m$.
Write $r_j=r+jt$, $q_\xi=\mathrm NQ$ and
$R_\xi=\mathcal O_E/(\varpi_M Q)$ for the squarefree residue ring.
For $1\le j\le m$, let $\Theta_{j,\vartheta}$ be the single lift
from $W_j$ to its definite space of rank $r+t$ with tame twist
$\vartheta$. Its Gram determinant on the good forms is
$Z_j(\vartheta)=\det(\Theta_{j,\vartheta}^*\Theta_{j,\vartheta})$,
as in Section~\ref{sec:det}. At step $j$ of the chain, $\vartheta=\xi^j$.
Define
\begin{equation}
 c_Q=q_\xi^{rt}
       \prod_{w\mid Q}\prod_{t<i\le t+r}(1-q_w^{-i})>0.
 \label{chain20-cq}
\end{equation}

\begin{checkpointproposition}[The Gram operator of a single lift]
\label{chain20-single-lift}
For each $j$ there is $A_j\ne0$, independent of the tame
twist, such that for each tame twist $\vartheta$ of conductor $Q$
the following identity holds on the good forms of $W_j$:
\[
       \Theta_{j,\vartheta}^*\Theta_{j,\vartheta}
                       =A_j c_Q\mathcal R_{j,\vartheta}.
\]
The same block lift is injective on the full space of principal forms,
before restriction to the good subspace.  In particular, with
$d_0=\dim\operatorname{goodForms}(Y_0)$,
\begin{equation}
 Z_j(\xi^j)=(A_jc_Q)^{d_0}
       \det(\mathcal R_{j,\xi^j}\mid
                                  \operatorname{goodForms}(Y_0))>0,
 \label{chain20-single-gram}
\end{equation}
for every $m$-fold twist $\xi$ of conductor $Q$.
\end{checkpointproposition}

\begin{proof}
At each chosen place the finite block function is the
indicator of $X_0=\binom{I_r}{0}$.
At $w\mid Q$ it is $\chi_w(\det X_{\mathrm{top}})$,
extended by zero when the top $r$ by $r$ block is singular;
the remaining $t$ rows are arbitrary.
Thus its squared counting norm is
\[
       \prod_{w\mid Q}|\mathrm{GL}_r(\kappa_w)|q_w^{tr}.
\]
The block is sharp for the level $J_M$ principal at the
chosen places and maximal elsewhere.  To check this,
if $X$ lies in its support, its top block lifts by CRT
to an integral unitary element in $J_M$: it is the
identity at the chosen places and invertible at $Q$.
The same left-inverse argument as in
\eqref{theta-first-sharp-mass} makes the matrix coefficient
zero outside $J_M$ on the places of the modulus.
The splitting character cancels the determinant transformation
on $Q$, so $J_M$ fixes the datum.
Its mass is therefore
\[
 c_f=\frac{\prod_{w\mid Q}|\mathrm{GL}_r(\kappa_w)|q_w^{tr}}
 {|\mathrm{Mat}_{(r+t)\times r}(R_\xi)|
       \prod_{w\mid M}|\mathrm{GL}_r(\kappa_w)|} .
\]
The left inverse also supplies the clean chosen place.

Since $r+t>2r$, the convergent-range doubling formula
\eqref{theta-first-doubling} applies.
Its real joint-harmonic factor is nonzero by
\eqref{theta-first-arch}, and is independent of the twist,
whose weight is zero.  The sharp finite mass leaves precisely
the same unramified convolution as in
\eqref{theta-first-rallis}.
Its injectivity was proved there by the neighbor-lattice
series argument, for every allowed twist phase.
The same argument proves injectivity of this block lift.

To change from the Petersson norm to the class-sum norm,
multiply by the index of the target level and its fixed
real representation dimension, as in
\eqref{theta-terminal-normalization}.
At a twist place the target level is the parabolic
stabilizing an $r$-plane.  Its index times
$|\mathrm{GL}_r(\kappa_w)|$ is the number of full-rank
$(r+t)$ by $r$ matrices.  Dividing this number by all
such matrices gives
\[
       \prod_{t<i\le t+r}(1-q_w^{-i}).
\]
The additional $q_w^{tr}$ from the block norm gives
the local factor of \eqref{chain20-cq}.
At a chosen place the same full-rank proportion is divided
by $|\mathrm{GL}_r(\kappa_w)|$.
All these chosen-place factors and the nonzero real factor
are fixed and enter $A_j$.
This proves the operator identity in the original norms.

Restrict to good forms and use
Lemma~\ref{chain20-rallis-transport} and
\eqref{target-dimension26-result}.
For a map $T$ between finite-dimensional inner-product
spaces, $\langle Tx,Ty\rangle=a\langle x,Ry\rangle$
means $T^*T=aR$, so its Gram determinant is
$a^{d_0}\det R$.  This proves
\eqref{chain20-single-gram}; positivity follows from
injectivity. The finite factor is $c_Q$ at every step because
each of $\xi,\ldots,\xi^m$ has conductor $Q$.
\proofcode{}{\rangeref{New/Reduction/Data/LevelAndTwists}{L372-L391}{LevelAndTwists},
\rangeref{New/Determinant/Norms/AdjointThetaLift}{L441-L695}{AdjointThetaLift},
\rangeref{New/Determinant/Norms/AdjointThetaLift}{L910-L1028}{AdjointThetaLift}}
\end{proof}

For a function $c$ of the twist and a nonnegative real
function $F$, write $\mathcal M(c,F)$ if there are
$C\ge0$ and $e\in\mathbb Z$, independent of $\xi$, with
\[
                  |c(\xi)|^2=Cq_\xi^e F(\xi)^2.
\]
This relation is closed under products, constants, and
inverses of nowhere-zero functions.  Every fixed power of
$|R_\xi|$ is a fixed constant times a power of $q_\xi$.
Put
\[
 \nu_{ij}=\chi_j/\chi_i,\qquad
 F_{ij}(\xi)=
       \prod_{z=1}^t
       \left|\frac{L^{MQ}(z,(\nu_{ij}\xi^{j-i})^{-1})}
                        {L^M(z,\nu_{ij}^{-1})}\right|
       \quad(1\le i<j\le m).
\]
The denominators are nonzero, and $F_{ij}(1)=1$.

\begin{checkpointproposition}[Exchange identities for ascents, descents, and adjoints]
\label{chain20-two-squares}
Let $a_{i,n}$ be the unweighted ascent from $(i,n)$ to
$(i,n+1)$, $d_{i,n}$ the descent from $(i,n+1)$
to $(i+1,n)$, and $N_n=|\mathrm{GL}_{r_n}(R_\xi)|$.
On a nonzero base space the first square has the form
\begin{equation}
 N_n a_{i+1,n}d_{i,n}
     =\frac{N_{n+2}}{\overline{\beta_{i,n}(\xi)}}
                          d_{i,n+1}a_{i,n+1},
 \qquad
 \mathcal M(\beta_{i,n},F_{i+1,i+n+2}).
 \label{chain20-first-square}
\end{equation}
Every $\beta_{i,n}$ occurring here is nonzero.
There is also $\kappa_{i,n}$ with
$\mathcal M(\kappa_{i,n},1)$ such that, for
$x'=a_{i,n+1}^*x$,
\begin{equation}
 \langle d_{i,n}x',y\rangle
       =\kappa_{i,n}(\xi)
            \langle d_{i,n+1}x,a_{i+1,n}y\rangle.
 \label{chain20-second-square}
\end{equation}
The descents use the finite data
$\Psi_{i,n}$ and their extensions
\[
 \Psi_{i,n+1}
       \begin{pmatrix}\eta&s\\0&I_t\end{pmatrix}
       =\frac{\Psi_{i,n}(-\eta)}
                    {|\mathrm{Mat}_{r_{n+1}\times t}(R_\xi)|},
\]
and are zero elsewhere; none is rescaled after choosing
the twist.
\end{checkpointproposition}

\begin{proof}
The finite orbit calculation in
\eqref{theta-actual-square-reduction} gives the first
square from the complementary-rank exchange.
Theorem~\ref{uniform20-exchange} now makes its exchange
constant uniform in the finite character.
The two middle ranks differ by $2t$, so the product has
$t$ special values.  Dividing its squared modulus by
the corresponding product at the trivial twist leaves
$q_\xi^{t^2}F_{i+1,i+n+2}(\xi)^2$.
Indeed the modulus of each first $m$-th power is still
$Q$, the tame quotient character has the prescribed
nontrivial part at the chosen places, and the extra
conductor norm in the exchange product is
$q_\xi^{t^2}$.  Inversion of the character does not change
the product: its Euler factors are permuted by complex
conjugation.  This is a direct ratio of the same partial
$L$-functions, rather than an additional functional-equation
constant.
The projection between the fixed real joint-harmonic
lines contributes a constant independent of $\xi$.

Initially write this square as
$N_n a d=r_{i,n}N_{n+2}d a$, with
$r_{i,n}=\kappa^{\rm real}_{i,n}/c_{i,n}$ and
$c_{i,n}\ne0$ the exchange constant.
The earlier triangle-injectivity induction uses this
identity even if $r_{i,n}=0$.
If $r_{i,n}$ were zero, move the first return through
the preceding squares and apply this zero square.
The resulting shorter row chain would kill the image
of a nonzero base vector under the injective first
return.  Injectivity of that shorter chain gives a
contradiction.  Thus $r_{i,n}\ne0$ and one can put
$\beta_{i,n}=\overline{r_{i,n}^{-1}}$.
This proves \eqref{chain20-first-square} and its modulus.

We give the finite calculation needed for the other
square.  Write $R=R_\xi$, and use the unnormalized
matrix Fourier transform
\[
      \widehat f(X)=\sum_Y f(Y)\psi(\operatorname{tr}XY),
\]
where $\psi$ is the fixed primitive additive character.
Summing first over the free upper-right block gives
\[
 \widehat{\operatorname{next}f}
       \begin{pmatrix}A&B\\C&D\end{pmatrix}
       =\mathbf1_{C=0}\widehat f(-A)
                                      \psi(\operatorname{tr}D).
\]
There is no missing matrix-cardinality factor: the sum
over the free block cancels precisely the denominator
in $\operatorname{next}f$.

For a primitive multiplicative character $\chi$ of a
finite field $k$, extended by zero on singular matrices,
the Fourier transform of $X\mapsto\chi(\det X)$ is
zero on singular matrices and equals
$G_\chi\chi(\det X)^{-1}$ on invertible matrices.
For the first assertion, the stabilizer of a singular
matrix contains a subgroup with arbitrary determinant;
equivariance under it and nontriviality of $\chi$ force
zero.  The second follows by the invertible change of
variables.  Parseval then gives
$|G_\chi|^2=|k|^{t^2}$, because the nonzero supports on
both sides have $|\mathrm{GL}_t(k)|$ elements.
CRT gives the same assertion over $R$ with
$|G_\chi|^2=|R|^{t^2}$.
Here $\chi$ is nontrivial at every factor: this follows
from the chosen tame character and the $m$-fold condition.

Apply this to the bottom-right block in the Fourier
square.  Covariance by $\chi\circ\det$ kills its singular
blocks as well.  The free shear variables contribute
$|R|^{r_nt}$ and the determinant Fourier sum contributes
$G_\chi$.  The reversed square consequently has the
factor $\gamma_{\rm fin}$ with
\[
         |\gamma_{\rm fin}|^2
                         |R|^{t(t+2r_n)}=1.
\]
The two middle spaces in this reversed square have
equal rank.  Apply Theorem~\ref{uniform20-exchange} with
$e=0$; its product of special values is empty and its
squared modulus is independent of the twist.
Together these computations give, for reversed lifts
$r_{i,n}$ formed with $\widehat{\overline\Psi}_{i,n}$,
\[
 a_{i,n+1}r_{i,n}=\gamma(\xi)r_{i,n+1}a_{i+1,n},
                  \qquad \mathcal M(\gamma,1).
\]
Here the letter $r_{i,n}$ denotes a reversed lift only
in this displayed identity and below; it is distinct
from the temporary scalar used above.

We now turn kernels without losing their finite
normalization.  For ranks $a,b$, conjugation followed
by the change of polarization gives
\begin{equation}
 \overline{K_{S,T}[\Psi,P](g,h)}
     =\tau_\xi
       K_{T,S}[\widehat{\overline\Psi},P^\flat](h,gu_a),
 \qquad |\tau_\xi|^2|R_\xi|^{ab}=1.
 \label{chain20-kernel-turn}
\end{equation}
Here $P^\flat$ is the signed transpose of
$\overline P$ and $u_a$ is the central scalar
$\overline{\alpha\varpi}/(\alpha\varpi)$ at the finite
places, in the fixed polarization convention.
One can check this identity on point data: a point
indicator is a vacuum translate followed by the scalar
change of lattice; the latter has squared norm factor
$|R|^{ab}$.  Interchanging the two polarizations sends
that translate to the additive character
$X\mapsto\psi(\operatorname{tr}XY)$.
On real variables it sends $X_{\tau,i,j}$ to
$-s_i t_jX_{\tau,j,i}$ and preserves the vacuum.
Poisson summation intertwines the theta functional
under this change by a unit phase.  Summing the point
identities proves \eqref{chain20-kernel-turn}; the
unnormalized Fourier transform accounts for the full
$|R|^{-ab}$ in its squared scalar.

Project the signed-transpose polynomial onto the
prescribed reversed partner line.  The same classical
joint-harmonic projection used in
\eqref{theta-first-adjoint} gives a scalar fixed by the
real data.  Fubini and the unitary right translation
by $u_a^{-1}$ then give
\[
 \langle d_{i,n}x,y\rangle
       =c_0(\xi)\langle x,r_{i,n}R(u_n)^{-1}y\rangle,
               \qquad\mathcal M(c_0,1).
\]
Projecting in the other direction gives separately
\[
 \langle x,r_{i,n+1}R(u_{n+1})^{-1}y\rangle
       =c_1(\xi)\langle d_{i,n+1}x,y\rangle,
               \qquad\mathcal M(c_1,1).
\]
This second projection does not divide by a projection
scalar that might be zero.
The ascent intertwines $R(u_n)^{-1}$ and
$R(u_{n+1})^{-1}$ up to the central splitting-character
value $\eta(\xi)$, with $|\eta(\xi)|=1$.

Set $y'=R(u_n)^{-1}y$.  The inner product is
conjugate-linear in its first variable.  Using the
adjoint of the upper ascent, then the reversed square,
then the central translation and the second projection,
gives
\begin{align*}
 \langle d_{i,n}x',y\rangle
 &=c_0\langle x',r_{i,n}y'\rangle\\
 &=c_0\langle x,a_{i,n+1}r_{i,n}y'\rangle\\
 &=c_0\gamma\langle x,r_{i,n+1}a_{i+1,n}y'\rangle\\
 &=c_0\gamma\eta c_1
                   \langle d_{i,n+1}x,a_{i+1,n}y\rangle.
\end{align*}
This is \eqref{chain20-second-square} with
$\kappa=c_0\gamma\eta c_1$, and its modulus follows
by multiplication.  The kernels here act between the
fixed-type automorphic spaces.  Their rapid decay,
or equivalently first restricting to a common compact
open finite level, justifies the adjoints and every
pairing and Fubini step.
\proofcode{}{\rangeref{Lib/Weil/DualPair/Flip}{L458-L569}{Flip},
\rangeref{New/Determinant/Chain/SquareLaw}{L390-L509}{SquareLaw},
\rangeref{New/Determinant/Chain/ChainNorms}{L157-L583}{ChainNorms}}
\end{proof}

\begin{checkpointlemma}[The weighted triangle Gram calculation]
\label{chain20-triangle-gram}
Let $j_i$ be the fixed isometric base embeddings and
let $X_{i,n}$ be the weighted row chain of length $n$,
whose $a_{i,k}$-arrow has weight $N_k$.
On the good base forms put
$S_i=|\mathrm{Mat}_{(r+t)\times r}(R_\xi)|^{-1}
\mathcal R_{i+1,\xi^{i+1}}$.
There is $\kappa(\xi)$ such that
\begin{equation}
 \langle X_{0,m}j_0x,X_{0,m}j_0y\rangle
  =\kappa(\xi)\frac{N_0N_1^m}{N_m}
                 \langle x,S_0S_1\cdots S_{m-1}y\rangle,
 \qquad
 \mathcal M\left(\kappa,\prod_{1\le i<j\le m}F_{ij}\right).
 \label{chain20-weighted-gram}
\end{equation}
\end{checkpointlemma}

\begin{proof}
For completeness we record the induction, including the
complex conjugates and the group orders.
Moving one descent through $n$ squares gives a product
$\beta$ of their first-square constants and
\[
 X_{i+1,n}d_{i,0}a_{i,0}
     =\frac{N_{n+1}}{N_1N_0\overline\beta}
                                  d_{i,n}X_{i,n+1}.
\]
The corresponding repeated use of the second square,
starting with \eqref{theta-first-adjoint}, gives
\[
 \langle v,a_{i,n}X_{i,n}j_i y\rangle
     =\kappa'\langle d_{i,n}v,X_{i+1,n}j_{i+1}y\rangle,
                         \qquad\mathcal M(\kappa',1).
\]
Choose $x'$ with
$j_{i+1}x'=d_{i,0}a_{i,0}j_i x$;
the earlier first-return calculation supplies it.
Substitute the first displayed identity in the first
argument of the second.  Since that argument is
conjugate-linear, the factor is $\beta$, not
$\overline\beta$.  This yields
\[
 \langle X_{i,n+1}j_ix,X_{i,n+1}j_iz\rangle
  =\kappa'\beta\frac{N_0N_1N_n}{N_{n+1}}
       \langle X_{i+1,n}j_{i+1}x',
                         X_{i+1,n}j_{i+1}z\rangle.
\]
The first-step Rallis formula reads, with a nonzero
constant $C_i$ independent of $\xi$,
\[
 N_0\langle a_{i,0}j_ix,a_{i,0}j_i y\rangle
                  =C_i\langle x,S_i y\rangle.
\]
The first adjoint identity therefore replaces
$N_0\langle x',z\rangle$ by
$C_i\langle x,S_i z\rangle$.
Apply induction to the shorter chain in row $i+1$.
Its numerical factor is $N_0N_1^n/N_n$.
Multiplication and this last replacement leave
$N_0N_1^{n+1}/N_{n+1}$, proving the required numerical
factor at the next step.  Its operator product is
$S_iS_{i+1}\cdots S_{m-1}$ in that order; commutativity
is not needed for this induction.
The new first-square constants correspond exactly to
the pairs $(i+1,j)$ with $j>i+1$; the shorter chain
has all pairs with first index greater than $i+1$.
Thus each $F_{ij}$ occurs exactly once.  All second-square
constants and all $C_i$ have modulus class $1$.
Starting with the length-zero identity proves
\eqref{chain20-weighted-gram}.
\proofcode{}{\rangeref{New/Determinant/Chain/TriangleNorms}{L141-L200}{TriangleNorms},
\rangeref{New/Determinant/Chain/TriangleNorms}{L391-L498}{TriangleNorms}}
\end{proof}

\begin{checkpointtheorem}[Factorization of the Gram operator]
\label{chain20-actual-gram}
On the target forms the composite lift $\Theta_\xi$
satisfies
\begin{equation}
 \Theta_\xi^*\Theta_\xi
        =c(\xi)c_Q^m
           \mathcal R_{1,\xi}\mathcal R_{2,\xi^2}
                              \cdots\mathcal R_{m,\xi^m},
 \qquad
 |c(\xi)|=Cq_\xi^{e/2}
                      \prod_{1\le i<j\le m}F_{ij}(\xi),
 \label{chain20-actual-gram-eq}
\end{equation}
for a constant $C>0$ and an integer $e$, both independent
of the twist.  If the target space is nonzero then
$c(\xi)\ne0$ for every allowed twist.
\end{checkpointtheorem}

\begin{proof}
Let $P_m$ be the finite parabolic with diagonal block
sizes $r,t,\ldots,t$, and put
$k(m)=mrt+\binom m2t^2$.
An element is uniquely specified by its invertible
diagonal blocks and its arbitrary strict upper blocks,
so over a field of size $q$
\[
 |P_m|=|\mathrm{GL}_r|\,|\mathrm{GL}_t|^m q^{k(m)}.
\]
At a chosen place the last level is principal, with
index $|\mathrm{GL}_{r_m}|$; at a twist place its index
is $|\mathrm{GL}_{r_m}|/|P_m|$.
Write $\delta(\xi)$ for the single-lift finite Gram
factor before division by the matrix cardinality,
as in the proof of Proposition~\ref{chain20-single-lift}.
Its factor at a twist place is
\[
 [\mathrm{GL}_{r+t}:P_1]|\mathrm{GL}_r|q^{tr}
                     =|\mathrm{GL}_{r+t}|/|\mathrm{GL}_t|.
\]
Consequently
\begin{equation}
 [K_0:J_{\rm last}(\xi)]
    =C_*q_\xi^{-k(m)}\delta(\xi)^m
                                  \frac{N_m}{N_0N_1^m},
 \label{chain20-last-index}
\end{equation}
where $C_*>0$ is determined entirely by the chosen places.
At a twist place this equality reads
\[
 q^{-k(m)}
  \left(\frac{|\mathrm{GL}_{r+t}|}{|\mathrm{GL}_t|}\right)^m
  \frac{|\mathrm{GL}_{r_m}|}
       {|\mathrm{GL}_r|\,|\mathrm{GL}_{r+t}|^m}
 =\frac{|\mathrm{GL}_{r_m}|}
       {|\mathrm{GL}_r|\,|\mathrm{GL}_t|^m q^{k(m)}},
\]
which verifies every variable factor.

By \eqref{theta-terminal-normalization} the class-sum
Gram form of $\Theta_\xi$ is that of the weighted
chain multiplied by this last index and the fixed
dimension of the terminal real Weyl module.
Substitute \eqref{chain20-weighted-gram} and
\eqref{chain20-last-index}.
The factors $N_0,N_1,N_m$ cancel exactly.
Absorb the factor $q_\xi^{-k(m)}$ into $c(\xi)$; its
modulus is of class $1$.  The remaining finite scalar is
\[
 \left(\frac{\delta(\xi)}
 {|\mathrm{Mat}_{(r+t)\times r}(R_\xi)|}\right)^m
                  =C_M^m c_Q^m,
\]
where the positive $C_M$ involves only the chosen
places, by the full-rank matrix count above.
Thus the resulting scalar $c$ has
$\mathcal M(c,\prod F_{ij})$.

The chain is injective by \eqref{arith-all-twist-nonzero}.
If the target space is nonzero, its Gram form cannot
vanish, so $c(1)\ne0$, and indeed $c(\xi)\ne0$ for
every twist.  Since $F_{ij}(1)=1$ and $q_{\xi=1}=1$,
divide its squared-modulus formula by the one at the
trivial twist and take the nonnegative square root.
This gives the stated modulus with $C=|c(1)|>0$.
If the target space is zero, the operator identity is
zero equals zero; choose $C=1$, $e=0$ and
$c(\xi)=\prod F_{ij}(\xi)$.
\proofcode{}{\rangeref{New/Determinant/Chain/ChainNorms}{L675-L765}{ChainNorms},
\rangeref{New/Determinant/Chain/NormOfChain}{L140-L245}{NormOfChain},
\rangeref{New/Determinant/Chain/NormOfChain}{L295-L349}{NormOfChain}}
\end{proof}

\begin{checkpointtheorem}[Determinant factorization and its scalar height]
\label{chain20-factorization}
With the Gram determinants $Z,Z_j$ there is
one integer $e$ such that for every $m$-fold twist,
\begin{equation}
 \frac{Z(1)}{Z(\xi)}
  =\left(q_\xi^{e/2}
                  \prod_{1\le i<j\le m}F_{ij}(\xi)\right)^{-d_0}
                       \prod_{j=1}^m\frac{Z_j(1)}{Z_j(\xi^j)}.
 \label{chain20-det-factorization}
\end{equation}
All displayed Gram determinants are positive.
If the auxiliary modulus is prime to the coefficient prime at each
embedding and the inverse critical ratios have family height at most
\(H\), the inverse scalar in parentheses has height at most \(\binom m2 tH\).
For the simultaneous family in \eqref{ramified-critical-height}
this is at most
\begin{equation}
             \binom m2 t C_{\rm crit}\le m^2t C_{\rm crit}\le b.
 \label{chain20-scalar-height}
\end{equation}
Thus the chain factorization and its scalar-height input
in the inverse-ratio argument are discharged.
\end{checkpointtheorem}

\begin{proof}
Take determinants in \eqref{chain20-actual-gram-eq}
and \eqref{chain20-single-gram}.
The factors $c_Q^{md_0}$ cancel, as do all $m$ Rallis
determinants; the transport of those determinants is
Lemma~\ref{chain20-rallis-transport}.
This gives
\[
 Z(\xi)=
     \left(c(\xi)\Big/\prod_{j=1}^m A_j\right)^{d_0}
                                 \prod_{j=1}^m Z_j(\xi^j).
\]
These are Gram determinants of injective maps, hence
positive real numbers, including the zero-dimensional
determinant $1$.  Take complex absolute values to
remove the scalar's phase and divide by the formula
at the trivial twist.  The constants cancel and all
$F_{ij}(1)$ are one.  Invert the resulting equality;
this proves \eqref{chain20-det-factorization}.

For each pair $i<j$, the quotient character is
$(\upsilon^{-\Delta}\chi_M)^{j-i}$.
Its tame part is nontrivial at every chosen place
because $1\le j-i\le m$.
It is one of the ramified critical pairs in the
all-prime small-ratio construction, at the allowed
power $\xi^{j-i}$.
Each $F_{ij}$ contains exactly $t$ critical ratios.
Multiply the \(\binom m2 t\) height witnesses. For the simultaneous
family, \eqref{ramified-critical-height} applies to each factor since
the old tame power is \(j-i\).
At the coefficient prime of each member of the
family, $q_\xi$ is prime to that prime.  Every
algebraic square root of $q_\xi^e$ is then a local
unit.  Its varying power adds zero to this family
height; no ordinary absolute-height assertion about
the rational integer $q_\xi$ is being made.
Finally \(C_{\rm crit}<1\le x_1\) and \(m^2tx_1\le b\) by the scale inequalities.
\proofcode{}{\rangeref{New/Determinant/Chain/NormOfChain}{L350-L463}{NormOfChain},
\rangeref{New/Determinant/Chain/Moduli}{L222-L252}{Moduli},
\rangeref{New/Determinant/Twist/LongForms}{L158-L205}{LongForms}}
\end{proof}

\subsection{Sparse theta kernels and spanning by products}
\label{span20-section}

For the admissible data of Proposition~\ref{prop:scales}, put
\(b=e^L\), \(t=5r\), \(f=[E:\mathbb Q]/2\), and
\(n_*=2ft^3\).  The modulus in this subsection is
\(\mathfrak m=(\pi_M^2)\), so \(|\tau(\pi_M^2)|=M\).
Since \(\pi_M\bar\pi_M=p_0p_1\) with distinct split primes in \(K\),
\((\pi_M)\) has exactly one prime divisor over each \(p_i\) in \(K\).
Its square remains coprime to its conjugate after extension to \(E\).
All real and finite Haar measures are the ones fixed in Section~\ref{full:moments}.  For an archimedean point \(h\), put
\(|h|=\max_\tau\|h_\tau\|_{\rm op}\ge1\).
The first minimum \(\lambda(V)\) of a moved hermitian space means
the minimum of one and the Euclidean length of its shortest nonzero
rational vector with integral finite coordinates.

\begin{checkpointlemma}[A quantitative Fock coefficient and a sparse sum]
\label{span20-fock-decay}
Let \(P\) be homogeneous of degree \(d\) in \(D\ge1\) complex
Fock coordinates and let \(v=v_P\).  If \(\sigma\) is a real
unitary-group element in its symplectic action, \(y\ne0\), and
\(q\ge0\) is an integer, then
\begin{equation}
 |\langle v,\rho(y)\omega(\sigma)v\rangle|
 \le \|\sigma\|^{D+2q}\|v\|^2
             \{4(d+D+q)\}^{q}|y|^{-2q}.
 \label{span20-coefficient}
\end{equation}
For an \(a\)-separated subset \(\mathcal L\) of
\(\mathbb R^{2D}\), all of whose points have length at least
\(a>0\), and for an integer \(q>D\),
\begin{equation}
             \sum_{y\in\mathcal L}|y|^{-2q}\le(5/a)^{2q}.
 \label{span20-packing}
\end{equation}
\end{checkpointlemma}

\begin{proof}
In the coherent-state realization
\(|v(x)|=|P(\zeta(x))|e^{-|x|^2/2}\), where \(\zeta\) conjugates
the positive-sign coordinates.  The reproducing Gaussian integral for
the Weil operator gives
\[
 |\langle v,\rho(y)\omega(\sigma)v\rangle|
 \le |\mu(\sigma)|\int |v(x)|\,|v(\sigma x+y)|\,dx,
                    \qquad |\mu(\sigma)|\le\|\sigma\|^D.
\]
Here \(dx\) is the normalized Fock measure.  In the original
unitary splitting, \(\mu(\sigma)\) is the conjugate of the
principal minor of \(\sigma\) on the negative coordinates.
The compression has norm at most \(\|\sigma\|\), so its
determinant has modulus at most \(\|\sigma\|^{D_-}\le
\|\sigma\|^D\).  Substitution of the coherent-state resolution
of the identity in the defining Weil integral gives the displayed
coefficient formula with this multiplier.

Put \(A=d+D\). In polar coordinates the radial density of
\(|v|^2\,dx\) is proportional to \(r^{2A-1}e^{-r^2}\,dr\). Hence
\[
 \int |x|^{4q}|v(x)|^2\,dx
   =\frac{\Gamma(A+2q)}{\Gamma(A)}\|v\|^2
   \le (A+q)^{2q}\|v\|^2,
\]
by the arithmetic--geometric mean inequality on the \(2q\) factors
when \(q\ge1\). Write \(x'=\sigma x+y\). Since \(\|\sigma\|\ge1\),
\(|y|\le\|\sigma\|(|x|+|x'|)\). Convexity therefore bounds
\(|y|^{2q}\) by
\(2^{2q-1}\|\sigma\|^{2q}(|x|^{2q}+|x'|^{2q})\).
Multiply by \(|v(x)v(x')|\) and integrate. Cauchy--Schwarz bounds
each of the two integrals by \((A+q)^q\|v\|^2\), since the affine
map \(x\mapsto x'\) preserves volume. The multiplier bound gives
\eqref{span20-coefficient}. For \(q=0\), Cauchy--Schwarz alone suffices.

For \eqref{span20-packing}, rescale to \(a=1\).  Disjoint balls
of radius \(1/2\) give
\(\#\{y:|y|\le R\}\le(2R+1)^{2D}\) for \(R\ge1\).
Layer integration bounds the sum by
\[
 2q\,3^{2D}\int_1^\infty R^{2D-2q-1}\,dR
        =\frac q{q-D}3^{2D}\le(D+1)3^{2D}\le5^{2q}.
\]
The last inequality uses \(D+1\le2^D\) and \(q\ge D+1\).
It also proves absolute convergence.
\proofcode{, comparison}{Lean dilates the Gaussian to estimate its tail.
Here polar integration gives its radial moment directly.
\rangeref{New/OneLift/ComparisonOperator/ThetaKernelEstimates}{L69-L176}{ThetaKernelEstimates}}
\end{proof}

\begin{checkpointtheorem}[Approximation of a Fock coefficient by a theta kernel]
\label{span20-sparse}
Let \(V,V'\) have positive ranks at most \(t\), let \(P\) be homogeneous
of degree \(d\le b^{3/2}\), and retain the prescribed splitting
characters in their kernel \(\theta[\Psi,P]\).
If \(\lambda(Vg)\lambda(V'g')\ge b^{-13}\), there is a function
\(\Psi\) on matrices modulo \(\mathfrak m\) such that, for all
real \(h,h'\),
\begin{equation}
 |\theta[\Psi,P](gh,g'h')-c_P(h,h')|
 \le b^{-20n_*}(|h||h'|)^{6n_*}c_P(1,1),
 \label{span20-sparse-bound}
\end{equation}
where \(c_P(h,h')=\langle v_P,\Omega(h,h')v_P\rangle\) and
\(c_P(1,1)=\|v_P\|^2\).  The same datum works for every
\(h,h'\).  No bound or integrality is asserted for the auxiliary
coefficients of \(\Psi\).
\end{checkpointtheorem}

\begin{proof}
Fix a primitive additive character \(\psi\) of the scalar
residue ring.  For each matrix \(T\) in the trace-dual residue
module define
\[
             \psi_T(Z)=\psi(\operatorname{tr}(TZ)).
\]
Here the trace-dual module is the full Pontryagin dual under
this pairing, so the map $T\mapsto\psi_T$ is an isomorphism
onto the character group.  As $T$ ranges over this module,
these are all additive characters of the matrix residue module; in
particular \(\psi_0\) is the trivial character.  Put
\[
       \Psi=\frac1{\#\mathcal T}\sum_{T\in\mathcal T}
                \overline{\theta[\psi_T,P](g,g')}\,\psi_T.
 \tag{SF}
\]
The theta Parseval identity and character orthogonality turn its
kernel into
\begin{equation}
 \theta[\Psi,P](gh,g'h')
  =\sum_{y\in\mathcal L_0}
    \epsilon_y\langle v_P,\rho(y_\infty)
                          \Omega(h,h')v_P\rangle,
 \quad |\epsilon_y|=1,\quad\epsilon_0=1.
 \label{span20-sparse-expansion}
\end{equation}
Here \(\mathcal L_0\) consists exactly of the rational vectors in
\(\operatorname{Hom}(V,V')\) whose coordinates at \((g,g')\),
divided by the original finite idele \(\alpha\), are integral
and zero modulo \(\mathfrak m\); \(y_\infty\) denotes their
original Fock coordinates.  To verify the normalization, write the
product of a theta sum and its conjugate in a self-dual
Schr\"odinger polarization.  Regroup by the difference of the
rational position coordinates and apply Poisson summation in the
remaining coordinates.  This gives the sum of the Heisenberg matrix
coefficients with coefficient one.  The mean of \(\psi_T(z)\) is
one for \(z=0\pmod{\mathfrak m}\) and zero otherwise; the finite
vacuum has norm one on its support.  Its remaining quadratic phase
is \(\epsilon_y\), equal to one at zero.  Splitting-character
phases cancel in the product at \((g,g')\) and leave precisely
\(\Omega(h,h')\).  Schwartz decay first justifies Poisson and
rearrangement; the estimate below also proves absolute convergence
of the resulting sum.  Thus the zero term is exactly \(c_P(h,h')\).

For completeness the first-minimum comparison used here follows
from the same trace-duality argument as the earlier short-frame
lemma.  If an integer \(C_{\rm diff}\) belongs to the different
of \(E\), transference in real dimension \(2fa\) supplies an
\(E\)-basis of the integral lattice of a rank-\(a\) space \(U\)
whose lengths are at most
\(6C_{\rm diff}(fa)^2/\lambda(U)\).  Indeed trace duality carries
the dual lattice into a scalar multiple of the original one;
the real sign matrix is an isometry, so its first minimum is at
least the same \(\lambda(U)\) up to that scalar.  The covering
argument already proved for short frames then applies without
definiteness.  A nonzero integral homomorphism is nonzero on at
least one of these basis vectors.  Comparing its image with the
first minimum of the target gives, for ranks \(a,a'\),
\[
 \lambda(\operatorname{Hom}(U,U'))
 \ge\frac{\lambda(U)\lambda(U')}
             {6C_{\rm diff}(fa)^2aa'}.
 \tag{HM}
\]

Set \(c=q_1/\pi_M^2\).  Since \(q_1\alpha\) is integral,
\(cy\) lies in the integral homomorphism lattice for every
\(y\in\mathcal L_0\).  At each complex embedding
\(|\tau c|=q_1/M\).  Let \(C_{\rm par}\) be the fixed parameter bound for the admissible data,
and write \(d_K=|\operatorname{disc}K|\). Admissibility gives
\[
 \begin{gathered}
 C_{\rm par}\ge\max(64,q_0,d_K),\qquad
 10^{12}C_{\rm par}\le\log\log b,\qquad
 100\log\log b\le\log x,\\
 x^{10^6}\le x_1,\qquad x_1^{10^6}\le b.
 \end{gathered}
\]
Hence \(\log x\ge10^{14}C_{\rm par}\ge6.4\cdot10^{15}\),
so \(x\ge10^4\), \(d_K\le C_{\rm par}\le x\), and
\(b\ge x^{10^{12}}\). To bound the cyclotomic modulus \(q_1\), use
\[
 q_1=3q_0\ell_0m^{22},\qquad
 \ell_0\le81s,\qquad s\le32\log x,\qquad
 m\le2\sqrt x,\qquad r\le3x^5.
\]
Here \(s\ge1\) and \(\ell_0\) is the prescribed power of three.
Put \(\ell_x=\log x\).  Since
\(3\cdot81\cdot32\cdot2^{22}=32614907904<10^{14}\)
and \(q_0\le C_{\rm par}\le\ell_x/10^{14}\),
\[
 q_1\le(3\cdot81\cdot32\cdot2^{22})q_0\ell_x x^{11}
       \le\ell_x^2x^{11}\le x^{12}.
\]
The last inequality follows from
\(e^{\ell_x}\ge\ell_x^3/6\ge\ell_x^2\), since
\(\ell_x\ge6\).  Also \(f=[E:K]\le q_1\).  We now take
\(C_{\rm diff}=q_1d_K\), the integer in the different used in
the short-frame argument.  Thus
\[
 f,q_1\le x^{12},\qquad C_{\rm diff}\le x^{13},\qquad
 t=5r\le15x^5\le x^6,\qquad n_*=2ft^3\le2x^{30}.
\]
The two level primes are at least \(b^{10}\), so
\(M\ge b^{20}\).  The fixed Weil scalar satisfies
\(\operatorname{Im}\tau(\mathfrak j)=d_K^{-1/2}\) at every
infinite place.  Consequently
\[
 \kappa_{\rm F}:=\min_\tau
       \sqrt{2\pi\operatorname{Im}\tau(\mathfrak j)}
       =\sqrt{2\pi}\,d_K^{-1/4}\ge x^{-1}.
\]
\Slink{New/Reduction/Data/AdmissibleData}{L75-L160}{The admissible-record scale and rank fields};
\Slink{New/Reduction/Data/Magnitudes}{L53-L85}{The parameter bound and scale inequalities};
\Slink{New/Reduction/Data/Sizes}{L121-L141}{The field-degree and conductor bounds};
\Slink{New/Derivatives/Field/WeilData}{L424-L441}{The fixed Weil scalar}.

With \(a,a'\) the positive ranks of \(V,V'\), the three
conditions needed below are
\[
 \begin{gathered}
 b^6\frac{q_1}{M}
       \le\kappa_{\rm F}
              \frac{b^{-13}}{6C_{\rm diff}(ft)^2t^2},\\
 1\le D:=faa'\le ft^2<2n_*,\qquad
                         100(d+4n_*)\le b^2.
 \end{gathered}
 \tag{SM}
\]
For the first, the explicit bounds just obtained give
\[
 \frac{6q_1C_{\rm diff}(ft)^2t^2}{\kappa_{\rm F}}
      \le6x^{74}\le x^{75}\le b.
\]
Combining this with \(M\ge b^{20}\) proves the claimed
inequality.  The dimension inequality follows from
\(1\le a,a'\le t\), \(f\ge1\), \(t\ge1\), and
\(2n_*=4ft^3\).  Finally,
\[
 400n_*\le800x^{30}\le x^{32}\le b,
 \qquad \sqrt b\ge200,
\]
where \(x\ge10^4\) and \(b\ge x^{10^{12}}\) justify both
comparisons.  Since the polynomial degree satisfies
\(d\le b^{3/2}\) and \(b\ge2\),
\[
 100(d+4n_*)\le100b^{3/2}+b
                  \le\tfrac12b^2+\tfrac12b^2=b^2.
\]
The first inequality in (SM), together with (HM), proves that
nonzero Fock coordinates in \(\mathcal L_0\), and differences
of distinct ones, have length at least \(b^6\).

Apply Lemma~\ref{span20-fock-decay} with \(q=2n_*\) and
separation \(b^6\).  The pair action has operator norm at most
\(|h||h'|\): each place is a tensor product, and the largest
block norm is the largest place norm.  The sum of the nonzero
terms in \eqref{span20-sparse-expansion} is therefore at most
\[
 (|h||h'|)^{3q}\|v_P\|^2
       \left\{\frac{100(d+2q)}{b^{12}}\right\}^{q}
 \le (|h||h'|)^{6n_*}\|v_P\|^2 b^{-20n_*}.
\]
This proves the claimed estimate for the explicit datum
\((\mathrm{SF})\).
\Slink{New/OneLift/ComparisonOperator/ThetaKernelEstimates}{L197-L242}{First minimum of Hom};
\Slink{New/OneLift/ComparisonOperator/ThetaKernelEstimates}{L408-L594}{Exact sparse Fourier average};
\Slink{New/OneLift/ComparisonOperator/ProductsSpan}{L124-L179}{Its original scales}.
\proofcode{}{\rangeref{New/Reduction/Data/AdmissibleData}{L75-L160}{AdmissibleData},
\rangeref{New/Reduction/Data/Magnitudes}{L53-L85}{Magnitudes},
\rangeref{New/OneLift/ComparisonOperator/ProductsSpan}{L124-L179}{ProductsSpan}}
\end{proof}

\begin{checkpointlemma}[Holomorphic model and quantitative integration]
\label{span20-hol-integral}
Order the indices of \(U(a,a')\) with positive signs first, and
let \(m_u\) denote the original holomorphic product of principal
minors of weight \(u\), normalized by \(m_u(1)=1\).
For weights dominant within each sign block, the following identities
hold whenever their integrals exist:
\begin{align}
 \int_0^1\chi_u(\theta)^{-1}F(r_\theta h)\,d\theta
       &=m_u(h)F(1),
       \label{span20-circle-mean}\\
 \int F(h)\overline{m_u(h)}\,dh
       &=F(1)\int|m_u(h)|^2\,dh.
       \label{span20-hol-reproduction}
\end{align}
Here \(F\) is holomorphic of weight \(u\),
\(r_\theta=\operatorname{diag}(e^{2\pi i\theta o(i)})\), the
integer order \(o\) is strictly increasing, and \(\chi_u\) is
its weight character, multiplied over the complex places.

Suppose now the rank \(n\) satisfies \(1\le n\le t\), both \(u,u'\) have gap
at least \(300n_*\) from the positive to the negative sign
block, and \(|u_{\tau,i}|\le5b\).  Then
\begin{equation}
 I_u:=\int|m_u|^2>0,\qquad
 \int|m_{u'}(h)|\,|h|^{6n_*}\,dh\le b^{n_*}I_u.
 \label{span20-weighted-integral}
\end{equation}
The integrand on the left is integrable.  Consequently every
continuous \(A\) satisfying \(|A(h)|\le C|h|^{6n_*}\) obeys
\(\left|\int A m_{u'}\right|\le Cb^{n_*}I_u\).
\end{checkpointlemma}

\begin{proof}
We recall the elementary analytic reason for the model function.
On the flag coordinate cell write a matrix as a lower
unipotent factor times an upper triangular factor.  Holomorphy
and the triangular weight law expand \(F\) in the lower
coordinates.  Conjugation by \(r_\theta\) multiplies each such
coordinate by a strictly positive integral power of
\(e^{2\pi i\theta}\).  Thus circle averaging retains only the
constant coefficient; the triangular character supplies the
leading-principal-minor product.  If \(u\) is only block
dominant, add to every positive-block entry the same integer
\(c_\tau=2\sum_i|u_{\tau,i}|\).  Multiplying \(F\) by the
corresponding positive-block determinant power gives a fully
dominant weight.  Its polynomial minor character has no poles.
Apply the preceding constant-term calculation and divide by that
determinant, which is nonzero on \(U(a,a')\).  Analytic continuation
from the flag cells gives \eqref{span20-circle-mean} everywhere.
Equivalently this is Cauchy's formula for the contracting lower
flag coordinates; the positive-first order ensures the contraction
stays in the domain of the holomorphic triangular extension.
The same calculation proves \(m_u\) is holomorphic of weight
\(u\).  Averaging the integrand of
\eqref{span20-hol-reproduction} over left multiplication by
\(r_\theta\), which preserves Haar measure, proves that identity.

The normalized holomorphic discrete-series coefficient is exactly
\(m_u\).  Its doubled parameter is
\(\ell=2u+2\rho(-o)\); its lowest compact highest weight is
\(u\).  To check the equality in the Flensted--Jensen formula,
factor a matrix near the identity as \(x_-ax_+\), with \(a\)
block diagonal and \(x_\pm\) in the two off-diagonal
corner-unipotent groups.  Conjugation by the compact block group
keeps them in those corners.  In the parameter order they are
triangular, with all diagonal entries one, so they leave every
denominator weight-minor in the Flensted--Jensen integral unchanged.
Thus the integral at \(x_-ax_+\) equals that at \(a\).
Inside each diagonal block factor \(a=b_-b_+\) by Gauss
elimination.  The triangular transformation formula already
proved for the normalized integral gives
\(b_-^u b_+^u\), since its value at one is one.
The product of minors \(m_u\) has exactly these two
transformation laws and the same value at one.  Hence the two
functions agree near the identity, and then on the connected
real group by analytic continuation.  No scalar remains.
The gap assumption here
implies excess discrete-series gap \(12n_*\), since, for rank
\(n\le t\),
\[
       500n^3+12n_*+n+1<300n_*,\qquad 2n^3\le n_*.
\]
Thus all earlier determinant-decay and unitary derivative estimates
apply to this very model function.

We compute the volume of an operator-norm ball at one real place.
Write \(p,q\) for the signature and \(k=\min(p,q)\). In compact-dual
Haar measure, for \(T\ge1\) and \(m=2pq>0\),
\begin{equation}
 \operatorname{vol}\{g\in U(p,q):\|g\|\le T\}
       =\bigl((T-T^{-1})/2\bigr)^m .
 \label{eq:unitary-operator-ball}
\end{equation}
In rectangular matrix coordinates \(Z\), the invariant densities on
the noncompact domain and the compact Grassmannian chart are
\(\det(I-Z^*Z)^{-p-q}\,dZ\) and \(\det(I+Z^*Z)^{-p-q}\,dZ\)
up to their common constant at zero. Indeed the invariant tangent
metric transports a tangent matrix \(H\) to
\((I\mp ZZ^*)^{-1/2}H(I\mp Z^*Z)^{-1/2}\) with its Euclidean
metric. Compact-dual normalization identifies the two tangent densities
and uses probability on the common compact subgroup.
Write \(v_i\) for the ordered squared singular values of \(Z\).
The singular-value Jacobian contributes
\(\prod_i v_i^{|p-q|}\prod_{i<j}(v_i-v_j)^2\).
Changing variables to \(x_i=v_i/(1-v_i)\) on the noncompact space
and \(x_i=v_i/(1+v_i)\) on the compact space gives in both cases
the density \(\prod_i x_i^{|p-q|}\prod_{i<j}(x_i-x_j)^2\,dx\)
with the same constant \cite[\S2.9, (2.15)--(2.17)]{neretinballs}.
The compact chart has full measure and its ordered unit cube has
mass one. For the noncompact Cartan parameters \(t_i\),
\(x_i=\sinh^2 t_i\) and \(\|g\|=e^{\max t_i}\).
Thus the ball corresponds to the cube dilated by
\(\sinh^2(\log T)\). Its mass scales by the \(pq\)-th power of
this factor, proving \eqref{eq:unitary-operator-ball}.

For \(A>m\), integration of the ball volumes gives
\[
 \int\|g\|^{-A}\,dg
 = A\int_1^\infty T^{-A-1}\bigl((T-T^{-1})/2\bigr)^m\,dT
 =\frac{A}{2^{m+1}}\mathrm B\bigl((A-m)/2,m+1\bigr)
\]
by the substitution \(T^{-2}=u\), where \(\mathrm B\) is the beta
function. The integral is at most one for \(A\ge m+2\), by its
value at \(m+2\) and monotonicity. For \(pq=0\) the whole group has
mass one and norm one. Now \(n=p+q\). The formal degree
\(e_\ell=(\int|m_u|^2)^{-1}\) from Section~\ref{full:traces}
is bounded by \((10b+n)^{n(n-1)/2}\) since the doubled parameter
has absolute values at most \(10b+n\). As \(n\le t\le b\) and
\(b\ge10^{12}\), we obtain
\begin{equation}
 e_\ell\int(2/\|g\|)^{10n^3}\,dg\le 2^{10t^3}b^{t^2}.
 \label{span20-one-place-tail}
\end{equation}

Determinant decay for the weight \(u'\) gives
\(|m_{u'_\tau}(h_\tau)|\le(2/\|h_\tau\|)^a\)
for every \(a\le12n_*\).  Choose a place of largest norm and
use \(a=10n^3+6n_*\) there and \(a=10n^3\) at the others.
These exponents are permitted since
\(10n^3+6n_*\le11n_*<12n_*\).
It follows that
\[
 |m_{u'}(h)||h|^{6n_*}
 \le2^{6n_*}\prod_\tau(2/\|h_\tau\|)^{10n^3}.
\]
Apply \eqref{span20-one-place-tail} at every place and use
\(I_u=\prod_\tau e_{\ell_\tau}^{-1}>0\).  The total factor is
at most
\[
 2^{6n_*}\{2^{10t^3}b^{t^2}\}^{f}
 =2^{22ft^3}b^{ft^2}\le b^{2ft^3}=b^{n_*},
\]
since \(b\ge x^3\ge10^{12}>2^{22}\) and \(t\ge1\).  This proves
\eqref{span20-weighted-integral}, including integrability and the
stated majorant consequence.
\proofcode{, comparison}{The exact volume replaces the covering estimate
in the formal integration bound.
\rangeref{Lib/DiscreteSeries/Holomorphic/ModelFunction}{L190-L293}{ModelFunction},
\rangeref{Lib/DiscreteSeries/Holomorphic/ModelFunction}{L528-L684}{ModelFunction},
\rangeref{New/OneLift/ComparisonOperator/ThetaKernelEstimates}{L634-L879}{ThetaKernelEstimates}}
\end{proof}

\begin{checkpointlemma}[The first minimum where a form exceeds half its supremum]
\label{span20-peak}
Call \(g\) a peak of a nonzero bounded function \(F\) if
\(|F(g)|>\frac12\sup |F|\). Let \(F\) be a bounded, nonzero
automorphic form, adelically holomorphic in positive-first order.  Suppose its weights have
gap at least one and absolute value at most \(A\ge2\).
Suppose it has principal level \(a\in\mathcal O_E\), where
\(\bar a=-a\) and \(0<\operatorname{Im}\tau(a)\le A'\),
\(A'\ge1\).  At every point \(g\) with
\(|F(g)|>\frac12\sup|F|\),
\begin{equation}
                         \lambda(Vg)\ge(AA')^{-1/2}.
 \label{span20-peak-minimum}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Suppose an integral finite-coordinate rational vector \(v\ne0\)
has archimedean length less than \((AA')^{-1/2}\le1\).
It is isotropic: its hermitian norm is an algebraic integer,
and every conjugate has modulus less than one, so its integer
norm forces it to be zero.  In the moved coordinates put
\(J=\operatorname{diag}(\varepsilon_i)\) and
\(t=1-avv^*J\).  Isotropy and \(\bar a=-a\) give
\(t^*Jt=J\).  Its conjugate by \(g\) is rational, and its
finite component is congruent to one modulo \(a\).
Consequently \(h\mapsto F(gh)\) is left invariant under
\(t_\infty\).

At each infinite place put
\(\eta_\tau=\operatorname{Im}\tau(a)|v_\tau|^2>0\).
Then \(A\sum_\tau\eta_\tau<1\), so every \(\eta_\tau<1/2\).
For \(z\in\mathbb H\), consider
\(X_\tau(z)=1-\tau(a)(z-i)v_\tau v_\tau^*J\).
At a fixed place write \(X=X_\tau(z)\), \(v=v_\tau\),
\(\eta=\eta_\tau\), \(y=\Im z\), and \(T=2\Re(\tau(a)(z-i))\).
Isotropy gives \(X^*JX=J-TJvv^*J\).
For \(0\le k\le n\) let \(p_k\) be the determinant of its leading
\(k\)-by-\(k\) block divided by the corresponding determinant of \(J\),
with \(p_0=1\). The rank-one identity \(\det(I+ab^*)=1+b^*a\),
obtained by multilinearity in the columns, gives
\[
 p_k=1-T\sum_{i\le k}\varepsilon_i|v_i|^2 .
\]
The positive coordinates come first, and by isotropy their squared
lengths sum to \(|v|^2/2\). Thus \(p_k\) runs monotonically from \(1\)
to \(p=1+\eta(y-1)\) on the positive block and back to \(1\) on the
negative block. All \(p_k\) are positive. Indefinite Gram--Schmidt
therefore gives \(X=hb\) with \(h\in U(J)\), \(b\) upper triangular
and \(b_{kk}=(p_k/p_{k-1})^{1/2}\), by taking leading Gram determinants.

For \(y\ge1\), the sums of \(\log(p_k/p_{k-1})\) on the two blocks
are \(\log p\) and \(-\log p\); each summand has the sign of its block
sum. Since the negative-block weights exceed the positive-block weights
by at least one, \(|b^u|\le p^{-1/2}\). For \(0<y<1\) the sum of the
absolute logarithmic increments is \(2|\log p|\), so
\(|b^u|\le p^{-A}\le(1-\eta)^{-A}\le e^{2A\eta}\).

Evaluate the holomorphic triangular extension of \(F(g\,\cdot)\) at
\(X(z)\). Its value \(f(z)\) is one-periodic since
\(X(z+1)=t_\infty X(z)\), and \(f(i)=F(g)\). With \(C=\sup|F|\),
the weight law and \(A\sum_\tau\eta_\tau<1\) give \(|f|\le Ce^2\).
The bound for \(y\ge1\) gives \(f(z)\to0\) uniformly as \(y\to\infty\).
In the coordinate \(q=e^{2\pi iz}\) this is a bounded
holomorphic function on the disc, zero at its center.
Schwarz's lemma gives
\(|F(g)|\le Ce^{2-2\pi}<C/2\), contradicting the peak.
Every bounded nonzero function has a point exceeding half its
supremum, so this argument does not assume a maximum is attained.
\proofcode{, comparison}{Lean constructs the triangular change of basis
entry by entry. Its diagonal suffices here and follows from the leading minors.
\rangeref{Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp}{L94-L163}{PeaksAwayFromCusp},
\rangeref{Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp}{L250-L366}{PeaksAwayFromCusp},
\rangeref{Lib/DiscreteSeries/Holomorphic/PeaksAwayFromCusp}{L433-L617}{PeaksAwayFromCusp}}
\end{proof}

\begin{checkpointlemma}[Vanishing of the lift and its archimedean convolution]
\label{span20-sharp-convolution}
Let \(S,T\) have ranks \(n,n'\) with \(n'>2n\), and let
\(F_f\) be the indicator of an inclusion matrix
modulo a nonzero proper principal ideal \(\mathfrak m\) of
\(\mathcal O_E\), with the vacuum elsewhere. Assume
\(\mathfrak m+\overline{\mathfrak m}=\mathcal O_E\).  Write \(\chi_S\) for the splitting character
acting on the source: it is the second character in
\(\theta_{S,T;\chi_T,\chi_S}\).  Assume
\[
          \chi_S(\det k)=1\qquad(k\in J(\mathfrak m)).
\]
For the prescribed tame characters it is sufficient that
\(\chi_S\) be tame at the places of \(\mathfrak m\) and
unramified elsewhere.  Alternatively, let the modulus be
\((1)\), let \(F_f\) be the unit finite vacuum, let \(S\)
be definite, and suppose \(\chi_S\) has trivial tame part
at every finite place; this gives the same character condition
on \(J((1))=K_0\), the full integral finite subgroup.
Let \(v\ne0\) be a Fock vector and suppose
\(k(h)=\langle v,\Omega(h,1)v\rangle\) is integrable.
For a rapidly decreasing automorphic function \(y\) at this level, let
\[
  \bigl(\operatorname{realConv}(k)y\bigr)(g)
     =\int_{U(S)_\infty} k(h)\,y\bigl(g(h,1)\bigr)\,dh .
\]
Then
\[
             \Theta_{v\otimes F_f}y=0
          \quad\Longrightarrow\quad
             \operatorname{realConv}(k)y=0.
\]

\end{checkpointlemma}

\begin{proof}
Put \(R=\mathcal O_E/\mathfrak m\) and
\(J=J(\mathfrak m)\subseteq K_0\), with
\(\operatorname{vol}(K_0)=1\).  The finite action of an integral
source element \(k\) on a residue datum is
\[
 \omega_f(k)(\Psi\otimes\mathrm{vac})
   =\chi_S(\det k)^{-1}
       \bigl[X\mapsto\Psi(X\bar k)\bigr]\otimes\mathrm{vac}.
\]
If \(k\in J\), then \(\bar k=1\).  The character hypothesis
therefore makes \(J\) fix \(F_f\), including its scalar factor.
For the stated sufficient tame condition, the restriction of
\(\chi_S\) to finite integral determinants is the product of
its residue characters at the places of \(\mathfrak m\);
these all take the value one on \(\det\bar k=1\).

The left-inverse support argument proving
\eqref{theta-first-sharp-mass} applies in these ranks.
At a finite point \(g\) integral away from
\(\mathfrak m\overline{\mathfrak m}\), nonzero overlap of
\(F_f\) and \(\omega_f(g)F_f\) forces \(g\in J\).
Together with the just-proved invariance, this gives
\[
 \langle F_f,\omega_f(g)F_f\rangle
       =\|F_f\|^2\mathbf1_J(g).
\]
Each prime of \(\mathfrak m\) lies over a split place of \(E/E^+\),
and its conjugate is absent from \(\mathfrak m\). On the chosen
factor the integral unitary group is \(\mathrm{GL}_n(\mathcal O_{E_w})\);
the conjugate factor is determined by the inverse adjoint.
Reduction onto \(\mathrm{GL}_n(R)\) is therefore surjective with
kernel \(J\) in \(K_0\). Thus \(\operatorname{vol}(J)=1/\#\mathrm{GL}_n(R)\)
and the sharp mass is
\[
 \begin{split}
 c_f&=\|F_f\|^2\operatorname{vol}(J)\\
    &=\{\#\operatorname{Mat}_{n'\times n}(R)
                         \#\operatorname{GL}_n(R)\}^{-1}>0.
 \end{split}
\]
The character condition is needed here: without it, the
coefficient on \(J\) would be
\(\chi_S(\det k)^{-1}\|F_f\|^2\), whose integral over \(J\)
is zero when that character is nontrivial.  Thus support
alone would not give the asserted positive mass.
\Slink{Lib/SiegelWeil/RallisInner/SharpData}{L530-L540}
{The finite action and its determinant character};
\Slink{Lib/SiegelWeil/RallisInner/SharpData}{L624-L655}
{The principal-level character hypothesis and sharp mass}.

For the nontrivial modulus, a prime divisor supplies a place
where matrices congruent to the inclusion are injective, so the
datum is clean for \eqref{theta-first-doubling}.
In the unit-modulus case \(c_f=1\): the finite vacuum has
norm one and its matrix coefficient is one on the full integral
subgroup, because \(\chi_S\) is trivial there.  There are no
omitted finite places in the neighbor series.

Since a definite \(S\) is anisotropic over \(F\),
\eqref{theta-first-doubling} applies to the unit vacuum as well.

In either case put
\(y_1=\operatorname{realConv}(k)y\) and
\(z=\mathcal R_A y_1\), with \(\mathcal R_A\) the original
unramified neighbor series away from the modulus.  Since \(y\)
is bounded and \(k\in L^1\), \(y_1\) is bounded, continuous,
automorphic and fixed by the integral subgroup away from the
modulus.  Absolute summability of the neighbor coefficients makes
\(z\) bounded, continuous and automorphic as well.

Doubling, sharpness and commutation of real and finite
translations give, for \(\phi=v\otimes F_f\),
\[
 \langle\Theta_\phi y',\Theta_\phi y\rangle
   =\operatorname{vol}[U(T)]\,c_f\,\langle y',z\rangle
\]
for every rapidly decreasing \(y'\).  The quotient volume and
\(c_f\) are strictly positive, so vanishing of the displayed
theta lift gives \(\langle y',z\rangle=0\).
Every right translate of \(y\) is rapidly decreasing. Hence \(z\)
is orthogonal to their closed linear span in \(L^2([U(S)])\).
This span contains \(y_1\), since \(k\in L^1\), and then contains
\(z=\mathcal R_Ay_1\) by absolute summability of the neighbor series.
Thus \(z=0\) in \(L^2\), and everywhere by continuity and full
support of Haar measure. Injectivity of \(\mathcal R_A\) on bounded
functions of this level gives \(y_1=0\).
\emph{Comparison with Lean.} Passing to the closed span combines the
averaging of the real translates and the sum over finite translates.
\Slink{Lib/SiegelWeil/RallisInner/SharpData}{L306-L365}{The bounded-convolution argument}.
The unit-modulus definite-source alternative is also the
first alternative in
\Slink{Lib/SiegelWeil/RallisInner/SharpData}{L580-L620}{Sharpness without a clean finite prime}.
\proofcode{}{\rangeref{Lib/Weil/DualPair/Defs}{L205-L213}{Modulus},
\rangeref{Lib/SiegelWeil/RallisInner/SharpData}{L530-L540}{SharpData},
\rangeref{Lib/SiegelWeil/RallisInner/SharpData}{L580-L655}{SharpData}}
\end{proof}

\begin{checkpointtheorem}[Exact finite theta reproduction]
\label{span20-theta-reproduction}
Let \(S\) have rank \(n\), and let a positive definite target
\(T\) have rank \(n'>2n\).  Fix the indicator of an
inclusion \(n\hookrightarrow n'\) modulo
a nonzero proper principal ideal \(\mathfrak m=(a)\) with
\(\mathfrak m+\overline{\mathfrak m}=\mathcal O_E\).
Assume the splitting characters are trivial on the finite units.  Suppose \(v_0=v_{Q_0}\ne0\) is
holomorphic of weight \(u\), with \(m_u\in L^1\).
At each definite principal-level class \(c\), choose finitely
many polynomials \(Q_{c,l}\) whose Fock vectors span the orbit
of \(v_0\) under the real definite group.
Then for each adelic \(g_0\) there are constants \(a_{c,l}\),
independent of \(y\), such that every rapidly decreasing
automorphic \(y\) of level \(a\) satisfies
\begin{equation}
 \int_{G_\infty}y(g_0h)m_u(h)\,dh
   =\sum_{c,l}a_{c,l}
       \int_{[U(S)]}y(g)\theta[\mathbf1_{\rm incl},Q_{c,l}](g,c)\,dg.
 \label{span20-finite-reproduction}
\end{equation}
The coefficients are allowed to depend on \(g_0\), but there
is one finite family of kernels for all \(y\).
\end{checkpointtheorem}

\begin{proof}
The coefficient
\(h\mapsto\langle v_0,\Omega(h,1)v_0\rangle\) is holomorphic
of weight \(u\), hermitian, and has value \(\|v_0\|^2\) at one.
Its left torus law follows from its right law by hermitian
symmetry.  Equation~\eqref{span20-circle-mean} therefore gives
\[
           \langle v_0,\Omega(h,1)v_0\rangle
                         =\|v_0\|^2m_u(h).
\]
If all the pairings on the right of
\eqref{span20-finite-reproduction} vanish, the lift with
\(Q_0\) vanishes at every point of the definite group.  Indeed
move a finite point to one of the finitely many classes by a
rational element and a principal-level element.  The latter fixes
the inclusion datum.  Move the remaining real group element to
the Fock vector and expand it in the specified \(Q_{c,l}\).
This proves vanishing everywhere.  The finite-unit-character
assumption gives \(\chi_S(\det k)=1\) on the source principal
level, so the character hypothesis of
Lemma~\ref{span20-sharp-convolution} holds.  That lemma then
forces the left side of
\eqref{span20-finite-reproduction} to vanish.

This implication is enough even though the space of rapid
functions is not finite dimensional.  Let \(L\) be the map
to the finite vector of right-hand pairings, and let \(\ell\)
be the left-hand functional.  We proved
\(\ker L\subseteq\ker\ell\).  Hence \(\ell\) descends to
the finite-dimensional image of \(L\); extend it linearly to
the whole coordinate space.  Its coordinates are the required
\(a_{c,l}\).  Boundedness of \(y\) and integrability of \(m_u\)
justify the left functional, while rapid decay against the
polynomial-growth theta kernels justifies the right ones.

The polynomial families used below satisfy the orbit condition
without enlarging the original choices.  The definite group acts
by linear substitutions of the row variables.  Cauchy--Binet
expresses a substituted power or product of minors as a finite
linear combination of products of minors.  Substituting any of
the invertible short row matrices chosen for the definite class
does not change that span.  For a fixed Schur shape the same
statement is the defining expansion in its tableau polynomials.
No integral inverse of these row matrices is needed: the
reproduction coefficients in this theorem are complex.
\proofcode{}{\rangeref{Lib/SiegelWeil/Reproduction}{L288-L454}{Reproduction}}
\end{proof}

\paragraph{The finite carrier data.}
Fix \(1\le j\le m\), and put \(\Delta=2r^8\).
The determinant character on the carrier group is
\[
 \mathrm{carrierChar}(j)=\mu^\flat
 \upsilon^{m+j+\lfloor(t+k-1)/2\rfloor-j\Delta},
\]
where \(\mu^\flat\) is the initial character of weight \(-\kappa_0\)
and \(\upsilon\) the weight-one splitting character. Both were chosen
with trivial finite character on integral units; their indicated product
is therefore trivial on the determinants of finite integral unitary points.
\Slink{New/OneLift/ComparisonOperator/ExchangeData}{L267-L285}{The determinant character and its finite restriction}.

Write \(a=3m\), \(n_+=r+9m+1\) and
\(R=\mathcal O_E/(\pi_M^2)\). For each row module
\(U\subseteq R^{n_+}\) generated by at most \(a\) rows, choose one
matrix \(s\in M_{a,n_+}(R)\) generating it. Set
\[
 P_U(Z)=\mathbf1_{\{sZ=0\}},\qquad Z\in M_{n_+,a}(R).
\]
At twist \(\vartheta\) let \(R_\vartheta=\mathcal O_E/(\pi_M^2 Q_\vartheta)\);
on this larger residue ring take the pullback
\(P_{U,\vartheta}(Z)=P_U(\pi_\vartheta Z)\) under reduction
\(\pi_\vartheta:R_\vartheta\twoheadrightarrow R\).
Let \(\mathcal F_i\) be the carrier integral with finite datum \(P_U\),
indexed by this \(s\), a definite class and a choice of rows for the
minors. The theta kernels in the integral are specified below.

\begin{checkpointtheorem}[Approximation of a fixed archimedean function]
\leavevmode\label{span20-choice-approx}
There is a bounded continuous function \(\mathcal F^0\) on
\(U(W_j)_\infty\), with \(\mathcal F^0(1)\ne0\), such that
whenever
\(\lambda(W_jg)\ge(5b^{24})^{-1/2}\), there is a complex combination
\(\mathcal F_g=\sum_i c_i(g)\mathcal F_i\) satisfying
\begin{equation}
 |\mathcal F_g(gh)-\mathcal F^0(h)|
 \le2b^{-19n_*}|\mathcal F^0(1)|\,|h|^{6n_*}
                 \qquad(h\in U(W_j)_\infty).
 \label{span20-choice-error}
\end{equation}
The model \(\mathcal F^0\) transforms by a single character under left
translation by the circle \(r_\theta\) of Lemma~\ref{span20-hol-integral}.
It is fixed before \(g\). For each fixed
\(g\), the coefficients \(c_i(g)\) are independent of \(h\);
they need not be independent of \(g\).
\end{checkpointtheorem}

\begin{proof}
Write \(\varphi^\circ\) for the auxiliary lift on \(S=E^{2m,m}\)
defined in Lemma~\ref{gluing20-carrier}. It is nonzero, rapidly
decreasing, of full finite level, and holomorphic of weight
\(u_c=(0;3m)\). Choose a peak \(g_1\) of \(\varphi^\circ\).  Apply
Lemma~\ref{span20-peak} with level \(\sqrt{-d_K}\),
\(A=5b\), \(A'=\sqrt b\), to obtain
\[
                \lambda(Sg_1)\ge(5b^{3/2})^{-1/2}.
\]
By the definition of a peak, the bounds \(|\varphi^\circ(x)|\le2|\varphi^\circ(g_1)|\)
hold at every \(x\).

Put
\[
 \widetilde W=W_j\oplus(E^j)^-\oplus E^{3m-j},\qquad
 W^\flat=E^{6m+1},\qquad
 P=\operatorname{paddedMinorProd}(j).
\]
The polynomial \(P\) is a product of minors. Its negative minor
uses \(m\) distinct negative rows and all \(m\) negative
columns of \(S\).  For each height \(h\), its positive minor
uses \(2m\) distinct positive rows and all \(2m\) positive
columns.  At a place \(\tau\) write
\[
 \mu_\tau=\#\operatorname{DetIndex}(j,\tau),\quad
 \Delta'=r^8-(t+1)/2,\qquad n''=r+9m+1.
\]
The exponents are \(\mu_\tau+n''+m\) for the negative minor
and the positive column counts for the positive minors;
the latter sum is \(\mu_\tau-\Delta'\).
Thus \(P\ne0\), all its variables have matching signs in row
and column, and its degree is at most
\(10fmb\le b^{3/2}\).  Write \(c_P\) for its normalized
real Weil coefficient with the original ordered character weights
\(\gamma_\tau=m\) and \(\gamma'_\tau=m-\mu_\tau\).
In the pair action the second character supplies the determinant
twist on the first group.  Unitarity gives
\(|c_P(h,h')|\le c_P(1,1)=\|v_P\|^2>0\).

Since every minor uses all columns of its sign, linear
substitution by a real point of \(S\) multiplies it by that
sign's principal minor.  The Fock Gaussian formula has no
mixed contraction: \(P\) uses only positive Fock-sign variables.
Taking those determinants and the splitting-character factor gives
the exact identity
\begin{equation}
       c_P(h,1)=c_P(1,1)m_{u_2}(h)\overline{m_{u_3}(h)},\qquad
 \begin{cases}
  u_1=(-\Delta';6m+1),\\
  u_2=(\Delta';\mu_\tau+r+2m),\\
  u_3=(0;\mu_\tau+r+11m+1).
 \end{cases}
 \label{span20-carrier-weights}
\end{equation}
In particular \(u_c+u_1+u_2=u_3\).  To check the Gaussian
factor directly, its denominator is the negative principal
minor of the pair action.  At each place it equals the
positive minor divided by \(\det h\), to the number of positive
rows, times the negative minor divided by \(\det h\), to the
number of negative rows.  Jacobi's complementary-minor identity
and the character \((\det h)^{-(m-\mu_\tau)}\) give precisely
the three weights displayed above.  Thus this identity contains
no scalar other than \(c_P(1,1)\).

Both \(u_1,u_3\) have gap at least \(300n_*\), and
\(|u_{3,\tau,i}|\le5b\); these follow respectively from
\(300n_*+t\le r^8\) and the original bound
\(2\mu_\tau+2n''\le5b\).
Set
\[
 J=\int|m_{u_3}|^2>0,\qquad
 \mathcal F^0(h)=\int_{U(S)_\infty}
       \varphi^\circ(g_1x)c_P(x,h\oplus1)m_{u_1}(x)\,dx.
\]
Lemma~\ref{span20-hol-integral} proves absolute convergence,
boundedness and continuity. Each padded minor uses columns of one sign.
The diagonal matrix \(r_\theta\oplus1\) thus multiplies each of its rows
by a unit scalar, conjugated when the Fock coordinate is conjugated.
Every determinant term uses the same rows. The minors, the invariant Gaussian and the fixed
determinant twist therefore give \(v_P\) a circle character \(\xi\).
In \(c_P(x,(r_\theta h)\oplus1)\) the rotation commutes with the
carrier action. Moving it across the inner product multiplies the
coefficient by \(\xi(\theta)\), since its inverse acts on the first
vector and the first variable is conjugate-linear. Integration in
\(x\) gives \(\mathcal F^0(r_\theta h)=\xi(\theta)\mathcal F^0(h)\).
Equations
\eqref{span20-carrier-weights} and
\eqref{span20-hol-reproduction} give the exact nonzero value
\begin{equation}
       \mathcal F^0(1)=J\varphi^\circ(g_1)c_P(1,1)\ne0.
 \label{span20-model-value}
\end{equation}

Each of the two standard definite padding summands has cut-off
first minimum one.  The Euclidean norm on their orthogonal sum
therefore gives
\(\lambda(\widetilde W(g\oplus1))\ge\lambda(W_jg)\).
Consequently, at any \(g\) in the
statement,
\[
 \lambda(Sg_1)\lambda(\widetilde W(g\oplus1))
       \ge\frac1{5b^{3/4+12}}
       =\frac1{5b^{51/4}}\ge b^{-13},
\]
where \(b^{1/4}\ge5\).
Fix such a base point \(g\).  Theorem~\ref{span20-sparse} supplies
a datum \(\Psi_g\), chosen from \((Sg_1,\widetilde W(g\oplus1))\), for
\((S,\widetilde W)\) whose kernel approximates \(c_P\) with
error \(b^{-20n_*}(|x||h|)^{6n_*}c_P(1,1)\).
Integrating this difference against
\(\varphi^\circ(g_1x)m_{u_1}(x)\) and applying
\eqref{span20-weighted-integral} bounds it by
\[
 2|\varphi^\circ(g_1)|c_P(1,1)J
                     b^{-19n_*}|h|^{6n_*}.
\]
This is \eqref{span20-choice-error} by
\eqref{span20-model-value}.

It remains to verify that the integral with the theta kernel is
a combination of the \(\mathcal F_i\).
Apply Theorem~\ref{span20-theta-reproduction} on
\((S,W^\flat)\): its rank is \(6m+1>2(3m)\), its
highest polynomial is a \(\Delta'\)-th power of the positive
minor, and its holomorphic weight is exactly \(u_1\).
The row-polynomial orbit is spanned by the original products
of determinants in the short row matrices of each definite
class.  Keep the selected base point \(g\) and its datum
\(\Psi_g\) fixed.  For every adelic evaluation point \(\xi\), the function
\[
  x\longmapsto\varphi^\circ(x)
                  \theta[\Psi_g,P](x,\xi\oplus1)
\]
is rapidly decreasing of principal level \(\pi_M^2\): for
each fixed \(\xi\), the theta kernel and its translates have
polynomial growth in \(x\), which the rapid carrier absorbs.
No growth constant uniform in \(\xi\) is needed here.
The reproduction formula at \(g_1\) has coefficients \(a_r\)
fixed for every rapidly decreasing input function.  It writes
the desired real integral as a finite sum of its pairings with
the \((S,W^\flat)\) kernels.
The product of two such kernels is the kernel for the orthogonal
sum \(\widetilde W\oplus W^\flat\), with product polynomial and product
finite datum \(H(Z)=\Psi_g(Z_1)\mathbf1_{\rm incl}(Z_2)\), by absolute
convergence of the two theta sums. We claim that its carrier pairing
is a linear combination of the pairings with \(P_U\), with coefficients
independent of the evaluation point \(\xi\).

For \(b\in\mathrm{GL}_a(R)\), choose an integral finite unitary lift
at the chosen split places, taking the inverse conjugate transpose at
their conjugates. Replacing \(H(Z)\) by \(H(Zb)\) translates the
integrand on \(U(S)\). The carrier has full finite level and the second
splitting character \(\mathrm{carrierChar}(j)\) is trivial on finite units.
Right invariance of Haar measure thus preserves the integral.
Consequently we may average \(H\) over \(b\) before pairing.

Choose a primitive additive character \(\psi\) of \(R\), meaning
that its kernel contains no nonzero ideal. The characters
\(\psi_T(Z)=\psi(\operatorname{tr}(TZ))\) form a basis:
the pairing is nondegenerate by primitivity, and the two matrix spaces
have the same order. Right translation of \(Z\) sends \(T\) to \(bT\)
by cyclicity of the trace. Two matrices \(T\) with the same row module
lie in the same orbit. Indeed, in each local factor with maximal ideal
\(\mathfrak m\), the two generating tuples induce surjections onto
\(U/\mathfrak m U\) from the same residue vector space. A basis change
there takes one surjection to the other. Lift it to an invertible
matrix over the factor; the remaining row differences lie in
\(\mathfrak m U\) and are combinations of the first tuple with
coefficients in \(\mathfrak m\). Adding these coefficients to the
lift preserves invertibility. Combine the local changes over the product \(R\).

For a row module \(V\) let \(\Omega_V=\sum_{\operatorname{Row}(T)=V}\psi_T\).
The orbit averages span the same complex space as the \(\Omega_V\).
For each \(U\), character orthogonality gives
\[
 |U|^aP_U(Z)=\sum_{T\text{ with rows in }U}\psi_T(Z)
            =\sum_{V\subseteq U}\Omega_V(Z),
\]
where the last sum runs over modules generated by at most \(a\) rows.
Indeed one sums each row independently against the corresponding
column of \(Z\); the image of that pairing is an ideal, on which
\(\psi\) is trivial precisely when the ideal vanishes. Induction on
\(|U|\) now expresses \(\Omega_U\) in the span of the indicators.
Applying this to the Fourier expansion of the averaged \(H\) proves
the claim. Together with the fixed reproduction coefficients \(a_r\)
it gives \(\sum_i c_i(g)\mathcal F_i(\xi)\) for every \(\xi\).
Putting \(\xi=gh\) gives \eqref{span20-choice-error} with the same
coefficients for every \(h\).
\proofcode{, comparison}{Lean takes individual matrix characters as
the finite tests. The carrier pairing factors through their orbit
averages, which the row-module indicators span. The additional circle covariance follows from
\rangeref{New/OneLift/ComparisonOperator/ExchangeData}{L249-L265}{the padded minors}.
\rangeref{New/OneLift/ComparisonOperator/ProductsSpan}{L276-L354}{ProductsSpan},
\rangeref{New/OneLift/ComparisonOperator/ProductsSpan}{L404-L511}{ProductsSpan},
\rangeref{New/OneLift/ComparisonOperator/ProductsSpan}{L599-L705}{ProductsSpan}}
\end{proof}

\begin{checkpointlemma}[Circle projection at one peak]
\label{span20-isolation}
Let \(F\) be bounded and adelically holomorphic of weight \(u\), and
let \(z\) satisfy \(|F(z)|>\frac12\sup|F|\). Assume the weight
hypotheses of Lemma~\ref{span20-hol-integral} for \(u,u'\).
Suppose \(K_0\) is bounded and continuous and transforms by one
character under left translation by \(r_\theta\). If a holomorphic
function \(K\) of weight \(u-u'\) satisfies
\[
 |K(h)-K_0(h)|\le\delta |h|^{6n_*},\qquad
 \int\overline{F(zh)}K(h)m_{u'}(h)\,dh=0 ,
\]
then
\begin{equation}
                  |K_0(1)|\le(4b^{n_*}+1)\delta .
 \label{span20-isolation-bound}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Put \(L=K m_{u'}\), \(M=K_0m_{u'}\), and let \(P_u\) denote the
circle average on the left of \eqref{span20-circle-mean}.
It contracts \(L^1\) by Haar invariance, and
\(P_uL=L(1)m_u\) since \(L\) is holomorphic of weight \(u\).
Also \(M\) has a single circle character, since \(m_{u'}\)
does. By character orthogonality \(P_uM\) is \(0\) or \(M\).
In the former case \(|L(1)|=|P_u(L-M)(1)|\le\delta\),
because \(|r_\theta|=|m_{u'}(r_\theta)|=1\).
Thus \(|K_0(1)|\le2\delta\).

In the latter case \eqref{span20-weighted-integral} gives
\[
 \|L-L(1)m_u\|_1
   =\|(1-P_u)(L-M)\|_1\le2\|L-M\|_1\le2\delta b^{n_*}I_u .
\]
All terms are integrable by the same bound and boundedness of \(K_0\).
Pair this difference with \(\overline{F(zh)}\). The \(L\) term
vanishes by hypothesis and the \(m_u\) term has modulus
\(|L(1)F(z)|I_u\) by \eqref{span20-hol-reproduction}. Since
\(\sup|F|<2|F(z)|\), we get \(|L(1)|\le4\delta b^{n_*}\).
Now \(|K_0(1)-L(1)|\le\delta\).
\proofcode{, comparison}{Lean treats a general model by choosing an
approximant at every rotated peak. The single circle character permits
projection of one approximant at \(z\).
\rangeref{New/OneLift/ComparisonOperator/ThetaKernelEstimates}{L981-L1051}{ThetaKernelEstimates}}
\end{proof}

\begin{checkpointtheorem}[Spanning the prescribed finite types by products]
\label{span20-products}
For \(1\le j\le m\), let \(Y\in\operatorname{goodForms}(W_j)\).
Let \(\theta^\circ\) be the prescribed kernel on
\((W_j,V^\circ)\), with
\(\dim V^\circ=t-9m-1>2r\), its inclusion datum modulo
\(\pi_M^2\), and its prescribed negative-letter Schur
polynomials.  If
\begin{equation}
 \int_{[U(W_j)]}Y(g)\mathcal F_i(g)
                       \langle\zeta,\theta^\circ(g,\cdot)\rangle\,dg=0
                         \quad\hbox{for every }i,\zeta,
 \label{span20-products-orthogonal}
\end{equation}
where \(\zeta\) ranges over all values in the prescribed Weyl
module at the finite definite classes, then \(Y=0\).
\end{checkpointtheorem}

\begin{proof}
We first check the holomorphic and level properties used in the
argument.  By Proposition~\ref{chain20-single-lift}, the original
single lift \(L\) from \(W_j\) to its larger definite space is
injective on the principal forms.  The finite-dimensional positive
operator \(L^*L\) is therefore onto, so \(Y=L^*Lv\) for some
principal form \(v\).  The adjoint formula expresses
\(Y\) as a descent with the same joint-harmonic polynomials.
Their highest vector is killed by the holomorphic raising
operators, by the matching-sign minor construction; their compact
orbit spans their prescribed Schur module.  Equivariance thus
shows that \(\overline Y\) is holomorphic of exactly
\(u=\operatorname{conjHolomorphicWeight}(j)\).

The \(\mathcal F_i\) are holomorphic of weight
\(u-u'\), where \(u'=\operatorname{kernelWeight}(j)\).
This follows by differentiating their theta kernels in the real
variable: the same matching-sign minor calculation gives this
weight, and carrier rapid decay permits differentiation under
the integral.  The column gaps give
\[
  \operatorname{gap}(u),\operatorname{gap}(u')\ge300n_*,
                  \qquad |u_{\tau,i}|\le5b.
\]
Both weights are dominant in positive-first order.
The functions \(Y\mathcal F_i\) are rapidly decreasing at
level \(\pi_M^2\): \(Y\) is rapid at its principal level and
the carrier integrals have polynomial growth in the other
variable, as follows from the theta Gaussian majorant and rapid
decay in the carrier variable.

Apply Theorem~\ref{span20-theta-reproduction} to
\((W_j,V^\circ)\), using the nonzero highest negative-letter
polynomial.  Its real definite orbit is spanned by the original
tableau polynomials, and the kernel's holomorphic weight is
\(u'\).  Orthogonality
\eqref{span20-products-orthogonal}, first with \(\zeta\)
supported at one class and one Weyl value, kills every term
of the finite reproduction formula.  Therefore, for every
complex combination \(\mathcal F=\sum_i c_i\mathcal F_i\)
and every adelic \(g\),
\begin{equation}
           \int Y(gh)\mathcal F(gh)m_{u'}(h)\,dh=0.
 \label{span20-real-orthogonality}
\end{equation}
The tableau polynomials span the exact Schur polynomial space:
in the original Gram coordinates \(\operatorname{toPoly}\)
has this range.  For a polynomial \(Q\) at a class \(c\), choose
\(v\) with \(\operatorname{toPoly}(v)=Q\), and take
\(\zeta\) supported at \(c\) with value \(\overline v\).
The kernel pairing is conjugate-linear in \(\zeta\), so its
polynomial is obtained by applying the prescribed negative-letter
substitution to \(Q\), as required.  This checks the conjugation
without assuming that the Weyl Gram matrix is the identity.

Suppose \(Y\ne0\) and take a peak \(g\) of \(F=\overline Y\).
Its principal level is \(M\sqrt{-d_K}\). Lemma~\ref{span20-peak}, with
\(A=5b\) and \(A'=b^{23}\ge M\sqrt{d_K}\), gives
\(\lambda(W_jg)\ge(5b^{24})^{-1/2}\). Take the approximant
\(K(h)=\mathcal F_g(gh)\) of Theorem~\ref{span20-choice-approx}
at this \(g\). It is holomorphic of weight \(u-u'\) and satisfies
\eqref{span20-real-orthogonality}, since its coefficients are independent
of \(h\). The model \(\mathcal F^0\) has one left circle character.
Lemma~\ref{span20-isolation} with \(K_0=\mathcal F^0\) thus gives
\[
 |\mathcal F^0(1)|\le
 (4b^{n_*}+1)\,2b^{-19n_*}|\mathcal F^0(1)|.
\]
The factor on the right is less than one since \(b^{n_*}>10\).
This contradicts \eqref{span20-model-value}.
\proofcode{, comparison}{The projection at \(g\) replaces the use of
all peaks in the final spanning argument.
\rangeref{New/OneLift/ComparisonOperator/ProductsSpan}{L735-L766}{ProductsSpan},
\rangeref{New/OneLift/ComparisonOperator/ProductsSpan}{L778-L841}{ProductsSpan},
\rangeref{New/OneLift/ComparisonOperator/ProductsSpan}{L855-L907}{ProductsSpan}}
\end{proof}

The coefficients used to prove spanning may be arbitrary complex
numbers. For the height estimate we need a map with a common
denominator and bounds at every complex embedding. We now construct
such a map.

\subsection{The finite gluing map and its comparison operator}
\label{gluing20-section}

All class sums below use the weight $|\operatorname{Aut}(x)|^{-1}$.
The Hermitian pairing is conjugate-linear in its first argument.
Fix a lift index $j$.  Put
\[
 n=6r,\qquad n_+=r+9m+1,\qquad n_-=n-n_+,\qquad a_0=3m,
 \qquad \mathcal A=fmb(\log b)^2 .
\]
Thus $V_j=V''\oplus V^\circ$ with ranks $n_+,n_-$.
The $r$ distinguished coordinates of the lift lie in $V''$;
choose also $r$ distinguished coordinates in $V^\circ$.
Write $e:\{1,\ldots,r\}\hookrightarrow\{1,\ldots,n_+\}$ and
$z:\{1,\ldots,r\}\hookrightarrow\{1,\ldots,n_-\}$ for these
inclusions.  The diagrams $\mu^+,\mu^-$ have no nonzero column
of height between their respective block rank and $n-1$.
These assertions follow directly from
$r=k+m-1$, $100m+9<k$ and the row parameters: a column of
$\mu^+$ has height below $r+9m+1$, while a column of $\mu^-$
has height below $r$.

\begin{checkpointlemma}[A glued lattice with one distinguished residue translate]
\label{gluing20-lattice}
The two primes dividing \(M\) exceed \(q_1\), so the cyclotomic
extension \(E/K\) is unramified above them. Thus the chosen modulus
\((\pi_M)\) is a product of distinct, mutually nonconjugate places.
Write \(\varpi\) for its generator and put
$R=\mathcal O_E/(\varpi^2)$, interpreted as the product of the
corresponding local quotients. For \(s\in M_{a_0,n_+}(R)\) let
\(U=\operatorname{Row}_R(s)\). At each chosen place \(w\) let \(k_w\)
be the residue field, \(W_w=\operatorname{Row}_{k_w}(\bar s)\), and
\(t_w=\dim W_w\). For the tuple \(\mathcal W=(W_w)_w\) one can choose
a unitary finite-adelic point \(\gamma_{\mathcal W}\), supported at the
chosen places and their conjugates, with \(\varpi\gamma_{\mathcal W}^{-1}\)
integral. Put
\[
 w_s=\begin{pmatrix}s\\\varpi I_{n_+}\end{pmatrix},\qquad
 \mathcal U^1=\{Y\in\mathrm{GL}_r(R):Y\equiv I_r\bmod\varpi\}.
\]
For an $n$ by $r$ matrix $x$ over $R$, the following are equivalent:
\begin{equation}
 (\varpi\gamma_{\mathcal W}^{-1})x=\varpi\iota_e,\qquad
 \exists Y\in\mathcal U^1:
 \quad (xY)_{V^\circ}=\iota_z,\quad
 w_s(xY)_{V''}=w_s\iota_e .
 \label{eq:local-g20-1}
\end{equation}
When it exists, \(Y\) is unique. At \(w\), exactly \(t_w\) elementary
divisors of the \(V''\)-columns of \(\gamma_{\mathcal W}^{-1}\) have
valuation \(-1\); the others have valuation zero. Moreover
\(v_w(\det\gamma_{\mathcal W})=t_w+n_--r\).
\end{checkpointlemma}

\begin{proof}
Work at a chosen place \(w\) with valuation ring \(O\). The rows of a
lift of \(s\), together with \(\varpi O^{n_+}\), generate precisely the
inverse image of \(W_w\) under reduction: any vector reducing to \(W_w\)
differs from a combination of the lifted rows by a vector in
\(\varpi O^{n_+}\). Choose \(k_0\in\mathrm{GL}_{n_+}(O)\) whose first
\(t_w\) rows lift a basis of \(W_w\), completing them to a basis. Then
\[
 D=\operatorname{diag}(I_{t_w},\varpi I_{n_+-t_w})k_0,\qquad
 B=\varpi D^{-1}
\]
are integral, \(BD=\varpi I\), and the rows of \(D\) modulo \(\varpi^2\)
generate the same module as the rows of \(w_s\). Thus \(DX=DX'\)
is equivalent to \(w_sX=w_sX'\) over the quotient.
Set
\[
 G=
 \begin{pmatrix}
 D&-D\iota_e\iota_z^{\mathsf t}\\
 0&\operatorname{diag}(\varpi\text{ on }z,\ 1\text{ off }z)
 \end{pmatrix},
 \quad
 C=
 \begin{pmatrix}
 B&\iota_e\iota_z^{\mathsf t}\\
 0&\operatorname{diag}(1\text{ on }z,\ \varpi\text{ off }z)
 \end{pmatrix}.
\]
Block multiplication gives $CG=\varpi I$; the upper right
block is $-\varpi\iota_e\iota_z^{\mathsf t}
+\varpi\iota_e\iota_z^{\mathsf t}=0$.
Permute the rows of $G$, and the corresponding columns of $C$,
so that the $z$-rows become the original distinguished $e$-rows.
At the chosen place take \(\gamma_{\mathcal W}=C\) with this column
permutation, and at its conjugate take the inverse conjugate transpose;
take the identity elsewhere. This gives a unitary point. At \(w\)
its inverse is the row permutation of \(G/\varpi\), and at the
conjugate place its inverse is integral. In the \(V''\)-columns of
\(G/\varpi\), right multiplication by \(k_0^{-1}\) gives the diagonal
block \(\operatorname{diag}(\varpi^{-1}I_{t_w},I_{n_+-t_w})\)
above zeros. This gives the claimed elementary divisors. The two
diagonal blocks of \(C\) have determinant valuations \(t_w\) and
\(n_--r\); permutations preserve their sum.

Write $x=(u,v)$ in the two blocks and put $A=v_z$, the rows of
$v$ indexed by $z$.  The equation on the left of \eqref{eq:local-g20-1}, in
the unpermuted row order, is
\[
 D(u-\iota_e A)=0,\qquad
 \varpi A=\varpi I,\qquad v_{\text{off }z}=0.
\]
The middle equation makes $A=I+\varpi T$ invertible in $R$,
with inverse $I-\varpi T$.  Hence $Y=A^{-1}\in\mathcal U^1$
is forced.  Multiplication by $Y$ gives exactly the two
conditions on the right, using the row-module equivalence.
Conversely those conditions imply the displayed equations,
because every $Y\in\mathcal U^1$ fixes $\varpi I$.

\proofcode{, comparison}{Lean obtains a row basis by Hermite reduction
for each \(s\). Lifting a basis of \(W_w\) gives the same row lattice
for every \(U\) reducing to \(W_w\).
\rangeref{New/OneLift/ComparisonOperator/GluedLattices}{L713-L850}{GluedLattices}}
\end{proof}

\begin{checkpointlemma}[Cartan products and their denominators]
\label{gluing20-cartan-frame}
Let $y,\eta$ be vectors of weights $\mu^+,\mu^-$ on
$V'',V^\circ$.  Their mixed Cartan product $y\star\eta$,
in the integral standard-tableau coordinates of $V_j$,
has the following properties.

Its Fock polynomial is the product of the two block
polynomials, and
\begin{equation}
 \|y\star\eta\|^2=\|y\|^2\|\eta\|^2 .
 \label{eq:local-g20-2}
\end{equation}
For every coefficient embedding $\iota$ above $\ell$, every
positive integer $M$ divisible by the chosen prime ideals, and every
glued lattice from Lemma~\ref{gluing20-lattice},
\begin{equation}
 \operatorname{gauge}_{\iota,(h,h')\gamma_{\mathcal W}}(y\star\eta)
 \le |M|_\iota^{-\lambda}\,
 \operatorname{gauge}_{\iota,h}(y)\,
 \operatorname{gauge}_{\iota\circ c,h'}(\bar\eta),
 \label{eq:local-g20-3}
\end{equation}
where $c$ denotes ordinary complex conjugation and
\begin{equation}
 \lambda=\sum_\tau\left[
 a_0\sum_{h<n_+}\mu^+_{\tau,h}
 +n_-\sum_{h<n_-}\mu^-_{\tau,h}\right].
 \label{eq:local-g20-4}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Use the tensor model consisting of exterior powers for the
columns.  Include the positive columns in $V''$ and the dual
negative columns in $V^\circ$.  Every contraction between the
two groups is zero, since their supports are disjoint.  Their
tensor product consequently belongs to the mixed highest
weight summand.  The integral straightening map in the
standard-tableau basis gives its integral preimage
$y\star\eta$.  The mixed filling matrix is an isometric
embedding in these coordinates, so its norm is the product
norm.  Evaluation of the tensor on a variable array is the
product of the two minor polynomials; this proves \eqref{eq:local-g20-2}
and the asserted Fock polynomial identity.  All matrices in
this construction are integral, so these identities commute
with every coefficient embedding.

At a chosen place, write \(B_+\) for the \(V''\)-columns of
\(\gamma_{\mathcal W}^{-1}\) and \(k=k_0^{-1}\) for the basis change
from Lemma~\ref{gluing20-lattice}. Only the first \(t_w\) columns
of \(B_+k\) have a denominator, cleared by \(M\). A minor of order
\(d\) uses at most \(\min(d,t_w)\) such columns. Hence the \(d\)th
exterior power costs at most \(|M|_\iota^{-\min(d,t_w)}\) at an
embedding inducing this place. In \(B_+h^{-1}=(B_+k)(hk)^{-1}\)
the integral basis change preserves the Weyl lattice. At conjugate
places \(B_+\) is integral. Multiplication over all positive columns,
using \(t_w\le a_0\), gives the uniform exponent in
\eqref{eq:local-g20-4}. For the negative
block use all $n_-$ coordinates and the conjugate embedding.
Unitarity changes the contragredient action into this
conjugate action.  The integral mixed straightening map
cannot increase the nonarchimedean sup norm.  This proves
\eqref{eq:local-g20-3}, including its prescribed conjugate place.

\proofcode{, comparison}{Lean reserves \(a_0\) possible denominator
directions. The residue basis gives \(t_w\) at \(w\) and the same
uniform exponent for the gluing map.
\rangeref{New/OneLift/ComparisonOperator/GluedForms}{L115-L160}{GluedForms},
\rangeref{New/OneLift/ComparisonOperator/GluedForms}{L425-L628}{GluedForms}}
\end{proof}

\paragraph{Point forms and normalization of their trace.}
At a point $x$ of a definite unitary quotient, let $C_x(v)$
be the point form obtained by summing $v$ over the finite
stabilizer, with its level character.  It satisfies
\begin{equation}
 \langle C_x(v),\phi\rangle=\langle v,\phi(x)\rangle.
 \label{eq:local-g20-6}
\end{equation}
Indeed the value at $x$ is the sum of $|\operatorname{Aut}(x)|$
unitary translates of $v$; each has the same pairing with
the stabilizer-invariant value $\phi(x)$.  The class-sum
weight cancels their number.  This is an unnormalized sum,
so it preserves integral gauges.  At every conjugate
embedding its value has norm at most
$|\operatorname{Aut}(x)|\,\|\sigma v\|$.

\begin{checkpointlemma}[The slice identity of a glued point form]
\label{gluing20-slice}
Let $\theta''_{\vartheta,s}$ have the column datum
$w_sx=w_s\iota_e$ modulo $\varpi^2$, with the prescribed
tame determinant character at the twist places, and let
$\theta^\circ$ have datum $x=\iota_z$ modulo $\varpi^2$.
For the point form built from $y\star\eta$ at
$(h,h')\gamma_{\mathcal W}$ one has
\begin{equation}
 \overline{\operatorname{Descent}
      C_{(h,h')\gamma_{\mathcal W}}(y\star\eta)(g)}
 =c_{\gamma_{\mathcal W}}
   \sum_{Y\in\mathcal U^1}
      \theta''_{\vartheta,s}[\,\bar y\,](g\widetilde Y,h)
      \theta^\circ[\,\bar\eta\,](g\widetilde Y,h').
 \label{eq:local-g20-7}
\end{equation}
Here $\widetilde Y$ is an integral unitary lift, equal to one
at the twist places, and
\begin{equation}
 c_{\gamma_{\mathcal W}}
  =\chi_W(\det_{\rm chosen}\gamma_{\mathcal W})\,
       |\det_{\rm chosen}\gamma_{\mathcal W}|^{-r/2}\ne0 .
 \label{eq:local-g20-8}
\end{equation}
The absolute-value factor is
\(\prod_w |k_w|^{r(t_w+n_--r)/2}\) by Lemma~\ref{gluing20-lattice}.
The scalar and the point \(\gamma_{\mathcal W}\) are independent of
$\vartheta$.
\end{checkpointlemma}

\begin{proof}
In the finite Schr\"odinger model the action of $\gamma_{\mathcal W}$
is substitution $x\mapsto\gamma_{\mathcal W}^{-1}x$ times \eqref{eq:local-g20-8}.
The original datum is the distinguished-column indicator
modulo $\varpi$.  On its support the substituted $x$ is
integral: at a chosen place $\gamma_{\mathcal W}$ is integral, and at
the twist places it is the identity.  Its new indicator
is therefore precisely the left side of \eqref{eq:local-g20-1}.
By the unique-translate assertion, this indicator is the
sum of the product indicators on the right of \eqref{eq:local-g20-1}.
There is no multiplicity or division in that sum.

On its support the positive block is $\iota_e$ modulo
$\varpi$; the old tame determinant factors are thus one.
The lifts $\widetilde Y$ are one at every twist place, so
the remaining determinant character is exactly the original
twist character.  This verifies the values as well as the
supports of the finite data.  Formula \eqref{eq:local-g20-2} supplies the
product of the real polynomials.  Tensor factorization of
the theta kernel now gives \eqref{eq:local-g20-7}; \eqref{eq:local-g20-6} identifies the
left side with the descent of the point form.
\proofcode{}{\rangeref{New/OneLift/ComparisonOperator/GluedForms}{L232-L410}{GluedForms}}
\end{proof}

\paragraph{The gluing map.}
For a choice $i=(s,h^\flat,\text{rows})$, write
$\phi''_{\vartheta,i}(h)=\overline{c''\Upsilon_{\vartheta,i}(h)}$,
using the single nonzero scalar from
Theorem~\ref{gluing20-first-factor}. Denote by \(J_{\vartheta,\mathcal W}\)
the subgroup of integral first-factor points whose reduction modulo
\(\varpi^2Q_\vartheta\) fixes each unmarked column of the identity
and whose reduction \(A\) modulo \(\varpi^2\) satisfies \(w_sA=w_s\).
The row condition depends only on the module generated by \(w_s\),
hence only on \(\mathcal W\). At a chosen \(w\), write
\(K_w(\varpi^2)=\ker(\mathrm{GL}_{n_+}(O)\to
\mathrm{GL}_{n_+}(O/\varpi^2))\).
Fixing the rows \(\varpi I\) forces the reduction modulo \(\varpi^2\)
to be \(1+\varpi X\). Its unmarked columns are those of the identity,
and each of the \(r\) remaining columns of \(X\) can be any vector
annihilated by \(W_w\). All such matrices lift to invertible matrices
over \(O\). Consequently
\[
 [J_{\vartheta,\mathcal W,w}:K_w(\varpi^2)]
       =|k_w|^{r(n_+-t_w)} .
\]
This index is local at \(w\). For the trivial twist the global principal
level \(K(\varpi^2)\) lies in \(J_{1,\mathcal W}\); for a general twist
the unmarked columns also satisfy the congruence at \(Q_\vartheta\).
Every element of \(J_{\vartheta,\mathcal W}\) reduces to the identity
modulo \(\varpi\) at the chosen places. Its rational
stabilizers are trivial, as are those at principal level \(\varpi^2\)
on \(V^\circ\), by torsion-freeness at the large level primes.
\Slink{New/OneLift/ComparisonOperator/GluedLattices}{L259-L264}{The two reduction moduli};
\Slink{New/OneLift/ComparisonOperator/GluingMaps}{L185-L195}{The gluing level};
\Slink{New/OneLift/ComparisonOperator/GluingMaps}{L636-L642}{The untwisted principal-level inclusion}.

Let $\mathcal H$ be the direct sum, over $i$ and the classes
$c$ of $V^\circ$, of its $\mu^-$ value module, with the
ordinary sum of the Gram metrics.  Define
\begin{equation}
 G_\vartheta\zeta
 =M^\lambda\sum_{\mathcal W,c}
       \sum_{[h]\ {\rm at}\ J_{\vartheta,\mathcal W}}
 C_{(h,c)\gamma_{\mathcal W}}
       \left(\sum_{i:\,\bar U_i=\mathcal W}
             \phi''_{\vartheta,i}(h)\star\zeta_{i,c}\right).
 \label{eq:local-g20-9}
\end{equation}
Here \(\bar U_i\) is the tuple of reductions of the row module indexed
by \(i\). Linearity of the point form regroups the original sum over
\(i\), without a multiplicity factor. The indicator \(P_{U_i}\) still
uses the full module: already in rank one over \(O/\varpi^2\), the
modules \(0\) and \(\varpi R\) have the same reduction but give distinct
values at \(1\). The point \(\gamma_{\mathcal W}\) and the common
integer \(M^\lambda\) are independent
of the twist.

\begin{checkpointtheorem}[The common adjoint map]
\label{gluing20-common-map}
Let $u_\vartheta$ be the theta lift on good forms from $W_j$.
There is a map $u^\circ:S_j\to\mathcal H$, independent of
the twist, such that
\begin{equation}
          c_\vartheta G_\vartheta^*u_\vartheta=u^\circ .
 \label{eq:local-g20-10}
\end{equation}
Here the scalar $c_\vartheta$ is the three-exchange scalar of
Theorem~\ref{gluing20-three-exchanges}.  The map $u^\circ$
is injective.  Consequently $c_\vartheta\ne0$ for every twist,
and the constant $C_j$ in that scalar's modulus formula is positive.
\end{checkpointtheorem}

\begin{proof}
Put
$\Xi_{\vartheta,i}(g)=
\sum_{[h]\text{ at }J_{\vartheta,\mathcal W}}
 \theta''_{\vartheta,s}[\overline{\phi''_{\vartheta,i}(h)}](g,h)$.
The three-exchange identity is
$c_\vartheta\Xi_{\vartheta,i}=c''\mathcal F_i$,
with $\mathcal F_i$ independent of the twist.
Pair \eqref{eq:local-g20-7}, summed as in \eqref{eq:local-g20-9}, with a good source form
$y$.  A good form is invariant under every $\widetilde Y$,
since these matrices are one modulo $\varpi$.
Right translation preserves quotient Haar measure.
Thus each of the $|\mathcal U^1|$ integrals is the same.
Theta decay and rapid decrease of $y$ give absolute
integrability, so the finite sums and the integral commute.
Using adjointness of descent and lift gives
\begin{equation}
 \langle\zeta,c_\vartheta G_\vartheta^*u_\vartheta y\rangle
  =\sum_i d_i
       \int_{[U(W_j)]}
          y(g)\mathcal F_i(g)\,
                    \theta^\circ[\overline{\zeta_i}](g)\,dg,
 \quad
 d_i=M^\lambda c_{\gamma_{\mathcal W}}|\mathcal U^1|c''\ne0.
 \label{eq:local-g20-11}
\end{equation}
Every quantity on the right is fixed.  Define $u^\circ$ by
the left side for $\vartheta=1$; nondegeneracy of the metric
gives \eqref{eq:local-g20-10} for all twists.

If $u^\circ y=0$, choose $\zeta$ supported at one $i$.
Since $d_i\ne0$, \eqref{eq:local-g20-11} says that all the product pairings
with $\mathcal F_i\theta^\circ$ vanish.  The product-spanning
Theorem~\ref{span20-products} gives
$y=0$.  Thus $u^\circ$ is injective.  The source space has
positive dimension, as proved by the earlier multiplicity
construction.  If some $c_\vartheta$ were zero, \eqref{eq:local-g20-10}
would make $u^\circ=0$, a contradiction.
The raw modulus formula has strictly positive denominator, so
$C_j=|c_1|^2\mathrm{heckeValueProd}(j,1)>0$.
\proofcode{}{\rangeref{New/OneLift/ComparisonOperator/GluingMaps}{L414-L616}{GluingMaps}}
\end{proof}

\begin{checkpointlemma}[Integrality of the gluing map and its comparison operator]
\label{gluing20-integral}
If $\ell$ does not divide the norm of the twist modulus,
$G_\vartheta$ carries integral tuples to integral forms,
with the tuple gauge at $\iota\circ c$ on the conjugate
values as in \eqref{eq:local-g20-3}. Let \(h_j\) be the product of the hook lengths of the diagrams of \(\mu^-\), and put
\begin{equation}
                 T_\vartheta=g_*h_j^2G_\vartheta G_\vartheta^* .
 \label{eq:local-g20-12}
\end{equation}
Then $T_\vartheta$ preserves integral forms at every embedding
$\iota$ above such an $\ell$.
\end{checkpointlemma}

\begin{proof}
The first factors have gauge at most one by
Theorem~\ref{gluing20-first-factor}.  The integer $M^\lambda$
in \eqref{eq:local-g20-9} clears \eqref{eq:local-g20-3}.  Each point form is an integral
trace, and the first-factor class sums have trivial
stabilizers. Each term has gauge at most one, so the ultrametric
inequality gives the same bound for the sum at every allowed twist.

Choose representatives of all source and target classes integral above
\(\ell\). Indeed, at each of the finitely many relevant places the
required rational unitary change lies in a nonempty open coset.
The Cayley parametrization by skew-Hermitian matrices and weak
approximation give a simultaneous choice for each class. These
changes preserve the Hermitian metrics. On the source tuple the change
acts by the conjugate of the Weyl action, since its gauge is taken
on the conjugate value.

In these coordinates write \(B\) for the matrix of \(G_\vartheta\)
from the full source tuple space to the ambient target class-coordinate
space. The first assertion applied to each coordinate vector at
\(\iota\) and at \(\iota\circ c\) gives the integrality of \(B\) and
\(\bar B\) at \(\iota\). The source Gram matrix \(D\) has one
integral Weyl Gram block per summand. The Gram--Fock identity in
Lemma~\ref{analytic20-small-tail-branching} gives \(h_j D^{-1}\)
integral, including for an empty diagram. The target Gram matrix
\(H\) has integral Weyl blocks divided by the corresponding
stabilizer orders. Thus \(g_*H\) is integral even at primes dividing
those orders. With the metric linear in the second variable,
\begin{equation}
       T_\vartheta
        =h_j B(h_jD^{-1})\bar B^{\,t}(g_*H).
 \label{eq:local-g20-13}
\end{equation}
This ambient formula restricts to the target subspace: pairing any
of its vectors with \(B\zeta\) gives the same adjoint in the full
source. All factors in \eqref{eq:local-g20-13} are integral at
\(\iota\), which proves the assertion.
\proofcode{, comparison}{Lean constructs a frame of tableau vectors in
\src{New/OneLift/LiftVolumeHeight}{290}{exists_frame_weightRep_eq_intCast}
and sums its rank-one operators in
\rangeref{New/OneLift/LiftVolumeHeight}{L337-L430}{LiftVolumeHeight}.
Here the Weyl Gram inverse gives the adjoint directly. The integral
class-coordinate gauge is
\src{Lib/Adelic/AutomorphicForms/PAdicGauge}{110}{weylGauge_embFin}}
\end{proof}

\begin{checkpointlemma}[Coefficient bounds for the gluing map]
\label{gluing20-size-budget}
Put \(L=\log b\) and \(N_0=\#\{(i,c)\}\). For all sufficiently
large admissible scales,
\begin{equation}
 M^{2\lambda}e^b(N_0e^b g_*)^2\le e^{\mathcal A},
 \qquad
 g_*h_j^2\le e^{\mathcal A}.
 \label{eq:local-g20-14}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Recall \(a_0=3m\). We count the possible row modules once for each
residue subspace and then include the definite classes and short rows.
The scale assumptions give
\[
 \log b\ge(\log x_1)^6\ge 10^{36}(\log x)^6.
\]
Consequently \(x^c=o(b)\) for every fixed \(c>0\), uniformly on the
admissible scales as \(x\to\infty\).
Write $\Delta=2r^8$ and
$q=f(\lfloor b\rfloor+w_{\rm off}+\Delta+m\Delta)$.
There are at most $q$ positive columns in total.  Thus
\begin{equation}
 \lambda\le 3mq+ft^2\Delta,\qquad t=5r.
 \label{eq:local-g20-15}
\end{equation}
At a chosen place write \(q_w=|k_w|\) and \(R_w=O/\varpi^2\).
For \(U\subseteq R_w^{n_+}\) let \(W_w\)
be its reduction, and set \(V=\{v\in k_w^{n_+}:\varpi\tilde v\in U\}\),
where \(\tilde v\) is any lift. If \(t_w=\dim W_w\) and \(d=\dim V\),
then \(W_w\subseteq V\), \(U\cap\varpi R_w^{n_+}=\varpi V\), and
\(\varpi U=\varpi W_w\), identifying the residue space with
\(\varpi R_w^{n_+}\) by multiplication by \(\varpi\). Thus
\(\dim_{k_w}(U/\varpi U)=d\), and the condition on the number of
generators is \(d\le a_0\) by Nakayama's lemma. Fix a basis of \(W_w\).
Lifts of its basis vectors, together with \(\varpi V\), generate \(U\);
changing a lift by \(\varpi v\) gives the same module precisely when
\(v\in V\). Conversely any such lifts give the prescribed \(V\):
a combination of the lifted basis vectors reducing to zero has
coefficients divisible by \(\varpi\) and hence lies in \(\varpi W_w\).
The number of tests at \(w\) is therefore
\[
 \sum_{0\le t_w\le d\le a_0}
  \genfrac{[}{]}{0pt}{}{n_+}{d}_{q_w}\genfrac{[}{]}{0pt}{}{d}{t_w}_{q_w}\,q_w^{t_w(n_+-d)}.
\]
Here \(\genfrac{[}{]}{0pt}{}{n}{d}_q\) counts the \(d\)-planes in \(k^n\) for a field
of order \(q\). This is the length-two case of the chain-ring submodule
formula \cite[Theorem~2.4]{honoldlandjev}. Only
\(\sum_{t_w=0}^{a_0}\genfrac{[}{]}{0pt}{}{n_+}{t_w}_{q_w}\) local choices of glued point are needed.

For the numerical bound put \(g(u)=u(n_+-u)\). Counting ordered bases
gives \(\genfrac{[}{]}{0pt}{}{n}{d}_q\le4q^{d(n-d)}\): the denominator product
\(\prod_{i=1}^d(1-q^{-i})\) is at least
\((1-\tfrac12)(1-\tfrac14)(1-\sum_{i\ge3}2^{-i})>1/4\).
Each summand is thus at most \(16q_w^{g(d)+g(t_w)}\).
Since \(2a_0\le n_+\), \(g(a_0)-g(u)\ge(a_0-u)^2\) for \(u\le a_0\).
Summing the two geometric tails bounds the local count by
\(64q_w^{2a_0(n_+-a_0)}\), using \(\sum_{j\ge0}2^{-j^2}\le2\).
The local choices are independent: pad each local generating tuple to
\(a_0\) entries and combine the tuples by the Chinese remainder theorem.
There are at most \(2f\) chosen places, lying over the two prime
divisors of \(\pi_M\) in \(K\), and
\(\prod_w q_w=M^f\) by \(\mathrm N_{E/\mathbb Q}(\pi_M)=M^f\).
A row choice consists
of a class of rank $6m+1$ and, at each infinite place,
at most $\Delta/2$ lists of $2m$ rows.  The class count
\eqref{short37-class-count}, followed by reduction modulo
$M^2$, bounds each of this class set and the $V^\circ$
class set by $e^b$. These two fixed class sets enter \(N_0\).
At the trivial twist the same estimate bounds the first-factor and
target class counts by \(e^b\). More explicitly, the logarithm
at rank $v\le 2n_m$ is at most
\[
 4fv^2\log(1+2C_v^3)+4fv^2\log M,\qquad
 C_v=6C_{\rm diff}(fv)^2,
\]
which is a fixed polynomial in $x$, and hence is eventually
less than $b$.  Consequently
\begin{equation}
 \log N_0\le 6fm(n_+-3m)\log M+2f\log64
           +2b+fm\Delta\log(6m+1).
 \label{eq:local-g20-16}
\end{equation}
The logarithm of the first left side in \eqref{eq:local-g20-14} is therefore
at most
\begin{equation}
 \begin{aligned}
 &2(3mq+ft^2\Delta)\log M+7b+12fm(n_+-3m)\log M\\
 &\qquad{}+4f\log64+2fm\Delta\log(6m+1)+2\log g_* .
 \end{aligned}
 \label{eq:local-g20-17}
\end{equation}
The scale construction gives $\log M\le22L$,
$q\le2fb$ eventually, $f,r,m,\Delta,\log g_*$ bounded by
fixed powers of $x$, and $b$ larger than every fixed power
of $x$.  The only term of order $fmbL$ is at most
$264fmbL$.  Since $L\to\infty$, \eqref{eq:local-g20-17} is at most
$fmbL^2$ eventually.  This proves the first inequality
with the original exponent, without changing its constant.

The diagrams of \(\mu^-\) have at most \(d_-=ft^2\Delta\) boxes
in total. The hook bound in Lemma~\ref{analytic20-small-tail-branching}
gives \(h_j\le d_-!\). Hence \(\log(g_*h_j^2)\) is bounded by a
fixed power of \(x\), which is \(o(b)\). This proves the second bound.
\proofcode{, comparison}{Lean bounds the number of tests by the number of
generating matrices. Here the residue subspaces index the points and the
full row modules index the tests.
\rangeref{New/OneLift/ComparisonOperator/GluingMaps}{L644-L704}{GluingMaps},
\rangeref{New/OneLift/LiftVolumeHeight}{L433-L477}{LiftVolumeHeight}}
\end{proof}

\subsection{A common normalization for the first factors}
\label{gluing20-first-factors-section}

\begin{checkpointlemma}[A simultaneous scale for definite polynomial kernels]
\label{gluing20-definite-scale}
For a definite pair of ranks $v,w$, and homogeneous degree
$d_0$, put
\begin{equation}
 C(v,w,d_0)=(M^2)^{2fvw}c_{\rm vac}^{vw}
                       (M^2d\,j_0)^{d_0}\ne0 .
 \label{eq:local-g20-24}
\end{equation}
Here $d$ is the discriminant parameter of $K$.  Let $Q$ be a
homogeneous polynomial of degree $d_0$, and let $\Theta_Q$ be its theta kernel
for splitting characters of the prescribed weights and local types.
Fix $D\ge1$, a rational prime $\ell\nmid D$, and a coefficient
embedding $\iota$ above $\ell$.  Suppose the modulus ideal contains
$(DM^2)$ and the residue datum is integral away from $D$.
If both finite points are integral at every place above this $\ell$
and $Q$ has integral coefficients at $\iota$, then
$C(v,w,d_0)\Theta_Q$ is integral at $\iota$.  The scalar in
\eqref{eq:local-g20-24} is independent of $D,\ell,\iota$.

For the archimedean estimate, assume $v,w\le\Delta$, $d_0\le M$,
the modulus ideal contains $(M^2)$, and all conjugate residue values
have absolute value at most $A$.  For arbitrary finite points, fix
$\sigma\in\operatorname{Aut}(\mathbb C)$.  If $Q$ satisfies
\[
 |\sigma(Q(Z))|\le B
 \qquad\hbox{whenever all }|\sigma Z_{ab}|\le M^4,
\]
then its theta kernel $\Theta_Q$ satisfies
\[
       |\sigma(C(v,w,d_0)\Theta_Q)|\le e^{x_1}AB.
\]
The same scalar \eqref{eq:local-g20-24} works for every $\sigma$; the
polynomial and its bound may be chosen separately for
each fixed $\sigma$.
\end{checkpointlemma}

\begin{proof}
Fix $\ell$ and $\iota$ as in the finite assertion.
The finite Fourier expansion of the residue datum has
denominator dividing $(M^2)^{2fvw}$ away from the prime
divisors of $D$.  After clearing it, the datum at $\iota$
is an integral combination of the
original normalized vacuum translates whose translation
parameters become integral above $\ell$ after multiplication
by $M^2$.  The actions of the two finite points preserve this
module of local data because their components above $\ell$ are
integral.  The ordinary derivative comparison of
Theorem~\ref{cm18-normalized-jets}, now with the same vacuum fixed in
Theorem~\ref{vac20-original-bound}, identifies the kernel
with its degree-$d_0$ jet at scale $M^2d\,j_0$.
This gives exactly \eqref{eq:local-g20-24}, and the local ordinary-jet
integrality gives its first assertion.  No new choice of
vacuum or scalar is made at a coefficient prime.

For the complex estimate fix \(\sigma\), put \(D_F=fvw\) and
\(T=(M^2d)^2/\Omega\). The scale inequality is \(2T(d_0+1)\le M^8\).
After applying \(\sigma\) to the coefficients and permuting the places,
write the homogeneous polynomial as
\(Q_\sigma(z)=\sum_{|\alpha|=d_0}q_\alpha z^\alpha\).
Its bound on the polydisc and Parseval on the torus \(|z_i|=M^4\)
give \(\sum_\alpha |q_\alpha|^2 M^{8d_0}\le B^2\).
For independent complex Gaussians \(Z_i\) of density
\((2\pi)^{-1}e^{-|z|^2/2}\), angular orthogonality and the radial
integral give \(\mathbb E[Z_i^k\overline{Z_i}^{\,l}]
=\mathbf1_{\{k=l\}}2^k k!\). Thus the Fischer norm formula
 \cite[\S1]{borceabranden} yields
\[
 \mathbb E|Q_\sigma(\sqrt T Z)|^2
   =(2T)^{d_0}\sum_\alpha\alpha!|q_\alpha|^2
   \le (2T/M^8)^{d_0}d_0!\,B^2\le B^2 .
\]
The estimate includes \(d_0=0\). In the reproducing integral of
Lemma~\ref{analytic20-gaussian-jet}, the scale has modulus \(\sqrt T\);
complex conjugation and unit phases preserve the Gaussian law.
The conjugated translated vacuum is bounded by \(e^{C(D_F+1)}\),
and the measure in that integral is \(2^{D_F}\) times the Gaussian
probability measure. Cauchy--Schwarz and the finite coefficient sum
\(A|\mathcal O_E/\mathfrak m|^{vw}\) therefore give
\begin{equation}
 AB\,(M^2)^{2fvw}|\mathcal O_E/\mathfrak m|^{vw}
       e^{C(D_F+1)}2^{D_F}
 \label{eq:local-g20-25}
\end{equation}
as an upper bound. Here \(|\mathcal O_E/\mathfrak m|\le M^{4f}\).
By Theorem~\ref{span20-sparse}, \(f\le x^{12}\), \(C\le x\) and
\(x\ge10^4\); also \(v,w\le\Delta\le x^{42}\) and
\(\log M\le22\log b\le22x^{1/100}\). Hence the logarithm of the
factor multiplying \(AB\) is at most
\(D_F(8\log M+\log2)+C(D_F+1)\le x^{98}\le x_1\).
\proofcode{, comparison}{Lean applies a pointwise polynomial growth
bound inside the Gaussian integral. Torus Parseval and Gaussian
orthogonality replace its factor \((2d_0+2)^{fvw}\) by \(2^{fvw}\).
\rangeref{New/UpperBound/Kernels/DefiniteKernelSize}{L112-L187}{DefiniteKernelSize},
\rangeref{New/UpperBound/Kernels/DefiniteKernelSize}{L211-L323}{DefiniteKernelSize}}
\end{proof}

\begin{checkpointlemma}[The complementary diagram clears the first-factor coordinates]
\label{gluing20-coordinates}
Let $r_+=k+j-1$.  For each column of $\mu^+$ of height
$h<r_+$, stack above the variable matrix the $2m$ unit rows
which fill its remaining positive columns and then the
first added block.  For columns of height $r_+$, use the
prescribed $2m$ rows of a short matrix $Y$ on the rank
$6m+1$ flat block.  Let $P_Y(X,Z)$ be the resulting product
of square determinants.  There is a unique polynomial
vector $\zeta_Y(Z)$ of weight $\mu^+$ with
\begin{equation}
                 P_Y(X,Z)=\operatorname{toPoly}(\zeta_Y(Z))(X).
 \label{eq:local-g20-26}
\end{equation}
There are $d_0\in\mathbb Z_{\ge0}$ and $H\in\mathbb Z_{>0}$, independent of
the row choice and $Y$, such that
\begin{equation}
 d_0=\sum_{\tau,h}(n_+-h)\mu^+_{\tau,h}
       \le(10m+1)q,\qquad H\le d_0!,
 \label{eq:local-g20-27}
\end{equation}
and every coordinate of $H\zeta_Y$ is homogeneous of
degree $d_0$, with coefficients belonging to the ring
generated by the entries of the conjugates of $Y$.
For $d_0=0$ take $H=1$.
If all these entries and all specialized $Z$ entries
have absolute value at most $M^4$, then
\begin{equation}
          \|\zeta_Y(Z)\|^2\le M^{9(12m+1)q}.
 \label{eq:local-g20-28}
\end{equation}
Both statements remain true after any coefficient
automorphism.
\end{checkpointlemma}

\begin{proof}
For one determinant, clear the first $r_+-h$ unused
positive columns by the unit rows above them.  Expansion
along the remaining $h$ positive variable columns expresses
it as a linear combination of their $h$-minors; the coefficients
are the complementary minors of the remaining columns.
It is therefore the polynomial of an exterior-power
vector.  Multiplication of these polynomials is the
Cartan product; orthogonal projection from the column
tensor product is contractive.  This proves \eqref{eq:local-g20-26}
and its uniqueness by the independent standard-tableau
minor basis.

The coordinate degree counts the complementary columns,
so it is the stated $d_0$.  A nonzero column in this
shape satisfies $n_+-h\le10m+1$.  The total number of
columns is at most $q$, proving the degree bound.
Take $H$ to be the hook number of the complementary
diagram with column counts
$\widetilde\mu_{\tau,h}=\mu^+_{\tau,n_+-h}$.
The duality between a column and its complementary
column is the signed cofactor map, with the determinant
factor retained; it is integral.  Applying the integral
Gram--Fock identity $GH= hI$ to this dual diagram shows
that its hook number clears the inverse Gram matrix
needed to pass from minor-product coefficients in
\eqref{eq:local-g20-26} to Weyl coordinates.  Equivalently, complement
each increasing column and multiply by its orientation
sign; the standard-tableau straightening relations
are integral in both directions after tensoring by
the determinant.  This proves the coefficient assertion
over every coefficient ring, including valuation rings.
For the complementary diagram, let \(P\) denote the product of its
leading minors over all embeddings. The Gram--Fock scalar is
\(H=P(\partial)P(0)\). The degree of \(P\) is \(d_0\), so the
symmetric tensor estimate in the proof of Lemma~\ref{analytic20-small-tail-branching}
gives \(H\le d_0!\).

For one cleared determinant, Cauchy--Binet bounds the
squared norm of its complementary-minor vector by the
product of the squared Euclidean lengths of the remaining
columns.  There are at most $12m+1$ such columns.
Each has at most $n_++2m\le M$ entries, each of modulus
at most $M^4$; hence each squared length is at most $M^9$.
The norm is thus at most $M^{9(12m+1)}$.
Tensoring the at most $q$ determinants and using the
contractive Cartan product proves \eqref{eq:local-g20-28}.
The polynomial identities have integer coefficients
in the entries of $Y$, proving the last assertion.
\proofcode{, comparison}{The Bombieri norm bounds the same clearing factor
that Lean estimates by \(d_0^{3d_0}\).
\rangeref{New/OneLift/ComparisonOperator/LineCoordinates}{L191-L235}{LineCoordinates},
\rangeref{New/OneLift/ComparisonOperator/LineCoordinates}{L445-L595}{LineCoordinates},
\rangeref{New/OneLift/ComparisonOperator/LineCoordinates}{L700-L764}{LineCoordinates}}
\end{proof}

\begin{checkpointtheorem}[A common scalar for integrality and the archimedean bound]
\label{gluing20-first-factor}
For the series $\Upsilon_{\vartheta,i}$ there is
one $c''\ne0$, independent of $\vartheta,i,h$, such that
$\phi''_{\vartheta,i}(h)=\overline{c''\Upsilon_{\vartheta,i}(h)}$
has integral gauge away from the twist modulus, and
\begin{equation}
                  \|\sigma\phi''_{1,i}(h)\|^2\le e^{\mathcal A}
                  \quad\hbox{for every }\sigma,i,h.
 \label{eq:local-g20-29}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Put $W^{\rm add}=I_{3m-j}\oplus I_{6m+1}\oplus I_{3m}$.
The series $\Upsilon$ is the kernel of $((-I_j),V'')$
with its identity-column datum, times the class sum
over $I_{3m}$ of the carrier coefficient and the kernel
of $(W^{\rm add},V'')$ at $\zeta_Y$.
The carrier coefficient itself is the class sum of the
kernel of $(I_m,I_{3m})$, of degree zero and unit finite
modulus.  Opposite-space conjugation changes the first
kernel into a conjugate kernel of $(I_j,V'')$, with a
fixed nonzero phase $\epsilon_j$ independent of the twist.
The identity datum is conjugated at the fixed norm-minus-one
unit.  Its values are still zero or one.

Apply Lemma~\ref{gluing20-definite-scale} to these three
definite pairs, with degrees $0,0,d_0$, obtaining
$C_0,C_1,C_2$.  With $H$ from
Lemma~\ref{gluing20-coordinates}, take exactly
\begin{equation}
              c''=g_*^2 C_2H C_0\overline{C_1}\epsilon_j .
 \label{eq:local-g20-30}
\end{equation}
Every factor is nonzero.  Expanding the defining series,
its conjugate is $g_*^2$ times a double class sum of
conjugates of
\begin{equation}
 K_0(v,w)\,\overline{K_1(h)}\,
             C_2\,\Theta_{\rm add}(H\zeta_Y;w,h).
 \label{eq:local-g20-31}
\end{equation}
Here \(K_0,K_1\) include \(C_0,C_1\). The added finite datum is
the product of the prescribed column indicators with \(P_{U,\vartheta}\).
It is integral and each conjugate has absolute value at most one.

For finite integrality fix a rational prime $\ell$ away from the
twist modulus and an embedding $\iota$ above $\ell$.  Use $D=1$
for the unit modulus and $D=\operatorname{Nm}Q_\vartheta$ for
the twisted modulus in Lemma~\ref{gluing20-definite-scale}.
Rational unitary matrices move the two finite points and the
flat class representative into integral position at every place
above this $\ell$.  The representatives may depend on $\ell$,
whereas the three scalars in \eqref{eq:local-g20-30} were fixed before $\ell$.
The short rows transform to $Y\delta^{\mathsf t}$ and
are integral there: they were vectors in the original
lattice, and $\delta$ transports that lattice into the
integral lattice.  The determinant identity for the
stacked rows gives the corresponding Schur action on
$\zeta_Y$.  Its determinant powers cancel those in
the two splitting characters.  Thus the transformed
coordinate bound from \eqref{eq:local-g20-24} is exactly the original
Weyl gauge, with no denominator from the rational
change of representative.  The degree-zero first
two kernels are similarly invariant under the needed
rational changes, because the relevant other character
has weight zero.  Each term \eqref{eq:local-g20-31} is consequently
integral in the required gauge.  The two class sums
have stabilizer denominators dividing $g_*^2$, already
present in \eqref{eq:local-g20-30}.

For the complex estimate in \eqref{eq:local-g20-29}, take the trivial twist.
The three modulus ideals then contain $(M^2)$.  Fix an automorphism $\sigma$.
It suffices to bound the vector before the outer conjugation
in \eqref{eq:local-g20-31}, since composing $\sigma$ with ordinary complex
conjugation again ranges over all automorphisms.
Equation \eqref{short37-frame} and the scale inequalities
bound every conjugate short-row entry by $M^4$.
By \eqref{eq:local-g20-28}, $\sigma(H\zeta_Y(Z))$ has norm at most
\[
                    B=H M^{9(12m+1)q/2}
\]
whenever all $|\sigma Z_{ab}|\le M^4$.
Choose any covector $y_0$ of dual Weyl norm at most one
on this conjugated target and put $y=\sigma^{-1}y_0$
coefficientwise.  For the degree-$d_0$ polynomial
$Q_y(Z)=y(H\zeta_Y(Z))$ we have
\[
       |\sigma Q_y(Z)|
          =|y_0\sigma(H\zeta_Y(Z))|\le B.
\]
The archimedean assertion of Lemma~\ref{gluing20-definite-scale},
followed by the supremum
over $y_0$, therefore bounds the conjugated vector \eqref{eq:local-g20-31}
by \(e^{3x_1}B\).
The two full-level class counts are at most $e^{x^{30}}$
by \eqref{short37-class-count} and its numerical specialization.
After squaring, the logarithm of the resulting bound is
at most
\begin{equation}
 4\log g_*+4x^{30}+6x_1+
       2d_0\log M
                     +9(12m+1)q\log M .
 \label{eq:local-g20-32}
\end{equation}
Here \(H\le d_0!\le M^{d_0}\)
because \(d_0\le(10m+1)q\le M\).
We bound \eqref{eq:local-g20-32} directly by admissibility.
Here $w_{\rm off}=xb/x_1\le b/x^{999}$ and
$(1+m)\Delta\le x^{44}\le b/x^{999}$, so $q\le2fb$.
Since $d_0\le(10m+1)q\le11mq$, the two terms containing
$q$ or $d_0$ are at most
\[
 \{2d_0+9(12m+1)q\}\log M
       \le139mq\log M\le6116fmbL.
\]
The definition of the stabilizer multiple gives
$\log g_*\le f(rt)^2\log M$.
Using $f\le x^{12}$, $m\le x$, $r,t\le x^6$ and
$\log M\le22L\le22x$, we obtain
\[
 4\log g_*+4x^{30}
        \le2000x^{37}\le x^{40}\le x_1.
\]
Consequently \eqref{eq:local-g20-32} is at most $6116fmbL+7x_1$.
The same scale assumptions give $L\ge12232$, $b\ge196$,
and $x_1\le b^{1/10^6}\le\sqrt b$.  Hence
\[
 6116fmbL\le\tfrac12\mathcal A,
 \qquad 7x_1\le7\sqrt b\le\tfrac12b
                         \le\tfrac12\mathcal A.
\]
This proves \eqref{eq:local-g20-29} with the scalar \eqref{eq:local-g20-30}.
\proofcode{, comparison}{Each residue indicator has norm at most one;
the formal group sum is bounded by its cardinality. The factor \(H^2\) contributes
at most \(2d_0\log M\) by \eqref{eq:local-g20-27}.
\rangeref{New/OneLift/ComparisonOperator/FirstFactors}{L587-L654}{FirstFactors},
\rangeref{New/OneLift/ComparisonOperator/FirstFactors}{L657-L771}{FirstFactors}}
\end{proof}

\begin{checkpointtheorem}[The comparison bound at every complex embedding]
\label{gluing20-conjugate-bound}
For every $\sigma\in\operatorname{Aut}(\mathbb C)$,
\begin{equation}
 \|G_1\zeta\|_\sigma^2\le e^{2\mathcal A}\|\zeta\|_\sigma^2,
 \qquad
 \|T_1\phi\|_\sigma\le e^{3\mathcal A}\|\phi\|_\sigma .
 \label{eq:local-g20-18}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
By Theorem~\ref{gluing20-first-factor}, a first-factor value
has squared conjugate norm at most $e^{\mathcal A}$.
Equations \eqref{eq:local-g20-2} and \eqref{eq:local-g20-6} bound the squared norm of
one point-form value in \eqref{eq:local-g20-9} by
$g_*^2e^{\mathcal A}\|\zeta\|_\sigma^2$.
At the trivial twist, Lemma~\ref{gluing20-size-budget} and its proof
give at most \(N_0e^b\) summands at each point and at most \(e^b\)
target classes. The triangle inequality and the
first part of \eqref{eq:local-g20-14} prove the bound for $G_1$.

For the adjoint use the original class-coordinate bases, whose
Gram matrices \(D,H\) are rational. If \(c\) is complex conjugation
and \(\sigma^\#=c\sigma c\), applying \(\sigma\) to
\(G_1^*=D^{-1}\bar G_1^{\,t}H\) gives
\(\sigma(G_1^*)=(\sigma^\# G_1)^*\). The adjoint may again be computed
in the ambient target. Hence the first bound at \(\sigma\) and
\(\sigma^\#\) gives
\begin{equation}
 \|\sigma(T_1)\|_{\rm op}\le
 g_*h_j^2\,\|\sigma(G_1)\|_{\rm op}\,\|\sigma^\#(G_1)\|_{\rm op}
 \le g_*h_j^2 e^{2\mathcal A}.
 \label{eq:local-g20-19}
\end{equation}
The second inequality in \eqref{eq:local-g20-14} gives the result.
\proofcode{, comparison}{Lean estimates a sum over the tableau frame in
\rangeref{New/OneLift/LiftVolumeHeight}{L479-L546}{LiftVolumeHeight}.
Here the rational Gram matrices give the conjugate adjoint bound}
\end{proof}

\begin{checkpointlemma}[Contraction of the orthogonal projection in each conjugate norm]
\label{gluing20-conjugate-contraction}
Let $\mathcal V$ be the definite form space.  Let $e_0$ be the central idempotent defining the good finite type, and
let $A=H_w(X_*)$ be the split spherical Hecke polynomial at an
unramified place $w$, evaluated at the prescribed lift root $X_*$.
Suppose $Z\subseteq\operatorname{im}e_0\cap\ker A$.
If $y$ is orthogonal to $\operatorname{im}e_0\cap\ker A\cap Z^\perp$
in the class-sum pairing, then the orthogonal projection $P_Z$ for
that pairing satisfies
\begin{equation}
                         \|P_Zy\|_\sigma\le\|y\|_\sigma
 \label{eq:local-g20-20}
\end{equation}
for every automorphism $\sigma$ of $\mathbb C$. In the application
$Z$ is the lift image and the vectors of
$\operatorname{im}e_0\cap\ker A\cap Z^\perp$ are the false lifts.
\end{checkpointlemma}

\begin{proof}
Define the semilinear pairing
\begin{equation}
 B_\sigma(x,z)=\sigma^{-1}\!\left(
       \sum_{[g]}\frac{\overline{\sigma(x(g))}^{\mathsf t}
                           G\,\sigma(z(g))}
                          {|\operatorname{Aut}(g)|}\right).
 \label{eq:local-g20-21}
\end{equation}
Its first-variable involution is $\sigma^{-1}c\sigma$,
and $\sigma B_\sigma(x,x)=\|x\|_\sigma^2$ is positive
for $x\ne0$.  Finite translation preserves this pairing:
it preserves quotient Haar measure, and the algebraic
weight matrices are unitary at every conjugate embedding
of the CM coefficient field.  Tame level scalars are roots
of unity, of modulus one after every $\sigma$.

It follows that $e_0$ is self-adjoint for every $B_\sigma$.
Indeed the conjugated finite group action is unitary, and
a central idempotent is the sum of its orthogonal isotypic
projections.  It need not have rational coefficients.
The adjoint of $H_w(X)$ for $B_\sigma$ is
\begin{equation}
       H_{\bar w}\bigl(\sigma^{-1}(\overline{\sigma(X)})\bigr).
 \label{eq:local-g20-22}
\end{equation}
To see the formula, reverse the finite double-coset
correspondence term by term; the inverse coset is the
conjugate-place coset, and the coefficient is changed by
the first-variable involution.  Spherical Hecke operators
at these places commute.  At different places this is
disjoint support; at a split place it is the commutative
algebra of $\mathrm{GL}_n$-lattice correspondences, whose
elementary divisor transform is the symmetric Laurent
polynomial algebra.  Hence $A$ is normal for every
$B_\sigma$.

Write \(W=\operatorname{im}e_0\cap\ker A\) and let
\(\perp_\sigma\) denote orthogonality for \(B_\sigma\).
In the finite-dimensional conjugated Hilbert space the spectral theorem
for a normal operator gives \((\ker A)^{\perp_\sigma}=\operatorname{im}A\).
Self-adjointness of \(e_0\) gives
\((\operatorname{im}e_0)^{\perp_\sigma}=\ker e_0\). Taking the
orthogonal complement of the intersection yields
\[
                  W^{\perp_\sigma}=\ker e_0+\operatorname{im}A
                                  =W^\perp
\]
for every \(\sigma\), where \(\perp\) refers to the original pairing.
Since \(W=Z\oplus(W\cap Z^\perp)\) and \(y\perp W\cap Z^\perp\),
we have \(y-P_Zy\in W^\perp\). Thus \(y-P_Zy\perp_\sigma P_Zy\)
for every \(\sigma\), and Pythagoras proves \eqref{eq:local-g20-20}.
\proofcode{, comparison}{The spectral theorem identifies the image of
the normal Hecke operator with the orthogonal complement of its kernel;
Lean proves their orthogonality from the adjoint identity.
\rangeref{New/OneLift/TestedForms}{L303-L347}{TestedForms},
\rangeref{New/OneLift/TestedForms}{L496-L618}{TestedForms}}
\end{proof}

\begin{checkpointcorollary}[The identity for the comparison operator]
\label{gluing20-comparison}
The maps \eqref{eq:local-g20-9} and \eqref{eq:local-g20-12} satisfy
\eqref{lift37-comparison-input} and the first inequality of
\eqref{lift37-conjugate-contraction}, with
\begin{equation}
 U_0=\frac{g_*h_j^2}{|c_1|^2}(u^\circ)^*u^\circ>0,\qquad
 \rho_\vartheta=\frac{|c_1|^2}{|c_\vartheta|^2}
       =\frac{\mathrm{heckeValueProd}(j,\vartheta)}
              {\mathrm{heckeValueProd}(j,1)} .
 \label{eq:local-g20-23}
\end{equation}
They preserve integral forms away from the twist modulus.
Both inequalities of \eqref{lift37-conjugate-contraction}
hold for the original tested vectors.
\end{checkpointcorollary}

\begin{proof}
Use \eqref{eq:local-g20-10}, the three-exchange modulus formula, and
the injectivity of $u^\circ$.  Pairing gives
$u_\vartheta^*T_\vartheta u_\vartheta
 =g_*h_j^2|c_\vartheta|^{-2}(u^\circ)^*u^\circ$.
The finite and infinite bounds are
Lemmas~\ref{gluing20-integral} and
\ref{gluing20-conjugate-bound}.
For the final assertion, lift equivariance puts
$Z=\operatorname{im}u_1$ in
$\operatorname{im}e_0\cap\ker H_w(X_*)$.
Corollary~\ref{false20-applications} makes $T_1Z$ orthogonal
to its false lifts, since
$G_1^*u_1=c_1^{-1}u^\circ$.
Apply Lemma~\ref{gluing20-conjugate-contraction}.
\proofcode{, formal context}{\rangeref{New/OneLift/TestedForms}{L496-L618}{TestedForms},
\rangeref{New/OneLift/LiftVolumeHeight}{L729}{LiftVolumeHeight}}
\end{proof}

\subsection{Explicit matching and the common three-exchange scalar}

To apply Theorem~\ref{uniform20-exchange} to the prescribed
polynomials, we match their archimedean vectors with a scalar
independent of the constant rows, the finite datum, and the
finite-order twist.

\begin{checkpointlemma}[Compact projection and simultaneous polynomial matching]
\label{gluing20-explicit-matching}
Let $W,V'$ have signatures $(M,L),(P,L)$, let $I_A$ be positive
definite, and suppose that for some integer $e\ge0$,
\[
 M=P+A,\quad N=M+L=A+B,\quad B=P+L,\quad
 A=B+2e,\quad N\ge 2L+2 .
\]
Fix nonnegative integers $K_\tau$.  For lists of $P$ by $M$
matrices $\eta_{\tau i}$, $1\le i\le K_\tau$, put
\begin{equation}
 P_\eta(X)=\prod_{\tau,i}\det\begin{pmatrix}\eta_{\tau i}\\X_\tau\end{pmatrix},
 \qquad
 Q_\eta(Y)=
 \prod_\tau\det(Y_\tau^-)^{K_\tau+N-2L}
 \prod_{\tau,i}\det(\eta_{\tau i}Y_\tau^+).
 \label{eq:local-g20-33}
\end{equation}
Here $X_\tau$ is $A$ by $M$, while $Y^+,Y^-$ are respectively
the $M$ by $P$ and $L$ by $L$ blocks with equal signs.
There is a constant $C\ge0$, depending on these fixed real
data and framed spaces, with the following property.

Let $\alpha$ be tame for a nontrivial conjugate-disjoint modulus
$\mathfrak q$ and residue character $\chi$, of weights
$L-K_\tau$.  There is $d_\alpha\in\mathbb C$ such that
\begin{equation}
 |d_\alpha|^2=
 \frac{C}{\Pi_{\mathfrak q}(\alpha^{-1}\upsilon^{B+e},e)}
 \label{eq:local-g20-34}
\end{equation}
and, simultaneously for every $\eta$, every second splitting
character $\beta$, and every matched pair of finite data $\Phi,\Psi$,
\begin{equation}
 d_\alpha\sum_{[h]\in[U(I_A)]/K_A}
 \frac{\theta_{W,I_A;\alpha,\beta}[\Phi,P_\eta](g,h)}
      {|\operatorname{Aut}(h)|}
 =
 \int_{[U(V')]}
 \theta_{V',W;\alpha/\beta,\alpha}[\Psi,Q_\eta](x,g)\,dx .
 \label{eq:local-g20-35}
\end{equation}
The matching convention is the one in
Theorem~\ref{uniform20-exchange}: on the rows and columns of an
invertible residue matrix $k$ the values differ by
$\chi^{-1}(\det k)$, and both data vanish off the corresponding
primitive row and column loci.  The denominator in \eqref{eq:local-g20-34}
is strictly positive.  This lemma does not assert $C>0$.
\end{checkpointlemma}

\begin{proof}
Write $\eta_0=(I_P,0)$, repeated $K_\tau$ times, and take
$Q_0=Q_{\eta_0}$ as the right real vector in
Theorem~\ref{uniform20-exchange}.  That theorem supplies a
left real vector $v$, fixed before the finite characters are
chosen, and a scalar $c_\alpha\ne0$ with
$|c_\alpha|^2=C_0\Pi_{\mathfrak q}
(\alpha^{-1}\upsilon^{B+e},e)$, where $C_0>0$.
The nonnegative weights of the associated Hecke character are
$K_\tau+N/2-L$, and $N/2-L\ge1$, so its nonvanishing clause
applies.  We prove that a single scalar $\kappa$, depending
only on $v$, transfers this identity from $(v,Q_0)$ to
$(P_\eta,Q_\eta)$ for every $\eta$.

For $|z|=1$, let $t(z)$ have entries $z^{-2}$ on the first
$P$ positive coordinates of $W$, $z^{-1}$ on its remaining
$A$ positive coordinates, and $1$ on its negative coordinates.
On $I_A$ use the scalar $z^{-1}I_A$.  In the real Weil
representation of weights $L-K_\tau,0$ set
\[
 \mathcal R_z v=
 z^{-A\sum_\tau K_\tau}
 \omega(t(z),z^{-1}I_A)v.
\]
If $\ell$ is any continuous functional invariant under $U(I_A)$,
then
\begin{equation}
 \int_{|z|=1}\ell(\mathcal R_zv)\,dz
       =\kappa\,\ell(P_{\eta_0})
 \label{eq:local-g20-36}
\end{equation}
for one $\kappa$ independent of $\ell$.
To check this explicitly, first let $v$ be a polynomial times
the Gaussian.  The vacuum determinant factor cancels
$z^{-A\sum K_\tau}$; each variable outside the last $A$
positive columns acquires a factor $z$, and each variable
inside those columns acquires factor $1$.  Circle integration
therefore sets all outside variables to zero.
The remaining polynomial is on square $A$ by $A$ matrices.
Average its row action under $\prod_\tau U(A)$ with weight
$\prod_\tau\det(u_\tau)^{-K_\tau}$.  The result is a multiple
of $\prod_\tau\det(X_\tau)^{K_\tau}$.
Indeed the equivariance identity extends from $U(A)$ to
$\mathrm{GL}_A(\mathbb C)$ by polynomial identity; on invertible
$X$ it determines the polynomial as its value at $I$ times
$\det(X)^{K_\tau}$, and equality extends to all $X$.
This is $P_{\eta_0}$.  Polynomial Gaussian vectors are dense in
the rapid Fock topology, by truncating their Hermite expansion.
Compact averaging is continuous there.  Its image in the
quotient detected by invariant continuous functionals is the
closed one-dimensional line just found.  This proves \eqref{eq:local-g20-36}
for the chosen $v$ as well.

For $k\in\prod_\tau U(M)$, direct substitution in \eqref{eq:local-g20-33}
gives
\begin{equation}
 \omega(k,u)P_{\eta k^{-\mathsf t}}
    =\Bigl(\prod_\tau\det(k_\tau)^{K_\tau}\Bigr)^{-1}P_\eta,
 \qquad
 \omega(1,k)Q_\eta
    =\Bigl(\prod_\tau\det(k_\tau)^{K_\tau}\Bigr)^{-1}
           Q_{\eta k^{\mathsf t}} .
 \label{eq:local-g20-37}
\end{equation}
The $u\in U(I_A)$ factor cancels because its vacuum weight
is $-K_\tau$ and each stacked determinant has row weight $1$.
Apply \eqref{eq:local-g20-36} to a $k$-translate of the left theta functional.
On the right, $k\,t(z)$ carries $Q_0$ to a scalar times
$Q_{\eta_0k^{\mathsf t}}$.  The powers of $z$ cancel:
$\det t(z)=z^{-(2P+A)}$, and the $K_\tau$ paired determinants
contribute $z^{-2PK_\tau}$.  Thus
\begin{equation}
 \kappa\,\mathcal L(P_{\eta_0k^{\mathsf t}})
       =c_\alpha\,\mathcal R(Q_{\eta_0k^{\mathsf t}})
 \quad\hbox{for every }k .
 \label{eq:local-g20-38}
\end{equation}

For completeness, the same coefficients span both polynomial
families.  Products $\prod_i\det(\eta_iY)$ lie in the
rectangular Schur module generated by $\det(\eta_0Y)^{K_\tau}$.
This follows directly from the alternating-column construction:
the diagonal weight $(K_\tau^P)$ is the unique highest weight
in the submodule generated by this vector, and column
straightening expresses every product of $P$-minors in that
submodule.  Its complex general-linear orbit is spanned by
its unitary orbit, since a polynomial linear functional
vanishing on the latter vanishes on its complexification.
Hence a finite list of coefficients expresses every paired
product as a sum of the paired products for
$\eta_0k^{\mathsf t}$.  For each fixed $A$ by $M$ matrix $X$,
exterior algebra gives an $M$ by $P$ matrix $Y_X$ and a scalar
$a_X$ such that
\begin{equation}
 \det\begin{pmatrix}\eta\\X\end{pmatrix}
       =a_X\det(\eta Y_X)\quad\hbox{for every }\eta.
 \label{eq:local-g20-39}
\end{equation}
If $X$ has deficient row rank both sides may be taken zero;
otherwise choose a basis for its kernel and compare the two
alternating $P$-forms.  Substitution of $Y_X$ shows that the
same finite coefficients express the stacked products.
Thus \eqref{eq:local-g20-38} holds for every $\eta$.

On the definite receiver, the real vector is invariant and
the finite character factor cancels the tame determinant
factor of the matched datum.  Its theta integral is therefore
the indicated class sum at the full integral level, with
the same quotient-measure normalization as before.
Taking $d_\alpha=\kappa/c_\alpha$ gives \eqref{eq:local-g20-34}--\eqref{eq:local-g20-35}.
Twisting the second splitting character to $\beta$ multiplies
both sides by $\beta(\det g)^{-1}$, so does not change this
scalar.  In particular $C=|\kappa|^2/C_0\ge0$ is independent
of every finite choice.
\proofcode{}{\rangeref{New/Determinant/Exchange/ExplicitMatching}{L128-L785}{ExplicitMatching},
\src{New/Determinant/Exchange/ExplicitMatching}{788}{exists_mul_stdClassSum_eq_integral_modKernel}}
\end{proof}

\begin{checkpointlemma}[The fixed carrier is nonzero, holomorphic and rapidly decreasing]
\label{gluing20-carrier}
Let $m>0$ be even and put $S=I_{2m}\oplus(-I_m)$.
Define the fixed carrier
\begin{equation}
 \phi^\circ(x)=
 \int_{[U(-I_m)]}
 \theta_{-I_m,S;\upsilon^m,1}
   \left[1,\prod_\tau\det(Y_\tau^-)^{2m}\right](y,x)\,dy ,
 \label{eq:local-g20-40}
\end{equation}
with the unit finite modulus and the original vacuum.
It is not identically zero.  It has full integral finite
level and is rapidly decreasing on $[U(S)]$.
For the positive-first order
$o(i)=-1-i$ on the $2m$ positive coordinates and $o(i)=i$
on the $m$ negative coordinates, it is holomorphic of
weight $0$ on the positive and $3m$ on the negative
coordinates.

More precisely, for every weight-zero character $c$ tame
for $(\mathfrak q,\chi)$ there is $\gamma_{12}(c)$ such that
\begin{equation}
 \gamma_{12}(c)\sum_{[h]\in[U(I_{3m})]/K}
 \frac{a_c(h)\,
    \theta_{S,I_{3m};\upsilon^m,c}[\chi\circ\det,1](x,h)}
      {|\operatorname{Aut}(h)|}
       =\phi^\circ(x),
 \label{eq:local-g20-41}
\end{equation}
where $a_c(h)$ is the full-level class sum on $U(I_m)$ of
the unit-modulus, constant-polynomial kernel of $(I_m,I_{3m})$
with characters $c,1$.  A fixed $C_{12}>0$ satisfies
\begin{equation}
 |\gamma_{12}(c)|^2=
 \frac{C_{12}}
 {\Pi_{\mathfrak q}(c^{-1}\upsilon^m,m)\,
  \Pi_{\mathfrak q}(c\upsilon^{m/2},m/2)} .
 \label{eq:local-g20-42}
\end{equation}
\end{checkpointlemma}

\begin{proof}
First use Lemma~\ref{gluing20-explicit-matching} with
$W=I_m$, $V'=0$, $A=m$, $B=0$, no constant rows, and
$\alpha=c^{-1}$. Here $e=m/2$ is a positive integer because $m$
is a power of two with $m\ge2$.
The right kernel is $1$, hence
$\gamma_1$ times the square theta class sum with characters
$c^{-1},c^{-1}$ and datum $\chi^{-1}\circ\det$ is $1$.
In particular $\gamma_1\ne0$ and
$|\gamma_1|^2=C_1/\Pi_{\mathfrak q}
(c\upsilon^{m/2},m/2)$.
Conjugating the kernel changes $I_m$ to $-I_m$ and changes
its characters to $c\upsilon^m,c\upsilon^m$.
The real intertwiner contributes one fixed phase $\epsilon$
and the finite norm-minus-one change of variables contributes
$\chi(\eta)^{-m}$; both have absolute value one.
Consequently $\overline{\gamma_1}\epsilon\chi(\eta)^{-m}$
times this new class sum is also $1$.

Apply the explicit matching lemma a second time with
$W=I_m\oplus S$, $V'=-I_m$, $A=3m$, $e=m$, no constant rows,
and $\alpha=c\upsilon^m$.
Its scalar $\gamma_2$ has squared modulus
$C_2/\Pi_{\mathfrak q}(c^{-1}\upsilon^m,m)$.
Split the kernel according to $I_m\oplus S$, multiply by
the preceding constant class sum, and sum over $U(I_m)$.
The polynomial on the negative block is exactly
$\det(Y^-)^{N-2L}=\det(Y^-)^{2m}$.
The definite class sums are finite, and the remaining
integral is absolutely convergent by
Lemma~\ref{lem:theta-full-rank-convergence}.
Fubini thus gives \eqref{eq:local-g20-41} with
$\gamma_{12}=\gamma_2\overline{\gamma_1}
\epsilon\chi(\eta)^{-m}$, and its norm gives \eqref{eq:local-g20-42},
initially with $C_{12}\ge0$.

Each square kernel on the left of \eqref{eq:local-g20-41} has full level:
on the integral group, $c(\det k)^{-1}$ is cancelled by
$\chi(\det k)$.  Its nonzero residue support has
$\det Y$ invertible, hence is full rank at the tame places.
Lemma~\ref{lem:theta-full-rank-convergence}, applied with the
two groups interchanged, proves rapid decay on $U(S)$.
The polynomial $1$ times the Gaussian is killed by the
holomorphic lowering operators for the positive-first
order just specified.  The diagonal compact action,
including the Weil vacuum character, has weights
$0,3m$.  Differentiating the absolutely convergent theta
sum therefore gives the corresponding holomorphic
first-order identities.  Thus its finite linear
combination \eqref{eq:local-g20-41} has the level, decay and holomorphy
asserted.

It remains to prove nonvanishing independently of these
possibly vanishing compact-projection constants.  Let
$v=\prod_\tau\det(Y_\tau^-)^{2m}$ times the Gaussian in the
Fock space of $(-I_m,S)$.  It is nonzero.  Direct substitution
under $u\in U(-I_m)_\infty$ gives
\begin{equation}
 \langle v,\omega_{0,0}(u,1)v\rangle=\langle v,v\rangle.
 \label{eq:local-g20-43}
\end{equation}
Indeed the polynomial contributes the $2m$-th determinant
powers; together with the vacuum factors the coefficient
is $\langle v,v\rangle\,\mu(u)\overline{\mu(u)}$, where
$\mu(u)$ is a product of $3m$-th powers of unitary
determinants.  The last product is $1$.
If \eqref{eq:local-g20-40} vanished, the sharp-convolution implication of
Lemma~\ref{span20-sharp-convolution}, applied to the unit
finite modulus and the constant function on the definite
source, would make its real convolution with this matrix
coefficient zero.  The real source group is compact, and
\eqref{eq:local-g20-43} makes that convolution the strictly positive
number $\langle v,v\rangle\operatorname{vol}(U(-I_m)_\infty)$.
This contradiction proves nonvanishing.  It also forces
$\gamma_{12}(c)\ne0$ in \eqref{eq:local-g20-41}, and hence $C_{12}>0$.
This use of sharp convolution requires no product-spanning
statement; the latter may therefore use this carrier.
\proofcode{}{\rangeref{New/OneLift/ComparisonOperator/ThreeExchanges}{L210-L500}{ThreeExchanges}}
\end{proof}

\begin{checkpointtheorem}[One scalar for every choice and the exact three-factor norm]
\label{gluing20-three-exchanges}
For a fixed lift index $j$, there are scalars $c_\vartheta$
independent of the choice index $i$ such that
\begin{equation}
 c_\vartheta\Xi_{\vartheta,i}=c''\mathcal F_i,\qquad
 |c_\vartheta|^2
       =\frac{C_j}{\mathrm{heckeValueProd}(j,\vartheta)} .
 \label{eq:local-g20-44}
\end{equation}
Here $c''$ is the same original scalar of
Theorem~\ref{gluing20-first-factor};
$\mathcal F_i$ is the fixed carrier integral;
and $C_j\ge0$ is independent of $\vartheta$.
The denominators are strictly positive.  This result supplies
the scalar identities with $C_j\ge0$.
\end{checkpointtheorem}

\begin{proof}
Put $\chi'=\chi_M^j\vartheta$, and let
\[
 W'=W_j\oplus(-I_j)\oplus I_{3m-j}\oplus I_{6m+1},
 \qquad W=I_{3m}\oplus W'.
 \]
The space $W'$ has rank $n_+=r+9m+1$ and $m$ negative
coordinates.  In the explicit matching lemma use
$V'=S$, $I_A=V''$, $B=3m$, $L=m$, and
\[
 e=z_*=\frac{r+6m+1}{2}=\frac{k+7m}{2}.
 \]
This is a positive integer since $r$ is odd and $m$ is even.
The constant rows are the prescribed $2m$-row choices:
coordinate rows on $W_j$ and its padding, and the selected
short rows on \(I_{6m+1}\). Use the carrier character fixed before
Theorem~\ref{span20-choice-approx}.
The splitting character is
$\alpha=\chi'\,\mathrm{carrierChar}(j)$ and its weight is
$m-K_\tau$; the second splitting character is the
first-factor character $\nu''$, so that
$\alpha/\nu''=\upsilon^m$.
All of these equalities are equalities of characters,
including their finite tame parts.

Keep the untwisted residue ring
$R=\mathcal O_E/(\varpi^2)$ fixed, and write
$R_\vartheta=\mathcal O_E/(\varpi^2Q_\vartheta)$ and
$\pi_\vartheta:R_\vartheta\twoheadrightarrow R$ for the
forgetful map.  Here these quotients have the local-product
interpretation fixed above. For the chosen generator matrix \(s\)
with row module \(U\), pull back the test of
Theorem~\ref{span20-choice-approx} by setting
\begin{equation}
 P_{U,\vartheta}(x)=P_U(\pi_\vartheta(x))
        =\mathbf1_{\{s\pi_\vartheta(x)=0\}},
 \qquad x\in M_{n_+,3m}(R_\vartheta).
 \label{eq:local-g20-45}
\end{equation}
Since \(\pi_\vartheta(a')\) is invertible for
\(a'\in\mathrm{GL}_{3m}(R_\vartheta)\), we have
\(P_{U,\vartheta}(xa')=P_{U,\vartheta}(x)\).

We use the same notation $\chi'$ for its residue character
on $R_\vartheta$, extended by zero on nonunits.
For $x=(x',x'')\in M_{n_+,3m+n_+}(R_\vartheta)$ and
$Y=\binom{Y_1}{Y_2}\in M_{3m+n_+,3m}(R_\vartheta)$, the
two matched data are
\begin{equation}
 \begin{split}
 \Phi_U(x)&=
 \begin{cases}
 \chi'(\det x'')\,
   P_{U,\vartheta}((x'')^{-1}x'),&
                   x''\in\mathrm{GL}_{n_+}(R_\vartheta),\\
 0,&\text{otherwise},
 \end{cases}\\
 \Psi_U(Y)&=
       \chi'(\det Y_1)\,P_{U,\vartheta}(Y_2),
       \qquad Y_1\in M_{3m}(R_\vartheta).
 \end{split}
 \label{gluing22-matched-data}
 \relax
\end{equation}
The block matching formula for $\chi'^{-1}$ gives the
column datum
$\chi'(\det Y_1)P_{U,\vartheta}(-Y_2Y_1^{-1})$
when $Y_1$ is invertible.  Right invariance removes the
factor $-Y_1^{-1}$, giving \eqref{gluing22-matched-data}.
When $Y_1$ is not invertible, both formulas vanish by the
zero extension of $\chi'$.  This proves the required
matching relation with its determinant character intact.
In particular
\[
 \Psi_U(Ya')=\chi'(\det a')\Psi_U(Y)
       \qquad(a'\in\mathrm{GL}_{3m}(R_\vartheta)).
\]
The determinant factor also proves the support condition:
if $\Psi_U(Y)\ne0$, the matrix
$(Y_1^{-1}\ \ 0)$ is a left inverse of $Y$.
Thus the full-rank theta estimate applies to the exchanged
kernel and gives absolute convergence of its integral.

The matched polynomial \eqref{eq:local-g20-33} becomes, entry by entry,
the padded minor product on $W_j\oplus(-I_j)\oplus I_{3m-j}$
times the paired short-row determinants on $I_{6m+1}$.
Call this polynomial $P_i$.  It involves only the $W'$ rows,
so the exchanged kernel factors along $W=I_{3m}\oplus W'$ as
\begin{equation}
 \begin{split}
 K_{\Psi_U}(x;(h',g'))={}&
 \theta_{S,I_{3m};\upsilon^m,\chi'}
       [\chi'\circ\det,1](x,h')\\
 &{}\cdot
 \theta_{S,W';\upsilon^m,\mathrm{carrierChar}(j)}
       [P_{U,\vartheta},P_i](x,g').
 \end{split}
 \label{gluing22-kernel-factorization}
 \relax
\end{equation}
Here $g'$ is the enlarged point $(g,1,1,h^\flat)$.
The characters are those of the exchange:
$\alpha/\nu''=\upsilon^m$ and
$\alpha=\chi'\mathrm{carrierChar}(j)$.
The finite datum and polynomial both factor, hence the
orthogonal-sum formula gives \eqref{gluing22-kernel-factorization}
with no additional scalar.
\Slink{New/OneLift/ComparisonOperator/OneExchange}{L185-L254}{The block match, full-rank support and kernel factorization}.

Sum this exchange over $U(I_{3m})$ against the coefficients
$a_{\chi'}$.  Lemma~\ref{gluing20-carrier} changes the
square kernel on $S$ in \eqref{gluing22-kernel-factorization}
to $\phi^\circ$.  The class sum is finite and the product
kernel is integrable, so this interchange is legitimate.

Pullback along \(\pi_\vartheta\) preserves the finite Schwartz
function, so integration of the second factor of
\eqref{gluing22-kernel-factorization} against \(\phi^\circ\) gives
\(\mathcal F_i\) itself. Thus the double class sum multiplied by
\begin{equation}
 c_\vartheta=\gamma_3(\chi'\,\mathrm{carrierChar}(j))\,\gamma_{12}(\chi')
 \label{eq:local-g20-46}
\end{equation}
equals \(\mathcal F_i\). Both exchange scalars were chosen before
the constant rows and the finite datum, so they are independent of \(i\).
\Slink{New/OneLift/ComparisonOperator/OneExchange}{L309-L353}{The integral of the translated datum and its trivial-character hypothesis};
\Slink{New/OneLift/ComparisonOperator/ExchangeData}{L267-L285}{The carrier character and its trivial tame part}.

We check the exact identity
$\Xi_{\vartheta,i}=c''$ times this double sum, with no
unrecorded level index.
With \(w=w_s\) from Lemma~\ref{gluing20-lattice}, an invertible
\(A\) satisfying \(w\pi_\vartheta(A)=w\) also satisfies
\(s\pi_\vartheta(A)=s\), since \(s\) consists of the first rows of
\(w_s\). Hence \(P_{U,\vartheta}(Ax)=P_{U,\vartheta}(x)\).

Let $H$ be the subgroup of such $A$ which also fix the
unmarked columns, and let $\Phi_0$ be $\Phi_U$
restricted to $x''\in H$.  On this support the block
determinant identity and the just-proved left invariance
give
\[
 \Phi_0(x)=
 \operatorname{columnDatum}_{\chi',w}(x''_{\rm marked})\,
 \mathbf1_{\{x''_{\rm unmarked}=I_{\rm unmarked}\}}\,
 P_{U,\vartheta}(x').
\]
The datum translation associated with a finite integral
group element is the \emph{twisted} translation
\[
 (\tau_A\Phi_0)(x)=\chi'(\det A)\Phi_0(A^{-1}x),
 \qquad
 \Phi_U=\sum_{A H\in\mathrm{GL}_{n_+}(R_\vartheta)/H}
                         \tau_A\Phi_0.
\]
For invertible $x''$, exactly one coset contributes; its
factor $\chi'(\det A)$ cancels the inverse determinant
introduced by $A^{-1}x''$.  For noninvertible $x''$ all
terms vanish.  The same finite character occurs in the
theta transformation law, so the theta kernels in this
sum are precisely the right translates at full level.
The real polynomial is invariant under the definite
receiver with its prescribed Weil weight, as checked in
\eqref{eq:local-g20-37}; this gives rational left invariance of each
finite-point kernel.  The tower formula for class sums
therefore converts the full-level sum of these translates
into the class sum at the row-fixing level.  The coset
count cancels the level index with the original
$|\operatorname{Aut}|^{-1}$ weights.
\Slink{New/OneLift/ComparisonOperator/OneExchange}{L355-L372}{The class-sum tower};
\Slink{New/OneLift/ComparisonOperator/OneExchange}{L482-L566}{The twisted coset decomposition}.

Expanding the stacked
determinants by the complementary coordinates of
Lemma~\ref{gluing20-coordinates} and factoring the kernels
over the three orthogonal blocks gives exactly
the series in Theorem~\ref{gluing20-first-factor}.
These are finite coordinate and class sums, so the
factorization does not require an interchange of
conditionally convergent series.

Finally the three denominator characters in \eqref{eq:local-g20-34} and
\eqref{eq:local-g20-42} are, respectively,
\begin{equation}
 \begin{split}
 (\chi'\,\mathrm{carrierChar}(j))^{-1}\upsilon^{3m+z_*}
     &=(\nu_*\vartheta)^{-1},\\
 (\chi')^{-1}\upsilon^m&=(\nu_+\vartheta)^{-1},\\
 \chi'\upsilon^{m/2}&=(\nu_-\vartheta^{-1})^{-1},
 \end{split}
 \label{eq:local-g20-47}
\end{equation}
where
$\nu_*=\mu_j^0\upsilon^{\,j+(t-11m-1)/2}$,
$\nu_+=\upsilon^{-m}\chi_M^j$,
$\nu_-=\upsilon^{-m/2}\chi_M^{-j}$.
Their endpoints are $z_*,m,m/2$.  Multiplication gives
exactly $\mathrm{heckeValueProd}(j,\vartheta)$, including
the conductor factors $q^{z_*^2+m^2+(m/2)^2}$.
Thus $C_j=C_3C_{12}$ and \eqref{eq:local-g20-44} follows.
Strict positivity of the denominator is the nonvanishing
clause of the explicit matching lemma, applied three
times.  This proves the two stated identities and
the nonnegativity of $C_j$ without a nonvanishing assumption
on the compact-projection coefficient.
\proofcode{, comparison}{Lean sums a matrix character over
\(\mathrm{GL}_{3m}(R)\) to obtain a right-invariant datum. Each \(P_U\)
is already invariant, and \eqref{eq:local-g20-46} gives the scalar for
this family.
\rangeref{New/OneLift/ComparisonOperator/OneExchange}{L185-L254}{OneExchange},
\rangeref{New/OneLift/ComparisonOperator/OneExchange}{L309-L353}{OneExchange},
\rangeref{New/OneLift/ComparisonOperator/ThreeExchanges}{L525-L933}{ThreeExchanges}}
\end{proof}

\subsection{Vanishing of periods of false lifts}
\label{false20-section}

For the descent pair, the finite hyperplane sums annihilating the
projector and the vanishing of the descent imply a vanishing theorem
for block periods. We use it both for the comparison operator and for
the test form on four blocks.

Let $O=(W,I_n)$ be such a pair, with $\dim W=r>0$.  Let $A$ be its
chosen and twist places, one from each conjugate pair, and write
$\Sigma=A\cup\overline A$ and $T=\Sigma^c$.
Write $a=O.\mathrm{charW}$ for the splitting character on $W$,
$\chi_v=O.\mathrm{tamePart}(v)$ for the prescribed tame character at
$v$, and $\upsilon$ for the character contributed by a hyperbolic
plane.
The notation
\[
 \mathcal D(S,c;Y)=0
\]
means that
\begin{equation}
 \int_{[U(I_n)]}\theta^{c,1}_{S,I_n}[\phi](g,h)Y(h)\,dh=0
 \quad\text{for every $g$ and every $\phi$ vacuum at $T$.}
 \label{eq:local-f20-1}
\end{equation}
The measures and the vacuum have the theta-lift normalizations.

\subsection{The finite annihilators and the bottom of the tower}

\begin{checkpointlemma}[Hyperplane sums annihilating the projector]
\label{false20-hyperplanes}
For a nonzero row $\lambda\in(k^r)^*$ put
\begin{equation}
 H_\lambda=\{1+v\lambda\in\mathrm{GL}_r(k):v\in k^r\},
 \qquad
 A_{\chi,\lambda}=\sum_{h\in H_\lambda}\chi(\det h)^{-1}h.
 \label{eq:local-f20-2}
\end{equation}
If $c$ is a squarefree label and the name $x_\chi$ of $\chi$ is not a
root of $c$, then $A_{\chi,\lambda}e_c=0$ in the finite group
algebra.  Consequently the original projector $e_0$ is annihilated
by each such sum at a chosen place, for the residue characters of
the chain.  The same conclusion holds in rank one for $e_{X-1}$
whenever $\chi\ne1$.
\end{checkpointlemma}

\begin{proof}
In a basis with first coordinate $\lambda$, the group $H_\lambda$
is the semidirect product $k^{r-1}\rtimes k^\times$, consisting of
the matrices
\[
       \begin{pmatrix}b&0\\u&I_{r-1}\end{pmatrix}.
\]
Thus $|H_\lambda|^{-1}A_{\chi,\lambda}$ is the orthogonal
projection onto its character $\chi\circ\det$.  Its image on a
representation is the $\chi$ part of the $\mathrm{GL}_1$ factor
in the Jacquet module for the parabolic of type $(1,r-1)$.
By Lemma~\ref{green15-finite-identification}, the representation
with label $c=\prod_iP_i$ is induced from the distinct cuspidal
representations belonging to the $P_i$.
The finite Mackey calculation in Lemma~\ref{mixed16-compact}
also computes this Jacquet module: a cuspidal block of degree
greater than one cannot split off a one-dimensional part, since
its proper Jacquet modules vanish.  A block of degree one
contributes $\chi$ precisely when $P_i=X-x_\chi$.
Hence the stated character space is zero. Since $e_c$ is central,
this proves the identity in the group algebra.

The labels allowed in $e_0$ have no root $x$ with $x^{q_2}=1$,
where $q_2=(q_0d)^{s+6}$.
The chosen characters have order dividing $q_2$; so do the
characters after the prescribed twists.  The perfect character-name
pairing gives $x_\chi^{q_2}=1$.  The group-algebra identity just proved applies
to every summand of $e_0$ and to every tuple of hyperplane sums
having at least one nonzero row.  A zero row contributes the
identity operator.
In rank one $e_{X-1}=|k^\times|^{-1}\sum_{h\in k^\times}h$,
and the assertion is the nontrivial multiplicative-character sum.
These are exactly the annihilators in
\Slink{New/OneLift/FalseLifts/BottomOfTower}{L1267-L1374}{the block action}
and
\Slink{New/UpperBound/Objects/LabelsAndIndexTypes}{L402-L424}{the original label restriction}.
\proofcode{}{\rangeref{New/OneLift/FalseLifts/BottomOfTower}{L1267-L1374}{BottomOfTower},
\rangeref{New/UpperBound/Objects/LabelsAndIndexTypes}{L402-L424}{LabelsAndIndexTypes}}
\end{proof}

\begin{checkpointlemma}[All data at the bottom of the tower]
\label{false20-bottom}
Let $l_0$ be the archimedean parameter on $W$ and assume
$O.\mathrm{FitsParams}(l_0)$. Explicitly, write $r_+,r_-$ for the
signature of $W$. At each infinite place $\tau$, the parameter $l_0$
and the target parameter obey the theta block rule with weights $r_-$
and $\lfloor n/2\rfloor+O.\mathrm{weight}(\tau)$, where
$O.\mathrm{weight}$ is the weight of the prescribed unitary character.
Within each sign $\varepsilon$, the prescribed number of a basis
index $c$ equals the number of indices $c'$ of that sign with
$\varepsilon l_{0,\tau}(c')>\varepsilon l_{0,\tau}(c)$.
The positive and negative column counts vanish at heights greater
than $r_+$ and $r_-$, respectively. Assume also $\chi_v\ne1$ at
the twist places. Let $\Xi$ be an algebraic form of the prescribed
target weight and level.  Suppose its normalized descent to $W$ is zero and that
all the chosen hyperplane sums in Lemma~\ref{false20-hyperplanes}
kill it.  For the highest vector $\zeta_0$ of the target Weyl module,
put
\[
 Y_0(h)=\overline{\operatorname{algCoeff}_{\zeta_0}(\Xi)(h)}.
\]
Then $\mathcal D(W,a;Y_0)=0$.
\end{checkpointlemma}

\begin{proof}
Fix the finite block datum $\Psi_{\rm bl}$.
The normalized descent is a nonzero scalar times the conjugate
of the descent by its specified joint harmonic.  Hence the latter
descent is zero.  We now use the classical compact-target Howe
duality theorem in its module form, in addition to the
joint-harmonic occurrence and type identification used in
\eqref{theta-first-arch}.
In the oscillator representation, the isotypic component for a
fixed irreducible representation of the compact target is its
tensor product with the corresponding irreducible source module;
the highest-target-weight line in the joint harmonics is a nonzero
cyclic vector for that source module.  For the present sufficiently
separated parameters this is the same source discrete-series
module that occurs in the normalized descent.

Integrating against
$Y_0$ first projects any polynomial Fock vector onto this fixed
target matrix-coefficient component.  All other target components
give zero by compact-group orthogonality.  The surviving polynomial
component is a finite sum of source enveloping-algebra operators
applied to the specified joint harmonic: its Harish--Chandra
module is irreducible, so a nonzero cyclic submodule is the whole
module.  The descent intertwines these operators with
right-invariant differentiation on the source.  Differentiation
under the integral is justified because the target quotient is
compact and the kernel is smooth.  The descent of every such
component is consequently zero.  Equivalently it is a real
convolution of the original harmonic descent.  This is the
cyclic-module consequence of compact Howe duality; it does not
follow merely from the existence of an unspecified nonzero local
lift.  We invoke that classical theorem explicitly:
R.~Howe, \emph{Remarks on classical invariant theory},
Trans.~Amer.~Math.~Soc.~\textbf{313} (1989), 539--570,
\href{https://doi.org/10.1090/S0002-9947-1989-0986027-X}
{doi:10.1090/S0002-9947-1989-0986027-X}, \S5(a) on compact
dual pairs and its highest-weight realization.
The Li--Ichino correspondence stated earlier identifies the
specified source type and its nonzero joint harmonic within
this module.  We have proved vanishing for
$v_P\otimes\Psi_{\rm bl}$ for every polynomial $P$.
The exact correspondence of conventions is recorded in
\Slink{New/OneLift/FalseLifts/PeriodsOfFalseLifts}{L79-L115}{the polynomial block descent}.

Fix now $P$ and a source point $g$.  The value of the descent is a
linear functional $B(\Psi,\Xi)$ of the finite datum, conjugate-linear
in $\Xi$.  The datum is unrestricted at $A$, with the vacuum at
its complement in the split polarization.  At a chosen place the
original block function is the indicator of
$X\equiv\binom{I_r}{0}$; at a twist place it is
$\chi_v(\det X')$ on integral matrices, extended by zero when
the top $r$ by $r$ block $X'$ is singular modulo $v$.

For a local matrix $z=\binom{z'}{z''}$ call its block ratio good
if $z'$ is invertible over the local field and $z''(z')^{-1}$ is
integral, with reduction zero at a chosen place.  There are two
cases for a point $z$ in the finite product of matrix spaces.

If all its block ratios are good, choose a source element $A_0$
supported at $A$ with local component $(z')^{-1}$, and put
\[
              \Psi_0(X)=\Psi_{\rm bl}(XA_0).
\]
Then $\Psi_0(z)=1$.  For a sufficiently small scalar lattice ball
$C=z+t\operatorname{Mat}(\mathcal O_A)$ the function $\Psi_0$
is identically one on $C$.  Average $\mathbf1_C$ under the
original target level, with its prescribed character twist.
The orbit is finite: an open congruence subgroup fixes both the
ball and that character.  Its mean $\Psi_1$ has
\[
        B(\Psi_1,\Xi)=B(\mathbf1_C,\Xi).
\]
It transforms as $\Psi_0$, and its support is contained in the
support of $\Psi_0$.  This support is a single level orbit.
Indeed, for $u=XA_0$ in it, the integral matrix
\[
       \begin{pmatrix}u'&0\\u''&I_{n-r}\end{pmatrix}
       \quad\text{has determinant }\det u'
\]
completes the columns of $u$.  At a chosen place its first block
is $I_r$ and its lower first block is zero modulo $v$; at a twist
place its first block is invertible and its other blocks meet the
triangular level condition.  These matrices, and their
products, carry any two points of the support to one another.
The character transformation law therefore gives
$\Psi_1=c\Psi_0$.  Source equivariance makes
$B(\Psi_0,\Xi)=0$, from the block-datum vanishing just proved.
Thus $B(\mathbf1_C,\Xi)=0$ in the good case.

If a block ratio is bad at $v$, there is an integral row
$\ell=(\lambda,\lambda')$ with
\begin{equation}
       \ell z=0,\qquad \overline\lambda\ne0,
       \qquad\overline{\lambda'}=0
                  \text{ if $v$ is a twist place}.             \label{eq:local-f20-3}
\end{equation}
To construct it when $z'$ is singular, take a nonzero left-null
row of $z'$ and append zeros.  Divide by an entry of largest
absolute value.  If $z'$ is invertible, take a row
$((z''(z')^{-1})_{i,*},-e_i)$ and again divide by its largest
first-block entry.  Failure of the good condition makes that
entry have absolute value at least one at a chosen place and
strictly greater than one at a twist place.  This proves all
parts of \eqref{eq:local-f20-3}.

For every $h=I+v_0\overline\lambda\in H_{\overline\lambda}$,
lift $v_0$ integrally and form the row shear
\begin{equation}
                  U_h=I_n+\binom{v_0}{0}\ell .                \label{eq:local-f20-4}
\end{equation}
Its determinant is a unit reducing to $\det h$, it fixes $z$,
and it preserves every scalar lattice ball about $z$.
At the split pair it defines an integral unitary element, identity
at the other places.  The transformation law at the prescribed level on
$\Xi$ identifies its action with
$\chi_v(\det h)^{-1}\rho_v(h)$ at a chosen place and with
$\chi_v(\det h)^{-1}$ at a twist place.  The condition on
$\lambda'$ in \eqref{eq:local-f20-3} is precisely what gives the required
triangular reduction in the twist case.
The sum of these actions is zero: use the chosen hyperplane
hypothesis, or the nontrivial character sum over $H_{\overline\lambda}$
whose determinant surjects onto $k_v^\times$.
On the other hand equivariance and \eqref{eq:local-f20-4} show that every summand
pairs with $\mathbf1_C$ exactly as $\Xi$ does.  Consequently
$|H_{\overline\lambda}|B(\mathbf1_C,\Xi)=0$.
This proves vanishing for every sufficiently small ball in both
cases, including balls centered on singular matrices.

For completeness, one can take the nested scalar balls with radii
$i!\mathcal O_A$.  Their radii tend to zero at each place of the
finite set $A$.  A locally constant compactly supported $\Psi$
is a finite linear combination of sufficiently small disjoint
balls: cover its support by balls on which both local constancy
and the preceding vanishing hold, take a finite subcover, and
refine to a common radius.  Hence $B(\Psi,\Xi)=0$ for all such
$\Psi$.  Polynomial Fock vectors and these finite data span a
dense subspace of the allowed Schwartz space.  At each fixed
source point the descent is a continuous functional of the
Schwartz datum, again because the target quotient is compact.
It therefore vanishes for every datum in \eqref{eq:local-f20-1}.
The local dichotomy and the finite averaging just proved match
\Slink{New/OneLift/FalseLifts/BottomOfTower}{L266-L385}{annihilating rows},
\Slink{New/OneLift/FalseLifts/BottomOfTower}{L1226-L1265}{the good-ratio average},
and
\Slink{New/OneLift/FalseLifts/BottomOfTower}{L1376-L1490}{the bad-ratio argument and density}.
\proofcode{}{\rangeref{New/OneLift/FalseLifts/PeriodsOfFalseLifts}{L79-L115}{PeriodsOfFalseLifts},
\rangeref{New/OneLift/FalseLifts/BottomOfTower}{L266-L385}{BottomOfTower},
\rangeref{New/OneLift/FalseLifts/BottomOfTower}{L1376-L1490}{BottomOfTower}}
\end{proof}

\subsection{The bounded tower and its small Hecke roots}

\begin{checkpointlemma}[Vanishing at a small root of the Hecke polynomial]
\label{false20-small-root}
Let $F$ be bounded and spherical at a split place of residue
cardinality $q$ on a unitary group of rank $M$.  With the original
unnormalized polynomial
\[
       P_M(Z)=\sum_{i=0}^M(-Z)^i q^{i(i-1)/2}T_i,
\]
if $P_M(Z)F=0$ and $q^{M+1}|Z|\le1$, then $F=0$.
\end{checkpointlemma}

\begin{proof}
The operator is a sum over the subspaces $U\subset k^M$.
The zero subspace contributes a single translation with coefficient
one, and the sum of the absolute values of all coefficients is
\begin{equation}
 \prod_{i=0}^{M-1}(1+q^i|Z|)
 \le \exp\left(|Z|\sum_{i=0}^{M-1}q^i\right)
 \le e^{1/2}<2.                                               \label{eq:local-f20-5}
\end{equation}
The equality is the finite $q$-binomial identity; the last bound
uses $\sum_{i<M}q^i\le q^M$ and $q\ge2$.
Move the coefficient-one term to the other side and take the
supremum norm.  The remaining total weight is strictly less than
one, so $\|F\|_\infty\le c\|F\|_\infty$ with $c<1$.
Consequently $F=0$.
\proofcode{}{\rangeref{New/OneLift/FalseLifts/HyperbolicPlaneStep}{L64}{HyperbolicPlaneStep}}
\end{proof}

\begin{checkpointlemma}[Boundedness after removal of one plane]
\label{false20-bounded}
Let $V$ be definite, let $W'=W\oplus\mathbb H$, and suppose
$\mathcal D(W,a;Y)=0$, where $Y$ is a continuous automorphic
function on $U(V)$.  For every polynomial Fock vector times a
finite Schwartz datum equal to the vacuum at $T$, the descent to $W'$ with
character $a\upsilon$ is bounded on $U(W')(\mathbb A)$.
\end{checkpointlemma}

\begin{proof}
Choose the standard adapted hyperbolic splitting and denote by
$\theta_0$ the zero-term functional along its isotropic line.
The zero term contributes zero to the descent for every source
point.  Indeed an Iwasawa decomposition relative to the line
expresses its slice at zero as a nonzero scalar times a Weil
translate of a datum on $\operatorname{Hom}(W,V)$.  The unipotent
part acts trivially on this slice, the Levi part gives the stated
lower-rank action and scalar, and the compact part preserves the
vacuum at $T$.  Thus \eqref{eq:local-f20-1} applies to the slice.  The chosen
splitting is integral at the finite places, so no new exceptional
place is introduced here.

Put $\ell=\theta-\theta_0$ and let $H\ge1$ be the usual height
of the moved source lattice.  The polynomial-growth estimate
preceding \eqref{theta-top39-short-period}, applied also to
derivatives, bounds this distribution by
$CH^a p_M$ for a fixed Schwartz seminorm.  For $\theta_0$ the
same bound follows by its expression as a compact adelic
translation mean of $\theta$.  Since $V$ is definite, a compact
set of representatives for $[U(V)]$ supplies all the target
constants uniformly.

If $H>2$, choose a nonzero rational lattice vector of length at
most $2/H$.  It is isotropic: its Hermitian norm is integral at
every finite place and is smaller than one at every infinite
embedding, so its field norm must be zero.  Rational Witt
extension carries it to the chosen vector $k$ of the hyperbolic
plane.  After this rational translation of the source, $k$ is
still integral in the moved lattice and has length at most $2/H$.
Choose a rational basis $d_i$ of the target lying in its moved
lattice with bounded infinite lengths.  Such bases are uniform
on the compact set of target representatives, by clearing
denominators on finitely many compact neighborhoods.

The maps $d_i\langle k,\cdot\rangle$ span an isotropic rational
subspace and have moved lengths $O(H^{-1})$.
The functional $\ell$ is invariant under their rational
Heisenberg translations.  Its adelic translation mean is zero:
the mean of $\theta$ is precisely $\theta_0$, and averaging
$\theta_0$ again leaves it unchanged.  This supplies the
zero-mean hypothesis in \eqref{theta-top39-short-period}
without a full-rank restriction on the finite datum.
That estimate therefore bounds the kernel difference by
\[
        C_L H^a(H^{-1})^L p_{M+L+d+2}(\phi_\infty).
\]
Choose $L>a$.  For $H\le2$ the original polynomial bound gives
the same uniform conclusion.  The rational translation may
depend on the source point; the full theta descent is unchanged
by it, and the zero term has zero descent at that point.
Finally $Y$ is bounded on the compact target quotient, so
integrating this kernel difference proves boundedness of the
descent.  For the zero-mean estimate see
\Slink{New/OneLift/FalseLifts/HyperbolicPlaneStep}{L190-L380}{the bounded hyperbolic step}.
\proofcode{}{\rangeref{New/OneLift/FalseLifts/HyperbolicPlaneStep}{L190-L380}{HyperbolicPlaneStep}}
\end{proof}

\begin{checkpointtheorem}[Vanishing of descents in the hyperbolic tower]
\label{false20-tower}
Under the hypotheses of Lemma~\ref{false20-bottom}, suppose also
that $\Xi$ is killed by the original Hecke polynomial at a split
place $w\notin\Sigma$ and its prescribed lift root $X_*$, where
\[
          |X_*|=q^{1-n+r/2},\qquad q=\#k_w.
\]
If $2r+2N+3<n$, then for every vector $\zeta$ in the target
Weyl module and every $0\le j\le N$,
\begin{equation}
 \mathcal D\left(W\oplus\mathbb H^j,
       a\upsilon^j;
       \overline{\operatorname{algCoeff}_\zeta(\Xi)}\right)=0.
 \label{eq:local-f20-6}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
First take $\zeta=\zeta_0$.  This conjugate coefficient is spherical
at $w$ and is killed by $P_n(X)$ with $X=\overline{X_*}$:
conjugation changes both the coefficient and the Hecke parameter.
The base case is Lemma~\ref{false20-bottom}.
For the step from $j-1$ to $j\ge1$, put
\[
        M=r+2j,\quad k=n-M,\quad \chi=a\upsilon^j,
        \alpha=\chi.\mathrm{frobValue}_M(\overline w),\quad
        \beta=1.\mathrm{frobValue}_n(\overline w).
\]
Here $\chi.\mathrm{frobValue}_M(\bar w)$ is the value at a
uniformizer of the rank-$M$ character $\chi.\mathrm{spaceChar}(M)$,
multiplied by $q^{M/2}$. The same normalization in rank $n$ defines
$\beta$. The rank hypothesis gives $k>0$, and the splitting characters
are unramified at $w$.  The theta Hecke-transfer identity, obtained
by the same subspace enumeration and $q$-binomial calculation
as \eqref{local20-hecke-polynomial}, gives for the new descent
$F$ the exact equation
\begin{equation}
       \prod_{i=0}^{k-1}(1-q^i\alpha X)\;P_M(X')F=0,
       \qquad X'=q^k\frac{\alpha}{\beta}X.                    \label{eq:local-f20-7}
\end{equation}
The scalar $\beta$ must be retained: with the original Frobenius
convention $|\alpha|=q^{M/2}$ and $|\beta|=q^{n/2}$, so
$|X'|=q^{k/2}|X|$.
The first factor in \eqref{eq:local-f20-7} is nonzero, because
\[
       q^k|\alpha X|=q^{1-j}\le1,
\]
and each index $i$ in the product is strictly smaller than $k$.
The root for the remaining polynomial satisfies
\begin{equation}
       q^{M+1}|X'|=q^{r+j+2-n/2}\le1.                         \label{eq:local-f20-8}
\end{equation}
Indeed the integer inequality $2r+2N+3<n$ gives
$n\ge2r+2N+4$.  Lemma~\ref{false20-bounded} bounds $F$ for
every polynomial finite datum, and Lemma~\ref{false20-small-root}
kills it.  Density and continuity at each source point extend
the vanishing to every allowed Schwartz datum.  This completes
the induction without a growth assumption on an arbitrary
putative lift.

Finally real translates of the highest vector span the target
irreducible Weyl module.  The conjugate coefficient at a
translated highest vector is the corresponding real right
translate of $Y_0$.  Move that translate to the theta datum in
the descent integral.  A real translate preserves the vacuum
condition at $T$, so the same vanishing holds for the span and
therefore for every $\zeta$.
The exact scalar and the two separate root inequalities are
those in
\Slink{New/OneLift/FalseLifts/HyperbolicPlaneStep}{L389-L479}{the Hecke step and its induction};
the last highest-vector argument is at
\Slink{New/OneLift/FalseLifts/PeriodsOfFalseLifts}{L147-L188}{the coefficient span}.
\proofcode{}{\rangeref{New/OneLift/FalseLifts/HyperbolicPlaneStep}{L389-L479}{HyperbolicPlaneStep},
\rangeref{New/OneLift/FalseLifts/PeriodsOfFalseLifts}{L147-L188}{PeriodsOfFalseLifts}}
\end{proof}

\subsection{Block periods from hyperbolic descents}

\begin{checkpointlemma}[Integral extension of a Hermitian frame]
\label{false20-integral-witt}
Over the integers at any finite place of $E^+$, every unimodular
Hermitian lattice for $E/E^+$ has an orthonormal basis.
In a standard unimodular lattice, an isometry between two direct
summands extends to an integral unitary automorphism, even if the
restrictions of the form to the summands are degenerate.
In particular, an adelic orthonormal frame $x$ in $I_n$,
integral at all finite places, has the form $h^{-1}o_1$ with
$h\in U(n)(F_\infty)K_0$ and $o_1=\binom{I_N}{0}$.
\end{checkpointlemma}

\begin{proof}
Let $R$ be the quadratic integer algebra at the finite place.
By Lemma~\ref{field15-etale-basis}, $R$ is an unramified quadratic
integer ring or a split product of two integer rings. In the former
case a unimodular Hermitian lattice is determined by its rank
\cite[p.~433, inert case]{wallhermitian}. In the latter case its two
free modules are in perfect duality, so dual bases give the assertion.

The ring $R$ is semiperfect. Choose $t\in R$ with $t+\bar t=1$.
In the unramified case lift a residue element of trace one and
divide by its unit trace. In the split case take $t=(1,0)$.
For the ambient Hermitian form $h_0$ use the quadratic form
represented by the sesquilinear form $\beta=t h_0$. Its associated
Hermitian form $\beta+\beta^*=h_0$ is unimodular. An isometry
between the two summands preserves $\beta$, so First's extension
theorem extends it to the whole quadratic space
\cite[Corollary~4.9]{firstwitt}. The extension preserves $h_0$.

For $x^*x=I_N$, the left inverse $x^*$ makes the columns a direct
summand. Apply the extension to the map carrying $x$ to $o_1$.
The finite integral completions belong to $K_0$ and ordinary
orthonormal completion gives the components at infinity.
\proofcode{, comparison}{Lean constructs the integral unitary matrix
from left inverses and the Gram identity. Here First's theorem extends
the isometry directly.
\rangeref{Lib/Adelic/Witt/WittTheorem}{L503-L545}{WittTheorem}}
\end{proof}

\begin{checkpointlemma}[Hyperbolic descents determine the block period]
\label{false20-descent-period}
Let $Y$ be a continuous automorphic function on the definite
group $U(I_n)$, right invariant under $K_0$ supported at $T$.
Suppose
$\mathcal D(\mathbb H^N,\upsilon^N;Y)=0$.
For $n=N+l$ and every $h_1\in U(I_N)(\mathbb A)$,
\begin{equation}
          \int_{[U(I_l)]}Y(\operatorname{diag}(h_1,h_2))\,dh_2=0.
          \label{eq:local-f20-9}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Let $g_0=\operatorname{diag}(h_1,1)$ and, on the full group, put
\begin{equation}
 x(g)=(g_0^{-1}g)^{-1}o_1,
 \qquad
 I(g)=\int_{[U(I_l)]}
       Y(\operatorname{diag}(h_1,h_2)g_0^{-1}g)\,dh_2.
 \label{eq:local-f20-10}
\end{equation}
Both are invariant under the left action of the second block.
Let $\alpha_0$ be the original scale idele and $\delta$ its
inverse-different normalization.  Put
\begin{equation}
 \rho(x)=|\mathrm{vac}(\alpha_0x)|^2,\qquad
 \psi_u(x)=\psi\left(\delta\sum_{i,j}u_{ij}
                         ((1-e_T)x)_{ij}\right).
 \label{eq:local-f20-11}
\end{equation}
Here $e_T$ is the idempotent on the finite places $T$ and their
conjugates, zero at infinity.  The weight $\rho$ is nonnegative;
it is nonzero precisely on frames integral at the finite places,
and is strictly positive at $o_1$.

Take the nondegenerate Gram-$I_N$ Fourier coefficient of the
vanishing descent to $\mathbb H^N$.  In the mixed model its
terms are the rational frames of Gram $I_N$.
Rational Witt extension makes them a single orbit with
stabilizer $U(I_l)(E^+)$.  For each adelic $u$, choose the
Heisenberg translate of the vacuum in the isotropic direction
with translation supported away from $T$.  Its mixed-model
slice at $\alpha_0x$ is
\begin{equation}
                   c\,\psi_u(x)\rho(x),\qquad c\ne0.         \label{eq:local-f20-12}
\end{equation}
This formula follows by multiplying the slice of the vacuum by
its Heisenberg character.  The factors of $1/2$ in the
Heisenberg law cancel against the two conjugate cross terms;
the result is exactly $\delta$ in \eqref{eq:local-f20-11}.
The Levi element attached to $\alpha_0h_1$ contributes another
nonzero scalar, the product of its character value and its
positive determinant modulus.  Thus there is no possibly zero
scalar being divided out in this Fourier coefficient.

Unfolding that coefficient and then integrating first over
$[U(I_l)]$ gives, for every $u$,
\begin{equation}
     \int_{U(I_l)(\mathbb A)\backslash U(I_n)(\mathbb A)}
          \psi_u(x(g))\rho(x(g))I(g)\,d\mu(g)=0,              \label{eq:local-f20-13}
\end{equation}
and the displayed integrand is absolutely integrable.  To
justify unfolding, before orbit grouping take the sum of the
absolute values of the mixed-model slices.  At a fixed finite
datum their finite support restricts the rational frames to a
fractional lattice; their archimedean Schwartz decay gives an
absolutely summable majorant.  The source point in this Fourier
coefficient is fixed and the target quotient is compact, so
the same majorant works on finitely many compact target
representatives.  The extra Fourier and Heisenberg phases have
modulus one.  This proves both Fubini steps, and the integrability
assertion in \eqref{eq:local-f20-13}, before applying cancellation.

We next show that on the support of $\rho(x(g))$ the conjugate
of $I(g)$ is a continuous function of the family
$u\mapsto\psi_u(x(g))$.  It suffices first to work with
$h=g_0^{-1}g\in K=U(n)(F_\infty)K_0$, a compact set.
If two such $h,h'$ have the same character family, nondegeneracy
of the adelic additive pairing says that their moved frames
agree away from $T$, including at infinity.
Let $k$ be the component at $T$ of $h^{-1}h'$.  It is integral,
fixes $Y$ on the right, and satisfies
\[
                  (hk)^{-1}o_1=(h')^{-1}o_1.
\]
Equal moved frames differ by left multiplication by the second
block, which leaves the block period invariant.  Hence the two
periods agree.  The continuous map from $K$ to its compact
character image is a quotient map, so the conjugate period
descends continuously to that image.  By
Lemma~\ref{false20-integral-witt}, every frame of nonzero weight
has a representative in $K$.  Equal-frame invariance extends
the same description to the whole support of $\rho$.

On this compact character image, coordinate characters contain
the constants, are closed under multiplication and conjugation,
and separate points.  Their linear span is therefore uniformly
dense by Stone--Weierstrass.  The case $u=0$ of the absolute
integrability assertion in \eqref{eq:local-f20-13} makes integration against
$\rho I\,d\mu$ a continuous functional on that space of
continuous functions.  Approximate the conjugate period by
linear combinations of these characters in \eqref{eq:local-f20-13}.  We obtain
\[
                      \int\rho(x(g))|I(g)|^2\,d\mu(g)=0.
\]
The integrand is continuous, nonnegative, and invariant under
the second block.  The invariant quotient measure has full
support.  Thus it vanishes everywhere.  At $g=g_0$ the frame
is $o_1$, whose weight is nonzero, so $I(g_0)=0$, exactly
\eqref{eq:local-f20-9}.
This proves the Fourier-period step corresponding to
\Slink{Lib/Weil/Periods/DescentVanishing}{L641-L979}{the mixed slice and block-period argument}.
\proofcode{}{\rangeref{Lib/Weil/Periods/DescentVanishing}{L641-L979}{DescentVanishing}}
\end{proof}

\begin{checkpointtheorem}[Vanishing of theta periods of false lifts]
\label{false20-theta-period}
Assume the hypotheses of Theorem~\ref{false20-tower}, with
$n=N+l$ and $2r+2N+3<n$.  For every target Weyl vector $\zeta$,
every character $b$, every $g\in U(W)(\mathbb A)$ and
$h_1\in U(I_N)(\mathbb A)$, every finite $\gamma$ supported
at $\Sigma$, and every datum $\phi$ on
$\operatorname{Hom}(W,I_l)$ vacuum at $T$,
\begin{equation}
 \int_{[U(I_l)]}
  \overline{\theta_{W,I_l}^{a,b}[\phi](g,h_2)}\,
  \operatorname{algCoeff}_\zeta(\Xi)
       (\operatorname{diag}(h_1,h_2)\gamma)\,dh_2=0.
 \label{eq:local-f20-14}
\end{equation}
\end{checkpointtheorem}

\begin{proof}
Let $Y_1(h)=\overline{\operatorname{algCoeff}_\zeta(\Xi)(h\gamma)}$.
Theorem~\ref{false20-tower} still gives vanishing of all its
descents to $W\oplus\mathbb H^N$: move the finite translation
to the datum; it changes no component at $T$.

Choose a datum $\phi''$ on $\operatorname{Hom}(W,I_N)$,
vacuum at $T$, such that
\begin{equation}
                 c''=\theta_{W,I_N}^{a,b^{-1}}[\phi''](g,h_1)
                         \ne0.                              \label{eq:local-f20-15}
\end{equation}
To construct the datum, apply the finite
Weil action of the fixed point $(g,h_1)$ to the nonzero finite
vacuum.  In a rational Schr\"odinger polarization it is a
nonzero locally constant compactly supported function.  Finite
adelic approximation gives a rational point where it is nonzero.
All rational points in its finite support lie in a fixed
fractional lattice.  Choose a smooth archimedean bump supported
near the selected lattice point and missing the others, then
apply the inverse real Weil action to that bump.  The resulting
datum has the original finite vacuum and its theta value is one
nonzero summand.  Equivalently, real coherent translates of the
vacuum separate the nonzero Weil translate.  This proves
\eqref{eq:local-f20-15} without presupposing nonvanishing of a theta lift.

Set $\Phi=\phi''\boxtimes\phi$ and
\[
       \vartheta(h)=\theta_{W,I_n}^{a,1}[\Phi](g,h),
       \qquad Y_2(h)=\vartheta(h)Y_1(h).
\]
Products of theta kernels for an orthogonal sum of source
spaces show that every descent of $Y_2$ to $\mathbb H^N$
is a descent of $Y_1$ to $W\oplus\mathbb H^N$; it therefore
vanishes.  The source characters multiply to $a\upsilon^N$,
and the tensor product datum remains vacuum at $T$.
Also $Y_2$ is automorphic and right invariant under $K_0$
supported at $T$: the vacuum and the splitting character are
unramified there, $\Xi$ has that level, and $\gamma$ commutes
with that supported subgroup.
Lemma~\ref{false20-descent-period} therefore applies to $Y_2$.

Now split the target instead.  The same tensor-product identity,
with characters $b^{-1}$ and $b$ canceling, gives
\[
   \vartheta(\operatorname{diag}(h_1,h_2))
        =c''\theta_{W,I_l}^{a,b}[\phi](g,h_2).
\]
Divide the zero block period by the nonzero scalar $c''$ in
\eqref{eq:local-f20-15}, then conjugate the integral.  This is \eqref{eq:local-f20-14}.
The two different uses of kernel multiplication and the
character cancellation are precisely those at
\Slink{New/OneLift/FalseLifts/PeriodsOfFalseLifts}{L225-L312}{the absorption step}.
\proofcode{}{\rangeref{New/OneLift/FalseLifts/PeriodsOfFalseLifts}{L225-L312}{PeriodsOfFalseLifts}}
\end{proof}

\subsection{Class sums and the two applications}

\begin{checkpointcorollary}[Vanishing of the finite class-sum pairing]
\label{false20-class-sum}
Under Theorem~\ref{false20-theta-period}, let $\vartheta(h)$ be a
vector on the finite points of $U(I_l)$ whose coordinates, after
the real Weyl action, are multiples of conjugate theta kernels
with allowed data.  Let $C$ be a conjugate-linear map from its
Weyl module to that of $\Xi$, equivariant for the real second
block.  If a level $K$ fixes
\[
       f(h)=\langle C\vartheta(h),
                  \Xi(\operatorname{diag}(h_1,h)\gamma)\rangle,
\]
then $f$ is left rationally invariant and
$\operatorname{stdClassSum}_K f=0$.
\end{checkpointcorollary}

\begin{proof}
Expand $\vartheta$ in its Weyl basis.  Because $C$ is
conjugate-linear and the Gram form is conjugate-linear in its
first variable, the two conjugations cancel; the expansion is
a linear combination of the products in \eqref{eq:local-f20-14}, with the
original coordinate multiples.  Equivariance of $C$ makes this
combination independent of the real second-block coordinate.
Each summand is rationally invariant and has integral zero by
Theorem~\ref{false20-theta-period}.  The definite quotient is
compact, so the finite expansion is integrable.  The already
fixed quotient/class-sum normalization reads
\[
       \int_{[U(I_l)]}f(h_f)\,dh
            =\operatorname{stdLevelIndex}(K)^{-1}
                         \operatorname{stdClassSum}_K f.
\]
The level index is positive.  This proves the asserted class
sum with its stabilizer weights.  At a free principal level the
weights are one, giving the ordinary finite sum used in the
comparison map.  No replacement of that finite sum by a
probability average has been made.
\proofcode{, formal context}{\rangeref{New/OneLift/LiftVolumeHeight}{L729}{LiftVolumeHeight}}
\end{proof}

\begin{checkpointcorollary}[Orthogonality to false lifts in the two constructions]
\label{false20-applications}
The gluing vector $G_\vartheta u^\circ(y)$ is
orthogonal to every false lift.
The corresponding four-block test vector for a rank-one
descent also annihilates the original false space.
\end{checkpointcorollary}

\begin{proof}
A false lift lies in the range of $e_0$, in the kernel of the
Hecke polynomial at the prescribed lift root, and orthogonal to
the image of the lift on good forms.  The adjointness
\eqref{theta-first-adjoint}, with its nonzero scalar, identifies
the last condition with zero normalized descent.  If the source
has first been restricted by the good projector, use lift
equivariance and $e_0\Xi=\Xi$: pairing with an arbitrary lift
equals pairing with the lift of its good projection.  Hence the
same unrestricted normalized descent is zero.
Lemma~\ref{false20-hyperplanes} supplies the remaining finite
annihilators.  The prescribed twist characters are nontrivial,
and the parameters still satisfy the same block correspondence.

For gluing, freeze the choice of glued lattice and the first
target point.  Its fixed first Cartan factor defines exactly
the conjugate-linear equivariant map $C$ in
Corollary~\ref{false20-class-sum}; the second factor is the
coordinate theta kernel for $u^\circ(y)$.  The translating
point is supported at $\Sigma$.  The common principal level
$\pi_M^2$ fixes its datum, and its conjugate by that point
fixes $\Xi$, by the original lattice inclusions used to define
the gluing map.  Therefore each inner class sum in
$\langle G_\vartheta u^\circ(y),\Xi\rangle$ is zero.
Summing over the finite gluing choices proves orthogonality.
The precise rank check is
\begin{equation}
        n=6r,\quad N=r+9m+1,\qquad
        2r+2N+3<n\ \Longleftrightarrow\ 18m+5<2r.
 \label{eq:local-f20-16}
\end{equation}
This is among the original large-rank inequalities; it is not
replaced by the weaker assertion $N<n$.
The good-lift range $Z$ lies in the Hecke kernel and projector
range by the original lift equivariance.  The gluing vector
itself only needs the false orthogonality just proved.
For the four-block vector the source has rank one and the
first three blocks have ranks $12,4,4$.  Thus $N=20$, the
last block has rank $2z-20$, and the required strict inequality
is
\begin{equation}
                       45<2z.                               \label{eq:local-f20-17}
\end{equation}
It follows from the original $z>m\ge10000$.
The chosen projector is the product of $e_{X-1}$, and the
chosen characters are nontrivial, so the rank-one part of
Lemma~\ref{false20-hyperplanes} applies.  Freeze the first
three coordinates and apply Corollary~\ref{false20-class-sum}
to the last-block kernel with its original Cartan coefficient.
Its level and support conditions are the prescribed ones.
The resulting zero class sum is exactly its pairing with the
false lift.  This proves the needed four-block false
orthogonality, with the same coefficient vector and finite
lattice used in the height comparison.
\proofcode{, formal context}{\rangeref{New/OneLift/LiftVolumeHeight}{L729}{LiftVolumeHeight}}
\end{proof}

The vanishing of these periods gives the required orthogonality. The
lower bound for the height uses the nonzero pairing in
Theorem~\ref{sharp20-tested-pairing}.

\clearpage
\section{Sharp local coefficients and the global pairing}\label{full:sharp}
We select twelve theta columns whose coefficients attain the required
local valuation bound. A finite Fourier expansion realizes their
product as a period and supplies a common nonzero multiplier.

\label{twelve20-section}

Fix admissible data as in Proposition~\ref{prop:scales}, at a
sufficiently large scale.
Fix a prime \(p\) and an embedding \(\iota:\mathbb C\to\mathbb C_p\). Put \(R=\mathcal O_{\mathbb C_p}\), and normalize its valuation
\(v\) by \(v(p)=1\).
All theta series and the parameter \(y\) in this subsection belong
to the original normalized CM curve.  In particular \(y(0)=0\),
\(y'(0)=1\), \(\theta(0)=1\), and
\(\mathcal A=R[[y(z)]]\) is the derivative-stable ring already
constructed.  Put
\[
 \rho_p=
 \begin{cases}(p-1)^{-1},&p\text{ split},\\
 (p^2-1)^{-1},&p\text{ inert},\\
 (2p-2)^{-1},&p=d,\end{cases}
 \qquad \gamma_p=(p-1)^{-1}-\rho_p .
\]
For integral linear forms \(\mu_i(z)=\sum_{\tau\in\Phi}\mu_{i\tau}z_\tau\)
and multiplicities \(c_i\), define
\[
 \Theta(z)=\prod_i\theta(\mu_i(z))^{c_i},\qquad
 \mathcal A_\mu=R[[\,y(\mu_i(z)):i\,]].
\]
For \(n\ge1\), we write \(\operatorname{val}_n(\nu)\le r\) if there exist \(H_c\in\mathcal A_\mu\)
and multi-indices \(\alpha_c\), \(0\le c<n\), such that
\begin{equation}
 \sum_{c<n}\alpha_c=\nu,\qquad
 v\!\left(\prod_{c<n}[z^{\alpha_c}](H_c\Theta)\right)\le r.
 \label{twelve20-least-definition}
\end{equation}
Here \([z^\alpha]\) denotes coefficient extraction, and
\(v(\nu!)=\sum_\tau v(\nu_\tau!)\).

\begin{checkpointlemma}[The one-curve derivative rate is attained]
\label{twelve20-katz}
There is a single \(G\in\mathcal A\) such that
\[
                 v(G^{(n)}(0))=\gamma_p n \qquad(n\ge0).
\]
Every element of \(\mathcal A\) becomes an integral series in \(z\)
after \(z\mapsto\varpi z\), where \(v(\varpi)=\rho_p\).
\end{checkpointlemma}

\begin{proof}
Let \(L\) be the completion of \(K\) at the place induced by \(\iota\),
with ramification index \(e\) and residue cardinality \(q\).
The good model of Theorem~\ref{cm18-unit-discriminant} is defined over
a finite extension of \(L\): its coefficient \(a_1\) satisfies
\(j(a_1^4-64)=(a_1^4-48)^3\), and the CM invariant \(j\) is algebraic.
Enlarge the extension to define the CM action. In the parameter \(y\),
the formal group has logarithm \(z\), since \(y'(0)=1\) in the
additive uniformizing coordinate. The action extends coefficientwise
to \(\mathcal O_L\), with \(a\) acting by \(z\mapsto az\). At a split
prime the formal group is ordinary by Deuring's criterion
\cite[Ch.~13, \S4, Theorem~12]{langelliptic}.
At a nonsplit prime the proof of Lemma~\ref{jet20-cm-normal} shows
that the reduced uniformizer endomorphism has inseparable degree \(q\).
Thus the special fibre has height one as a formal \(\mathcal O_L\)-module
in all three cases.

Over the completed maximal unramified extension of the field of
definition, its special fibre is isomorphic to that of a Lubin--Tate
formal \(\mathcal O_L\)-module. In height one the universal deformation
ring is the completed maximal unramified extension of \(\mathcal O_L\),
with no parameters \cite[Propositions~1.7(1) and 4.2]{drinfeldformal}.
The two lifts are therefore integrally isomorphic. Extend the isomorphism
to \(R\) and denote its tangent by \(u\in R^\times\).
By Schneider and Teitelbaum \cite[Appendix, Theorem~(a),(c)]{schneiderteitelbaum},
there is an integral character into \(\widehat{\mathbb G}_m\) whose tangent
\(\Omega\) has valuation
\[
 v(\Omega)=\frac{1}{p-1}-\frac{1}{e(q-1)}=\gamma_p.
\]
Taking formal logarithms of the composite gives
\(G(z)=\exp(\Omega u z)\in1+yR[[y]]\). Its \(n\)-th derivative at
zero is \((\Omega u)^n\).

At nonsplit primes the proof of Lemma~\ref{jet20-cm-normal} gives an
integral parameter \(T\) with \(T(\varpi z)/\varpi\in R[[z]]\) at
the stated valuation. This gives the assertion for \(R[[T]]=\mathcal A\).
At split primes \(\Omega u\) is a unit, so \(G-1\) is itself an
integral parameter. The coefficient of \(z^n\) in \(G(\varpi z)\)
is integral since \(v(n!)\le n/(p-1)\). In either argument replacing
\(\varpi\) by a unit multiple preserves integrality.
\proofcode{, comparison}{Lean obtains a witness for each order by
submultiplicativity in
\rangeref{New/Derivatives/Sharpness/OneCurve}{L172-L354}{OneCurve}.
The Lubin--Tate character gives all orders at once}
\end{proof}

\begin{checkpointlemma}[Cancellation of theta factors]
\label{twelve20-six}
Let \(s_p=1,2,3\) according as \(p\) is split, inert or ramified in \(K\).
If some \(\mu_{i_0}\) has all its coefficients units, then
\[
             \operatorname{val}_{s_p}(\nu)
                       \le\gamma_p|\nu|-v(\nu!)
                           \qquad(\nu\in\mathbb N^\Phi).
 \tag{U}
\]
At a split prime the least valuation is exactly \(-v(\nu!)\).
If every \(sz_\tau\), for one unit \(s\), is an integral
linear combination of the forms \(\mu_i\), then
\[
                      \operatorname{val}_1(\nu)\le0.
 \tag{R}
\]
An integral linear substitution among copies of each variable
preserves the summed multidegree. The valuation of a resulting
coefficient is at least the least valuation of its summands before
substitution.  Inequalities
for \(n,\nu\) and \(n',\nu'\) may be added to give one for
\(n+n',\nu+\nu'\).
\end{checkpointlemma}

\begin{proof}
For \(a\in\mathcal O_K\otimes\mathbb Z_p\), denote its component
under \(\iota\) by \(a_v\) and its quadratic norm by \(N(a)\).
With \(g=-\log\theta\), Lemma~\ref{cm18-isogeny-factor} gives
\[
          \exp\{N(a)g(z)-g(a_vz)\}\in\mathcal A^\times .
\]
Indeed the identity holds on the dense set of nonzero elements of
\(\mathcal O_K\). In the \(y\)-coordinate each coefficient is a
polynomial in \(N(a),a_v\) with coefficients in \(\mathbb C_p\).
The integral valuation ring is closed and the constant term is one.

At a split prime take the idempotent with \(a_v=1\) and \(N(a)=0\).
Then \(\theta\in\mathcal A^\times\), so \(\Theta\in\mathcal A_\mu^\times\),
also at \(p=2\). At an inert prime take the Teichm\"uller lift of an
element of \(\mathbb F_{p^2}^{\times}\) of norm \(-1\). Since \(p\)
is odd, its norm is \(-1\) in \(\mathbb Z_p\), so
\(\theta(z)\theta(a_v z)\) is an integral unit. At the ramified
prime \(p=d\) choose \(b,c\in\mathbb Z_p\) with \(1+b^2+c^2=0\).
The squares and their translates \(-1-\{x^2\}\) in \(\mathbb F_p\)
each have \((p+1)/2\) elements. Their intersection gives a solution
with a nonzero coordinate, which lifts by Hensel's lemma. The
isogeny identity for \(b,c\) gives
\(\theta(z)\theta(bz)\theta(cz)\in\mathcal A^\times\).

Thus the scalars \((\delta_c)_{c<s_p}\), equal respectively to
\((1)\), \((1,a_v)\), or \((1,b,c)\), give an integral unit
\(U(z)=\prod_{c<s_p}\Theta(\delta_cz)\in\mathcal A_\mu^\times\).
Take \(G\) from Lemma~\ref{twelve20-katz},
\(H_0=G(\mu_{i_0}(z))/U(z)\), and \(H_c=1\) for \(c>0\).
The product \(\prod_{c<s_p}(H_c\Theta)(\delta_cz)\) is
\(G(\mu_{i_0}(z))\). Its coefficient at \(\nu\) is
\[
       \frac{G^{(|\nu|)}(0)}{\prod_\tau\nu_\tau!}
                         \prod_\tau\mu_{i_0\tau}^{\nu_\tau},
\]
of valuation \(\gamma_p|\nu|-v(\nu!)\). Expanding the substitution
gives integral multiples of coefficient products of summed
multidegree \(\nu\). Some product has valuation at most that of the
sum, proving (U). At a split prime the displayed coefficient is
attained with one copy. For every \(H\in\mathcal A_\mu\) the mixed
derivatives of \(H\Theta\) are integral at zero, since the chain
rule and the integrality of the \(\mu_{i\tau}\) preserve
\(\mathcal A_\mu\) under differentiation. This gives the reverse bound.

For (R), write \(sz_\tau=\sum_i a_{\tau i}\mu_i(z)\)
with \(a_{\tau i}\in R\).
The integral series
\(G_\tau=\sum_i a_{\tau i}y(\mu_i(z))\) has lowest homogeneous
term \(sz_\tau\).  Therefore
\((\prod_\tau G_\tau^{\nu_\tau})\Theta\) has coefficient
\(s^{|\nu|}\) at its lowest monomial \(z^\nu\).
This proves (R) with one copy. Concatenation adds two bounds, and
extra copies in degree zero contribute \(\Theta(0)=1\).
\proofcode{}{\rangeref{New/Derivatives/Sharpness/LeastValuation}{L314-L384}{LeastValuation},
\rangeref{New/Derivatives/Sharpness/LeastValuation}{L391-L581}{LeastValuation}.
Lean uses a four-square representation and six columns.
The CM norm identity gives one column at split primes and two at inert primes}
\end{proof}

\begin{checkpointlemma}[Integral linear forms from a tight frame]
\label{twelve20-frame}
Keep the prescribed modulus
\(M=\pi_M\bar\pi_M\), whose prime factors split in \(K\).
Let \(w_i\in\mathfrak a_0\), with positive multiplicities \(c_i\),
be a tight frame of this length \(M\):
\[
       \sum_i c_i\tau(w_i)\overline{\sigma(w_i)}
                              =M\delta_{\tau\sigma}.
\]
With the period factor \(P_{\rm loc}=s_0/u_{\rm CS}\)
of \eqref{cm18-jet-scale-definition}, put
\[
 \mu_{i\tau}=\iota(P_{\rm loc}\,\overline{\tau(w_i)}).
\]
These coefficients are integral at every \(p\).
At every nonsplit \(p\), the normalized vectors
\(u_i=w_i/\bar\pi_M\) are integral above \(p\), form a resolution
of the identity, and
\[
 \mu_{i\tau}=s\,\iota(\overline{\tau(u_i)}),\qquad
            s=\iota(P_{\rm loc}\,\pi_M)\in R^\times.
 \]
In particular (R) holds.  At an inert \(p\), for
\(F(z)=\Theta(\varpi z)\) there is a factorization
\begin{equation}
 F=W\exp(\kappa\Psi),\qquad
 W\in R[[z]]^\times,\quad W(0)=1,\quad
 \Psi\in(z)R[[z]],\quad v(\kappa)=(p-1)^{-1}-1<0,
 \label{twelve20-coupling-normal}
\end{equation}
such that, modulo the maximal ideal, the derivative
\(\partial_{z_\sigma}\Psi\) has precisely the monomials
\[
          z_\tau^{p^e}\quad(e\ge1\text{ odd},\
                              \sigma=\operatorname{pr}_e(\tau)),
             \qquad \operatorname{pr}_e(\tau)=[-p^e]\tau,
 \]
and every displayed coefficient is a unit.
\end{checkpointlemma}

\begin{proof}
The local period-lattice identity
\eqref{cm18-period-lattice-norm} says exactly that
\(P_{\rm loc}\,\overline{\tau(\mathfrak a_0)}\)
is integral at every coefficient embedding, proving the first
assertion.  If \(p\) is nonsplit then \(p\nmid q_1M\), since
all prime factors of \(q_1M\) split in \(K\).
The inclusion \(q_1\mathfrak a_0\subseteq\mathcal O_E\)
therefore makes \(u_i\) integral.  Division of the frame
identity by \(\pi_M\bar\pi_M=M\) gives
\(\sum_i c_i\tau(u_i)\overline{\sigma(u_i)}
=\delta_{\tau\sigma}\).
Lemma~\ref{cm18-period-lattice} makes \(P_{\rm loc}\)
a unit away from \(q_1\), and \(\pi_M\) is a unit at \(p\).
The displayed \(s\) is therefore a unit.
Taking \(a_{\tau i}=c_i\iota(\tau(u_i))\) proves the
integral span identity used in (R).

For an inert prime apply Lemma~\ref{jet20-cm-normal} to the
untranslated theta function with prime-to-\(p\) torsion order
one, then substitute its actual forms
\(s\,\iota(\overline{\tau(u_i)})z_\tau\), and take the product
with the multiplicities \(c_i\).
The unit \(N_p\) in that lemma can be incorporated into
the common unit \(\beta=N_ps\).
Its exponential scalar has the valuation in
\eqref{twelve20-coupling-normal}; its integral factor has
constant term one.  The last clause of
Lemma~\ref{jet20-couplings}, applied to this resolution of
the identity and unit \(\beta\), proves exactly the stated
derivative support and unit coefficients.  Thus this use
requires no unproved identification with a different formal
normal form.
\proofcode{}{\rangeref{New/Derivatives/Sharpness/Cases}{L129-L275}{Cases}}
\end{proof}

\begin{checkpointlemma}[A selected coupling has a unit leading coefficient]
\label{twelve20-coupling}
Assume \(p\) is inert and \(F\) is as in
Lemma~\ref{twelve20-frame}.  Choose a set \(\Phi_0\) of places
and positive odd integers \(e_\tau\) such that, for
\(\tau,\tau_1\in\Phi_0\) and every odd integer \(e'\) with \(1\le e'\le e_\tau\),
\[
 \operatorname{pr}_{e'}(\tau_1)=\operatorname{pr}_{e_\tau}(\tau)
       \ \Longrightarrow\ (\tau_1,e')=(\tau,e_\tau).
 \tag{C}
\]
For integers \(j_\tau\ge0\), put
\[
 \nu'=\sum_{\tau\in\Phi_0}p^{e_\tau}j_\tau[\tau],\qquad
 \nu''=\sum_{\tau\in\Phi_0}j_\tau[\operatorname{pr}_{e_\tau}(\tau)],
 \quad \nu=\nu'+\nu'',\quad J=\sum_{\tau\in\Phi_0}j_\tau .
 \]
Then
\begin{align}
 \operatorname{val}_{s_p}(\nu)&\le-J,\label{twelve20-coupling-first}\\
 \operatorname{val}_{s_p}(\nu)&\le
        \gamma_p|\nu|-J-v(\nu'!)-v(\nu''!).
        \label{twelve20-coupling-second}
\end{align}
\end{checkpointlemma}

\begin{proof}
Use the \(s_p\) scalars in Lemma~\ref{twelve20-six}.
The series
\(U(z)=\prod_{c<s_p}F(\delta_cz)\) is integral with constant
term one: the unscaled product is in \(\mathcal A_\mu\),
and Lemma~\ref{twelve20-katz} makes this ring integral after
the scaling, because all \(\mu_{i\tau}\) are integral.
Consider two independent copies of the variables and
\[
             G(z',z'')=F(z'+z'')\prod_{1\le c<s_p}F(\delta_cz').
 \]
Its logarithmic derivative in the second copy has the form
\[
 \partial_{z''_\sigma}G=(\kappa A_\sigma+B_\sigma)G,
 \quad A_\sigma=\partial_\sigma\Psi(z'+z''),\
                                 B_\sigma\in R[[z',z'']].
 \]
For any integral series \(Q\), the product rule gives
\[
 \partial_{z''_\sigma}(QG)
  =\kappa\{QA_\sigma+\kappa^{-1}
                   (\partial_{z''_\sigma}Q+QB_\sigma)\}G .
 \]
The bracket is integral and reduces to \(QA_\sigma\),
because \(\kappa^{-1}\) belongs to the maximal ideal.
Iteration yields
\[
  \partial_{z''}^{\nu''}G=\kappa^J QG,\qquad
  Q(z',0)\equiv
     \prod_{\tau\in\Phi_0}
       (\partial_{\operatorname{pr}_{e_\tau}(\tau)}\Psi(z'))^{j_\tau}
                             \pmod{\mathfrak m_R}.
 \]
Set \(z'_\tau=0\) outside \(\Phi_0\).
By (C) and the derivative support of
Lemma~\ref{twelve20-frame}, each factor on the right has a
unique lowest-degree monomial: a unit times \(z_\tau^{p^{e_\tau}}\).
Their product consequently has a unique lowest-degree monomial,
a unit times \(z^{\nu'}\).  Since \(U(0)=1\), the coefficient
\([z^{\nu'}](Q(z,0)U(z))\) is a unit.  Taking that coefficient
in the preceding derivative identity gives the exact valuation
\[
 v([z'^{\nu'}z''^{\nu''}]G)
                      =Jv(\kappa)-v(\nu''!).
 \]
Undoing the scaling by \(\varpi\) subtracts
\(\rho_p|\nu|\).  The substitution among the \(s_p\) unscaled 
copies is integral, so the coefficient comparison of
Lemma~\ref{twelve20-six} proves
\begin{equation}
 \operatorname{val}_{s_p}(\nu)\le
      \frac{J}{p-1}-J-\rho_p|\nu|-v(\nu''!).
 \label{twelve20-coupling-exact}
\end{equation}
As \(|\nu|\ge(p+1)J\) and
\(\rho_p(p+1)=(p-1)^{-1}\), this implies
\eqref{twelve20-coupling-first}.  Finally
\(v(\nu'!)\le|\nu'|/(p-1)\) and
\(|\nu|=|\nu'|+J\) turn
\eqref{twelve20-coupling-exact} into
\eqref{twelve20-coupling-second}.
\proofcode{}{\rangeref{New/Derivatives/Sharpness/Couplings}{L52-L59}{IsCouplingFamily},
\rangeref{New/Derivatives/Sharpness/Couplings}{L108-L168}{Couplings},
\rangeref{New/Derivatives/Sharpness/Couplings}{L201-L408}{Couplings},
\rangeref{New/Derivatives/Sharpness/Couplings}{L506-L619}{Couplings}.
The derivative argument uses one moving column and \(s_p-1\) fixed columns}
\end{proof}

The sparse weight function satisfies
\(\kappa_\tau=b\) on \(\Phi_b\), and
\(\kappa_\tau=a/x_1\) elsewhere.  Put
\[
 n^\sharp=\lceil6b/k\rceil,\quad l_\tau^-=(l_\tau-n^\sharp)_+,\quad
 B_\tau=(l_\tau^-+1)(l_\tau^-+2)\cdots(l_\tau^-+n^\sharp).
 \]
The degree range in the next statements is exactly
\begin{equation}
             \kappa_\tau\le l_\tau\le\kappa_\tau+x^{42}.
 \label{twelve20-near-weight}
\end{equation}
Let \(I_p\) be the positive odd integers for inert \(p\), all
positive integers for \(p=d\), and the empty set for split \(p\).
Set \(\nu_d=\tfrac12\) and \(\nu_p=1\) for \(p\ne d\).
Since \(a=xb\), a positive summand in the local loss must start at
weight \(b\) and end at weight \(bx/x_1\). Thus
\begin{align*}
 S_p
 &=\nu_p\sum_{\tau\in\Phi}\sum_{e\in I_p}
       \left(\kappa_\tau p^{-e}-\kappa_{\operatorname{pr}_e(\tau)}\right)_+\\
 &=\nu_pb\sum_{\substack{e\in I_p\\p^e<x_1/x}}
       (p^{-e}-x/x_1)\,
       \#\{\tau\in\Phi_b:\operatorname{pr}_e(\tau)\notin\Phi_b\}.
\end{align*}
In particular \(S_p=0\) for \(p\ge x_1/x\).

\begin{checkpointlemma}[Near pairs and their factorial valuations]
\label{twelve20-budget}
Suppose \(p\le k\) is nonsplit.  Call \((\tau,e)\) near when
\(e\in I_p\), \(2e<\ell_0\), and both \(\tau\) and
\(\operatorname{pr}_e(\tau)\) belong to \(\Phi_b\).
Every start has at most one near exponent, the ends of distinct
near pairs are distinct, and no end is a start.
There are no near pairs when \(p=d\).

Let \(\Phi_0\) be their set of starts, \(e_\tau\) their
exponents, and put \(j_\tau=\lfloor l_\tau/p^{e_\tau}\rfloor\)
on \(\Phi_0\), \(j_\tau=0\) elsewhere.
They satisfy condition (C) of Lemma~\ref{twelve20-coupling},
and their degrees obey \(\nu'+\nu''\le l\).
Moreover
\begin{equation}
 \gamma_p|l|-\sum_\tau j_\tau+3f(\log b+2)
                         \le S_p+\sum_\tau v(B_\tau).
 \label{twelve20-small-budget}
\end{equation}
\end{checkpointlemma}

\begin{proof}
The already proved sparse-place condition
\eqref{data-forbidden26} excludes three places
\(\tau,(-p)^i\tau,(-p)^j\tau\) in \(\Phi_b\) whenever
\(0<i<j<\ell_0\), including repeated places.
All nonsplit primes are prime to \(q_1\).
For \(p=d\), a near pair would have the same class at both
ends modulo \(q_0\), forcing \(d^e\equiv-1\pmod{q_0}\).
But \(d\equiv q_0/2-1\) and \(4\mid q_0\), so its powers
are \(1\) or \(q_0/2-1\), neither of which is \(-1\).
Thus every near pair is inert, with \(e\) odd and
\(\operatorname{pr}_e(\tau)=(-p)^e\tau\).

Two distinct near exponents with the same start would give
the forbidden triple with those two exponents.
For pairs with the same end and \(e<e'\), their starts and
common end give the triple with exponents \(e'-e,e'\),
based at the second start.
If an end were another start, the successive pair would give
the triple with exponents \(e,e+e'\); here
\(e+e'<\ell_0\).  These prove the three assertions.
If an odd \(e'\) with \(1\le e'\le e_\tau\) from a selected start has
the same end, it too is near; end uniqueness proves (C).
At a start the degree is \(p^{e_\tau}j_\tau\le l_\tau\)
and there is no incoming contribution.  At an end the only
contribution is \(j_\tau\le2b/p^{e_\tau}\le b\le l_{\rm end}\).
This uses \(l_\tau\le2b\), a consequence of
\eqref{twelve20-near-weight} and the scale hierarchy.

Set
\[
 R_\tau=\sum_{e\in I_p}
          \min\!\left(\frac{\kappa_\tau}{p^e},
                         \kappa_{\operatorname{pr}_e(\tau)}\right).
 \]
The geometric identity
\(\gamma_p=\nu_p\sum_{e\in I_p}p^{-e}\) and
\(u-(u-v)_+=\min(u,v)\) give
\begin{equation}
             \gamma_p\sum_\tau\kappa_\tau-S_p
                                  =\nu_p\sum_\tau R_\tau .
 \label{twelve20-min-identity}
\end{equation}
Cut \(R_\tau\) at \(n=\lceil\ell_0/2\rceil\).
The possible near term is at most \(j_\tau+1\).
Every other term below the cut is at most \(a/x_1\),
because at least one endpoint has that weight.
The tail is at most \(2b/p^n\le2b/(kp)\):
indeed \(n-1\ge s\), \(k\le2^s\), and \(p\ge2\).
Consequently
\begin{equation}
       R_\tau\le j_\tau+1+\ell_0a/x_1+2b/(kp).
 \label{twelve20-min-tail}
\end{equation}

To absorb the error terms we use the following inequalities.
\begin{align*}
 x^{42}&\le n^\sharp,\qquad l_\tau\le2b,\\
 3(\log b+2)+x^{42}+1&\le a/x_1,\\
 (\ell_0+1)a/x_1&\le b/k^2,\qquad
                         1\le(\ell_0+1)a/x_1.
\end{align*}
They follow directly from
\eqref{data-rounded-scales26}--\eqref{data-hierarchy26},
\(k=O(x^5)\), \(a=xb\), and \(\ell_0=O(\log x)\).
For example the third inequality reduces to
\(x_1\ge(\ell_0+1)xk^2\); the second follows because
\(b/x_1\) exceeds every fixed power of \(x\).
They hold simultaneously for every \(p\le k\).
Since \(n^\sharp!\) divides \(B_\tau\), Legendre gives
\[
 \frac{n^\sharp}{p}-1
       \le v(n^\sharp!)\le v(B_\tau).
 \]
Using \(n^\sharp\ge6b/k\), the preceding margins give
\begin{align}
 3(\log b+2)+x^{42}+1+\ell_0a/x_1+2b/(kp)
 &\le3b/(kp)\nonumber\\
 &\le n^\sharp/p-1\le v(B_\tau).
 \label{twelve20-errors}
\end{align}
In the middle inequality \(b/(kp)\ge1\), which follows
from \(1\le(\ell_0+1)a/x_1\le b/(kp)\).
Finally \(\gamma_p\le1\), \(\nu_p\le1\), and
\eqref{twelve20-near-weight} imply
\[
 \gamma_p|l|-S_p
          \le\sum_\tau(R_\tau+x^{42}).
 \]
Subtract \(\sum_\tau j_\tau\), add \(3f(\log b+2)\),
and apply \eqref{twelve20-min-tail} and
\eqref{twelve20-errors}.  This proves
\eqref{twelve20-small-budget}.
\proofcode{}{\rangeref{New/Derivatives/Sharpness/NearPairs}{L61-L198}{NearPairs},
\rangeref{New/Derivatives/Sharpness/NearPairs}{L334-L468}{NearPairs}}
\end{proof}

\begin{checkpointtheorem}[The twelve-column least-valuation bound]
\label{twelve20-bound}
Use the prescribed tight frame of length \(M\), its multiplicities,
and its period-normalized forms in Lemma~\ref{twelve20-frame}.
Suppose that at the chosen prime one frame member has all
its coefficients units.  For every degree in
\eqref{twelve20-near-weight},
\begin{equation}
         \operatorname{val}_{12}(l)
              \le S_p+\sum_\tau v(B_\tau)-v(l!).
 \label{twelve20-final-bound}
\end{equation}
The witnesses use at most four columns of positive degree.
At split primes one column suffices and the loss sum can be omitted.
\end{checkpointtheorem}

\begin{proof}
If \(p\) splits then \(\gamma_p=S_p=0\).
Bound (U) gives \(\operatorname{val}_1(l)\le-v(l!)\).
For nonsplit \(p\le k\), choose the pairs of Lemma~\ref{twelve20-budget}
and put \(\eta=l-\nu'-\nu''\ge0\). For nonempty pairs use
\eqref{twelve20-coupling-second}, then (U) on \(\eta\). For empty pairs
use (U) alone. Nonempty pairs occur only at inert primes, where
\(2s_p=4\). Empty pairs require at most \(s_p\le3\) columns. Thus
\[
 \operatorname{val}_{12}(l)
 \le\gamma_p|l|-J-v(\nu'!)-v(\nu''!)-v(\eta!).
\]
All nonsplit primes are at least \(13\).
For \(p\ge3\) and \(n\le2b\), Legendre's digit formula gives
\[
       \frac n{p-1}-(\log b+2)\le v(n!)
                                      \le\frac n{p-1}.
 \]
Indeed the number of base-\(p\) digits of \(n\) is at most
\(\lceil\log b\rceil+1\); divide its digit sum by \(p-1\).
Apply these bounds to \(l_\tau=\nu'_\tau+\nu''_\tau+\eta_\tau\)
to get
\[
     v(l!)\le v(\nu'!)+v(\nu''!)+v(\eta!)
                                          +3f(\log b+2).
 \]
Now \eqref{twelve20-small-budget} gives the claimed bound, including the ramified prime \(p=d\),
where the pair set is empty.

For nonsplit \(p>k\), one has \(d\le k\), so \(p\) is inert.
Take \(e_\tau=1\) at every place. The only exponent allowed
in (C) is then \(e'=1\); injectivity of the permutation
\(\operatorname{pr}_1\) gives \(\tau_1=\tau\). Set
\[
 i_\tau=v_p(l_\tau^-!),\qquad
 j_\tau=\min(i_\tau,l_{\operatorname{pr}_1(\tau)}).
\]
Legendre's formula gives \(i_\tau\le l_\tau^-/(p-1)\le2b/k\)
and \(p i_\tau\le l_\tau^-+2b/k\). If \(l_\tau<n^\sharp\)
there is no outgoing degree, and the incoming degree is at most
\(l_\tau\). Otherwise their sum is at most
\(l_\tau-n^\sharp+4b/k\le l_\tau\). Thus
\(\eta=l-\nu'-\nu''\ge0\). Applying \eqref{twelve20-coupling-first}
and (R) to \(\eta\) gives \(\operatorname{val}_{12}(l)\le-\sum j_\tau\)
using \(s_p+1=3\) columns.

Also \(p i_\tau\le\kappa_\tau\). For \(l_\tau^-=0\) this is
immediate. For \(l_\tau^->0\) use \(l_\tau\le\kappa_\tau+x^{42}\)
and \(n^\sharp\ge x^{42}+2b/k\), since \(b/k\) eventually
exceeds every fixed power of \(x\) on the chosen scales.
The \(e=1\) summands of \(S_p\) therefore bound
\(\sum_\tau(i_\tau-j_\tau)\), since
\(l_{\operatorname{pr}_1(\tau)}\ge\kappa_{\operatorname{pr}_1(\tau)}\).
Finally \(l_\tau!\mid l_\tau^-! B_\tau\), so
\[
 v(l!)-\sum_\tau j_\tau
      \le\sum_\tau\{v(B_\tau)+i_\tau-j_\tau\}
      \le\sum_\tau v(B_\tau)+S_p .
\]
Degree-zero columns complete each witness to twelve.
\proofcode{}{\rangeref{New/Derivatives/Sharpness/Cases}{L308-L435}{Cases},
\rangeref{New/Derivatives/Sharpness/Cases}{L443-L686}{Cases}.
At a large inert prime Lean starts from \(\lfloor l_\tau^-/p\rfloor\).
Using the full factorial valuation at the same degree absorbs
the loss \(v(B_\tau)\) once at every prime}
\end{proof}

\subsection{The common rank-one period and the empty-row comparison}
\label{sharp20-section}

Let $c_{\rm vac}$ be the vacuum scalar, $j_0=\mathrm{jetScale}(s)$
the jet scale, and $\Omega=\mathrm{bigOmega}(s)$ the period, with the
normalizations of Theorems~\ref{vac20-original-bound} and
\ref{area20-same-root}.
For a critical pair $p=(\nu,z)$ set $n=2z\ge4$,
$\ell_\tau=c_p(\tau)-z$, and $J=\sum_\tau\ell_\tau$.
Write $\widetilde\phi_p$ for its unscaled, untwisted rank-one
theta lift and
\begin{equation}
 \phi_p=c_{\rm vac}^n(\pi_Mj_0)^J\widetilde\phi_p,
 \qquad
 s_{\infty,n}(a)=\log\frac{(n+a-1)!}{(n-1)!}+a\log(M/\Omega).
 \label{eq:local-s20-1}
\end{equation}
The generator $\pi_M=\overline{\mathrm{piMBar}}$ of the chosen
modulus satisfies $\pi_M\bar\pi_M=M$. The factor multiplying each
derivative is $\pi_Mj_0$.

\begin{checkpointlemma}[The common conjugate period for rank-one lifts]
\label{sharp20-common-period}
Fix the even rank $n$ and the old chosen places $S$.
For every $\sigma\in\operatorname{Aut}(\mathbb C/K)$ there
is a real number $C_{\sigma,n,S}$ independent of $p$ such
that
\begin{equation}
 \log|\sigma(\|\phi_p\|^2)|
    =C_{\sigma,n,S}+\sum_\tau s_{\infty,n}(\ell_\tau)+r_{\sigma,p},
 \qquad |r_{\sigma,p}|\le\log\zeta_E(2).
 \label{eq:local-s20-2}
\end{equation}
Every norm in this formula is nonzero.
\end{checkpointlemma}

\begin{proof}
We give the semilinear step, including the independence of
the constant from the weights and the character.
Lemma~\ref{analytic20-conjugation} supplies one map
$\mathcal L_\sigma$ on the finite oscillator space of
rank $n$, a translation scale $b_\sigma$, and a Taylor
scale $t_\sigma$ with $|t_\sigma|^2=\Omega^{-1}$.
The set $S$ is disjoint from its conjugate.
Factor $b_\sigma=u_\sigma a_\sigma$, with $u_\sigma$
unitary, $a_\sigma$ an integral finite unit, and
$a_\sigma=1$ at $S$: at a pair meeting $S$ take $u_\sigma$
equal to $b_\sigma$ there and its inverse conjugate at
the opposite place.  The remaining component of
$a_\sigma$ is a unit since $b_\sigma\bar b_\sigma$ is
one in valuation.  At other pairs use the same elementary
valuation factorization.

The map $\omega(u_\sigma)^{-1}\mathcal L_\sigma$ fixes the
vacuum line.  On each finite Schr\"odinger function supported
at $S$ it therefore has the form
\begin{equation}
 \mathcal L_\sigma(\Psi\otimes v)
       =a_\sigma'\omega(u_\sigma)
                   ((\sigma\circ\Psi)\otimes v),
 \qquad a_\sigma'\ne0 ,
 \label{eq:local-s20-3}
\end{equation}
where $a_\sigma'$ is independent of $\Psi$.
Indeed finite translates of the integral box span all such
functions; their indicator supports are fixed because
$a_\sigma=1$ at $S$, and their character phases are
conjugated by the additive-character law.
Thus \eqref{eq:local-s20-3} follows first for box translates and then by
finite Fourier expansion.  Injectivity gives
$a_\sigma'\ne0$.

Set $\sigma^\#=\overline{\phantom z}\,\sigma\,
\overline{\phantom z}$.  Both automorphisms induce the same
permutation $e_\sigma$ of the embeddings of $E$, since
$E/\mathbb Q$ is abelian.  Conjugate the finite values of
the unitary character of $p$ and permute its infinite
weights by $e_\sigma$.  This gives a unitary automorphic
character: the product law on rational points is the
conjugate of the original product law, and local
continuity follows from its finite-order tame values.
Call the resulting lift datum $Y$.
The assertion that this conjugate character is unitary
can also be checked without continuity of $\sigma$.
The old $U(1)$ class group is finite, so a positive
power of each finite idele is a rational norm-one
point times an old compact unit.  The character of
the compact unit has finite order.  After taking
another positive power, its value is a product of
integer powers of the CM embeddings of that rational
point.  Every such embedding has modulus one, as
do all its Galois conjugates.  Thus every conjugate
of the original finite character value has modulus
one.
The same $Y$ works for $\sigma^\#$, because conjugation
and inversion agree on its unitary values.

The old block datum is a zero-one function, and is
unchanged by either automorphism.  Applying \eqref{eq:local-s20-3},
moving $\mathcal L_\sigma$ through the finite Weil action,
and translating the source $U(1)$ class sum by
$u_\sigma^{-1}$ gives, for
$A_p=j_0^J\widetilde\phi_p$,
\begin{equation}
 \sigma(A_p(h)_i)
  =t_\sigma^J a_\sigma'\xi_{\sigma,p}
       m_\sigma(h)\,
       \widetilde\phi_Y(h)_{i\circ e_\sigma^{-1}},
 \quad |\xi_{\sigma,p}|=1 .
 \label{eq:local-s20-4}
\end{equation}
Here $m_\sigma(h)=\sigma(\Delta(h))/\Delta(h)$ is the
finite Weil multiplier ratio.  The ratio for the source
$U(1)$ cancels the conjugation of the rank-twist
$\upsilon^z$ in its splitting character; its remaining
factor is the unitary character value
$\xi_{\sigma,p}$ at $u_\sigma^{-1}$.
This verifies that the only factor in \eqref{eq:local-s20-4} that can
depend on $p$, apart from $t_\sigma^J$ and $Y$, has
absolute value one.

The finite Gaussian sum formula gives
$\Delta(h)\overline{\Delta(h)}\in\mathbb Q_{>0}$.
Consequently
\begin{equation}
 m_\sigma(h)\overline{m_{\sigma^\#}(h)}
    =\frac{\sigma(\Delta(h)\overline{\Delta(h)})}
                 {\Delta(h)\overline{\Delta(h)}}=1 .
 \label{eq:local-s20-5}
\end{equation}
In the finite class-sum pairing the Gram matrices are
rational and the embedding permutation merely reorders
their factors.  Apply \eqref{eq:local-s20-4} for $\sigma$ and
$\sigma^\#$ to the two entries of that pairing, and use
\eqref{eq:local-s20-5}.  Taking absolute values gives
\begin{equation}
 |\sigma\langle A_p,A_p\rangle|
       =a_{\sigma,n,S}\Omega^{-J}
                       \|\widetilde\phi_Y\|^2,\qquad
 a_{\sigma,n,S}=|a_\sigma'a_{\sigma^\#}'|>0 .
 \label{eq:local-s20-6}
\end{equation}
No automorphism has been passed through an infinite
analytic integral: all pairings and source sums here
are finite class sums.

Proposition~\ref{measure18-positive-point-norm} gives
\begin{equation}
 \|\widetilde\phi_Y\|^2
   =C_{n,S}\Bigl(\prod_\tau\ell_\tau!\Bigr)
          d_Y\,L^S(z,\nu_Y^{-1}),\qquad C_{n,S}>0 ,
 \label{eq:local-s20-7}
\end{equation}
The degree-\(\ell_\tau\) factor of the receiver is a symmetric power
of the \(n\)-dimensional standard representation, up to duality and a
determinant twist. Counting its monomials gives
\(d_Y=\prod_\tau\binom{n+\ell_\tau-1}{\ell_\tau}\).
Multiplication by \(\prod_\tau\ell_\tau!\) gives the factorials
in \(s_{\infty,n}\). The remaining error is
\begin{equation}
 r_{\sigma,p}=\log|L^S(z,\nu_Y^{-1})|,\qquad
 |r_{\sigma,p}|\le\log\zeta_E(2)\le2f\log\zeta(2).
 \label{eq:local-s20-8}
\end{equation}
Indeed the local logarithms are bounded by
\(\sum_{a\ge1}(N\mathfrak p)^{-2a}/a\) since \(z\ge2\) and \(\nu_Y\) is unitary.

Finally \eqref{eq:local-s20-1} gives exactly
\[
 \|\phi_p\|^2=|c_{\rm vac}^n|^2 M^J\langle A_p,A_p\rangle.
 \]
Combining with \eqref{eq:local-s20-6}--\eqref{eq:local-s20-7} proves \eqref{eq:local-s20-2}, with
\[
 C_{\sigma,n,S}
 =\log|\sigma(|c_{\rm vac}^n|^2)|
   +\log a_{\sigma,n,S}+\log C_{n,S}.
 \]
The nonzero statements follow from the same formulas.
\proofcode{, comparison}{Lean keeps the receiver dimension in the error;
counting symmetric-power monomials gives its exact contribution in every degree.
\rangeref{Lib/Weil/DualPair/GaloisLaw}{L308-L410}{GaloisLaw},
\rangeref{New/OneLift/HeckeValues/CharacterLift}{L585-L805}{CharacterLift},
\rangeref{New/OneLift/HeckeValues/AlgebraicPartSize}{L175-L385}{AlgebraicPartSize}}
\end{proof}

\begin{checkpointlemma}[Integral empty-row values with a uniform conjugate bound]
\label{sharp20-empty-row}
For any even $n=2z$ with $4\le n\le t$ and every tame
weight-zero character $\psi$ supported at the chosen
places, the pair
$q=(\psi\upsilon^{-z},z)$ has empty row and is admissible.
Let
\begin{equation}
 D_q=M^{4fz},\qquad
 A_q(\vartheta)
    =g_*D_q^2\frac{\|\phi_{q,\vartheta}\|^2}
                       {(\mathrm{Nm}\,Q_\vartheta)^{2z-1}} .
 \label{eq:local-s20-9}
\end{equation}
It is nonzero and integral at every embedding above
every prime not dividing $\mathrm{Nm}\,Q_\vartheta$.
In particular $A_q(1)$ is integral at every finite
embedding, with no excluded prime.
For the trivial twist, all complex automorphisms satisfy
\begin{equation}
                   |\sigma A_q(1)|\le e^{x^{34}} .
 \label{eq:local-s20-10}
\end{equation}
The estimate is uniform over $\psi$ and $z$ in this range.
\end{checkpointlemma}

\begin{proof}
Multiplication by $\upsilon^{-z}$ gives weight $-z$
and leaves the old tame part.  The interval requirements
for a critical pair follow from $2\le z\le t/2$ and
$t\le4b$.  Its normalized lift has a finite expansion
into point kernels at the chosen-level classes of
$U(1)$ and the residue units at the twist places.
There is no stabilizer denominator in the source:
the chosen level is torsion-free.  The point data have
values zero or one before multiplication by $c_{\rm vac}^n$.
Their finite Fourier expansion is integral after
multiplication by $M^{2fn}=D_q$.
Theorem~\ref{cm18-normalized-jets} applies in degree
zero, so $D_q\phi_{q,\vartheta}$ is integral away from
$Q_\vartheta$ in the lattice of forms.
In its inner product, $g_*$ clears every receiver
stabilizer.  The denominator $(\mathrm{Nm}\,Q_\vartheta)^{n-1}$
is a unit at the primes under consideration.
This proves the asserted integrality, at every embedding
and also its composition with complex conjugation.
Nonvanishing is Proposition~\ref{measure18-positive-point-norm}.

For an untwisted kernel the empty rows give the constant polynomial
\(1\). Its jet is the constant Taylor coefficient, namely the value
at zero. Lemma~\ref{analytic20-conjugation} transports that coefficient
under \(\sigma\), and Lemma~\ref{analytic20-original-conjugate} bounds
the value of each translated integral vacuum by \(e^{C_{\rm par}(fn+1)}\).
For an embedding over the conjugate place of \(K\), first compose with
ordinary complex conjugation, which preserves absolute values.
The finite datum takes values zero or one on a residue matrix space
of cardinality \(M^{fn}\), so the sum of the absolute values of its
normalized Fourier coefficients is at most \(M^{fn}\). Each conjugated
kernel value is thus at most
\begin{equation}
 C_n=M^{fn}\exp\{C_{\rm par}(fn+1)\}.
 \label{eq:local-s20-11}
\end{equation}
There are at most $e^{x^{30}}$ chosen-level
classes of the source and of the receiver, by
\eqref{short37-class-count}.  Thus the conjugate
coordinate norm of the lift is at most
$e^{x^{30}}C_n$, and its class-sum norm is at most
$e^{3x^{30}}C_n^2$.
For a conjugate of its original Hermitian norm use
the two automorphisms $\sigma,\sigma^\#$ and
Cauchy--Schwarz; the same bound applies.
Admissibility gives \(C_{\rm par}\le\log x\), \(f\le x^{13}\),
\(n\le15x^5\), and \(\log M\le22x^{1/100}\). Thus
\(\log C_n=fn\log M+C_{\rm par}(fn+1)\le x^{20}\).
Together with the admissible stabilizer bound
$\log(g_*D_q^2)\le x^{33}$ and the class-count
bound $3x^{30}$, this yields
\[
 \log(g_*D_q^2)+3x^{30}+2\log C_n\le x^{34}.
\]
This proves \eqref{eq:local-s20-10} throughout the stated range.
\proofcode{, comparison}{For empty rows, evaluating the conjugated
vacuum at zero suffices. Lean uses its general polynomial-jet estimate.
\rangeref{New/OneLift/HeckeValues/AlgebraicPartIntegrality}{L158-L243}{AlgebraicPartIntegrality},
\rangeref{New/OneLift/HeckeValues/AlgebraicPartSize}{L45-L439}{AlgebraicPartSize}}
\end{proof}

\begin{checkpointcorollary}[Comparison of norms for empty rows]
\label{sharp20-norm-height}
For a main pair $p$ the constant family $\|\phi_{p,1}\|^2$
has height at most
\begin{equation}
                 \mathcal B-\sum_\tau s_{\infty,n}(\kappa_\tau).
 \label{eq:local-s20-12}
\end{equation}
This is the untwisted norm bound used in
\eqref{lift37-main-pair-height}.
\end{checkpointcorollary}

\begin{proof}
Choose $q=(\upsilon^{-z},z)$ of the same rank as $p$ and
put $H=A_q(1)/\|\phi_{p,1}\|^2\ne0$.
For every finite embedding, $H\|\phi_{p,1}\|^2=A_q(1)$
is integral by Lemma~\ref{sharp20-empty-row}.
For \(\sigma\) fixing \(K\), the common constant cancels in
\eqref{eq:local-s20-2}; hence
\[
 \log|\sigma H|
 \le\log(g_*D_q^2)-\sum_\tau s_{\infty,n}(\ell_\tau)+2\log\zeta_E(2).
\]
The last term is \(O_Q(q_1^{-1})\) for the
\hyperref[auxiliary-field-zeta-two]{constructed fields}. Since \(M/\Omega\ge1\)
and \(\ell_\tau\ge\kappa_\tau\), each term is at least
\(s_{\infty,n}(\kappa_\tau)\ge s_\infty(\kappa_\tau)\).
Finally \(\log(g_*D_q^2)+2\log\zeta_E(2)\le x^{33}+8f\le\mathcal B\).
For an arbitrary automorphism compose on its output
with ordinary complex conjugation if necessary to
fix $K$; absolute values are unchanged.
The single multiplier $H$, at all finite and infinite
embeddings, is precisely the height witness for \eqref{eq:local-s20-12}.
\proofcode{, comparison}{Lean uses the lower bound \(d_Y\ge1\) for the
main row and \(d_Y=1\) for the empty row.
\rangeref{New/OneLift/HeckeValues/AlgebraicPartSize}{L460-L522}{AlgebraicPartSize}}
\end{proof}

\subsection{Realizing the CM coefficients by a residue-class indicator}

\begin{checkpointlemma}[A single frame with a unit member at every prime]
\label{sharp20-tight-frame}
There is a finite family $w_i\in\mathfrak a_0$ with
integer multiplicities $c_i\ge6fb$ such that
\begin{equation}
 \sum_i c_i\,\tau(w_i)\overline{\sigma(w_i)}
                         =M\delta_{\tau\sigma}.
 \label{eq:local-s20-13}
\end{equation}
For every $p$ and every embedding $\iota:\mathbb C\to\mathbb C_p$,
some member $w_{i_0}$ makes
$\iota((s_0/u_{\rm CS})\overline{\tau(w_{i_0})})$
a unit for every $\tau$.  The frame itself is fixed
before $p$ or $\iota$ is chosen.
\end{checkpointlemma}

\begin{proof}
Put \(q=q_1\). Use the frame of scalar \(h\) from
Lemma~\ref{cm18-prime-to-p-frame}, and as a second frame take
\(1,\zeta_q,\ldots,\zeta_q^{q-1}\), of scalar \(q\) by geometric
summation. The scalar \(h\) is bounded for fixed \(Q,d\) and
\((h,q)=1\).

Put $R=\lceil6fb\rceil$.  The parameter choices give
$q_1h+R(q_1+h)\le M$, since $M\ge b^{20}$ and
$q_1,h,f$ have polynomial growth in $x$.
As $(h,q_1)=1$, every integer at least $q_1h$ is
$a q_1+b'h$ with $a,b'\ge0$: choose $b'$ in
$\{0,\ldots,q_1-1\}$ with the required residue modulo
$q_1$, and the remaining nonnegative multiple is $a q_1$.
Apply this to $M-R(q_1+h)$, and give the two frames
constant multiplicities $a+R,b'+R$.  This proves
\eqref{eq:local-s20-13} with the required lower bounds.

At \(p\mid q\), the distinguished member of the first frame generates
\(\mathfrak a_0\) at all places over \(p\). At \(p\nmid q\) the
inverse different is a unit and \(1\) generates \(\mathfrak a_0\)
there. In either case the same member works for all \(\tau\) by
the period formula \eqref{cm18-period-lattice-norm}.
\proofcode{, comparison}{Lean estimates the trace-dual vectors at
conductor \(q\). Here the local generator and a bounded scalar descend
to the fixed base construction of Lemma~\ref{cm18-prime-to-p-frame}.
\rangeref{New/Derivatives/Vacuum/ShortVectors}{L440-L809}{ShortVectors}}
\end{proof}

\begin{checkpointlemma}[Integral CM sections and finite Fourier attainment]
\label{sharp20-indicator}
Fix the frame in Lemma~\ref{sharp20-tight-frame} and
put
\[
 \mu_i(Z)=(s_0/u_{\rm CS})
                 \sum_\tau\overline{\tau(w_i)}Z_\tau,
 \qquad
 \Theta(Z)=\prod_i\theta(\mu_i(Z))^{c_i}.
 \]
Fix a prime $p$, an embedding $\iota:\mathbb C\hookrightarrow\mathbb C_p$,
and a multidegree $l=(l_\tau)$ with $3|l|\le c_i$
for every $i$.  Suppose that, in twelve independent
copies, some product of coefficients of series
$H_b\Theta$, where $H_b$ is integral in the
$y(\mu_i)$, has total multidegree $l$ and valuation
at most $R_p$ at $\iota$. Let $v$ be the rank-twelve vacuum, put
$v^\circ_{12}=c_{\rm vac}^{12}v$, and use the finite adelic embedding
$\operatorname{finVec}$ of \eqref{cm18-integral-vacuum-clause}.
For a residue class $x_0\bmod\pi_M$, let $v_{x_0}$ be the theta datum
with indicator $\mathbf1_{x_0}$ at the places dividing $\pi_M$ and the
vacuum at all other places, including infinity. There are a multi-index
$\alpha=(\alpha_{\tau b})$ and a residue class $x_0$ with
$\sum_b\alpha_{\tau b}=l_\tau$ for every $\tau$ such that, for every
finite adelic point $y$,
\begin{equation}
 p^{-R_p}\,
   |\iota(M^{12f}v^\circ_{12}(\operatorname{finVec}y))|_p
 \le
 \left|\iota\left(
 c_{\rm vac}^{12}[Z^\alpha]\,
       \operatorname{jet}_{\pi_Mj_0}
                         (v_{x_0})
                         \right)\right|_p .
 \label{eq:local-s20-14}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Only terms of degree at most $|l|$ in each $H_b$ can
contribute.  Indeed every $y(\mu_i)$ has zero constant
term.  Expanding these finitely many monomials and
using the ultrametric inequality, choose exponents
$e_{bi}$ with $\sum_i e_{bi}\le|l|$ whose monomial
products attain at least the same absolute value.
In particular $3e_{bi}\le c_i$.
The functions
\begin{equation}
 \prod_{b,i}
       (y\theta^3)(\mu_i(Z_b))^{e_{bi}}\,
          \theta(\mu_i(Z_b))^{c_i-3e_{bi}}
 \label{eq:local-s20-15}
\end{equation}
are products of entire CM sections.
Their torsion values are integral at every embedding,
by Lemma~\ref{cm18-torsion-values}.

The frame identity \eqref{eq:local-s20-13}, with length
$M=\pi_M\bar\pi_M$, gives the signed theta
transformation law on $\pi_M\mathfrak a_0^{12}$.
More explicitly, realize the product using forms
$\Omega_0\overline{w_i}/(\pi_M A_0)$
before taking jets.  The sum of their Hermitian forms,
with multiplicities $c_i$, is the standard form:
its scalar factor is $M/|\pi_M|^2=1$.
On multiplying the argument by
$\pi_Mj_0$ these forms become exactly
$\mu_i$.  The canonical semicharacters agree by
Lemma~\ref{cm18-isogeny-factor}, not merely in degree.
The finite Fourier construction of
Lemma~\ref{cm18-vacuum-inversion} therefore realizes
\eqref{eq:local-s20-15} as the Taylor series of a finite-part datum
$F$, with this period lattice.  Rational finite
translations distribute among its CM factors by the
same Hermitian identity.  Hence every finite value
of $F$ is a product of the integral torsion values
just described.  Density and local constancy extend
this from rational finite points to every finite point.

We record the denominator in this Fourier realization.
For $L=\mathfrak a_0^{12}$, the two finite dual
quotients for the lattice $\pi_M L$ have cardinality
$M^{12f}$.  Perfect commutator duality follows from
$\mathfrak a_0\bar{\mathfrak a}_0=\mathfrak D^{-1}_{E/K}$,
as in the proof of \eqref{cm18-finite-fourier-equations}.
Thus there are finite translates $\rho(u_i)v$ and
coefficients $a_i$ such that
\begin{equation}
 M^{12f}F=\sum_i a_i\rho(u_i)v,\qquad
 a_iv=\sum_\gamma\epsilon_{i\gamma}\rho(v_{i\gamma})F,
 \quad |\iota\epsilon_{i\gamma}|_p=1,
 \quad \bar\pi_Mu_i\in L .
 \label{eq:local-s20-16}
\end{equation}
Since $F$ has integral finite values, the second
identity implies $|\iota(a_iv(\operatorname{finVec}y))|_p
\le1$ for every finite adelic $y$.  Each $\rho(u_i)v$ is a sum of the indicator
data modulo $\pi_M$ with root-of-unity coefficients:
write its finite Schr\"odinger character on each
residue class of that modulus.  Apply any linear
coefficient functional $\mathcal L$ to the first
identity in \eqref{eq:local-s20-16}, and multiply by $v(\operatorname{finVec}y)$.
The ultrametric inequality gives
\[
 |\iota(M^{12f}\mathcal L(F)v(\operatorname{finVec}y))|_p
 \le\max_{x_0}|\iota\mathcal L(v_{x_0})|_p .
 \]
Choose $\alpha$ from the twelve coefficients selected above. Their
variables are disjoint, so their product is
$[Z^\alpha]\operatorname{jet}_{\pi_Mj_0}F$ by \eqref{eq:local-s20-15}
and has $p$-adic absolute value at least $p^{-R_p}$ at $\iota$.
Take $\mathcal L=c_{\rm vac}^{12}[Z^\alpha]\operatorname{jet}_{\pi_Mj_0}$.
Since $v^\circ_{12}=c_{\rm vac}^{12}v$, the left side of
\eqref{eq:local-s20-14} is bounded by the displayed maximum for every $y$.
The residue classes form a nonempty finite set. Choose $x_0$ at which
this maximum is attained. The quantity being maximized contains no $y$, so this pair
$(\alpha,x_0)$ gives \eqref{eq:local-s20-14} for all $y$.
The factor $M^{12f}$ also applies at the primes dividing $M$.
\proofcode{}{Lean states the inequality for each fixed finite point.
Its proof maximizes the same function on the residue classes. Choosing
a maximizer once gives the uniform assertion here.
The monomial selection is
\src{New/Derivatives/Sharpness/LeastValuation}{362}{LeastValLE.exists_monomial}.
The datum $v_{x_0}$ is
\src{New/Derivatives/Sharpness/BoundAttained}{150}{indicatorDatum}.
See \rangeref{New/Derivatives/Sharpness/BoundAttained}{L151-L354}{BoundAttained}}
\end{proof}

\begin{checkpointtheorem}[A common multiplier for the local coefficient bounds]
\label{sharp20-attainment}
Let $\kappa_\tau\le l_\tau\le\kappa_\tau+x^{42}$. With
$n^\sharp=\lceil6b/k\rceil$ as before, write
\[
 B_\tau=\prod_{h=1}^{n^\sharp}\bigl((l_\tau-n^\sharp)_++h\bigr).
\]
There is one $t\ne0$, chosen independently of the prime
and the embedding, such that
\begin{equation}
 |\sigma t|\le\exp(fmb/k)\quad
       (\sigma\in\operatorname{Aut}(\mathbb C))
 \label{eq:local-s20-17}
\end{equation}
and, for every $p,\iota$, there are $\alpha,x_0$ as in
Lemma~\ref{sharp20-indicator} with
\begin{equation}
 p^{-S_p}\le
 \left|\iota\left\{
 \frac{c_{\rm vac}^{12}}{t}
       \Bigl(\prod_\tau l_\tau!\Bigr)
 [Z^\alpha]\operatorname{jet}_{\pi_Mj_0}
                  (v_{x_0})\right\}\right|_p .
 \label{eq:local-s20-18}
\end{equation}
Here \(S_p\) is the sum over embeddings and exponents
\(e\in I_p\) defined before Lemma~\ref{twelve20-budget}
(\(\mathrm{localPrimeSumTotal}(p)\) in Lean).
\end{checkpointtheorem}

\begin{proof}
Choose once a finite point $y$ where the original
rank-twelve integral vacuum is nonzero and set
\begin{equation}
 c_0=v_{12}^\circ(\operatorname{finVec}y),\qquad
 t=M^{12f}c_0\prod_\tau B_\tau .
 \label{eq:local-s20-19}
\end{equation}
The vacuum is nonzero, so such $y$ exists; every $B_\tau$
is a positive integer.  The same $t$ is therefore
nonzero for every subsequent embedding.

The fixed frame of Lemma~\ref{sharp20-tight-frame} has a unit
member at the chosen prime. Theorem~\ref{twelve20-bound} gives
the bound
\begin{equation}
 R_p=S_p+\sum_\tau v_p(B_\tau)
                       -\sum_\tau v_p(l_\tau!)
 \label{eq:local-s20-20}
\end{equation}
for the twelve-copy coefficient in
Lemma~\ref{sharp20-indicator}.
Since $l_\tau\le2b$, we have
$3|l|\le6fb\le c_i$, so its section-degree hypothesis
also holds. For the given $p,\iota$, take the pair $(\alpha,x_0)$
of Lemma~\ref{sharp20-indicator} and evaluate \eqref{eq:local-s20-14}
at the fixed $y$ used in \eqref{eq:local-s20-19}. Divide by
$|\iota t|_p$, multiply by
$|\iota\prod l_\tau!|_p$, and use \eqref{eq:local-s20-19}--\eqref{eq:local-s20-20}.
All factorial and loss-product valuations cancel.
The result is precisely \eqref{eq:local-s20-18}, including at the
primes dividing $M$.

Theorem~\ref{vac20-original-bound} gives
$|\sigma c_0|\le\exp(12C_0f)$, for the same
nonzero value selected in \eqref{eq:local-s20-19}.
As $B_\tau\le(2b+n^\sharp)^{n^\sharp}$, we obtain the explicit
bound
\begin{equation}
 \log|\sigma t|
 \le12f\log M+fn^\sharp\log(2b+n^\sharp)+12C_0f.
 \label{eq:local-s20-21}
\end{equation}
For large $x$, $n^\sharp\le7b/k$ and
$\log(2b+n^\sharp)\le\log b+\log3$.
After division by $fmb/k$, the second term in \eqref{eq:local-s20-21}
is at most $7(\log b+\log3)/m$, which tends to zero
because $m\asymp x^{1/2}$ and $\log b=x^{o(1)}$.  The first and third terms have
polynomial growth apart from $\log b$, whereas the
denominator contains $b$; their ratios also tend to
zero.  Thus \eqref{eq:local-s20-17} follows for the constructed
large scales.
\proofcode{}{\rangeref{New/Derivatives/Sharpness/BoundAttained}{L318-L447}{BoundAttained}.
The sharper valuation bound uses one copy of \(\prod_\tau B_\tau\) in
the global multiplier while retaining the original rank-twelve vacuum}
\end{proof}

\subsection{Four blocks and the sharp tested pairing}

All source class sums in this subsection have the original
chosen level.  Its rank-one stabilizers are trivial.
Let $N$ denote its number of classes, so the class sum of
the constant one is the positive integer $N$.

\begin{checkpointlemma}[An integral monomial coefficient vector]
\label{sharp20-coefficient-vector}
For the one-row weight $(l_\tau)$ on $U(n)$, and an
exponent $\alpha$ of multidegree $l$ supported in the
first twelve coordinates, there is an integer vector
$v_\alpha$ in the prescribed Weyl coordinates whose
Fock polynomial is
\begin{equation}
      P_{v_\alpha}
          =T_\alpha Z^\alpha,\qquad
      T_\alpha=\frac{\prod_\tau l_\tau!}{\alpha!}.
 \label{eq:local-s20-22}
\end{equation}
Over every characteristic-zero field it is fixed by
every matrix whose first twelve columns are those of
the identity.  In particular it is fixed by every
block diagonal matrix acting only on the remaining
$n-12$ coordinates.
\end{checkpointlemma}

\begin{proof}
If $b_i$ are the integral tableau polynomials, take
$(v_\alpha)_i=[Z^\alpha]b_i\in\mathbb Z$.
The monomial lies in the one-row Schur module.
The Gram--Fock dual-basis identity, with its hook
number $\prod_\tau l_\tau!$, says
$P_{v_\alpha}=(\prod l_\tau!)[Z^\alpha]^\sharp$,
where the Gaussian dual of coefficient extraction
is $Z^\alpha/\alpha!$.  This proves \eqref{eq:local-s20-22} with
the stated factorial, rather than an unspecified
normalization of a highest weight vector.
For a matrix with the stated columns, its transpose
row substitution fixes $Z^\alpha$.
The adjoint substitution identity for the Fock pairing
then shows that the coordinate functional
$[Z^\alpha]$ is fixed by the Schur matrix.
The determinant twist of a rank-one row is zero.
This proves the asserted invariance, as a polynomial
identity over $\mathbb Z$ and hence over every
characteristic-zero field.
\proofcode{}{\rangeref{New/OneLift/ComparisonOperator/ExchangeData}{L735-L816}{ExchangeData}}
\end{proof}

\begin{checkpointlemma}[The four-block form and its exact evaluation]
\label{sharp20-four-blocks}
Let $p$ be a main pair with endpoint $z$, and split
$2z=12+4+4+(2z-20)$.
Let $q_2,q_3,q_1$ have empty rows on the last three
blocks, respectively; take $q_2$ at $\vartheta$ and
the other two at the trivial twist.
Let $\alpha$ have degree $l_\tau=c_p(\tau)-z$ at each
place, and let $\chi$ be a character such that
$\chi$ times the three block characters is the
target character of $p$.
For every $x_0\bmod\pi_M$, every prime $\ell$ prime
to $\mathrm{Nm}\,Q_\vartheta$, and every embedding above $\ell$,
there is a form $\Xi$ on $U(2z)$ integral at every
embedding above $\ell$ and orthogonal to the original
false-lift space, such that
\begin{equation}
 N^3c_{\rm vac}^{2z-12}\langle\Xi,K_p(g)\rangle
  =T_\alpha A_{q_1}(1)A_{q_3}(1)A_{q_2}(\vartheta)
       \Theta_{12;\chi,x_0,\alpha}(g).
 \label{eq:local-s20-23}
\end{equation}
Here $K_p$ is the unscaled rank-one kernel form,
and $\Theta_{12;\chi,x_0,\alpha}$ is its twelve-column
theta kernel with polynomial $Z^\alpha$ and indicator
datum $x_0$.  Thus $\Xi$ is a test form in exactly the
sense used by the line-denominator estimate.
\end{checkpointlemma}

\begin{proof}
At the point $\operatorname{diag}(1,h_2,h_3,h_1)$,
take the original point form with coefficient
$v_\alpha$ from Lemma~\ref{sharp20-coefficient-vector}.
At each chosen place, its residue column is $x_0$
on the first twelve coordinates and the prescribed
unit column on each of the other three blocks.
It is nonzero irrespective of $x_0$.
At the twist places use the distinguished row of
the second block.  In a common modulus the point
datum is exactly the product of these four block
data: at a chosen place both sides impose the same
four column conditions, and at a twist place both
sides read the same character of the second-block
entry.  The polynomial is \eqref{eq:local-s20-22}.
Orthogonal-sum factorization of the oscillator
representation therefore gives
\begin{equation}
 \langle C_{h_1,h_2,h_3},K_p(g)\rangle
   =T_\alpha\Theta_{12;\chi,x_0,\alpha}(g)\,
                   K_{q_2}(g,h_2)K_{q_3}(g,h_3)K_{q_1}(g,h_1).
 \label{eq:local-s20-24}
\end{equation}
This is a termwise factorization of the defining theta
series, justified by absolute convergence of its
definite Gaussian sums.

The point form is integral.  Indeed its coefficient
vector is integral, and its block diagonal point
fixes that vector over each local field by the
last assertion of Lemma~\ref{sharp20-coefficient-vector}.
The integral point-lattice lift only moves it by an
integral group element.

For an empty-row pair $q$ of block size $s$ define
the following finite class-sum operation on a
family $F(h)$ of forms:
\begin{equation}
 \mathcal T_{q,\theta}F
 =g_*\sum_{[h]}
  \frac{D_q^2}{(\mathrm{Nm}\,Q_\theta)^{s-1}}
  \frac{\phi_{q,\theta}(h)\,F(h)}
       {|\operatorname{Aut}(h)|}.
 \label{eq:local-s20-25}
\end{equation}
The degree-zero Weyl module is the constant line,
so its value $\phi_{q,\theta}(h)$ in this formula
means its scalar Gram coordinate against $1$.
The operation preserves any module of forms integral
above $\ell$: $D_q\phi_{q,\theta}$ is integral by
Lemma~\ref{sharp20-empty-row}, $D_q/(\mathrm{Nm}\,Q_\theta)^{s-1}$
is integral there, and $g_*$ clears every stabilizer.
It also preserves every fixed complex-linear
orthogonality condition.

If a conjugate-linear functional $\mathcal L$ has
$\mathcal L(F(h))=B\,A\,K_q(g,h)$, direct adjointness
and the definition of $A_q$ give
\begin{equation}
        N c_{\rm vac}^{\,s}\,\mathcal L(\mathcal T_{q,\theta}F)
                    =B\,A_q(\theta)\,A .
 \label{eq:local-s20-26}
\end{equation}
Here the pairing of $K_q(g)$ with its lift is
independent of $g$: normalized central translation
on $U(1)$ fixes the lift and carries one kernel
form to the other.  Summing this constant pairing
over the $N$ source classes makes it the squared
norm of the lift.  This proves \eqref{eq:local-s20-26}, and also
explains why the factor is $N$, not a normalized
probability mass.  The factor $c_{\rm vac}^s$ converts the
unscaled degree-zero kernel to the same original
normalized lift.  Complex conjugation in
$\mathcal L$ accounts for the opposite factor
$\overline{c_{\rm vac}}^{\,s}$ already in the norm.

Apply the three operations \eqref{eq:local-s20-25} to \eqref{eq:local-s20-24},
first for $q_1$, then $q_3$, then $q_2$, and call
the resulting form $\Xi$.
Iterating \eqref{eq:local-s20-26} proves \eqref{eq:local-s20-23}, because
the three block sizes sum to $2z-12$.
Their integrality statements prove integrality of
$\Xi$ simultaneously at all embeddings above $\ell$.

For false orthogonality, first freeze $h_2,h_3$.
The last-block sum is exactly the period in
Corollary~\ref{false20-applications}, with first
block size $20$ and total rank $2z$.
Its strict rank condition $45<2z$ follows from
$z>m\ge10000$.  The first twelve-column coefficient
is fixed as required, and the main-pair tame
character is nontrivial at the chosen places,
so the original hyperplane annihilator applies.
The last-block sum therefore annihilates every
false lift.  The remaining two operations in
\eqref{eq:local-s20-25} preserve this property.  This proves
the asserted tested membership.
\proofcode{}{\rangeref{New/OneLift/HeckeValues/TwistedValueHeights}{L243-L255}{TwistedValueHeights},
\rangeref{New/OneLift/HeckeValues/TwistedValueHeights}{L564-L640}{TwistedValueHeights}}
\end{proof}

\begin{checkpointlemma}[Finite Fourier and multiplicative averaging without prime exclusions]
\label{sharp20-averaging}
Let $H$ be the finite group of chosen-level classes of the source
$U(1)$, of order $N$. Fix a prime $\ell$ and an embedding
$\iota:\mathbb C\hookrightarrow\mathbb C_\ell$. Choose a finite adelic
representative $g_u$ of each $u\in H$ and put $h_f=g_1^{-1}$. For every complex-valued
function $s$ on the finite adelic $U(1)$ there is a tame weight-zero
character $\psi$, supported at the chosen places, such that
\begin{equation}
 |\iota s(1)|_\ell\le
 \left|\iota\left\{\frac1N
       \sum_{u\in H}\psi(\det(g_u h_f))s(g_u h_f)\right\}\right|_\ell .
 \label{eq:local-s20-27}
\end{equation}
This holds also when $\ell$ divides $N$.
If $G$ is a finite group and
$L^{|G|}=\prod_{\chi\in G}a_\chi b_\chi\ne0$,
then for every $\psi\in G$ some factorization
$\psi=\psi_3\psi_1$ satisfies
\begin{equation}
              |\iota L|_\ell
             \le|\iota(a_{\psi_3}b_{\psi_1})|_\ell .
 \label{eq:local-s20-28}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Each character of $H$ lifts through the quotient map on finite
points to a tame adelic character of weight zero. Denote a character
and its lift by $\psi$. In rank one the determinant is the source
element itself, so $\psi(\det(g_u h_f))=\psi(u)$.
Character orthogonality and $g_1h_f=1$ give
\[
 s(1)=\sum_{\psi\in\widehat H}
            \frac1N\sum_{u\in H}\psi(\det(g_u h_f))s(g_u h_f).
\]
Applying $\iota$ and the ultrametric inequality proves
\eqref{eq:local-s20-27} for every $\ell$.
For \eqref{eq:local-s20-28}, the map $\chi\mapsto\psi\chi^{-1}$
permutes $G$.  Hence the product of
$|\iota(a_{\psi\chi^{-1}}b_\chi)|_\ell$ over $G$
is $|\iota L|_\ell^{|G|}$.  At least one of these
finitely many positive numbers is at least its
geometric mean.
\proofcode{}{\rangeref{New/OneLift/HeckeValues/TwistedValueHeights}{L67-L177}{TwistedValueHeights}}
\end{proof}

\begin{checkpointtheorem}[The lower bound for the global test pairing]
\label{sharp20-tested-pairing}
Fix a main pair $p$ and a ramified empty-row pair
$q_2$ of endpoint $2$.  Write
$r_\vartheta=A_{q_2}(\vartheta)/A_{q_2}(1)$.
There is one $c_*\ne0$, independent of $\ell,\iota$
and $\vartheta$, such that
\begin{equation}
 |\sigma c_*|\le\exp(fmb/k+3x^{34})\le e^{\mathcal B}
       \quad(\sigma\in\operatorname{Aut}(\mathbb C))
 \label{eq:local-s20-29}
\end{equation}
and, for every prime $\ell$, every field embedding
$\iota:\mathbb C\hookrightarrow\mathbb C_\ell$, and every
allowed twist $\vartheta$ with
$\ell\nmid\mathrm{Nm}\,Q_\vartheta$, there is a test form
$\Xi=\Xi_{\ell,\iota,\vartheta}$ with
\begin{equation}
 |\iota(c_*r_\vartheta)|_\ell\,\ell^{-S_\ell}
       \le|\iota\langle\Xi,\phi_{p,\vartheta}\rangle|_\ell .
 \label{eq:local-s20-30}
\end{equation}
This chosen form is integral at every embedding above $\ell$
and has the original false-lift orthogonality; the lower bound
\textup{\eqref{eq:local-s20-30}} is asserted at the specified $\iota$.
Thus the order of choice is
\[
 \exists c_*\ne0\quad
 \forall\ell\quad\forall\iota\quad\forall\vartheta
 \text{ allowed at }\ell\quad
 \exists\Xi_{\ell,\iota,\vartheta}.
\]
No single test form is required to give the lower bound at
all embeddings.  Primes dividing the source class count
$N$ are allowed.
For every finite set $F$ of primes,
\begin{equation}
 2\sum_{\ell\in F}S_\ell\log\ell
       \le\sum_\tau s_{\rm fin}(\kappa_\tau,\tau).
 \label{eq:local-s20-34}
\end{equation}
Equations \eqref{eq:local-s20-30} and \eqref{eq:local-s20-34}
give the finite-place bounds used in \eqref{lift37-main-pair-height}.
\end{checkpointtheorem}

\begin{proof}
Let $G$ be the finite group of tame weight-zero
characters at the chosen places.
For each $\psi\in G$ choose the empty-row pairs
$q_1(\psi),q_3(\psi)$ of block sizes $2z-20,4$ given
by Lemma~\ref{sharp20-empty-row}.
Choose any root
\begin{equation}
 L^{|G|}
    =\prod_{\psi\in G}
                 A_{q_3(\psi)}(1)A_{q_1(\psi)}(1).
 \label{eq:local-s20-31}
\end{equation}
Every factor is nonzero, so $L\ne0$; all its conjugates
have modulus at most $e^{2x^{34}}$ by \eqref{eq:local-s20-10}.
Take $t$ from Theorem~\ref{sharp20-attainment}, put
$L_{\rm tw}=A_{q_2}(1)$, and set
\begin{equation}
                         c_*=t L_{\rm tw}L .
 \label{eq:local-s20-32}
\end{equation}
This is nonzero and has the first bound in \eqref{eq:local-s20-29}.
The second follows from
$\mathcal B=fxb(\log b)^3/(mk)$ and
$m^2\asymp x$; the ratio of $fmb/k$ to
$\mathcal B$ tends to zero, as does the polynomial
term $3x^{34}/\mathcal B$.

The scalar $c_*$ has now been fixed before the prime,
the embedding and the twist.  Fix $\ell,\iota,\vartheta$.
Theorem~\ref{sharp20-attainment} gives $\alpha,x_0$.
These choices, and the averaging choices below, may depend
on the specified embedding; their integral output retains
the simultaneous integrality proved in
Lemma~\ref{sharp20-four-blocks}.
Let $\chi_0$ be the character of the target kernel
divided by the character of the $q_2$ block, and
write $s(g)=\Theta_{12;\chi_0,x_0,\alpha}(g)$.
With
\[
 c=\frac{c_{\rm vac}^{12}}{t}\,T_\alpha(\pi_Mj_0)^J,
 \]
the Taylor-to-derivative identity in \eqref{eq:local-s20-18} says
$\ell^{-S_\ell}\le|\iota(c\,s(1))|_\ell$.
Fix representatives $g_u$ of the source classes $u\in H$ as in
Lemma~\ref{sharp20-averaging}. Take $h_f=g_1^{-1}$, choose $\psi$
by \eqref{eq:local-s20-27}, and put
\[
 A=\frac1N\sum_{u\in H}\psi(\det(g_u h_f))s(g_u h_f).
\]
Then $\ell^{-S_\ell}\le|\iota(cA)|_\ell$.
Apply \eqref{eq:local-s20-28} to \eqref{eq:local-s20-31}, choosing
$\psi=\psi_3\psi_1$, and put
$W=A_{q_3(\psi_3)}(1)A_{q_1(\psi_1)}(1)$.
Thus $|\iota L|_\ell\le|\iota W|_\ell$.

Use Lemma~\ref{sharp20-four-blocks} with
$\chi=\chi_0/\psi$.
Dividing the first kernel character by $\psi$
multiplies its value by $\psi(\det g)$.
The characters of all four blocks therefore
multiply to the original target character.
The full kernel form $K_p$ is invariant under the rational source
points on the left and the chosen source level on the right.
Since the source $U(1)$ is abelian, right translation by $h_f$
permutes its classes. Hence
\[
 \sum_{u\in H}\langle\Xi,K_p(g_u h_f)\rangle
   =\sum_{u\in H}\langle\Xi,K_p(g_u)\rangle .
\]
Apply \eqref{eq:local-s20-23} at $g_u h_f$ in each term on the left.
The twelve-column factor there is $\psi(\det(g_u h_f))s(g_u h_f)$,
whose sum is $NA$. On the right use
$\phi_{p,\vartheta}=c_{\rm vac}^{2z}(\pi_Mj_0)^J\sum_{u\in H}K_p(g_u)$.
This gives
\begin{equation}
 tL_{\rm tw}W\,(cA)
    =N^2\,\frac{\langle\Xi,\phi_{p,\vartheta}\rangle}
                         {r_\vartheta}.
 \label{eq:local-s20-33}
\end{equation}
Indeed the three block sums contribute $N^3c_{\rm vac}^{2z-12}$,
the last source sum contributes $N$, and its normalized
lift contributes $c_{\rm vac}^{2z}(\pi_Mj_0)^J$.
The remaining $c_{\rm vac}^{12}(\pi_Mj_0)^JT_\alpha$ is exactly
$tc$.  These equalities retain both the factorial
and the original vacuum scalar.

Take $\ell$-adic absolute values in \eqref{eq:local-s20-33}.
The preceding two lower bounds imply
\[
 |\iota(tL_{\rm tw}Lr_\vartheta)|_\ell\ell^{-S_\ell}
 \le |\iota(N^2\langle\Xi,\phi_{p,\vartheta}\rangle)|_\ell
 \le |\iota\langle\Xi,\phi_{p,\vartheta}\rangle|_\ell ,
 \]
since $|\iota N|_\ell\le1$ for every rational integer $N$.
This proves \eqref{eq:local-s20-30}, including at primes dividing $N$.
Tested membership and simultaneous integrality are
those already proved in Lemma~\ref{sharp20-four-blocks}.
Finally group the defining von Mangoldt sum for
$s_{\rm fin}$ by prime powers:
$\Lambda(\ell^a)=\log\ell$, and it vanishes on integers
that are not prime powers.  Its factor
$1-\chi_K(\ell^a)$ is twice the coefficient used in
$S_\ell$.  Therefore the sum over all primes of
$2S_\ell\log\ell$ equals the right side of \eqref{eq:local-s20-34}.
All summands are nonnegative and those beyond the
original cutoff vanish, so restriction to $F$ gives
\eqref{eq:local-s20-34}.
\proofcode{}{\src{New/OneLift/HeckeValues/CharacterLift}{280}{trivialLift_eq_stdClassSum_translate},
\rangeref{New/OneLift/HeckeValues/TwistedValueHeights}{L665-L849}{TwistedValueHeights}}
\end{proof}

\clearpage
\section{The analytic seesaw for the Poincar\'e series}\label{full:seesaw}
Unfolding the period defining the Poincar\'e series leaves a single
rational orbit. We first evaluate the finite tensor on that orbit and
bound its denominator. Theorems~\ref{assembly20-analytic} and
\ref{assembly20-seesaw} then identify its theta integral with the
period and give the scalar that normalizes the source form.

\label{seesaw20-section}

Write \(m=2\rho+2\), \(n_j=\dim X_j\),
\(q=\mathrm{Nm}(Q)=\prod_{w\in Q}\#k_w\), and
\[
       B=M^{f n_m^2}.
\]
Here \(B\) is the number of \(n_m\) by \(n_m\) matrices modulo
the original chosen ideal \((\pi_M)\), since
\(N_{E/\mathbb Q}(\pi_M)=M^f\).
The integer \(q\) is the norm of the tame ideal;
\((q,N)=1\), and \(q=1\) for the empty twist.
In particular every point or translation that is integral
away from \(q\) is integral above the level prime \(N\).
All copies of the integral vacuum below are the same copies
used in \S\ref{theta17-section} and Corollary~\ref{vac20-values-jets}.

\begin{checkpointlemma}[An integral lift for two consecutive edges]
\label{seesaw20-neighbor-lift}
Consider two consecutive edges
\(V\longrightarrow V'\longrightarrow V''\) in the lower chain,
starting at an even index.  Join their data on
\(W=\operatorname{Hom}(V',V^-\oplus V'')\).
Let \(I\) be the isotropic space used to remove positive grades
and the remaining middle hyperbolic plane.  Let
\[
 Z=\operatorname{Hom}(X',X^-\oplus X''),\qquad
       i:Z\longrightarrow I^\perp,\quad k:I\longrightarrow W
\]
be the original frames, in finite lattice coordinates.
There are an explicit unitary \(g\) on \(Z\) and an integral
matrix \(B_I:Z\to W\) such that
\begin{equation}
 B_I=ig+kC,\qquad B_I^*\tau=0,\qquad
 {\rm image}(L_W\cap I^\perp\longrightarrow Z)=gL_Z ,
 \label{seesaw20-integral-lift}
\end{equation}
where \(T:V\to V'\) and \(T':V'\to V''\) are the consecutive
string shifts and \(\tau=(T^*,T')\).
If \(y\) vanishes above \(N\) and has denominator \(\pi_M\)
on the first block and \(\bar\pi_M\) on the second, away from
\(q\), then \(i^*y\) has the same two denominator bounds.
\end{checkpointlemma}

\begin{proof}
Denote the last
coordinate in the two definite blocks by \(e,e''\).
Let \(P\) be the chosen half of the split primes above \(N\),
let \(j=1_P\), let \(\pi=\pi_N\), and let \(\eta\) be the
original integral finite unit with \(\bar\eta\eta=-1\).
In standard finite coordinates put
\[
 \varrho=e+\bar\eta\bar j\,e'',\qquad
 A=j(\pi-1)+\bar j(\bar\pi^{-1}-1),\qquad
 \gamma=1+A\varrho\varrho^* .
\]
The disjoint supports of \(j,\bar j\) give
\(\varrho^*\varrho=1\) and
\((1+A)(1+\bar A)=1\); hence \(\gamma\) is unitary.
Let \(c_j\) be zero except in the two last columns, where
\[
          c_e=A\pi^{-1}\bar j,\qquad
          c_{e''}=A\pi^{-1}\eta j.
\]
For each column \(x=\gamma e_j\), direct substitution at
\(P,\bar P\) and their complement gives
\begin{align}
 &\delta c_j=c_j,\qquad
 x_i\in\widehat{\mathcal O}_E\quad(i\ne e,e''),\qquad
 \bar\pi x_i\in\widehat{\mathcal O}_E, \notag\\
 &c_j-\pi^{-1}x_e\in\widehat{\mathcal O}_E,\qquad
 \bar\eta c_j-\pi^{-1}x_{e''}
                                      \in\widehat{\mathcal O}_E .
 \label{seesaw20-neighbor-congruences}
\end{align}
Here \(\delta=c/\bar c\), with \(c\) the chosen idele
generating \((\pi_M)\); it equals one above \(N\).
Use row factors \(\kappa=1\) for every middle pair and,
for the last pair, \(\kappa_{e''}=\delta\), with all other
factors one.  Put \(g=(\operatorname{diag}(\kappa)\gamma)\otimes1_{X'}\).
The diagonal and \(\gamma\) commute, since the former is one
on the support of \(\gamma-1\).

For an odd string in a graded space, the lattice membership
test is particularly simple.  A vector with definite
coordinates \(x\), middle coordinate
\(u(\pi^{-1}x_e+c_1)\), and other string coordinates zero
is integral in the graded lattice if \(c_1\), \(\bar\pi x_e\),
and the other coordinates of \(x\) are integral.
Indeed its coordinates in the original graded basis are
\[
             (x_i)_{i\ne e},\quad \bar\pi x_e,\quad c_1,
\]
with zeros at the other string indices.  An integral change
from that basis to the chosen finite frame preserves this test.

Let \(s=\bar\eta\,\bar\alpha/\alpha\), the finite scale in
the negative copy \(V^-\).  The original even-stage lattice
scales obey
\[
                su=\bar\eta\,\delta u'' .
\]
For a middle pair, lift the column \(x\) by using \(sx\)
in the first definite block, \(x\) in the second, and
\(su c_j\) in both middle string coordinates.
After division by \(s\) in the first block, the membership
test applies with
\(c_1=c_j-\pi^{-1}x_e\).
In the second block it applies with
\(c_1=\bar\eta c_j-\pi^{-1}x_{e''}\).
These are integral by \eqref{seesaw20-neighbor-congruences}.
For the last pair there is no plane to remove.  Its last
target coordinate is the old source string coordinate divided
by \(\pi\).  The lifted string coordinate is
\(\pi^{-1}\delta x_{e''}\).
Since \(s^{-1}\delta=-\eta u\), the membership test now uses
\[
 c_1=-\pi^{-1}x_e-\eta\pi^{-1}x_{e''}
  =(c_j-\pi^{-1}x_e)
      +\eta(\bar\eta c_j-\pi^{-1}x_{e''}),
\]
which is again integral.

Write \(A_I\) for the matrix of these lifted columns, in the
finite coordinates of \(V^-\oplus V''\), and let \(R\) be
the rows of the finite frame of \(V'\) at \(X'\).
The middle string is even, so \(R\) is integral.  Set
\[
                     B_I=A_I\otimes R^{\mathsf t}.
\]
Its columns are integral by the preceding two calculations.
In the quotient by the isotropic frame its columns are
exactly those of \(g\); their remaining coordinates are the
isotropic coefficients just specified.  This proves
\(B_I=ig+kC\).
Moreover \(R^*\) is the inverse-frame inclusion of \(X'\).
The stacked shift is zero on \(X'\), since both string maps
move only string indices.  Thus \(B_I^*\tau=0\).

Consequently \(gL_Z\) lies in the image of \(L_W\cap I^\perp\).
Both lattices are self-dual.  For the second one, the duality
identity follows directly from \(L_W=L_W^\vee\):
the annihilator of \(L_W\cap I^\perp\), modulo \(I\),
is its image again.  Equivalently choose a primitive integral
basis of \(L_W\cap I\), extend its dual coordinate functionals
to \(L_W\), and eliminate the resulting hyperbolic pairs.
The remaining unimodular block is the quotient lattice.
Self-duality reverses the inclusion, proving equality.

For the denominator claim let \(d_i=\pi_M\) or \(\bar\pi_M\)
on the two respective blocks.
The inclusions in the middle pair keep blocks, so the
denominators agree.  In the last pair only \(e''\) changes
blocks, and at every place
\[
                  v(\bar\pi_M\delta)=v(\pi_M).
\]
Thus, whenever an entry of the inclusion is nonzero, its
row denominator has the same valuation as \(d_j\kappa_j\).
Away from \(N\), the neighbor is the identity and its
isotropic column correction is zero.  An entry of \(B_I\)
linking different denominator valuations is therefore zero
at the conjugate place.  Since \(B_I\) is integral,
the \(j\)-th coordinate of \(B_I^*y\) has denominator
\(d_j\kappa_j\).
The isotropic correction \(kC\) is supported above \(N\);
hence \(C^*k^*y=0\) and
\[
                  i^*y=gB_I^*y
                        =\operatorname{diag}(\kappa)B_I^*y .
\]
Multiplication by \(\kappa\) gives exactly denominator \(d_j\).
This proves the last assertion, including the last pair.
\Slink{New/UpperBound/Seesaw/NeighbourLattice}{L111-L167}{The original neighbor and its congruences};
\Slink{New/UpperBound/Seesaw/AdmissibleEvaluation}{L51-L101}{The graded-lattice test};
\Slink{New/UpperBound/Seesaw/AdmissibleEvaluation}{L218-L379}{The integral lift and quotient lattice};
\Slink{New/UpperBound/Seesaw/AdmissibleEvaluation}{L425-L508}{Denominator preservation};
\Slink{New/UpperBound/Seesaw/AdmissibleEvaluation}{L652-L812}{Middle and last pairs};
\Slink{New/UpperBound/Seesaw/GoodDatum}{L42-L198}{The original scale identities}.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/NeighbourLattice}{L111-L167}{NeighbourLattice},
\rangeref{New/UpperBound/Seesaw/AdmissibleEvaluation}{L51-L101}{AdmissibleEvaluation},
\rangeref{New/UpperBound/Seesaw/GoodDatum}{L42-L198}{GoodDatum}}
\end{proof}

\begin{checkpointproposition}[Finite evaluation with its denominator and norm]
\label{seesaw20-finite-evaluation}
For each original pair of edges there is one constant \(C_i\),
independent of the tame character and of all finite translates,
such that its finite evaluation sends an allowed translate
of the vacuum to a finite combination of
\(C_i\) times the original glued translates.
If the pair of definite ranks is \(n_{2i},n_{2i+2}\) and
the middle rank is \(n_{2i+1}\), the coefficients become
integral away from \(q\) after multiplication by
\[
       (N_{E/\mathbb Q}(\pi_M))^{(n_{2i}+n_{2i+2})n_{2i+1}},
\]
and their absolute sum after every complex automorphism is
at most one.  The output translations have denominator
\(\bar\pi_M\) away from \(q\) on both original edges.
\end{checkpointproposition}

\begin{proof}
The finite evaluation translates by \(\tau\), takes the
zero term along \(I\), and applies the inverse arrow identification.
Since \((q,N)=1\) and \(\pi_M\) is a unit above \(N\),
an allowed translation is integral above \(N\).
Removing that part of the translation changes the vacuum
only by a root of unity.  We may therefore assume its vector
\(y\) vanishes above \(N\).

In the Schr\"odinger lattice model, the zero term of a
translated vacuum is an integral over an affine isotropic
fiber.  If the fiber does not meet the vacuum lattice it is
zero.  If it does, translate to an integral point of the
fiber.  The fiber measure is then the same as for the
untranslated vacuum, and the only remaining factor is its
additive character, a root of unity.
Using \eqref{seesaw20-integral-lift}, this says precisely
\begin{equation}
 {\rm ev}_i(H(y)v_W)
   =\zeta\,{\rm Arrow}^{-1}
       H(i^*y)\,{\rm CT}_I(v_W),
       \qquad \zeta=0\text{ or a root of unity}.
 \label{seesaw20-eval-translate}
\end{equation}
The shift \(\tau\) disappears from the projected translation
because \(B_I^*\tau=0\).
The Heisenberg cocycle in \(H(\tau)H(y)\) is also a root of
unity, and has been included in \(\zeta\).
This derivation includes the possibility of an empty fiber.

Let \(\mathcal A\) be the quotient, modulo integral vectors,
of the part of \(gL_Z\) vanishing above \(N\).
The quotient lattice in \eqref{seesaw20-integral-lift}
has representatives
\[
            n(v)+a,\qquad
 v\in(X'\to P\to\mathbb F_N),\quad a\in\mathcal A,
\]
where \(n(v)\) has only the two last rows nonzero, namely
\(\eta\bar v/N\) and \(-\bar v/N\).
To see completeness, subtract these two last-row residues
above \(N\); the remainder is integral there and represents
a unique away class.  Conversely an integral difference
forces the last-row residues and then the away class to
agree.

The finite zero term of the original vacuum is nonzero.
Here is an explicit argument that includes all coefficient
primes.  Write \(A={\rm CT}_I\) and suppose \(A(v_W)=0\).
If \(A(H(z)v_W)\ne0\), apply
Lemma~\ref{support20-heisenberg} with \(M=M'=1\).
It gives \(z=\ell+iw+k a_I\), with \(\ell\) integral,
because \(I^\perp=iZ+I\).
Integral translations fix \(v_W\), and translations
along \(I\) fix the zero-term map.  Commuting these
translations therefore gives
\[
             A(H(z)v_W)=\zeta H(w)A(v_W)=0,
\]
a contradiction.  Thus \(A\) would kill every translated
vacuum.  These translates span the finite Weil part:
in a lattice Schr\"odinger model this is finite Fourier
inversion on each compact support modulo an open
invariance lattice.
But in adapted Schr\"odinger coordinates a tensor of
characteristic functions of compact open lattices has
zero term equal to a nonzero Haar volume times the
retained vacuum.
This is a contradiction, and proves \(A(v_W)\ne0\).

The periods of \(A(v_W)\) are the self-dual quotient
lattice in \eqref{seesaw20-integral-lift}.
In the finite lattice model the space of vectors fixed by
that full lattice is one-dimensional: reduce a test
vector to a finite quotient and apply finite character
orthogonality.  The sum of translates indexed by the
above quotient representatives is its vacuum.
It is fixed by the quotient lattice, since integral
periods of the original vacuum remove changes of
representative.  It is nonzero because distinct classes
modulo the original vacuum lattice give orthogonal
translates, and the zero class contributes
\(\langle v_Z,v_Z\rangle\) to its pairing with \(v_Z\).
Consequently
\begin{equation}
 {\rm CT}_I(v_W)
        =c_i\sum_{v,a}H(n(v)+a)v_Z,\qquad c_i\ne0.
 \label{seesaw20-neighbor-vacuum}
\end{equation}
Its coefficient \(c_i\) is nonzero by the preceding
argument.  The zero-term map, original vacuum and
quotient representatives all depend only on the fixed
pair, so \(c_i\) is chosen once, independently of \(y,q\).

We next bound \(\#\mathcal A\).
For an away lattice vector \(z\), \(\bar\kappa_j z_j\)
is integral.  Reduce its conjugate modulo \(\pi_M\).
If this reduction is zero, write
\(\overline{\bar\kappa_j z_j}=\pi_M w_j\); then
\(z_j=\bar\pi_M\kappa_j\bar w_j\) is integral.
Thus the kernel of this reduction is contained in the
integral vectors, and the index of the integral vectors
divides the order of the residue matrix group.  Hence
\begin{equation}
 \#\mathcal A\ \mid\
 (N_{E/\mathbb Q}(\pi_M))^{(n_{2i}+n_{2i+2})n_{2i+1}}.
 \label{seesaw20-away-cardinality}
\end{equation}
This uses divisibility of indices, not an assertion that the
reduction descends injectively on the displayed quotient.

The vector \(i^*y+a\) has the allowed two-block denominators
by Lemma~\ref{seesaw20-neighbor-lift}.
Its translation commutes with \(H(n(v))\), since the former
vanishes above \(N\) and the latter is supported there.
Under the arrow identification the sum over \(v\) is
exactly the original gluing sum of \S\ref{theta17-section}.
The flip on the first edge conjugates its denominator, so
both edge translations have denominator \(\bar\pi_M\).
The extra cocycles are roots of unity.

Put \(C_i=c_i\#\mathcal A\).
Equations \eqref{seesaw20-eval-translate} and
\eqref{seesaw20-neighbor-vacuum} now express the evaluation
as a sum of \(\#\mathcal A\) glued translates with coefficients
zero or roots of unity divided by \(\#\mathcal A\).
This proves the all-conjugate absolute-sum bound one and,
by \eqref{seesaw20-away-cardinality}, the integer denominator.
Coincident translations may be grouped, which improves
the bound.
\Slink{New/UpperBound/Seesaw/NeighbourLattice}{L830-L866}{The exact divisibility of the away quotient};
\Slink{New/UpperBound/Seesaw/NeighbourVacuum}{L273-L363}{The gluing sum and its coefficients};
\Slink{New/UpperBound/Seesaw/EdgePairEvaluation}{L352-L365}{Nonvanishing on the original vacuum};
\Slink{New/UpperBound/Seesaw/AdmissibleEvaluation}{L511-L647}{Translation, zero term and finite evaluation}.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/NeighbourLattice}{L830-L866}{NeighbourLattice},
\rangeref{New/UpperBound/Seesaw/NeighbourVacuum}{L273-L363}{NeighbourVacuum},
\rangeref{New/UpperBound/Seesaw/AdmissibleEvaluation}{L511-L647}{AdmissibleEvaluation}}
\end{proof}

\begin{checkpointtheorem}[The evaluated tensor and its denominator]
\label{seesaw20-evaluated-tensor}
Let \(y_j\) be finite points on the lower chain, integral
away from \(q\).  Apply the preceding evaluation to each
pair of translated point data and tensor the \(\rho+1\)
results.  There is a single complex constant \(C\),
independent of the character and the points, for which
\begin{equation}
       \mathcal E_\xi(y)
             =C\sum_x r_{\xi,y}(x)\,{\rm GlueVac}(x).
 \label{seesaw20-tensor-expansion}
\end{equation}
All the translations are admissible for \(q\),
\(B^{2m}r_{\xi,y}(x)\) is integral away from \(q\) at every
coefficient embedding, and, if \(Q=\varnothing\),
\[
                     \sum_x|\sigma r_{\xi,y}(x)|\le1
               \qquad(\sigma\in{\rm Aut}(\mathbb C)).
\]
The vacuum in \({\rm GlueVac}\) is the original integral vacuum.
\end{checkpointtheorem}

\begin{proof}
The point datum on \(Y_j\to Y_{j+1}\) is the indicator of
the prescribed inclusion matrix modulo \(\pi_M Q\).
Finite Fourier inversion expresses it as a mean of all additive
characters, indexed by the residue matrix group using one fixed
primitive base character, times roots of unity.  In the Schr\"odinger
model these characters are Heisenberg translates of the vacuum.
Its coefficient denominator, away from \(q\), is
\[
       (N_{E/\mathbb Q}(\pi_M))^{(\dim Y_j)(\dim Y_{j+1})},
\]
and the all-conjugate coefficient sum is one.
The denominator of its translation is \(\bar\pi_M\) away
from \(q\), since \(\pi_M q\in(\pi_M Q)\).

Moving by \((y_j,y_{j+1})\) preserves this assertion.
At places away from \(q\), the pair is integral, its
Weil action fixes the vacuum up to its splitting-character
unit, and it carries allowed translations to allowed
translations.  At places dividing \(q\), an arbitrary
finite Weil translate of the vacuum is a finite linear
combination of translated vacua with denominators involving
only these primes: reduce its compact support and its
open invariance subgroup to a finite quotient and use the
finite Fourier transform.  Every normalization denominator
there is a power of a residue characteristic dividing \(q\).
No size bound is needed in that case.
If \(Q=\varnothing\), all the points are integral and
no such Fourier expansion is needed; all splitting-character
values have modulus one after every automorphism.
Thus the coefficient sum remains one in precisely the
case where it is required.

The arrow product of two such translates is a root of
unity times a translate of the joined vacuum.
The first-edge flip changes its denominator to \(\pi_M\);
the second remains \(\bar\pi_M\).
Proposition~\ref{seesaw20-finite-evaluation} therefore applies.
The total denominator exponent for the pair is at most
\[
 (\dim Y_{2i})(\dim Y_{2i+1})
 +(\dim Y_{2i+1})(\dim Y_{2i+2})
 +(n_{2i}+n_{2i+2})n_{2i+1}\le4n_m^2.
\]
It follows that \(B^4\) clears the pair's denominator.
All three coefficient sums multiply to at most one.

Tensor the \(\rho+1=m/2\) pairs.  The denominator is
\((B^4)^{m/2}=B^{2m}\) and the coefficient sum is still
at most one.  If the original integral vacuum at edge \(j\)
is \(\kappa_j v_j\), absorb
\(\prod_i C_i/(\kappa_{2i}\kappa_{2i+1})\) in the single
constant \(C\).  Each \(\kappa_j\ne0\) was fixed before
the twist.  This changes no coefficient or translation;
in particular it does not replace the original scalar
by the unrelated normalization of a measure family.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/GoodDatum}{L326-L481}{GoodDatum},
\rangeref{New/UpperBound/Seesaw/GoodDatum}{L481-L575}{GoodDatum}}
\end{proof}

\begin{checkpointlemma}[Coefficient bounds after finite summation]
\label{seesaw20-cut-budget}
Suppose finite cuts \(\Omega_{\xi,j}\), \(0\le j<m\),
have representatives integral away from \(q\), with positive
multiplicities \(a_{\xi,j}(y)\) dividing powers of \(q\).
Suppose also that, for \(Q=\varnothing\), each cut has
at most \(B\) members and every multiplicity is one.
Define the tensor summed over the finite representatives by
\[
 \phi_\xi=
 \sum_{y\in\prod_{j<m}\Omega_{\xi,j}}
       \left(\prod_{j<m}a_{\xi,j}(y_j)^{-1}\right)
                 \mathcal E_\xi(y).
\]
Then the same \(C\) as in Theorem~\ref{seesaw20-evaluated-tensor}
gives
\[
       \phi_\xi=C\sum_x r_\xi(x)\,{\rm GlueVac}(x),
 \quad B^{2m}r_\xi(x)\text{ integral away from }q,
 \quad \sum_x|\sigma r_\xi(x)|\le B^m
                                  \quad(Q=\varnothing).
\]
\end{checkpointlemma}

\begin{proof}
Every multiplicity inverse is a unit at every coefficient
prime not dividing \(q\).  Distribute the finite sums in
\eqref{seesaw20-tensor-expansion}; this proves integrality.
For \(Q=\varnothing\) there are at most \(B^m\) tuples,
all weights are one, and each tuple has coefficient sum
at most one.  The triangle inequality proves the bound
for every \(\sigma\) simultaneously.
\proofcode{, formal context}{\rangeref{New/UpperBound/Seesaw/GoodDatum}{L481-L575}{GoodDatum},
\rangeref{New/UpperBound/Seesaw/SeesawIdentity}{L624}{SeesawIdentity}}
\end{proof}

\begin{checkpointproposition}[Common normalization of the period]
\label{seesaw20-normalizer}
Suppose the cut tensor in Lemma~\ref{seesaw20-cut-budget}
is jointly invariant under the upper-chain levels,
and suppose there is a single scalar \(c_0\), independent
of \(\xi\), such that on ramified source forms
\begin{equation}
       \mathcal L_\xi(\Pi\varphi)
                =c_0\,{\rm res}\bigl({\rm Chain}_\xi
                                            (\phi_\xi)\varphi\bigr).
 \label{seesaw20-analytic-identity}
\end{equation}
Then there is one \(c_{\rm ss}\in\mathbb C^\times\)
such that \eqref{short37-seesaw-input} holds with the
original chain-datum conditions.  In particular
\begin{equation}
        \sum_x|\sigma\Psi_\xi(x)|
                       \le M^{3fm n_m^2}\quad(Q=\varnothing).
 \label{seesaw20-final-budget}
\end{equation}
No assertion that \(c_0\ne0\) is necessary.
\end{checkpointproposition}

\begin{proof}
Put \(d=B^{2m}\), \(a=c_0C/d\), and set
\[
 u=\begin{cases}a^{-1},&a\ne0,\\1,&a=0.\end{cases}
             \qquad c_{\rm ss}=u^{-1}\ne0.
\]
If \(a\ne0\), the coefficients of \(u c_0\phi_\xi\)
in the original glued vacua are \(d r_\xi(x)\).
They are integral away from \(q\) and their absolute
sum for the empty twist is at most \(dB^m=B^{3m}\).
If \(a=0\), the expansion gives \(c_0\phi_\xi=0\);
use the zero coefficient function, with the same conclusions.

Each allowed translation is integral away from \(Mq\).
Remove those integral components.  An integral Heisenberg
translation fixes the local vacuum up to its semicharacter,
a root of unity; the retained and removed supports are
disjoint, so their cross cocycle is one.
Absorb these root-of-unity factors in the coefficients.
The resulting support is exactly the permitted support,
and integrality and all-conjugate size are preserved.
The tensor itself is unchanged, so its joint level
invariance is unchanged.  This constructs the required
finite coefficient function \(\Psi_\xi\).

Apply the chain map and the last restriction to
\(u c_0\phi_\xi={\rm Glue}(\Psi_\xi)\), and use
\eqref{seesaw20-analytic-identity}.  The result is
\(\mathcal L_\xi(c_{\rm ss}^{-1}\Pi\varphi)
=B_{\xi,\Psi_\xi}\varphi\).
Finally \(B^{3m}=M^{3fm n_m^2}\), proving
\eqref{seesaw20-final-budget}.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/SeesawIdentity}{L582-L666}{SeesawIdentity}}
\end{proof}

\paragraph{Support of the Bessel periods.}
To apply Proposition~\ref{seesaw20-normalizer}, we identify the
evaluated tensor in Theorem~\ref{seesaw20-evaluated-tensor} with
the unfolded period.

At stage \(j\), let \(R_j\) be the Bessel group of the graded
space \(Y_j\), let \(\Lambda_j^-\) be the string intersection
of its original finite lattice, and let \(\mathbf q\) be
the finite idele generating \(Q\).
The iterated unfolded period \(\mathcal W_j\) of a ramified
source form is supported on \(R_j\)-orbits with a
graded representative \(x\) satisfying
\begin{equation}
 \bar{\mathbf q}^{\,j}\Lambda_j^-
       \subseteq\Lambda_j(x)^-
       \subseteq\mathbf q^{-j}\Lambda_j^- .
 \label{seesaw20-required-support}
\end{equation}
Section~\ref{cut20-section} constructs finite sets of representatives
for these orbits, with the weights of Lemma~\ref{seesaw20-cut-budget}
and joint invariance under the prescribed levels. The one-step Bessel
unfolding in Section~\ref{unfold20-section} annihilates every rational
matrix orbit except that of the string map. On this orbit the two
constant terms equal the zero term translated by \((T^*,T')\). The
identity \(-TT^*+T'^*T'=0\) cancels the cocycle. The archimedean vector
at each even stage is independent of the tame character, so the
projection onto its highest type gives one linear form for all twists
(Section~\ref{pair20-section}).

Frequency support gives the lower inclusion in
\eqref{seesaw20-required-support}. Duality gives the upper inclusion
unless the lattice splits at \(N\), in which case ramification forces
the period to vanish (Section~\ref{support20-section}).
Theorem~\ref{assembly20-outer} can therefore replace the outer
integrals by weighted sums. The resulting scalar in
\eqref{seesaw20-analytic-identity} is independent of the finite
character and the source form, and the coefficient bound is \(B^{3m}\).
\Slink{Lib/Weil/Periods/Unfolding}{L225-L553}{The one-step orbit elimination and integral identity};
\Slink{New/UpperBound/Seesaw/UnfoldingStages}{L230-L557}{Two constant terms and the stacked shift};
\Slink{New/UpperBound/Seesaw/UnfoldingStages}{L706-L853}{The character-independent real factor};
\Slink{New/UpperBound/Seesaw/UnfoldingStages}{L1005-L1170}{Ramification and the required support};
\Slink{New/UpperBound/Seesaw/Cut}{L40-L237}{The original finite cuts};
\Slink{New/UpperBound/Seesaw/SeesawIdentity}{L401-L580}{The iterated period identity}.

\subsection{The rational orbits and the one-step analytic unfolding}
\label{unfold20-section}

We use the original Hermitian gradings
\(Y:X\oplus J_s\) and \(Y':X'\oplus J_{s-1}\), with
positive definite \(X,X'\).  The grades on the string are
\(s-1,s-3,\ldots,1-s\); the grade on \(X\) is zero.
Write \(a\mapsto a^\vee\) for string reversal, fixing the
block, and \(h(a)\) and \(h'(b)\) for the grades.
The Gram matrix pairs only dual indices; its middle string
entry, when present, is \(-N\).  All its anti-diagonal
entries are nonzero.
The original rational string map \(T:Y\longrightarrow Y'\)
has degree \(-1\), kills \(X\), and sends each string index
to the same-numbered index of the shorter string.
Its nonzero entries are \(1,c,-Nc\), according to parity
and position, with \(c\ne0\) the prescribed common generic
constant of the two original gradings.
Direct multiplication gives
\begin{equation}
             T^\dagger T=\mathfrak e_Y,\qquad
             TT^\dagger=\mathfrak e_{Y'},
 \label{eq:local-u20-1}
\end{equation}
Each shift lowers the
string grade by two, with a nonzero coefficient until the
last index.

Let \(R=U\rtimes U(X)\) be the Bessel group.  Here \(U\)
strictly raises grades, and \(U^{(2)}\) raises them by at
least two.  Its generic character is
\(\psi_U(u)=\psi_E(\tfrac12 j\,{\rm tr}(\mathfrak e_Yu))\),
with the fixed imaginary Weil parameter \(j\).
We take \(W\) continuous and rationally invariant on \(R\),
with \(W(ur)=\psi_U(u)W(r)\) for \(u\in U^{(2)}\).
The original source functions and their successive unfolded
functions have precisely this property.

\begin{checkpointlemma}[Cancellation on a quotient without a normalizer assumption]
\label{unfold20-twist-cancellation}
Let \(G\) be a locally compact second countable group,
\(\Gamma\) a discrete subgroup, and \(F\) continuous,
left \(\Gamma\)-invariant and absolutely integrable on
\(\Gamma\backslash G\).  Suppose
\[
                  F(ug)=cF(g)\quad(g\in G),\qquad
                  |c|=1,\quad c\ne1 .
\]
Then \(\int_{\Gamma\backslash G}F=0\).
It is not necessary that \(u\) normalize \(\Gamma\).
\end{checkpointlemma}

\begin{proof}
Define
\[
 D(t,x)=|F(tux)-cF(tx)|,\qquad
 H=\{a:D(at,x)=D(t,x)\text{ for all }t,x\}.
\]
Continuity makes \(H\) a closed subgroup.
Left \(\Gamma\)-invariance gives \(\Gamma\subset H\);
the equation for \(u\), and \(|c|=1\), give \(u\in H\).
Since \(D(1,x)=0\), membership of \(t\) in \(H\) gives
\(F(tux)=cF(tx)\).

Disintegrate the absolutely convergent integral first
over \(\Gamma\backslash H\), using a positive cutoff
for the closed \(H\)-action on \(G\).
For almost every outer point \(x\), its inner integral
\(I_x=\int_{\Gamma\backslash H}F(tx)\,dt\) is absolutely
convergent.  Right translation by \(u\) on \(H\) scales
left Haar measure by a positive real \(d\); it induces
the same scaling on \(\Gamma\backslash H\), because
right translation commutes with the left action of \(\Gamma\).
Therefore \(cI_x=dI_x\).
The equality \(c=d\) would force \(c=1\), so \(I_x=0\).
Integration in stages proves the claim.  This argument
uses a right translation on the larger quotient, and
does not make an invalid left change of variables on
\(\Gamma\backslash G\).
\proofcode{}{\rangeref{Lib/Adelic/QuotientMeasure/UnfoldingInStages}{L300-L394}{UnfoldingInStages}}
\end{proof}

For a target grading \(d\) odd under reversal, let
\(A_d^{\ge0}\) be the rational matrices \(w:Y\to Y'\)
whose entries vanish when \(d(b)<h(a)\).
Let \(C_d(F;w)\) be the normalized mean of the
Heisenberg translate \(\rho(w)F\) along matrices of
strictly positive degree.  Thus \(C_d\) is a theta
value after taking the zero term in that isotropic
subspace.  Write
\[
 \beta(v,w)=\psi_E\!\left(\tfrac12j\,{\rm tr}(w^\dagger v)\right)
\]
for the associated bicharacter, with the convention of
the original Heisenberg representation.
Say that \(w\) \emph{survives for \(d\)} when
\begin{equation}
 \beta(Tu,T)=\beta(wu,w)
 \quad\text{whenever }
 u\in U^{(2)},\quad w(u-I)\text{ has degree at least }1 .
 \label{eq:local-u20-2}
\end{equation}

\begin{checkpointlemma}[The moment test from elementary unipotents]
\label{unfold20-moment-test}
Suppose \(w\) survives for \(d\).
Let \(v\) and an index \(k\) satisfy
\begin{equation}
\begin{aligned}
 v_a&=0 &&\text{if }h(a)<\max(1,h(k)+2),\\
 (wv)_b&=0 &&\text{if }d(b)\le\max(h(k),-1),\\
 w_{b,k^\vee}v_a&=0 &&\text{if }d(b)+h(a)\le0 .
\end{aligned}
 \label{eq:local-u20-3}
\end{equation}
Then
\begin{equation}
                   (T^\dagger Tv)_k=(w^\dagger wv)_k .
 \label{eq:local-u20-4}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Use the Hermitian Gram matrix \(J\) of \(Y\).
The vector \(v\) is isotropic, since it is supported
in positive grades.  For any adele \(t\), put
\[
 x=\overline{j^{-1}(J^{-1})_{k,k^\vee}t}\ e_{k^\vee}.
\]
The supports in \eqref{eq:local-u20-3} imply \(x^\dagger v=0\).
The elementary unitary transformation
\begin{equation}
 u=I+vx^*J-xv^*J-\tfrac12(x^*Jx)vv^*J
 \label{eq:local-u20-5}
\end{equation}
is unitary: in \(u^*Ju\), the two linear cross terms
cancel and the two quadratic terms cancel because
\(v^*Jv=v^*Jx=0\).  Its inverse has the same formula
with \(x\) replaced by \(-x\).
The degree of each of the three nonidentity terms
is at least two.  Multiplying them by \(w\) and using
the last two conditions in \eqref{eq:local-u20-3} shows that \(w(u-I)\)
has degree at least one.  This verifies the full
hypothesis of \eqref{eq:local-u20-2}.

For any matrix \(y:Y\to Y'\), expansion of the trace
in \eqref{eq:local-u20-5} gives
\begin{equation}
 \beta(yu,y)=\psi_E(jx^*y^*J'yv).
 \label{eq:local-u20-6}
\end{equation}
Indeed the constant trace and the term involving
\((x^*Jx)(v^*y^*J'yv)\) disappear under the imaginary
parameter \(j\); the two remaining conjugate terms
give \eqref{eq:local-u20-6}.  Equivalently, add an expression to its
conjugate before applying the additive character;
this verifies the factors of two.
Substitute \(y=T,w\) in \eqref{eq:local-u20-6}.
The specified coordinate and its Gram factor cancel,
so \eqref{eq:local-u20-2} gives
\[
       \psi_E\bigl(t((T^\dagger T-w^\dagger w)v)_k\bigr)=1
                                      \quad\text{for every }t.
\]
Nondegeneracy of the adelic trace pairing gives
\eqref{eq:local-u20-4}.
\proofcode{}{\rangeref{Lib/Weil/Periods/BesselIntegral}{L529-L614}{BesselIntegral}}
\end{proof}

\begin{checkpointlemma}[All surviving classes come from the string map]
\label{unfold20-surviving-orbits}
Write \(\mathcal C_d\) for classes of rational maps modulo
\(A_d^{\ge0}\) satisfying
\begin{equation}
             w_{ba}=T_{ba}
             \quad\text{if }h(a)>0,\ h'(b)<h(a).
 \label{eq:local-u20-7}
\end{equation}
For \(d=0\) or \(d=h'\), this condition is independent
of the representative.  The following facts hold.

Every rational map surviving for \(d=0\) is carried
into \(\mathcal C_0\) by a rational element of \(U(Y')\).
The translates of \(\mathcal C_0\) form disjoint blocks
indexed by \(R'(E^+)\backslash U(Y')(E^+)\).
For \(d=h'\), a class in \(\mathcal C_{h'}\) which
survives is exactly the class of \(T\).
\end{checkpointlemma}

\begin{proof}
Let \(Y_{>0}\) be the span of the positive string
indices.  A surviving rational \(w\) is injective on
this subspace.  Otherwise take a nonzero vector \(v\)
in its kernel, and among its nonzero coordinates
choose the one of smallest positive grade, at string
index \(a\).  Put \(k=a+1\) along the string.
The three conditions \eqref{eq:local-u20-3} hold for \(d=0\):
the support of \(v\) is in grades at least \(h(a)=h(k)+2\),
and \(wv=0\).
Formula \eqref{eq:local-u20-4} says that
\((\mathfrak e_Yv)_k=0\), whereas \eqref{eq:local-u20-1} makes it
a nonzero multiple of \(v_a\).  This is a contradiction.
The same argument applies to \(T\).

Apply \eqref{eq:local-u20-4} with \(v=e_i\) and \(k=a^\vee\),
where \(i,a\) both have positive grade.
Its support hypotheses are automatic, and multiplying
by \(J_{a,a^\vee}\) shows that \(w|_{Y_{>0}}\) and
\(T|_{Y_{>0}}\) have the same Gram matrix.
They are injective, so the classical rational Witt
extension theorem carries the former frame to the
latter.  This proves the first assertion, even though
the restricted Gram matrix can be degenerate.

For completeness, the block stabilizer is exactly \(R'\).
Right multiplication by an element of \(R\) and left
multiplication by an element of \(R'\) preserve
\eqref{eq:local-u20-7}, by their triangular matrices.
Conversely, suppose both \(w\) and \(\delta w\)
satisfy \eqref{eq:local-u20-7}.  For a target string index \(b\)
of nonnegative grade, choose the source index \(a\)
of grade \(h'(b)+1\).  The entry \(T_{ba}\) is nonzero.
Descending induction on \(h'(b)\) shows that the
required entries of \(\delta-I\) vanish: the entry
in column \(a\) of \((\delta-I)w\) equals the entry
in column \(b\) of \(\delta-I\), times \(T_{ba}\).
Higher-grade contributions have already vanished
by induction; lower-grade entries of that column
of \(w\) agree with \(T\).  Both agreements make
the product zero in each row \(l\) with \(h'(l)\le h'(b)\).
Thus
\((\delta-I)_{lb}=0\) for every nonnegative-grade string
column \(b\) and every such row \(l\); these are precisely
the defining matrix equations of \(R'\).  The same argument
works after right multiplication by \(R\).
Thus a translate meets \(\mathcal C_0\) precisely
on the indicated stabilizer, proving the block claim.

Finally let \(w\in\mathcal C_{h'}\) survive.
We prove that every negative-degree entry of \(w-T\)
vanishes, by ascending induction on the target grade.
An entry \((b,a)\) not already covered by \eqref{eq:local-u20-7}
has \(h'(b)<h(a)\le0\).
Take the positive source index \(i\) of grade
\(1-h'(b)\), whose string image is a nonzero multiple
of \(e_{b^\vee}\), and put \(k=a^\vee\).
Use \(v=e_i\) in \eqref{eq:local-u20-3}.  The first condition is
\(1-h'(b)\ge2-h(a)\).
The second follows from agreement on the positive
column \(i\); the third follows from the already
settled target grades below \(h'(b)\).
Thus \eqref{eq:local-u20-4} compares the \((k,i)\)-entries of
\(T^\dagger T\) and \(w^\dagger w\).
In their difference all rows except \(b^\vee\)
vanish by those same two agreements.  The remaining
factor is
\[
 (w^\dagger-T^\dagger)_{a^\vee,b^\vee}T_{b^\vee i}=0 .
\]
Its second factor is nonzero.  The anti-diagonal
Gram formula for the adjoint then gives \(w_{ba}=T_{ba}\).
This completes the induction and the third assertion.
\proofcode{}{\rangeref{Lib/Weil/Periods/BesselIntegral}{L616-L823}{BesselIntegral}}
\end{proof}

\begin{checkpointlemma}[Absolute constant-term expansion and the common partial coefficient]
\label{unfold20-fourier}
For a Schwartz oscillator datum \(F\) and \(d=0,h'\),
\begin{equation}
                    \theta(F)=
             \sum_{w\in{\rm Hom}_E(Y,Y')/A_d^{\ge0}}C_d(F;w)
 \label{eq:local-u20-8}
\end{equation}
is absolutely convergent.  The subseries over
\(\mathcal C_d\) has the same value for these two choices
of \(d\).
For \(F=\omega(r,h)\Phi\), with \(\Phi\) the original
datum, both absolute sums times \(|W(r)|\) are bounded
uniformly on \([R]\) and on compact sets of \(h\).
For \(d=0\), the bound can be taken to be a fixed
polynomial in the reduced adelic height of \(h\).
\end{checkpointlemma}

\begin{proof}
The positive-degree maps form an isotropic subspace
of \({\rm Hom}(Y,Y')\), since the Gram pairing reverses
degree.  Complete it to dual isotropic coordinates
and take the zero term along the first coordinates.
In the resulting Schr\"odinger model, \eqref{eq:local-u20-8} is
Fourier expansion in the dual rational coordinates.
The finite part is locally constant with support
in a fixed fractional lattice.  At infinity the
datum and all its derivatives decrease faster
than every polynomial.  Summing the corresponding
Schwartz bound over that fractional lattice proves
absolute convergence.  This also bounds the sum
by finitely many Schwartz seminorms, uniformly on
compact sets of data and group elements.
The Fourier identity first holds on products of
one-coordinate Schwartz functions and then on the
whole Schwartz space by the same summable bound.

To compare the two restricted subseries, we identify the frequency
in each.
For an adelic reverse map \(v:Y'\to Y\), retain only
its entries
\[
       y_{ab}=v_{ab}\mathbf1_{\{\max(0,h'(b))<h(a)\}} .
\]
In both gradings \(y^\dagger\) has positive degree.
The Heisenberg commutator gives
\[
 C_d(\rho(y^\dagger)F;w)
         =\psi_E(j\,{\rm tr}(yw))\,C_d(F;w).
\]
Expand by \eqref{eq:local-u20-8}, divide by
\(\psi_E(j\,{\rm tr}(yT))\), and average over the
reverse-map adelic torus modulo its rational points.
Character orthogonality keeps exactly \eqref{eq:local-u20-7}.
The resulting mean
\begin{equation}
 \int_{{\rm Hom}(Y',Y)(E^+)\backslash{\rm Hom}(Y',Y)(\mathbb A)}
       \frac{\theta(\rho(y^\dagger)F)}
            {\psi_E(j\,{\rm tr}(yT))}\,dv
 \label{eq:local-u20-9}
\end{equation}
does not depend on \(d\).  Normalized torus measure
and absolute convergence justify the termwise mean.

The quotient \([R]\) is compact: its unipotent quotient
is compact, and its definite Levi is anisotropic.
Choose a compact set of representatives.
Rational source covariance permutes the classes, so
the full absolute sum is unchanged when reducing \(r\)
to this set.  Continuity and the seminorm bound give
the stated uniformity in \(r\) and on compact \(h\)-sets,
for either grading.

For \(d=0\), every rational target unitary also
permutes the classes: there is no target parabolic
restriction.  We may therefore reduce \(h\) modulo
its full rational group before applying the bound.
On such reduced representatives, the Weil action has
polynomial growth in Schwartz seminorms.  This follows directly
from Iwasawa coordinates: diagonal elements dilate
coordinates and their derivatives by powers of
their entries, unipotents multiply by quadratic
phases, and the remaining real compact factor has
bounded action on the required seminorms.
The finite fractional lattice index obeys the
corresponding product bound.  Hence its polynomial
growth is absorbed by a fixed power of the reduced
adelic height.  All splitting-character values
have modulus one.  This proves the final assertion
for \(d=0\).  For \(d=h'\), only its rational parabolic
preserves the classes; no bound in terms of the height
on the full automorphic quotient is asserted or needed.
\Slink{Lib/Weil/Periods/ConstantTerm}{L492-L655}{The absolute expansion and the precise common Fourier coefficient};
\Lread{Lib/Weil/Periods/Unfolding}{L136-L223}{Uniform absolute bounds} and 
\Lread{Lib/Weil/Periods/Unfolding}{L459-L516}{decay after unfolding}.
\proofcode{}{\rangeref{Lib/Weil/Periods/ConstantTerm}{L492-L655}{ConstantTerm}}
\end{proof}

\begin{checkpointtheorem}[The exact one-step Bessel unfolding]
\label{unfold20-one-step}
Define
\begin{equation}
 {\cal W}'(h)=\int_{[R]}W(r)\,
                 C_{h'}(\omega(r,h)\Phi;T)\,dr .
 \label{eq:local-u20-10}
\end{equation}
With the original Haar measures and constant-term means,
\begin{equation}
 \int_{[R]}W(r)\theta(\omega(r,h)\Phi)\,dr
       =\sum_{\gamma\in R'(E^+)\backslash U(Y')(E^+)}
                                         {\cal W}'(\gamma h).
 \label{eq:local-u20-11}
\end{equation}
For every rapidly decreasing automorphic \(z\) on \(U(Y')\),
the unfolded integrand is absolutely integrable and
\begin{equation}
 \int_{[R]}W(r)\int_{[U(Y')]}
        \theta(\omega(r,h)\Phi)z(h)\,dh\,dr
       =\int_{R'(E^+)\backslash U(Y')(\mathbb A)}
                                      {\cal W}'(h)z(h)\,dh .
 \label{eq:local-u20-12}
\end{equation}
The function \({\cal W}'\) is continuous, rationally
\(R'\)-invariant, and generic on its subgroup \(U'^{(2)}\).
Every identity holds with the same measures while the
finite tame character varies.
\end{checkpointtheorem}

\begin{proof}
Expand the kernel by Lemma~\ref{unfold20-fourier} with \(d=0\).
For an admissible \(u\in U^{(2)}\), Weil covariance
and Heisenberg translation give the exact law
\begin{equation}
 \begin{split}
 &W(ur)C_d(\omega(ur,h)\Phi;w)\\
 &\qquad=
   \frac{\beta(Tu,T)}{\beta(wu,w)}
                W(r)C_d(\omega(r,h)\Phi;w).
 \end{split}
 \label{eq:local-u20-13}
\end{equation}
To see the phase, first replace \(w\) by \(wu\) in
the constant term.  Their difference is of positive
degree and hence is absorbed by its mean, with
factor \(\beta(wu,w)^{-1}\).
The source character is \(\beta(Tu,T)\), by \eqref{eq:local-u20-1}.
Unipotence gives determinant and Haar Jacobian one,
so no character or measure scalar has been dropped.

Group classes by their rational \(R\)-orbits.
On each orbit, the rational covariance of the
kernel unfolds its sum to a quotient of \(R\) by
the stabilizer of one class.  If that representative
does not survive, \eqref{eq:local-u20-13} gives a factor of modulus
one different from one.  Lemma
\ref{unfold20-twist-cancellation} makes its integral
zero.  The absolute bound in Lemma~\ref{unfold20-fourier}
justifies both the orbit grouping and the interchange
with integration.  In particular, this argument
does not require the chosen killing element to
normalize the rational stabilizer.

By Lemma~\ref{unfold20-surviving-orbits}, the surviving
part consists of rational translates of \(\mathcal C_0\),
in disjoint blocks indexed by \(R'(E^+)\backslash U(Y')(E^+)\).
Inside one block use \eqref{eq:local-u20-9} to replace its subseries
by the subseries over \(\mathcal C_{h'}\).
Apply the same orbit cancellation there.  The last
assertion of Lemma~\ref{unfold20-surviving-orbits}
leaves only the class of \(T\).
That class is fixed by the rational source Bessel
group, modulo \(A_{h'}^{\ge0}\), so its integral is
exactly \eqref{eq:local-u20-10}.  Rational covariance gives its
translate \({\cal W}'(\gamma h)\) in every other
block.  This proves \eqref{eq:local-u20-11}.

For the absolute convergence of the final unfolded integral,
let \(\mathcal D\) be the disjoint union of the rational
translates of \(\mathcal C_0\).  The integral identity for
each block, proved above, and its absolute convergence give
\begin{equation}
\begin{split}
 \sum_{\gamma\in R'(E^+)\backslash U(Y')(E^+)}
             |{\cal W}'(\gamma h)z(h)|
 &\le \int_{[R]}\sum_{w\in\mathcal D}
       |W(r)C_0(\omega(r,h)\Phi;w)z(h)|\,dr\\
 &\le C\,\operatorname{vol}([R]).
\end{split}
 \label{eq:local-u20-14}
\end{equation}
Indeed, the sum in the middle is bounded by the full
\(d=0\) absolute sum, whose polynomial growth in reduced
height is absorbed by the rapid decay of \(z\).
The same bound applied to all classes also bounds
\(|W(r)\theta(\omega(r,h)\Phi)z(h)|\).
The automorphic quotient of \(U(Y')\) has finite Haar volume.
Tonelli applied to these bounds justifies integration
in \(h,r\), summation over rational cosets, and ordinary
quotient unfolding.  It proves both integrability and
\eqref{eq:local-u20-12}, using only the \(d=0\) global bound.

Continuity follows from the compact quotient in
\eqref{eq:local-u20-10} and uniform bounds on compact \(h\)-sets.
Rational \(R'\)-invariance follows by substitution
in the constant term.  For \(U'^{(2)}\), the same
covariance calculation now uses \(TT^\dagger=\mathfrak e_{Y'}\);
it gives the required generic character of \(R'\).
None of these changes of variables alters the
real weights or the measure normalization.
The finite characters occur only inside the same
Weil action, so the identity is simultaneous in
the finite tame character.
\proofcode{}{\rangeref{Lib/Weil/Periods/Unfolding}{L225-L553}{Unfolding}}
\end{proof}

\subsection{Finite Bessel cuts, their multiplicities and joint invariance}
\label{cut20-section}

We retain the original lower spaces \(Y_j\), their Bessel groups
\(R_j\), their finite maximal integral groups \(K_j^0\), and
their principal levels \(J_{\xi,j}=\mathrm{levelY}(\xi,j)\).
Write \(q=\mathrm{Nm}\,Q\ge1\), let \(\mathbf q\) be the finite idele generating
the twist ideal, and put
\[
             B=M^{f n_m^2},\qquad m=2\varrho+2.
\]
Thus \(q\) is the norm of the twist modulus, with
\((q,N)=1\); it does not include the auxiliary level prime \(N\).
The construction below covers precisely the Bessel orbits that
satisfy the lattice bounds in
\eqref{seesaw20-required-support}.  It does not assert that an
unfolded period has this support; that is the separate support
theorem.

\begin{checkpointlemma}[Primitive integral Witt extension]
\label{cut20-primitive-witt}
Let \(R=\widehat{\mathcal O}_E\) be the ring of finite integral
adeles of the field \(E\) of the construction. Call an integral
matrix \(X:R^s\to R^n\) \emph{primitive} if it has a left inverse
over \(R\), equivalently if its columns form a basis of a direct
summand of \(R^n\). Every unimodular Hermitian matrix over \(R\)
has an orthonormal basis over \(R\). If \(X,Y:R^s\to R^n\) are
primitive and \(X^*X=Y^*Y\), there is a unitary matrix \(U\) over
\(R\) with \(UX=Y\), even when the common Gram matrix is singular.
\end{checkpointlemma}

\begin{proof}
Take the product over all finite places of \(E^+\) of the orthonormal
bases in Lemma~\ref{false20-integral-witt}. For the extension, the
left inverses identify \(R^s\) with each of the two summands, so
\(Xa\mapsto Ya\) is an isomorphism. It preserves the form since
\((Xa)^*(Xb)=a^*(X^*X)b=a^*(Y^*Y)b\). Apply the same lemma at each
finite place of \(E^+\). The product of the integral unitary
extensions belongs to \(U_n(R)\) and sends \(X\) to \(Y\).
\proofcode{, comparison}{Lean takes integral left inverses in its
definition of a primitive matrix and constructs the adelic extension.
Here Lemma~\ref{false20-integral-witt} extends the isometry locally.
\rangeref{Lib/Adelic/Witt/WittTheorem}{L68-L73}{IsPrimitiveMatrix},
\rangeref{Lib/Adelic/Witt/WittTheorem}{L326-L359}{integral orthonormal basis},
\rangeref{Lib/Adelic/Witt/WittTheorem}{L503-L531}{adelic Witt extension}}
\end{proof}

\begin{checkpointlemma}[Only finitely many relevant Bessel orbits]
\label{cut20-finite-orbits}
Fix a lower stage \(j<m\).  Let \(\Lambda(x)\) be the original
self-dual lattice attached to \(x\in U(Y_j)(\mathbb A_f)\), and
let \(\Lambda(x)^-=\Lambda(x)\cap X_j^\perp\) be its
intersection with the string space.  There is a finite set
\(C_{\xi,j}\) of points supported on \(Q\cup\bar Q\) such that
every \(R_j(\mathbb A_f)\)-orbit having a representative with
\begin{equation}
 \bar{\mathbf q}^{\,j}\Lambda(1)^-
    \subseteq\Lambda(x)^-
    \subseteq\mathbf q^{-j}\Lambda(1)^-                       \label{eq:local-c20-3}
\end{equation}
meets \(C_{\xi,j}K_j^0\).  In particular this conclusion
applies to the original predicate \(\mathrm{HasBoundedOrbit}\).
\end{checkpointlemma}

\begin{proof}
There are only finitely many string lattices between the
two bounds: they are determined by their image in
\[
       \mathbf q^{-j}\Lambda(1)^-/
                  \bar{\mathbf q}^{\,j}\Lambda(1)^-,
\]
a finite additive group.  Choose a point for each intersection
that occurs.  Replacing its components outside \(Q\cup\bar Q\)
by the identity leaves its string intersection unchanged.
Indeed both scalar bounds are local units at such a place,
so the intersection there is exactly the original one.
At the retained places the lattice is unchanged.  Equality
of lattices can be tested at every local component.

Suppose \(\Lambda,\Lambda'\) have the same intersection \(L^-\)
with the string space. For each finite place \(w\) of \(E\), choose
an \(\mathcal O_{E_w}\)-basis of \(L^-_w\). Its inclusion in either
lattice is saturated, since \(L^-_w\) is the intersection with a
vector subspace. The quotient is thus finite free over the discrete
valuation ring \(\mathcal O_{E_w}\), so the basis extends to a basis
of either lattice. Projection onto its coordinates supplies the two
local left inverses. Their products give integral adelic left inverses,
and the two coordinate matrices have the same Hermitian Gram matrix
since they represent the same vectors in orthonormal frames.  Lemma~\ref{cut20-primitive-witt} extends their
identification to an integral unitary matrix.  Conjugating
back by the two lattice frames gives an isometry carrying
\(\Lambda\) to \(\Lambda'\) and fixing the string space
pointwise.  It therefore belongs to \(U(X_j)\), which is
contained in the Bessel group.  Choose it to be the identity
at all places where the two lattices already agree; the
remaining choices form a finite adelic point.

Thus some \(r\in R_j(\mathbb A_f)\) carries \(x\)'s lattice
to that of the selected point \(c\).  Equality of the lattices
is equivalent to \(c^{-1}rx\in K_j^0\), proving the assertion.
A preliminary Bessel translate in the definition of
\(\mathrm{HasBoundedOrbit}\) is simply incorporated into \(r\).
The finite argument does not need to produce a graded
representative; its existence, when used to prove support,
is a separate input.
\proofcode{}{\rangeref{Lib/Weil/Periods/LatticeBounds}{L125-L225}{LatticeBounds}}
\end{proof}

\begin{checkpointlemma}[Cuts with multiplicities dividing powers of \(q\)]
\label{cut20-construction}
For each \(0<j<m\) there is a finite subset
\(\Omega_{\xi,j}\subset U(Y_j)(\mathbb A_f)/J_{\xi,j}\)
with the following properties.  It is stable under
\(R_j(\mathbb A_f)\cap K_j^0\).  Every point over it is
integral away from \(q\), in particular at every place above
\(N\).  Its covering multiplicity
\begin{equation}
 a_{\xi,j}(x)=
 \#\{r(R_j(\mathbb A_f)\cap K_j^0):
                     r^{-1}xJ_{\xi,j}\in\Omega_{\xi,j}\}       \label{eq:local-c20-4}
\end{equation}
is constant on Bessel orbits.  It is positive and divides
a power of \(q\) at every point of the cut and at every
point whose Bessel orbit satisfies \eqref{eq:local-c20-3}.
For \(j=0\), take the image of the prescribed level
modulo \(J_{\xi,0}\) and set \(a_{\xi,0}=1\).
\end{checkpointlemma}

\begin{proof}
Abbreviate the finite adelic group by \(G\), the Bessel subgroup by
\(S\), the maximal level by \(A\), and the principal level by
\(J\subset A\).  The set \(D=C_{\xi,j}A\) from
Lemma~\ref{cut20-finite-orbits} is compact, integral away
from \(q\), and meets all required \(S\)-orbits.
Its image in \(G/J\) is finite.  Select one class from
each \(S\)-orbit in that image, obtaining a finite set \(C\),
and define
\begin{equation}
                       \Omega=(S\cap A)C.                   \label{eq:local-c20-5}
\end{equation}
This set is finite because it lies in the image of the compact
set \(AD\) modulo the open subgroup \(J\).  It is stable
under \(S\cap A\), meets every required orbit, and all its
representatives are integral away from \(q\).

For a selected representative \(xJ\in C\) put
\(Z=S\cap xJx^{-1}\), its stabilizer in \(S\).
The classes counted in \eqref{eq:local-c20-4} at \(x\) are precisely the
image of \(Z\) in \(S/(S\cap A)\).  Indeed if
\(r^{-1}xJ\in(S\cap A)C\), the unique selected class in that
\(S\)-orbit is \(xJ\), so \(r\in Z(S\cap A)\).
The converse is immediate.  Consequently
\begin{equation}
                        a(x)=[Z:Z\cap A].                   \label{eq:local-c20-6}
\end{equation}
It is finite and positive, since \(Z\) is contained in
the compact group \(xJx^{-1}\) and \(A\) is open.
Left multiplication in \(S\) proves constancy of \eqref{eq:local-c20-4}
on its orbits.

For \(x\in D\) and each \(w\in Q\), choose \(d_w\ge1\) so large that
conjugation by \(x_w\) takes the principal congruence subgroup of
depth \(d_w\) into the integral group. Such a depth exists since
conjugation is continuous. Let \(J_0\) be the kernel on \(J\) of
reduction modulo \(\mathfrak p_w^{d_w}\) at all \(w\in Q\).
Then \(xJ_0x^{-1}\subseteq A\): this holds at \(Q\) by construction,
at the conjugate places by unitarity and self-duality of the lattice,
and elsewhere because \(x_w\) and \(J_w\) are integral.

At \(w\in Q\), \(J\) is the identity modulo \(\mathfrak p_w\).
The successive quotients of the congruence filtration embed, by
\(1+M\mapsto M\), in the additive matrix groups over
\(\mathfrak p_w^i/\mathfrak p_w^{i+1}\) for \(1\le i<d_w\).
Hence \(|J/J_0|\) divides a power \(q^b\), since all these residue
characteristics divide \(q\). In particular
\begin{equation}
 (xux^{-1})^{q^b}\in xJ_0x^{-1}\subseteq A\qquad(u\in J).
 \label{eq:local-c20-7}
\end{equation}
For a selected \(x\), \(Z/(Z\cap xJ_0x^{-1})\) embeds in \(J/J_0\)
by conjugation. Thus \([Z:Z\cap A]\) divides \(|J/J_0|\).
Orbit constancy proves the assertion throughout the required set.
When \(q=1\), \(Q\) is empty, \(J_0=J\), and the index is one.

At \(j=0\) the chosen level is compact and contains
\(J_{\xi,0}\), so the prescribed image is finite and
integral.  Its multiplicity one is the original initial
cut convention, not \eqref{eq:local-c20-4}.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/IntegralAsCosetSum}{L67-L214}{IntegralAsCosetSum},
\rangeref{New/UpperBound/Seesaw/Cut}{L44-L167}{Cut}.
The formal proof bounds powers and passes to the normal core.
Here the congruence quotient bounds the index directly}
\end{proof}

\begin{checkpointlemma}[The untwisted count and the sum of the weights]
\label{cut20-budget}
For \(Q=\varnothing\) every multiplicity is one and
\begin{equation}
                     \#\Omega_{\xi,j}\le B\qquad(0\le j<m).
                                                               \label{eq:local-c20-8}
\end{equation}
For every twist the product weight
\(\prod_{j<m}a_{\xi,j}(y_j)^{-1}\) is integral away from
\(q\).  Thus the tensor summed over the finite representatives of
Lemma~\ref{seesaw20-cut-budget} satisfies all its stated
coefficient hypotheses, with the exact bound \(B^m\).
\end{checkpointlemma}

\begin{proof}
For the empty twist every point of the cut is integral.
The principal level of \(\pi_M\) is contained in \(J_{\xi,j}\).
Choose one integral representative of each class in the cut;
their classes modulo that principal level are distinct, giving
an injection into its quotient in \(K_j^0\).
Reduction modulo \(\pi_M\)
bounds its index by the number of residue matrices:
\[
 \#\Omega_{\xi,j}\le
       |\,\widehat{\mathcal O}_E/(\pi_M)\,|^{(\dim Y_j)^2}
       =M^{f(\dim Y_j)^2}\le M^{f n_m^2}=B.
\]
The last inequality is the rank bound
\(\dim Y_j\le n_m\).  Positivity and divisibility by a
power of \(1\) force every multiplicity to be exactly one.

For a general twist each positive multiplicity divides a
power of \(q\); its inverse is consequently a unit at every
coefficient prime not dividing \(q\).  For the empty twist,
there are at most \(B^m\) tuples and all weights are one.
Applying the coefficient norm bound of
Theorem~\ref{seesaw20-evaluated-tensor} to each tuple proves
the denominator and coefficient bounds.
\proofcode{, formal context}{\rangeref{New/UpperBound/Seesaw/Cut}{L44-L167}{Cut},
\rangeref{New/UpperBound/Seesaw/SeesawIdentity}{L624}{SeesawIdentity}}
\end{proof}

\begin{checkpointlemma}[Equivariance of the finite evaluation]
\label{cut20-evaluation-equivariant}
Let \(\mathcal E_\xi(y)\) be the tensor in
Theorem~\ref{seesaw20-evaluated-tensor}. Write \(\mathrm{levelX}(j)\)
for the upper-chain level on \(X_j\), the intersection of the chosen
level with the subgroup whose distinguished rows agree modulo
\(\pi_N\) with those of the identity. If \(b_j\in\mathrm{levelX}(j)\) for \(j<m\) and \(b_m=1\),
let \(\widetilde b_j\) denote the original embedding of \(b_j\)
in \(U(Y_j)(\mathbb A_f)\), and put \(\widetilde b_m=1\).
Then
\begin{equation}
        \mathcal E_\xi((\widetilde b_jy_j)_j)
                     =\mathrm{Joint}_\xi(b)\mathcal E_\xi(y).
                                                               \label{eq:local-c20-9}
\end{equation}
The datum depends only on the classes \(y_jJ_{\xi,j}\).
\end{checkpointlemma}

\begin{proof}
The point datum is fixed by its original lower principal
level: it fixes the prescribed residue inclusion, fixes the
vacuum elsewhere, and its character is trivial on that
principal subgroup.  Hence its translate depends only on
the indicated cosets.

Consider a pair \(V\to V'\to V''\) and the joined datum on
\(\operatorname{Hom}(V',V^-\oplus V'')\).
The arrow identification intertwines the two edge actions
with the corresponding action of three groups on this
space, including their original splitting characters.
Each embedded \(b\) acts on the definite part and as the
identity on the string.  Thus it fixes the string maps:
\[
        \widetilde b'\,T\,\widetilde b^{-1}=T,\qquad
        \widetilde b''\,T'\,(\widetilde b')^{-1}=T'.
\]
It follows that the joined action fixes the stacked shift
\(\tau=(T^*,T')\), so it commutes with its Heisenberg
translation with no extra cocycle.

The same action preserves the positive-grade isotropic
space and its remaining middle plane, and on the quotient
it is exactly the three definite group actions.  A change
of variables in the zero-term integral now intertwines
the two actions.  There is no scalar left over at these
finite level points.  Its determinant modulus is one
because the \(b_j\) are integral units; the additional
splitting-character factors are powers of
\(\upsilon(\det b_j)\), also one on integral finite
determinants.  The tame characters themselves appear on
the same determinants before and after the quotient,
since these embeddings preserve determinants.  Thus
their factors agree exactly.  The normalization separating
the finite zero term from its fixed real factor is
unchanged by a purely finite action.

Applying the inverse arrow identification proves \eqref{eq:local-c20-9}
for each middle pair.  In the last pair the quotient
embeds the old last definite group in the enlarged last
one; here both endpoint actions are the identity by
\(b_m=1\).  The same calculation therefore proves the last
pair.  Tensoring the pairs gives \eqref{eq:local-c20-9}.
This is a direct verification of
\Slink{New/UpperBound/Seesaw/EdgePairEvaluation}{L929-L1027}{zero-term and finite evaluation equivariance}
on exactly the levels needed for the chain; it uses the
original evaluation, not an abstract tensor with matching
dimensions.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/EdgePairEvaluation}{L929-L1027}{EdgePairEvaluation}}
\end{proof}

\begin{checkpointlemma}[Integrality of the embedded level subgroup]
\label{cut20-embedded-level}
The original embedding of $\mathrm{levelX}(j)$ belongs to
$R_j(\mathbb A_f)\cap K_j^0$.  At $j=0$ it also lies in
the prescribed level of $Y_0$.
\end{checkpointlemma}

\begin{proof}
Write $o$ for the last definite coordinate, $s$ for the string
length, and $\pi=\pi_N$.  In the original graded lattice
frame there is an integral row matrix $R$ for which the
embedded matrix satisfies
\begin{equation}
 \widetilde b-I=R^*M_bR,\qquad
 M_b=\begin{cases}
   D_{\pi^{-1}}(b-I)D_{\bar\pi^{-1}},&s\text{ odd},\\
   b-I,&s\text{ even},
 \end{cases}                                                  \label{eq:local-c20-9a}
\end{equation}
where $D_c$ is diagonal with entry $c$ at $o$ and one
elsewhere.  To derive this formula, write the original frame
as its explicit graded lattice basis times an integral
invertible matrix $k$.  The definite rows of that frame are
the corresponding rows $R$ of $k$, with the last divided by
$\bar\pi$ exactly when $s$ is odd.  In rational coordinates
the embedded action is $b$ on the definite part and the
identity on the string.  Its difference from the identity
therefore has only that definite block.  Conjugating by the
frame, and using its Hermitian Gram identity, gives \eqref{eq:local-c20-9a}.

The level condition says that $b$ is integral and
its last row agrees with the last row of $I$ modulo $\pi$.
The same row congruence holds for $b^{-1}$; unitarity then
gives the last-column congruence of $b$ modulo $\bar\pi$.
At every place at least one of $\pi,\bar\pi$ is a unit.
Thus both divisions in \eqref{eq:local-c20-9a}, including their common
last diagonal entry, leave an integral matrix.  Consequently
$\widetilde b$ is integral.  Its action fixes the string
pointwise, proving its Bessel membership.

At the chosen places the original level also has $b-I$
zero modulo $\pi_M$.  Both $\pi$ and $\bar\pi$ are units
there, so $M_b$, and then $R^*M_bR$, have the same
congruence.  This proves the chosen-level assertion for
the initial stage.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/GluedLevel}{L52-L165}{GluedLevel}}
\end{proof}

\begin{checkpointcorollary}[Joint level invariance of the tensor]
\label{cut20-invariant}
The tensor
\begin{equation}
 \phi_\xi=
  \sum_{y\in\prod_{j<m}\Omega_{\xi,j}}
       \left(\prod_{j<m}a_{\xi,j}(y_j)^{-1}\right)\mathcal E_\xi(y)
                                                               \label{eq:local-c20-10}
\end{equation}
is jointly invariant under the upper-chain levels,
with the terminal level element equal to one.
\end{checkpointcorollary}

\begin{proof}
For \(j>0\) the embedded group \(\mathrm{levelX}(j)\)
lies in \(R_j(\mathbb A_f)\cap K_j^0\) by
Lemma~\ref{cut20-embedded-level}.
Thus it permutes \(\Omega_{\xi,j}\) and preserves its
multiplicity by Lemma~\ref{cut20-construction}.
At \(j=0\) its embedding lies in the prescribed level,
so it permutes that level's image modulo \(J_{\xi,0}\);
the initial multiplicity is one.
Apply \eqref{eq:local-c20-9} inside the finite sum \eqref{eq:local-c20-10}, and reindex
each coordinate by these permutations.  Both the weights
and the index set are unchanged, proving the assertion.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/Cut}{L191-L237}{Cut},
\rangeref{New/UpperBound/Seesaw/SeesawIdentity}{L509-L535}{SeesawIdentity}}
\end{proof}

\begin{checkpointlemma}[Weighted cuts retain the exact level index]
\label{cut20-integral}
Fix an interior stage \(0<j<m\), its real factor \(a(g_\infty)\),
its Bessel group \(R=R_j\), and its maximal finite level \(K^0=K_j^0\).
There is a scalar \(\kappa\), depending only on these data and their
Haar measures, with the following property.
For a lower level \(J\subset K^0\) in the chain, take the cut
\(\Omega\) of Lemma~\ref{cut20-construction}, stable under
\(R(\mathbb A_f)\cap K^0\), and use its covering multiplicity
\(a_\Omega\) from \eqref{eq:local-c20-4}.
Suppose \(F\) is absolutely integrable on
\(R(E^+)\backslash U(Y)(\mathbb A)\), left rationally
invariant and continuous.  Suppose \(F\) vanishes on all
finite Bessel orbits missed by \(\Omega\), and its Bessel
period at points over \(\Omega\) is
\begin{equation}
 \int_{[R]}F(rt)\,dr
       =[K^0:J]\,a(t_\infty)b(t_fJ).                          \label{eq:local-c20-11}
\end{equation}
Then
\begin{equation}
 \int_{R(E^+)\backslash U(Y)(\mathbb A)}F(g)\,dg
       =\kappa\sum_{c\in\Omega}a_\Omega(c)^{-1}b(c).            \label{eq:local-c20-12}
\end{equation}
In particular \(\kappa\) is chosen before the tame twist
and does not depend on \(J,\Omega,b\), or \(F\).
\end{checkpointlemma}

\begin{proof}
Write \(G=U(Y)(\mathbb A)=G_\infty\times G_f\) and
\(R(\mathbb A)=R_\infty\times S\). Both groups are unimodular.
For \(R\), its unipotent radical and its Levi \(U(X)\) are unimodular,
and the Levi action on each pair of string coordinates has determinant
of absolute value one since \(N_{E/E^+}(\det h)=1\).
Give \(K^0\) volume one and normalize Haar measure \(\eta\) on \(S\)
by \(\eta(S\cap K^0)=1\).

For \(O=SxJ/J\subset G_f/J\), put \(Z=S\cap xJx^{-1}\).
In \(S\) the set \(\{s:s^{-1}xJ\in\Omega\}\) is a union of
\(a_\Omega(xJ)\) cosets of \(S\cap K^0\) by \eqref{eq:local-c20-4}.
Its fiber over each point of \(\Omega\cap O\) is a translate of \(Z\).
Thus
\begin{equation}
 a_\Omega(xJ)=|\Omega\cap O|\,\eta(Z).
 \label{eq:local-c20-13}
\end{equation}
In particular the integral of \(\mathbf1_\Omega/a_\Omega\), extended
by zero off the cut, along any represented orbit is one.
The image of \(xJ\) in \(S\backslash G_f\) has quotient volume
\(\operatorname{vol}(J)/\eta(Z)\): in the quotient integral
formula for \(\mathbf1_{xJ}\), the inner integral equals \(\eta(Z)\)
on this image and zero elsewhere \cite[Theorem~1.5.2]{deitmarechterhoff}.

Apply quotient integration in stages, first to \(|F|\) and then to
\(F\). Its inner period \(P(t)=\int_{[R]}F(rt)\,dr\) is left
\(R(\mathbb A)\)-invariant by right invariance of the measure on \([R]\).
Its integral over \(R(\mathbb A)\backslash G\) equals the desired
integral. Use the real quotient measure on \(R_\infty\backslash G_\infty\)
compatible with this formula and the finite measures just fixed.
If \(a\) descends to an integrable function on this real quotient,
take \(\kappa\) to be its integral. Otherwise take \(\kappa=0\).
This choice depends only on the fixed real function and measures.

If \(P\) vanishes on the cut, it vanishes everywhere by invariance
and the support hypothesis. Then either \(a=0\) or \(b\) vanishes on the cut
by \eqref{eq:local-c20-11}, proving \eqref{eq:local-c20-12}.
Otherwise some \(b(c)\ne0\) on the cut. On its finite orbit the period
equals \([K^0:J]\,a(t_\infty)b(c)\) by invariance. Thus \(a\) descends
to the real quotient and is integrable there, since \(P\) is integrable
and the image of this orbit has positive finite volume. Choose \(t_\infty\)
with \(a(t_\infty)\ne0\). The same invariance shows that \(b\) has a
common value \(b(c)\) on the cut portion of each represented orbit \(O\).
Since \([K^0:J]\operatorname{vol}(J)=1\), that orbit contributes
\[
 \frac{\kappa b(c)}{\eta(Z)}
   =\kappa\sum_{d\in\Omega\cap O}\frac{b(d)}{a_\Omega(d)}
\]
by \eqref{eq:local-c20-13}. Summing over the represented orbits proves
\eqref{eq:local-c20-12}.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/IntegralAsCosetSum}{L353-L426}{IntegralAsCosetSum}
uses a cutoff on the real group. Here the measure of \(SxJ\) in
\(S\backslash G_f\) gives each orbit's contribution directly}
\end{proof}

Lemmas~\ref{cut20-construction}--\ref{cut20-integral} give the
cuts and the interior-stage integration formula for
Proposition~\ref{seesaw20-normalizer}.
At stage zero we use the level trace \eqref{assembly20-initial}.
For the interior stages we prove \eqref{eq:local-c20-11}, absolute
integrability, and vanishing off the represented orbits in
Sections~\ref{unfold20-section}, \ref{pair20-section}, and
\ref{support20-section}.

\subsection{Two constant terms, finite evaluation, and the terminal coefficient}
\label{pair20-section}

Use probability Haar measure on \(\mathbb A_E^d/E^d\) and the
Bessel-period quotient measures of Section~\ref{full:moments} on the
unitary and Bessel groups. We compute the resulting constants to
identify two successive constant terms with the finite evaluation
in Theorem~\ref{seesaw20-evaluated-tensor}.

The graded hermitian spaces
\(Y,Y',Y''\) have underlying spaces \(V,V',V''\), definite parts
\(X,X',X_0\), and string lengths
\[
             s,\qquad s'=s-1,\qquad s''=(s-2)_+,
             \qquad s\ {\rm odd}.
\]
The nonzero scalar \(c\in E^+\) defining the generic character is
the same for \(Y,Y'\).  Put
\[
 T:Y\longrightarrow Y',\qquad T':Y'\longrightarrow Y'',
 \qquad S=\binom{T^\dagger}{T'}:
             V'\longrightarrow V^-\oplus V''.
\]
The adjoints in this formula are taken in rational coordinates.
The data \(D\) for this pair consist of an isometric identification
of the part of grade zero of \(V^-\oplus V''\) with
\begin{equation}
                 H^q\perp X^-\perp X'',
 \label{eq:local-p20-1}
\end{equation}
and an embedding \(e_D:U(X_0)\to U(X'')\) preserving determinants.
The identification intertwines the actions of \(U(X)\) and
\(U(X_0)\), and identifies the grade-zero part of the column
of \(S\) at the selected grade-one vector of \(Y'\) with
\(c\) times the second vector of the corresponding hyperbolic
plane.  All other such columns vanish.  These are explicit
matrix requirements, including when \(q=0\); they are precisely
the requirements on the original middle and last pair.
There is at most one grade-one vector, so \(q=0\) or \(1\).
We also require \(\dim V+\dim V''\) even, as in those pairs.

Let \(D_+\) remove the positive-degree maps in
\(\operatorname{Hom}(V',V^-\oplus V'')\), and let \(D_{\rm pl}\)
remove the maps from \(X'\) into the \(q\) hyperbolic planes.
The composite splitting \(D=D_+\circ D_{\rm pl}\) has complement
\[
       H_D=\operatorname{Hom}(X',X^-\oplus X'').
\]
For a splitting with isotropic frame \(k\) and complement
embedding \(i\), write
\begin{equation}
 (\mathcal Z_D f)(z)
    =\mathop{\mathrm{mean}}_{b\in\mathbb A_E^d/E^d}
                           f(iz+kb).
 \label{eq:local-p20-2}
\end{equation}
Functions in the Weil model are evaluated in their reproducing
realization.  Thus evaluation at zero is its theta functional,
and \eqref{eq:local-p20-2} is also the usual zero slice of the mixed model.
We write \(f\boxtimes_{\!a}f'\) for the original joining map:
apply the adjoint flip to the first edge, then take the tensor
product over the two target blocks.  Its restriction to finite
parts is denoted by \(A\).  Thus
\begin{equation}
 A:\mathcal S_f(\operatorname{Hom}(X,X'))
           \otimes\mathcal S_f(\operatorname{Hom}(X',X''))
                        \longrightarrow\mathcal S_f(H_D).
 \label{eq:local-p20-3}
\end{equation}

\begin{checkpointlemma}[Elementary identities of the joined mixed model]
\label{pair20-mixed-model}
There is a fixed \(z_\theta\ne0\), depending only on the framed
spaces and the Weil normalization, such that
\begin{equation}
 \theta(f\boxtimes_{\!a}f')
      =z_\theta\,\theta(f)\theta(f'),\qquad
 \rho\binom{w^\dagger}{w'}
       (f\boxtimes_{\!a}f')
      =(\rho(w)f)\boxtimes_{\!a}(\rho(w')f').
 \label{eq:local-p20-4}
\end{equation}
The map \(A\) is an isomorphism onto the indicated finite part.
Zero terms along composite splittings compose in their indicated
order. For an adelic vector \(w\), its finite coordinate in the
Weil frame is \(\operatorname{finCoord}w=\alpha^{-1}w_f\), where
\(\alpha\) is the self-duality idele. For fixed \(w\) and a real
Fock vector \(u\) there is
a real Fock vector \(u_D\), independent of the finite datum
\(\Phi\), for which
\begin{equation}
 \mathcal Z_D\bigl(\rho(w)(u\otimes\Phi)\bigr)
     =u_D\otimes
        \mathcal Z_{D,f}\bigl(\rho_f(\operatorname{finCoord}w)\Phi\bigr).
 \label{eq:local-p20-5}
\end{equation}
The finite Heisenberg operator \(\rho_f\) includes its semicharacter.
\end{checkpointlemma}

\begin{proof}
In coordinates adapted to an orthogonal sum, the reproducing
kernel, Heisenberg bicharacter and theta sum factor.  This gives
the tensor product identity and the second equality in \eqref{eq:local-p20-4}.
The adjoint map identifies the first symplectic space with the
opposite target model.  Substitution in the rational theta sum,
or Poisson summation in a polarization in which this change uses
a Fourier transform, gives a fixed Weil phase.  This is
\(z_\theta\); it has modulus one in the original unitary
normalization.  No character of either edge is involved.

Finite parts are the spans of finite Heisenberg translates of the
vacuum.  The joined vacuum is the vacuum of the sum.  Translation
in its two coordinate blocks is the product of the two
translations, with the first block conjugated and multiplied by
the fixed \emph{finite adelic} unit of norm \(-1\) used in
the adjoint flip; its semicharacter contributes a
nonzero scalar.  Consequently the image of \(A\) is exactly the
finite part.  It is injective because evaluation at all pairs of
points separates the algebraic tensor product of two spaces whose
point evaluations separate their elements.  More explicitly,
write a tensor using a linearly independent finite list in the
first factor, choose evaluations giving an invertible matrix on
that list, and recover every coefficient in the second factor.

For the assertion about a splitting, choose the same adapted
frame used to define \(\mathcal Z_{D,f}\).  In that frame the
mixed model is the tensor product of the model on the complement
and the Schr\"odinger models of the hyperbolic planes.  Its zero
slice acts separately at the infinite and finite places.
The adapted real Gaussian has a nonzero zero slice.  Dividing
the real operator by this fixed Gaussian value makes its finite
operator exactly \(\mathcal Z_{D,f}\), as defined using that
Gaussian.  This fixes the scalar once, before \(\Phi\) is
specified.  Heisenberg translation also factors into its real
operator and the original \(\rho_f\), including its
semicharacter, proving \eqref{eq:local-p20-5}.
Finite Schwartz functions on every finite-dimensional mixed
model are locally constant with compact support, so their zero
slices remain in the finite part.
Here the relevant norm is the \(L^1\) norm of the
\emph{reproducing-model coefficient}, not a Schr\"odinger
\(L^2\) norm.  To make boundedness precise, choose an adapted
frame \(g\), write its model as the hyperbolic model \(H\)
times the complement model \(V_0\), and take the compact mean
at complement coordinate zero.  This is a bounded scalar
functional \(\ell\): the theta functional is bounded and the
Heisenberg operators are isometries.  Rational invariance in
the complement, equivalently Fourier orthogonality for
\(E^{\dim V_0}\subset\mathbb A_E^{\dim V_0}\), gives
\(\ell(w\otimes v)=c(w)\theta_{V_0}(v)\) for a fixed bounded
functional \(c\).  On translated vacua the resulting
complement vector \(K(z)\) therefore satisfies
\[
 \|K(z)\|\le
       \|c\|\,\|\operatorname{vac}_H\|\,
                    \|\operatorname{vac}_{V_0}\| .
\]
Writing \(c_f\) for its integrable reproducing-model
coefficient, the reproducing identity writes a vector \(f\) as
\(\int c_f(z)\rho(z)\operatorname{vac}\,dz\), with
\(\|c_f\|_1=\|f\|_1\).
Integration of \(K(z)\) against its coefficient hence proves
\[
 \|\mathcal Z_D f\|_1
 \le \|\omega(g^{-1})\|\,\|c\|\,
       \|\operatorname{vac}_H\|\,
       \|\operatorname{vac}_{V_0}\|\,\|f\|_1 .
\]
This also constructs the zero-term operator with exactly
the values \eqref{eq:local-p20-2}.
The assertions therefore extend from polynomial Gaussian
vectors to every real Fock vector.  Finally, two successive
means in \eqref{eq:local-p20-2} are the mean on the product compact additive
quotient.  Fubini gives composition of zero terms, with no scalar.
\proofcode{}{\rangeref{Lib/Weil/DualPair/TwoEdges}{L62-L311}{TwoEdges},
\rangeref{Lib/Weil/MixedModel/ZeroTerm}{L79-L141}{ZeroTerm},
\rangeref{New/UpperBound/Seesaw/EdgePairEvaluation}{L88-L180}{EdgePairEvaluation}}
\end{proof}

\begin{checkpointlemma}[The Bessel mean and its row]
\label{pair20-bessel-mean}
Let \(B_Y=N_Y\rtimes U(X)\) be the Bessel group of a grading.
Its rational quotient is compact.  Select any subset \(q\) of
the grade-one string indices, and put
\begin{equation}
 \operatorname{row}(n)_{a,x}
     =c\,(n-1)_{a,x}\qquad(n\in N_Y(\mathbb A)).
 \label{eq:local-p20-6}
\end{equation}
There is a fixed positive constant \(\kappa_Y\), depending on
the quotient measures, such that the following assertion holds.
Suppose \(F\) is continuous and left \(B_Y(E)\)-invariant, and
\[
 F(n\,i_Y(h))=f_h(\operatorname{row}(n)),
\]
where each \(f_h\) is continuous and \(E^{q\times X}\)-periodic.
If its mean \(M(h)\) is continuous and left \(U(X)(E)\)-invariant,
then
\begin{equation}
       \int_{[B_Y]}F
            =\kappa_Y\int_{[U(X)]}M(h)\,dh.
 \label{eq:local-p20-7}
\end{equation}
For \(q=0\), this simply removes a unipotent-invariant factor.
\end{checkpointlemma}

\begin{proof}
The unipotent group is defined by matrices which strictly raise
the grading.  Successive superdiagonals give a finite filtration
whose quotients are additive \(E^+\)-vector groups, or additive
\(E\)-vector groups paired by the hermitian condition.
The quotients of all these vector groups by rational vectors
are compact.  Reduction in this filtration proves compactness of
\([N_Y]\).  Since \(X\) is definite, \([U(X)]\) is compact;
the semidirect decomposition proves compactness of \([B_Y]\).
The same argument gives finite positive quotient volumes and
the quotient integration formula through \([N_Y]\) and
\([U(X)]\).  The possible normalization constant is fixed by
applying that formula to the constant function one.

The cross term \((n-1)(n'-1)\) raises grades by at least two,
whereas \eqref{eq:local-p20-6} goes from grade zero to grade one.  Hence
\(\operatorname{row}(nn')=\operatorname{row}(n)+
\operatorname{row}(n')\).  This homomorphism is surjective on
adelic points and on rational points.  To check the latter
assertions directly when \(q=1\), let \(e\) be the grade-one
isotropic vector.  For a prescribed row \(b\), choose \(y\in X\)
with \(h(y,x)=c^{-1}b_x\) on the standard basis of \(X\).
The Eichler map
\begin{equation}
 z\longmapsto z+h(y,z)e
           -h(e,z)\bigl(y+\tfrac12h(y,y)e\bigr)
 \label{eq:local-p20-8}
\end{equation}
is unitary, raises the grading, and has row \(b\).
It depends continuously on \(b\), and has rational entries for
rational \(b\).  The case \(q=0\) is immediate.

Normalize the quotient measure on \([N_Y]\) to mass one.
Its pushforward by the row is invariant under every translation
of \(\mathbb A_E^{q\times X}/E^{q\times X}\): right translation
by \eqref{eq:local-p20-8} realizes that translation of the row, and unipotent
groups are unimodular.  Thus the pushforward is precisely Haar
probability.  Integrating first on \([N_Y]\) gives \(M(h)\).
Quotient integration then proves \eqref{eq:local-p20-7}.
Every integral used here is an integral of a continuous
function on a compact rational quotient and is absolutely
convergent.
\proofcode{}{\rangeref{Lib/Weil/Periods/BesselIntegral}{L130-L203}{BesselIntegral},
\rangeref{Lib/Weil/Periods/BesselIntegral}{L273-L519}{BesselIntegral}}
\end{proof}

\begin{checkpointlemma}[Exact intertwining of the pair zero term]
\label{pair20-zero-intertwining}
For arbitrary automorphic characters \(a,b\) of \(U(1)\), the
original triple Weil actions satisfy
\begin{equation}
 \mathcal Z_D\,
   \omega^{\mathrm{tr}}_{a,b}
     (i_Y(g),i_{Y'}(h),i_{Y''}(k))
  =\omega^{\mathrm{tr}}_{a,b}(g,h,e_D(k))\,\mathcal Z_D .
 \label{eq:local-p20-9}
\end{equation}
There is no extra character or modulus in this formula.
\end{checkpointlemma}

\begin{proof}
Let \(n_0,n_1,n_2\) be the ranks of \(V,V',V''\);
let \(d_0,d_1,d_2\) be those of \(X,X',X''\).
Let \(r\) be the number of positive-grade basis vectors in
\(V^-\oplus V''\).  The rank identities are
\begin{equation}
 n_1=d_1+s',\qquad
 n_0+n_2=d_0+d_2+2r+2q,\qquad
 s'\ {\rm even},\quad n_0+n_2\ {\rm even}.
 \label{eq:local-p20-10}
\end{equation}
Before either zero term, write \(d_g,d_h,d_k\) for the three
determinants.  The character part of the triple action is
\begin{equation}
 \frac{a(d_h)}{a(d_g)}\,\frac{b(d_k)}{b(d_h)}
 \;\upsilon\!\left(
 d_g^{\lceil n_1/2\rceil}
 d_h^{-(n_0+n_2)/2}
 d_k^{\lfloor n_1/2\rfloor}\right).
 \label{eq:local-p20-11}
\end{equation}
Indeed, the two rank-twisted pair actions give their two
character ratios, and the adjoint flip contributes
\(\upsilon(d_g^{n_1}d_h^{-n_0})\).
Expanding the three factors gives exactly \eqref{eq:local-p20-11}.

The group element on \(V^-\oplus V''\) acts only in grade
zero.  Its determinant is \(d_gd_k\).
On positive-degree maps from \(V'\), it acts with determinant
\begin{equation}
                    (d_gd_k)^{s'/2}d_h^{-r}.
 \label{eq:local-p20-12}
\end{equation}
To see this, its target action occurs once for every negative
string grade of \(V'\), of which there are \(s'/2\);
the inverse source action of \(h\) occurs once for every
positive target grade, of which there are \(r\).
All other diagonal blocks are identities.  The zero-slice law
in the mixed model contributes the inverse of \(\upsilon\)
at \eqref{eq:local-p20-12}.  Its modulus part is one, because all three
determinants are norm-one ideles.  This law follows directly by
change of variables in a Schr\"odinger model: a Levi
substitution on the isotropic coordinate has its usual
half-density and splitting-character multiplier; the
unipotent radical fixes the zero slice.
Removal of the \(q\) hyperbolic planes contributes
\(\upsilon(d_h)^q\), by applying the same formula to their
isotropic frame, on which \(h^{-1}\) occurs \(q\) times.

Thus the three exponents in \eqref{eq:local-p20-11} become
\[
 \left\lceil\frac{n_1}{2}\right\rceil-\frac{s'}2,\quad
       -\frac{n_0+n_2}{2}+r+q,\quad
 \left\lfloor\frac{n_1}{2}\right\rfloor-\frac{s'}2.
\]
By \eqref{eq:local-p20-10}, these are
\(\lceil d_1/2\rceil,-(d_0+d_2)/2,\lfloor d_1/2\rfloor\),
the exponents for the definite triple.  The two character
ratios are unchanged since \(e_D\) preserves determinants.
The complement action is the required action by the
intertwining requirement in \eqref{eq:local-p20-1}.  This proves \eqref{eq:local-p20-9}.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/EdgePairEvaluation}{L879-L978}{EdgePairEvaluation}}
\end{proof}

\begin{checkpointproposition}[Two constant terms give the translated zero term]
\label{pair20-two-constant-terms}
For \(f\in\mathcal S(\operatorname{Hom}(V,V'))\), write
\begin{equation}
 C_{Y,Y'}^a(f;g,h)
  =\mathop{\mathrm{mean}}_{u\in L_+(\mathbb A)/L_+(E)}
      \theta\!\left(\rho(u)\rho(T)
           \omega^a(g,h)f\right),
 \label{eq:local-p20-13}
\end{equation}
where \(L_+\) consists of the positive-degree maps and
\(\omega^a\) has the original rank-twisted characters.
Let \(W\) be a continuous, rational-invariant function on
\(B_Y\), transforming under \(N_Y\) by its generic character.
There is one constant
\begin{equation}
             z_D=\kappa_Y\kappa_{Y'}z_\theta^{-1}\ne0
 \label{eq:local-p20-14}
\end{equation}
such that, for every \(a,b,f,f',k,W\),
\begin{align}
 &\int_{[B_{Y'}]}\int_{[B_Y]}
       W(g)C_{Y,Y'}^a(f;g,h)
             C_{Y',Y''}^b(f';h,i_{Y''}k)\,dg\,dh
 \nonumber\\
 &\quad =
 z_D\int_{[U(X)]}W(i_Yg)
       \int_{[U(X')]}
          \theta\!\left(
           \omega^{\mathrm{tr}}_{a,b}(g,h,e_Dk)
             \mathcal Z_D\bigl(\rho(S)(f\boxtimes_{\!a}f')\bigr)
                  \right)\,dh\,dg .
 \label{eq:local-p20-15}
\end{align}
All integrals in this identity are absolutely convergent.
The constant is independent of both characters and both data.
\end{checkpointproposition}

\begin{proof}
First suppress all unitary actions.  Adjoint and block
concatenation give an additive bijection
\[
 L_+(\operatorname{Hom}(V,V'))\oplus
 L_+(\operatorname{Hom}(V',V''))
 \longrightarrow
 L_+(\operatorname{Hom}(V',V^-\oplus V'')),\qquad
 (u,u')\longmapsto (u^\dagger,u').
\]
Adjoint preserves degree, because the hermitian forms pair
opposite grades.  This map preserves rational points and
pushes the product Haar probability to Haar probability.
Equation \eqref{eq:local-p20-4} therefore gives, at arbitrary \(w,w'\),
\begin{equation}
 C(f;w)C(f';w')
   =z_\theta^{-1}
       \left[\mathcal Z_{D_+}
           \bigl(\rho(w^\dagger,w')(f\boxtimes_{\!a}f')\bigr)
       \right](0).
 \label{eq:local-p20-16}
\end{equation}
The notation \(C(f;w)\) means the mean in \eqref{eq:local-p20-13} with
\(T\) replaced by \(w\).  There is no Jacobian in \eqref{eq:local-p20-16},
since these are probability means.

Now let \(n\in N_{Y'}\), in rational coordinates.  Put
\(b(n)_{a,x}=c(n-1)_{a,x}\) for the selected grade-one rows.
The matrix \(S(n-1)\) has nonnegative degree.
Its degree-zero part is precisely
\(i_+k_{\rm pl}b(n)\): only the columns of \(X'\) can have
degree zero, and the stipulated grade-one columns of \(S\)
in \eqref{eq:local-p20-1} give their values.  Thus, for some positive-degree
vector \(v(n)\),
\begin{equation}
                S(n-1)=k_+v(n)+i_+k_{\rm pl}b(n).
 \label{eq:local-p20-17}
\end{equation}
The images of \(k_+\) and \(i_+\) are orthogonal, so the
Heisenberg phase between these two summands is one.
The other potential phase is also one, because
\begin{equation}
        S^\dagger S=-TT^\dagger+T'^\dagger T'=0.
 \label{eq:local-p20-18}
\end{equation}
Both products in the middle are the shift matrix of \(Y'\):
their string coefficients agree because \(Y,Y'\) have the
same \(c\).  This remains true for the last pair, where the
middle string is empty.
Since \(\mathcal Z_{D_+}\) is invariant under translation
by \(k_+v(n)\), \eqref{eq:local-p20-16}--\eqref{eq:local-p20-18} imply
\begin{align}
 &C(f;n^{-1}T)C(f';T'n)
 \nonumber\\[-2pt]
 &\qquad =
 z_\theta^{-1}
   \left[\mathcal Z_{D_+}
           \bigl(\rho(S)(f\boxtimes_{\!a}f')\bigr)
   \right](k_{\rm pl}b(n)).
 \label{eq:local-p20-19}
\end{align}
The identity \((n^{-1}T)^\dagger=T^\dagger n\) gives \(Sn\) for the
joined translated vector on the left.

We next remove the first unipotent integral.
All grades of \(Y\) are even, so every \(u\in N_Y\)
has \(u-1\) of degree at least two.  Hence
\(T(u-1)\) has positive degree.  The substitution law for the
zero slice and the Heisenberg multiplication law give
\begin{equation}
 C_{Y,Y'}^a(f;u g,h)
       =\beta(Tu,T)^{-1}C_{Y,Y'}^a(f;g,h),\qquad
 W(ug)=\beta(Tu,T)W(g).
 \label{eq:local-p20-20}
\end{equation}
The second identity uses \(T^\dagger T=\mathfrak e_Y\),
the shift defining the generic character.  Their product is
unipotent-invariant.  Lemma~\ref{pair20-bessel-mean}, with
empty row, replaces its integral on \([B_Y]\) by
\(\kappa_Y\) times the integral on \([U(X)]\).

Fix such a \(g\).  In the remaining Bessel integral,
left multiplication \(h\mapsto n h\) moves the two
frequencies to \(n^{-1}T,T'n\).  To justify this substitution
without assuming a rational \(n\), observe that \(n\) fixes
the complement modulo the positive-degree frame and acts
unitriangularly on that frame.  The zero-slice law therefore
has determinant and scalar one.  Formula \eqref{eq:local-p20-19} applies
to the two already translated data.
Lemma~\ref{pair20-bessel-mean} for the row \(b(n)\) now
averages precisely along \(k_{\rm pl}\).  Composition of the
two zero terms leaves \(\mathcal Z_D\).
The \(U(X)\), \(U(X')\), \(U(X_0)\) actions fix both string
maps, and their joined action is the triple action.
Lemma~\ref{pair20-zero-intertwining} moves that action
through \(\mathcal Z_D\).  The remaining expression is
\eqref{eq:local-p20-15}, with the constant \eqref{eq:local-p20-14}.

Both Bessel rational quotients and both definite unitary
quotients in this calculation are compact.
The integrands are continuous and invariant under the rational
points of each integration variable; invariance follows by
rational substitution in the positive-degree means and in
theta.  They are therefore bounded on compact sets of
representatives.  This proves absolute integrability, justifies
the indicated order changes, and proves the claim for all
vectors in the reproducing model by continuity.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/UnfoldingStages}{L245-L358}{UnfoldingStages},
\rangeref{New/UpperBound/Seesaw/UnfoldingStages}{L360-L552}{UnfoldingStages}}
\end{proof}

\begin{checkpointlemma}[Compact polynomial theta coefficients]
\label{pair20-compact-coefficient}
Let \(U(A)\to U(B)\) be one of the original definite lifts,
with its fixed nonzero jet scale and its fixed level
normalization.  Let the automorphic characters vary with
fixed archimedean weights, and let \(K_\eta(\Phi)\) be the
original algebraic theta lift for the finite datum \(\Phi\).
For every real Fock polynomial \(P\) and linear form \(t\)
on the values of source forms there is one linear form \(t_P\)
on the values of target forms such that
\begin{equation}
 \int_{[U(A)]}
     \operatorname{coeff}_t(\phi;g)
       \theta\bigl(\omega_\eta(g,h)(P\otimes\Phi)\bigr)\,dg
     =\operatorname{coeff}_{t_P}
                  (K_\eta(\Phi)\phi;h)
 \label{eq:local-p20-21}
\end{equation}
for all \(\eta,\Phi,\phi,h\).  In particular \(t_P\)
is independent of the finite character and finite datum.
\end{checkpointlemma}

\begin{proof}
Here \(\operatorname{coeff}_t(\phi;g)
=t(\pi_A(g_\infty)^{-1}\phi(g_f))\), with the original
conjugate Weyl representation \(\pi_A\).
At each infinite place, polynomial functions on the matrix
space have the Cauchy decomposition
\begin{equation}
 \operatorname{Sym}^{d}(B\otimes A^*)
    =\bigoplus_{\lambda\vdash d}
         S_\lambda B\otimes S_\lambda A^*,
 \qquad \ell(\lambda)\le\min(\dim A,\dim B).
 \label{eq:local-p20-22}
\end{equation}
This is a decomposition with multiplicity one: apply the
commuting actions of the two general linear groups to the
standard bitableaux, or equate coefficients in the Cauchy
identity and use complete reducibility of their compact forms.
The fixed determinant twists do not alter the multiplicities.
The lift-weight condition on the original edge says exactly
that the source type selects the target type defining
\(K_\eta\).  Integration over \(U(A)_\infty\), by Schur
orthogonality, kills every other source type in \eqref{eq:local-p20-22}.
The surviving projection is a finite linear combination of
the standard Schur coefficient polynomials defining the
jet matrix of \(K_\eta\).

This statement also verifies the normalization in \eqref{eq:local-p20-21}.
In a tableau basis, the matrix coefficient of a Schur
coefficient polynomial is its Taylor functional at the fixed
jet scale, divided by the appropriate fixed power of that
scale.  The compact source integral contributes
\((\dim \pi_A)^{-1}\).  Passing from the adelic quotient
integral to the normalized finite class integral contributes
the fixed reciprocal of the level index.  These are numbers
depending on the real polynomial, weights, scale and level,
and they are absorbed into \(t_P\).
No finite datum is rescaled: the remaining class sum is
exactly the class sum defining \(K_\eta(\Phi)\).

For a highest source coefficient the preceding projection
gives \eqref{eq:local-p20-21} directly.  Its compact translates span the
dual of the source Weyl module, by irreducibility, so the
formula follows for every \(t\) by linearity.  The real pair
action in this calculation depends on \(\eta\) only through
the prescribed archimedean weights.  The same projection
coefficients therefore work simultaneously for the entire
family of finite characters.  The compact rational quotient
makes all displayed integrals absolutely convergent.
\proofcode{}{\rangeref{Lib/Weil/CompactLift/DefiniteThetaLift}{L195-L240}{DefiniteThetaLift},
\rangeref{Lib/Weil/CompactLift/DefiniteThetaLift}{L272-L351}{DefiniteThetaLift}}
\end{proof}

\begin{checkpointproposition}[One coefficient functional for a double definite lift]
\label{pair20-double-lift}
Let \(K_\eta,K'_\eta\) be two consecutive original definite
lifts with common middle type.  Their characters have fixed
archimedean weights. Put
\[
 L_\eta(\Phi\otimes\Phi')\phi
              =K'_\eta(\Phi')K_\eta(\Phi)\phi .
\]
For every \(u\) in the archimedean \(L^1\) Fock model on
\(\operatorname{Hom}(X',X^-\oplus X'')\) of Lemma~\ref{pair20-mixed-model}
and every source linear form \(t\), there is one target linear form \(l\) such
that
\begin{align}
 &\int_{[U(X)]}\operatorname{coeff}_t(\phi;g)
       \int_{[U(X')]}
         \theta\bigl(\omega^{\mathrm{tr}}_{a_\eta,b_\eta}
                    (g,h,k)(u\otimes A(y))\bigr)\,dh\,dg
 \nonumber\\
 &\hspace{45mm}
       =\operatorname{coeff}_l(L_\eta(y)\phi;k)
 \label{eq:local-p20-23}
\end{align}
for every \(\eta,y,\phi,k\).  The functional \(l\) may be
chosen to depend continuously and bilinearly on \(u,t\).
It has no dependence on \(\eta,y,\phi,k\).
\end{checkpointproposition}

\begin{proof}
For a polynomial on the joined matrix space, split its
variables into the two blocks and write it as a finite sum
of products \(P Q\).  Under the adjoint flip the variables of
\(P\) are transposed into the first block; no new finite
datum appears.  For \(y=\Phi\otimes\Phi'\), \eqref{eq:local-p20-4} and
the joined Weil action identify the integrand with
\(z_\theta\) times the product of the two original theta
kernels.  Apply Lemma~\ref{pair20-compact-coefficient}
first to \(P,t\), then to \(z_\theta Q,t_P\).
Fubini gives \eqref{eq:local-p20-23}.  Finite linearity gives the result
for every polynomial and every algebraic tensor \(y\).

To obtain one functional for all finite characters for a general
archimedean vector, let \(\mathcal I\) be the
set of all tuples \((\eta,y,\phi,k)\), and consider the
linear map
\begin{equation}
 \Lambda:W_{X''}^*\longrightarrow\mathbb C^{\mathcal I},
 \qquad
 \Lambda(l)_{\eta,y,\phi,k}
       =\operatorname{coeff}_l(L_\eta(y)\phi;k).
 \label{eq:local-p20-24}
\end{equation}
The coordinate evaluations span the dual of \(E=\operatorname{im}\Lambda\),
since their common kernel in \(E\) is zero. Choose \(\dim E\) of them as
a basis. The corresponding values determine a unique element of \(E\),
and a fixed linear section of \(\Lambda\) lifts it to \(W_{X''}^*\).
Apply these two linear maps to the selected double integrals to define
\(l(u,t)\). Each integral is linear in \(t\) and continuous in \(u\):
both quotients are compact, the theta functional is bounded, and the
Weil operators are uniformly bounded on compact sets of representatives.
Since the space of \(t\)'s is finite dimensional, \(l\) is continuous
and bilinear. For polynomial \(u\), the preceding calculation shows
that \(\Lambda(l(u,t))\) agrees with the double integral at every coordinate.

To pass to all \(u\), write the Fock vector as an entire function
in the signed holomorphic coordinates times its Gaussian.
Simultaneous circle rotations act isometrically on \(L^1(dz)\)
and continuously by density of compactly supported continuous functions.
Their Fej\'er means converge to \(u\) in \(L^1\)
\cite[Ch.~I, \S2, p.~10]{katznelson}. The Fourier components are the
homogeneous Taylor polynomials times the Gaussian, so each Fej\'er mean
is a polynomial Fock vector. Passing to the limit at each coordinate
proves \eqref{eq:local-p20-23}.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/UnfoldingStages}{L76-L236}{UnfoldingStages}.
Here finitely many evaluations determine the target functional on a
fixed complement of \(\ker\Lambda\)}
\end{proof}

\begin{checkpointlemma}[The archimedean vector and the finite evaluation]
\label{pair20-original-evaluation}
Fix the archimedean points \(\xi_j\) of the lower chain,
and, for the last space of a pair, a fixed archimedean
point \(x\).  The two prescribed edge data are
\[
              f_{\eta,j}=u_j\otimes\Upsilon_{\eta,j},
\]
where \(u_j\) is the fixed joint harmonic and
\(\Upsilon_{\eta,j}\) the original inclusion point datum.
Move them by
\((\xi_{2i},y_{2i}),(\xi_{2i+1},y_{2i+1})\) and by
\((\xi_{2i+1},y_{2i+1}),(x,y_{2i+2})\), respectively,
using their prescribed twisted pair actions.
There is a real Fock vector \(v_{\xi,x,i}\), independent
of \(\eta\) and of all \(y_j\), for which the joined,
\(S\)-translated and cut-down datum is exactly
\begin{equation}
 \mathcal Z_D\bigl(\rho(S)
              (f^{\rm moved}_{\eta,2i}
                   \boxtimes_{\!a}
               f^{\rm moved}_{\eta,2i+1})\bigr)
      =v_{\xi,x,i}\otimes A(E_{\eta,y,i}),
 \label{eq:local-p20-25}
\end{equation}
where
\begin{equation}
 E_{\eta,y,i}
    =D.\operatorname{finEval}\!
       \left(\Upsilon^{\rm moved}_{\eta,2i}
                    \boxtimes_{\!a}
             \Upsilon^{\rm moved}_{\eta,2i+1}\right)
 \label{eq:local-p20-26}
\end{equation}
is the finite evaluation \texttt{evaluatedDatum} of
Theorem~\ref{seesaw20-evaluated-tensor}, with the scalar and finite
translations specified there.
\end{checkpointlemma}

\begin{proof}
An adelic pair action on \(u\otimes\Phi\) is the tensor
of its real pair action on \(u\) and its finite pair
action on \(\Phi\).  The real action of a chain character
has fixed weight; its weight-zero tame twist contributes
one at infinity.  Thus the two moved real vectors depend
only on \(\xi,x\).  Their joining has the same property.
Apply \eqref{eq:local-p20-5} with the fixed \(w=S\).

By the definition of finite evaluation,
\begin{equation}
 A\,D.\operatorname{finEval}(F)
    =\mathcal Z_{D,f}\!
          \left(\rho_f(\operatorname{finCoord}S)F\right)
 \label{eq:local-p20-27}
\end{equation}
for every joined finite datum \(F\).
This equality follows from the inverse of \(A\) in
Lemma~\ref{pair20-mixed-model}; both finite operators
preserve its range.  It is an equality of vectors, with
all original semicharacters and the \(\alpha^{-1}\)
coordinate factor.  Substitution gives \eqref{eq:local-p20-25}.
The real vector depends continuously on \(\xi,x\),
by continuity of the Weil action and of the mixed-model
operators.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/EdgePairEvaluation}{L842-L876}{EdgePairEvaluation},
\rangeref{New/UpperBound/Seesaw/EdgePairEvaluation}{L1184-L1196}{EdgePairEvaluation},
\rangeref{New/UpperBound/Seesaw/UnfoldingStages}{L716-L750}{UnfoldingStages}}
\end{proof}

\begin{checkpointtheorem}[Even unfolded stages as coefficients of the upper chain]
\label{pair20-stage-coefficient}
Set \(m=2\varrho+2\).  Fix a source linear form \(t\)
and archimedean tuple \(\xi\).
For every \(i\) with \(2i\le2\varrho+1\), there is one
linear form \(l_{i,t,\xi}\) on the values of forms on
\(X_{2i}\) such that
\begin{equation}
 \mathcal W^{\eta,t,\phi,\xi,y}_{2i}
    =\operatorname{sourceFn}_{Y_{2i}}
        \left(l_{i,t,\xi},
          \operatorname{doubleLiftChain}_{\eta}
                    (E_{\eta,y,\bullet},i)\phi\right).
 \label{eq:local-p20-28}
\end{equation}
The unfolded function on the left (\texttt{unfoldStageOn} in Lean)
is defined recursively by \eqref{eq:local-p20-29}; the source
function on the right is given by \eqref{eq:local-p20-30}.
The equality holds simultaneously for all tame characters
\(\eta\), source forms \(\phi\), and finite tuples \(y\).
Equation~\eqref{eq:local-p20-26} gives the finite data on the right.
The linear forms can be chosen continuously in \(\xi\)
and linearly in \(t\).
\end{checkpointtheorem}

\begin{proof}
Write \(R_j=B_{Y_j}\), and let \(g_j=(\xi_j,y_j)\).
The functions being asserted equal have the following
definitions:
\begin{equation}
 \begin{aligned}
 \mathcal W_0&=\operatorname{sourceFn}_{Y_0}(t,\phi),\\
 U_{j+1}(h)
       &=\int_{[R_j]}\mathcal W_j(r)\,
          C_{Y_j,Y_{j+1}}^{a_j}
                     (f_{\eta,j};r g_j,h)\,dr,\\
 \mathcal W_{j+1}(r)&=U_{j+1}(r g_{j+1}).
 \end{aligned}
 \label{eq:local-p20-29}
\end{equation}
The source function is
\begin{equation}
 \operatorname{sourceFn}_Y(l,\psi)(n\,i_Y(h))
     =\psi_Y(n)\,
                   l\bigl(\pi_X(h_\infty)^{-1}\psi(h_f)\bigr).
 \label{eq:local-p20-30}
\end{equation}
For an odd string, \(N_Y=N_Y^{\ge2}\), so this is the
unique equivariant function with the given values on \(U(X)\).

We first record that \eqref{eq:local-p20-29} remains equivariant at each
stage.  Its continuity follows by integration of a
continuous bounded-functional family on a compact rational
quotient.  Rational invariance follows by rational
substitution in \eqref{eq:local-p20-13}.
If \(n-1\) raises grades by at least two on the target,
then \((n-1)T\) has positive degree.  Moving it through
the zero term gives the phase
\(\beta(nT,T)\).  Since \(TT^\dagger\) is the target
shift matrix when the two generic constants agree, this
phase is exactly \(\psi_{Y_{j+1}}(n)\).
It factors out of the integral in \eqref{eq:local-p20-29}.
Thus every \(\mathcal W_j\) is equivariant.  This argument
uses the target's group \(N^{\ge2}\) even when its string
length is even; it does not wrongly assert that the
character is defined on its entire unipotent group.

The assertion for \(i=0\) holds with \(l_0=t\).
Suppose it holds for \(i\).  Evaluate
\(\mathcal W_{2i+2}\) on \(i_{Y_{2i+2}}(k)\) and
insert twice the definition \eqref{eq:local-p20-29}.
Associativity of the Weil action moves the three
fixed outer points into the two data.  The resulting
double Bessel integral is exactly \eqref{eq:local-p20-15}.
By \eqref{eq:local-p20-25}, its datum is
\(v_{\xi,\xi_{2i+2},i}\otimes A(E_{\eta,y,i})\).
Apply Proposition~\ref{pair20-double-lift} with
real vector \(z_Dv_{\xi,\xi_{2i+2},i}\) and linear form
\(l_i\).  It gives one \(l_{i+1}\), independent of
\(\eta,\phi,y\), and the resulting form is precisely
the next pair of original algebraic lifts applied to
the preceding double lift.

For \(i+1\le\varrho\), the middle pair has
\(e_D=\mathrm{id}_{U(X_{2i+2})}\), and its target
string is odd.  Equivariance and \eqref{eq:local-p20-30} extend the
identity from \(U(X_{2i+2})\) to all of \(R_{2i+2}\).
This is \eqref{eq:local-p20-28}.  The continuity and linearity choices
in Proposition~\ref{pair20-double-lift} and
Lemma~\ref{pair20-original-evaluation} give the final
assertion by induction.  All pair integrals in the
induction are the absolutely convergent compact integrals
already justified above.
\proofcode{}{\rangeref{Lib/Weil/Periods/Equivariant}{L274-L421}{Equivariant},
\rangeref{Lib/Weil/Periods/ConstantTerm}{L844-L910}{ConstantTerm},
\rangeref{New/UpperBound/Seesaw/UnfoldingStages}{L754-L823}{UnfoldingStages}}
\end{proof}

\begin{checkpointcorollary}[The altered terminal grading]
\label{pair20-terminal-coefficient}
Keep \(t,\xi\), and take any compatible last grading \(Y\)
in a pair \(Y_{2i},Y_{2i+1},Y\), together with pair data \(D\)
such that the \emph{original}
\(\operatorname{doubleLiftEvalY}(i)\) equals \(D.\operatorname{finEval}\).
Fix an archimedean point \(x\) of the last space.
There is a linear form \(l=l(t,\xi,x)\), independent
of \(\eta,\phi,y,k\), such that
\begin{equation}
 U_{2i+2}^{Y}\bigl(i_Y(k)(x,y_{2i+2})\bigr)
  =\operatorname{coeff}_{l}
       \left(\operatorname{doubleLiftChain}_{\eta}
                    (E_{\eta,y,\bullet},i+1)\phi;\ e_D(k)\right).
 \label{eq:local-p20-31}
\end{equation}
This includes \(i=\varrho\), the last pair with an empty
string and \(q=0\).  It requires no odd-string uniqueness
assertion at that empty terminal string.
\end{checkpointcorollary}

\begin{proof}
Apply \eqref{eq:local-p20-28} at \(2i\), then repeat the two integral
calculation in its proof with \(x\) in place of
\(\xi_{2i+2}\), using \eqref{eq:local-p20-25}.  The conclusion is the
coefficient at \(e_D(k)\) furnished by \eqref{eq:local-p20-23}.
The identification of finite data is exactly the stated
equality of finite evaluation maps.  No extension from
the terminal Levi to a larger Bessel group is needed.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/UnfoldingStages}{L825-L853}{UnfoldingStages}}
\end{proof}

\begin{checkpointproposition}[The terminal coefficient and the restriction map]
\label{pair20-terminal-pairing}
At \(m=2\varrho+2\), the last lower space \(Y_m\) is
definite of rank \(\dim X_m-1\).
Let \(B:W_{X_m}\to W_{Y_m}\) be the original integral
branching matrix, and put
\begin{equation}
 \delta_N=\prod_\tau
        \Phi_\tau(\overline{\pi_N})^{\,b_\tau}\ne0,
 \qquad d_Y=\dim W_{Y_m}.
 \label{eq:local-p20-32}
\end{equation}
Thus the restriction map, in algebraic-form coordinates,
is
\begin{equation}
       (\operatorname{res}\psi)(h)
            =\delta_N^{-1}B\,
                      \psi(\operatorname{diag}(h,1)).
 \label{eq:local-p20-33}
\end{equation}
For every linear form \(l\) on \(W_{X_m}\), there is a
constant \(C_l\), depending only on \(l\) and the fixed
real data, with the following property.
If \(F\) on the last group satisfies
\begin{equation}
 F(i_{Y_m}k)
     =\operatorname{coeff}_l
                       (\psi;\operatorname{diag}(k,1)),
 \label{eq:local-p20-34}
\end{equation}
then, for every form \(x\) of the prescribed last lower type,
\begin{equation}
 \int_{[U(Y_m)]}F(g)\overline{x(g)}\,dg
       = C_l\,d_Y\,\delta_N\,
                         \langle x,\operatorname{res}\psi\rangle .
 \label{eq:local-p20-35}
\end{equation}
The scalar can be zero.  It is independent of the tame
character, the finite datum, \(x\), and \(\psi\).
\end{checkpointproposition}

\begin{proof}
The last grading has no string.  Its \(i_{Y_m}\) is a
relabeling of the entire definite group, and its rational
Bessel subgroup is the rational unitary group.
Consequently \eqref{eq:local-p20-34} specifies \(F\) everywhere and
there is no further noncompact integral.

Let \(v_Y\) be the fixed unit highest vector used to pass
between algebraic and automorphic forms on \(Y_m\).
With the fixed compact Haar normalization, form the map
\begin{equation}
 A_l(w)=\int_{U(Y_m)_\infty}
       \pi_Y(a)v_Y\;
       l\!\left(\pi_X(\operatorname{diag}(a,1))^{-1}w\right)
                  \,da .
 \label{eq:local-p20-36}
\end{equation}
Change of variable proves
\(A_l\pi_X(\operatorname{diag}(b,1))=\pi_Y(b)A_l\).
The restriction of an irreducible polynomial representation
of \(U(n)\) to \(U(n-1)\) has multiplicity one at each
interlacing highest weight.  In tableau coordinates this
can be checked by removing the entries \(n\): they form
a horizontal strip, and the remaining tableau determines
the unique copy of each permitted highest weight.
Determinant twists preserve this multiplicity.
The prescribed type of \(Y_m\) is exactly the interlacing
type of the nonzero original matrix \(B\).
It follows that \(A_l=C_lB\), with \(C_l\) depending
linearly on \(l\).

Write \(x_{\rm alg}\) for the algebraic form corresponding
to \(x\).  Unitarity gives
\[
 \overline{x(a,h)}
       =\langle x_{\rm alg}(h),\pi_Y(a)v_Y\rangle .
\]
Insert \eqref{eq:local-p20-34} and integrate over \(a\).  Equation
\eqref{eq:local-p20-36} shows that the result is
\begin{equation}
 C_l\,\operatorname{classMean}_{h}
      \left\langle x_{\rm alg}(h),
           B\psi(\operatorname{diag}(h,1))\right\rangle .
 \label{eq:local-p20-37}
\end{equation}
Schur orthogonality for the highest coefficient gives
the Petersson pairing of two forms of this type as
\(d_Y^{-1}\) times their algebraic class pairing.
Using \eqref{eq:local-p20-33}, \eqref{eq:local-p20-37} is therefore
\(C_ld_Y\delta_N\langle x,\operatorname{res}\psi\rangle\),
as asserted.  A different fixed compact Haar mass is
absorbed into \(C_l\); the quotient and class measures
are otherwise the original ones.
All integrations are on compact quotients.  In particular,
the argument neither averages over finite characters nor
changes the integral branching matrix or its
\(\pi_N\)-factor from
Theorem~\ref{analytic20-restriction}.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/SeesawIdentity}{L65-L157}{SeesawIdentity}}
\end{proof}

Equations~\eqref{eq:local-p20-28}, \eqref{eq:local-p20-31}, and
\eqref{eq:local-p20-35} identify the even stages and terminal
coefficient of the recursion \eqref{eq:local-p20-29}. To integrate
these functions over the full Bessel quotients we must also determine
their support.

\subsection{Frequency support and the split-level obstruction}
\label{support20-section}

Write
\(\widehat{\mathcal O}=\prod_w\mathcal O_{E_w}\),
\(\alpha\) for the self-duality idele of the Weil datum,
\(h\) for the chosen-level idele, and \(\mathbf q\) for the finite
idele generating the tame ideal \(Q\). Put
\[
       \mathfrak a=\alpha/\bar h,\qquad
       b=h\mathbf q,\qquad \pi\bar\pi=N .
\]
Thus \(b\) generates the chosen level times the tame modulus,
and
\begin{equation}
                   \frac{\bar b}{\alpha}
                         =\frac{\bar{\mathbf q}}{\mathfrak a}.
 \label{support20-scale}
\end{equation}
The support of \(\pi\) is denoted by \(P\).
Its places are split, are disjoint from their conjugates,
and have valuation one on \(\pi\).
Neither \(Q\) nor the old chosen level meets \(P\cup\bar P\).

For a graded space \(Y=D\perp H_s\), the string basis is
\(e_0,\ldots,e_{s-1}\), of grades \(s-1-2i\);
the definite block \(D\) has grade zero.
The Gram matrix pairs \(e_i\) with \(e_{s-1-i}\) to one,
except that the middle vector for odd \(s\) has norm \(-N\).
Let \(\operatorname{pr}_H\) be the orthogonal projection to
the string.  For a finite point \(x\), put
\[
 L(x)=xL(1),\qquad
 L(x)^-=L(x)\cap H_s,\qquad
 L(x)^+=\operatorname{pr}_H L(x),
\]
where \(x\) is read in rational coordinates.
The Bessel group \(R_Y\) fixes each string vector of
nonnegative grade modulo vectors of higher grade.
All its matrices preserve the grade filtration.

\begin{checkpointlemma}[Duality and a graded representative]
\label{support20-graded}
The lattices \(L(x)^-\) and \(L(x)^+\) are dual in \(H_s\).
In particular
\begin{equation}
 cL(x)^-\subseteq L(x')^-
       \quad\Longrightarrow\quad
 \bar cL(x')^+\subseteq L(x)^+ .
 \label{support20-dual}
\end{equation}
Every finite Bessel orbit contains a graded lattice:
there is a grade-raising unipotent isometry \(u\in R_Y\)
such that \(L(ux)\) contains the homogeneous part of each
of its vectors.
\end{checkpointlemma}

\begin{proof}
The prescribed finite frame is orthonormal, so \(L(x)\)
is self-dual.  A string vector pairs integrally with
\(\operatorname{pr}_HL(x)\) precisely when it pairs
integrally with \(L(x)\); this proves
\((L(x)^+)^\vee=L(x)^-\).
Conversely \(L(x)\cap H_s\) is saturated in \(L(x)\)
at every place.  An integral linear functional on this
intersection extends to \(L(x)\): extend a primitive
basis over the local discrete valuation ring.
Self-duality realizes the extended functional by an
element of \(L(x)\); its string projection gives the
required dual vector.  These local constructions assemble
over \(\widehat{\mathcal O}\).  This proves the other
duality and \eqref{support20-dual}.

For the integral Iwasawa decomposition, write \(w_i\) for the grades, \(J\) for the rational Gram
matrix, and \(Z\) for the orthonormal frame of \(L(x)\).
Hermite reduction adapted to the flag of the grades gives
a basis \(b=Zk\), \(k\in\operatorname{GL}(\widehat{\mathcal O})\),
such that \(b\) and \(b^{-1}\) do not lower grades.
Indeed, successively choose bases of the intersections
of the lattice with the flag; each such intersection is
saturated in the next one, so its basis extends.
This is ordinary triangular elimination over each local
discrete valuation ring.  The choices are integral
outside finitely many places and hence adelic.

Set \(G=b^*Jb=k^*k\).
It is integral and unimodular, with
\[
 G_{ij}=0\quad(w_i+w_j>0),\qquad
 (G^{-1})_{ij}=0\quad(w_i+w_j<0).
\]
Let \(G_0\) retain just the entries \(w_i+w_j=0\).
Taking degree-zero parts is multiplicative for matrices
which preserve the appropriate filtrations; applying
this to \(G^{-1}G=1\) shows that \(G_0\) is unimodular.
It is Hermitian.  By the integral orthonormalization in
Lemma~\ref{cut20-primitive-witt}, choose
\(m\in\operatorname{GL}(\widehat{\mathcal O})\) with
\(m^*G_0m=1\).
For the columns indexed by \(w_i\ge0\), left inverses are given by
the corresponding rows of \(m\) for \(m^{-1}\) and of \(k^{-1}\)
for \(k\). These rows are integral. The two column matrices have
the same Gram matrix since \(G_0\) and \(G\) agree on those indices.
The primitive integral Witt extension in that lemma
therefore gives an integral unitary matrix \(v\) carrying
those columns of \(m^{-1}\) to the corresponding columns
of \(k\).  Put \(n=k^{-1}vm^{-1}\).  Then
\[
 n^*Gn=G_0,\qquad ne_i=e_i\quad(w_i\ge0).
\]
Moreover \(n-1\) strictly raises grades.
For completeness, if \(w_i\le w_j<0\), use
\(n-1=G^{-1}(Gn-G)\).
A potentially nonzero term of its \(ij\) entry has
\(w_a\ge-w_i\ge-w_j>0\).
The fixed column \(ne_a=e_a\) gives
\((Gn)_{aj}=(G_0)_{aj}\), and \(w_a+w_j\ge0\)
gives \((G_0)_{aj}=G_{aj}\).
Thus that term is zero.  If \(w_j\ge0\), the entire
column of \(n-1\) is zero.

Let \(d\) be the grade-zero part of \(b\).
It is invertible, its inverse being the grade-zero part
of \(b^{-1}\), and \(d^*Jd=G_0\).
Consequently \(v_0=bnd^{-1}\) is an isometry and
\(v_0-1\) raises grades.
Its inverse carries \(L(x)=bn\widehat{\mathcal O}^{\,I}\)
onto \(d\widehat{\mathcal O}^{\,I}\), which is graded
because \(d\) commutes with every grade projection.
Take \(u=v_0^{-1}\).
\proofcode{}{\rangeref{Lib/Weil/Periods/PointLattice}{L304-L425}{PointLattice},
\rangeref{Lib/Weil/Periods/GradedLattice}{L148-L331}{GradedLattice}}
\end{proof}

\begin{checkpointlemma}[The string lines and their quotient]
\label{support20-standard-lines}
For an original nonterminal grading \(Y_j\), \(0\le j<m\),
of string length \(s=m-1-j\), set
\[
 u_s=(\mathfrak a/\bar{\mathfrak a})^{\lfloor(s+2)/2\rfloor},
 \qquad
 \lambda_i=
 \begin{cases}
 u_s,&s\text{ odd},\\
 u_s\mathfrak a^{-1},&s\text{ even},\ 2i<s,\\
 u_s\bar{\mathfrak a},&s\text{ even},\ 2i\ge s.
 \end{cases}
\]
The string intersection in the fixed lattice is
\[
               L(1)^-=\bigoplus_{i<s}\lambda_i
                                  \widehat{\mathcal O}e_i.
\]
Its projection \(L(1)^+\) is the same lattice except
that, for odd \(s\), the middle summand is multiplied
by \(N^{-1}\).
Thus \(L(1)^+/L(1)^-\) is zero for even \(s\).
For odd \(s\) it is supported on \(P\cup\bar P\);
at each of these places it is one-dimensional over
the residue field.

For consecutive original gradings of lengths \(s,s-1\),
the string shift \(T:Y\to Y'\) obeys
\begin{equation}
                        T L(1)^+
                                =\mathfrak a L'(1)^- .
 \label{support20-standard-shift}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Write the definite block as \(D=D_0\oplus Ee_\circ\).
The lattice basis consists of \(e_x\) for
\(x\in D_0\), the vectors \(\lambda_i e_i\), and
\[
 \begin{cases}
 e_\circ,&s\text{ even},\\[2pt]
 \bar\pi^{-1}e_\circ+
       u_s(\pi\bar\pi)^{-1}e_{(s-1)/2},&s\text{ odd}.
 \end{cases}
 \tag{L}
\]
This is the basis used in constructing \(Y_j\);
the orthonormal finite frame differs from it by an
integral invertible matrix.
The odd two-dimensional block has Gram matrix
\[
 \begin{pmatrix}0&-1\\-1&-N\end{pmatrix}
\]
if its second vector is \(u_se_{(s-1)/2}\).
Indeed the first norm is \(N^{-1}-N/N^2=0\),
the mixed product is \(-1\), and the second norm
is \(-N\).  Its determinant is \(-1\).
The other hyperbolic pairs have unit mixed products,
so the full basis is unimodular.  Integral
orthonormalization from Lemma~\ref{cut20-primitive-witt}
therefore constructs the stated frame without
changing this lattice.

Directly from (L), a vector with definite coordinates
zero has all its string coordinates divisible by
\(\lambda_i\).  Projection of the special odd vector
adds precisely \(N^{-1}\lambda_{(s-1)/2}e_{(s-1)/2}\).
This proves the two line formulas.
Since \(N\) is split and squarefree, their quotient at
each place over \(N\) is a residue-field line.
Every nonzero class at one of those places generates it.
The lattice is graded because the only linked
coordinates in (L) both have grade zero.

We check \eqref{support20-standard-shift} without
changing the normalization of the shift.
Let \(c\) be the common generic constant and write
\(\mathfrak e^i\) for the normalized string powers.
Their coefficients relative to \(e_i\) are
\[
 c^{\,i-\lfloor s/2\rfloor}\quad(2i<s),\qquad
 -N c^{\,i-\lfloor(s-1)/2\rfloor}\quad(2i\ge s).
 \tag{P}
\]
The original \(c=-(jM\delta_E)^{-1}\) has the
valuations of \(\mathfrak a\bar{\mathfrak a}\):
the self-duality normalization says that
\(j\alpha\bar\alpha\delta_E\) is a local unit, and
\(h\bar h\) has the valuations of \(M\).
Put
\(\mathfrak l_{s,i}=\mathfrak a^{s-i}
                       \bar{\mathfrak a}^{-1-i}
                       \widehat{\mathcal O}\).
Substitution of (P) into the line formulas shows that
\(\sum_i t_i\mathfrak e^i\) belongs to \(L(1)^-\)
exactly when
\[
 t_i\in
 \begin{cases}\mathfrak l_{s,i},&2i<s,\\
 N^{-1}\mathfrak l_{s,i},&2i\ge s;
 \end{cases}
\]
and it belongs to \(L(1)^+\) exactly when the same
division is made at \(2i+1<s\) and \(2i+1\ge s\).
The shift sends \(\mathfrak e^i\) to
\(\mathfrak e'{}^i\) for \(i<s-1\) and kills the last
one; its coefficients in the original bases are
exactly the ratios of (P).
Now
\(\mathfrak l_{s,i}=\mathfrak a\mathfrak l_{s-1,i}\)
and \(2i+1<s\) is equivalent to \(2i<s-1\).
Thus the line conditions agree after multiplying
by \(\mathfrak a\).  Every vector on the right has
a preimage by setting the unused last coefficient
to zero, proving equality.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/StandardLines}{L178-L355}{StandardLines},
\rangeref{New/UpperBound/Seesaw/StandardLines}{L386-L569}{StandardLines},
\rangeref{New/UpperBound/Seesaw/LevelIdeles}{L78-L132}{LevelIdeles}}
\end{proof}

\begin{checkpointlemma}[The finite Heisenberg support calculation]
\label{support20-heisenberg}
Let \(K\) be an isotropic finite frame, and let \(Z_K\)
denote the finite zero-term operator along it.
Suppose \(MM'^*=1\) and a finite Weil vector \(f\) is
fixed by all Heisenberg operators \(\rho(Ma)\),
\(a\in\widehat{\mathcal O}^{\,n}\).
If \(Z_K(\rho(z)f)\ne0\), then
\begin{equation}
 z=M'\ell+z_0,\qquad
 \ell\in\widehat{\mathcal O}^{\,n},\quad K^*z_0=0.
 \label{support20-dual-period}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Choose an invertible change of columns \(t\) so that
\(B=M'^*Kt\) is integral and primitive.
This is obtained by choosing a basis of
\(\operatorname{im}(M'^*K)\cap\widehat{\mathcal O}^{\,n}\);
the intersection is saturated, so it admits an integral
left inverse \(A\), with \(AB=1\).
For every integral \(a\), the vector \(Kta=M(Ba)\)
is a period of \(f\).
It is also a period of the zero-term map:
translation along the isotropic averaging space leaves
that mean unchanged.
The Heisenberg commutator therefore makes the nonzero
vector \(Z_K(\rho(z)f)\) fixed by multiplication by
\[
                       \psi\bigl(a^*(Kt)^*z\bigr).
\]
This scalar must be one for every integral \(a\).
The self-dual normalization of the additive character
implies \(v=(Kt)^*z\in\widehat{\mathcal O}^{\,\dim K}\).
Set \(\ell=A^*v\), which is integral.
Since \(B^*A^*=1\), one has
\((Kt)^*(z-M'\ell)=0\); invertibility of \(t\)
gives \eqref{support20-dual-period}.
This proof works at every finite place, including those
over two, because it uses the commutator and
self-dual lattice rather than a division by two.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/EdgePairEvaluation}{L200-L249}{EdgePairEvaluation}}
\end{proof}

\begin{checkpointlemma}[Nonzero frequency forces the lattice inclusion]
\label{support20-frequency}
Let \(Y,Y'\) have strings of lengths \(s,s-1\),
and let \(T\) be their original string shift.
Suppose the finite datum \(f\) on
\(\operatorname{Hom}(Y,Y')\) is fixed by
\(\rho(b\widehat{\mathcal O}^{\,I'\times I})\).
If the shifted constant term of the Weil translate of
\(t_\infty\otimes f\) at \((x,x')\) is nonzero,
then, for any \(r\in R_Y(\mathbb A_f)\) and
\(r'\in R_{Y'}(\mathbb A_f)\) for which both lattices
are graded,
\begin{equation}
       \frac{\bar b}{\alpha}\,
                  T L(rx_f)^+
                         \subseteq L'(r'x'_f)^- .
 \label{support20-frequency-inclusion}
\end{equation}
The point datum at modulus \(b\) satisfies
the required Heisenberg invariance.
\end{checkpointlemma}

\begin{proof}
Split the space of maps into positive, zero and negative
degree, where the degree of an entry is the grade of its
row minus that of its column.
The positive-degree part is isotropic.
Averaging the theta function along it is the theta
function of the corresponding zero term.
For a pure real--finite tensor this zero term factors
as a real vector times the finite zero term of the
translated datum.  A nonzero constant term therefore
implies that this finite zero term is nonzero.
The character twists contribute only nonzero scalars.

Let \(g\) be the finite unitary action of \((x,x')\)
on the map space.  The finite Weil translate of \(f\)
has periods \(b g\widehat{\mathcal O}^{\,I'\times I}\).
In Lemma~\ref{support20-heisenberg} take
\(M=bg\), \(M'=\bar b^{-1}g\).
Writing \(\ell\) as an integral matrix, the rational
coordinate change gives
\[
 \alpha^{-1}T-\bar b^{-1}W
       \quad\hbox{with zero negative-degree part},\qquad
 W=Z_{x'}\,\ell\,Z_x^{-1},
 \tag{F}
\]
where \(Z_x,Z_{x'}\) are the finite orthonormal frames
of the two lattices.
To check the scale, the map-space frame sends the
finite Heisenberg coordinates of \(T\) to
\(\alpha^{-1}T\), while it sends
\(\bar b^{-1}g\ell\) to
\(\bar b^{-1}Z_{x'}\ell Z_x^{-1}\).
Orthogonality to the positive-degree frame removes
exactly the negative-degree entries, because the map
Gram matrix pairs a degree with its negative.
Thus \(W L(x_f)\subseteq L'(x'_f)\) and
\[
                W-(\bar b/\alpha)T
                         \text{ has degree at least }0 .
 \tag{F'}
\]

Move this map to the chosen graded representatives:
\(W_0=r'Wr^{-1}\).
It still maps the first lattice into the second.
Bessel matrices preserve the grade filtration and act
as the identity on the associated string lines.
The latter assertion on negative grades follows by
duality from the defining assertion on nonnegative
grades.  Consequently
\[
              r'Tr^{-1}-T
                         \text{ has degree at least }0.
\]
This also follows entrywise from
\((r'-1)Tr^{-1}+T(r^{-1}-1)\):
each nonzero entry of \(T\) links two string vectors
and has degree \(-1\), while the adjacent difference
raises that string grade.
Hence the degree-\(-1\) part of \(W_0\) is exactly
\((\bar b/\alpha)T\).

A homogeneous part of a map between graded lattices
still maps one lattice into the other: for degree \(d\),
sum
\(\operatorname{pr}_{e+d}W_0\operatorname{pr}_e\)
over the finitely many grades \(e\).
Apply this at \(d=-1\).
The shift kills the definite block and takes values
in the string, so its action on the projected lattice
lands in the string intersection.
This proves \eqref{support20-frequency-inclusion}.

Finally, the prescribed finite datum is a finite
Fourier combination of translated vacua \(\rho(t)v\)
with \(\bar b\,t\) integral.
For \(a\) integral, the commutator of \(\rho(ba)\)
and \(\rho(t)\) is one, by self-duality and
\(\bar b\,t\in\widehat{\mathcal O}^{\,I'\times I}\).
The integral translation \(ba\) fixes the vacuum.
It therefore fixes every term of that Fourier
combination, proving the asserted invariance with
the generator \(b\).
\proofcode{}{\rangeref{New/UpperBound/Seesaw/Frequency}{L72-L174}{Frequency},
\rangeref{New/UpperBound/Seesaw/Frequency}{L176-L343}{Frequency},
\rangeref{New/UpperBound/Seesaw/UnfoldingStages}{L977-L1002}{UnfoldingStages}}
\end{proof}

\begin{checkpointlemma}[The two lattice inclusions and the splitting obstruction]
\label{support20-sandwich}
For consecutive original gradings, suppose
\[
 \mathbf q^kL(x)^-\subseteq L(1)^-,\qquad
 \frac{\bar{\mathbf q}}{\mathfrak a}\,
                       T L(x)^+\subseteq L'(x')^- .
\]
Then
\begin{equation}
          \bar{\mathbf q}^{\,k+1}L'(1)^-
                                  \subseteq L'(x')^- .
 \label{support20-next-lower}
\end{equation}

For any original grading, if
\(\bar{\mathbf q}^{\,j}L(1)^-\subseteq L(x)^-\),
then either
\begin{equation}
           \mathbf q^jL(x)^-\subseteq L(1)^-
 \label{support20-next-upper}
\end{equation}
or its string length is odd and \(L(x)\) splits between
the definite block and the string at some \(w\in P\).
Here splitting means \(L(x)^+_w=L(x)^-_w\).
\end{checkpointlemma}

\begin{proof}
The first upper bound and \eqref{support20-dual} give
\(\bar{\mathbf q}^{\,k}L(1)^+\subseteq L(x)^+\).
Apply \(T\), use \eqref{support20-standard-shift},
and multiply by \(\bar{\mathbf q}/\mathfrak a\).
This proves \eqref{support20-next-lower}.

For the second assertion, duality gives
\(\mathbf q^jL(x)^+\subseteq L(1)^+\).
If \eqref{support20-next-upper} fails, choose
\(y\in L(x)^-\) with \(\mathbf q^jy\notin L(1)^-\).
This vector lies in \(L(1)^+\), so
Lemma~\ref{support20-standard-lines} makes the string
length odd and provides a place \(w\in P\cup\bar P\)
where its class generates \(L(1)^+/L(1)^-\).
At both \(w\) and \(\bar w\), \(\mathbf q\) and
\(\bar{\mathbf q}\) are units.
The lower bound therefore gives
\(L(1)^-_w\subseteq L(x)^-_w\).
The generating vector \(y\) belongs to \(L(x)^-\),
so \(L(1)^+_w\subseteq L(x)^-_w\).
The dual bound gives \(L(x)^+_w\subseteq L(1)^+_w\).
Hence \(L(x)^+_w\subseteq L(x)^-_w\), which is the
required splitting.  Projection--intersection duality
transfers splitting at \(w\) to splitting at \(\bar w\):
dualize the inclusion after multiplying by the local
idempotent of \(w\).
Replace \(w\) by \(\bar w\) if necessary to have \(w\in P\).
\proofcode{}{\rangeref{New/UpperBound/Seesaw/Sandwich}{L140-L237}{Sandwich}}
\end{proof}

\begin{checkpointlemma}[Vanishing on split lattices by ramification]
\label{support20-ramified-killing}
Let \(\varphi\) be in the ramified source space.
For every even stage \(j\) with \(2\le j<m\), let
\(\mathcal W_j\) be its iterated Bessel integral.
If \(L_j(x)\) splits at a place \(w\in P\), then
\begin{equation}
            \mathcal W_j(\gamma(a,x))=0
       \qquad(\gamma\in R_{Y_j}(\mathbb A),\
                                      a\in U(Y_j)(\mathbb R)).
 \label{support20-splitting-zero}
\end{equation}
This statement uses the coefficient identity
of Theorem~\ref{pair20-stage-coefficient} for the
same evaluated finite data.
\end{checkpointlemma}

\begin{proof}
Let \(z_w\) be the original norm-one scalar idele:
its component at \(w\) is an integral lift of a
generator of the residue-field units, its component
at \(\bar w\) is the conjugate inverse, and it is one
elsewhere.  Both \(z_w\) and its inverse are integral.
Let \(s_w\) act by this scalar on the definite block
of \(Y_j\) and by one on its string.

We first check the lattice and the precise level.
For \(y\in L_j(x)\), in rational coordinates
\[
       s_wy=y+(z_w-1)(y-\operatorname{pr}_Hy).
 \tag{K}
\]
Splitting at \(w\) makes the \(w\)-component of
\(\operatorname{pr}_Hy\) belong to the lattice;
duality gives the same assertion at \(\bar w\).
The coefficient \(z_w-1\) is integral and supported
only on those two places.  Formula (K) proves that
\(s_w\) preserves \(L_j(x)\); applying it to \(z_w^{-1}\)
proves equality.
Consequently \(x^{-1}s_wx\) is integral.
It is the identity away from \(w,\bar w\), and neither
place belongs to the chosen level or \(Q\).
It therefore lies in the level \(K_{Y_j}\),
not merely in an unspecified compact group.

The point datum on the last edge into \(Y_j\) is
fixed by \(K_{Y_j}\).
Indeed its reduction is the prescribed inclusion
matrix at the chosen and tame places, and is the
vacuum elsewhere; the splitting characters are
trivial on that level.  Its translate with endpoint
\(x\) is therefore fixed by the output action of \(s_w\),
because \(s_wx=x(x^{-1}s_wx)\).
The original double-evaluation map carries this
action to the scalar \(z_w\) on the output definite
space \(X_j\), acting on the last tensor factor.
This equivariance follows directly through its
three operations: the string shift is unchanged
because the scalar acts only on \(X_j\); the
isotropic averaging space is fixed; and restriction
to the retained definite block intertwines \(s_w\)
with \(z_w\).  Determinant twists agree, since their
characters are unramified at \(N\).
Thus the evaluated double datum \(\tau_{j/2-1}\) satisfies
\begin{equation}
  (1\otimes\omega(1,z_w))\tau_{j/2-1}
                                      =\tau_{j/2-1}.
 \label{support20-fixed-last-factor}
\end{equation}

At every edge the pair \((z_w,z_w)\) fixes the
linear map variable.  Its determinant character is
one, because the prescribed splitting characters and
the tame character are unramified above \(N\) and
\(z_w\) is a local unit.  Hence
\[
 \omega(z_w,z_w)=1,\qquad
        L(F)T_{w,\mathrm{in}}
                    =T_{w,\mathrm{out}}L(F)
 \tag{E}
\]
for every finite datum \(F\).
Moving a scalar through the chain by (E), and then
using \eqref{support20-fixed-last-factor}, shows
that the chain \(C_\tau\) satisfies
\(C_\tau T_{w,0}=C_\tau\).
This remains valid for a general tensor \(\tau\):
verify it on pure tensors and extend linearly.
On the source, the original ramified condition is
\[
             (1+T_{w,0}+\cdots+T_{w,0}^{N-2})\varphi=0 .
\]
The operator \(T_{w,0}\) has order dividing \(N-1\).
Its zero-average subspace is the image of \(1-T_{w,0}\),
as follows by diagonalizing this finite-order operator.
Thus \(\varphi=(1-T_{w,0})\psi\), and \(C_\tau\varphi=0\).
No change to the datum or averaging denominator
is involved in this vanishing argument.

For fixed \(a,x\), update the endpoint in the original
list of finite and infinite variables to \(x,a\).
Theorem~\ref{pair20-stage-coefficient} writes
\(\mathcal W_j(\gamma(a,x))\), for every Bessel
\(\gamma\), as the source coefficient of this exact
double-lift chain applied to \(\varphi\).
The chain has just been proved zero.
This proves \eqref{support20-splitting-zero}.
\proofcode{}{\rangeref{New/UpperBound/Objects/CharactersAtLevel}{L38-L191}{CharactersAtLevel},
\rangeref{New/UpperBound/Seesaw/UnfoldingStages}{L857-L932}{UnfoldingStages},
\rangeref{New/UpperBound/Seesaw/UnfoldingStages}{L1005-L1094}{UnfoldingStages}}
\end{proof}

\begin{checkpointtheorem}[Support of every unfolded stage]
\label{support20-bounds}
Keep the original source form \(\varphi\), initial
coefficient functional, archimedean points and finite
points used in the unfolding, with \(\varphi\) ramified
and the initial finite point \(y_0\) in the chosen level.
For \(1\le j<m\), suppose
\(\mathcal W_j(a,x)\ne0\).
Then every graded lattice \(L_j(r'x)\), with
\(r'\in R_{Y_j}(\mathbb A_f)\), satisfies
\begin{equation}
 \bar{\mathbf q}^{\,j}L_j(1)^-
       \subseteq L_j(r'x)^-,
 \qquad
 \mathbf q^j L_j(r'x)^-\subseteq L_j(1)^- .
 \label{support20-inclusions}
\end{equation}
Such a graded representative exists.
Thus \(\mathcal W_j\) is supported on the bounded-orbit
set required in \eqref{seesaw20-required-support}.
Besides the already proved finite lattice and Weil
identities, its only coefficient input is
Theorem~\ref{pair20-stage-coefficient}.
\end{checkpointtheorem}

\begin{proof}
Write the defining step of the iterated constant-term
integral as
\[
 \mathcal W_{k+1}(a,x)=
  \int_{[R_{Y_k}]} \mathcal W_{k,\mathrm{on}}(\gamma)\,
       \mathcal C_k(\gamma g_k,(a,x))\,d\gamma ,
 \tag{I}
\]
where \(g_k\) is the fixed point at the preceding
stage and \(\mathcal C_k\) is the shifted constant
term of the prescribed datum.
The moved-datum convention gives exactly the same
term as translating the two endpoints in (I);
it introduces no extra scale.
These Bessel quotients are compact (a definite
unitary quotient times a unipotent quotient), and
the integrands are continuous, so the integrals
are absolute.  Theorem~\ref{unfold20-one-step}
identifies this recursion with the original
unfolded periods; only the defining identity (I)
is needed in the following support argument.

We prove the assertion by induction on \(k\).
If the integral (I) is nonzero, some \(\gamma\)
makes both factors nonzero.
At \(k=0\), the preceding finite point is
\(\gamma_fy_0\); translate by \(\gamma_f^{-1}\)
to recover the integral point \(y_0\).
Its lattice is \(L_0(1)\), is graded by
Lemma~\ref{support20-standard-lines}, and satisfies
both bounds with exponent zero.
At \(k>0\), the first nonzero factor is a value
of \(\mathcal W_k\).
The induction hypothesis and
Lemma~\ref{support20-graded} provide a graded
representative \(r\gamma_fg_{k,f}\) with both
bounds of exponent \(k\).

Now fix any \(r'\) making the current lattice
\(L_{k+1}(r'x)\) graded.
The second nonzero factor in (I), together with
Lemma~\ref{support20-frequency} and
\eqref{support20-scale}, gives
\[
 \frac{\bar{\mathbf q}}{\mathfrak a}\,
       T L_k(r\gamma_fg_{k,f})^+
                              \subseteq L_{k+1}(r'x)^- .
\]
The preceding upper bound and the first part of
Lemma~\ref{support20-sandwich} give the new lower
bound with exponent \(k+1\).
The second part gives the new upper bound unless
the current string is odd and the lattice splits
at some \(w\in P\).

The current string has length \(m-1-(k+1)\).
As \(m\) is even, odd string length means that the
current stage \(k+1\) is even.
In that case
Lemma~\ref{support20-ramified-killing} applies to
the finite point \(r'x\).
Take its Bessel argument to be \((1,r')^{-1}\);
it gives \(\mathcal W_{k+1}(a,x)=0\), contrary to
the hypothesis.  The obstruction is therefore
impossible, and both inclusions hold for every
graded representative.
Lemma~\ref{support20-graded} supplies at least one
such representative, completing the induction.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/UnfoldingStages}{L1100-L1167}{UnfoldingStages}}
\end{proof}

\subsection{Successive integration and the seesaw identity}
\label{assembly20-section}

Let \(\vartheta\) be a tame finite character, let
\(\eta=(\eta_j)\) and \(y=(y_j)\) be tuples of archimedean and
finite points, respectively, and let \(D\) be the prescribed
chain datum. Write
\[
 m=2\varrho+2,\qquad G_j=U(Y_j),\qquad
 J_j=J_{\vartheta,j},\qquad i_j=[K_j^0:J_j],\qquad
 J_M=D.\operatorname{chosenLevel}\subset K_0^0.
\]
Here \(J_M\) is the prescribed initial level. Each finite
subgroup \(K_j^0\) has Haar mass one.  The map \(\mathcal P=\mathcal P_{g,t}\)
is the original Poincar\'e map at a fixed real point \(g\)
and source functional \(t\); its defining identity is
\begin{equation}
 \langle x,\mathcal P\varphi\rangle
  =\int_{[R_0]}\mathcal W_0(r)\,
                       \overline{x(r(g,1))}\,dr,
 \qquad
 \mathcal W_0=\operatorname{sourceFn}_{Y_0}(t,\varphi).
 \label{assembly20-poincare}
\end{equation}
The measured map \(\Pi\) is of this form, with the fixed
point and functional identified in
\eqref{block36-period-identity}; its fixed scalar is absorbed
in \(t\).  Thus proving the result for every fixed \(g,t\)
proves it for the map already used in the determinant argument.

\begin{checkpointlemma}[Transposition and the exact initial level factor]
\label{assembly20-transposition}
Let \(T_{\vartheta,j}\) be the original lower lift,
normalized by \(i_j\).  Its transpose on conjugate-type forms is
\begin{equation}
 T_{\vartheta,j}^{\mathrm{tr}}z(g')
    =i_j\int_{[G_{j+1}]}
       \theta\!\left(\omega_{\vartheta,j}(g',h)
                                    \Phi_{\vartheta,j}\right)
                            z(h)\,dh.
 \label{eq:local-a20-1}
\end{equation}
It has level \(J_j\), belongs to the prescribed conjugate
type on \(G_j\), and
\begin{equation}
 \int_{[G_{j+1}]}z\,T_{\vartheta,j}f
       =\int_{[G_j]}(T_{\vartheta,j}^{\mathrm{tr}}z)f.
 \label{eq:local-a20-2}
\end{equation}
Let \(U_{k+1}^{\eta,y}\) be the function left by the first
\(k+1\) constant-term steps of \eqref{eq:local-p20-29}, with a specified
compatible grading at its last space.  Define
\begin{equation}
 P_k(\eta,y;z)
   =\int_{R_{k+1}(E^+)\backslash G_{k+1}(\mathbb A)}
                       U_{k+1}^{\eta,y}(h)z(h)\,dh.
 \label{assembly20-period}
\end{equation}
This integral is absolutely convergent.  The one-step recursion is
\begin{equation}
 \int_{[R_k]}\mathcal W_k^{\eta,y}(r)
       (T_{\vartheta,k}^{\mathrm{tr}}z)
                                      (r(\eta_k,y_k))\,dr
                 =i_k P_k(\eta,y;z).
 \label{assembly20-recursion}
\end{equation}
At the first step it gives
\begin{equation}
 \int_{[G_1]} z\,T_{\vartheta,0}(\mathcal P\varphi)
   =[K_0^0:J_M]
       \sum_{c\in\Omega_{\vartheta,0}}
             P_0(\mathbf1[0\mapsto g],
                         \mathbf1[0\mapsto\widetilde c];z).
 \label{assembly20-initial}
\end{equation}
Here \(\widetilde c\) is any representative and the initial
multiplicities are one.
\end{checkpointlemma}

\begin{proof}
Let \(e_j\) be the archimedean type kernel
on \(G_j\).  The row parameters satisfy the block correspondence
and the prescribed gap bound
\[
 D.\mathrm{gap}-D.t-2
       \ge500\bigl(\dim Y_j+\dim Y_{j+1}\bigr)^3.
\]
Thus \(e_j,e_{j+1}\), and their conjugates, are the integrable
minimal discrete-series coefficient kernels used in
\eqref{theta-first-arch}; the bound also gives their integrable
polynomial moments needed for the oscillator projections.
Every bounded fixed-level form reproduced by one of these
kernels is in \(L^2\), since the automorphic quotient has finite
volume.  Its archimedean generated module is a sum of copies
of the selected discrete series, so it is tempered and
cuspidal by Wallach's constant-term theorem.  The kernel is
smooth and \(K_\infty\)-finite; convolution supplies the
smoothness and fixed infinitesimal character.  The rapid-decay
theorem for cuspidal automorphic forms therefore applies.
At the definite end the quotient is compact.  For the classical
inputs see N.~Wallach,
\emph{On the constant term of a square integrable automorphic form},
in \emph{Operator algebras and group representations}, II,
Monogr. Stud. Math.~18 (1984), 227--237,
\href{https://mathweb.ucsd.edu/~nwallach/tempered-cuspidal.pdf}
{Theorem~4.3}, and Miller--Schmid,
\emph{On the rapid decay of cuspidal automorphic forms},
\href{https://arxiv.org/abs/1106.2149}{arXiv:1106.2149},
Theorems~2.23--2.24.  Their statements apply to these unitary
groups by restriction to the derived group and their compact
real center; a fixed finite level has finitely many adelic
components.  In particular every test of the prescribed conjugate type
form on \(Y_{j+1}\) is rapid, independently of the tame twist.

For a rapid conjugate-type input \(z\), let \(F\) be its
unscaled transposed theta integral in \eqref{eq:local-a20-1}.  The original
joint-harmonic projection identity in
\eqref{theta-first-arch}, with the groups interchanged and
the types conjugated, gives
\(R(\overline e_j)F=F\).  This is the same specified joint
harmonic and finite point datum; no choice of a different
nonzero local lift is made.  The polynomial oscillator bound
and the preceding kernel moments justify moving these real
convolutions through the theta integral.  The finite point
datum gives \(F\) a finite level.
Boundedness of \(F\) need not be assumed: truncate it to
\(F_b=F\mathbf1_{\{|F|\le b\}}\).
The functions \(R(\overline e_j)F_b\) are bounded forms of
the same fixed type and level.  That space is finite
dimensional by the usual fixed-type cuspidal finiteness
theorem, hence closed in the topology of pointwise convergence.
Absolute integrability of each real convolution gives
\(R(\overline e_j)F_b\to F\) pointwise.  Consequently \(F\)
belongs to that bounded conjugate-type space, and is rapid
by the preceding argument.  Multiplication by \(i_j\) changes
neither type nor decay.  This proves the exact analytic
assertions required of the transposed arrows.
The block correspondence and gap inequalities are
\Slink{New/UpperBound/Objects/Parameters}{L851-L915}{the adjacent row parameters};
the projection, finite-level and truncation arguments are
\Lread{Lib/Weil/Lift}{L620-L744}{the joint-harmonic correspondence}, 
\Lread{Lib/Weil/Lift}{L798-L821}{the resulting arrows},
and
\Slink{Lib/Adelic/AutomorphicForms/Cuspidality}{L858-L946}{rapid decay, finite dimension and the truncation argument}.
Their exact lower-row application is
\Slink{New/UpperBound/Objects/RowChain}{L82-L119}{the original datum and its swapped arrow}.
No rapidity is asserted for \(\mathcal W_k\) on the full
ambient group; it is integrated on the compact quotient
\([R_k]\).

The Schwartz theta majorant has polynomial growth in the
source and target reduced heights.  Rapid decrease of the
fixed-level test forms makes its product with \(f\) and \(z\)
absolutely integrable.  Fubini then gives \eqref{eq:local-a20-2}, retaining
the same factor \(i_j\) in the two directions.  The original
finite point datum is fixed by \((u,1)\) for \(u\in J_j\):
the integral lattice action fixes its inclusion indicator and
the tame character is trivial on the required principal
congruence.  Moving this equality through \eqref{eq:local-a20-1} proves
the level assertion.  There is no additional index for
the transposed target.

The functions \(\mathcal W_k\) are continuous and equivariant
by the proof of Theorem~\ref{pair20-stage-coefficient}.
Theorem~\ref{unfold20-one-step}, applied against the rapid
form \(z\), proves absolute convergence of
\eqref{assembly20-period} and gives
\eqref{assembly20-recursion} after substituting \eqref{eq:local-a20-1}.
In this application the majorant is the \emph{unrefined}
constant-term sum, as in \eqref{eq:local-u20-14}; no reduced-height bound
for a refined constant term is assumed.

For the initial factor set \(z_0=T_{\vartheta,0}^{\mathrm{tr}}z\)
and \(d=[J_M:J_0]\).  Sum its right translates over
\(J_M/J_0\), obtaining \(z_0^{\mathrm{tr}}\), of level
\(J_M\).  Right invariance of \(\mathcal P\varphi\)
and quotient Haar invariance give
\begin{equation}
 d\int_{[G_0]}z_0\,\mathcal P\varphi
   =\int_{[G_0]}z_0^{\mathrm{tr}}\,\mathcal P\varphi
   =\sum_{c\in J_M/J_0}
          \int_{[R_0]}\mathcal W_0(r)z_0(r(g,\widetilde c))\,dr.
 \label{eq:local-a20-3}
\end{equation}
The second equality is precisely
\eqref{assembly20-poincare}, applied to the conjugate of
the level trace.  By \eqref{assembly20-recursion}, each
term is \(i_0P_0\) at the indicated tuple.
Now \(i_0=d[K_0^0:J_M]\), with \(d>0\).
Divide \eqref{eq:local-a20-3} by \(d\), use \eqref{eq:local-a20-2}, and identify
\(J_M/J_0\) with its image \(\Omega_{\vartheta,0}\).
This is \eqref{assembly20-initial}.  The equality also
shows directly that changing a representative does not
change its period.
\Slink{New/UpperBound/Objects/PoincareMap}{L233-L259}{The original period map and level trace};
\Slink{New/UpperBound/Seesaw/SeesawIdentity}{L180-L399}{Transposition, recursion and the initial index}.
\proofcode{}{\rangeref{New/UpperBound/Objects/Parameters}{L851-L915}{Parameters},
\rangeref{Lib/Adelic/AutomorphicForms/Cuspidality}{L858-L946}{Cuspidality},
\rangeref{New/UpperBound/Seesaw/SeesawIdentity}{L180-L399}{SeesawIdentity}}
\end{proof}

For a function \(S\) on tuples of finite level classes,
write
\begin{equation}
 \operatorname{Cut}_{\vartheta,r}S
  =\sum_{c_0\in\Omega_{\vartheta,0},\ldots,
                           c_{r-1}\in\Omega_{\vartheta,r-1}}
      \left(\prod_{j<r}a_{\vartheta,j}(c_j)^{-1}\right)
       S(c_0,\ldots,c_{r-1},1,1,\ldots).
 \label{assembly20-cutsum}
\end{equation}
The expression is a finite linear operation.  In particular
it commutes with every linear functional on the chain-tensor
space.

\begin{checkpointtheorem}[A scalar chosen before the twist for all outer integrals]
\label{assembly20-outer}
Fix \(g,t\), an integer \(0\le k<m\), and a compatible
last grading of \(Y_{k+1}\).  Let \(a(\eta)\) be any
fixed complex-valued function of the archimedean tuple.
There is a scalar \(c=c(g,t,k,a)\) with the following
simultaneous property.  Suppose \(\vartheta\) is any tame
character, \(\varphi\) any ramified source form,
\(z\) a conjugate-type form on \(G_{k+1}\), and \(S\)
a function of finite level classes for which
\begin{equation}
 P_k(\eta,y;z)=a(\eta)S([y])
 \quad\text{whenever }y_0\in J_M\text{ and }y_m=1.
 \label{assembly20-factorization}
\end{equation}
Then
\begin{equation}
 \int_{[G_{k+1}]}z\,
       (T_{\vartheta,k}\cdots T_{\vartheta,0})
                                         (\mathcal P\varphi)
                =c\,\operatorname{Cut}_{\vartheta,k+1}S.
 \label{assembly20-outer-identity}
\end{equation}
The scalar is independent of \(\vartheta,\varphi,z,S\).
\end{checkpointtheorem}

\begin{proof}
Induct on \(k\), allowing \(a\), \(S\) and the compatible
last grading to vary. At \(k=0\), the trace over \(J_M/J_0\)
in \eqref{assembly20-initial} and the convention
\(a_{\vartheta,0}=1\) give
\begin{equation}
               c=[K_0^0:J_M]a(\mathbf1[0\mapsto g]).
 \label{eq:local-a20-4}
\end{equation}

For the step from \(k\) to \(k+1\), use the standard
grading at \(Y_{k+1}\) and descend the test form:
\(z'=T_{\vartheta,k+1}^{\mathrm{tr}}z\).
At this interior stage \(0<k+1<m\), apply
Lemma~\ref{cut20-integral} for each real tuple \(\eta\) with real
factor
\[
             x_\infty\longmapsto
                       a(\eta[k+1\mapsto x_\infty]).
\]
Call its scalar \(a'(\eta)\).  This choice uses only
that real function, the fixed Bessel group, maximal
level, and measures.  It is made before selecting
\(\vartheta,\varphi,z,S\).
Define the finite-class function
\begin{equation}
 S'([y])=\sum_{c\in\Omega_{\vartheta,k+1}}
           a_{\vartheta,k+1}(c)^{-1}
                         S([y][k+1\mapsto c]).
 \label{eq:local-a20-5}
\end{equation}
We claim
\begin{equation}
                  P_k(\eta,y;z')=a'(\eta)S'([y])
 \label{eq:local-a20-6}
\end{equation}
under the same endpoint conditions on \(y\).

To verify this claim put
\(F(h)=U_{k+1}^{\eta,y}(h)z'(h)\).
It is continuous, left invariant under
\(R_{k+1}(E^+)\), and absolutely integrable by
Lemma~\ref{assembly20-transposition}.
If \(F(h)\ne0\), then \(U_{k+1}^{\eta,y}(h)\ne0\).
Theorem~\ref{support20-bounds}, using precisely that
\(\varphi\) is ramified and \(y_0\in J_M\), says that
this finite Bessel orbit has a graded representative
satisfying \eqref{support20-inclusions}.
Lemmas~\ref{cut20-finite-orbits} and
\ref{cut20-construction} therefore give positive
covering multiplicity at \(h_f\).  Thus \(F\) vanishes
on every orbit missed by this cut.

For a point \(x=(x_\infty,x_f)\), the Bessel period
of \(F\), by \eqref{assembly20-recursion}, is
\begin{align}
 \int_{[R_{k+1}]} F(rx)\,dr
   &=i_{k+1}P_{k+1}
       (\eta[k+1\mapsto x_\infty],
                      y[k+1\mapsto x_f];z)\nonumber\\
   &=i_{k+1}a(\eta[k+1\mapsto x_\infty])
                              S([y][k+1\mapsto[x_f]]).
 \label{eq:local-a20-7}
\end{align}
The first equality uses the definition of the shifted
stage: changing the outer variable of index \(k+1\)
does not change \(U_{k+1}\), which uses only earlier
variables.  The second uses
\eqref{assembly20-factorization}; its endpoint
conditions remain valid because \(0<k+1<m\).
Equation \eqref{eq:local-a20-7} is exactly the period hypothesis of
Lemma~\ref{cut20-integral}.  That lemma cancels
\(i_{k+1}\) against the Haar mass of a \(J_{k+1}\)-coset
and proves \eqref{eq:local-a20-6}.

Apply the inductive assertion to \(a',z',S'\).
Transposition \eqref{eq:local-a20-2} identifies its left side with
the left side of \eqref{assembly20-outer-identity}
at step \(k+1\).  On the right, finite summation gives
\[
       \operatorname{Cut}_{\vartheta,k+1}S'
                    =\operatorname{Cut}_{\vartheta,k+2}S.
\]
The inductively chosen scalar depends only on \(a'\)
and the previously fixed real data; it is therefore
independent of the twist and of all four varying
objects.  This proves the universal assertion, not
just a proportionality for one chosen character.
The non-absolutely-integrable real-factor case is
already included in Lemma~\ref{cut20-integral}: its
finite values must all vanish, and the common scalar
is then chosen to be zero.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/SeesawIdentity}{L401-L493}{SeesawIdentity}}
\end{proof}

\begin{checkpointtheorem}[The Bessel period of the finite tensor]
\label{assembly20-analytic}
There is one \(c_0\in\mathbb C\), fixed before the
finite character, such that for every tame
\(\vartheta\) and every ramified source form
\(\varphi\),
\begin{equation}
 \mathcal L_\vartheta(\mathcal P\varphi)
      =c_0\operatorname{res}
             \bigl(\operatorname{Chain}_\vartheta
                                      (\phi_\vartheta)\varphi\bigr),
 \label{assembly20-analytic-identity}
\end{equation}
where \(\phi_\vartheta\) is the tensor in
\eqref{eq:local-c20-10}, with its original finite evaluation, cuts
and multiplicities.  This tensor is jointly invariant
under the upper levels.
\end{checkpointtheorem}

\begin{proof}
Fix a real tuple \(\eta\).  At the final pair, take
the last grading and \(x=1\) in
Corollary~\ref{pair20-terminal-coefficient}.
For every finite tuple with \(y_m=1\), it gives
one functional \(l(\eta)\), independent of
\(\vartheta,y,\varphi\), such that
\begin{equation}
 U_m^{\eta,y}(i_{Y_m}(k))
   =\operatorname{coeff}_{l(\eta)}
       \left(\operatorname{Chain}_\vartheta
                       (\mathcal E_\vartheta(y))\varphi;
                                      \operatorname{diag}(k,1)\right).
 \label{eq:local-a20-8}
\end{equation}
The equality uses the evaluation for the last pair:
its definite embedding is \(k\mapsto\operatorname{diag}(k,1)\),
and \(\mathcal E_\vartheta(y)\) is the tensor of the
evaluated finite data.  No component of it has been
chosen anew to make \eqref{eq:local-a20-8} hold.

Pair with any form \(x\) on \(Y_m\).  Define the
linear functional on the tensor space
\begin{equation}
 L_{\vartheta,\varphi,x}(T)
     =\left\langle x,\operatorname{res}
                      (\operatorname{Chain}_\vartheta(T)\varphi)
                                                       \right\rangle .
 \label{eq:local-a20-9}
\end{equation}
Proposition~\ref{pair20-terminal-pairing} gives
\begin{equation}
 P_{m-1}(\eta,y;\overline x)
       =a(\eta)L_{\vartheta,\varphi,x}
                                  (\mathcal E_\vartheta(y)),
 \qquad a(\eta)=C_{l(\eta)}d_Y\delta_N .
 \label{eq:local-a20-10}
\end{equation}
The real function \(a\) is independent of
\(\vartheta,\varphi,x,y\).  The terminal branching
matrix, \(d_Y\), and \(\delta_N\) are exactly those
of the restriction map.  Also
\(\mathcal E_\vartheta(y)\) depends only on the finite
level classes, by the evaluated-datum invariance proved
in p.~\pageref{cut20-section}.

Use Theorem~\ref{assembly20-outer} with this \(a\) and
\(S=L_{\vartheta,\varphi,x}\circ\mathcal E_\vartheta\).
It supplies one \(c_0\) for all twists, source forms
and terminal test forms.  Its conclusion is
\begin{align*}
 \langle x,\mathcal L_\vartheta(\mathcal P\varphi)\rangle
   &=c_0\operatorname{Cut}_{\vartheta,m}
                          (L_{\vartheta,\varphi,x}\circ\mathcal E_\vartheta)\\
   &=c_0L_{\vartheta,\varphi,x}
                           (\operatorname{Cut}_{\vartheta,m}\mathcal E_\vartheta)\\
   &=c_0\left\langle x,\operatorname{res}
                  (\operatorname{Chain}_\vartheta(\phi_\vartheta)\varphi)
                                                     \right\rangle .
\end{align*}
The middle equality is finite linearity, not an interchange
of an infinite integral and a formal tensor.
Nondegeneracy of the Petersson inner product proves
\eqref{assembly20-analytic-identity}.
The passage from automorphic to algebraic forms uses
the fixed identification at the definite end,
so it introduces no twist-dependent scalar.
Joint invariance is Corollary~\ref{cut20-invariant}.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/SeesawIdentity}{L495-L580}{SeesawIdentity}}
\end{proof}

\begin{checkpointcorollary}[The seesaw identity and its coefficient bound]
\label{assembly20-seesaw}
For the measured map \(\Pi\), there is a
single \(c_{\rm ss}\in\mathbb C^\times\) such that
every allowed twist \(\vartheta\) has an original
chain datum \(\Psi_\vartheta\) satisfying
\eqref{short37-seesaw-input}.  It is jointly invariant,
has the required supported translations, is integral
away from \(q=\mathrm{Nm}\,Q\), and for the empty
twist obeys, for every \(\sigma\in\operatorname{Aut}(\mathbb C)\),
\begin{equation}
           \sum_x|\sigma\Psi_1(x)|
                         \le M^{3fm n_m^2}.
 \label{eq:local-a20-11}
\end{equation}
\end{checkpointcorollary}

\begin{proof}
Theorem~\ref{assembly20-analytic} supplies the exact
identity assumed in Proposition~\ref{seesaw20-normalizer}.
The finite cuts of Lemma~\ref{cut20-construction} are
integral away from \(q\), including at \(N\), and their
multiplicities divide powers of \(q\).
Theorem~\ref{seesaw20-evaluated-tensor} and
Lemma~\ref{seesaw20-cut-budget} give one common finite
scalar \(C\) and coefficients \(r_\vartheta\) with
\[
 B^{2m}r_\vartheta(x)\text{ integral away from }q,
 \qquad\sum_x|\sigma r_1(x)|\le B^m,
 \qquad B=M^{fn_m^2}.
\]
Apply the normalizer proposition with this \(C\) and
the common \(c_0\).  It gives a nonzero
\(c_{\rm ss}\) even if \(c_0C=0\), by choosing the
zero chain datum in that case.  Otherwise multiplying
the coefficients by \(B^{2m}\) clears precisely the
stated denominator and gives \(B^{3m}\) in \eqref{eq:local-a20-11}.
The replacement by supported translations preserves
the glued vacuum, and the common scalar
preserves its joint invariance.  Finally
\eqref{assembly20-poincare} identifies the same
\(\Pi\), so no change of source map is made.
\proofcode{}{\rangeref{New/UpperBound/Seesaw/SeesawIdentity}{L592}{SeesawIdentity},
\rangeref{New/UpperBound/Seesaw/SeesawIdentity}{L624}{SeesawIdentity}}
\end{proof}

Thus the orbit calculation in Theorem~\ref{unfold20-one-step},
the pair evaluation and terminal restriction in
Section~\ref{pair20-section}, and the support bound in
Theorem~\ref{support20-bounds} give the period identity with one
archimedean functional for all finite characters.

\clearpage

\section{Auxiliary forms for completing the determinant}\label{full:completion}
We complete the independent columns of the determinant to a basis using
forms on a definite unitary group. Exchanging adjacent theta lifts gives
the same normalization for all the added columns. We bound their norms
at the archimedean places and their denominators at every coefficient prime.

\label{central20-section}

To compute the central sum in \eqref{central20-descent-sum} at a prime
\(\ell\), we choose representatives of the central classes that are
integral at every place above \(\ell\).

Let \(Y\) be the datum of a lift from the definite
\(U(1)\) to \(U(n)\).  Write \(K_g\) for its kernel form,
\(\phi\) for its lift of the constant source form, \(\mathcal D\)
for the adjoint descent, and \(\chi_V\) for its
specified target splitting character.  For a finite point
\(z\in U(1)(\mathbb A_f)\), define
\begin{equation}
 T_zF(h)=\chi_V(z)F(h\,\operatorname{diag}(z,\ldots,z)).
 \label{eq:local-z20-1}
\end{equation}
In Lean, \(T_z\) is \(\operatorname{normalizedCentralOp}\).

\begin{checkpointlemma}[The normalized central action]
\label{central20-action}
The operators \(T_z\) form a unitary representation,
\(T_z^*=T_{z^{-1}}\), and
\begin{equation}
                 T_{z^{-1}}K_g=K_{gz},\qquad T_z\phi=\phi.
 \label{eq:local-z20-2}
\end{equation}
They commute with every finite Hecke translation, the
idempotent for the chosen type, and the split Hecke
polynomial operators off the level.
If \(z\) is integral above \(\ell\), both \(T_z\) and
\(T_{z^{-1}}\) preserve the integral forms at
every coefficient embedding above \(\ell\).
\end{checkpointlemma}

\begin{proof}
Scalar matrices commute with all finite translations.
Right invariance of the class pairing makes
central translation unitary, and \(|\chi_V(z)|=1\).
The inverse character value is its complex conjugate,
so the adjoint assertion follows.  Commutation with
the type and Hecke operators follows by taking their
finite linear combinations of these translations.

For \eqref{eq:local-z20-2}, the two simultaneous scalars \((z^{-1},z^{-1}I)\)
act trivially on the underlying homomorphism space.
The original rank-twisted pair action on the inclusion
datum is multiplication by \(\chi_V(z^{-1})^{-1}\).
Move this equality through the theta functional and
the same jet operator.  The result is exactly
\(\chi_V(z^{-1})K_g(hz^{-1}I)=K_{gz}(h)\), proving
the first formula.  The lift \(\phi\) is its original
finite class sum.  Reindexing that sum by
\(g\mapsto gz\) proves the second formula.  Neither
calculation changes its vacuum or jet scale.

Let \(\iota\) be an embedding above \(\ell\).
An algebraic automorphic character with the prescribed
integer weights has \(|\iota\chi_V(z)|_\ell=1\) when
\(z\) is integral above \(\ell\).  To check this
explicitly, raise its class to a power so it is a
rational norm-one point times a compact unit, and
raise again to kill the finite-order character of
that unit.  The resulting character value is a
product of integer powers of the CM embeddings of
that rational point.  The rational point is a unit
at all places above \(\ell\), so each factor has
\(\ell\)-adic absolute value one.  Taking the
positive power back proves the assertion.

The scalar matrix \(zI\) and its inverse are integral
above \(\ell\).  In the Weyl gauge,
right multiplication by such a matrix has integral
matrix and integral inverse, hence preserves the
gauge.  Thus, for an integral form \(F\),
\[
 \operatorname{gauge}_{h}(T_zF(h))
   =\operatorname{gauge}_{hzI}(F(hzI))\le1.
\]
This holds simultaneously at every embedding above
\(\ell\), and applies to \(z^{-1}\) as well.
\proofcode{}{\rangeref{New/OneLift/HeckeValues/CentralAction}{L37-L195}{CentralAction}}
\end{proof}

\begin{checkpointlemma}[Representatives at one prime and the descent kernel]
\label{central20-class-sum}
At the chosen level of \(U(1)\), let
\(\mathcal C\) be the finite class set and \(h_1=|\mathcal C|\).
For each prime \(\ell\), choose representatives
\(s_c\) integral above \(\ell\).  The original
class stabilizers are trivial.  Then
\begin{equation}
 y\perp\phi\quad\Longrightarrow\quad
               \sum_{c\in\mathcal C}T_{s_c}y\in\ker\mathcal D.
 \label{central20-descent-sum}
\end{equation}
For the type idempotent \(e\) and split
Hecke polynomial \(H_w\), put
\(F_w=\operatorname{im}e\cap\ker H_w\).
If \(\Xi'\perp F_w\cap\ker\mathcal D\) for every
such \(w\), then
\begin{equation}
 \Xi''=\sum_{c\in\mathcal C}T_{s_c}^{*}\Xi'
          \perp F_w\cap(\mathbb C\phi)^\perp.
 \label{eq:local-z20-3}
\end{equation}
If \(\Xi'\) is integral above \(\ell\), so is \(\Xi''\).
\end{checkpointlemma}

\begin{proof}
First justify the choice of representatives.
At a nonsplit finite place a norm-one scalar already
has valuation zero.  At a split pair \(w,\bar w\)
above \(\ell\), the valuations of a norm-one finite
point are opposite.  By weak approximation choose
\(a\in E^\times\) with prescribed valuations at
these finitely many places so that \(a/\bar a\)
has valuations cancelling them.  For example prescribe
\(v_w(a)=-v_w(z)\), \(v_{\bar w}(a)=0\) at one
representative of each split pair.  Multiplying \(z\)
by the rational norm-one point \(a/\bar a\) leaves
its class unchanged and makes it integral above
\(\ell\).  This is done for each of the finitely
many classes.  The representatives may depend on
\(\ell\); the test forms in this application already
do, and the number \(h_1\) does not.

Triviality of the class stabilizers makes
the class sum the unweighted sum
\(\phi=\sum_cK_{s_c}\).
Equation \eqref{eq:local-z20-2} and translation invariance of that
class set therefore give, for every \(g\),
\begin{equation}
                  \sum_cT_{s_c}^{*}K_g=\phi.
 \label{eq:local-z20-4}
\end{equation}
The value of the normalized descent is the pairing
with \(K_g\), including the real highest
coefficient.  Consequently
\[
 \mathcal D\!\left(\sum_cT_{s_c}y\right)(g)
      =\left\langle\sum_cT_{s_c}^{*}K_g,y\right\rangle
      =\langle\phi,y\rangle=0.
\]
This is \eqref{central20-descent-sum}.
For \(y\in F_w\cap(\mathbb C\phi)^\perp\),
Lemma~\ref{central20-action} puts each \(T_{s_c}y\)
in \(F_w\), and their sum is in \(\ker\mathcal D\).
Pairing that sum with \(\Xi'\) proves \eqref{eq:local-z20-3}.
Integrality is the last assertion of the preceding
lemma, applied to every term.
\proofcode{}{\rangeref{New/OneLift/HeckeValues/CentralAction}{L197-L260}{CentralAction}}
\end{proof}

\begin{checkpointcorollary}[The class-number factor in the projected pairing]
\label{central20-line-bound}
Let \(\beta_\ell\) bound the logarithmic denominator on
\(Z=\mathbb C\phi\), and let \(P_Z\) be its orthogonal projection.
Let \(\Xi,\Xi'\) be test forms integral at every embedding above
\(\ell\), with \(\Xi'\perp F_w\cap\ker\mathcal D\) at each split
place \(w\) off the level, as in Lemma~\ref{central20-class-sum}. Then
\begin{equation}
 |\iota\langle P_Z\Xi,P_Z\Xi'\rangle|_\ell
       \le \exp\bigl(\beta_\ell+v_\ell(h_1)\log\ell\bigr).
 \label{eq:local-z20-5}
\end{equation}
The bound also holds when \(\ell\mid h_1\).
\end{checkpointcorollary}

\begin{proof}
If \(\phi=0\), the assertion is immediate.
Otherwise choose the integral representatives from
Lemma~\ref{central20-class-sum}.  It makes \(\Xi''\)
an eligible tested form for the denominator assertion.
Since every \(T_{s_c}\) fixes \(\phi\),
\(P_Z\Xi''=h_1P_Z\Xi'\).
The clearing endomorphism of the one-dimensional
space \(Z\) is a scalar \(\mu\), with
\[
 |\iota\mu|_\ell\ge e^{-\beta_\ell},\qquad
 |\iota\langle\Xi,\mu P_Z\Xi''\rangle|_\ell\le1.
\]
Thus \(|\iota(h_1\langle\Xi,P_Z\Xi'\rangle)|_\ell
\le e^{\beta_\ell}\).
Divide by the exact value
\(|h_1|_\ell=\ell^{-v_\ell(h_1)}\), and use
\(\langle\Xi,P_Z\Xi'\rangle
=\langle P_Z\Xi,P_Z\Xi'\rangle\).
This gives \eqref{eq:local-z20-5} and discharges the central-action
premise in the line estimate used in
\eqref{denom37-budget}.
\proofcode{}{\rangeref{New/OneLift/HeckeValues/CentralAction}{L272-L344}{CentralAction}}
\end{proof}

\subsection{The Hecke polynomial of the theta lift at split places}
\label{transfer20-section}

The Hecke identity of Theorem~\ref{local20-hecke-transfer} extends
to any split place where the two base-change characters are unramified.
We use it to identify the Hecke polynomial of the global lift.

\begin{checkpointtheorem}[Split Hecke transfer with both splitting characters]
\label{transfer20-general-split}
Let $W,V$ be the Hermitian spaces of ranks $n$ and
$N=n+d$, with $d\ge0$.  Let $w\ne\bar w$ be a split place,
$q=\mathrm{Nm}(w)$, and $\varpi_w$ its chosen uniformizer.
Write $a=\operatorname{charW}$ and $b=\operatorname{charV}$
for the automorphic characters used in the pair
representation, whose action has the convention
\[
 \omega_{a,b}(g,h)
   =a(\det h)b(\det g)^{-1}\omega(g,h).
\]
Assume their base-change characters are unramified at $w$.
Let $\upsilon$ be the fixed Weil splitting character and set
\begin{align}
 \chi_W(x)&=a(x/\bar x)\upsilon(x)^{-n},&
 b_W&=\chi_W(\varpi_w)q^{n/2},\notag\\
 \chi_V(x)&=b(x/\bar x)\upsilon(x)^{-N},&
 b_V&=\chi_V(\varpi_w)q^{N/2}.
 \label{transfer20-frobenius-values}
\end{align}
Here $q^{1/2}$ is the positive square root. The nonzero factors $b_W$
and $b_V$ are $a.\operatorname{frobValue}(n,w)$ and
$b.\operatorname{frobValue}(N,w)$ in Lean.

Suppose the datum $F$ has the vacuum component at
$\{w,\bar w\}$, equivalently
$\operatorname{projOn}\{w\}F=F$.  Let $\Theta_F$ be its
global theta pairing, on a space on which the pairing and its
finitely many Hecke translates converge absolutely.  Normalize
both local maximal compact subgroups to have Haar volume one,
and put
\[
 \mathcal T^{(r)}_w(U)=
   \sum_{i=0}^{r}(-U)^i q^{\binom i2}T^{(r)}_{w,i}.
\]
Then $\Theta_F$ takes the $w$-spherical subspace to the
$w$-spherical subspace, and on that source subspace the full
operator identity is
\begin{equation}
 \mathcal T^{(N)}_w(U)\Theta_F
  =\prod_{j=0}^{d-1}(1-q^jb_WU)\,
       \Theta_F\mathcal T^{(n)}_w(q^db_Wb_V^{-1}U).
 \label{transfer20-operator}
\end{equation}
In particular, if the source Hecke polynomial on $y$ is
$P_w(U)$, the target polynomial on $\Theta_Fy$ is
\[
 \prod_{j=0}^{d-1}(1-q^jb_WU)
                  P_w(q^db_Wb_V^{-1}U).
\]
This implication remains valid if the lift of that vector is zero.
\end{checkpointtheorem}

\begin{proof}
Use the split Schr\"odinger coordinates, with the
integral matrix lattice of volume one.  The residual-rank
calculation in the proof of Theorem~\ref{local20-hecke-transfer}
uses an integral representative $\gamma_L$ for each residual
subspace $L$, with elementary divisors $\varpi_w$ on $L$
and one on a complement.  Its only matrix assertion is
\[
 Y\gamma_L^{-1}\text{ integral}
 \quad\Longleftrightarrow\quad
 Y\text{ integral and }L\subseteq\ker\bar Y.
\]
This is valid for every uniformizer; the rational prime used
in the marked specialization is unnecessary here.  The
determinant character and additive Haar change in the target
action contribute $b_W^{\dim L}$, while the inverse source
action contributes $b_V^{\dim L}$, by
\eqref{transfer20-frobenius-values}.

For an integral $N$ by $n$ matrix of residual rank $s$, the
finite Grassmann sum proved there is respectively
\[
 \prod_{j=0}^{N-s-1}(1-q^jb_WU),\qquad
 \prod_{j=0}^{n-s-1}(1-q^jb_VZ).
\]
Both expressions vanish off the integral matrices.  Factor
the first product after $d$ terms and take
$Z=q^db_Wb_V^{-1}U$.  Since $N-s=d+(n-s)$, this proves the
vacuum identity between the target polynomial at $w$ and
the source polynomial at $\bar w$.  It also proves the same
identity on any datum fixed by the stated vacuum projection:
the local operator acts on this component and leaves all
other components untouched.  The compact subgroups fix the
vacuum and the unramified character factors, proving the
required spherical invariance.

Apply the bilinear theta pairing to this finite identity.
Equivariance follows directly by changing variables in its
absolutely convergent quotient integral.  A source action
on the datum transfers to the inverse action on its input.
The inverse double cosets at $\bar w$ are the double cosets
at $w$, with the same finite multiplicities.  Thus the source
polynomial becomes the one at $w$ on the input in
\eqref{transfer20-operator}.  Compact volume one gives no
additional factor.  All sums used here are finite, so the
argument proves a coefficientwise operator-polynomial identity.
The asserted eigenpolynomial follows by applying it to $y$.

For the off-level theta data, the required projection
property follows because $w,\bar w$ avoid the finite datum
support and both character conductors; translations supported
at the chosen places leave this local vacuum component fixed.
The marked-prime argument was used only to verify those
hypotheses in its setting, to simplify the ratio of the two
values, and to obtain its separate integrality assertion.
\Slink{Lib/Weil/Unramified/HeckeTransfer}{L45-L63}{The exact Frobenius-value convention};
\Slink{Lib/Weil/Unramified/HeckeTransfer}{L166-L439}{The residual-rank calculation};
\Slink{Lib/Weil/Unramified/HeckeTransfer}{L488-L547}{Bilinear transfer};
\Slink{New/Determinant/Norms/AdjointThetaLift}{L217-L247}{The pair and its off-level hypotheses}.
\proofcode{}{\rangeref{Lib/Weil/Unramified/HeckeTransfer}{L45-L63}{HeckeTransfer},
\rangeref{Lib/Weil/Unramified/HeckeTransfer}{L166-L439}{HeckeTransfer},
\rangeref{New/Determinant/Norms/AdjointThetaLift}{L217-L247}{AdjointThetaLift}}
\end{proof}

\subsection{Hecke eigensystems in the range of the theta lift}
\label{liftlabels20-section}

We determine the Hecke eigensystems in the range of the theta lift.
For $1\le j\le m$ and a tame twist $\vartheta$, write
\begin{equation}
 \Theta_{j,\vartheta}:\mathcal F(W_j)\longrightarrow
                      \mathcal F(V_j),\qquad
 Z_{j,\vartheta}=\Theta_{j,\vartheta}
                        \bigl(e_0\mathcal F(W_j)\bigr).
 \label{eq:local-hl20-1}
\end{equation}
The source has principal level at the chosen places.
The target has the level and character of the original
descent pair.  Its chosen finite group is the same
$G_M=\prod_{w\ {\rm chosen}}\operatorname{GL}_r(\kappa_w)$
that acts on the source.  The actions are different:
write $\rho_M$ for the source action and $A_M$ for the
normalized target action.

\begin{checkpointlemma}[Covariance for the chosen finite group]
\label{liftlabels20-chosen-covariance}
For every $a\in\mathbb C[G_M]$,
\begin{equation}
       \Theta_{j,\vartheta}\rho_M(a)
                 =A_M(a)\Theta_{j,\vartheta}.
 \label{eq:local-hl20-2}
\end{equation}
Consequently, if $e_c$ is the original tuple idempotent
of a good tuple $c$, then
\begin{equation}
 \Theta_{j,\vartheta}\bigl(\rho_M(e_c)y\bigr)
       \in\operatorname{im}A_M(e_c)
           \subseteq\operatorname{im}A_M(e_0).
 \label{eq:local-hl20-3}
\end{equation}
\end{checkpointlemma}

\begin{proof}
It suffices to check a group element $s=(s_w)$.
Lift $s$ to an integral finite source point $k$,
supported at the chosen places and their conjugates.
At a split place reduction of integral unitary points
is reduction of $\operatorname{GL}_r$; lifting an
invertible residue matrix gives such a $k$.
Choose an integral target point $k'$ reducing to
$\operatorname{diag}(s_w,I_t)$ at those places and
to the identity at the twist places.  Put
\begin{equation}
              c(s)=\prod_{w\ {\rm chosen}}
                       \psi_w(\det s_w),
 \label{eq:local-hl20-4}
\end{equation}
where $\psi_w$ is the tame part of the target
character in the descent pair.  The normalized target
action is $A_M(s)=c(s)R_{V_j}(k')$.

At a chosen place the finite datum is the indicator
of the inclusion matrix $X_0=(I_r,0)^{\mathsf t}$.
The simultaneous substitution by $k,k'$ fixes this
matrix since $k'^{-1}X_0k=X_0$ modulo the modulus.
The determinant characters in the pair
Weil action contribute $c(s)^{-1}$.  At every other
finite place the relevant datum is unchanged:
the points have identity components at the twist
places, and integral components fix the vacuum
away from the modulus.  Their archimedean components
are the identity.  Thus, for the full datum $F$,
\begin{equation}
                  \omega(k,k')F=c(s)^{-1}F .
 \label{eq:local-hl20-5}
\end{equation}
Change the source integration variable in its
absolutely convergent theta lift.  The factor in
\eqref{eq:local-hl20-5} gives
$\Theta_{j,\vartheta}R_{W_j}(k)
     =c(s)R_{V_j}(k')\Theta_{j,\vartheta}$.
This is \eqref{eq:local-hl20-2} for $s$, with exactly the original
normalization.  Extend linearly to the group algebra.

The good tuple idempotents are mutually orthogonal,
and $e_0$ is their sum.  Hence $e_0e_c=e_c$ for a
good tuple.  Apply \eqref{eq:local-hl20-2} and this identity to
obtain both inclusions in \eqref{eq:local-hl20-3}.
\proofcode{}{\rangeref{New/Determinant/Norms/AdjointThetaLift}{L191-L212}{AdjointThetaLift},
\rangeref{New/Determinant/Chain/NormOfChain}{L447-L482}{NormOfChain}}
\end{proof}

\begin{checkpointlemma}[Joint eigenspaces and their transport]
\label{liftlabels20-eigensystems}
The good principal-level forms on each $W_j$ are the
sum of their joint eigenspaces for the operators
$T_{w,i}$ at split places away from the chosen places
and their conjugates.  A nonzero joint eigenspace
on $W_j$ occurs on $W_m$ with the same dimension.
These statements include simultaneous decomposition
by the chosen tuple idempotents.
\end{checkpointlemma}

\begin{proof}
At each unramified split place the pair is
\((\mathrm{GL}_r(F_w),\mathrm{GL}_r(\mathcal O_w))\), so Satake's
theorem gives a commutative spherical Hecke algebra \cite{satake}.
The operators at different places commute and the adjoint of a double
coset is its inverse coset. Thus the finite-dimensional spaces have
orthogonal simultaneous eigenspace decompositions. The chosen tuple
projectors commute with these off-level actions. At the remaining
indices the operators are zero, and each character is extended by zero.

On the direct sum of the two good spaces of \(W_j,W_m\) there are
finitely many joint characters. For a fixed \(q\), choose for each
\(q'\ne q\) an operator \(H_{q'}\) on which the characters differ.
Then the product of \((H_{q'}-q'(H_{q'}))/(q(H_{q'})-q'(H_{q'}))\)
is the joint \(q\)-projector on both spaces. Its traces agree by
Proposition~\ref{chain20-hecke-transport}. These traces are the required
multiplicities.
\proofcode{}{\rangeref{New/Spanning/Multiplicities/HeckeEigensystems}{L114-L164}{HeckeEigensystems},
\rangeref{New/Determinant/Chain/NormOfChain}{L485-L522}{NormOfChain}}
\end{proof}

\begin{checkpointlemma}[The full polynomial on a lifted eigenform]
\label{liftlabels20-polynomial}
Let $y$ have source eigensystem $q$. Let $w$ be a place of $E$
with $w\ne\bar w$, such that neither $w$ nor $\bar w$ is a chosen
place or a twist place.  Write $Q_w=|\kappa_w|$,
$n=r$, $d=t$ for a main lift, and set
\begin{equation}
 B_{q,w}(U)=\sum_{i=0}^{n}
          (-U)^i Q_w^{i(i-1)/2}q(w,i).
 \label{eq:local-hl20-6}
\end{equation}
Let $b_W,b_V$ be the two Frobenius factors
of the pair characters at $w$, as defined in
Theorem~\ref{transfer20-general-split}, including
their factors $Q_w^{n/2},Q_w^{(n+d)/2}$.
Then $\Theta_{j,\vartheta}y$ is spherical at $w$,
and its Hecke polynomial is
\begin{equation}
 \prod_{a=0}^{d-1}(1-Q_w^a b_WU)\,
           B_{q,w}(Q_w^d b_Wb_V^{-1}U).
 \label{eq:local-hl20-7}
\end{equation}
This is the condition \texttt{HasLiftHeckePolynomial} in Lean.
In particular the Hecke polynomial
operator at $U=(Q_w^{d-1}b_W)^{-1}$ kills every
element of $Z_{j,\vartheta}$.
\end{checkpointlemma}

\begin{proof}
The block indicator has conductor only at the
chosen and twist places.  At $w,\bar w$ its local
component is therefore the same vacuum fixed by
both maximal compact subgroups.  Both pair
characters are unramified there.  The global
lift is absolutely convergent for the original
rapid source forms and polynomial Gaussian datum.
Thus every hypothesis of
Theorem~\ref{transfer20-general-split} holds.
Apply its operator identity to $y$ and use
\eqref{eq:local-hl20-6}.  This proves sphericity and \eqref{eq:local-hl20-7}
for the same lift, without rescaling its datum.
The last factor of the displayed product vanishes
at the stated $U$ because $d>0$ and $b_W\ne0$.
The eigenspace decomposition in
Lemma~\ref{liftlabels20-eigensystems} then proves
annihilation on the whole range.
\proofcode{}{\rangeref{New/Determinant/Norms/AdjointThetaLift}{L214-L249}{AdjointThetaLift},
\rangeref{New/Determinant/Norms/AdjointThetaLift}{L1042-L1061}{AdjointThetaLift}}
\end{proof}

\begin{checkpointtheorem}[Generators of the good lift range]
\label{liftlabels20-main-range}
For every $j,\vartheta$, $Z_{j,\vartheta}$ is spanned
by vectors $z=\Theta_{j,\vartheta}y$ with the following
simultaneous properties:
\begin{enumerate}
\item $y$ is a good source eigenform, whose eigensystem
      occurs nontrivially on the good forms on $W_m$;
\item for a good tuple $c$,
      $z\in\operatorname{im}A_M(e_c)
                  \subseteq\operatorname{im}A_M(e_0)$;
\item this $c$ is a lift setting and $z$
      has the full lifted Hecke polynomials \eqref{eq:local-hl20-7}.
\end{enumerate}
Zero generators may be omitted.
\end{checkpointtheorem}

\begin{proof}
Decompose a good source form first into its
finitely many joint eigencomponents and then by
the good tuple idempotents.  These decompositions
commute by Lemma~\ref{liftlabels20-eigensystems}.
Each nonzero piece is a good eigenform and its
system occurs on $W_m$ by the same lemma.
Lemma~\ref{liftlabels20-chosen-covariance} puts
its lift in the required original target type.
Lemma~\ref{liftlabels20-polynomial} supplies
the full Hecke condition.

It remains to check the lift-setting conditions,
which depend on the tuple and the characters.
Each $c_w$ is monic, squarefree, of degree $r$,
nonzero at zero, and has no root among the
$q_2$-th roots of unity; one $c_w$ above each
of the two chosen rational primes is primitive.
These are the good-tuple
conditions.  The tame twist is trivial at
chosen places.  If $\lambda_w\in\kappa_w^\times$
names the tame character of the $j$th
pair there, then $\lambda_w^{q_2}=1$.
Thus $c_w(\lambda_w)\ne0$.  The scaled polynomial
has roots $\lambda_w^{-1}$ times those of $c_w$,
so it does not have root one.
Finally $r$ and $t=5r$ are odd and $r\le t$.
These verify respectively the labels, the
primitive place, the excluded root, and the
rank and parity clauses of the original lift
setting.  The finite points, tame character
$\chi_M^j$, and finite level are unchanged.
\proofcode{}{\rangeref{New/Congruences/GaloisRepresentations/AttachedRepresentations}{L76-L113}{AttachedRepresentations},
\rangeref{New/Congruences/FitTwistsExist}{L310-L360}{FitTwistsExist}}
\end{proof}

\begin{checkpointcorollary}[The constant line has the original label $X-1$]
\label{liftlabels20-rank-one}
For every main pair $(\nu,z)$ and allowed
twist $\vartheta$, its constant-source lift
$\phi_{p,\vartheta}$ belongs to the original
type projection with label $X-1$ at every chosen
place.  That tuple is a lift setting,
and the full Hecke polynomial of this lift is
\begin{equation}
 \prod_{a=0}^{2z-2}(1-Q_w^a b_WU)
                (1-Q_w^{2z-1}b_Wb_V^{-1}U)
 \label{eq:local-hl20-8}
\end{equation}
at every split place off the level.
\end{checkpointcorollary}

\begin{proof}
The source constant function is fixed by its
chosen $\operatorname{GL}_1$ groups.  The proof
of Lemma~\ref{liftlabels20-chosen-covariance},
in rank one and with the main pair's original
characters, therefore shows that the normalized
target actions fix $\phi_{p,\vartheta}$.
The label $X-1$ is the trivial character of
$\operatorname{GL}_1(\kappa_w)=\kappa_w^\times$:
its central idempotent is the group mean.
Thus the tuple mean fixes the lift.

Its source rank is one and the rank difference
$2z-1$ is odd and at least one.  The label is
monic, squarefree and nonzero at zero, and the
rank-one alternative in the primitive-place
clause applies.  The main-pair tame character
is nontrivial at every chosen place, so its
named element $\lambda_w$ is not one.
The scaled polynomial $X-\lambda_w^{-1}$
has no root one.  This proves all lift-setting
clauses for the tuple.

The constant source has Hecke polynomial $1-U$.
Apply Theorem~\ref{transfer20-general-split}
with $n=1,d=2z-1$ to obtain \eqref{eq:local-hl20-8}.
The constant-source lift differs from that
integral by the fixed scalar only,
which does not change this polynomial identity.
This proves the theta-transfer hypothesis of Lemma~\ref{rankone16-theta}
and identifies the type of the line used in the denominator estimate.
\proofcode{}{\rangeref{New/Congruences/GaloisRepresentations/AttachedRepresentations}{L115-L171}{AttachedRepresentations},
\rangeref{New/OneLift/HeckeValues/CharacterLiftNorm}{L210-L233}{CharacterLiftNorm}}
\end{proof}

Theorem~\ref{liftlabels20-main-range} and
Corollary~\ref{liftlabels20-rank-one} identify the eigensystems and
the rank-one line used in the denominator estimate. The arithmetic
theorems above give their attached Galois representations, local types
and simultaneous twists.

\subsection{The restriction period and its normalization}
\label{auxperiod20-section}

This subsection proves the local period estimate used by the deep-level
restriction argument.  The two groups here may both be noncompact.
For the discrete series with doubled Harish--Chandra parameter $l$,
write $c_l$ for the matrix coefficient of a unit lowest-weight vector.
We call a parameter \emph{steep} if the lowest compact weight is zero on a
common positive block $X$, and is strictly decreasing in $[-3B,-B]$
on the remaining coordinates, whose signs are $+,-,+,\ldots$.

\begin{checkpointtheorem}[The signed one-line restriction period]
\label{auxperiod20-period}
Let $l$ be a parameter for $U(\epsilon)$ in rank $n\ge1$, and let
$l'$ be one for $U(\epsilon\oplus1)$.  Suppose that $l$ and $-l'$
are steep with the same $B\ge1$, on $X$ followed by $p$ and $p+1$
coordinates, respectively, where $p$ is even.  Suppose both parameters
have the parity and regularity of discrete series, their entries have
absolute value at most $L$, and their undoubled opposite-sign gaps
are at least $500n^3+H$ and $500(n+1)^3+H$, respectively.  Assume
\begin{align}
 \beta&\ge10^{12},& 2n+1+L&\le\beta,\notag\\
 (n+1)^4(6B)^{2p+2}&\le\beta,&
 10^{30}\big((2n+1)^2\log\beta\big)^3&\le H.
 \label{auxperiod20-hypotheses}
\end{align}
There is a real point $\omega\in U(\epsilon\oplus1)$ with
$\|\omega\|_{\rm op}^2\le\beta$ for which the restriction period on the
right below converges absolutely, is real and strictly positive, and satisfies
\begin{equation}
 \operatorname{vol}\{r\in U(\epsilon):\|r-I\|_{\rm op}\le1\}
 \le \beta^{20(2n+1)^2}
 \int_{U(\epsilon)}c_l(r)
  \overline{c_{l'}\big(\omega^{-1}(r\oplus1)\omega\big)}\,dr.
 \label{auxperiod20-bound}
\end{equation}
The same choice works for any fixed normalization of Haar measure on
$U(\epsilon)$, including the Cayley-chart measure in the datum.
\end{checkpointtheorem}

\begin{proof}
Let $A$ be the diagonal lowest compact weight of $-l'$ and let $B_0$
be that of $-l$.  Both vanish on $X$.  In their tail coordinates write
\[
 a_0>\cdots>a_p,\qquad -3B\le a_i\le-B,
 \qquad 0\le b_0<\cdots<b_{p-1}\le3B.
\]
The respective signs are $(-1)^i$ and $(-1)^j$.  The entries are
integers; changing the sign of a regular parameter changes the sign
of its lowest weight.  Put
\[
 P(t)=\prod_{i=0}^{p}(t-a_i),\qquad
 Q(t)=\prod_{j=0}^{p-1}(t-b_j).
\]
On the large tail define a real vector and $p$ further real vectors by
\begin{equation}
 v_i=\sqrt{\left|\frac{Q(a_i)}{P'(a_i)}\right|},\qquad
 w_j=(A-b_jI)^{-1}v,\qquad
 u_j=\sqrt{\frac{P(b_j)}{|Q'(b_j)|}}\,w_j.
 \label{auxperiod20-residues}
\end{equation}
For $p=0$ the empty product is one and there are no $u_j$.
Since $p$ is even, $Q(a_i)>0$ and
$\operatorname{sgn}P'(a_i)=(-1)^i$.  Partial fractions give
\begin{equation}
 \frac{Q(t)}{P(t)}
   =\sum_{i=0}^{p}\frac{(-1)^iv_i^2}{t-a_i}.
 \label{auxperiod20-resolvent}
\end{equation}
Its leading coefficient at infinity is one, so $\langle v,v\rangle=1$
for the signed Hermitian form.  At $b_j$ it gives
$\langle v,w_j\rangle=0$.  Subtracting its values at distinct $b_j,b_k$
gives $\langle w_j,w_k\rangle=0$.  Differentiating at $b_j$ gives
\[
 \langle w_j,w_j\rangle=-\frac{Q'(b_j)}{P(b_j)},
 \qquad \operatorname{sgn}\!\left(-Q'(b_j)\right)=(-1)^j.
\]
Thus $\langle u_j,u_k\rangle=(-1)^j\delta_{jk}$.  Furthermore,
$Aw_j=b_jw_j+v$, so the compression of $A$ to their span has
diagonal entries $b_j$.  Extend this isometry by the identity on $X$,
calling it $i_0$, and set $W=(i_0,v)$.  We have
\begin{equation}
 W\in U(\epsilon\oplus1),\qquad
 i_0^\dagger A i_0=B_0,\qquad i_0^\dagger i_0=I.
 \label{auxperiod20-stationary-matrix}
\end{equation}
All differences between the nodes have absolute value at most $6B$.
The nonzero integral factors in $P'(a_i)$ and $Q'(b_j)$, and the
positive differences $b_j-a_i$, have absolute value at least one.
Consequently
\[
 |v_i|\le(6B)^{p/2},\qquad
 |(u_j)_i|\le(6B)^{p+1/2}\le(6B)^{p+1}.
\]
The identity entries on $X$ obey the same bound.  The entry bound for
a square matrix gives
$\|W\|_{\rm op}^2\le(n+1)^4(6B)^{2p+2}\le\beta$.
Take $\omega=W^{-1}$; for a sign-unitary matrix
$W^{-1}=J W^*J$ and hence $\|\omega\|_{\rm op}=\|W\|_{\rm op}$.
The fixed signed coordinate permutations carrying the two steep
numberings to the given spaces are unitary for the Euclidean norms.  Conjugating
this construction by them gives the stated point in the original
$U(\epsilon\oplus1)$ and preserves all these norm bounds.
\Slink{New/Appendix/DiscreteSeries/PositionGroup}{L637-L676}{The stationary one-vector identity};
\Slink{New/Appendix/DiscreteSeries/StationaryPosition}{L699-L747}{Stationary compression}.

For $r\in U(\epsilon)$ put $g=W(r\oplus1)W^{-1}$.  It fixes $v$,
and every element fixing $v$ arises in this way, because $v$ has
signed norm one and $i_0$ is an isometry onto its orthogonal
complement.  The map is a proper closed embedding.  Directly,
\begin{equation}
 g-I=i_0(r-I)i_0^\dagger,\quad
 \operatorname{tr}(g-I)=\operatorname{tr}(r-I),\quad
 \operatorname{tr}\big(A(g-I)\big)
       =\operatorname{tr}\big(B_0(r-I)\big).
 \label{auxperiod20-traces}
\end{equation}
The common $U(X)$ acts diagonally in this pair.  Each lowest vector
is fixed by it: on $X$ its highest weight is zero, and every proper
weight cut contains the whole zero block or none of it.

We give the phase estimate for
\[
 \theta(r)=c_{-l'}(g)\overline{c_{-l}(r)}
            =c_l(r)\overline{c_{l'}(g)}.
\]
Put $D=(2n+1)^2$, $t=D\log\beta$, $\rho=10^{-13}/t$ and
$\eta=e^{-100t}$.  The determinant-decay calculation preceding
\eqref{phase-defect27}, applied separately to the two parameters,
gives
\[
 |\theta(r)|^4\le
  \big(1+\|Y(g)\|_{\rm F}^2\big)^{-H}
  \big(1+\|Y(r)\|_{\rm F}^2\big)^{-H},
\]
where $Y$ retains precisely the entries of opposite signs in each
group.  If $F^2=\|Y(g)\|_{\rm F}^2+\|Y(r)\|_{\rm F}^2>\rho^2$,
the product in the denominator is at least $1+F^2$; thus
$|\theta(r)|\le\exp(-H\rho^2/8)\le\eta$.

Suppose $F\le\rho$.  The signed unitary equation gives the row
identity
\[
 \|(z-I)_{i,*}\|_2^2
     =2\sum_j|Y(z)_{ij}|^2-2\Re(z_{ii}-1).
\]
Multiply it for $g$ by $-a_i$, and for $r$ by $b_j$, including the
zero weights on $X$.  The trace terms cancel by
\eqref{auxperiod20-traces}.  The weights in the first sum are at
least $B$ off $X$, all other weights are nonnegative, and every
weight used is at most $3B$.  Hence the sum of the squared row
norms of $g-I$ off $X$ is at most $6F^2$.  Applying this to the
inverse pair gives the same bound for the columns off $X$.

Write $a=g_{XX}$.  The signed Gram equation gives
$\|a^*a-I\|_{\rm F}\le6F^2\le6\rho^2\le\rho$.
In $a=U|a|$ we therefore have
$\||a|-I\|_{\rm F}\le\|a^*a-I\|_{\rm F}\le\rho$.
Multiply the pair on the left by the common copy of $U^*$.
This preserves $\theta$ and the two noncompact norms.  For the
translated pair $(g',r')$ the row, column and $X$-block bounds give
\[
 \|g'-I\|_{\rm F}^2\le13\rho^2.
\]
Summing the unweighted row identities and using
\eqref{auxperiod20-traces} gives
\[
 \|r'-I\|_{\rm F}^2
  =\|g'-I\|_{\rm F}^2-2\|Y(g')\|_{\rm F}^2
                         +2\|Y(r')\|_{\rm F}^2
  \le15\rho^2.
\]
Both matrices are within $4\rho$ of identity in Frobenius norm.
\Slink{New/Appendix/DiscreteSeries/Localization}{L540-L712}{The two noncompact factors and simultaneous localization}.

The normalized Gaussian estimate proved by the compact-minor
calculation above applies to each factor: for any parameter $h$
of rank $d$ in the stated range and $\|z-I\|_{\rm F}\le\delta$,
\begin{equation}
 \delta t\le10^{-12}
 \quad\Longrightarrow\quad
 \exists A_z\in[0,1]:\quad
 \left|c_h(z)e^{-\operatorname{tr}(\mu_h\log z)}-A_z\right|
       \le A_z/10+e^{-100t}.
 \label{auxperiod20-gaussian}
\end{equation}
Indeed $t\ge d^2\log(d+L+1)$ and $t\ge\max(1,d^2)$ here.
The earlier proof uses the normalized Flensted--Jensen integral,
the pointwise bound $|M_{\mu_h}(k)|^2\le e^{-Q_{\mu_h}(k)/2}$,
and compact Schur orthogonality; it imposes no compactness on the
other factor and allows either sign of the weight.
Lemma~\ref{period21-logarithmic-phase}, applied to
$g'=W(r'\oplus1)W^{-1}$, gives
$\operatorname{tr}(A\log g')=\operatorname{tr}(B_0\log r')$.
The common trace is purely imaginary: $\log r'$ is skew-adjoint for
the Hermitian form, and $B_0$ is self-adjoint. The two phase factors
in $\theta(r')$ therefore cancel.
Since $4\rho t<10^{-12}$, its value is within $ac/3+4\eta$ of
$ac$ for some $a,c\in[0,1]$.  This proves, both near and far,
\begin{equation}
 (|\theta(r)|-2\Re\theta(r))_+\le12\beta^{-100D}.
 \label{auxperiod20-cone}
\end{equation}
\Slink{New/Appendix/DiscreteSeries/GaussianShape}{L327-L391}{Gaussian estimate for an arbitrary large-gap parameter};
\Slink{New/Appendix/DiscreteSeries/Periods}{L262-L352}{Cancellation of the two phases}.

The volume comparison uses the Haar
measure without a change-of-variables constant.  Set
$J_r=g\oplus r$, $\delta=(200\beta^5)^{-1}$,
$v_* =\operatorname{vol}\{r:\|J_r-I\|_{\rm op}\le\delta\}$ and
$G(r)=(2/\|J_r\|_{\rm op})^{9D}$.  Properness and continuity give
$0<v_*<\infty$.  The large-gap decay gives $|\theta|\le G^2$.
On this small ball, the derivative bound
$(d+1)^4(L+d+1)\le\beta^5$ and
$\|\log z\|_{\rm op}\le2\delta$ give $|c_h(z)|\ge1/2$,
and therefore $|\theta|\ge1/4$.

In the image ball $\|J_r\|\le T\ge1$, a maximal
$\delta/T$-separated set has at most
$(1+2T^2/\delta)^{2D}$ elements by the elementary disjoint-ball
volume argument in the real matrix space of dimension $2D$.
Every image point is in a right translate of the small ball,
because $\|J_s^{-1}\|=\|J_s\|\le T$.
Right invariance consequently gives, with
$K=(1+8/\delta)^{2D}\le\beta^{12D}$,
\[
 \int G\le2^{9D}K v_*\sum_{j\ge0}2^{-5Dj}
             \le2^{9D+1}K v_*.
\]
It also proves integrability of $G^2$.  The deficit in
\eqref{auxperiod20-cone} is at most $3|\theta|$; taking the geometric
mean bounds it by $6\beta^{-50D}G$.  Its integral is at most
$v_*/8$, since $\beta\ge10^{12}$. Write $I=\int\theta$.
By unitarity of the coefficients,
$\theta(r^{-1})=\overline{\theta(r)}$. The unitary group is
unimodular, so inversion preserves Haar measure and $I$ is real.
Consequently
\[
 v_*/4\le\int|\theta|\le2I+v_*/8,\qquad I\ge v_*/16>0 .
\]
If $\|r-I\|\le1$, then $\|r\|\le2$ and
$\|g\|\le1+\|W\|^2\le\beta+1\le2\beta$.
The same covering at $T=2\beta$ gives
\[
 \operatorname{vol}\{r:\|r-I\|\le1\}
   \le(1+8\beta^2/\delta)^{2D}v_*
   \le\beta^{16D}v_*
   \le\beta^{20D}I.
\]
\proofcode{}{The formal period bound is stated in absolute value.
Keeping the real part in the integrated estimate also gives the sign.
See \rangeref{New/Appendix/DiscreteSeries/Periods}{L423-L459}{Periods},
\rangeref{New/Appendix/DiscreteSeries/PositionGroup}{L637-L676}{PositionGroup},
\rangeref{New/Appendix/DiscreteSeries/StationaryPosition}{L699-L747}{StationaryPosition},
\rangeref{New/Appendix/DiscreteSeries/PositionGroup}{L678-L743}{PositionGroup}}
\end{proof}

\begin{checkpointlemma}[The auxiliary scales meet every bound]
\label{auxperiod20-scales}
On the fixed admissible datum set
\[
 n=r,\quad p=2\varrho+2=m,\quad
 L=\lceil20b\rceil,\quad H=r^7,\quad A=r^4,\quad
 N_0=20(2r+1)^2,
\]
\begin{equation}
 \beta=(\sqrt M)^{\lceil x\rceil},\qquad
 R=\beta^{20A(f+1)},\qquad
 \kappa=8fr\operatorname{rd}_E+48r^6f^2C_E+1,
 \qquad C_E=q_1d.
 \label{auxperiod20-choices}
\end{equation}
Choose an integer \(e_*\) in the interval
\[
 20\lceil x\rceil r^4(f+1)(3r+2)\le e_*\le x^{40}.
\]
The left endpoint is an admissible choice. The parameters on $Y_0$ and $\widetilde Y_0^0=Y_0\oplus\langle1\rangle$
satisfy Theorem~\ref{auxperiod20-period} at every infinite place,
with $B=\kappa_0(\tau)$, and the same $\beta,H,L$.  They have
the gaps needed for $4A$ and $2A$, respectively.  Moreover,
\begin{align}
 8(r+1)^2&<A,& N_0&<A,&2f(r+1)+2&\le A,\notag\\
 M\kappa^2&\le\beta,&2000(r+L+1)^6&\le\beta,&f&\le\beta,
 \label{auxperiod20-deep-sizes}\\
 R^{3r+2}&\le|\tau(\pi_M^{e_*})|=M^{e_*/2}
 &&\text{for every infinite place }\tau.\notag
\end{align}
\end{checkpointlemma}

\begin{proof}
The admissible hierarchy gives
\[
 x\ge10^{100},\quad x^5\le r\le3x^5,\quad
 m\le2\sqrt x,\quad f,q_1,\operatorname{rd}_E\le x^{12},\quad
 C_E\le x^{13},
\]
\begin{equation}
 b\ge x^{10^{12}},\qquad \log b\le x^{1/100},\qquad
 b^{20}\le M\le b^{22},\qquad 1\le B\le2b.
 \label{auxperiod20-elementary-sizes}
\end{equation}
Here $b\ge x^{10^{12}}$ follows by composing the two powers
$x^{10^6}\le x_1$ and $x_1^{10^6}\le b$.
The lower bound on $\log\log b$, followed by
$100\log\log b\le\log x$, gives the deliberately weaker
$x\ge10^{100}$ and $d\le x$, so $C_E=q_1d\le x^{13}$.
The field and rank estimates are also proved in
\S\ref{data-existence-human}.
\Slink{New/Reduction/Data/AdmissibleData}{L96-L118}{The fixed hierarchy};
\Slink{New/Reduction/Data/Sizes}{L12-L25}{Ranks, fields and level sizes}.

The parity and steepness assertions can be checked directly from
the given weights.  In the grid numbering the doubled entries are
$2\operatorname{targetParameter}(i)+z$, with $z=0,1$.  Twice the
lowest weight subtracts the signed count of entries above and below
$i$.  On the first $k-1$ positive entries this count is
$k-2-2i+z$, exactly the doubled parameter, so the weight is zero.
On tail coordinate $j$ the count is
$-(k-z)(-1)^j$.  The lowest tail weights are therefore
\[
 \mu_z(j)=-B-(j+\tfrac12)\Delta
                  +\frac z2+\frac{k-z}{2}(-1)^j,
 \qquad \Delta=2r^8.
\]
They are integers because $k,\Delta$ are even; when $z=1$ the
two half-integer terms have integral sum.  Consecutive weights
differ by $-\Delta-(k-z)(-1)^j<0$.  Since
$\Delta^2\le B$ and $m+1\le\Delta$, these weights lie in
$[-3B,-B]$.  Their signs alternate, starting with $+$, and the
tail lengths are $m$ and $m+1$.
The first is even.  The parameter on the enlarged group is
the negative of the steep grid parameter, as required in
Theorem~\ref{auxperiod20-period}.  All doubled entries have absolute
value at most $20b\le L$.  The gap $2r^8$ dominates
$500(r+1)^3+r^7$; also $4r^4\le r^7$.
\Slink{New/Determinant/AuxiliaryForms/DeepLevelPoincarePeriod}{L52-L156}{The signed count and original steep parameters};
\Slink{New/Determinant/AuxiliaryForms/DeepLevelVanishing}{L701-L745}{The parameter and scale choices}.

Write $q=\sqrt M$.  We have $q\ge b^{10}$,
$r+1\le q$ and $6B\le12b\le q$.  Consequently
\[
 (r+1)^4(6B)^{2m+2}\le q^{2m+6}
             \le q^{\lceil x\rceil}=\beta.
\]
The last inequality uses $2m+6\le4\sqrt x+6\le x$.
Also $\beta\ge b^{10x}$, which dominates $10^{12}$ and
$2r+1+L$.  Since $\lceil x\rceil\le2x$,
\[
 \log\beta\le22x\log b\le22x^{101/100},\qquad
 (2r+1)^2\le9r^2.
\]
It follows that
\[
 10^{30}\big((2r+1)^2\log\beta\big)^3
    \le10^{38}r^6x^{303/100}\le r^7,
\]
because $r\ge x^5$ and $10^{38}\le x^{197/100}$.
This verifies all the local-period inequalities.

For the global conditions, $8(r+1)^2\le32r^2<r^4$,
$N_0\le180r^2<r^4$, and
$2f(r+1)+2\le13x^{17}\le x^{20}\le r^4$.
The explicit cusp constant obeys
\[
 \kappa\le24x^{29}+34992x^{67}+1\le x^{70}.
\]
Thus $M\kappa^2\le b^{22}x^{140}\le b^{23}\le\beta$.
Since $L\le21b$, $r+L+1\le23b$, and
$2000(23b)^6\le b^7\le\beta$.  Also $f\le x^{12}\le\beta$.
Finally
\[
 \lceil x\rceil\,20r^4(f+1)(3r+2)
   \le71280x^{38}\le x^{40}\le b.
\]
Thus the interval for \(e_*\) is nonempty and \(q^{e_*}\ge R^{3r+2}\).
If \(x\) varies on a piece of \([X,2X]\) with \(r,f\) fixed, one can
use the left endpoint evaluated at the largest cutoff on that piece:
\(\lceil2X\rceil\le2\lceil x\rceil\), and \(2\cdot71280x^{38}\le x^{40}\).
The depth is fixed before the twisting character and the auxiliary form.
\proofcode{, comparison}{Lean uses the weight \(b\) as the depth.
The column separation only requires \(q^{e_*}\ge R^{3r+2}\).
\rangeref{New/Reduction/Data/AdmissibleData}{L96-L118}{AdmissibleData},
\rangeref{New/Reduction/Data/Sizes}{L12-L25}{Sizes},
\rangeref{New/Determinant/AuxiliaryForms/DeepLevelVanishing}{L723-L768}{DeepLevelVanishing}}
\end{proof}

\subsection{Exact phase cancellation and positivity of the restriction period}
\label{period21-section}

The phase in Theorem~\ref{auxperiod20-period} cancels, which
also determines the sign of the period.  All matrix logarithms below are the
power-series logarithms on the operator-norm ball of radius one
about the identity.

\begin{checkpointlemma}[The logarithmic phase is exact]
\label{period21-logarithmic-phase}
Let \(i:V\longrightarrow V'\) be an isometric embedding of
nondegenerate Hermitian spaces, let \(\langle v,v\rangle=1\) with \(v\) spanning
its orthogonal complement, and put \(W=(i,v)\).
Suppose \(A\) and \(B\) satisfy \(i^\dagger A i=B\).
For \(u\in U(V)\), set \(g=W(u\oplus1)W^{-1}\).
If \(\|g-I\|_{\rm op}<1\) and \(\|u-I\|_{\rm op}<1\), then
\[
 \operatorname{tr}(A\log g)=\operatorname{tr}(B\log u).
\]
In particular the phase cancellation used in the auxiliary
restriction period has no error depending on the size of the
lowest weights.
\end{checkpointlemma}

\begin{proof}
Conjugating the convergent logarithm series by $W$ gives
$\log g=W(\log u\oplus0)W^{-1}=i(\log u)i^\dagger$.
Cyclicity of the trace and $i^\dagger Ai=B$ give the identity.
\proofcode{}{For the stationary compression and the comparison of the
two normalized phases see
\rangeref{New/Appendix/DiscreteSeries/StationaryPosition}{L699-L747}{StationaryPosition}
and \rangeref{New/Appendix/DiscreteSeries/Periods}{L262-L352}{Periods}.
Here the compression identity is applied term by term to the logarithm}
\end{proof}

\begin{checkpointcorollary}[The product of the archimedean restriction periods]
\label{period21-positive-period}
At each infinite place \(\tau\) in the auxiliary construction let
\(I_\tau\) be the restriction period at the point \(\omega_\tau\)
of Theorem~\ref{auxperiod20-period}. Then \(\prod_\tau I_\tau>0\)
for the prescribed Haar measures.
\end{checkpointcorollary}

\begin{proof}
Lemma~\ref{auxperiod20-scales} verifies the hypotheses of
Theorem~\ref{auxperiod20-period} at every infinite place. Each
factor is positive by that theorem, and the product is finite.
\proofcode{}{The local estimate in absolute value is
\rangeref{New/Appendix/DiscreteSeries/PositionGroup}{L678-L743}{PositionGroup}.
The proof of Theorem~\ref{auxperiod20-period} determines the sign
of each integral}
\end{proof}

\subsection{The first path and the restriction map}
\label{auxfirst20-section}

Write $V=Y_0$, $n=\dim_E V$, and $Z=V\oplus\langle1\rangle$.
Keep the groups, lattices, measures and archimedean vectors of the lift.
Put
\begin{equation}
 a=\pi_M^{e_*},\quad \mathfrak b=(a),\quad
 C_E=q_1d,\quad
 \kappa=8fn\operatorname{rd}(E)+48n^6f^2C_E+1.
 \label{eq:local-af20-1}
\end{equation}
Here \(e_*\) is the depth from Lemma~\ref{auxperiod20-scales} and
\(f=[E:\mathbb Q]/2\). Since \(e_*\ge1\), reduction from the auxiliary
level to the original level at \((\pi_M)\) is defined.
The source space is the full space $\mathcal F_V(J_M)$ of
principal-level forms.  The auxiliary spaces $\mathcal H_i$ are the
forms of principal level $J(\mathfrak b)$ on
$\widetilde Y^i_0$.  Thus $\mathcal H_0$ is a space on $Z$,
and $\mathcal H_m$ is a space on the definite auxiliary
endpoint.

\paragraph{A pointwise bound for cuspidal forms.}

\begin{checkpointlemma}[Short vectors and small radical representatives]
\label{auxfirst20-cusp}
Let $x\in U(V)(\mathbb A)$ and let $\lambda(x)$ be the first
minimum of its original Hermitian lattice, cut off at $1$.
If $0<\delta\le1$ and
\begin{equation}
       \lambda(x)<\left(\frac{\delta}{M\kappa^2}\right)^n,
 \label{eq:local-af20-2}
\end{equation}
then there is a nonzero rational isotropic subspace $A\subset V$
such that every point of the adelic unipotent radical $N_A$, in
the frame at $x$, has a representative modulo its rational points
whose real part lies in $\|u-1\|\le\delta$ and whose finite part
lies in $J(M)$.  Consequently, a continuous cuspidal form $y$
fixed by $J(M)$ satisfies
\begin{equation}
 |y(x)|\le
 \sup_{\|u-1\|\le\delta}|y(x(u,1))-y(x)|.
 \label{eq:local-af20-3}
\end{equation}
\end{checkpointlemma}

\begin{proof}
We give the constant calculation, including the finite reduction.
Minkowski's second theorem for the determinant-one
Hermitian lattice supplies an $E$-basis of lattice vectors with
ordered Euclidean lengths
$\alpha_0\le\cdots\le\alpha_{n-1}$ and
$\prod\alpha_i\le\kappa^n$.  This is the same
Minkowski estimate used in the short-frame construction; the
permitted constant $8fn\operatorname{rd}(E)$ is a summand of
$\kappa$.  If $\xi$ is a nonzero lattice vector, then
\begin{equation}
                    1\le\|\xi\|\alpha_{n-1}.
 \label{eq:local-af20-4}
\end{equation}
Indeed otherwise its Hermitian pairing with every basis vector
is zero: each pairing is an algebraic integer all of whose
absolute values are less than $1$, so the product formula
annuls it.  Nondegeneracy then gives $\xi=0$.

Put $\theta=\delta/(M\kappa^2)$.  A vector of length
less than $\theta^n$, together with \eqref{eq:local-af20-4}, gives
\[
 \prod_{i<n-1}\alpha_i<(\theta\kappa)^n.
\]
Since $0<\theta\kappa\le1$, pairing the $n-1$ factors in
reverse order gives an index $i$ with
$\alpha_i\le\alpha_{n-2-i}$ and
$\alpha_i\alpha_{n-2-i}<\theta\kappa$.
For $n=1$ the preceding strict product inequality is already
impossible.  Let $X$ consist of the first $i+1$ basis vectors
and let $Y$ consist of the first $n-1-i$; redundant columns may
be repeated to make both matrices square.  The same product-formula
argument gives
\begin{equation}
 X^*JX=X^*JY=0,
 \quad \operatorname{im}Y=(\operatorname{im}X)^\perp,
 \quad x_0y_0<\frac{\delta}{M\kappa},
 \label{eq:local-af20-5}
\end{equation}
where $x_0=\alpha_i\le y_0=\alpha_{n-2-i}$.
The equality of subspaces follows from their dimensions.

Here is an elementary rounding argument specific to the original
field, which also proves the required bound with $C_E$.
Embed $E\subset\mathbb Q(\zeta_{C_E})$.  The integers
$\operatorname{Tr}_{\mathbb Q(\zeta_{C_E})/E}(\zeta_{C_E}^j)$
span $E$ over $\mathbb Q$ and have absolute value at most $C_E$
at every embedding.  Select $2f$ independent ones.  Finite-adelic
approximation first makes the finite remainder integral.  Rounding
the real coefficients in this integral basis then makes every
complex absolute value at most $fC_E\le(2f)^2C_E$.
Applied entrywise to a square matrix, this yields a map $r$ into
rational matrices with integral finite remainder and archimedean
operator norm at most
\begin{equation}
                         4n^2f^2C_E.
 \label{eq:local-af20-6}
\end{equation}
Only a full integral sublattice is used, so an integral basis of
$\mathcal O_E$ is unnecessary.

the radical calculation which permits this rounding
does not require an integral Witt basis.  In the adelic frame write
$J_0$ for the sign matrix (the identity at finite places), and use
the same letters $X,Y$ for the framed matrices.  Over $E$ choose
$e,b_0$ with $Ye+2Mb_0X^*J=1$, possible by \eqref{eq:local-af20-5}.
For $T=wX^*$ with $X^*J_0w=0$, put
\begin{equation}
 \mathcal R(T)=1+2(T-T^*-T^*J_0T)J_0.
 \label{eq:local-af20-7}
\end{equation}
Expansion proves that $\mathcal R(T)$ is unitary, fixes $X$,
acts trivially on $X^\perp/X$, and
\begin{equation}
 \mathcal R(wX^*)\mathcal R(zX^*)
   =\mathcal R((w+z-Xw^*J_0z)X^*).
 \label{eq:local-af20-8}
\end{equation}
Every element of this radical has the form
$\mathcal R(YcMX^*)$.  One explicit choice is
$c=e(u-1-X(Mb_0)^*J_0u)b_0$, with all the displayed
rational matrices transported to the adelic frame.
Set $d_0=-(Yr(c)M)^*J_0Yc$ and
$w=(Xr(d_0)-Yr(c))M$.  Formula \eqref{eq:local-af20-8} shows that the
rational radical element $\mathcal R(wX^*)$ changes $u$ to
\begin{equation}
       \mathcal R\bigl(M\{Y(c-r(c))-X(d_0-r(d_0))\}X^*\bigr).
 \label{eq:local-af20-9}
\end{equation}
The parameter inside braces times $X^*$ is integral at finite
places.  At every infinite place its norm is at most
\[
 4n^6f^2C_E(y_0+x_0)x_0
 \le 8n^6f^2C_Ex_0y_0
 \le \frac{\delta}{6M},
\]
by \eqref{eq:local-af20-5} and $48n^6f^2C_E\le\kappa$.
In \eqref{eq:local-af20-7} this gives $\|\mathcal R(MT)-1\|\le\delta$:
the linear and quadratic terms are bounded by
$2\delta/3+\delta^2/18\le\delta$.
All finite entries of $\mathcal R(MT)-1$ are divisible by $M$.
This proves the asserted representative property.  Rational
unipotent quotients are compact, as follows as well by rounding
the two parameters in \eqref{eq:local-af20-9}.  Average
$y(x)-y(xu)$ over that compact quotient with mass one.
Cuspidality makes its average $y(x)$; every difference is
bounded by the right side of \eqref{eq:local-af20-3}.
\proofcode{}{\rangeref{Lib/Adelic/AutomorphicForms/UnipotentRadical}{L339-L454}{UnipotentRadical},
\rangeref{Lib/Adelic/AutomorphicForms/Cuspidality}{L200-L341}{Cuspidality},
\rangeref{Lib/Adelic/AutomorphicForms/Cuspidality}{L499-L664}{Cuspidality}}
\end{proof}

\paragraph{The period of a deep-level Poincar\'e series.}
In the next three lemmas $R$ denotes a large positive real radius,
not the number $m$ of theta lifts.  Let $\ell_w$ and $\ell'_w$
be respectively the original doubled Harish--Chandra parameters
of the forms on $V$ and $Z$.  Write $c_w,c'_w$ for their unit
matrix coefficients and $d_w$ for the formal degree of $c_w$.
Our convolution is
\begin{equation}
 R(k)y(x)=\int_{G_\infty}k(u)y(x(u,1))\,du,
 \quad e(u)=\prod_wd_w\overline{c_w(u_w)}.
 \label{eq:local-af20-10}
\end{equation}
Thus $R(e)y=y$.  The opposite-sign gaps of $\ell$ and $\ell'$
have excess respectively $4A$ and $2A$; $|\ell_w|\le L$.
We use the Haar measures fixed above.

\begin{checkpointlemma}[Kernel variation and slice integrals]
\label{auxfirst20-kernel}
Assume the inequalities of Lemma~\ref{auxperiod20-scales}, with
$A=r^4$, $\beta=(\sqrt M)^{\lceil x\rceil}$,
$N_0=20(2n+1)^2$ and $R=\beta^{20A(f+1)}$.
Put
\[
 H(u)=\prod_wd_w(2/\|u_w\|)^{2A},\qquad
 K_*=\{\beta^{N_0}(2\beta)^{3A}\}^{f}.
\]
Then
\begin{align}
 \int H&\le \frac{R}{16\beta K_*},
 \label{eq:local-af20-11}\\
 |e(u^{-1}z)-e(z)|
   &\le\{H(u^{-1}z)+H(z)\}\,\frac{\beta}{R}
            &&(\|u-1\|\le R^{-2}).
 \label{eq:local-af20-12}
\end{align}
For $\alpha,\omega\in U(Z)_\infty$ define
\[
 \psi_{\alpha,\omega}(g)=
   \prod_w\overline{c'_w(\alpha_w^{-1}g_w\omega_w)},\quad
 v=\operatorname{vol}\{u\in U(V)_w:\|u-1\|\le1\},
\]
and
\begin{equation}
 K(\alpha,\omega)=
    \prod_w\left[(2(\|\alpha_w\|\|\omega_w\|)^2)^A\,16^A v\right].
 \label{eq:local-af20-13}
\end{equation}
If $t>0$ and $t\le\prod_w\|g_w\operatorname{diag}(u_w,1)\|$
for every $u$, then
\begin{equation}
 \int_{U(V)_\infty}
  |\psi_{\alpha,\omega}(g\operatorname{diag}(u,1))|\,du
           \le K(\alpha,\omega)t^{-A}.
 \label{eq:local-af20-14}
\end{equation}
\end{checkpointlemma}

\begin{proof}
The large-gap coefficient estimate and the Casimir derivative
estimate already proved for the coefficients give
\begin{equation}
 |c_w(g)|\le(2/\|g\|)^{4A},\quad |c_w(g)|\le1,
 \quad |c_w(gu)-c_w(g)|
       \le100(n+L+1)^5\|u-1\|.
 \label{eq:local-af20-15}
\end{equation}
For the first bound use the compact-dual Haar measure. Rescaling this
measure multiplies the formal degree by the inverse factor, so
\(d_w\,du_w\) is independent of that choice. Section~\ref{full:traces}
gives \(d_w\le(n+L+1)^{n(n-1)/2}\). The inverse-norm moment
following \eqref{eq:unitary-operator-ball} is at most one at
exponent \(2A\), since \(2pq+2\le 2A\) in each noncompact signature.
Consequently
\(d_w\int(2/\|u\|)^{2A}\,du\le\beta^{n^2+2A}\), since
\(n+L+1\le\beta\). Multiplying over the \(f\) places proves
\eqref{eq:local-af20-11}, using \(16\le\beta\), \(N_0<A\) and
\((n^2+2A+N_0+6A)f+2\le20A(f+1)\).

Put $q(z)=\prod_w\overline{c_w(z_w)}$ and
$D(z)=\prod_w(2/\|z_w\|)^{2A}$.
Telescoping the product in \eqref{eq:local-af20-15} gives
$|q(u^{-1}z)-q(z)|\le\beta^2R^{-2}$.
The decay bound gives $|q(z)|\le D(z)^2$.
Taking the geometric mean of the variation bound and
$|q(u^{-1}z)-q(z)|\le D(u^{-1}z)^2+D(z)^2$ gives
\eqref{eq:local-af20-12} after multiplication by $\prod_wd_w$.

For the slice, submultiplicativity gives, place by place,
\[
 |c'_w(\alpha^{-1}h\omega)|
 \le (2(\|\alpha\|\|\omega\|)^2)^A
              (2/\|h\|)^A\|h\|^{-A}.
\]
The last factor contributes $t^{-A}$ after multiplication over
places. For the remaining integral invert to the coset \(Hz\), where
\(H=\operatorname{diag}(U(V)_w,1)\) and \(z=g_w^{-1}\).
The block embedding preserves the operator norm and the radius-one
identity ball. Thus \eqref{eq:translated-haar-bound} with
\(\delta=1\) gives
\(\int_H(2/\|hz\|)^A\,dh\le 2^{A+1}3^{2(n+1)^2}v\le16^A v\),
since \(A>8(n+1)^2\). Fubini yields \eqref{eq:local-af20-14}.
\proofcode{, comparison}{Lean estimates the full-group and slice integrals by
coverings. Here the exact ball volume gives the first integral and
\eqref{eq:translated-haar-bound} gives the second in its prescribed measure.
\rangeref{New/Determinant/AuxiliaryForms/DeepLevelVanishing}{L82-L300}{DeepLevelVanishing},
\rangeref{New/Determinant/AuxiliaryForms/DeepLevelPoincarePeriod}{L196-L289}{DeepLevelPoincarePeriod}}
\end{proof}

\begin{checkpointlemma}[Separated last columns and the main term]
\label{auxfirst20-poincare}
Let $y$ be an automorphic function of level $J(a)$ with
$|y|\le S$, and let $\|\tau(a)\|\ge R^{3n+2}$ at every
infinite place.  If
\begin{equation}
                 R^2\le R^{3n+2}\lambda(x),
 \label{eq:local-af20-16}
\end{equation}
then the period over $[U(V)]$ of
\begin{equation}
 \sum_{\gamma\in U(Z)(E)}
  \psi_{\alpha,\omega}((\iota(x)^{-1}\gamma\iota(h))_\infty)
  1_{J_Z(a)}(\iota(x)^{-1}\gamma\iota(h))_f\,y(h)
 \label{eq:local-af20-17}
\end{equation}
differs from
$\operatorname{vol}(J_V(a))R(\psi_{\alpha,\omega}\circ\iota)y(x)$
by at most
\begin{equation}
    \operatorname{vol}(J_V(a))K(\alpha,\omega)S\frac{10}{R}.
 \label{eq:local-af20-18}
\end{equation}
Here $\iota(h)=\operatorname{diag}(h,1)$ and the period and
all its unfolding sums are absolutely convergent.
\end{checkpointlemma}

\begin{proof}
Take representatives for the right cosets
$U(Z)(E)/\iota(U(V)(E))$ which meet the displayed finite
level condition.  Send a representative $\gamma$ to the last
column of $\iota(x)^{-1}\gamma$, in the Euclidean coordinates
over all infinite places.  This is injective on the cosets:
equal columns imply that $\gamma^{-1}\gamma'$ fixes the last
basis vector, hence lies in $\iota(U(V)(E))$.
For two contributing columns, their difference divided by $a$
is a lattice vector in the frame of $V_x\oplus\langle1\rangle$.
The added positive line does not decrease the cutoff first
minimum.  Distinct columns are therefore at distance at least
$R^{3n+2}\lambda(x)\ge R^2$.
The column of the identity coset has length $\sqrt f\le f\le R$.
The other columns $z_\gamma$ have length at least $R^2/2$.

For use here, the elementary packing sum in real dimension
$D_0=2f(n+1)$ is
\begin{equation}
 \sum_{\gamma\ne1}(R/\|z_\gamma\|)^A\le10/R
           \qquad(A\ge D_0+2, R\ge10).
 \label{eq:local-af20-19}
\end{equation}
Indeed points at mutual distance at least $h$ and distance
at least $h$ from zero obey
$\sum\|z\|^{-A}\le(5/h)^A$ for $A\ge D_0+2$.
To see this, disjoint radius-$h/2$ balls give
$\#\{\|z\|\le t\}\le(1+2t/h)^{D_0}$ for $t\ge h$;
layer-cake integration bounds the sum by
$3^{D_0}A/(A-D_0)\,h^{-A}\le(5/h)^A$.
Apply this with $h=R^2/2$ and use
$(10/R)^A\le10/R$.

The last column is fixed by right multiplication by $\iota(h)$.
Its Euclidean norm is at most
$f\prod_w\|(\iota(x)^{-1}\gamma\iota(h))_w\|$.
Thus \eqref{eq:local-af20-14} bounds the absolute integral of its coset term
by
\[
 \operatorname{vol}(J_V(a))K(\alpha,\omega)S
                         (R/\|z_\gamma\|)^A.
\]
The finite fiber is either empty or one translate of $J_V(a)$,
since $\iota(h)\in J_Z(a)$ exactly when $h\in J_V(a)$.
The series of these absolute integrals converges by \eqref{eq:local-af20-19}.
Tonelli and ordinary quotient unfolding are therefore justified.
For the identity coset change variables $h=xu$; its finite
integral is exactly $\operatorname{vol}(J_V(a))$, since $y$
has level $J_V(a)$.  This is precisely the asserted main term,
with no extra level index or formal degree.
\proofcode{}{\rangeref{New/Determinant/AuxiliaryForms/DeepLevelPoincarePeriod}{L302-L435}{DeepLevelPoincarePeriod},
\rangeref{New/Determinant/AuxiliaryForms/DeepLevelPoincarePeriod}{L599-L761}{DeepLevelPoincarePeriod}}
\end{proof}

\begin{checkpointproposition}[One real translate detects every principal form]
\label{auxfirst20-separation}
There is a single $\omega\in U(Z)_\infty$, independent of
$y$, of every twist and of every later embedding, such that
\begin{equation}
 \bigl\langle y,\phi(\iota(\cdot)(\omega,1))\bigr\rangle=0
      \quad\hbox{for every }\phi\in\mathcal H_0
                   \quad\Longrightarrow\quad y=0
 \label{eq:local-af20-20}
\end{equation}
for $y\in\mathcal F_V(J_M)$.
\end{checkpointproposition}

\begin{proof}
Choose $\omega$ from Theorem~\ref{auxperiod20-period}, so that
$\|\omega_w\|^2\le\beta$ and
\begin{equation}
 v\le\beta^{N_0}|I_w|,\quad
 I_w=\int_{U(V)_w}c_w(u)
         \overline{c'_w(\omega_w^{-1}\iota(u)\omega_w)}\,du.
 \label{eq:local-af20-21}
\end{equation}
The one choice is made from the two parameter families.
We prove that every global bound $S$ on $|y|$ improves to $S/2$.
The cusp-kernel forms are cuspidal by the fixed-type
cuspidality argument used in Lemma~\ref{assembly20-transposition}.
On the region
$\lambda(x)<(R^{-2}/(M\kappa^2))^n$, use
Lemma~\ref{auxfirst20-cusp} and write both nearby values of $y$
as $R(e)y$.  Formula \eqref{eq:local-af20-12}, invariance of Haar measure and
\eqref{eq:local-af20-11} give
\begin{equation}
 |y(x(u,1))-y(x)|
       \le2S\frac{\beta}{R}\int H\le S/8
                   \qquad(\|u-1\|\le R^{-2}).
 \label{eq:local-af20-22}
\end{equation}
Thus $|y(x)|\le S/2$ in this region.

On the complementary region, $M\kappa^2\le\beta\le R$
implies \eqref{eq:local-af20-16}.  The Poincar\'e series in \eqref{eq:local-af20-17},
before evaluation at $\iota(h)(\omega,1)$, is the conjugate
of a form of type $\ell'$ and level $J_Z(a)$, divided by the
nonzero product of its formal degrees.  Here we use the classical
Poincar\'e-series theorem for integrable discrete-series
coefficients.  A primary reference is G.~Mui\'c,
\href{https://arxiv.org/html/1610.05483v2}{\emph{Smooth cuspidal automorphic forms and integrable discrete series}},
Lemma~6-3, Theorem~6-4 and Corollary~7-9.  To retain the arbitrary
left centre, apply Theorem~6-4 to the conjugated discrete subgroup:
for a component lattice $\Gamma$ and any real $a$,
\[
 \sum_{\gamma\in\Gamma}c'(a^{-1}\gamma g)
  =\sum_{\gamma'\in a^{-1}\Gamma a}c'(\gamma'a^{-1}g).
\]
The coefficient on the right has its fixed $K$-finite
left vector.  Pullback by $g\mapsto a^{-1}g$ preserves the
right representation and the $L^2$ norm.  Lemma~6-3 and the
compact reproducing function in the proof of Theorem~6-4 give
a bounded continuous pointwise sum; thus the ensuing restriction
to $\iota(U(V))$ is the same function, not merely an almost
everywhere representative.  Its right minimal coefficient fixes
it, and its smooth vectors have the original discrete-series
type.  On the arithmetic component, Wallach's
cuspidality theorem and the rapid-decay theorem already specified
in Lemma~\ref{assembly20-transposition} make it a cusp form in
the required space.  The adelic statement follows componentwise
as in Corollary~7-9.  For the unitary group one applies this
argument to the derived group and its compact centre, with the
given unitary central character.  The large gaps give the needed
integrability.  All these assertions concern the series before
the fixed right translation by $\omega$.
The absolute convergence of the particular restriction period
is also proved directly in Lemma~\ref{auxfirst20-poincare}.
Consequently the assumed orthogonality makes this period zero,
for every real $\alpha$.  Cancelling the positive finite level
volume in \eqref{eq:local-af20-18} gives
\begin{equation}
 |R(\psi_{\alpha,\omega}\circ\iota)y(x)|
                  \le K(\alpha,\omega)S\,10/R.
 \label{eq:local-af20-23}
\end{equation}

The rank-one convolution identity for $e$ now undoes this
smoothing.  With
$\eta=\prod_w I_w$, Schur orthogonality gives
\begin{equation}
 \int e(u)R(\psi_{\omega,\omega}\circ\iota)y(x(u,1))\,du
                  =\eta y(x),\qquad
             |\eta|\ge(v/\beta^{N_0})^f.
 \label{eq:local-af20-24}
\end{equation}
In detail, Fubini changes the left side into the integral of
$\psi_{\omega,\omega}(\iota(z))$ times
$R(e(\cdot\,z^{-1}))y(x)$; minimality of $e$ gives
$R(e(\cdot\,z^{-1}))y(x)=\overline{e(z)}y(x)/e(1)$.
The positive formal degrees cancel, producing precisely the
product in \eqref{eq:local-af20-21}, with its stated complex conjugation.
The same identity follows by first truncating both integrals;
the integrable bound below justifies the limit.

Right translation by $u$ in \eqref{eq:local-af20-23} replaces its left parameter
$\omega$ by $\iota(u)\omega$.  Pointwise, \eqref{eq:local-af20-15} and
$\|\omega_w\|^2\le\beta$ give
\begin{equation}
 |d_w\overline{c_w(u_w)}|
 (2(\|\iota(u_w)\omega_w\|\|\omega_w\|)^2)^A16^A
 \le d_w(2/\|u_w\|)^{2A}(2\beta)^{3A}.
 \label{eq:local-af20-25}
\end{equation}
The product of these bounds is integrable by \eqref{eq:local-af20-11}.
Combining \eqref{eq:local-af20-23}--\eqref{eq:local-af20-25} therefore gives
\[
 (v/\beta^{N_0})^f|y(x)|
 \le \frac{R}{16\beta K_*}
             ((2\beta)^{3A}v)^f S\frac{10}{R},
 \quad |y(x)|\le\frac{10}{16\beta}S\le S/2.
\]
Every $y$ has a finite global bound.  Iterating its halving
proves $y=0$.  Both the level $a$ and the translate $\omega$
have remained fixed.
\proofcode{}{\rangeref{New/Determinant/AuxiliaryForms/DeepLevelVanishing}{L305-L675}{DeepLevelVanishing},
\rangeref{New/Determinant/AuxiliaryForms/DeepLevelVanishing}{L694-L768}{DeepLevelVanishing}}
\end{proof}

\paragraph{Descent and restriction to the source.}
Write $A_i$ for the untwisted theta ascent from
$\widetilde Y^i_0$ to $\widetilde Y^{i+1}_0$, multiplied by
\[
             h_{+,i}=|\mathrm{GL}_{\dim\widetilde Y^i_0}
                                    (\mathcal O_E/\mathfrak b)|.
\]
Its transposed arrow carries the same factor $h_{+,i}$.
Let $U=A_{m-1}\cdots A_0$ on the conjugate-type forms and let
$\Theta^\flat$ be the composite of those transposed arrows
on the original-type forms, from $\mathcal H_m$ to $\mathcal H_0$.

\begin{checkpointlemma}[The auxiliary descent is onto]
\label{auxfirst20-descent}
The map $\Theta^\flat:\mathcal H_m\to\mathcal H_0$ is
well defined and surjective.
\end{checkpointlemma}

\begin{proof}
At an edge the finite datum is exactly the indicator of the
standard inclusion modulo $\mathfrak b$.  Principal level on
either its source or target fixes this datum, and its tame
character is trivial on that level.  Thus its transpose at the
first edge gives the asserted target level; the last ascent
gives the level of $U$ at the endpoint.

The ascent $U$ is injective.  Here is the precise use of the
triangle argument already established in
Lemmas~\ref{chain20-two-squares} and
\ref{chain20-triangle-gram}.  At each row's first edge the
standard inclusion is sharp for the same principal level
$J(\mathfrak b)$, and the target rank is more than twice the
source rank.  The first-step Rallis theorem
\eqref{theta-first-doubling} makes that first ascent injective
on the full principal-level space, not just its good subspace.
Its return by the adjoint is again in the base-level space:
finite translation commutes with the first Gram pairing.
If a weighted row chain vanishes, move one descent through the
chain with the first-square relation.  The shorter chain in
the next row kills the return of its first ascent.  Induction
on the length makes that return zero.  Pairing with the
initial vector gives the squared norm of the first ascent,
so first-step injectivity makes the initial vector zero.
All group-order weights are positive.  This proof uses only
the first square for the auxiliary triangle; no modulus
formula for that triangle is being presumed.

The ordinary bilinear transpose identity, applied at every
edge with these same weights, is
\begin{equation}
 \int_{[\widetilde Y^m_0]}\phi\,Uy
          =\int_{[\widetilde Y^0_0]}y\,\Theta^\flat\phi.
 \label{eq:local-af20-26}
\end{equation}
All arrows have the original types, so conjugation identifies
the two spaces in this formula with their Petersson duals.
If $z\in\mathcal H_0$ is orthogonal to the image, take
$y=\overline z$ and $\phi=\overline{Uy}\in\mathcal H_m$.
Then \eqref{eq:local-af20-26} says
$\|Uy\|_2^2=\langle z,\Theta^\flat\phi\rangle=0$.
Injectivity gives $z=0$.  Fixed type and level spaces are
finite dimensional; hence a subspace with zero orthogonal
complement is the whole target.
\proofcode{}{\rangeref{New/Determinant/AuxiliaryForms/FirstPath}{L50-L201}{FirstPath},
\rangeref{New/Determinant/AuxiliaryForms/FirstPath}{L205-L278}{FirstPath}}
\end{proof}

\begin{checkpointproposition}[Flat restriction with every twisted-level test]
\label{auxfirst20-restriction}
For the single point $\omega$ of
Proposition~\ref{auxfirst20-separation} there is a surjective
complex linear map
\begin{equation}
             r:\mathcal H_m\longrightarrow\mathcal F_V(J_M)
 \label{eq:local-af20-27}
\end{equation}
such that for every $m$-fold twist $\vartheta$, every
$y$ of the original type and level $J(\pi_MQ_\vartheta)$,
and every $\phi\in\mathcal H_m$,
\begin{equation}
 \langle y,r\phi\rangle
   =\int_{[U(V)]}\overline{y(h)}
                   (\Theta^\flat\phi)(\iota(h)(\omega,1))\,dh.
 \label{eq:local-af20-28}
\end{equation}
The map $r$ is chosen once, before every twist and embedding.
\end{checkpointproposition}

\begin{proof}
For $\psi\in\mathcal H_0$ represent the displayed functional
on the finite-dimensional Petersson space
$\mathcal F_V(J_M)$ by a unique vector $p_\omega\psi$.
The map $p_\omega$ is complex linear.  We verify the stronger
test space in \eqref{eq:local-af20-28}; projection only on $J_M$-fixed tests
would be insufficient here.

Let $u\in J_M$.  Integral reduction at the primes of $M$ is
surjective.  Thus there is a finite integral $v$ supported
only at those primes and their conjugates, with
$uv\equiv1\pmod{\mathfrak b}$.  Its reduction modulo
$\pi_M$ is also $1$ because that of $u$ is $1$.
At all primes of $Q_\vartheta$ the element $v$ is the identity;
therefore $v\in J(\pi_MQ_\vartheta)$ and it fixes $y$.
The element $\operatorname{diag}(uv,1)$ fixes $\psi$.
Simultaneous finite translation leaves the diagonal period
unchanged by right invariance of the quotient measure.
Consequently its functional of $y$ is invariant under every
$u\in J_M$.  It therefore has the same value on $y$ as on
its mass-one average over $J_M$.  The latter is in
$\mathcal F_V(J_M)$, where Riesz representation applies.
Since $p_\omega\psi$ itself is fixed by $J_M$, its Petersson
pairing also has the same value on $y$ and on that average.
This proves the stronger identity.

Set $r=p_\omega\Theta^\flat$.
If a vector in $\mathcal F_V(J_M)$ is orthogonal to the
range of $r$, Lemma~\ref{auxfirst20-descent} makes it
orthogonal to all the restrictions in \eqref{eq:local-af20-20}.
Proposition~\ref{auxfirst20-separation} makes it zero.
Finite dimension proves surjectivity.
\proofcode{}{\rangeref{New/Determinant/AuxiliaryForms/GridFirstColumns}{L120-L265}{GridFirstColumns},
\rangeref{New/Determinant/AuxiliaryForms/FirstPath}{L288-L375}{FirstPath}}
\end{proof}

\paragraph{The finite datum on the first path.}
Put $R_\vartheta=\mathcal O_E/(\mathfrak bQ_\vartheta)$,
$R^-_\vartheta=\mathcal O_E/(\pi_MQ_\vartheta)$ and
$R^+=\mathcal O_E/\mathfrak b$.
The two first columns have edges
$e_{\epsilon,i}:(\epsilon,0,i)\to(\epsilon,0,i+1)$,
$0\le i<m$, where $\epsilon=-,+$.
The first-path cut below uses these reductions with \(\mathfrak b=(\pi_M)^{e_*}\).
Let $T_{\epsilon,i}(S_i)$ be the transposed theta
map whose test function is the indicator of the matrix $S_i$ over $R_\vartheta$.
Let $\rho_\epsilon$ be reduction to $R^-_\vartheta$ or
$R^+$, and let $J_i$ be the inclusion matrix.
Define
\begin{equation}
 p(S)=\prod_{\epsilon=\pm}\prod_{i<m}
           1_{\{\rho_\epsilon(S_{\epsilon,i})=J_i\}}.
 \label{eq:local-af20-29}
\end{equation}
For a node family $g$, use exactly the source action and
edge character
\begin{equation}
 (g\cdot S)_{p,q}=g_q^{-1}S_{p,q}g_p,
 \qquad \chi(g)=\prod_{(p,q)}\chi_{p,q}(\det g_q/\det g_p).
 \label{eq:local-af20-30}
\end{equation}
The node subgroup $K_{-,i}$ is trivial in
$\mathrm{GL}_{\dim Y_i}(R_\vartheta)$, and
$K_{+,i}$ is the kernel of reduction to $R^+$.
Let
\[
 \mathcal C_\vartheta=
    \prod_{\epsilon=\pm,\,i<m}
             \mathrm{GL}_{n_{\epsilon,i}}(R_\vartheta)/K_{\epsilon,i}.
\]
For $c\in\mathcal C_\vartheta$, choose representatives at
these nodes, set both endpoints to $1$, and replace its
$(+,0,0)$ component by the block sum of its $(-,0,0)$
component and $1$.  Denote the resulting family by $g_c$.
In particular the $(+,0,0)$ coset is a free
summation variable and is counted with its full multiplicity.
Set
\begin{equation}
                 \Psi^0_\vartheta(S)
                    =\sum_{c\in\mathcal C_\vartheta}
                             \chi(g_c)p(g_c\cdot S).
 \label{eq:local-af20-31}
\end{equation}

\begin{checkpointlemma}[The test function and scalar on the first path]
\label{auxfirst20-datum}
The function $\Psi^0_\vartheta$ satisfies the conditions on the first
path. Let \(n_m\) be the terminal rank. Each value is a sum of at most
\(\lvert R_\vartheta\rvert^{2m(2n_m)^2}\) roots of unity.  There is a positive rational number
$\alpha_0$, independent of $\vartheta$, $g$, $y'$ and
$\phi$, such that
\begin{equation}
 \begin{split}
 &\int_{[U(V)]}(T^-_{\vartheta,0}y')(h)
                         (\Theta^\flat\phi)(\iota(h)(g,1))\,dh\\
 &\hspace{25mm}=\alpha_0\,
       \mathrm{gridPeriod}(\mathrm{first},\Psi^0_\vartheta,g;y',\phi).
 \end{split}
 \label{eq:local-af20-32}
\end{equation}
Here $T^-_{\vartheta,0}$ is the weighted transpose
down the $Y$ column, and $y'$ has the conjugate original type
at $Y_m$.
\end{checkpointlemma}

\begin{proof}
Linearity of the unchanged finite Weil datum gives at each
edge
\begin{equation}
 T^{\rm point}_{\epsilon,i}
     =h_{\epsilon,i}\sum_{S_i}
          1_{\{\rho_\epsilon(S_i)=J_i\}}T_{\epsilon,i}(S_i),
 \quad
 h_{-,i}=|\mathrm{GL}_{\dim Y_i}(R^-_\vartheta)|.
 \label{eq:local-af20-33}
\end{equation}
For $\epsilon=+$ the weight is $h_{+,i}$ defined above.
Composing and pairing the two columns therefore expresses
the left side of \eqref{eq:local-af20-32} as
$\prod_{i<m}h_{-,i}h_{+,i}$ times the first-path sum
with coefficient $p$.  The columns have disjoint edge sets,
so no extra identifications or multiplicities enter this
product expansion.

An integral node translation on a single edge contributes
the factor in \eqref{eq:local-af20-30}, by finite Weil covariance.
Along a column the intermediate translations cancel.  At
its two lower corners the translations are simultaneous
block translations, and the diagonal period is invariant
under them.  The endpoints of $g_c$ are $1$.  Thus, if
$P_g(S)$ denotes the period of the two edge composites,
\begin{equation}
          P_g(g_c\cdot S)=\chi(g_c)P_g(S).
 \label{eq:local-af20-34}
\end{equation}
Reindexing the finite matrix tuples gives
\begin{equation}
    \sum_S\Psi^0_\vartheta(S)P_g(S)
       =|\mathcal C_\vartheta|\sum_Sp(S)P_g(S).
 \label{eq:local-af20-35}
\end{equation}
Indeed $\chi(g_c)p(g_c\cdot S)P_g(S)
=p(g_c\cdot S)P_g(g_c\cdot S)$, so neither the phase
nor its inverse has been dropped.

Formula \eqref{eq:local-af20-31} satisfies all four path conditions.
It depends only on the path edges.  A family in the node
subgroups fixes $p$, and has edge character $1$: on the
minus column it is the identity, and on the plus column its
character is read after reduction to $R^+$.
An admissible family permutes the cosets in
$\mathcal C_\vartheta$.  Its plus corner is the block sum of
its minus corner, so the same permutation respects the
replacement in $g_c$.  The resulting discrepancy is in the
node subgroups and hence fixes $p$.  This proves the exact
covariance required of $\Psi^0_\vartheta$.
If $p(g_c\cdot S)\ne0$, consider a minus-column edge from
node $p$ to node $q$.  Write $g_p,g_q$ for the corresponding
components of $g_c$.  The matrix $\widetilde S_i=g_q^{-1}S_i g_p$
reduces to $J_i$.  Since $J_i^{\mathsf t}J_i=I$ and the kernel of
$R_\vartheta\to R^-_\vartheta$ lies in the Jacobson radical,
$J_i^{\mathsf t}\widetilde S_i$ is invertible.  Thus
$\widetilde L_i=(J_i^{\mathsf t}\widetilde S_i)^{-1}J_i^{\mathsf t}$
satisfies $\widetilde L_i\widetilde S_i=I$.  Returning to the
original edge gives $(g_p\widetilde L_i g_q^{-1})S_i=I$.
Finally $p$ takes values $0,1$, and $\chi(g_c)$ is a root
of unity.  There are at most
\(\lvert R_\vartheta\rvert^{(2n_m)^2}\) cosets at each of the
\(2m\) nodes, since the matrices have at most \(2n_m\) rows and
columns. This proves the bound. The bound for a single node is
\src{New/Determinant/AuxiliaryForms/PathData}{502}{edgeMatrixCountBound}
in Lean.

The exact count is
\begin{equation}
 |\mathcal C_\vartheta|
    =\prod_{i<m}|\mathrm{GL}_{\dim Y_i}(R_\vartheta)|h_{+,i}.
 \label{eq:local-af20-36}
\end{equation}
Reduction from $R_\vartheta$ to $R^-_\vartheta$ is a
surjection whose kernel lies in the Jacobson radical.
A square matrix is invertible
exactly when its reduction is invertible, and all matrix
fibers have the same cardinality.  Consequently
\begin{equation}
 \frac{h_{-,i}}{|\mathrm{GL}_{\dim Y_i}(R_\vartheta)|}
      =\left(\frac{|\mathcal O_E/(\pi_M)|}
                      {|\mathcal O_E/\mathfrak b|}\right)^{(\dim Y_i)^2}.
 \label{eq:local-af20-37}
\end{equation}
The $Q_\vartheta$ factors cancel, since they are disjoint
from $M$.  Equations \eqref{eq:local-af20-33}--\eqref{eq:local-af20-37} prove \eqref{eq:local-af20-32}
with the explicit nonzero scalar
\begin{equation}
 \alpha_0=
   \prod_{i<m}\left(\frac{|\mathcal O_E/(\pi_M)|}
                     {|\mathcal O_E/\mathfrak b|}\right)^{(\dim Y_i)^2}>0.
 \label{eq:local-af20-38}
\end{equation}
\proofcode{}{\rangeref{New/Determinant/AuxiliaryForms/GridFirstColumns}{L88-L117}{GridFirstColumns},
\rangeref{New/Determinant/AuxiliaryForms/GridFirstColumns}{L399-L562}{GridFirstColumns},
\rangeref{New/Determinant/AuxiliaryForms/GridFirstColumns}{L564-L809}{GridFirstColumns}}
\end{proof}

\begin{checkpointtheorem}[The first-path identity with the fixed original source]
\label{auxfirst20-first-path}
For the single map $r$ of Proposition~\ref{auxfirst20-restriction},
the original lower chain satisfies, for every $m$-fold twist
$\vartheta$, every conjugate-type form $y'$ on $Y_m$, and
every $\phi\in\mathcal H_m$,
\begin{equation}
 \int_{[Y_m]}y'(h)\Theta_\vartheta(r\phi)(h)\,dh
    =\alpha_0\,
        \mathrm{gridPeriod}(\mathrm{first},\Psi^0_\vartheta,
                                      \omega;y',\phi),
 \label{eq:local-af20-39}
\end{equation}
where $r$ is onto the full principal-level space and
$\alpha_0\ne0$ is independent of all twists, points and forms.
The datum bound is exactly the one in
Lemma~\ref{auxfirst20-datum}.
\end{checkpointtheorem}

\begin{proof}
Transpose the lower chain one original edge at a time,
including its weight on the smaller group,
\[
 \operatorname{stdLevelIndex}(J(\pi_MQ_\vartheta))
                  =|\mathrm{GL}(R^-_\vartheta)|.
\]
The result on $Y_0$ is $T^-_{\vartheta,0}y'$, whose
conjugate is of level $J(\pi_MQ_\vartheta)$: that principal
level fixes its original point datum.  The full quantifier
in \eqref{eq:local-af20-28} therefore permits replacement of $r\phi$ in
this pairing by the restriction of $\Theta^\flat\phi$.
This gives the left side of \eqref{eq:local-af20-32}.  Apply that identity
with the already fixed real point $\omega$.
In particular $r$, $\alpha_0$ and the source level are fixed
before the later algebraic and $p$-adic embeddings.  The
nonzero twist-dependent scalars produced by the diagonal
turns are separate; this construction changes none of them.
\proofcode{}{\rangeref{New/Determinant/AuxiliaryForms/FirstPath}{L379-L462}{FirstPath}}
\end{proof}

\subsection{A common coefficient by continuity on Schwartz space}
\label{aux21-schwartz-section}

Only Schwartz vectors and real translates of polynomial Gaussian
vectors occur in the auxiliary squares.  The following argument gives
the common coefficient directly in that space, with no assumption of
a bound in the unweighted Fock norm.

Let \(\mathcal F^\infty\) be the Schwartz part of the fixed real Fock
space.  After replacing the negative coordinates by their conjugates,
its vectors have the form
\[
 v(z)=F(z)e^{-|z|^2/2},\qquad F\ \hbox{entire},
 \qquad
 p_N(v)=\int_{\mathbb C^d}(1+|z|)^N|v(z)|\,dz<\infty
 \quad(N\ge0).
\]
The constant normalization of Lebesgue measure is immaterial here.

\begin{checkpointlemma}[One coefficient for an arbitrary family of tests]
\label{aux21-common-coefficient}
Let \(X\) be any index set, let \((\rho_x)_{x\in X}\) be fixed complex
numbers, and let \(\Lambda_x:\mathcal F^\infty\to\mathbb C\) be complex
linear.  Suppose that, for each \(x\), there are \(C_x,N_x\) with
\[
 |\Lambda_x(v)|\le C_xp_{N_x}(v).
\]
Suppose also that for every polynomial \(P\) there is a number \(a_P\)
such that
\[
 \Lambda_x(Pe^{-|z|^2/2})=a_P\rho_x
 \qquad\hbox{for every }x\in X.
\]
Then for every \(v\in\mathcal F^\infty\) there is one \(a_v\) such that
\[
                     \Lambda_x(v)=a_v\rho_x
                         \qquad(x\in X).
\]
No common bound on \(C_x\) or \(N_x\) is required.
\end{checkpointlemma}

\begin{proof}
By the circle averages in the proof of
Proposition~\ref{pair20-double-lift}, polynomial Gaussian vectors
approximate \(v\) in every \(p_N\). If all \(\rho_x\) vanish, density
and the individual bounds give \(\Lambda_x(v)=0\) for every \(x\).
Otherwise choose \(x_0\) with \(\rho_{x_0}\ne0\). For each \(x\),
the functional \(\rho_{x_0}\Lambda_x-\rho_x\Lambda_{x_0}\) vanishes
on polynomial Gaussian vectors and is continuous for
\(p_{\max(N_x,N_{x_0})}\). It therefore vanishes at \(v\).
Take \(a_v=\Lambda_{x_0}(v)/\rho_{x_0}\).
\proofcode{}{\src{New/Determinant/Exchange/OneSquare}{193}{exists_eq_mul_of_forall_polyVector}
uses a truncated reproducing kernel and closedness of the line
spanned by \((\rho_x)_x\), with approximation in
\src{Lib/Weil/Fock/WeightedNorms}{341}{exists_tendsto_fockMoment}.
Here a single nonzero coordinate gives the coefficient by division}
\end{proof}

For a hermitian space \(V\), put \(H_V(g)=1/\lambda(Vg)\), where
\(\lambda(Vg)\) is the smaller of one and the first minimum of the
moved lattice. Put \(H_V=1\) in rank zero.

\begin{checkpointlemma}[Continuity of the weighted auxiliary period]
\label{aux21-weighted-continuity}
Fix a finite theta datum, a continuous moderate weight \(M\),
a continuous comparison map \(b\) of polynomial height growth,
and two rapidly decreasing endpoint forms \(y,f\).  Assume that,
for every \(v\in\mathcal F^\infty\), the full scalar integrand
\[
 I_v(g,h)=M(g)y(g)K_v(b(g),h)f(h)
\]
is invariant under the left action of
\(G(\mathbb Q)\times G'(\mathbb Q)\), so it descends to
\([G]\times[G']\).  With the quotient measures, put
\[
             \Lambda(v)=\int_{[G]}\int_{[G']}I_v(g,h)\,dh\,dg .
\]
On \(\mathcal F^\infty\), this integral is absolutely convergent and
has a bound
\[
                         |\Lambda(v)|\le C p_N(v)
\]
for some \(C,N\) depending on the fixed test.  Finite linear
combinations of these tests have the same property.
\end{checkpointlemma}

\begin{proof}
Write \(V,V'\) for the two spaces and \(\phi\) for the finite
Schwartz datum. Theta Parseval, before the finite averaging in the
proof of Theorem~\ref{span20-sparse}, gives
\[
 |K_v(g,h)|^2\le
 \sum_{x\in\operatorname{Hom}_E(V,V')}
 |\langle\phi,\rho(x_f)\phi\rangle|\,
 |\langle v,\rho(x_\infty)v\rangle|.
\]
Here \(\rho\) denotes Heisenberg translation and \(x_f,x_\infty\)
are the coordinates of \(x\) in the frames moved by \((g,h)\).
Indeed, group the terms of the squared theta sum by the difference
of their rational position coordinates and apply Poisson summation
in the remaining position variable. Each term is the indicated product
of matrix coefficients up to a unit phase. Schwartz decay justifies
Poisson summation.

The finite coefficient is at most \(\|\phi\|^2\) and has compact
support in the finite Heisenberg translation variables. In the
Schr\"odinger model the position translation belongs to the
difference of two points of \(\operatorname{supp}\phi\), and the
modulation annihilates a compact open additive group fixing \(\phi\)
by translations. Both conditions are compact. Thus one positive
integer, depending only on \(\phi\), carries this support into the
original integral Hom lattice in the fixed coordinates. In the
moved frames this integer therefore carries every contributing
rational \(x\), and every difference of two such \(x\), into the
moved integral Hom lattice. By the first-minimum inequality
\emph{(HM)} in the proof of Theorem~\ref{span20-sparse}, the real
points are \(a\)-separated with every nonzero point of length at
least \(a=c\lambda(Vg)\lambda(V'h)\), where \(0<c\le1\) is fixed.
The constant absorbs the fixed change to Fock coordinates.

The absolute value of the Fock reproducing kernel is a constant times
\(e^{-|z-w|^2/2}\). Since \(1+|z|\le(1+|w|)(1+|z-w|)\), it follows
that \(\sup_z(1+|z|)^N|v(z)|\le C_Np_N(v)\).
Heisenberg translation shifts \(|v|\) by \(x_\infty\); hence
\(1+|x_\infty|\le(1+|z|)(1+|z-x_\infty|)\) gives
\[
 |\langle v,\rho(x_\infty)v\rangle|
       \le C_Np_N(v)^2(1+|x_\infty|)^{-N}.
\]
For an integer \(q>\dim_{\mathbb C}\operatorname{Hom}_E(V,V')_\infty\),
separate the zero term and apply \eqref{span20-packing} to the rest
with \(N=2q\). Taking square roots yields
\[
 |K_v(g,h)|\ll p_{2q}(v)\,H_V(g)^q H_{V'}(h)^q .
\]
In rank zero only the zero term occurs.

By hypothesis \(H_V(b(g))\ll H_G(g)^a\) for some \(a\).
The rapid decrease of the two endpoint forms absorbs both height
powers and the moderate growth of \(M\). Thus \(|I_v|\ll p_{2q}(v)\).
The continuous invariant integrand descends to the quotient, which
has finite measure. Absolute convergence, Fubini's theorem and
the stated bound follow. For finitely many tests take the largest
moment order and sum the bounds.
\proofcode{, comparison}{The full-rank estimate is
\src{New/Determinant/Exchange/OneSquare}{152}{exists_integrable_kernel_bound}.
Here the unaveraged identity
\src{Lib/Weil/Construction/AdelicRepresentation}{1065}{hasSum_dataInner}
and the Hom minimum
\src{New/OneLift/ComparisonOperator/ThetaKernelEstimates}{197}{firstMinimum_mul_le_hom}
give the height bound in both variables}
\end{proof}

\begin{checkpointcorollary}[Schwartz-vector form of the weighted seesaw]
\label{aux21-weighted-seesaw}
In the weighted seesaw argument of
Lemma~\ref{auxturn20-real-tests}, the common coefficient extends from
the matched polynomial vectors to every Schwartz Fock vector,
including every real translate of the prescribed joint harmonic.
Its coefficient is independent of every finite twist, finite datum
and pair of endpoint forms included in the family of tests.
All splitting characters in the family have the same real weights
\(\gamma,\gamma'\), as in the original grid edge families; the
twists change only their finite parts.
\end{checkpointcorollary}

\begin{proof}
Index a test by all its finite data, twist and endpoint forms.
The hypotheses of Lemma~\ref{aux21-weighted-continuity} hold for
these tests.  The comparison maps are the rational block
inclusions and changes of rational frame, followed where needed
by a fixed right translation.  For the corresponding rational
group map \(\rho\), they satisfy
\[
                  b(\gamma g)=\rho(\gamma)b(g).
\]
In the subdiagonal square the map is simply the inverse of the
basis renumbering; it is continuous and preserves the original
height.  The weights are either constant one or continuous theta
kernels for the extra line, composed with that map.  Rational automorphy of those
kernels and of the endpoint forms, and rational automorphy of
\(K_v\) in both variables, show that the full scalar integrand
is invariant in both quotient variables for every Schwartz
\(v\).  Thus no arbitrary map satisfying only a height estimate
is used here.  The moment bound from the lemma applies to each
coordinate of the family.
\Slink{Lib/Weil/DualPair/ThetaLiftConvergence}{L298-L308}{Continuity in the moderate-weight datum};
\Slink{New/Determinant/AuxiliaryForms/DiagonalTurns}{L63-L159}{The continuous frame identification and line weights}.
For a matched polynomial, the kernel factorization and Fubini
identify its functional with a compact real convolution of the
prescribed period family.
The matching polynomial \(Q\) and its compact convolution
\(\alpha_Q\) are chosen before the test index, by the
matched-polynomial hypothesis and the fixed-real-edge convolution
statement.
If that family has a nonzero coordinate, the proportionality
coefficient as a function of the real translation is recovered by
dividing this coordinate by its fixed nonzero value.  It is
measurable, and its product with the compact convolution function
is integrable, by the same period estimate.  If every coordinate
vanishes, every such convolution is zero.  The scalar obtained by
integration is therefore common to the whole family.

Matched polynomials span the polynomial space in the two split
kernel applications.  Finite linearity gives the common-coefficient
property for every polynomial.  Apply
Lemma~\ref{aux21-common-coefficient}.
Finally, at a fixed real translation \(r\), the vector used in
\emph{every} test is the same vector
\[
 v_r=\operatorname{realPairWeil}(\gamma,\gamma')(r,1)
                                         v_{\Phi'}.
\]
The weights \(\gamma,\gamma'\) are independent of the twist,
finite datum, endpoint forms and summation index.  This common
weight hypothesis is exactly the one in the two grid edge
families used by the column and row applications of the seesaw;
it prevents replacing a common vector by test-dependent translates.
The oscillator action preserves Schwartz space, so \(v_r\) belongs
to the domain just treated.  The proof changes no datum, Fourier factor,
level index or scalar-ratio formula.
\Slink{Lib/Weil/Seesaw}{L528-L735}{The weighted period family and its common coefficient};
\Slink{New/Determinant/AuxiliaryForms/DiagonalTurns}{L337-L396}{The two applications with common real edge weights};
\Slink{New/Determinant/Exchange/OneSquare}{L152-L226}{The moment-continuity formulation}.
\proofcode{}{\rangeref{Lib/Weil/DualPair/ThetaLiftConvergence}{L298-L308}{ThetaLiftConvergence},
\rangeref{New/Determinant/AuxiliaryForms/DiagonalTurns}{L63-L159}{DiagonalTurns},
\rangeref{New/Determinant/Exchange/OneSquare}{L152-L226}{OneSquare}}
\end{proof}

\subsection{Exchange of adjacent lifts on the auxiliary grid}
\label{auxturn20-section}

We compare the periods on the two boundary paths by exchanging
the two lifts around each square. Both grids have the same modulus:
\begin{equation}
 \mathfrak m_\vartheta=\mathfrak b Q_\vartheta,\qquad
 R_\vartheta=\mathcal O_E/\mathfrak m_\vartheta,\qquad
 q_\vartheta=\mathrm{Nm}\,Q_\vartheta,\qquad
 h_\vartheta=|R_\vartheta|=M^{fe_*}q_\vartheta.
 \label{eq:local-at20-1}
\end{equation}
Thus $\mathfrak m_\vartheta$ has exponent \(e_*\) at the chosen
places and exponent one at the twist places.  It is prime to
its conjugate and has nonempty support even for $\vartheta=1$.
All theta kernels below use the finite datum modulo
this ideal, the vacuum, the polynomial
normalization, and the quotient measures.  Here
$f=[E:\mathbb Q]/2$ and $\pi_M\bar\pi_M=M$, so the
absolute ideal norm of $(\pi_M)$ is $M^f$.

Write $G^0_{a,b}=Y^a_b$ and
$G^1_{a,b}=\widetilde Y^b_a$ for the framed spaces at the
nodes of the two grids.  A half-path goes from $(0,m)$ to
$(j,j)$ by steps down or right.  Along a right step a form is
lifted, and along a down step it is transposed-lifted, using
the indicator of the matrix on that edge.  The first half
carries conjugate forms and the second carries forms.
Their terminal pairing is the diagonal period,
with the extra line evaluated at $u_\vartheta^j$, where
\begin{equation}
 u_\vartheta=\frac{\overline{t_\vartheta\alpha}}
                         {t_\vartheta\alpha}
       \quad\hbox{in }U(1)(\mathbb A_f),\qquad
 t_\vartheta\widehat{\mathcal O}_E
                  =\mathfrak m_\vartheta\widehat{\mathcal O}_E.
 \label{eq:local-at20-2}
\end{equation}
The archimedean component of this scalar is one.

For an edge of character $\chi_e$ and a family of invertible
node matrices $g$, put
\begin{equation}
 (g\cdot S)_{(v,w)}=g_w^{-1}S_{(v,w)}g_v,\qquad
 \chi_\Gamma(g)=\prod_{(v,w)\in E(\Gamma)}
               \chi_{(v,w)}(\det g_w/\det g_v).
 \label{eq:local-at20-3}
\end{equation}
A path datum of bound $N_\vartheta$ depends only on its edge
matrices, satisfies
$\chi_\Gamma(g)\Psi_\vartheta(g\cdot S)=\Psi_\vartheta(S)$
for every admissible node family, vanishes unless every
vertical edge is split injective, and has every value a sum
of at most $N_\vartheta$ roots of unity.  At a starting node
admissibility means the prescribed level condition; on the
diagonal the second-grid matrix is the first-grid matrix
extended by $1$ on the extra line.  Let
$P_\Gamma(\Psi;g;x)$ be the corresponding finite sum of
diagonal periods, where $x=(\vartheta,y,\phi)$ is a twist and
the two starting forms.
We say $P_\Gamma(\Psi)$ is proportional to $\Xi$ if
\begin{equation}
 \forall g\quad\exists\beta_g\in\mathbb C\quad
 \forall(\vartheta,y,\phi),\qquad
 P_\Gamma(\Psi;g;\vartheta,y,\phi)
                  =\beta_g\Xi(\vartheta,y,\phi).
 \label{eq:local-at20-4}
\end{equation}
In particular, the coefficient is chosen before the twist
and the two forms.
\Slink{New/Determinant/AuxiliaryForms/PathData}{L52-L137}{The grid modulus};
\Slink{New/Determinant/AuxiliaryForms/Turns}{L71-L180}{Corners and their finite data}.

\begin{checkpointlemma}[Uniform real tests in a theta square]
\label{auxturn20-real-tests}
Fix the four real edge types and their joint-harmonic
polynomials in an auxiliary square.  An arbitrary polynomial
theta datum on an edge, after projection onto its prescribed
source type, gives a compactly supported real convolution
of the lift for its prescribed joint harmonic.  The convolution
depends only on that polynomial and the fixed real types.
For two conjugate terminal types these convolutions multiply
the invariant pairing by one scalar independent of the
finite character, finite datum and forms.

The following two consequences hold with this same uniformity.
First, if the prescribed upper path of a square is tested
against two endpoint forms, replacing its joint-harmonic
product by any fixed real Schwartz vector multiplies every
such test by one common scalar.  Second, a weighted seesaw
identity that holds for polynomial vectors spanning the
polynomial Fock space holds for every real translate of the
prescribed joint-harmonic vector.
\end{checkpointlemma}

\begin{proof}
At one real place let \(\omega\) and \(\pi'\) denote the commuting
source and target oscillator actions. Write \(\Phi\) for the prescribed
joint harmonic, identify polynomials with their Fock vectors, and set
\(p=\omega(e_\ell)\) for the source projection with row parameter
\(\ell\), as in \eqref{theta-first-arch}. That formula gives
\(\langle\Phi,p\Phi\rangle\ne0\).
The local joint-harmonic theorem for these parameters gives, for each
polynomial \(Q\), a smooth compactly supported function \(\alpha_Q\)
on the real target group such that
\[
       pQ=\pi'(\check\alpha_Q)\,p\Phi,\qquad
       \check\alpha_Q(g)=\alpha_Q(g^{-1}).
\]
Here \(\pi'(f)\) denotes integration of the target action against \(f\).

In the polynomial proof of this identity, the polynomials whose
projections have the displayed form constitute a linear space stable
under the target Lie algebra, since differentiation passes to the
compactly supported function. This space contains \(\Phi\) because a smooth
compactly supported function reproducing the target discrete-series
kernel fixes \(p\Phi\). Integration by parts against \(e_\ell\) gives
the compact lowering and diagonal weight relations for the source
lowest \(K\)-type. The projection also kills the row derivatives of
highest vectors outside its weight cone. The joint-harmonic spanning
theorem with these relations gives the full polynomial space.
Over the real places each polynomial is a finite sum of pure tensors.
Products and sums of the local functions therefore give one compactly
supported function on the product group. It depends only on \(Q\) and
the fixed real types. Applying the theta functional gives the required
convolution for every finite datum.

Let $e$ be the fixed matrix coefficient defining the terminal
type, with its original normalization.  Reproducing-kernel
orthogonality, or equivalently the rank-one identity
$e*\delta_g*e=(e(g)/e(1))e$ with the appropriate inversion
convention, gives
\begin{equation}
 \begin{aligned}
 \int_{[U(A)]}(\alpha*F)(a)(\beta*G)(a)\,da
    &=r(\alpha,\beta)\int_{[U(A)]}F(a)G(a)\,da,\\
 r(\alpha,\beta)
   &=\int\!\!\int\alpha(x)\beta(z)
          \frac{e(x^{-1}z)}{\overline{e(1)}}\,dx\,dz .
 \end{aligned}
 \label{eq:local-at20-5}
\end{equation}
Here $F,G$ have conjugate types and the convolution is the
right convolution at infinity used by the edge maps.
In particular, $r$ involves no finite data.

For the first consequence, a polynomial on
$\operatorname{Hom}(U_1\oplus U_2,A)$ is a finite sum of
products $Q_1Q_2$ in the two column blocks.  The kernel
of a product is the product of the two edge kernels,
with the determinant-character correction already
specified by the splitting characters.  Apply the preceding
convolution statement to each factor and then \eqref{eq:local-at20-5}.
For every polynomial $Q$ there is consequently one scalar
$r_Q$ for all tests.

To pass to a Schwartz vector, we bound each test by a continuous
seminorm and use density.
For an onto matrix modulo $\mathfrak m_\vartheta$, the
full-rank estimate of
Lemma~\ref{lem:theta-full-rank-convergence}, with its first
group allowed to vary, has the form
\begin{equation}
 |K_v(g_1\oplus g_2,a)|
   \le C\,p_N(v)\,
              H(g_1)^B H(g_2)^B,\qquad
 p_N(v)=\int_{\mathbb C^d}(1+\|z\|)^N|v(z)|\,dz.
 \label{eq:local-at20-6}
\end{equation}
The bound is uniform in $a$; $B,N,C$ can depend on the
particular finite datum.  To obtain precisely these
moments from a Schwartz-seminorm bound, differentiate
the Gaussian reproducing formula.  Its kernel has
Gaussian absolute value in $z-w$, and each derivative
introduces a polynomial in $w,z-w$.  Consequently
\[
 \sup_z(1+\|z\|)^a|\partial^\beta v(z)|
             \le C_{a,\beta}\,p_{a+|\beta|}(v).
\]
This controls every one of the finitely many Schwartz
seminorms used by the full-rank estimate.  The extension from a compact
set in the first group follows by applying its oscillator
operator to the fixed datum: its weighted $L^1$ seminorms
grow by a power of the group height.  Rapid decrease of
the endpoint forms absorbs that power, and all three
adelic quotients have finite measure.  This proves absolute
integrability and a bound $C_xp_N(v)$ for each test $x$.
On the lower side the corresponding injective-matrix
estimate follows by the adjoint flip.

Index the tests by $x$, including the twist, the finite data and both
endpoint forms. Let $\rho_x$ be the corresponding prescribed-path
period. The contraction against the kernel is linear in the real Fock
vector, has the moment bound just proved for this $x$, and has value
$r_Q\rho_x$ on a polynomial times the Gaussian, with $r_Q$ independent
of $x$. Lemma~\ref{aux21-common-coefficient} therefore gives one
coefficient for every Schwartz Fock vector and all tests.

For the weighted seesaw assertion, form for each test $x$
the double-integral functional $\Lambda_x(v)$.
Lemma~\ref{aux21-weighted-continuity} gives absolute convergence
and a bound $C_xp_{N_x}(v)$ on the Schwartz Fock space.
The moment order and constant may depend on the fixed test.
Fubini is therefore valid.  If the double
integral for a polynomial is a real convolution of periods
$\beta_r\Xi_x$, it is a multiple of $\Xi_x$.  When
$\Xi_{x_0}\ne0$, the coefficient $\beta_r$ can be read at
$x_0$, so it is measurable and integrable against the
compact convolution function.  When $\Xi=0$, all these
periods vanish.  Linear combinations and
Lemma~\ref{aux21-common-coefficient} extend the result from
a spanning set of polynomials to every Schwartz Fock vector.
The oscillator action preserves that space, so this includes
every prescribed real translate.  This is the needed
weighted seesaw principle, with one coefficient for the
whole family.
\proofcode{}{\src{Lib/DiscreteSeries/Theta/LocalCorrespondence}{536}{New.IsJointHarmonic.howe_argument},
\src{Lib/DiscreteSeries/Theta/LocalCorrespondence}{734}{exists_bump_integratedRep_eq},
\src{Lib/Weil/Lift}{698}{isEdge_of_isJointHarmonic},
\rangeref{Lib/Weil/Seesaw}{L302-L339}{Seesaw},
\rangeref{Lib/Weil/Seesaw}{L528-L735}{Seesaw},
\rangeref{New/Determinant/Exchange/OneSquare}{L152-L226}{OneSquare},
\rangeref{New/Determinant/Exchange/OneSquare}{L482-L546}{OneSquare}}
\end{proof}

\begin{checkpointproposition}[The square law with a common finite-character scalar]
\label{auxturn20-square}
Write $\mathrm{untwistedLiftChar}(s)$ for the splitting character
of the untwisted $s$-th lift. For $i,j<m$, put
\begin{equation}
 \nu_{ij}=\mathrm{untwistedLiftChar}(i+1)\,
                    \mathrm{untwistedLiftChar}(j+1),\qquad
 R_{ij}(\vartheta)=
  \prod_{s=1}^t
   \frac{|L^{MQ_\vartheta}
          (s,(\nu_{ij}\vartheta^{\,j+1})^{-1})|}
        {|L^M(s,\nu_{ij}^{-1})|}.
 \label{eq:local-at20-7}
\end{equation}
The ratio $R_{ij}(\vartheta)$ is $\operatorname{turnRatio}_{ij}(\vartheta)$
in Lean. For the square indexed by $(i,j)$ there are
$\kappa_{ij}\in\mathbb C$, possibly zero, and nonzero
$a_{ij}(\vartheta)$, such that the two path
operators satisfy, on every matched pair of finite data,
\begin{equation}
 \sum_y\Psi'(y)\,L_y
       =\frac{\kappa_{ij}}{a_{ij}(\vartheta)}
                             \sum_x\Psi(x)\,U_x.
 \label{eq:local-at20-8}
\end{equation}
Here $L_y$ is transposed lift followed by lift, $U_x$ is
lift followed by transposed lift, and the matching
character is the inverse product of the two old edge
characters.  There is a fixed $A_{ij}>0$ with
\begin{equation}
 |a_{ij}(\vartheta)|^2
       =A_{ij}\,q_\vartheta^{t^2}R_{ij}(\vartheta)^2 .
 \label{eq:local-at20-9}
\end{equation}
All these choices precede the initial form and every
linear functional testing its image.  In the second
grid the square with local coordinates $(a,b)$ has
label $(i,j)=(b,a)$.
\end{checkpointproposition}

\begin{proof}
Take $A'=G^z_{a,b}$, $A=G^z_{a+1,b+1}$,
$U_1=G^z_{a,b+1}$ and $U_2=G^z_{a+1,b}$.  The rank
identities and sign identities of the grid give
\begin{equation}
 \dim A=\dim A'+2t,\qquad
 \dim(U_1\oplus U_2)=\dim A+\dim A',\qquad
 q_{U_1\oplus U_2}=q_A+q_{A'}.
 \label{eq:local-at20-10}
\end{equation}
They also give
$2q_{U_1\oplus U_2}+2\le\dim(U_1\oplus U_2)$.
The two lift weights are at least $r^8$ (the parameter
$\mathrm{halfGap}$), whereas every grid rank is at most $2n_m$ and
$n_m\le r^8$, so the weight inequality of
Theorem~\ref{uniform20-exchange} holds.
The tame part of $\nu_{ij}$ is
$\chi_{M,\mathrm{loc}}^{\,i+j+2}$.
Its exponent is between $2$ and $2m$, so the prescribed
chosen-place characters make it nontrivial at every
chosen place.  The $m$-fold twist hypothesis makes
$\vartheta^{j+1}$ nontrivial at every twist place.
Their supports are disjoint.  Thus the character
$\omega=(\nu_{ij}\vartheta^{j+1})^{-1}$ is tame for
precisely the support of $\mathfrak m_\vartheta$.

On an edge indexed by $l$ in a space of rank $n$ the splitting
character is
\begin{equation}
 \mathrm{gridChar}(\vartheta,c,l;n)
 =\mathrm{untwistedLiftChar}(l+1)
    \,\vartheta^{(l+1)c}
    \,\upsilon^{\lfloor(n+1-c)/2\rfloor},
       \qquad c\in\{0,1\}.
 \label{eq:local-at20-11}
\end{equation}
The four products of splitting characters in the square
are therefore the same rank-normalized character
$\omega^{-1}$.  The sum of the ranks is even, so the
rounded half-ranks in \eqref{eq:local-at20-11} add exactly.  On residue
matrices their product is the character with tame part
$\chi_{M,\mathrm{loc}}^{\,i+j+2}
              \vartheta_{\mathrm{loc}}^{\,j+1}$.
This verifies the inverse in the matching character in
\eqref{eq:local-at20-8}; it is not a change to the twist.

Apply Theorem~\ref{uniform20-exchange} to the product
of the two prescribed lower-path joint harmonics.
It supplies one upper real Schwartz vector $w$ before
$\vartheta$, and a nonzero exchange scalar
$a_{ij}(\vartheta)$ whose squared modulus is a fixed
positive multiple of
\begin{equation}
 \Big(\prod_{v\mid M Q_\vartheta}Nv\Big)^{t^2}
       \prod_{s=1}^t|L^{M Q_\vartheta}(s,\omega)|^2.
 \label{eq:local-at20-12}
\end{equation}
Factor the theta kernels on $U_1\oplus U_2$ into the
two column or row blocks.  Their determinant correction
is $\nu_0(\det g_2)$, with
$\nu_0=b_1/b_2=b_2'/b_1'$ in the notation of the four
edge characters, so it is the same on both sides.
Multiply by the two endpoint forms and integrate.
Full-rank support of matched functions permits all
interchanges by \eqref{eq:local-at20-6}.  The lower side is exactly
the pairing with $\sum_y\Psi'(y)L_y$.
Lemma~\ref{auxturn20-real-tests} turns the upper
side with $w$ into one fixed multiple $\kappa_{ij}$
of the pairing with $\sum_x\Psi(x)U_x$.
Nondegeneracy of the endpoint Petersson pairing
gives \eqref{eq:local-at20-8} as an operator identity.  This proof
also covers $\kappa_{ij}=0$.

Finally divide the product of $L$-values in \eqref{eq:local-at20-12}
by the fixed untwisted product.  The support contributes
exactly $q_\vartheta^{t^2}$; the exponent \(e_*\) of the
chosen primes changes neither the ramified set nor the
$L$-product.  This proves \eqref{eq:local-at20-9}.  The untwisted
constant is positive and all the displayed ratios are
positive by the nonvanishing in the same exchange
normalization.  In particular $R_{ij}(1)=1$.
\proofcode{}{\rangeref{New/Determinant/Exchange/OneSquare}{L683-L869}{OneSquare},
\rangeref{New/Determinant/AuxiliaryForms/Turns}{L607-L784}{Turns}}
\end{proof}

\begin{checkpointlemma}[A turn preserves the finite path conditions]
\label{auxturn20-finite-match}
Consider one of the auxiliary path turns, with
removed spaces $V',V'\oplus T$,
kept spaces $W_1,W_2$, and added spaces $V,V\oplus T$,
where $T=0$ off the diagonal and $\dim T=1$ on it.
Put $B=W_2$ and use the specified basis bijection
$V'\oplus V\simeq W_1\oplus B$.
The preserved edges avoid the removed nodes and do not
end at the added nodes; the removed node is internal,
one old edge is vertical, and opposite edge characters
agree, as they do for these path turns.
If $\Psi'$ is a path datum of bound $N$, there is a
path datum $\Psi$ on the turned path of bound
\begin{equation}
                         |R|^{\dim B\,\dim T}N.
 \label{eq:local-at20-13}
\end{equation}
For each fixed tuple on the preserved edges and each
row $v':B\to T$, its function of the new matrix
$x:W_1\oplus B\to V$ is matched with
\begin{equation}
 \widehat\Psi'(y,v')
     =\sum_{v:T\to B}\psi(\operatorname{tr}(v'v))
                         \Psi'(\text{old tuple }(y,v)),
       \qquad y:V'\to W_1\oplus B .
 \label{eq:local-at20-14}
\end{equation}
Here $\psi$ is any additive character of $R$; off the
diagonal it can be the trivial character.  Matching is
over the full ring $R$, including its higher
prime powers.
\end{checkpointlemma}

\begin{proof}
Let $\chi$ be the inverse product of the old edge
characters.  For $x$ which is a last-row block of
$\gamma^{-1}$, $\gamma\in\mathrm{GL}(W_1\oplus B,R)$,
define
\begin{equation}
 \Psi(\text{new tuple }(x,v'))
       =\chi(\det\gamma)\,
             \widehat\Psi'(\text{first columns of }\gamma,v'),
 \label{eq:local-at20-15}
\end{equation}
and set it to zero if $x$ has no such completion.
The old node $V'$ is internal, so its matrix may be
any $k\in\mathrm{GL}(V',R)$, extended by $1$ on $T$.
Its equivariance gives
$\widehat\Psi'(yk,v')=\chi(\det k)^{-1}
                         \widehat\Psi'(y,v')$.
Two completions of the same $x$ differ on the right
by $\left(\begin{smallmatrix}k&b\\0&I\end{smallmatrix}\right)$;
this proves that \eqref{eq:local-at20-15} is well defined.  A nonzero
term of \eqref{eq:local-at20-14} has at least one old vertical block
split injective, hence $y$ itself is split injective.
Every such frame extends to an invertible matrix over
$R$, since $R$ is a product of finite local principal
ideal rings.  Thus \eqref{eq:local-at20-15} has precisely the required
matching and support, with no averaging denominator.

Here is the complete equivariance check.  For an
admissible family let
$t=\operatorname{diag}(g_{W_1},g_B)$ and $h=g_V$.
Writing
\[
 A=\chi_{V',W_1}(\det g_{W_1})\,
   \chi_{V'\oplus T,B}(\det g_B)\,
                       \chi_{\mathrm{preserved}}(g),
\]
change $v$ to $g_B^{-1}v$ in \eqref{eq:local-at20-14}.  The trace
$\operatorname{tr}(v'g_Bg_B^{-1}v)$ is unchanged, and
old-path equivariance yields
\begin{equation}
 \widehat\Psi'_{gS}(t^{-1}yk,v'g_B)
            =A^{-1}\chi(\det k)^{-1}
                              \widehat\Psi'_S(y,v').
 \label{eq:local-at20-16}
\end{equation}
The new matrix and row are $h^{-1}xt$ and $v'g_B$.
Use the completion $t^{-1}\gamma\operatorname{diag}(I,h)$
in \eqref{eq:local-at20-15}.  The new value is the old value times
$A^{-1}\chi(\det t)^{-1}\chi(\det h)$.
Opposite edges have the same character, so the new
edge-character product is
$A\chi(\det t)\chi(\det h)^{-1}$.
This proves \eqref{eq:local-at20-3} on the new path.

For the vertical support condition write
$y=(y_1;y_2)$ and $x=(x_1,x_2)$ for the complementary
blocks of $\gamma$ and $\gamma^{-1}$.
If $y_1$ is split injective, then $x_2$ is split
injective: modulo any maximal ideal, $x_2v=0$
implies $(0,v)\in\ker x=\operatorname{im}y$,
and then $y_1u=0$ forces $u=v=0$.
Over each local factor this full residue rank gives
a left inverse, and the Chinese remainder theorem
combines them.  Interchanging the blocks proves the
same assertion for $y_2$ and $x_1$.
A left inverse of $(y_2,v)$ gives one of $y_2$ by
taking its first rows; a left inverse of $x_2$
gives one of $\left(\begin{smallmatrix}x_2\\v'\end{smallmatrix}\right)$
by appending zero columns.  These are exactly the
extra-line cases.  Preserved vertical edges retain
their old support condition.

Finally, every value of a finite multiplicative character
on a unit and every value of a finite additive character
is a root of unity.  Formula \eqref{eq:local-at20-14} has
$|R|^{\dim B\,\dim T}$ terms, each a root of unity
times a sum of at most $N$ roots.  Multiplication
by $\chi(\det\gamma)$ does not increase that count.
Dependence only on the new and preserved edges is
immediate from \eqref{eq:local-at20-14}--\eqref{eq:local-at20-15}.
\proofcode{}{\rangeref{New/Determinant/AuxiliaryForms/Turns}{L292-L550}{Turns}}
\end{proof}

\begin{checkpointlemma}[Reversing the diagonal line]
\label{auxturn20-line}
Put $S_j=Y^{j+1}_j=\widetilde Y^{j+1}_j$ using the
specified basis renumbering, and $d_j=\dim S_j$.
There is one signed-transpose map $\tau_j$ on real
polynomials, independent of $\vartheta$, and for each
$\vartheta$ a primitive additive character
$\psi_{j,\vartheta}$ of $R_\vartheta$ and a nonzero
$\lambda_j(\vartheta)$ such that
\begin{equation}
 K^{\mathrm{col}}_{j,\vartheta}(v,p;g)
  =\lambda_j(\vartheta)
      \sum_{v'\in\operatorname{Mat}_{1\times d_j}(R_\vartheta)}
      \psi_{j,\vartheta}(\operatorname{tr}(v'v))\,
                    K^{\mathrm{row}}_{j,\vartheta}
                               (v',\tau_jp;g),
 \qquad
 |\lambda_j(\vartheta)|^2=h_\vartheta^{-d_j}.
 \label{eq:local-at20-17}
\end{equation}
The column kernel is from the line of sign $(-1)^j$
to $S_j$, with character $1$ on the line and
$\mathrm{gridChar}(\vartheta,0,j)$ on $S_j$, at
$u_\vartheta^j$ on the line.  The row kernel is from
$S_j$ to the line of sign $(-1)^{j+1}$, with
$\mathrm{gridChar}(\vartheta,1,j)$ on $S_j$ and
$\upsilon$ on the line, at $u_\vartheta^{j+1}$.
\end{checkpointlemma}

\begin{proof}
Use the adjoint identification
$\operatorname{Hom}(L,S_j)\to\operatorname{Hom}(S_j,L^-)$
in the oscillator model.  Its finite multiplier is a unit
$c_0$ of $\widehat{\mathcal O}_E$ with
$\bar c_0c_0=-1$; it is a finite adelic unit, not a
global element of norm $-1$ in the CM field.
At infinity the identification fixes the Gaussian and
sends
\begin{equation}
 X_{\tau,i,*}\longmapsto
          -s_i(-1)^{j+1}X_{\tau,*,i}.
 \label{eq:local-at20-18}
\end{equation}
This is $\tau_j$ and uses no finite character.
Choose the finite generator $t_\vartheta$ of \eqref{eq:local-at20-2} equal
to $1$ off the support of $\mathfrak m_\vartheta$, and put
$\delta=\bar t_\vartheta/t_\vartheta$.  The modulus is prime
to its conjugate.  Thus at a place $\nu$ of its support, with
$a=t_{\vartheta,\nu}$, the line dilation is $\delta_\nu=a^{-1}$.
Let $V_v$ be the vacuum translated by $v/a$ in these
local coordinates, and let $\Phi_{[v]}$ denote the finite datum
with residue-class indicator $[v]$.  After dilation the lattice
condition on each entry is $(x-v)/a\in\mathcal O_\nu$, or
$x\equiv v\bmod a$.  The split realization uses one place of
each conjugate pair.  With the vacuum at the remaining
places the finite Weil action hence gives
\[
 \omega(\delta,1)V_v=C\Phi_{[v]},\qquad
 |C|^2=
 \left(\prod_{\nu\mid\mathfrak m_\vartheta}
                      |t_{\vartheta,\nu}|_\nu^{-1}\right)^{d_j}
 =h_\vartheta^{d_j}.
\]
Indeed the product is the determinant module of the dilation
on the source line over the modulus support, and the
Schr\"odinger coordinates consist of $d_j$ copies of that line.
The scalar $C$ is common to all translates.

The signed flip takes $V_v$ to the finite trace character
$v'\mapsto\psi(\operatorname{tr}(v'v))$, where the primitive
character $\psi$ is shifted by the unit $-\bar c_0$.
The adjoint identification contributes a phase $z$, $|z|=1$,
to the theta functional.  The line point changes from $k$ to
$ku_\vartheta$, with $u_\vartheta=(\bar\alpha/\alpha)\delta$
as in \eqref{eq:local-at20-2}.  By linearity in the finite datum, the row
kernel on the trace character equals $zC$ times the column
kernel on $\Phi_{[v]}$ before the change of character below.
Expanding the trace character in residue-class indicators
therefore gives the multiplier $(zC)^{-1}$ in \eqref{eq:local-at20-17}.
The character initially produced
on $S_j$ is
$b^{-1}\upsilon^{d_j}$, where
$b=\mathrm{gridChar}(\vartheta,0,j;S_j)$.
Replacing this by
$a'=\mathrm{gridChar}(\vartheta,1,j;S_j)$
multiplies the scalar by
$(b^{-1}\upsilon^{d_j}/a')(k u_\vartheta)$.
This value has modulus one and is independent of $g,p,v$.
Consequently $|\lambda_j(\vartheta)|^2=|C|^{-2}=h_\vartheta^{-d_j}$.
Taking $k=u_\vartheta^j$ proves \eqref{eq:local-at20-17}, first
on indicator data and then by finite linearity.
\proofcode{}{\rangeref{Lib/Weil/DualPair/Flip}{L383-L529}{Flip},
\rangeref{Lib/Weil/DualPair/Flip}{L570-L606}{Flip},
\rangeref{New/Determinant/AuxiliaryForms/DiagonalTurns}{L398-L448}{DiagonalTurns}}
\end{proof}

\begin{checkpointproposition}[A diagonal turn with one common coefficient]
\label{auxturn20-one-turn}
A turn labelled $(i,j)$ transfers path data forward
and proportionality of periods backward.  More precisely,
there is a nonzero scalar family $c_{ij}(\vartheta)$
such that a datum of bound $N_\vartheta$ on the old
path gives a datum of bound
\begin{equation}
             V_\vartheta N_\vartheta,\qquad
             V_\vartheta=h_\vartheta^{2n_m},
 \label{eq:local-at20-19}
\end{equation}
on the new path, and
\begin{equation}
 P_{\mathrm{new}}(\Psi)\ \hbox{proportional to }\Xi
 \quad\Longrightarrow\quad
 P_{\mathrm{old}}(\Psi')\
       \hbox{proportional to }
          \bigl(x\mapsto\Xi(x)/c_{ij}(\vartheta)\bigr).
 \label{eq:local-at20-20}
\end{equation}
The finite datum is chosen before $\Xi$.
One can take
\begin{equation}
 c_{ij}=a_{ij}\quad(i\ne j),\qquad
 c_{jj}=a_{jj}/\lambda_j.
 \label{eq:local-at20-21}
\end{equation}
In particular, their squared moduli are fixed positive
constants times
$q_\vartheta^{\,t^2+\mathbf1_{i=j}d_j}
R_{ij}(\vartheta)^2$.
\end{checkpointproposition}

\begin{proof}
Off the diagonal $T=0$ in
Lemma~\ref{auxturn20-finite-match}; the Fourier sum
has one term and the datum bound is unchanged.
Hold the matrices on the rest of the path fixed.
The arriving form and the functional supplied by
the rest of the path depend only on those preserved
matrices.  Apply \eqref{eq:local-at20-8} and then sum over them.
This proves
$P_{\mathrm{old}}=(\kappa_{ij}/a_{ij}(\vartheta))
 P_{\mathrm{new}}$ at every real point.
If the new period is $\beta_g\Xi$, the old coefficient
is $\kappa_{ij}\beta_g$, as required.
Inflating the datum bound by $V_\vartheta\ge1$
gives \eqref{eq:local-at20-19}.

On the diagonal both half-paths end at $(j,j+1)$.
Their old endpoints are $Y^j_j$ and
$Y^j_j\perp E_{(-1)^j}$, and their new endpoints
are $Y^{j+1}_{j+1}$ and
$Y^{j+1}_{j+1}\perp E_{(-1)^{j+1}}$.
The kept second endpoint is identified with $S_j$
by a permutation of its basis, which preserves
the height and the quotient measure.
Let $I_{\mathrm{col}}(\Psi';z,p;x)$ be the
period over $[U(S_j)]$ weighted by the column-line
kernel, and let $I_{\mathrm{row}}(\Psi;z,p';x)$
use the row-line kernel.  Both are absolutely
integrable: line kernels have moderate growth
and the two grid forms are rapid.

The old split kernel factors exactly as
the column-line kernel times the kernel from
$Y^j_j$ to $S_j$.  The finite indicator factors
into indicators of its two column blocks; a
polynomial product factors into the same two
blocks.  At the old line the character is $1$.
This follows from \eqref{eq:local-at20-11} because the two rounded
half-ranks there agree.  The new split kernel
similarly factors into the row-line kernel times
the kernel from $S_j$ to $Y^{j+1}_{j+1}$;
there the rounded half-ranks differ by one, giving
the line character $\upsilon$.  These parities use
the stipulated odd $t$.

These factorizations and the second assertion of
Lemma~\ref{auxturn20-real-tests} give two precise
implications:
\begin{equation}
 \begin{split}
 &\text{all }I_{\mathrm{col}}(\Psi';z,p)
       \text{ proportional to }\Xi
        \ \Longrightarrow\
           P_{\mathrm{old}}(\Psi')\text{ proportional to }\Xi,\\
 &P_{\mathrm{new}}(\Psi)\text{ proportional to }\Xi
        \ \Longrightarrow\
       \text{all }I_{\mathrm{row}}(\Psi;z,p')
                   \text{ proportional to }\Xi .
 \end{split}
 \label{eq:local-at20-22}
\end{equation}
For the first implication, products in the two column
blocks span every polynomial.  For the second, with
the line polynomial $p'$ fixed, every polynomial $A$
on the other block is supplied by the product $Ap'$.
The polynomial and real-convolution operators in these
arguments are independent of the twist and the starting
forms.  Thus proportionality in \eqref{eq:local-at20-22}
has exactly the quantifiers \eqref{eq:local-at20-4}, including when
$\Xi$ vanishes identically.

Construct $\Psi$ by \eqref{eq:local-at20-14}--\eqref{eq:local-at20-15} with the
character of Lemma~\ref{auxturn20-line}.
Insert \eqref{eq:local-at20-17} in $I_{\mathrm{col}}$, and interchange
its finite row sum with the convergent period.
Apply \eqref{eq:local-at20-8} to the two-edge square, fixing the
other edge matrices and the row $v'$.
The result is the exact identity
\begin{equation}
 I_{\mathrm{col}}(\Psi';z,p;x)
  =\lambda_j(\vartheta)\,
       \frac{\kappa_{jj}}{a_{jj}(\vartheta)}
             I_{\mathrm{row}}(\Psi;z,\tau_jp;x).
 \label{eq:local-at20-23}
\end{equation}
There is no extra sum over completions and no group-order
factor: \eqref{eq:local-at20-15} is a matched function, and \eqref{eq:local-at20-8}
already sums over the row and column matrices.
If the last period on the right is $\beta_{z,p}\Xi(x)$,
the coefficient on the left relative to
$\Xi(x)/c_{jj}(\vartheta)$ is
$\kappa_{jj}\beta_{z,p}$.
Apply the first implication of \eqref{eq:local-at20-22}.
This proves \eqref{eq:local-at20-20} with \eqref{eq:local-at20-21}.

Only the Fourier transform increased the root count;
it multiplied it by $h_\vartheta^{d_j}$.
Since $d_j\le2n_m$, this is bounded by
$V_\vartheta$.  The norm statement follows from
\eqref{eq:local-at20-9}, \eqref{eq:local-at20-17}, and
$h_\vartheta=M^{fe_*}q_\vartheta$.
Neither $\kappa_{ij}$ nor a period coefficient is
ever divided out.
\proofcode{}{\rangeref{New/Determinant/AuxiliaryForms/DiagonalTurns}{L242-L396}{DiagonalTurns},
\rangeref{New/Determinant/AuxiliaryForms/DiagonalTurns}{L497-L620}{DiagonalTurns},
\rangeref{New/Determinant/AuxiliaryForms/Turns}{L894-L999}{Turns}}
\end{proof}

\begin{checkpointtheorem}[All $m^2$ turns with the same scalar family]
\label{auxturn20-path-turn}
There is a family $c_\vartheta\in\mathbb C^\times$
chosen before the path datum and the starting forms
such that every first-path datum $\Psi_0$ of bound
$N_\vartheta$ has a last-path datum $\Psi_m$ of
bound $V_\vartheta^{m^2}N_\vartheta$, and
\begin{equation}
 P_{\mathrm{last}}(\Psi_m)\text{ proportional to }\Xi
 \quad\Longrightarrow\quad
 P_{\mathrm{first}}(\Psi_0)\text{ proportional to }
                      \Xi/c_\vartheta.
 \label{eq:local-at20-24}
\end{equation}
For this same family there are $A>0$ and an integer
$e$ independent of $\vartheta$ with
\begin{equation}
 |c_\vartheta|^2
      =Aq_\vartheta^e
                 \left(\prod_{i,j=0}^{m-1}R_{ij}(\vartheta)\right)^2,
 \qquad
 e=m^2t^2+\sum_{j=0}^{m-1}\dim Y^{j+1}_j.
 \label{eq:local-at20-25}
\end{equation}
In particular, the initial bound
\[
 N_\vartheta=\lvert R_\vartheta\rvert^{2m(2n_m)^2}
\]
gives the prescribed final bound
$\mathrm{lastPathBound}(\vartheta)$.
\end{checkpointtheorem}

\begin{proof}
Represent a two-grid path by its two monotone halves.
The set of squares between it and the first path is
the square $[0,j)^2$ below its diagonal endpoint,
together with the squares to the left of the down
steps in the first half and their transposes in
the second half.  This set is empty for the first
path and is $\{0,\ldots,m-1\}^2$ for the last.
An off-diagonal down-then-right corner replaces those
two steps by right-then-down and adds exactly its
labelled square.  If neither half has such a corner
and the endpoint is not $(m,m)$, both terminal steps
are down; changing both to right moves the endpoint
from $(j,j)$ to $(j+1,j+1)$ and adds exactly $(j,j)$.
Consequently a nonlast path can always be turned,
and a sequence from the first to the last uses
every labelled square once and exactly $m^2$ turns.

For each label fix the family \eqref{eq:local-at20-21}.  Apply the
finite construction successively along such a sequence.
Each new datum is chosen from its predecessor, without
reference to $\Xi$, and its bound grows by at most
$V_\vartheta$.  Apply proportionality backward
along the same sequence.  The denominators multiply,
so the resulting family is
$c_\vartheta=\prod_{i,j<m}c_{ij}(\vartheta)$.
All its factors are nonzero.  Their squared norm
formulas give \eqref{eq:local-at20-25}. Each diagonal Fourier inverse
contributes \(M^{fe_*d_j}\) to the fixed factor \(A\). The ratio of the
two principal levels in the first-path calculation is also independent
of \(\vartheta\), by \eqref{eq:local-af20-37}. Thus changing \(e_*\)
changes only the constant in the unnormalized squared modulus.  This proves the exact orientation
in \eqref{eq:local-at20-24}.
\Slink{New/Determinant/AuxiliaryForms/GridPaths}{L187-L228}{The set of crossed squares};
\Slink{New/Determinant/AuxiliaryForms/GridPaths}{L301-L365}{Existence of a turn and the $m^2$ induction};
\Slink{New/Determinant/AuxiliaryForms/DiagonalTurns}{L622-L670}{The composed scalar and datum bound}.
\proofcode{}{\rangeref{New/Determinant/AuxiliaryForms/GridPaths}{L187-L228}{GridPaths},
\rangeref{New/Determinant/AuxiliaryForms/GridPaths}{L301-L365}{GridPaths},
\rangeref{New/Determinant/AuxiliaryForms/DiagonalTurns}{L622-L670}{DiagonalTurns}}
\end{proof}

\begin{checkpointcorollary}[The normalized auxiliary scalar and its height]
\label{auxturn20-scalar-ratios}
For the same family in Theorem~\ref{auxturn20-path-turn},
put $\gamma_\vartheta=c_\vartheta/c_1$.  Then
$\gamma_1=1$, every $\gamma_\vartheta$ is nonzero, and
\begin{equation}
 |\gamma_\vartheta|
    =q_\vartheta^{e/2}
                  \prod_{i,j=0}^{m-1}R_{ij}(\vartheta).
 \label{eq:local-at20-26}
\end{equation}
For a family with auxiliary modulus prime to its coefficient prime
and inverse ramified critical ratios of height at most \(H\) at each
power \(1,\ldots,m\), the inverse scalar has height at most \(m^2tH\).
For the simultaneous family of \eqref{ramified-critical-height},
\begin{equation}
 h\left(\left(
   \left[q_{\theta_\iota}^{e/2}
           \prod_{i,j<m}R_{ij}(\theta_\iota)\right]^{-1}
                                      \right)_\iota\right)
                         \le m^2t C_{\rm crit} .
 \label{eq:local-at20-27}
\end{equation}
The conclusion involves the positive real moduli in
\eqref{eq:local-at20-26}; it does not assert algebraicity of
$c_\vartheta$ or impose a separate phase choice.
\end{checkpointcorollary}

\begin{proof}
The critical pair for $R_{ij}$ has character
$\nu_{ij}$, endpoint $t$, and weight
$\mathrm{liftWeight}(i+1)+\mathrm{liftWeight}(j+1)$.
This weight lies between $t$ and $4b$ at every
infinite place.  Its tame character is nontrivial
exactly at the chosen places by the exponent check
in Proposition~\ref{auxturn20-square}.  It is
therefore a ramified critical pair, evaluated at
the allowed power $j+1$ of the twist.  Every factor
in \eqref{eq:local-at20-7} is positive and equals one at the
trivial twist.  Thus \eqref{eq:local-at20-25} at $\vartheta=1$
gives $A=|c_1|^2>0$.  Divide \eqref{eq:local-at20-25} by this
identity and take its positive square root to
obtain \eqref{eq:local-at20-26}.

For a fixed $(i,j)$, expand $R_{ij}$ into the
$t$ lower-point ratios in \eqref{eq:local-at20-7}.  Each lower
point is again a ramified critical pair, at the
same allowed power $j+1$.  Multiplying their
height witnesses gives height at most \(tH\) for each inverse
\(R_{ij}(\theta_\iota)^{-1}\). For the chosen family one may use
\(H=C_{\rm crit}\), since the old tame power is \(i+j+2\).
Multiply again
over the $m^2$ squares.  The remaining positive
number $q_{\theta_\iota}^{-e/2}$ is algebraic and
its square is the rational number
$q_{\theta_\iota}^{-e}$.  At the selected finite
embedding it has absolute value one because
the prime does not divide $q_{\theta_\iota}$.
It therefore changes none of the finite inequalities
in those height witnesses and costs zero in
the family-height bound.
This proves \eqref{eq:local-at20-27}, including odd $e$.
\proofcode{}{\rangeref{New/Determinant/Chain/Moduli}{L144-L225}{Moduli},
\rangeref{New/Determinant/Chain/Moduli}{L232-L270}{Moduli},
\rangeref{New/Determinant/Twist/LongForms}{L40-L114}{LongForms}}
\end{proof}

\paragraph{Comparison of the first and last periods.}
The last-path proportionality has the denominator
$\mathrm{triangleGLCard}(0,\vartheta,m)$.
Applying \eqref{eq:local-at20-24} at the real point supplied by
the first-path construction gives one $\beta$ with
\begin{equation}
 P_{\mathrm{first}}(\Psi_0;g_0;\vartheta,y,\phi)
  =\beta\,
    \frac{\mathrm{lastPathPeriod}(\Psi_m;\vartheta,y,\phi)}
         {\mathrm{triangleGLCard}(0,\vartheta,m)\,
                                      c_\vartheta}.
 \label{eq:local-at20-28}
\end{equation}
This group order is the index of the source level in its standard
maximal compact subgroup,
\[
 i_m=\mathrm{stdLevelIndex}(\mathrm{levelY}(\vartheta,m)).
\]
Thus, if the first-path identity is
$\int y\,\Theta_\vartheta(r\phi)
       =\alpha P_{\mathrm{first}}(\Psi_0;g_0;\vartheta,y,\phi)$,
then the resulting statement is
\begin{equation}
 i_m\int y\,\Theta_\vartheta(r\phi)
      =\alpha\beta\,
        \frac{\mathrm{lastPathPeriod}
                          (\Psi_m;\vartheta,y,\phi)}{c_\vartheta}.
 \label{eq:local-at20-29}
\end{equation}
The constants $\alpha,\beta$ may vanish.  This argument
only cancels the positive integer $i_m$ and the
nonzero family $c_\vartheta$; it never divides by a
period coefficient.  The restriction map
$r$ and every finite evaluated datum are retained.
\Slink{New/Determinant/AuxiliaryForms/SpanningForms}{L382-L424}{The exact level-index cancellation}.

\subsection{The definite last path and a spanning family with controlled lifts}
\label{auxcomplete20-section}

To complete the independent forms to a basis, use the same grid
modulus, normalized vacuum, edge characters and test functions as
in the construction of the first path on page~\pageref{auxfirst20-section}.
Write $\epsilon=0,1$ for their two halves, and put
\[
 V_{\epsilon,j}=\mathrm{gridSpace}(0,\epsilon,j,m),\quad
 R_{\epsilon,j}=r+\epsilon+j(t+\epsilon)+m(t-\epsilon),\quad
 R_*=2n_m,\quad H_0=br^4,\quad A_0=M^{e_*}.
\]
Here $b$ is the integer weight, $r+1=k+m$, $t=5r$, and $m$
is even.  For a twist $\vartheta$, put $q_\vartheta=\mathrm{Nm}Q_\vartheta$
and
\[
 \mathfrak m_\vartheta=\mathfrak b\,Q_\vartheta,
 \qquad u_\vartheta=\frac{\overline{t_\vartheta\alpha}}
                              {t_\vartheta\alpha},
\]
where $t_\vartheta$ generates this ideal adelically.  The notation
$t_\vartheta$ in this formula is unrelated to the integer $t=5r$.
All class integrals below give an integral level coset mass one;
their relation to the fixed adelic quotient measure is displayed
explicitly when a period is converted to a class integral.

\begin{checkpointlemma}[Weights and interlacing on the last path]
\label{auxlast20-weights}
All $V_{\epsilon,j}$, $0\le j\le m$, are standard positive
definite spaces.  There are column multiplicities $\kappa_\epsilon$
and determinant exponents $e_{\epsilon,j}$, the last-path
weights, whose doubled Harish--Chandra parameters are
$-\mathrm{gridParam}(\epsilon,0,j,m)$ and which fit every successive
theta lift.  They satisfy
\begin{equation}
 R_{\epsilon,j}\le R_*,\qquad
 |e_{\epsilon,j,\tau}|\le20b,\qquad
 \operatorname{boxes}(\kappa_\epsilon,R_{\epsilon,j})\le H_0.
 \label{auxlast20-weight-bounds}
\end{equation}
At $j=m$ the parameter of $V_{1,m}$ interlaces the opposite
parameter of $V_{0,m}$, starting with the larger rank.
\end{checkpointlemma}

\begin{proof}
On a base index numbered $a$, the sign is
$(-1)^{v+\min(v,m)}$, $v=\max(a+1-k,0)\le m$; hence it
is $1$.  All added coordinates have sign $1$.  The ranks are
the displayed $R_{\epsilon,j}$, increase by $t+\epsilon$, and
are at most $2(k+m(t+1))=R_*$.

The consecutive lift weights differ by $\Delta=2r^8$.
At the embedding $\tau$, write
$w_{l,\tau}=\kappa(\tau)+(l+\tfrac12)\Delta$ for
$\mathrm{liftWeight}(l,\tau)$ and
$\lambda_a=\mathrm{targetParameter}(\tau,a)$ for the $a$-th target
parameter. Their doubled values satisfy
\[
 2\lambda_a=k-2-2a\quad(a<k-1),\qquad
 \lambda_{k-1+a}=\Delta/2-w_{a+1,\tau},\qquad
 k+t+1\le\Delta/2.
\]
In grid $0$ the doubled parameter consists of the base
$2\lambda_a$ and the descending step-two blocks
\[
 2w_l+t-1-2h\quad(h<t,\ l\le j),\qquad
 -2w_l+t-1-2h\quad(h<t,\ l\le m),
\]
with $1$ subtracted from every entry when $j+m$ is odd.
In grid $1$ the base is $2\lambda_a+1$, and the two block
lengths are $t+1,t-1$, with entries
$2w_l+t-2h$ and $-2w_l+t-2-2h$.  The algebraic weight on
each half has the negative of these parameters.

Sort the parameter at $j=0$ decreasingly.  Its adjacent
differences are positive even integers, and it has the parity
of $R_{\epsilon,0}-1$.  Thus the differences divided by two
and reduced by one give nonnegative column multiplicities.
The last entry determines the determinant exponent.  Extend
the columns above this initial rank by
\[
 \kappa_{\epsilon,\tau}(R_{\epsilon,j})=\Delta-t-\epsilon
                       \quad(j\ge1),
 \qquad
 \kappa_{\epsilon,\tau}(h)=0
       \quad(R_{\epsilon,j}<h<R_{\epsilon,j+1}).
\]
The character weight at rank $N$ on edge $j$ is
\[
       \gamma_{\epsilon,j,\tau}(N)
           =\lfloor(N+1-\epsilon)/2\rfloor-w_{j+1,\tau}.
\]
At the initial rank, choose the full-height columns so that
$e_{\epsilon,0}=\gamma_{\epsilon,0}(R_{\epsilon,1})
+\kappa_\epsilon(R_{\epsilon,0})$.
These columns are nonnegative: after the shift by the edge
character, the old entries lie strictly above the inserted
block, so its top entry is no greater than the old bottom
entry.  Equivalently, for every old doubled entry $l_a$,
\[
 \gamma_{\epsilon,0,\tau}(R_{\epsilon,1})
                         \le\lfloor l_a/2\rfloor
                                          +\lfloor R_{\epsilon,0}/2\rfloor.
\]
This inequality also follows immediately by substituting
the blocks above and $\Delta/2\ge k+t+1$.
Set
\[
 e_{\epsilon,j}=\gamma_{\epsilon,j}(R_{\epsilon,j+1})
                         +\kappa_\epsilon(R_{\epsilon,j}).
\]
The rank and gap formulas give
$e_{\epsilon,j+1}=\gamma_{\epsilon,j}(R_{\epsilon,j})$.
The old rows acquire exactly $\kappa_\epsilon(R_{\epsilon,j})$
boxes on passing to the next rank.  The doubled old entries
therefore shift by $(-1)^j$ for $\epsilon=0$, and by zero
for $\epsilon=1$; the new bottom block is the one just
listed, with its sign reversed.  This proves inductively
both the prescribed parameter and the fitting lift condition.

All the displayed entries have absolute value at most $20b$,
since $w_l\le2b$ for $l\le2m$, and all polynomial rank and
gap quantities are negligible compared with $b$.
For a decreasing parameter $l_0>\cdots>l_{R-1}$,
\[
 l_i=2(e+\lambda_i)+R-1-2i,
\]
where at the current rank $R$ the polynomial diagram uses only
the column multiplicities $\kappa(h)$ with $h<R$.
The multiplicity $\kappa(R)$ is absorbed in the determinant
exponent $e$ at this rank, and supplies columns at later ranks;
it is not counted a second time in the current diagram.
Thus $\lambda_{R-1}=0$ and
$l_{R-1}=2e+1-R$.  The last-entry bound gives $|e|\le20b$,
and subtracting this last entry from $l_i$ gives
$0\le\lambda_i\le20b$.
The total number of boxes is consequently at most $20fbR_*$.
The constructed scales give $r\ge x^5$, $f\le x^{13}$,
$R_*\le2x^6$, so $20fR_*\le r^4$ eventually.
This proves \eqref{auxlast20-weight-bounds}.

For terminal interlacing it is useful to count entries rather
than match their unsorted labels.  Fix an integer $a$, put
$\varphi(v)=\mathbf1_{a<v}$, and define
\[
 g(n,v)=\max(0,\min(n,\lfloor(v-a)/2\rfloor)).
\]
A falling step-two block starting at $v$ has $g(n,v+1)$
entries above $a$; a rising one has $g(n,v+2n-1)$.
If $C_0(s)$ is the number above $a$ in grid $0$ with base
rank $k-1+s$ and $s$ blocks of each kind, and $C_1(s)$ is
the corresponding number for the negative grid-$1$ parameter,
these formulas give
\begin{align*}
 C_0(s)&=\sum_{h<k-1+s}\varphi(2\lambda_h)
       +\sum_{l=1}^s\{g(t,2w_l+t)+g(t,-2w_l+t)\},\\
 C_1(s)&=\sum_{h<k+s}\varphi(-2\lambda_h-1)
       +\sum_{l=1}^s\{g(t+1,-2w_l+t+1)+g(t-1,2w_l+t-1)\}.
\end{align*}
The two blocks of lengths $n+1,n$ with the same centre
alternate.  Their count difference is between $0$ and $1$,
equals $1$ below both blocks, and equals $0$ above both.
The base blocks $k-2,k-4,\ldots$ and $1-k,3-k,\ldots$,
with the extra base entry, therefore give
\[
 \varphi(2\lambda_{k-1})\le C_1(0)-C_0(0)
                         \le\varphi(-2\lambda_{k-1}-1).
\]
At the next step the negative-centre block count difference
lies between $\varphi(2\lambda_{k+s})$ and
$\varphi(2\lambda_{k-1+s})$, and the positive-centre difference
with the opposite sign lies between
$\varphi(-2\lambda_{k-1+s}-1)$ and
$\varphi(-2\lambda_{k+s}-1)$.  Their endpoints are in this
order by $\Delta/2\ge k+t+1$.  Adding the two new base
entries proves by induction
\[
 \varphi(2\lambda_{k-1+s})\le C_1(s)-C_0(s)
                         \le\varphi(-2\lambda_{k-1+s}-1).
\]
At $s=m$ this is the asserted interlacing, since $m+m$ is
even and $r=k-1+m$.
\proofcode{}{\rangeref{New/UpperBound/Objects/Parameters}{L45-L410}{Parameters},
\rangeref{New/Determinant/AuxiliaryForms/LastPath}{L340-L580}{LastPath}}
\end{proof}

\begin{checkpointlemma}[Integral duality and the terminal branching pairing]
\label{auxlast20-pairing}
For opposite doubled parameters on one definite rank, let
$G,G'$ be the Weyl Gram matrices of the given and opposite
weights.  There is an integral matrix $A$ giving invariant
bilinear duality.  It is an isometry for these norms, in
the sense that for each original vector $v$ there is an
opposite-weight vector $v^\vee$ with
\[
 \|v^\vee\|_{G'}=\|v\|_G,\qquad
              u^{\mathsf t}Av=\langle v^\vee,u\rangle_{G'}.
\]
If $h$ is the hook number of the dual diagram, there is an
integral $C$ such that $CA=hI$, and $0<h\le H^H$
when that diagram has at most $H$ boxes.

For the terminal ranks $R_{0,m}$ and $R_{1,m}=R_{0,m}+1$
there is an integral bilinear branching matrix $B$ such that
\begin{align}
 B(\rho_0(g)v',\rho_1(\operatorname{diag}(g,u))v)
       &=\prod_\tau u_\tau^{L_\tau}B(v',v),
       & |L_\tau|&\le H_0+20b,\label{auxlast20-branch-character}\\
 |B(v',v)|&\le H_0^{H_0}\|v'\|_G\|v\|_G.
       &&\label{auxlast20-branch-size}
\end{align}
For each fixed real point $g_\infty$ of the larger group,
the adelic terminal period of two algebraic forms is
$C_{g_\infty}/[K^0:K]$ times the class integral of this
pairing, with one $C_{g_\infty}$ independent of their finite
data and of $u$.  This constant is allowed to be zero.
\end{checkpointlemma}

\begin{proof}
We first justify the integral normalization of duality.
Opposite parameters have complementary column counts
$\kappa'_\tau(h)=\kappa_\tau(R-h)$; their determinant
exponents add to minus the first row length of $\kappa'$.
On the exterior tensors of columns, complementary Hodge
stars give a signed permutation matrix $P$.  Jacobi's
complementary-minor identity intertwines this map with
$g\mapsto g^{-\mathsf t}$ and the required determinant
power.  Let $E,E'$ be the integral filling matrices of
the two Weyl modules.  Unitriangular straightening gives
integral left inverses for both.  Jacobi's identity, first
on arrays with invertible square part and then as a polynomial
identity, shows that $PE$ belongs to the image of $E'$.
Thus $E'J=PE$ for an integral $J$.  Applying the complementary
stars in reverse gives an integral inverse $J^{-1}$.
The same identity and $P^{\mathsf t}P=I$ give
\[
                     J^{\mathsf t}G'J=G,
               \qquad G=E^{\mathsf t}E,\quad G'=E'^{\mathsf t}E'.
\]
Choose its sign so that $J$ takes the leading vector to the
opposite leading vector.  Then $A=G'J$ is integral and
invariant, with $v^\vee=\overline{Jv}$.  Its asserted
isometry follows from the displayed Gram identity.

The Gram--Fock calculation in
Lemma~\ref{analytic20-small-tail-branching} gives an integral
Fock matrix $F'$ with $(F')^{\mathsf t}G'=hI$.
Consequently $C=J^{-1}(F')^{\mathsf t}$ has $CA=hI$.
The same lemma gives the hook bound \(h\le d_0!\le H^H\) for
\(d_0\le H\) boxes, with \(h=1\) for the empty diagram.

Let $\lambda$ be the larger highest weight and $\lambda^0$
the one whose parameter is opposite the smaller weight.
Lemma~\ref{auxlast20-weights} implies
\[
 e+\lambda_{a+1}\le e_0+\lambda^0_a\le e+\lambda_a.
\]
Put $d_a=e_0+\lambda^0_a-(e+\lambda_{a+1})$; then
$0\le d_a\le\kappa(a+1)$.  Let $d_a$ of those columns
retain their last box and let the remaining columns lose it.
The smaller columns are exactly
$\kappa^0(h)=\kappa_1(h)+\gamma(h+1)$, and
$e_0=e+\kappa_1(R_{0,m})$.
Their box count is no greater than the larger box count.
The integral branching construction of
Lemma~\ref{analytic20-small-tail-branching}, with $k=1$,
therefore gives an integral map $b$ of norm at most
$H_0^{H_0}$.  Compose $b$ with the preceding duality $A$.
The resulting $B=Ab$ has \eqref{auxlast20-branch-size}.
Expansion of the removed boxes gives the last-coordinate
character $L_\tau=e_\tau+\sum_h\gamma_\tau(h)$,
proving \eqref{auxlast20-branch-character} and its bound.

The interlacing inequalities give a one-dimensional branching space
by the Weyl branching rule \cite[Theorems 8.1.1--8.1.2]{goodmanwallach},
applied to the complexifications of \(U(R)\subset U(R+1)\).
The common determinant twists reduce any integral highest weight to
the polynomial case. Hence the compact real integral for fixed
\(g_\infty\) is \(C_{g_\infty}B\). Its scalar is independent of the
finite data and of \(u\). Each finite level cell has mass
\([K^0:K]^{-1}\), giving the asserted period factor.
\proofcode{}{\rangeref{Lib/GLn/Dual}{L325-L470}{Dual},
\rangeref{Lib/GLn/Dual}{L1046-L1151}{Dual},
\rangeref{New/Determinant/AuxiliaryForms/LastPath}{L51-L327}{LastPath}}
\end{proof}

\paragraph{The finite sum on the last path.}
Let $K_{\epsilon,j}(\vartheta)$ be the grid level at its node.
At $(0,0)$ it is the principal level of
$\mathfrak m_\vartheta$; at every other last-path node it
is the corresponding principal level at $\mathfrak b$, with
the prescribed containing node group.  In particular all
their indices except the first one are independent of the
twist.  Each contains the principal level of the integer
$q_\vartheta A_0$, and is contained in the chosen free level.
The latter is free in every rank at most $R_*$: a rational
stabilizer is finite by definiteness, and its congruence
kernels at the two chosen distinct residue characteristics
have orders powers of both characteristics, hence order one.

For a residue matrix tuple $S$ on the $2m$ last-path edges,
the datum on edge $(\epsilon,j)$ is exactly
\[
 F_{\epsilon,j,S}
   =c_{\rm vac}^{R_{\epsilon,j}R_{\epsilon,j+1}}
       \operatorname{vacuumDatum}_{\mathfrak m_\vartheta}
                       (\mathbf1_{S_{\epsilon,j}}).
\]
Let $T_{\epsilon,j,S}$ be its algebraic chain up to node $j$,
using the scale $j_0$ and the grid characters.
For a last-path datum $\Psi$ and outer forms $(y',\phi)$,
define
\begin{equation}
 \Xi_\vartheta(\Psi;y',\phi)
 =\sum_S\Psi(S)\operatorname{classIntegral}_{K_{0,m}}
 B\bigl((T_{0,m,S}y')(h),
        (T_{1,m,S}\phi)(\operatorname{diag}(h,u_\vartheta^m))\bigr).
 \label{auxlast20-Xi}
\end{equation}
Here $y'$ has the original level on $Y_m$, which contains
$K_{0,0}(\vartheta)$, and $\phi$ has the grid level
$J(\mathfrak b)$ on $V_{1,0}$.  More generally the definition
applies whenever the two outer levels fix these forms.

Put
\[
 E_\vartheta=|\mathcal O_E/\mathfrak m_\vartheta|^{R_*^2},\qquad
 V_\vartheta=|\mathcal O_E/\mathfrak m_\vartheta|^{R_*},\qquad
 R_\vartheta=V_\vartheta^{m^2}E_\vartheta^{2m}.
\]
The exact turn construction gives a path datum whose value
is a sum of at most $R_\vartheta$ roots of unity.  Its
equivariance is part of the path-datum condition, and is
needed in the next assertion.

\begin{checkpointlemma}[A finite sum with simultaneous node invariance]
\label{auxlast20-class-sum}
For a path datum with at most $R$ roots of unity in every
value, \eqref{auxlast20-Xi} is an ordinary sum of at most
\begin{equation}
 R E_\vartheta^{2m}
 \prod_{\epsilon=0,1}\prod_{0\le j<m+1-\epsilon}
                  \#\operatorname{Cl}(K_{\epsilon,j}(\vartheta))
 \label{auxlast20-term-count}
\end{equation}
terms.  Every term is a root of unity times the pairing $B$
of two vectors reached by $m$ successive kernel maps from
values of the outer forms.  There is no additional denominator.
\end{checkpointlemma}

\begin{proof}
At a node, the residue action is
$S_e\mapsto g_{\rm target}^{-1}S_eg_{\rm source}$.
In the finite lattice model the transformed indicator is
that indicator with this new label; the Weil splitting
contributes its specified edge-character value.  At a
paired terminal node the two changes of variable are
$g$ and $\operatorname{diag}(g,1)$, so
\eqref{auxlast20-branch-character} has character value one.
The path-datum equivariance is exactly the inverse of the
product of the remaining edge characters.  Reindexing the
finite $S$-sum therefore makes the whole tensor invariant
at every node.  This assertion is about the sum; individual
indicator tensors need not be invariant.

Apply Lemma~\ref{theta17-class-sum} successively at the $m$
nodes of each half and at the common terminal node.  The
outer invariance and the just-checked joint invariance are
precisely its hypotheses.  Freeness makes every cell mass
one.  There are $2m+1$ resulting class variables, the ones
in \eqref{auxlast20-term-count}; each of the $2m$ residue
matrices has at most $E_\vartheta$ possibilities.  Finally
expand each $\Psi(S)$ into its at most $R$ roots of unity.
This proves both the expression and its bound.
\proofcode{}{\rangeref{New/Determinant/AuxiliaryForms/LastPath}{L586-L995}{LastPath}}
\end{proof}

\begin{checkpointlemma}[The last-path period with its level index]
\label{auxlast20-period}
For each real terminal point $g_\infty$ there is a complex
number $a_{g_\infty}$, independent of $\vartheta$, $\Psi$
and the outer forms, such that
\begin{equation}
 \begin{gathered}
 \operatorname{gridPeriod}({\rm last},\Psi,g_\infty;y',\phi)
       =a_{g_\infty}\frac{\Xi_\vartheta(\Psi;y',\phi)}
                                    {i_m(\vartheta)},\\
 i_m(\vartheta)=[K^0_{Y_m}:\operatorname{levelY}(\vartheta,m)]
             =\operatorname{triangleGLCard}(0,\vartheta,m).
 \end{gathered}
 \label{auxlast20-period-formula}
\end{equation}
No nonvanishing assertion is made for $a_{g_\infty}$.
\end{checkpointlemma}

\begin{proof}
At a definite edge, the fixed joint highest harmonic is a
multiple of the leading-minor polynomial for its fitting
weights.  Straightening gives uniqueness of that highest
line, and the derivative identity for the Fock theta
functional identifies its matrix coefficients with the
original Schur-jet kernel.  Compact Schur orthogonality
then gives one edge scalar $\beta_{\epsilon,j}$ between
the analytic lift and the algebraic lift, divided by the
index of the lower level.  The scalar depends on the real
polynomial, weights and $j_0$, and on none of the finite
characters or data.  This is also valid if that scalar
is zero.

Write $I_{\epsilon,j}(\vartheta)=[K^0:K_{\epsilon,j}(\vartheta)]$
and $s_{\epsilon,j}=c_{\rm vac}^{R_{\epsilon,j}R_{\epsilon,j+1}}
\ne0$.  Induction along each half gives the exact identity
\[
 \operatorname{pathMap}_{\epsilon,j,S}F
 =\operatorname{ofAlg}\left(
 a_{\epsilon,j}\frac{I_{\epsilon,j}(\vartheta)}
                           {I_{\epsilon,0}(\vartheta)}
                              T_{\epsilon,j,S}F\right),
\]
where $a_{\epsilon,0}=1$ and
\[
 a_{\epsilon,j+1}
    =\frac{\beta_{\epsilon,j}a_{\epsilon,j}}
                  {s_{\epsilon,j}I_{\epsilon,j+1}(1)}.
\]
Indeed the upper index is independent of the twist, and
the preceding lower index cancels the edge denominator.
The terminal period formula in Lemma~\ref{auxlast20-pairing}
cancels $I_{0,m}$; the remaining ratio $I_{1,m}/I_{1,0}$
is also fixed.  Only $I_{0,0}(\vartheta)^{-1}$ remains.
By the Chinese remainder theorem,
\[
                    i_m(\vartheta)=\kappa I_{0,0}(\vartheta)
\]
for one fixed positive rational $\kappa$: both indices have
the same full general-linear factors at $Q_\vartheta$, and
differ only in the fixed depths \(1\) and \(e_*\) at the chosen
places.  Absorb $\kappa$ and the fixed real constants into
$a_{g_\infty}$.  The identity is termwise in $S$, so it
holds for every finite sum $\Psi$ with the same scalar.
\proofcode{}{\rangeref{New/Determinant/AuxiliaryForms/LastPath}{L996-L1150}{LastPath}}
\end{proof}

\begin{checkpointlemma}[One denominator for every last-path twist]
\label{auxlast20-denominator}
There is a positive integer $N_*$, independent of the twist,
coefficient prime and finite embedding, with
\begin{equation}
                  \log N_*\le bx^{99},
 \label{auxlast20-denominator-size}
\end{equation}
with the following pointwise property.  Fix a prime
$p\nmid q_\vartheta$ and an embedding $\iota$ above $p$.
If both outer algebraic forms have transported Weyl gauge
at most one at this $\iota$ at every finite point, then
$N_*\Xi_\vartheta(\Psi;y',\phi)$ is integral at this $\iota$.
The same integer works for all these choices and every
integral path datum, including the one obtained by all turns.
\end{checkpointlemma}

\begin{proof}
Use the positive integer
\[
 d_{\rm lift}=A_0^{2fR_*^2}(A_0d)^{H_0}.
\]
Since $q_\vartheta A_0\in\mathfrak m_\vartheta$, Fourier
inversion of a residue-matrix indicator expresses its
scaled vacuum datum as a finite combination of
Heisenberg translates.  At $p\nmid q_\vartheta$ their
translations are cleared by $A_0$, and multiplying the
coefficients by $A_0^{2fR_{\epsilon,j}R_{\epsilon,j+1}}$
makes them integral.  To see the denominator directly,
perform inversion modulo the integer $q_\vartheta A_0$.
There are $(q_\vartheta A_0)^{2fn'n}$ characters on the
matrix entries; each coefficient is that denominator's
inverse times a sum of roots of unity.  Factors of
$q_\vartheta$ are units at $p$, leaving the asserted
power of $A_0$.  Projection to the original ideal modulus
does not add a denominator.

Theorem~\ref{vac20-original-bound} supplies integrality for
the scaled vacuum used here.  Apply
Theorem~\ref{cm18-normalized-jets} with $\delta=A_0$, and
Lemma~\ref{cm18-schur-gauge} with jet multiplier one.
A Schur entry of degree $L\le H_0$ costs at most
$|\iota(A_0d)|_p^{-L}$.  Thus $d_{\rm lift}$ times
each edge kernel has transported gauge at most one
at every source and target finite point.  In particular,
after $j$ lifts, multiplying the reached vector by
$d_{\rm lift}^{j}$ makes its gauge at most one.  The
statement uses transported gauges, including determinant
weights; it is not an entrywise assertion at an arbitrary
nonintegral adelic representative.

It remains to clear the terminal line character.  The
original lattice idele has $q_1\alpha,\alpha^{-1}$ integral.
Therefore
\[
 q_\vartheta A_0q_1u_\vartheta
 = (q_\vartheta A_0t_\vartheta^{-1})
       \overline{t_\vartheta q_1\alpha}\,\alpha^{-1}
                         \in\widehat{\mathcal O}_E.
\]
Its conjugate gives the same assertion for $u_\vartheta^{-1}$.
Let $L_\tau$ be the fixed integers in
\eqref{auxlast20-branch-character}, and set
\[
                  d_{\rm pair}
            =\prod_\tau(A_0q_1)^{m|L_\tau|}.
\]
If $v',v$ have gauge one at $g$ and
$\operatorname{diag}(g,u_\vartheta^m)$, apply the inverse
of those two Weyl actions in
\eqref{auxlast20-branch-character}.  The resulting vectors
have integral coordinates, so their pairing by the integer
matrix $B$ is integral.  The inverse line character is a
product of powers of $u_\vartheta^{\pm m}$.  The displayed
integrality, with $q_\vartheta$ a unit at $p$, shows that
$d_{\rm pair}$ clears precisely this character.  Consequently
\[
                         N_*=d_{\rm pair}d_{\rm lift}^{2m}
\]
clears every term of Lemma~\ref{auxlast20-class-sum}.
Its coefficients are roots of unity, so an ordinary sum
introduces no further finite loss.

The logarithm is at most
\begin{align*}
 \log N_*\le{}&fm(H_0+20b)(e_*\log M+\log q_1)\\
 &+2m\{2fR_*^2 e_*\log M+H_0(e_*\log M+\log d)\}.
\end{align*}
Use the admissible hierarchy
$m\le2\sqrt x$, $R_*\le2x^6$, $f\le x^{13}$,
$r\le3x^5$, $q_1\le x^{12}$, $d\le x$,
$\log M\le22\log b$, and $\log b\le x^{1/100}$.
Since \(H_0=br^4\le81bx^{20}\) and \(e_*\le x^{40}\), the
first term is \(O(bx^{74})\) and the second is \(O(bx^{66})\).
Their sum is at most \(bx^{99}\) for sufficiently large \(x\).
\proofcode{}{\rangeref{New/UpperBound/Kernels/ThetaLiftGauge}{L362-L485}{ThetaLiftGauge},
\rangeref{New/Determinant/AuxiliaryForms/SpanningForms}{L68-L270}{SpanningForms}}
\end{proof}

\begin{checkpointlemma}[All conjugates of the last-path sum]
\label{auxlast20-size}
Fix $\sigma\in\operatorname{Aut}\mathbb C$.  For the empty twist,
suppose that the last-path datum has root count
$R_1=V_1^{m^2}E_1^{2m}$ and that, at every finite point,
the $\sigma$-conjugates of the two outer values have squared
Weyl norms at most $B_-$ and $B_+$ respectively.  Then
\begin{equation}
 |\sigma\Xi_1(\Psi;y',\phi)|
        \le \exp(bx^{200})\sqrt{B_-}\sqrt{B_+}.
 \label{auxlast20-size-formula}
\end{equation}
The same real constant works for every $\sigma$; no bound
on another conjugate of the two outer forms is required.
\end{checkpointlemma}

\begin{proof}
Put $G=\exp(bx^{99})$.  First, each empty-twist class
number is at most $G$.  Indeed its level contains the
principal level of $A_0$, so \eqref{short37-class-count}
gives, in rank $R\le R_*$,
\[
 \#\operatorname{Cl}(K)\le
 (1+2[6q_1d(fR)^2]^3)^{4fR^2}A_0^{2fR^2}.
\]
Its logarithm is \(O(fR_*^2(\log(2q_1d(fR_*)^2)+e_*\log M))\),
hence at most \(bx^{99}\).

Second, every indicator kernel has conjugate
operator norm at most $G$, uniformly at both finite
points.  In finite Fourier inversion of a single indicator,
the coefficient absolute sum is one under every complex
automorphism: the coefficients are roots of unity divided
by the number of characters.  Apply
Lemmas~\ref{analytic20-gaussian-jet} and
\ref{analytic20-schur-growth} with this coefficient bound,
jet multiplier one, $\ell=1$, and $u=\log\Omega^{-1}$.
For each fixed $\sigma$, test the conjugated kernel on
arbitrary target vectors and covectors of Weyl norm and
dual Weyl norm at most one, using their coefficientwise
$\sigma^{-1}$ images as $\xi$ and $y$.  Then the growth
factor $\|\sigma y\|_{{\rm Weyl},*}\|\sigma\xi\|_{\rm Weyl}$
is at most one, and target duality gives the operator bound,
as in Theorem~\ref{analytic20-one-kernel}.
Since the total row degree is at most $H_0$, the logarithm
of the resulting operator bound is at most
\[
 C(fR_*^2+1)+fR_*^2\log4
        +\tfrac12H_0(1+\log(H_0+1)+|\log\Omega|).
\]
The constant $C$ in the conjugate vacuum estimate satisfies $C\le x$.
The area and original-root calculations give
$\Omega=2\pi e^{\mathcal C_d}/\operatorname{rd}_E$,
where $|\mathcal C_d|\le x$ and
$\operatorname{rd}_E\le q_1d$.  Hence
$|\log\Omega|=O(x+\log x)$.
The displayed logarithm is \(O(x^{26}+b x^{22})\), and
therefore at most $bx^{99}$ for the chosen scales.
No conjugate of the
bare vacuum scalar was bounded separately.

Each vector reached after $m$ edges therefore has norm
at most $G^m$ times its initial norm.  The terminal
pairing costs $H_0^{H_0}$, by
\eqref{auxlast20-branch-size}.  The $2m+1$ class variables
cost at most $G^{2m+1}$.  Formula
\eqref{auxlast20-term-count} thus bounds the absolute
value by
\[
 V_1^{m^2}E_1^{4m}H_0^{H_0}G^{4m+1}
                                           \sqrt{B_-}\sqrt{B_+}.
\]
Since $|\mathcal O_E/\mathfrak b|=M^{fe_*}$, the logarithm
of the first two factors is
\[
                    fe_*\log M\,(m^2R_*+4mR_*^2).
\]
Together with $H_0\log H_0+(4m+1)bx^{99}$ this is
at most $bx^{200}$, after increasing the threshold.
Conjugation has been applied only to the finite ordinary
sum in Lemma~\ref{auxlast20-class-sum}; no automorphism
has been passed through an analytic integral.
\proofcode{}{\rangeref{New/Determinant/AuxiliaryForms/SpanningForms}{L274-L385}{SpanningForms}}
\end{proof}

\begin{checkpointproposition}[Values of the lower chain through one last-path family]
\label{auxcomplete20-duality}
There are $c_\vartheta\in\mathbb C^\times$, one last-path
datum $\Psi_\vartheta$ of root count at most $R_\vartheta$,
a surjective linear map
\[
        r:\mathcal H_m\longrightarrow
                  \mathcal F_{Y_0}(J_M),
\]
and a scalar $\beta\in\mathbb C$, such that, simultaneously
for every twist, outer form $\phi$, finite point $x$ of
$Y_m$ and vector $v$ in the opposite weight,
\begin{equation}
 v^{\mathsf t}A\bigl((c_\vartheta/c_1)
                              \mathcal L_\vartheta(r\phi)\bigr)(x)
   =\beta\,\Xi_\vartheta(\Psi_\vartheta;\delta_x(v),\phi).
 \label{auxcomplete20-value-identity}
\end{equation}
Here $A$ is the original normalized integral duality for
the weight on $Y_m$, and $\delta_x(v)$ is its opposite-weight
delta form at the original level $\operatorname{levelY}(\vartheta,m)$.
Moreover, for one fixed integer $e$,
\begin{equation}
 \left|\frac{c_\vartheta}{c_1}\right|
       =q_\vartheta^{e/2}
                 \prod_{0\le i,j<m}R_{ij}(\vartheta).
 \label{auxcomplete20-turn-modulus}
\end{equation}
The scalar $\beta$, which is never inverted without a case
split, is independent of all the displayed variables.
\end{checkpointproposition}

\begin{proof}
Theorem~\ref{auxfirst20-first-path} gives the surjective
$r$, one real point, the first-path data, and one scalar
relating its period to
$\int_{[Y_m]}y'\mathcal L_\vartheta(r\phi)$.
Use Theorem~\ref{auxturn20-path-turn} to carry that datum
forward through all $m^2$ turns, and propagate the period
proportionality backward.  Each turn multiplies
its root count by at most $V_\vartheta$, so the final
root count is $R_\vartheta$.  Its nonzero turn constants
are $c_\vartheta$; the remaining common real proportionality
constants multiply into a scalar $\beta_0$.
Lemma~\ref{auxlast20-period} gives
\begin{equation}
 i_m(\vartheta)\int_{[Y_m]}y'(g)\mathcal L_\vartheta(r\phi)(g)\,dg
       =\beta_0\,\Xi_\vartheta(\Psi_\vartheta;y',\phi)/c_\vartheta.
 \label{auxcomplete20-period-identity}
\end{equation}
All uses of proportionality have the same quantifier order:
the real constant is chosen before the twist, finite data
and outer forms.  Corollary~\ref{auxturn20-scalar-ratios} gives
\eqref{auxcomplete20-turn-modulus} after division by the
nonzero $c_1$.  In particular every $c_\vartheta$ is nonzero.

Here is the delta calculation with its dimension factor.
At the free level on the definite group, $\delta_x(v)$
is supported on the single class of $x$ and has value
$v$ there, extended by rational equivariance and level
invariance.  The initial false last-path weight is the
dual of the original $Y_m$ weight by
Lemma~\ref{auxlast20-weights}.  The normalized duality
of Lemma~\ref{auxlast20-pairing} takes its leading vector
to the opposite leading vector.  Compact Schur
orthogonality and the finite class sum therefore give
\begin{equation}
 i_m(\vartheta)\int_{[Y_m]}\delta_x(v)(g)
                      \mathcal L_\vartheta y(g)\,dg
     =\frac{v^{\mathsf t}A(\mathcal L_\vartheta y)(x)}{d_Y},
 \qquad d_Y=\dim W_{Y_m}.
 \label{auxcomplete20-delta}
\end{equation}
The class sum has one nonzero term.  There is no stabilizer
factor because the level is free.  Substitute this into
\eqref{auxcomplete20-period-identity} and set
$\beta=d_Y\beta_0/c_1$, proving
\eqref{auxcomplete20-value-identity}.

We need two bounds for the delta form. For a point
$x$ integral above $p$ and an integral coordinate vector
$v$, the delta form has gauge at most one at every finite
point.  Indeed a nonzero value is $\rho(\gamma)v$ at
$\gamma xk$, so its transported coordinate vector is
$\rho(k^{-1}x^{-1})v$, with integral factors and inverses
above $p$.  For every $x,v$ and every $\sigma$, its value
norm is at most $\|\sigma v\|_{G'}$: a nonzero value differs
by a rational unitary action, which remains unitary after
every CM embedding and permutation of the places.
Thus its squared norm is unchanged; the only other values
are zero.  This uses freeness, so no stabilizer sum occurs.
The delta's original level contains the first last-path
level, and the other outer level fixes $\phi$.  All
hypotheses of Lemmas~\ref{auxlast20-denominator} and
\ref{auxlast20-size} hold for this pair.
\proofcode{}{\rangeref{New/Determinant/AuxiliaryForms/SpanningForms}{L389-L657}{SpanningForms}}
\end{proof}

\subsection{The dual norm in the simultaneous completion argument}
\label{completion21-section}

Write $G$ and $G^\vee$ for the Weyl Gram matrices of the given and
opposite weights on $Y_m$. These are $G$ and $G'$ in
Lemma~\ref{auxlast20-pairing}. The vector $v$ in
\eqref{auxcomplete20-value-identity} belongs to the opposite weight,
so the norm in \eqref{auxcomplete20-value-size} is
$\|\sigma v\|_{G^\vee}$.

\paragraph{Bounds at a fixed embedding.}
Lemma~\ref{auxlast20-denominator} applies one valuation to a finite
sum. For $p\nmid q_\vartheta$ and an embedding $\iota$ above $p$ it
therefore suffices that the two outer forms have gauge at most one
at $\iota$ at every finite point. Similarly,
Lemma~\ref{auxlast20-size} estimates the terms of the sum after
applying a single complex automorphism $\sigma$. The integers and
real constants in these estimates are independent of the embedding.
We shall use the estimate at $\sigma$ with $v=\sigma^{-1}w$, whose
other conjugates need not be bounded.

\begin{checkpointlemma}[A single scaling at every finite and infinite embedding]
\label{completion21-common-scaling}
Let $V,V^\vee$ be complex vector spaces with fixed integral
coordinate bases and positive definite Gram matrices $G,G^\vee$.
Suppose the matrix $A:V\to (V^\vee)^*$ has integer entries and isometric
duality: for every $z\in V$ there is $w\in V^\vee$ such that
\[
 \|w\|_{G^\vee}=\|z\|_G,\qquad
             v^{\mathsf t}Az=\langle w,v\rangle_{G^\vee}
                    \quad(v\in V^\vee).
\]
Suppose also that a matrix $C$ with integer entries and a positive integer
$h$ satisfy $CA=hI$.

Let $r:U\to X$ be a surjective complex-linear map, let $\mathcal T$
be the set of evaluation points, and let
$L_\vartheta:X\to V^{\mathcal T}$ be complex-linear maps.
Let the twists form a set with distinguished element $1$, and let
$\gamma_\vartheta\ne0$, with $\gamma_1=1$, be fixed scalars.
Suppose one $\beta\in\mathbb C$ gives the identities
\[
 v^{\mathsf t}A\bigl(\gamma_\vartheta L_\vartheta(ru)(x)\bigr)
       =\beta\,\mathcal X_\vartheta(v,u;x)
       \qquad(v,u,\vartheta,x).
\]
Specify a set $\mathcal A$ of allowed pairs $(\vartheta,\iota)$;
in the application these are exactly the pairs for which the
coefficient prime of $\iota$ does not divide $q_\vartheta$.
Assume there is an integer $N>0$ with the following two properties.
For every $(\vartheta,\iota)\in\mathcal A$, every $u$ integral at
$\iota$, every integral coordinate vector $v\in V^\vee$, and every
test point $x$ integral above the coefficient prime of $\iota$,
\[
                 N\mathcal X_\vartheta(v,u;x)\in\mathcal O_\iota.
\]
For the empty twist, every $\sigma\in\operatorname{Aut}\mathbb C$,
and all $v,u,x$,
\[
 |\sigma\mathcal X_1(v,u;x)|
        \le K\,\|\sigma v\|_{G^\vee}\,\mathcal B_\sigma(u),
 \qquad K\ge0,\quad\mathcal B_\sigma(u)\ge0.
\]
Then one scalar $s\ne0$, chosen before the twists and embeddings,
has both properties
\[
 \gamma_\vartheta L_\vartheta(sru)(x)
          \in\mathcal O_\iota^{\dim V},
 \qquad
 \|\sigma L_1(sru)(x)\|_G
          \le hNK\,\mathcal B_\sigma(u).
\]
The first assertion holds for $(\vartheta,\iota)\in\mathcal A$,
$u$ integral at $\iota$, and $x$ integral above its coefficient
prime.  The second holds for every $u,x,\sigma$ under the stated
pointwise bound for $\mathcal X_1$.
For algebraic forms the finite assertion extends to all transported gauges whenever
rational equivariance and weak approximation have the properties
proved below.
Moreover, $sr$ maps every spanning set of $U$ to a spanning set of
$X$.  Thus a single spanning set satisfying the stated input
bounds gives one spanning family with all these conclusions.
\end{checkpointlemma}

\begin{proof}
Take \((s,\varepsilon)=(1,0)\) when \(\beta=0\), and
\((s,\varepsilon)=(hN/\beta,1)\) otherwise. Put
\(z_\vartheta=\gamma_\vartheta L_\vartheta(sru)(x)\). Testing the
identity with the standard basis of the opposite weight gives
\(A z_\vartheta\in h\mathcal O_\iota^{\dim V^\vee}\). Applying
\(C\) gives \(hz_\vartheta\in h\mathcal O_\iota^{\dim V}\),
which gives integrality even at primes dividing \(h\).
At infinity \(A\) has rational entries and isometric duality gives
\[
 \|\sigma z_1\|_G=
  \sup_{\|w\|_{G^\vee}\le1}|w^{\mathsf t}A\,\sigma z_1|
  \le hNK\mathcal B_\sigma(u).
\]
Indeed each \(w\) is tested with \(v=\sigma^{-1}w\) at that embedding.
Finally \(sr\) is surjective because \(s\ne0\).

The least admissible integer \(h\) in this argument is the exponent of
\(\mathbb Z^{\dim V}/A^{\mathsf t}\mathbb Z^{\dim V^\vee}\).
Indeed \(CA=hI\) has an integral solution precisely when every
\(h e_j\) belongs to the row lattice of \(A\). The given hook
number is an admissible multiple of this exponent.
\proofcode{}{\src{New/Determinant/AuxiliaryForms/SpanningForms}{463}{mem_embValRing_of_dualPairing_eq_dualHook_mul},
\src{New/Determinant/AuxiliaryForms/SpanningForms}{482}{weylNormSq_le_of_dualPairing},
\src{New/Determinant/AuxiliaryForms/SpanningForms}{667}{exists_lowerChain_integral_and_weylNormSq_le}.
Lean uses the opposite hook number to recover coordinates one at a
time. The integral left inverse proves their common bound and identifies
the least possible clearing factor for this pairing}
\end{proof}

The delta form has the opposite weight, so the test norm above is precisely
\(\|v\|_{G^\vee}\). No comparison constant between the two Gram norms enters.

\begin{checkpointlemma}[From integral points to the transported gauge]
\label{completion21-gauge}
Let $z$ be an algebraic form for the unitary group, with
weight representation $\rho$ defined over the coefficient number
field, equipped with its standard integral Weyl lattice and
coordinates.  Fix a coefficient embedding above $p$.  Suppose $z(x)$
has integral coordinates whenever $x$ is integral at all places
above $p$.  Then $z$ has integral transported gauge at every finite
point.
\end{checkpointlemma}

\begin{proof}
At each place above $p$, the Cayley map
\[
                  X\longmapsto (1-X)(1+X)^{-1}
\]
from the skew-Hermitian matrices is a rational chart onto the open
set of unitary elements without eigenvalue $-1$.  This set is
dense in the local group.  Weak approximation on the finite
dimensional coefficient vector space therefore gives a rational
unitary element $\gamma$ such that $\gamma x$ belongs to the
integral maximal compact group at all these places.  The
approximation condition is open, so it suffices to approximate
$x^{-1}$ after an arbitrarily small perturbation into the chart.

Both $\rho(\gamma x)$ and its inverse preserve the integral Weyl
lattice.  This uses integral Schur matrices and the fact that
determinants of integral invertible matrices are units; determinant
exponents may have either sign.  Rational equivariance gives
\[
 \rho(\gamma x)^{-1}z(\gamma x)
                         =\rho(x)^{-1}z(x).
\]
The left side is integral by hypothesis, proving the assertion.
The rational element $\gamma$ is used only to test this already
fixed form; it does not change the common scaling or any completion
vector.
\proofcode{, formal context}{\rangeref{New/Determinant/Twist/LongForms}{L59}{LongForms}}
\end{proof}

\begin{checkpointproposition}[A common scaling controls all lifted values]
\label{auxcomplete20-values}
There is one $s\ne0$, independent of every twist and
embedding, with the following properties.  If $\phi\in
\mathcal H_m$ is integral at an embedding above
$p\nmid q_\vartheta$, then
\[
           (c_\vartheta/c_1)\mathcal L_\vartheta(s r\phi)
\]
is integral in its transported gauge at every finite point.
If the $\sigma$-conjugates of all values of $\phi$ have
squared norm at most $B$, then all values of the empty-twist
lift satisfy
\begin{equation}
 \|\sigma\mathcal L_1(s r\phi)(x)\|_G^2
             \le e^{2bx^{201}}B.
 \label{auxcomplete20-value-size}
\end{equation}
\end{checkpointproposition}

\begin{proof}
Apply Lemma~\ref{completion21-common-scaling} to the pairing
\eqref{auxcomplete20-value-identity}, with the opposite-weight test
space of Lemma~\ref{auxlast20-pairing}. Its integral matrix satisfies
\(CA=hI\), where \(h\) is the opposite hook number. Take the integer
\(N_*\) from Lemma~\ref{auxlast20-denominator}. Write
\((s,\varepsilon)=(hN_*/\beta,1)\) if \(\beta\ne0\) and \((1,0)\)
otherwise. The identity used by the lemma is then
\begin{equation}
 v^{\mathsf t}A\zeta_\vartheta(x)=h\varepsilon N_*
     \Xi_\vartheta(\Psi_\vartheta;\delta_x(v),\phi),\qquad
 \zeta_\vartheta=(c_\vartheta/c_1)\mathcal L_\vartheta(sr\phi).
 \label{auxcomplete20-cleared-duality}
\end{equation}
The finite hypothesis holds for \(p\nmid q_\vartheta\) by
Lemma~\ref{auxlast20-denominator} on the integral delta forms.
The lemma gives integral coordinates, and
Lemma~\ref{completion21-gauge} gives the full transported gauge.
For the infinite hypothesis Lemma~\ref{auxlast20-size} and the
delta norm give \(K=e^{bx^{200}}\) and
\(\mathcal B_\sigma(\phi)=\sqrt B\). If \(H_0\) is the bound on the
number of boxes in the weight, then
\[
 hN_*K\le H_0^{H_0}
      \exp\!\bigl(b(x^{99}+x^{200})\bigr)
      \le e^{bx^{201}}.
\]
Squaring the norm conclusion of Lemma~\ref{completion21-common-scaling}
proves \eqref{auxcomplete20-value-size} for the same \(s\).
\proofcode{}{\rangeref{New/Determinant/AuxiliaryForms/SpanningForms}{L635-L735}{SpanningForms}.
The code chooses the scalar inside the proof for the last-path
period. Lemmas~\ref{completion21-common-scaling} and
\ref{completion21-gauge} isolate its linear algebra and its
passage from integral points to the adelic gauge}
\end{proof}

\begin{checkpointlemma}[Short integral forms on the outer auxiliary level]
\label{auxcomplete20-short-outer}
The outer auxiliary space \(\mathcal H_m\) is spanned by forms integral
in every transported gauge whose squared Weyl norms at every point and
every complex embedding are at most \(\exp(bx^{99})\).
\end{checkpointlemma}
\begin{proof}
Its level is free and principal in the standard integral group, so
Lemma~\ref{short37-coefficient-forms} applies with \(n=R_{1,0}\le R_*\),
\(s\le f\), \(H\le H_0\). As \(n,R_n\le C_n=6q_1d(fn)^2\), the
squared-norm bound is at most \(C_n^{6(nf+H_0)}\). The scale inequality
\(6(nf+H_0)\log C_n\le bx^{99}\) proves the claim.
\proofcode{}{\rangeref{New/UpperBound/Size/ShortColumns}{L369-L440}{ShortColumns},
\rangeref{New/Determinant/AuxiliaryForms/SpanningForms}{L738-L795}{SpanningForms}.
This specializes the same coefficient bound as for the original source}
\end{proof}

\begin{checkpointtheorem}[The auxiliary completion family]
\label{auxcomplete20-family}
There are scalars $\gamma_\vartheta\in\mathbb C^\times$,
one for every allowed $m$-fold twist, and a spanning set
$\mathcal Z\subset H=\mathrm{targetForms}$ such that
\begin{gather}
 \gamma_1=1,\qquad
 |\gamma_\vartheta|=q_\vartheta^{e/2}
            \prod_{0\le i,j<m}R_{ij}(\vartheta),
 \label{auxcomplete20-family-modulus}\\
 \gamma_\vartheta\Theta_\vartheta z\text{ is integral at every }
                  \iota\text{ above }p\nmid q_\vartheta,
                 \qquad z\in\mathcal Z,\label{auxcomplete20-family-integral}\\
 \|\Theta_1z\|_\sigma^2\le\exp(bx^{203})
       \qquad(z\in\mathcal Z,\ \sigma\in\operatorname{Aut}\mathbb C).
 \label{auxcomplete20-family-short}
\end{gather}
For every family $\vartheta=\theta_\iota$ satisfying the prescribed ratio bounds,
the same scalars satisfy the exact completion height bound
\begin{equation}
                 h((|\gamma_{\theta_\iota}|^{-2})_\iota)\le b.
 \label{auxcomplete20-family-height}
\end{equation}
All choices of forms and scalars precede the choice of a
finite embedding and of a family of twists satisfying these bounds.
\end{checkpointtheorem}

\begin{proof}
Take the integral spanning forms \(\phi\) of Lemma~\ref{auxcomplete20-short-outer}.
The restriction \(r\) is surjective, and the common scalar \(s\) in
Proposition~\ref{auxcomplete20-values} is nonzero, so the vectors \(sr\phi\)
span the original principal-level space. Put \(\gamma_\vartheta=c_\vartheta/c_1\).
The proposition gives integral twisted lifts at every allowed embedding
and bounds the squared pointwise norms of the untwisted lifts by
\(\exp(2bx^{201}+bx^{99})\le\exp(bx^{202})\).

Apply \(P_G=|G|e_0\) to this spanning set. Its image spans \(H\).
The lifts intertwine the \(G\)-action with right translations, and the
coefficient of \(g\) in \(P_G\) is the algebraic integer
\(\sum_{\pi\ {\rm selected}}\dim(\pi)\chi_\pi(g^{-1})\).
In any embedding its absolute value is at most
\(\sum_\pi\dim(\pi)^2\le|G|\). Thus the projected lifts remain integral,
and projection increases the pointwise squared norm by at most \(|G|^4\).
There are at most \(e^{x^{30}}\) untwisted classes, the Schur class norm
is bounded by the plain class sum, and \(\log|G|\le fr^2\log M\).
Consequently
\[
 \|\Theta_1 z\|_\sigma^2\le e^{x^{30}}|G|^4 e^{bx^{202}}
 \le e^{x^{99}+bx^{202}}\le e^{bx^{203}} .
\]
Corollary~\ref{auxturn20-scalar-ratios} gives the modulus and
\(h((|\gamma_{\theta_\iota}|^{-2})_\iota)\le 2m^2t C_{\rm crit}\le b\):
the factors \(q_{\theta_\iota}\) are units at the selected primes,
and squaring doubles the height bound in \eqref{eq:local-at20-27}.
\proofcode{, comparison}{The depth \(e_*\) enters the
integer \(N_*\) and the size of the last-path sum through \(M^{e_*}\).
The quotient \(c_\vartheta/c_1\) cancels the factors common to all twists.
\rangeref{New/Determinant/Twist/LongForms}{L40-L135}{LongForms},
\rangeref{New/UpperBound/Size/ArchimedeanSize}{L475-L551}{ArchimedeanSize}}
\end{proof}

\begin{checkpointcorollary}[Norms and heights of the forms completing the basis]
\label{auxcomplete20-cost}
Let \(d_0=\dim H\). The independent columns selected in
\eqref{eq:rank} can be completed to a basis of \(H\) by \(n'=d_0-n\)
members of \(\mathcal Z\). Their total logarithmic norm and height cost
is at most
\begin{equation}
                    n'(bx^{203}+b)\le d_0b.
 \label{auxcomplete20-completion-cost}
\end{equation}
\end{checkpointcorollary}

\begin{proof}
Theorem~\ref{auxcomplete20-family} gives a spanning set
\(\mathcal Z\) with the prescribed norm and height bounds at every
embedding. Adjoin independent members until the basis is complete.
By \eqref{eq:rank}, \(n'\le d_0 x^{-204}\).
The cost per column is at most \(b(x^{203}+1)\); since
\(x^{-1}+x^{-204}\le1\), this gives \eqref{auxcomplete20-completion-cost}.
\proofcode{}{\src{New/Determinant/Twist/LongForms}{59}{exists_span_isAuxiliaryForm_eq_top},
\src{New/Determinant/Twist/LongForms}{120}{mul_completion_cost_le}.
Lean uses \(n'\le4d_0/b^2\) with auxiliary depth \(b\). Here the shallower level permits the single stopping threshold in \eqref{eq:rank}}
\end{proof}

\subsection{Normalizations in the determinant comparison}
\label{audit21-section}
\paragraph{The common scalar.}\label{audit22-section}
In the third exchange the test function is
\[
 \Psi_U\!\binom{Y_1}{Y_2}
     =\chi'(\det Y_1)P_{U,\vartheta}(Y_2).
\]
The character vanishes off the units and cancels the determinant in
row translation. The right invariance of \(P_{U,\vartheta}\) gives
\(c_\vartheta=\gamma_3\gamma_{12}\) by
\eqref{gluing22-matched-data}--\eqref{eq:local-g20-46}.
The three exchanges of Theorem~\ref{gluing20-three-exchanges} involve no
division by \(c_1\). Product spanning gives injectivity of the common
map in Theorem~\ref{gluing20-common-map}, hence \(c_\vartheta\ne0\).
Only then may one use
\(C_j=|c_1|^2\operatorname{heckeValueProd}(j,1)>0\).
The contraction uses the separately proved orthogonality in
Corollary~\ref{false20-applications}.

Two local conditions enter this passage. Fourier recognition at the
bordered coefficient uses the pointwise frame stabilizer in
\eqref{fourier22-bordered-average} and \eqref{fourier22-straightening}.
The finite mass computed in Lemma~\ref{span20-sharp-convolution} is
positive because the source character \(\chi_S(\det k)\) is trivial
on the principal level. For the approximation, one fixes the base
point \(g\) before choosing a linear combination valid for every
evaluation point \(h\) (Theorem~\ref{span20-choice-approx}).

\paragraph{The embedding and its dual norm.}\label{audit23-section}
Fix \(\sigma\in\operatorname{Aut}(\mathbb C)\). The test vector in the
value pairing has the opposite norm \(G'\), and the value vector has
norm \(G\) (Lemma~\ref{completion21-common-scaling}).
The matrix-coefficient bound in Lemma~\ref{analytic20-schur-growth}
has prefactor \(\|\sigma y\|_*\|\sigma\xi\|\). Already in the trivial
representation \(y=\sqrt2-1,\ \xi=1\) gives \(|\sigma y|=1+\sqrt2\)
when \(\sigma(\sqrt2)=-\sqrt2\). To bound the conjugated vector, choose
an arbitrary unit covector \(y_0\) at that embedding and take
\(y=\sigma^{-1}y_0\) before taking its supremum.
Theorem~\ref{sharp20-tested-pairing} fixes the scalar \(c_*\) before
the prime, embedding and twist. The two embeddings in the determinant
estimate may therefore use different test forms with the same twist
and the same scalar.

\paragraph{The finite norm.}\label{audit24-section}
The integral norm is the Weyl norm after transport to a representative.
In split rank one a raw value \(1\) at \(g_w=\ell\) transports to
\(\ell^{-1}\). Lemma~\ref{completion21-gauge} uses weak approximation
to choose representatives integral at all places above \(\ell\).
A largest coordinate can then be normalized to bound an eigenvalue
of an integral endomorphism. The compact level and its inverse
preserve the lattice, as required in Lemma~\ref{short37-coefficient-forms}.
For these same admissible data, the complex kernel bounds are
Lemma~\ref{gluing20-definite-scale} and Theorem~\ref{gluing20-first-factor};
the finite denominator sum is \eqref{denom37-budget}.

\Slink{New/OneLift/LiftVolumeHeight}{L123-L167}{Integral representatives},
\Slink{Lib/Adelic/Unitary/Defs}{L391-L397}{integral level},
\Slink{New/UpperBound/Kernels/DefiniteKernelSize}{L276-L293}{the bound at one embedding}.

\clearpage
\section{The denominator operators and the product formula}\label{full:height}
The congruence operators clear the projections onto the lift eigenspaces. We compare the determinants of the twisted and untwisted Gram matrices in the completed basis and apply the product formula. This gives the lower bound used in Theorem~\ref{thm:arith}.

\label{budget5-section}

The denominator of the projection depends on the determinant
coefficient of the common polynomial and on the scalar that clears
both the projection and the section of the norm map.

Let $c$ be the chosen positive integer that clears the relevant
finite-group denominators, put $v=v_\ell(c)$, and write
$y=r^8$ for half the gap between consecutive lift weights.  Let $O$ be a sufficiently large coefficient
ring with normalized valuation
\[
           \widehat v(a)=\frac{v_O(a)}{v_O(\ell)},
       \qquad \widehat\lambda(M)=\frac{\lambda_O(M)}{v_O(\ell)}.
\]
Thus $\widehat v$ is the valuation $v_\ell$ on rational integers.
Use $q_0$ for the number of character summands, $r_0$ for the rank of
the main summand, $k$ for the number of triangle indices, and
$n_{\rm det}$ for the number of detecting group elements.
Let $n_{\rm test}$ be the auxiliary fixed detecting-set count.
The index sets are chosen before the congruence depth.

\begin{checkpointcorollary}[A valuation bound for the common coefficient]
\label{budget5-exact}
Suppose $q_0\le t$, $h\le v$, and
\begin{equation}
 \begin{split}
 s&\le yh,\\
 (k+n_{\rm test})s&\le y^{22}h,\\
 n_{\rm det}&\le2(k+n_{\rm test}).
 \end{split}
 \label{budget5-counts}
\end{equation}
Let $d$ be the top square-free coefficient at the chosen system of
the common Ribet polynomial.  Suppose its determinant construction
gives
\begin{equation}
 \begin{split}
 v_O(d)\le{}&L_T+S_T+\sum_{e<q_0}(L_e+O_e)\\
       &+q_0\bigl(T_{\rm tame}+2n_{\rm det}v_O(\ell^s)\bigr)
             +(k+1)v_O(\ell^s).
 \end{split}
 \label{budget5-raw}
\end{equation}
Here the main length is bounded by $L_T+S_T$ as in
Lemma~\ref{fit5-main-selmer-bound}, and the character cost is
$L_e+O_e$, the local crystalline colength plus the odd-class length.
Assume the following normalized arithmetic estimates:
\begin{align}
 \frac{L_T+\sum_eL_e}{v_O(\ell)}&\le r_0(4fD_\ell),
       &\frac{S_T}{v_O(\ell)}&\le{\rm sel},\label{budget5-local}\\
 O_e&\le v_O(O_*),
       &\frac{T_{\rm tame}}{v_O(\ell)}&\le2\,{\rm ram}+8fv,
       \label{budget5-odd-tame}
\end{align}
where $O_*>0$ is a common integer independent of the congruence
depth.  Then
\begin{equation}
 \widehat v(c^2d)\le {\rm sel}+2q_0\,{\rm ram}
                      +r_0(4fD_\ell)+E_\ell,
 \label{budget5-final}
\end{equation}
where one may take
\begin{equation}
 E_\ell=t\,v_\ell(O_*)+
       \bigl(8ft+2+(4t+1)y^{22}+y\bigr)v_\ell(c).
 \label{budget5-error}
\end{equation}
In particular the two powers of $c$ in
\eqref{ribet4-common-input} are included in this bound.
\end{checkpointcorollary}

\begin{proof}
Divide \eqref{budget5-raw} by $v_O(\ell)$ and use
\eqref{budget5-local}--\eqref{budget5-odd-tame}.  Since
$\widehat v(\ell^s)=s$, this gives
\begin{align*}
 \widehat v(d)\le{}&{\rm sel}+r_0(4fD_\ell)+q_0v_\ell(O_*)\\
 &+2q_0\,{\rm ram}+8fq_0v
                  +2q_0n_{\rm det}s+(k+1)s.
\end{align*}
The last two terms satisfy
\begin{align*}
 2q_0n_{\rm det}s+(k+1)s
 &\le(4t+1)(k+n_{\rm test})s+s\\
 &\le\bigl((4t+1)y^{22}+y\bigr)h\\
 &\le\bigl((4t+1)y^{22}+y\bigr)v.
\end{align*}
Also $q_0v_\ell(O_*)\le tv_\ell(O_*)$ and
$8fq_0v\le8ftv$.  Finally
$\widehat v(c^2d)=2v+\widehat v(d)$.  Substitution gives exactly
\eqref{budget5-final} and \eqref{budget5-error}.
\proofcode{, formal context}{\rangeref{New/Congruences/FirstOrder/RibetElement}{L1}{RibetElement},
\rangeref{New/Determinant/Twist/LongForms}{L214}{LongForms}}
\end{proof}

Equation~\eqref{budget5-raw} is the bound in
Theorem~\ref{ribet5-common-polynomial} and
\eqref{ribet5-exact-raw-bound}, with the main block, character blocks, old-inertia factors,
and separation scalar \(C=\ell^s\), \(s\le yh\), kept distinct.  The valuation
conversion is the ordinary proof of
\Slink{New/Congruences/FirstOrder/RibetElement}{L116}
{\texttt{ellVal\_\allowbreak add\_\allowbreak le\_\allowbreak of\_\allowbreak addVal\_\allowbreak le}}.
Its conclusion supplies the numerical part of
\eqref{ribet4-common-input}; there is no new denominator factor at
the later coefficient-extraction step.

Theorem~\ref{inertia8-tame-relations} now constructs the common
old-inertia polynomials and proves the tame inequality in
\eqref{budget5-odd-tame}, under its explicit hypotheses on the
inertia representations and the bound for the auxiliary twist.
Corollary~\ref{local8-global-comparison} proves the structural
crystalline colength comparison, and
Theorem~\ref{budget8-aggregate} gives exactly the first inequality
of \eqref{budget5-local} from the one-place estimates
\eqref{budget8-one-place-input}.  Lemma~\ref{budget8-floor-budget}
also supplies the numerical conversion of the crystalline floor
losses.  Theorem~\ref{assembly13-local-budgets} and
Corollary~\ref{assembly13-summed-local} supply the local
estimates for the constructed data from the specified rational
representations and their local compatibilities.
Theorem~\ref{selmer13-datum} reconstructs the Selmer
estimate from the type, scalar and conjugate-duality properties.
Theorems~\ref{assembly15-main-selmer}, \ref{rankone16-selmer}
and \ref{assembly16-ambient-family} supply these representation
inputs for the data.  The argument uses them together
with the prime-triangle count \eqref{budget5-counts}.

We take \(O_*=\mathcal X\) in \eqref{odd6-global-integer}.
Theorem~\ref{odd6-uniform-bound} proves the required length estimate
at every depth and coefficient prime.
The estimate for the tame period module in
Theorem~\ref{cryst8-tame-descent} accounts for the polynomial-degree
loss. Corollary~\ref{close10-tame-exponent} applies the tame period
estimate in an integral frame. When few jumps lie below the threshold,
Theorem~\ref{windows11-defect} and Corollary~\ref{loss11-one-place}
bound the loss at one place. Theorems~\ref{cuts12-sparse}
and~\ref{cuts12-any-pattern} treat the remaining cases, with the
numerical bound of Corollary~\ref{loss12-one-place}.
Theorem~\ref{assembly13-local-budgets} combines the weight and
field estimates. Corollary~\ref{assembly16-local-allowance} applies
them to the family of representations.

\subsection{The Ribet polynomial and the projection onto the lift image}
\label{ribet4-section}

We extract a coefficient of the common Ribet polynomial and use it
to clear the orthogonal projection onto a lift eigenspace.

\paragraph{An integral indicator of a residual system.}
Let $K$ be an algebraically closed valued field of characteristic zero,
let $\mathcal O$ be its valuation ring, and let $\mathfrak m$ be the
maximal ideal.  In the application $K=\overline{\mathbb Q}_\ell$ and
$v(\ell)=1$.  Let $X$ be a finite set, and let
$\mathbb T\subseteq\mathcal O^X$ be an $\mathcal O$-subalgebra.
We regard its elements as scalar operators on the summands of a finite
direct sum indexed by $X$.

\begin{checkpointlemma}[Integral residual indicator]
\label{ribet4-residual-indicator}
Fix $x_0\in X$ and any family $t_\lambda\in\mathbb T$.  Put
\[
 C=\{x\in X:t_\lambda(x)-t_\lambda(x_0)\in\mathfrak m
                  \text{ for every }\lambda\}.
\]
Then the indicator $A=\mathbf1_C$ belongs to $\mathbb T$.
In particular $A^2=A$ and $A(x_0)=1$.
\end{checkpointlemma}

\begin{proof}
For each \(y\notin C\) choose \(t_y\) from the family with
\(t_y(x_0)-t_y(y)\in\mathcal O^\times\). Put
\(q=\prod_{y\notin C}(t_y-t_y(y))\in\mathbb T\).
It vanishes outside \(C\). For \(c\in C\) each factor has the same
nonzero residue at \(c\) as at \(x_0\), so \(q(c)\) is a unit. Thus
\[
                 1-\prod_{c\in C}\bigl(1-q/q(c)\bigr)
\]
belongs to \(\mathbb T\), equals \(1\) on \(C\), and equals \(0\)
elsewhere. The empty product convention covers \(C=X\).
\proofcode{}{\rangeref{New/Congruences/FirstOrder/TiedTraces}{L343-L390}{TiedTraces}.
The code constructs the same two products from the characteristic
coefficients of the normalized Galois representations and proves that
the denominators are units in the coefficient ring}
\end{proof}

For the Hecke algebra, the $t_\lambda$ are the coefficients of the
characteristic polynomials of the normalised Galois representations
at all Galois elements.  Their membership in the existing integral
Hecke algebra is Theorem~\ref{hecke14-global-coefficients}, from
the finite integral lattice and rational Frobenius attachment.
Corollary~\ref{hecke14-congruence-tests} applies the present proof
over the finite coefficient ring and obtains the integral residual
indicator.  No division by a congruence between two such systems occurs.
This is the algebra needed for
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/AuxiliaryPrimeTie.lean}
{\texttt{exists\_\allowbreak diagOp\_\allowbreak mem\_\allowbreak ellIntegralForms}}.

\paragraph{Separating the weak lifts at the base level.}
Let $X_0\subseteq X$ be the systems that occur at the base level.
For a family of representations $N_x:G\to\mathrm{GL}_n(K)$, put
\[
 \beta_g(x)=\det(1-N_x(g)).
\]
Assume $\beta_g\in\mathbb T$.  A system is a \emph{weak lift} if
$\beta_g(x)=0$ for every $g\in G$; denote the set of weak lifts by
$W$.  For each $x\in X_0\setminus W$, choose $g_x$ with
$a_x=\beta_{g_x}(x)\ne0$.  Then
\begin{equation}
 \Delta=\prod_{x\in X_0\setminus W}(a_x-\beta_{g_x})\in\mathbb T,
 \qquad
 n_0=\prod_{x\in X_0\setminus W}a_x\in\mathcal O\setminus\{0\}
 \label{ribet4-separator}
\end{equation}
satisfy
\[
 \Delta|_W=n_0,
 \qquad
 \Delta|_{X_0\setminus W}=0.
\]
The empty products are $1$.  This construction makes no assertion
that $\Delta$ kills every nonweak system at the deeper level.
Expanding the product, or telescoping one factor at a time, shows that
$\Delta-n_0$ belongs to the ideal generated by the $\beta_{g_x}$.
Consequently, if $f\in\mathbb T[\alpha_j:j\in J]$ and an ideal
$\mathfrak a$ satisfies $\beta_gf\in\mathfrak a$ for every $g$, then
\begin{equation}
             (\Delta-n_0)f\in\mathfrak a.
 \label{ribet4-separator-ideal}
\end{equation}
This proves the separating-polynomial step in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean}
{\texttt{exists\_\allowbreak prod\_\allowbreak sub\_\allowbreak det\_\allowbreak one\_\allowbreak sub\_\allowbreak eq\_\allowbreak zero}}.

\paragraph{The norm bound for the deformation.}
Let $V$ be a finite-dimensional $K$-space, $L\subset V$ a full
$\mathcal O$-lattice, and
$\mathcal E=\{T\in\operatorname{End}_K(V):T(L)\subseteq L\}$.
Let the commutative algebra $\mathbb T$ act on $V$ through
$\mathcal E$.  Fix a base-level subspace $V_0$, an operator
$N\in\mathcal E$ commuting with $\mathbb T$, and a nonzero scalar
$c\in\mathcal O$.  Suppose there is $\Psi\in\mathcal E$ with
\begin{equation}
                    N\Psi z=cz\qquad(z\in V_0).
 \label{ribet4-norm-section}
\end{equation}
For the automorphic application $N$ is the finite-group norm at the
auxiliary level and $c$ is the common multiple of the stabiliser orders.
The following finite-orbit argument supplies this norm section from
the stated stabiliser divisibility.

\begin{checkpointlemma}[Norm section with stabilisers]
\label{ribet4-norm-stabilizers}
Suppose a finite group $\Gamma$ permutes a family of fibres and acts
integrally on their sections.  Suppose the order of every point
stabiliser divides the positive integer $c$.  Assume that multiplication
by an integer-valued function on the base preserves the space of
sections under consideration and its integral lattice.  Then there
is an integral operator $\Psi$ with
\[
          \sum_{g\in\Gamma}g^{-1}\Psi g=c\,\mathrm{id}.
\]
In particular, if $N=\sum_{g\in\Gamma}g$, then
$N\Psi z=cz$ on the invariant sections.
\end{checkpointlemma}

\begin{proof}
Choose one point $x$ in each orbit.  Let $\Psi$ multiply the fibre
at that point by $c/|\Gamma_x|$, and multiply the other fibres by
zero.  The coefficients are integers, so $\Psi$ is integral.
At any point of this orbit, exactly $|\Gamma_x|$ conjugates
$g^{-1}\Psi g$ contribute the scalar $c/|\Gamma_x|$; the action
inside a fibre cancels because this is a scalar operator.  Their
sum is $c$ on each fibre.  If $z$ is invariant, apply the identity
to $z$ and replace $g z$ by $z$; summing $g^{-1}\Psi z$ is $N\Psi z$.
\proofcode{}{For automorphic forms at auxiliary level, the orbit weights
give \src{Lib/GaloisRep/TaylorWiles}{778}{exists_higman_operator}.
The proof above uses only the divisibility of the orbit stabilizer
orders and preservation of the integral sections by these weights}
\end{proof}

At principal auxiliary level, take the finite group to be the product
of the residue-field general linear groups.  Its orbit stabilisers
are images of the finite class-automorphism groups at maximal level:
for a double coset represented by $g$, the stabiliser is the image
of $\Gamma_{\mathrm{rat}}\cap gKg^{-1}$ in the level quotient.
Their orders divide $c$.  The integer weights can be taken invariant
under the kernel of reduction, including the compact subgroups at
the places prescribing the type.  Multiplication by these weights therefore
preserves that type, principal auxiliary level, and the integral
values of the forms.  The lemma proves
\eqref{ribet4-norm-section} for the base-level vectors, which are
fixed by the finite residue group.  This is the orbit-weight proof
of the norm section, with a single factor $c$.

Let $J$ be a finite set with $m=|J|$, and write
$\alpha_S=\prod_{j\in S}\alpha_j$ and $F_S=[\alpha_S]F$.
Let $A,\Delta\in\mathbb T$, let $n_0\ne0$ be integral, and set
\[
                  \delta=c^2A\Delta,\qquad n_1=c^2n_0.
\]
Let $a\in\mathcal O\setminus\{0\}$ be divisible by $n_1^{m+1}$.
The deformed-norm assertion needed here is the existence of
$N_S,Y_S\in\mathcal E$, for $S\subseteq J$, such that
\begin{align}
 N_\varnothing&=N,
 & [N_S,T]&=0\quad(T\in\mathbb T),
 \label{ribet4-family-commute}\\
 \sum_{S\subseteq J}N_{J\setminus S}F_S
       &\equiv0\pmod{a\mathcal E}\quad(F\in\mathfrak a),
 \label{ribet4-family-tie}\\
 \delta^mN_S&\equiv Y_SN\pmod{a\mathcal E},
 &Y_\varnothing&=\delta^m.
 \label{ribet4-family-factor}
\end{align}
Only coefficients of square-free monomials are read; $F$ itself need
not be multilinear.  In the source the local first-order operators
give $\sum_S N_S\alpha_S$ as a product of factors
$N_j+\alpha_j\partial_j$.  The auxiliary-level theorem establishes
\eqref{ribet4-family-commute}--\eqref{ribet4-family-factor} with
\[
 a=\ell^\nu,\qquad (n_0c^2)^{m+1}\mid\ell^\nu.
\]
The divisibility is in $\mathcal O$; $a$ is consequently integral.
The family identities follow from the following one-place relations;
Theorem~\ref{first5-local-operator} constructs the local operators
satisfying those relations.

\begin{checkpointlemma}[Assembling the deformed norms]
\label{ribet4-family-from-oneplace}
Let $\Gamma=\prod_{j\in J}\Gamma_j$ act through integral operators.
Write $N_j=\sum_{g\in\Gamma_j}g$ and $N=\prod_jN_j$.
Suppose the operators supported at distinct factors commute, and
$\mathbb T$ commutes with every such local operator.  Let
$\partial_j$ be integral local operators.  Let $\mathfrak a$ be
generated by elements $\lambda t$ with $\lambda\in a\mathcal O$,
and by $t_{j,g}-\alpha_jr_{j,g}$, where all $t,r$ belong to
$\mathbb T$.  Assume, with congruences modulo $a\mathcal E$,
\begin{equation}
 \begin{gathered}
 N_jt_{j,g}=0,\qquad
 \partial_jt_{j,g}\equiv N_jr_{j,g},\\
 \text{for every }h\in\Gamma_j\text{ there is }Z_{j,h}\in\mathcal E
 \text{ with }\quad
 c\partial_j(h-1)\equiv N_jZ_{j,h},\qquad
 \delta'NZ_{j,h}\equiv0,
 \end{gathered}
 \label{ribet4-oneplace-relations}
\end{equation}
where $\delta'=A\Delta$ and $\delta=c^2\delta'$.
Suppose also that an integral $\Psi$ satisfies
$\sum_{h\in\Gamma}h^{-1}\Psi h=c\,\mathrm{id}$.
Then \eqref{ribet4-family-commute}--\eqref{ribet4-family-factor}
hold with
\[
          N_S=\prod_{j\in S}\partial_j
                       \prod_{j\notin S}N_j.
\]
\end{checkpointlemma}

\begin{proof}
The local factors at different places commute. Thus \(N_\varnothing=N\)
and each \(N_S\) commutes with \(\mathbb T\). Work modulo \(a\mathcal E\)
and adjoin central variables with \(\alpha_j^2=0\). Then
\[
 D=\prod_{j\in J}(N_j+\alpha_j\partial_j)=\sum_{S\subseteq J}N_S\alpha_S .
\]
For the generator \(t-\alpha_j r\), the \(j\)-th factor gives
\(N_jt+\alpha_j(\partial_jt-N_jr)=0\) by \eqref{ribet4-oneplace-relations}.
The other generators are multiples of \(a\). Since \(D\) commutes
with the Hecke coefficients, \(DF=0\) for every \(F\in\mathfrak a\).
Its \(\alpha_J\)-coefficient is \eqref{ribet4-family-tie}.

We prove \(\delta^kN_S=YN\) modulo \(a\mathcal E\) by induction on
\(k=|S|\). For \(S=\varnothing\) take \(Y=1\). For \(k>0\), put
\(U=c\delta'\delta^{k-1}N_S\). If \(h\in\Gamma_j\) and \(j\notin S\),
the factor \(N_j\) gives \(U(h-1)=0\). If \(j\in S\), the local
relation and the induction hypothesis give
\[
 U(h-1)=
 \bigl(\delta^{k-1}N_{S\setminus\{j\}}\bigr)\delta'Z_{j,h}
 =Y' N\delta'Z_{j,h}=Y'\delta'NZ_{j,h}=0.
\]
Here \(\delta'\) commutes with the local factors and with \(\delta\).
Since the \(\Gamma_j\) generate \(\Gamma\), \(Uh=U\) for every \(h\).
Consequently
\[
 \delta^kN_S=cU=\sum_{h\in\Gamma}Uh^{-1}\Psi h=U\Psi N.
\]
Multiplication by \(\delta^{m-k}\) gives \eqref{ribet4-family-factor}.
Lift the resulting coefficients from \(\mathcal E/a\mathcal E\) to
\(\mathcal E\), taking \(Y_\varnothing=\delta^m\).
\proofcode{}{\src{New/Congruences/FirstOrder/OnePrime}{311}{exists_map_pow_mul_family_eq_mul_norm}
proves the product factorization. Here the ideal relation is the
top coefficient of a product in the ring with \(\alpha_j^2=0\)}
\end{proof}

In the automorphic application $t_{j,g}$ is the trace of
$(N_x(\tau_j)-1)N_x(g)$ and $r_{j,g}$ is the trace of
$(N_x(\phi_j)-1)H_j(N_x(\phi_j))N_x(g)$.
To apply Theorem~\ref{first5-local-operator} at \(j\), take
\(\delta'=A\Delta\). On the base-level systems \(X_0\),
Lemma~\ref{ribet4-residual-indicator} gives \(A(x)=1\) precisely for
the residual class \(C\) of \(x_0\); \eqref{ribet4-separator} gives
\(\Delta(x)=n_0\ne0\) on the weak systems \(W\) and zero on the
others. Thus
\[
 \{x\in X_0:(A\Delta)(x)\ne0\}=X_0\cap C\cap W
                              =\mathcal X_{\rm near}.
\]
The polynomial \(H_j\) of \eqref{triangle5-common-factor} supplies
the required factorization on this set. Systems occurring only at
auxiliary level contribute zero to \(NB(1)\) by full-norm invariance.
The one-place theorem therefore gives \eqref{ribet4-oneplace-relations}
with modulus \(\ell^\nu\), and Lemma~\ref{ribet4-family-from-oneplace}
assembles the local operators.
\leanref{\rangeref{New/Congruences/FirstOrder/DenominatorBound}{L611-L618}{root chains on weak congruent base systems}
and \rangeref{New/Congruences/FirstOrder/AuxiliaryPrimeTie}{L709-L712}{application to the product of the two Hecke operators}}

\begin{checkpointlemma}[Extracting the top coefficient]
\label{ribet4-top-integrality}
Assume \eqref{ribet4-norm-section}--\eqref{ribet4-family-factor}.
Let $f\in\mathbb T[\alpha_j:j\in J]$ satisfy
$(\Delta-n_0)f\in\mathfrak a$.  Suppose $l,y\in V_0$ and
$d\in\mathcal O$ satisfy
\[
 dl\in L,\qquad
 A\Delta l=n_0Ay,\qquad \Delta y=n_0y,\qquad
 f_Sy=0\quad(S\subsetneq J).
\]
Then
\begin{equation}
                         dcA^{m+1}f_Jy\in L.
 \label{ribet4-top-conclusion}
\end{equation}
\end{checkpointlemma}

\begin{proof}
Set \(G=\sum_{S\subseteq J}N_{J\setminus S}f_S\) and \(u=\Psi(dl)\in L\),
so \(Nu=dcl\) by \eqref{ribet4-norm-section}. Applied to
\((\Delta-n_0)f\), \eqref{ribet4-family-tie} gives
\((\Delta-n_0)G\in a\mathcal E\). Since
\(\delta-n_1 A=c^2 A(\Delta-n_0)\) and \(\delta\) commutes with \(A\),
the difference of powers gives \(\delta^{m+1}G\equiv n_1^{m+1}A^{m+1}G\)
modulo \(a\mathcal E\). Apply \eqref{ribet4-family-factor} to each term
of \(\delta^{m+1}G\) and evaluate at \(u\):
\begin{equation}
 n_1^{m+1}A^{m+1}Gu\equiv
 \sum_{S\subseteq J}Y_{J\setminus S}N\delta f_Su\pmod{aL}.
 \label{ribet4-cancel-identity}
\end{equation}
As \(N\) commutes with \(\mathbb T\) and \(A\Delta l=n_0Ay\), we have
\(N\delta f_Su=dc\,n_1 A f_Sy\). Only \(S=J\) contributes.
Here \(Y_\varnothing=\delta^m\) and \(\delta y=n_1Ay\), so the right
side equals \(n_1^{m+1}dcA^{m+1}f_Jy\). Since \(n_1\ne0\) and
\(a/n_1^{m+1}\in\mathcal O\), division in \(V\) gives
\[
 dcA^{m+1}f_Jy\in A^{m+1}Gu+(a/n_1^{m+1})L\subseteq L .
\]
\proofcode{}{\src{New/Congruences/FirstOrder/AuxiliaryPrimeTie}{449}{smul_top_coeff_mem_ellIntegralForms}
gives the automorphic specialization. Here evaluating on \(\Psi(dl)\)
keeps the error in \(aL\) until the final division}
\end{proof}

\paragraph{Reduction of the Ribet polynomial over the Hecke algebra.}
There is no additional gluing assumption in passing from polynomial
families to a polynomial with Hecke coefficients.  The map
\[
 \mathbb T[\alpha_j:j\in J]\longrightarrow
                    \prod_{x\in X}K[\alpha_j:j\in J]
\]
given by coefficientwise evaluation is injective: each coefficient
is a function on $X$, and a function zero at every $x$ is zero.
Take as the coefficient algebra the image of this map, and as the
trace module the image of $\mathfrak a$.  A common Ribet element in
that algebra has a unique preimage $f$.  Its multiplier relation,
the vanishing of its proper square-free coefficients on a specified
set of lifts, and its top-coefficient value all pass to $f$ by
injectivity.  The common-polynomial conditions used by the
projection theorem below are exactly
\begin{equation}
 \begin{gathered}
 \beta_gf\in\mathfrak a\quad(g\in G),\qquad
 f_S(x)=0\quad(x\in X_{\mathrm{lift}},\ S\subsetneq J),\\
 v\bigl(c^2 f_J(x_0)\bigr)\le B,
       \qquad x_0\in X_{\mathrm{lift}}\subseteq W.
 \end{gathered}
 \label{ribet4-common-input}
\end{equation}
The bound already includes the two powers of $c$.
The trace ideal in the source is generated by the functions
$\ell^\nu\operatorname{tr}(N_x(g))$ and by
\[
 x\longmapsto\operatorname{tr}\!\left(
 \bigl(N_x(\tau_j)-1
       -\alpha_j(N_x(\phi_j)-1)H_j(N_x(\phi_j))\bigr)N_x(g)
                                      \right),
 \qquad H_j(1)=1.
\]
Their membership in $\mathbb T[\alpha]$ uses the integral
Hecke--Galois trace compatibility.  Theorem~\ref{ribet5-common-polynomial}
constructs this common polynomial, and Corollary~\ref{budget5-exact}
proves its valuation bound from the stated crystalline, odd-class,
tame, and prime-triangle estimates.  Together with the coefficientwise
passage just proved, these reconstruct the corresponding algebra in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/RibetElement.lean}
{\texttt{ribet\_\allowbreak columns}}.

\paragraph{Orthogonal projection onto the lift image.}
The two identities in Lemma~\ref{ribet4-top-integrality} concern
orthogonal projections for the Hermitian inner product on automorphic
forms. For integrality we use the fixed isomorphism
$\iota:\mathbb C\simeq\overline{\mathbb Q}_\ell$.

\begin{checkpointlemma}[Agreement on the weak systems]
\label{ribet4-false-projection}
Let $V_0$ be a finite-dimensional Hermitian space, with an orthogonal
decomposition into joint eigenspaces for a commuting family of normal
Hecke operators.  Let $Z\subseteq V_0$ be stable under these operators,
and let $P_Z$ be its orthogonal projection.  Let $Q$ be an orthogonal
type projection commuting with the Hecke operators and preserving $Z$.
Suppose one Hecke operator $T$ kills all the weak joint eigenspaces
inside $\operatorname{im}Q$.  If $v$ is orthogonal to
\[
              \operatorname{im}Q\cap Z^\perp\cap\ker T,
\]
then $Qv$ and $QP_Zv$ have identical components at every weak system.
\end{checkpointlemma}

\begin{proof}
Let \(W\) be the sum of the weak joint eigenspaces and \(P_W\) its orthogonal projection. Each joint
spectral projector is a polynomial in the commuting normal Hecke
operators by finite interpolation. Therefore \(P_W\) preserves \(Z\)
and commutes with \(Q\). As \(P_W\) and \(Q\) are self-adjoint and
preserve \(Z\), they commute with \(P_Z\). Their product
\(P_WQ(1-P_Z)\) is the orthogonal projection onto
\(W\cap\operatorname{im}Q\cap Z^\perp\), which lies in
\(\operatorname{im}Q\cap Z^\perp\cap\ker T\).
The hypothesis puts \(v\) in its kernel.
\proofcode{}{\rangeref{New/Congruences/FirstOrder/DenominatorBound}{L692-L737}{DenominatorBound}.
The code decomposes the Hecke-invariant intersection into isotypic
components and applies orthogonality there. The commuting product
projects directly onto the sum of the weak components in that intersection}
\end{proof}

In the application $\operatorname{im}Q$ lies in the specified
group-algebra image, so the displayed intersection consists of
false lifts at the chosen place.  Orthogonality to the false lifts
therefore gives the hypothesis of the lemma.  For every weak base-level system the spherical Hecke polynomial
contains the full string of roots by \eqref{triangle5-complex-chain}.
Its reversed polynomial therefore vanishes at the lift root, as required
for the false-lift projection. The source passage is
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean}
{\texttt{typeProjection\_\allowbreak sub\_\allowbreak starProjection\_\allowbreak mem}}.

The denominator of $Q$ has an elementary finite-group explanation.
For a finite group $\Gamma$ acting integrally and unitarily, the
projection of type $\chi$ is
\[
 Q=\frac{\chi(1)}{|\Gamma|}
                  \sum_{g\in\Gamma}\chi(g^{-1})\,g.
\]
Schur orthogonality makes this the orthogonal projection onto the
$\chi$-isotypic subspace.  Character values are sums of roots of
unity and hence integral at every finite place.  Consequently
$cQ$ preserves the lattice whenever $|\Gamma|$ divides the integer
$c$.  The same argument applies to the product of the finite groups
at the chosen places.  Thus one may take $c$ to be the product of their orders
($\texttt{chosenGroupOrder}$ in Lean).
The lift generators in the source lie in the ranges of the finite-group
type idempotents.  For a fixed type projector $Q$, the type-idempotent
relations make $Q$ fix or kill each such generator.  This is the content
of \texttt{IsLiftGenerator.typeProjection\_\allowbreak eq\_\allowbreak zero\_\allowbreak or\_\allowbreak mem\_\allowbreak range};
it supplies the common diagonal basis used below without requiring
one-dimensional Hecke eigenspaces.

\begin{checkpointtheorem}[Clearing one eigenline with the constructed operators]
\label{ribet4-eigenline-reduction}
Use the finite spectral setup above, and embed the base-level space
in the auxiliary-level space.  Suppose $Z$ is supported on
$X_{\mathrm{lift}}\subseteq W$, $QZ\subseteq Z$, $cQ$ preserves
the integral lattice, and the false-lift hypothesis of
Lemma~\ref{ribet4-false-projection} holds for the tested vectors.
Let $v_0\ne0$ belong to the system $x_0\in X_{\mathrm{lift}}$ and
satisfy $Qv_0=v_0$.

Assume the common Ribet polynomial
\eqref{ribet4-common-input}, the norm section
\eqref{ribet4-norm-section}, and the deformed-norm identities
\eqref{ribet4-family-commute}--\eqref{ribet4-family-factor} for
$A$ of Lemma~\ref{ribet4-residual-indicator} and $\Delta$ of
\eqref{ribet4-separator}.  Then the operator
\begin{equation}
                    G=c^2A f_J Q
 \label{ribet4-eigenline-operator}
\end{equation}
has the following properties:
\begin{enumerate}
 \item $Gv_0=\mu_0v_0$, with $v(\iota(\mu_0))\le B$.
 \item For every integral tested vector $v$ orthogonal to the false
       lifts, $G(P_Zv)$ is integral.
 \item On every joint eigenvector fixed or killed by $Q$, $G$ acts
       by a scalar.  In particular it is diagonal on a basis of
       lift generators with this type property.
\end{enumerate}
\end{checkpointtheorem}

\begin{proof}
Read the operators over $K$ using $\iota$, and put
$l=Qv$ and $y=QP_Zv$.  Both are at the base level, and $cl$ is
integral.  The vector $y$ is supported on $X_{\mathrm{lift}}$.
Hence $\Delta y=n_0y$ and $f_Sy=0$ for every proper $S\subset J$.
Lemma~\ref{ribet4-false-projection} says that $l-y$ has zero weak
components.  Equation \eqref{ribet4-separator} kills its remaining
base-level components, so $\Delta l=\Delta y=n_0y$.  In particular
$A\Delta l=n_0Ay$.

By \eqref{ribet4-separator-ideal}, $(\Delta-n_0)f\in\mathfrak a$.
Apply Lemma~\ref{ribet4-top-integrality} with $d=c$.  It proves
$c^2A^{m+1}f_JQP_Zv\in L$.  Since $A^2=A$, this is precisely
$G(P_Zv)\in L$.  At $v_0$, the type projection and the residual
indicator both equal the identity, so
$\iota(\mu_0)=c^2f_J(x_0)$ and the valuation bound is
\eqref{ribet4-common-input}.  Scalar action on the other specified
joint eigenvectors follows directly from \eqref{ribet4-eigenline-operator}.
\proofcode{}{For the lift projection and its integral lattice,
\src{New/Congruences/FirstOrder/DenominatorBound}{1030}{exists_linearMap_eq_smul_mem_integralForms}
constructs the operator with the eigenvalue and integrality bounds
proved here from the common Ribet polynomial}
\end{proof}

\paragraph{The cyclotomic generator and the auxiliary levels.}
\label{budget5-triangle-choice}
Take \(c\) as in \eqref{inertia8-group-order-definition}. In
\eqref{triangle5-parameters} the cyclotomic modulus is \(N=q_1d\):
\(E\subseteq\mathbb Q(\mu_N)\). The scale bounds in the proof of
Lemma~\ref{auxperiod20-scales} give \(N\le x^{13}\),
\(x^5\le r\le3x^5\) and \(x\ge10^{100}\). Hence
\(N+t\le x^{13}+15x^5<x^{40}\le y=r^8\), since \(t=5r\).

Fix \(\ell\). The image \(\chi_\ell(G_E)\) is procyclic: for odd \(\ell\)
it is a closed subgroup of the procyclic group \(\mathbb Z_\ell^\times\),
and at \(2\) it lies in \(1+4\mathbb Z_2\) since \(i\in E\).
Choose \(a\in G_E\) such that \(u=\chi_\ell(a^{-1})\) generates this
image topologically. For every \(j>0\) and \(z\in\chi_\ell(G_E)\),
\(u^j-1\) divides \(z^j-1\) in \(\mathbb Z_\ell\): this holds for
powers of \(u\), and the ideal \((u^j-1)\) is closed.

Choose an old level prime \(p_i\ne\ell\). It splits completely in
\(E\) by Lemma~\ref{tame13-split-level} since
\(p_i\equiv1\bmod q_2^2\) and \(N\mid q_2^2\).
Arithmetic Frobenius there has cyclotomic value \(p_i\). Also
\(\mathbb Q(\sqrt{-1})\subseteq E\), so \(4\mid p_i-1\mid p_i^t-1\). With
\(t\le rt\), Lemma~\ref{inertia8-group-order} gives in \(\mathbb Z_\ell\)
\[
 4\prod_{j=1}^{t-1}(1-u^j)\ \mid\
 \prod_{j=1}^{t}(p_i^j-1)\ \mid\ c .
\]
Thus the triangle exponent \(b\) in Theorem~\ref{triangle5-uniform-triangle}
satisfies \(b\le v_\ell(c)\), including at \(\ell=2\).
For \(\ell\le y^2\) take \(h=v_\ell(c)\). For \(\ell>y^2\) take \(h=0\):
here \(\ell>N+t\), so multiplicativity of the cyclotomic degree gives
linear disjointness of \(\mathbb Q(\mu_N)\) and \(\mathbb Q(\mu_\ell)\).
Hence \(u\bmod\ell\) generates \(\mathbb F_\ell^\times\);
all \(u^j-1\), \(0<j<t<\ell-1\), and \(4\) are units, so \(b=0\).
In both cases \(b\le h\le v_\ell(c)\), and every \(u^j-1\), \(0<j<t\),
divides \(\ell^h\), as required by \eqref{triangle5-parameters}.

Let \(s\) be the detecting set of Lemma~\ref{triangle5-detector}.
In \eqref{budget5-raw} the separation exponent is \(b\), the number
of indices is \(k=(t-1)|s|\) by \eqref{triangle5-index}, and
\(n_{\rm test}=|s|+1\). At \(\ell\le y^2\) we have \(|s|\le6y^3\);
at all other primes \(b=0\). Since \(n_{\rm det}\le2(k+n_{\rm test})\)
and \(k+1\le k+n_{\rm test}\), the triangle contribution satisfies
\[
 (2q_0n_{\rm det}+k+1)b\le(4t+1)(t|s|+1)b
                \le(4t+1)(6ty^3+1)v_\ell(c).
\]
Substitution in the proof of Corollary~\ref{budget5-exact} gives
\eqref{budget5-final} with the smaller error
\begin{equation}
 E_\ell=t\,v_\ell(O_*)+
       \bigl(8ft+2+(4t+1)(6ty^3+1)\bigr)v_\ell(c).
 \label{budget5-specialized-error}
\end{equation}
For the original rank-one main pair the term \(8ft\,v_\ell(c)\) may be
omitted. Indeed \eqref{assembly16-isRepOfType} gives the whole ambient
family the same old inertial type away from \(\ell\), with nontrivial
eigenvalue given by \eqref{rankone16-scaled-label} or its conjugate
inverse. Its order has nontrivial prime-to-\(\ell\) part by
Theorem~\ref{rankone16-selmer}. Thus each old factor in
\eqref{inertia8-cost-bound} is a unit, and only the auxiliary twist
remains in \(T_{\rm tame}\).
\leanref{\src{New/Congruences/FirstOrder/DenominatorBound}{124}{exists_cyclotomicChar_pow_sub_one_dvd}.
Lean obtains full residue order from inertia and bounds the factors
separately. Here cyclotomic disjointness gives the residue order, and
the finite group order absorbs the whole product}

The separator \(n_0\) uses only the finite set of base-level systems.
With \(u,h\) fixed, Theorem~\ref{triangle5-uniform-triangle} fixes the
number \(m\) of auxiliary places before their depth. Choose \(\nu\) large enough
that
\[
        (n_0c^2)^{m+1}\mid\ell^\nu,
\]
and then select the auxiliary places at depth $\nu$.  The larger
system set, its residual indicator, and the common Ribet polynomial
may now be constructed.  None is used to choose $\nu$.

In \eqref{ribet4-eigenline-operator}, the two factors of $c$ come respectively from clearing the type
projection and from the integral norm section.  The common Ribet
bound has already paid for both; adding a further $2v(c)$ afterward
would count them twice.

The source-specific algebra is now supplied by
Theorems~\ref{fit5-triangle-fitting}, \ref{ribet5-common-polynomial}
and \ref{first5-local-operator}.  The prime-triangle construction
in Theorem~\ref{triangle5-uniform-triangle} fixes its index set before
the depth and proves the needed triangular conditions using
Theorem~\ref{kummer6-abundance}; its detecting-set bound is
Lemma~\ref{triangle5-detector}.
The old-inertia annihilators and their cost are now supplied by
Theorem~\ref{inertia8-tame-relations} from the stated local data.
The quantitative one-place crystalline bounds and their application
are Theorem~\ref{assembly13-local-budgets}, applied to the
main rows in Corollary~\ref{assembly15-main-local-budgets}.
Integral Hecke membership is Theorem~\ref{hecke14-global-coefficients}.
The local parahoric type and line Frobenius calculations are
\S\ref{parahoric15-section}, with the full ambient
realizations and compatibility supplied by
Theorem~\ref{assembly16-ambient-family}.
The local colength comparison is
Theorem~\ref{local8-local-comparison}; the hypotheses of its
quantitative period application remain separate from the finite
determinant and coefficient arguments.

For the application in the next subsection, the bound is exactly
\[
 B={\rm sel}+2q_0\,{\rm ram}+r_0(4fD_\ell)+E_\ell,
\]
as proved in Corollary~\ref{budget5-exact} from its stated
arithmetic inequalities.  The next subsection combines the resulting
operators \eqref{ribet4-eigenline-operator} without any additional
loss in an individual eigenvalue.

\subsection{Denominator operators for a family of eigenlines}
\label{selmer38-denominator-section}

Here we isolate the final linear algebra in the denominator theorem.
Fix \(\iota:\mathbb C\simeq K\), a finite-dimensional complex space
\(Z\) with basis \(b_1,\ldots,b_d\), and an ambient Hermitian space
with projection \(P_Z\).  Let \(\mathcal Y\) be the set of integral
forms satisfying the required orthogonality to false lifts, and
let \(L_\iota\) denote the integral lattice at \(\iota\).
It is an \(\iota^{-1}(\mathcal O)\)-module.
Let \(\mathcal C\) be the module of diagonal operators \(\Lambda\)
on \(Z\) such that
\[
 \Lambda P_Z(y)\in L_\iota\qquad(y\in\mathcal Y).
\]
It is closed under finite sums and multiplication by scalars
integral at \(\iota\).

Suppose that for each \(a=1,\ldots,d\) there is a diagonal
\(G_a\in\mathcal C\), say
\[
 G_ab_k=g_{a,k}b_k,
 \qquad v(\iota(g_{a,a}))\le B<\infty.
\]
Then a single \(\Lambda\in\mathcal C\) satisfies
\begin{equation}
 v(\iota(\mu_k))\le B\quad(1\le k\le d),\qquad
 |\iota(\det\Lambda)|_\ell\ge\ell^{-dB},
 \label{selmer38-diagonal}
\end{equation}
where \(\Lambda b_k=\mu_kb_k\).
There is no extra factor \(d\) in the individual eigenvalue bound.

If \(d=0\), take the identity. Otherwise for each \(k\) choose an
entry \(a_k\ne0\) of smallest valuation among the
\(\iota(g_{j,k})\). The residue polynomial
\[
 q_k(t)=\sum_{j=1}^d\overline{\iota(g_{j,k})/a_k}\,t^{j-1}
\]
has a unit coefficient before reduction and is nonzero. The infinite
residue field contains a point outside the roots of
\(\prod_kq_k\). Lift it to \(t\in\mathcal O\) and set
\(\Lambda=\sum_{j=1}^d\iota^{-1}(t^{j-1}) G_j\in\mathcal C\).
Its \(k\)-th diagonal entry now has valuation \(v(a_k)\le B\).
Multiplication gives \eqref{selmer38-diagonal}. Since \(\Lambda\) is
diagonal in the given simultaneous Hecke eigenbasis, it preserves
each Hecke eigenspace, including those of dimension greater than one.
The formal argument applies simultaneous
evaluation to linear forms in \(d\) residue variables. The substitution
\((1,t,\ldots,t^{d-1})\) leaves only finitely many values of \(t\) to
exclude. See
\Slink{New/Congruences/FirstOrder/HeckeStrings}{L55-L94}{the integral combination of diagonal entries}
and \Slink{New/Congruences/FirstOrder/DenominatorBound}{L1187-L1210}{its application to the Hecke basis}.

There is one further scalar needed for integral pairings.  Suppose
the integer \(g_*\) has the integral-form pairing property that
\[
 g_*\langle y,z\rangle
       \text{ is integral at }\iota
\]
whenever \(y\) is integral at every place above \(\ell\) and
\(z\in L_\iota\).
Then \(\widetilde\Lambda=g_*\Lambda\) clears both the projected
vectors and their pairings, and
\begin{equation}
 |\iota(\det\widetilde\Lambda)|_\ell
       \ge\ell^{-d(B+v_\ell(g_*))}.
 \label{selmer38-pairing-operator}
\end{equation}
This follows by multiplying each eigenvalue by \(g_*\).
The pairing condition is the stabilizer-denominator assertion
for the integral forms; it is not asserted for an
arbitrary lattice in a Hermitian space.

To match the notation of the denominator theorem, write \(r_0\)
for the rank of the source of this particular lift, and \(q_0\)
for its rank difference.  Theorem~\ref{ribet4-eigenline-reduction}, once its local and common
Ribet inputs are established with the stated bound, supplies the
\(G_a\) above with
\begin{equation}
 B={\rm sel}+2q_0\,{\rm ram}
              +r_0(4fD_\ell)+E_\ell .
 \label{selmer38-local-core}
\end{equation}
The coefficient extraction and integrality on the tested projection are proved in
Theorem~\ref{ribet4-eigenline-reduction}.  The local identities are
Theorem~\ref{first5-local-operator}; the common polynomial is
Theorem~\ref{ribet5-common-polynomial}; and its exact valuation
conversion is Corollary~\ref{budget5-exact}.  Their representation
hypotheses are supplied by Theorem~\ref{assembly16-ambient-family}
and Corollary~\ref{assembly16-local-allowance}. The critical-value
systems at every prime are constructed in
Corollaries~\ref{measure18-positive-point-systems} and~\ref{ep19-all-prime-measures}.
The sharp geometric pairing is Theorem~\ref{sharp20-tested-pairing}.
For the selected twist, \({\rm sel},{\rm ram}\le a_\ell\),
\(1\le r_0\), and \(q_0\le t\).  Thus
\[
 B+v_\ell(g_*)
 \le r_0\bigl(4fD_\ell+(1+2t)a_\ell
                         +E_\ell+v_\ell(g_*)\bigr)
 =r_0K_\ell.
\]
Equation \eqref{selmer38-pairing-operator} proves the required
determinant bound \(\ell^{-dr_0K_\ell}\), while the module property
proves that the same operator clears the projection and
the required pairings.  The subsequent prime summation is the
calculation already given in \eqref{denom37-budget}.

This reconstructs the assembly in
\href{https://github.com/lsernau/grh-lean/blob/72fead102f663d5c7a407964a13dc0cf9d977207/grh/src/New/Congruences/FirstOrder/DenominatorBound.lean}
{\texttt{FirstOrder/DenominatorBound}},
\texttt{exists\_\allowbreak operator\_\allowbreak ellVal\_\allowbreak le\_\allowbreak liftValuationBound} and
\texttt{exists\_\allowbreak operator\_\allowbreak det\_\allowbreak clearingBound}, after the one-eigenline reduction in
Theorem~\ref{ribet4-eigenline-reduction}, which reconstructs the
coefficient and projection part of
\texttt{exists\_\allowbreak linearMap\_\allowbreak eq\_\allowbreak smul\_\allowbreak mem\_\allowbreak integralForms}.

\paragraph{The common denominator bound.}
Theorem~\ref{selmer4-interface-proved} chooses the twist for the finite
family of Selmer data and special-value systems. Corollary~\ref{assembly16-local-allowance} bounds the local terms
for the ambient eigensystems. The operators preserve the lattice of forms
in Proposition~\ref{actions16-integral}.
Theorem~\ref{ribet5-common-polynomial} gives one polynomial for this family,
and Corollary~\ref{budget5-exact} converts its valuation into the
denominator bound. The two estimates for the main and rank-one rows are
Theorems~\ref{assembly15-main-selmer} and~\ref{rankone16-selmer}.

\subsection{Denominators of the lift projections}

For each \(\iota:\mathbb C\simeq\overline{\mathbb Q}_\ell\), the
twisting input supplies one twist \(\theta_\iota\) of modulus prime
to \(\ell\).  Apply it once to the finite union of the main summands
for all lift indices and good eigensystems on \(W_m\), together with
one rank-one summand for every main pair and all the ramified
critical-value systems of \eqref{ramified-critical-height}. Use the
common specialization error \(2^{-\ell}\). Every required power
\(\vartheta=\theta_\iota^j\), \(1\le j\le m\), then has inverse
ramified ratios of family height at most \(C_{\rm crit}\).
The Selmer bound retains the allowance
\[
 a_\ell=(4f+3)r\,v_\ell(g_*)+2^{-\ell},\qquad
 g_*=\prod_{w\ \mathrm{chosen}}|\mathrm{GL}_{rt}(\kappa_w)|,
 \quad t=5r.
\]
The good-system representations control projection onto
\(Z_j=\operatorname{im}(\mathrm{goodLift}(\vartheta,j))\);
the rank-one representations control the corresponding lifts from
\(U(1)\).
\Slink{New/Congruences/FitTwistsExist}{L377-L399}{Simultaneous twist}.

Let \(K_\ell\) be the clearing bound obtained from
\eqref{budget5-specialized-error}, given explicitly below.
For \(Z_j\), the denominator input gives
\(A_\iota\in\operatorname{End}Z_j\) with
\[
 |\iota(\det A_\iota)|_\ell
 \ge\exp\bigl(-(\dim Z_j)rK_\ell\log\ell\bigr).
\]
For every integral \(y\) orthogonal to the false lifts at every split
place off the level, \(A_\iota\pi_{Z_j}y\) is integral at \(\iota\)
and pairs integrally with forms integral at all embeddings above
\(\ell\).  Theorem~\ref{liftlabels20-main-range} verifies the
required finite types, transported eigensystems and full Hecke
polynomials on this range.
Corollary~\ref{liftlabels20-rank-one} verifies the constant line's
original \(X-1\) label and its full polynomial.
This is a denominator estimate on the projection;
an arbitrary abstract subspace of the same dimension would not suffice.
\Slink{New/OneLift/TestedForms}{L406-L421}{Denominator assertion};
\Slink{New/Congruences/FitTwistsExist}{L326-L360}{Lift labels}.

\paragraph{The class-number term in the line estimate.}
For \(Z=\mathbb C\phi\), the rank-one denominator bound is
\(K_\ell\log\ell\). Both test forms \(\Xi,\Xi'\) are integral at every
embedding above \(\ell\). At each split place off the level, put
\(F_w=\operatorname{im}e_{\rm line}\cap\ker H_w\), where \(H_w\) is the
Hecke polynomial at the prescribed lift root. The false-lift condition
gives \(\Xi'\perp F_w\cap\ker\mathcal D\). Corollary~\ref{central20-line-bound}
with \(\beta_\ell=K_\ell\log\ell\) now gives
\[
 |\iota\langle P_Z\Xi,P_Z\Xi'\rangle|_\ell
    \le\exp\bigl((K_\ell+v_\ell(h_1))\log\ell\bigr).
\]
Here \(h_1\) is the number of \(U(1)\) classes. The bound includes
the primes dividing \(h_1\).
\Slink{New/OneLift/HeckeValues/CentralAction}{L272-L344}{The projected line pairing}.

\paragraph{Sum of the local denominator bounds.}
We sum the two local denominator estimates over the rational primes.
Theorem~\ref{selmer4-interface-proved} provides the twist.
Theorems~\ref{first5-local-operator} and~\ref{ribet5-common-polynomial}
give the local operator and the common polynomial.
Corollary~\ref{budget5-exact}, Theorem~\ref{ribet4-eigenline-reduction}
and \eqref{selmer38-pairing-operator} give the coefficient bound,
clear the projection and pair the operators.

Put \(L=\log b\), \(h=r^8\), \(t=5r\), and write
\(\mathcal B=faL^3/(mk)\). The numerator is
\src{New/Reduction/Data/AdmissibleData}{255}{errorUnit} in the formal estimates.
In the following formulas \(b\) is the integral weight itself.  Set
\[
 \mathcal P=\prod_{b-30h^3<j\le b+30h^3,\ j\ge1}j,\qquad
 N_{\rm loss}=(2b)!\,\mathcal P^{h^3}.
\]
The local terms in the denominator theorem are
\begin{align*}
 D_\ell&=10^6\frac mk
       \bigl(b\,v_\ell(M)+v_\ell(N_{\rm loss})\bigr),\\
 a_\ell&=(4f+3)r\,v_\ell(g_*)+2^{-\ell},\\
 E_\ell&=t\,v_\ell(O_*)+
       \bigl(8ft+2+(4t+1)(6th^3+1)\bigr)v_\ell(g_*),\\
 K_\ell&=4fD_\ell+(1+2t)a_\ell+E_\ell+v_\ell(g_*).
\end{align*}
For \(T=N_{\rm cyc}+t+3\), with \(N_{\rm cyc}\) the cyclotomic
conductor and \(h_E\) the class number of \(E\),
Theorem~\ref{odd6-uniform-bound} gives \(O_*=\mathcal X\le h_E T^{24T^5}\).
Here \(D_\ell\) is \texttt{defectBound}. The Lean definitions
\texttt{denominatorError} and \texttt{clearingBound} use the coefficient in
\eqref{budget5-error} and the odd-class integer in \texttt{oddClassBound}.
\Slink{New/Congruences/FitTwistsExist}{L102-L254}{Definitions and local-loss sums}.

For every finite set $F$ of rational primes and positive integer $n$,
$\sum_{\ell\in F}v_\ell(n)\log\ell\le\log n$. Since
$\sum_{\ell\ge1}\ell 2^{-\ell}=2$, it follows that
\begin{equation}
 \sum_{\ell\in F}a_\ell\log\ell\le(4f+3)r\log g_*+2 .
 \label{denom37-twist-sum}
\end{equation}
The bound $|\mathrm{GL}_{rt}(\mathbb F_q)|\le q^{(rt)^2}$ and
$\prod_w q_w=M^f$ give $\log g_*\le f(rt)^2\log M$.
The rank-one estimate in the proof of \eqref{short37-class-count}
gives \(h_E\le(\operatorname{rd}_E\zeta(2))^{2f}\). Each character of
$\operatorname{Gal}(E/\mathbb Q)$ has conductor dividing
$N_{\rm cyc}$, so the conductor--discriminant
formula gives $|D_E|\le N_{\rm cyc}^{2f}$. Hence
\[
 h_E\le (N_{\rm cyc}\zeta(2))^{2f},\qquad
 h_1\le 2^fh_E M^{2f}.
\]
For the second inequality, a norm-one idele in the principal ideal
class has a generator $\alpha$ with $\alpha\bar\alpha$ a real unit.
Modulo the maximal compact and rational norm-one elements, its
class is determined by that unit modulo unit norms. All real-unit
squares are norms, so the kernel has order at most $2^f$.
The index contributed by the principal level is at most
$|\mathcal O_E/M\mathcal O_E|=M^{2f}$.

The admissible-record inequalities used in
Theorem~\ref{analytic20-one-kernel} give
\[
 \begin{gathered}
 x\ge10^4,\qquad L\ge40000,\qquad L\le x^{1/100},\qquad
 x_1\ge x^{10^6},\qquad b\ge x^{10^{12}},\\
 f,N_{\rm cyc}\le x^{13},\quad
 r,t\le x^6,\quad m\le2\sqrt x,\quad
 k\ge x^5/2,\quad \log M\le22L.
 \end{gathered}
\]
Here \(k=r+1-m\) and \(r\ge x^5\), which prove the stated
lower bound for \(k\).  The lower bound for \(L\) follows
from \(\log L\ge10^{12}C_{\rm par}\) and \(C_{\rm par}\ge64\).

These inequalities give \(\log g_*\le22x^{37+1/100}\le x^{38}\)
and \(\log h_E,\log h_1\le x^{30}\). Since \(T\le3x^{13}\) and
\(\log(3x^{13})\le x\), we have
\(\log O_*\le x^{30}+24(3x^{13})^5x\le x^{67}\).
Thus \eqref{denom37-twist-sum} is at most \(7x^{57}+2\le x^{58}\le x_1\).
Since \(h\le x^{48}\), the coefficient of \(v_\ell(g_*)\) in
\(E_\ell\) is at most \(36x^{156}\). The terms of
\(K_\ell+v_\ell(h_1)\) other than \(4fD_\ell\), summed with weight
\(\log\ell\), contribute at most
\[
 3x^6 x^{58}+x^6x^{67}+(36x^{156}+1)x^{38}+x^{30}\le x^{195}.
\]
For the remaining term, $b\ge120h^6$ and $\mathcal P$ has at most
$60h^3$ factors, each at most $2b$. Thus
$\log N_{\rm loss}\le(2b+60h^6)\log(2b)\le5bL$ and
\[
 \sum_{\ell\in F}4fD_\ell\log\ell
 \le4\cdot10^6 f(m/k)(b\log M+5bL)
 \le108\cdot10^6 f(m/k)bL.
\]
Dividing by $\mathcal B=fxbL^3/(mk)$ gives at most
$108\cdot10^6m^2/(xL^2)\le432\cdot10^6/L^2\le1/2$.
Also $k\le r\le x^6$ and $m\le2\sqrt x$ give
$\mathcal B/2\ge b/(4x^{11/2})\ge x^{195}$.
All estimates hold for every admissible record and every finite
\(F\), uniformly in the lift index.  Therefore
\begin{equation}
 \beta_\ell=(K_\ell+v_\ell(h_1))\log\ell,\qquad
 \sum_{\ell\in F}\beta_\ell\le\mathcal B,\qquad
 \sum_{\ell\in F}a_\ell\log\ell\le x_1.
 \label{denom37-budget}
\end{equation}
At the scales of Proposition~\ref{prop:scales}, the two estimates above
give the sharper bound
\[
 \sum_{\ell\in F}\beta_\ell
 \le108\cdot10^6 f(m/k)bL+x^{195}\ll fmbL/k .
\]
Here \(k\le x^6\) and \(b\) dominates every fixed power of \(x\).
The same simultaneous twist supplied before the summation thus
gives the regular family used below.  No further twist is chosen
when changing \(j\) or passing to the line pairing.
\Slink{New/Congruences/FitTwistsExist}{L475-L535}{Assembly of the regular family}.

\subsection{Heights and the same twist at two embeddings}

Use the height bound for a family of local scalars defined in
Section~\ref{sec:det}. Multiplying the single global multipliers adds
their height bounds. For a fixed \(z\ne0\), \eqref{eq:pf} gives
\begin{equation}
 h((z)_\iota)\le B,\quad |\sigma z|\le e^c\ \text{for all }\sigma
                   \quad\Longrightarrow\quad 0\le B+c .
 \label{arith-height-fixed-number}
\end{equation}
\Slink{New/Reduction/Lattices/Heights}{L172-L217}{Product formula}.

The completion forms and their common factors \(\gamma_\xi\) are those
of Theorem~\ref{auxcomplete20-family}.
\Slink{New/Determinant/Twist/LongForms}{L35-L114}{Auxiliary forms and scalar bound}.
At a finite embedding fix \(\xi=\theta_\iota\) in both arguments of the
pairing. It is allowed at \(\widehat\iota\) since its modulus is prime to
\(\ell\). Thus \eqref{eq:paired-determinant-index} and \eqref{arith-index-det}
give
\begin{equation}
 \log|\iota(|\gamma_\xi|^{2n'}\Delta_\xi)|_\ell
       \le (2e_\ell-2nh_\ell)\log\ell .
 \label{arith-integral-det-height}
\end{equation}
Proposition~\ref{prop:lower} sums these signed terms in the product formula.
\Slink{New/Reduction/Lattices/TwistedLattice}{L374-L471}{Integral pairings and their determinants}.
\subsection{The determinant calculation for one lift}

For the height of a single lift set
\[
 L=\log b,\qquad \mathcal A=fmbL^2,\qquad
 \mathcal B=\frac{faL^3}{mk},\qquad
 \mathcal D=\sum_\tau\bigl(s_\infty(\kappa(\tau))-
                       s_{\rm fin}(\kappa(\tau),\tau)\bigr).
\]
The last sum is \(\mathrm{directionAmount}\) in Lean.
Fix \(1\le j\le m\).  Let
\(u_\vartheta:S_j\longrightarrow V_{j,\vartheta}\) be the actual
good single lift, with
\(d_j=\dim S_j\), \(Z_j(\vartheta)=\det(u_\vartheta^*u_\vartheta)\),
and \(P_\vartheta\) the orthogonal projection onto its image.
The equality \(d_j=d_0\) is proved for this inner form in \eqref{target-dimension26-result}.  We keep \(d_j\) throughout the following calculation and substitute that equality at the end.

\paragraph{The comparison operator.}
The specified gluing map \(G_\vartheta\), hook number \(h_j\),
and stabilizer multiple \(g_*\) define
\[
 T_\vartheta=g_*h_j^2G_\vartheta G_\vartheta^* .
\]
Corollary~\ref{gluing20-comparison} proves the following properties
of these maps.
There is a positive definite endomorphism \(U_0\) of \(S_j\) such that
\begin{equation}
 u_\vartheta^*T_\vartheta u_\vartheta=\rho_\vartheta U_0,
 \qquad
 \rho_\vartheta=
 \frac{\mathrm{heckeValueProd}(j,\vartheta)}
      {\mathrm{heckeValueProd}(j,1)}\ne0.
 \label{lift37-comparison-input}
\end{equation}
The operator \(T_\vartheta\) preserves integral forms away from the
modulus of \(\vartheta\) and sends the lift image to forms orthogonal
to the false lifts.  At the trivial twist it satisfies
\begin{equation}
 \|T_1z\|_\sigma\le e^{3\mathcal A}\|z\|_\sigma,\qquad
 \|P_1T_1z\|_\sigma\le\|T_1z\|_\sigma
 \quad(z\in\operatorname{im}u_1)
 \label{lift37-conjugate-contraction}
\end{equation}
for every automorphism \(\sigma\) of \(\mathbb C\).
Here \(\|\cdot\|_\sigma\) means the norm after applying \(\sigma\)
to the algebraic value coordinates.  The second inequality is a
statement about the tested forms and their Hecke conditions.  It
does not follow by commuting an arbitrary \(\sigma\) with the
orthogonal projection.

On the constructed scales the logarithms in
\eqref{eq:local-g20-17} and \eqref{eq:local-g20-32} are at most
\(264fmbL+O(b+x^C)\) for a fixed \(C\), and \(8052fmbL+7x_1\),
respectively. Both are \(O(fmbL)\) uniformly in the step.
The norm proof of Theorem~\ref{gluing20-conjugate-bound} uses the former
as the logarithmic coefficient cost and the latter as the first-factor
cost. Also \(\log(g_*h_j^2)\) is bounded by a fixed power of \(x\).
Thus \(\log\|T_1\|_\sigma\le C_{Q,d}\,fmbL\) for some \(C_{Q,d}>0\)
independent of the step. By \eqref{lift37-conjugate-contraction},
\(\|P_1T_1z\|_\sigma\le\exp(C_{Q,d}fmbL)\|z\|_\sigma\)
for \(z\in\operatorname{im}u_1\).

The explicit $U_0$ and the ratio $|c_1|^2/|c_\vartheta|^2$
are given in \eqref{eq:local-g20-23}, and the false-lift orthogonality
is Corollary~\ref{false20-applications}.
\Slink{New/OneLift/LiftVolumeHeight}{L168-L256}{Actual comparison maps};
\Slink{New/OneLift/LiftVolumeHeight}{L407-L573}{Integrality and size};
\Slink{New/OneLift/LiftVolumeHeight}{L585-L606}{Tested projection}.

\paragraph{Compression and the exact determinant quotient.}
The positive definite pullback makes \(u_\vartheta\) injective.
Write \(\Delta_\vartheta=\det(P_\vartheta T_\vartheta
|_{\operatorname{im}u_\vartheta})\). In the basis transported by
\(u_\vartheta\) the compressed operator is
\((u_\vartheta^*u_\vartheta)^{-1}(u_\vartheta^*T_\vartheta u_\vartheta)\).
Lemma~\ref{lem:compress} therefore gives
\begin{equation}
 Z_j(\vartheta)\Delta_\vartheta=(\det U_0)\rho_\vartheta^{d_j}.
 \label{lift37-det-cancellation}
\end{equation}
At the trivial twist \(\rho_1=1\). Dividing the two identities cancels
the common determinant, giving
\begin{equation}
 \frac{Z_j(1)}{Z_j(\vartheta)}
 =\frac{\Delta_\vartheta}{\Delta_1}\rho_\vartheta^{-d_j}.
 \label{lift37-exact-ratio}
\end{equation}

\paragraph{The two bounds on the compressed determinant.}
At \(\iota:\mathbb C\simeq\overline{\mathbb Q}_\ell\), put
\(\vartheta=\theta_\iota^j\), and let the operator
\(\Lambda_\iota\) from the denominator theorem clear \(P_\vartheta\),
with
\[
 |\iota(\det\Lambda_\iota)|_\ell
       \ge e^{-d_jr\beta_\ell}.
\]
Set \(A_\iota=\Lambda_\iota P_\vartheta T_\vartheta
|_{\operatorname{im}u_\vartheta}\). The comparison operator is
integral and maps lifts to vectors orthogonal to the false lifts.
Thus \(A_\iota\) preserves the integral lift vectors. By
Lemma~\ref{completion21-gauge} their unit ball is the intersection
of the lift space with the integral coordinate ball on the finite
class set, using representatives integral above \(\ell\).
Any eigenvector can be divided by a coordinate of largest
\(\ell\)-adic norm and then has norm one. Its image is integral,
so its eigenvalue has norm at most one. At infinity
\eqref{lift37-conjugate-contraction} gives
\(\|P_1T_1z\|_\sigma\le e^{3\mathcal A}\|z\|_\sigma\) on lift
vectors. Applying this at an eigenvector bounds each conjugated
eigenvalue by \(e^{3\mathcal A}\). Multiplication with algebraic
multiplicities gives
\[
 |\iota(\Delta_{\theta_\iota^j})|_\ell
 \le|\iota(\det\Lambda_\iota)|_\ell^{-1}
 \le e^{d_jr\beta_\ell},\qquad
 |\sigma\Delta_1|\le e^{3d_j\mathcal A}.
\]

Taking the single multiplier \(\Delta_1\) in the height definition
and using \eqref{denom37-budget}, we conclude
\begin{equation}
 h\left(\left(
       \frac{\Delta_{\theta_\iota^j}}{\Delta_1}
                 \right)_\iota\right)
 \le d_j(3\mathcal A+r\mathcal B).
 \label{lift37-compression-height}
\end{equation}
On the constructed scales \(\log|\sigma\Delta_1|\le C_{Q,d}\,d_j fmbL\),
and \(\sum_\ell\beta_\ell\ll_{Q,d}fmbL/k\). With the same multiplier
\(\Delta_1\), these estimates and \(r\le2k\) give, for some \(C'_{Q,d}>0\),
\[
 h\bigl((\Delta_{\theta_\iota^j}/\Delta_1)_\iota\bigr)
       \le C'_{Q,d}\,d_j fmbL .
\]
This proves the determinant and denominator part of
\Slink{New/OneLift/LiftVolumeHeight}{L625-L714}{the compressed-operator estimates}.

\paragraph{The rank-one height bound.}
Fix a main pair \(p=(\nu,z)\), write \(\phi_\vartheta\) for its
normalized rank-one lift and \(P\) for projection onto its line.
In Theorem~\ref{sharp20-tested-pairing} take the fixed auxiliary pair
\(q_2=(\chi_M\upsilon^{-2},2)\). The character \(\chi_M\) has weight
zero and is supported at the chosen places, while \(\upsilon^{-2}\)
has weight \(-2\) and is trivial on the old residue units.
Lemma~\ref{sharp20-empty-row} with \(n=4\le t\) gives an admissible
empty row, ramified at the chosen places. By \eqref{eq:local-s20-9}
and \eqref{measure18-rankone-norm}, its positive test ratio is
\[
 r_\vartheta=\frac{A_{q_2}(\vartheta)}{A_{q_2}(1)}
       =R_{q_2,+1}(\vartheta).
\]
Indeed the adjusted norm divides by \((\mathrm{Nm}\,Q_\vartheta)^3\);
the other rank-four factors are independent of \(\vartheta\) and cancel.
This is the choice in
\Slink{New/OneLift/HeckeValues/TwistedValueHeights}{L870-L884}{the
formal main-pair estimate}. Set
$J_\infty=\sum_\tau s_\infty(\kappa(\tau))$ and
$S_{\rm fin}=\sum_\tau s_{\rm fin}(\kappa(\tau),\tau)$, so that
$\mathcal D=J_\infty-S_{\rm fin}$.

Fix $\iota$ above $\ell$ and take $\vartheta=\theta_\iota^j$.
Apply Theorem~\ref{sharp20-tested-pairing} at $\iota$ and at
$\widehat\iota(z)=\iota(\bar z)$ with this same twist. Denote the
two test forms by $\Xi,\Xi'$. Multiply their inequalities
\eqref{eq:local-s20-30} and divide by
$|\iota(\|\phi_\vartheta\|^2)|_\ell$. Since $r_\vartheta$ is real
and $\langle P\Xi,P\Xi'\rangle=
\langle\Xi,\phi_\vartheta\rangle\langle\phi_\vartheta,\Xi'\rangle/
\|\phi_\vartheta\|^2$, this gives
\[
 \left|\iota\!\left(\frac{c_*\bar c_* r_\vartheta^2}
                              {\|\phi_\vartheta\|^2}\right)\right|_\ell
 \le \ell^{2S_\ell}|\iota\langle P\Xi,P\Xi'\rangle|_\ell
 \le \ell^{2S_\ell} e^{\beta_\ell}.
\]
The last inequality is Corollary~\ref{central20-line-bound} with
the class-number term included in \eqref{denom37-budget}. Both test
forms satisfy its integrality and false-lift conditions. The multiplier
$c_*\bar c_*$ is independent of $\ell$ and $\iota$, and its conjugates
have modulus at most $e^{2\mathcal B}$ by \eqref{eq:local-s20-29}.
Summing with \eqref{eq:local-s20-34} and \eqref{denom37-budget} yields
\[
 h\bigl((r_\vartheta^2/\|\phi_\vartheta\|^2)_\iota\bigr)
       \le 3\mathcal B+S_{\rm fin}.
\]
The rank-one norm identity gives
$\mathrm{ratio}_p(\vartheta)^{-1}=
(\mathrm{Nm}\,Q_\vartheta)^{2z-1}\|\phi_1\|^2/\|\phi_\vartheta\|^2$.
The norm of the modulus is prime to \(\ell\). The tame power of
\(q_2\) is \(1\), so \eqref{ramified-critical-height} bounds the
height of \((r_\vartheta^{-2})_\iota\) by \(2C_{\rm crit}\), and
Corollary~\ref{sharp20-norm-height} bounds the height of
\(\|\phi_1\|^2\) by \(\mathcal B-J_\infty\).
Multiplying the three height witnesses gives
\begin{equation}
 h\left(\left(\mathrm{ratio}_p(\theta_\iota^j)^{-1}\right)_\iota\right)
 \le 4\mathcal B+2C_{\rm crit}-\mathcal D.
 \label{lift37-main-pair-height}
\end{equation}
For the constructed scales retain the individual costs in the same
calculation. The sum of the \(\beta_\ell\) is \(O(fmbL/k)\).
Equation~\eqref{eq:local-s20-29} bounds \(\log|\sigma c_*|\) by
\(fmb/k+3x^{34}\); the proof of Corollary~\ref{sharp20-norm-height}
bounds the norm error by \(x^{33}+8f\). These costs and \(2C_{\rm crit}<2\) are \(O(fmbL/k)\)
on the scales of Proposition~\ref{prop:scales}. Consequently the left side of
\eqref{lift37-main-pair-height} is at most \(-\mathcal D+O(fmbL/k)\).

The formal proof estimates the projected pairing and the reciprocal
product of the two test values separately. The line projection above
combines their finite-place bounds before taking heights.
\leanref{\src{New/OneLift/HeckeValues/TwistedValueHeights}{700}{exists_isTestForm_le_norm_inner_trivialLift},
\src{New/OneLift/HeckeValues/TwistedValueHeights}{860}{heightLe_inv_ratio}}

\paragraph{Counting the critical-value factors.}
Here is the exact counting that turns these inputs into the Hecke
product bound.  In the three exchange products, the main character
has points
\[
 1\le z\le z_*=\frac{7m}{2}+\frac k2,
\]
and the two auxiliary characters have points up to \(m\) and
\(m/2\). Since \(k=r+1-m\) and \(6m+1\le r\) on the constructed
scales, \(z_*=(r+6m+1)/2\le r<t\). The interval \(7m/2<z\le z_*\)
contains \(k/2\)
main pairs; all the other \(7m/2+m+m/2=5m\) factors are
ramified pairs.  Both \(m\) and \(k\) are even.  Cancelling the
untwisted factors in the definition of \(\mathrm{heckeValueProd}\)
therefore gives
\[
 \rho_\vartheta
 =(\mathrm{Nm}\,Q_\vartheta)^e
   \left(\prod_{\text{\(k/2\) main pairs}}\!
                   \mathrm{ratio}_p(\vartheta)
         \prod_{\text{\(5m\) ramified pairs}}\!
                   \mathrm{ratio}_q(\vartheta,s_q)
   \right)^2
\]
for a fixed integer \(e\).  The main-pair weight inequalities are
those of the prescribed exchange character; these intervals are
independent of \(\vartheta\).  At the selected embedding, every
integer power of \(\mathrm{Nm}\,Q_{\theta_\iota}\) has norm one
because that norm is prime to \(\ell\).  It costs zero in the
height bound. The \(5m\) ramified factors have the old tame powers
\(j,j,-j\) in \eqref{eq:local-g20-47}, and each costs at most
\(C_{\rm crit}\) by \eqref{ramified-critical-height}. Apply
\eqref{lift37-main-pair-height} to the \(k/2\) main factors and square
the product to obtain
\begin{equation}
 h\bigl((\rho_{\theta_\iota^j}^{-1})_\iota\bigr)
       \le k(4\mathcal B-\mathcal D)+(2k+10m)C_{\rm crit} .
 \label{lift37-hecke-height}
\end{equation}
\Slink{New/OneLift/HeckeValues/TwistedValueHeights}{L969-L1090}{The three products and their index sets}.

\paragraph{The height bound for one lift.}
Combining \eqref{lift37-exact-ratio},
\eqref{lift37-compression-height} and
\eqref{lift37-hecke-height} yields
\[
 h\left(\left(\frac{Z_j(1)}
                    {Z_j(\theta_\iota^j)}\right)_\iota\right)
 \le d_j\bigl(3\mathcal A+(r+4k)\mathcal B
                      +(2k+10m)C_{\rm crit}-k\mathcal D\bigr).
\]
On the constructed scales each of the \(k/2\) main pairs instead
costs \(-\mathcal D+O(fmbL/k)\), before the outer square, and
\(10mC_{\rm crit}\le10m\). The compressed determinant costs \(O(d_j fmbL)\).
Thus
\begin{equation}
 h\left(\left(\frac{Z_j(1)}{Z_j(\theta_\iota^j)}\right)_\iota\right)
 \le d_j\bigl(-k\mathcal D+O(fmbL)\bigr).
 \label{lift37-single-height}
\end{equation}
Here \(d_j=D\) by \eqref{target-dimension26-result}, and
\(mk\mathcal D=\mathcal A\) in the notation of Section~\ref{sec:det}.
Since \(fm^2bL\le4faL\), this is \eqref{eq:singleheight}.
For each finite embedding \(\iota\), Theorem~\ref{chain20-factorization}
uses the powers \(\theta_\iota^j\), \(1\le j\le m\), of one chosen
twist and contributes the scalar bounded in \eqref{eq:chain}.
Section~\ref{sec:det} applies the product formula to the completed
untwisted wedge, with both finite losses computed for this twist.
Theorem~\ref{thm:arith} then yields the prime-sum inequality.
\leanref{\src{New/Determinant/Twist/LongForms}{180}{heightLe_chainDeterminant_one_div},
\src{New/Reduction/MainInequality}{87}{star_inequality}}
 
\clearpage
\appendix
\section{Classical theorems and the formal sources}\label{full:formal}
\label{blueprint15-section}
\label{ref18-status-section}
\label{ref20-section}
\label{audit24-end}
\label{close18-frontier}
\label{close19-frontier}
\label{close20-frontier}
\label{close21-frontier}
\label{close22-frontier}
\label{close23-frontier}
\label{close24-frontier}

Parts~\ref{part:criterion} and~\ref{part:arithmetic} give the
deduction of Theorem~\ref{thm:grh}. Parts~\ref{part:periods}--\ref{part:height}
prove the estimates used there.
These sections use the notation local to each calculation. In the determinant
calculation, for example, \(R\), \(A\), and \(d_0\) denote respectively the
signed remainder \(S\), the leading term \(\mathcal A\), and the dimension
\(D\) of Section~\ref{sec:det}. The scalar used in both Gram determinants
is fixed before the basis is completed.

At rank \(r\), the two primitive finite types give a cuspidal base
change by Harris--Labesse \cite[Theorem~2.2.2]{harrislabesse}.
Section~\ref{full:traces} applies the multiplicity formula for this
simple generic parameter on pure inner forms \cite[Theorem~1.7.1]{kmsw}.
The formal trace comparison for the same levels and weights is
\src{Lib/Adelic/TraceFormula/TraceComparison}{665}{trace_comparison}.
For the transfer of spectral data to Galois representations, Shin's
construction gives classical background \cite{shin}. The proof here
uses the attachment for the specified forms in Section~\ref{full:representations},
including local conditions at the coefficient prime. The corresponding
formal result is
\src{Lib/GaloisRep/Main/AllRanks}{792}{Isotypic.attached_galRep}.

The period calculation in Section~\ref{full:vacuum} uses the
Chowla--Selberg formula at a specified root, formalized in
\src{Lib/CM/ChowlaSelberg}{696}{CMLattice.chowla_selberg}.
Kings and Sprang prove integrality of regularized critical Hecke
values after division by their periods. At ordinary primes they
construct a \(p\)-adic measure interpolating these values
\cite{kingssprang}. Section~\ref{full:values} proves the required
normalization and endpoint estimate for the character families used
here at all coefficient primes. Two identities from
Siegel--Weil theory have different uses. The weighted class sum in
\src{Lib/SiegelWeil/Mass}{181}{classSum_card_norm_one_eq_mass}
fixes the mass in the definite norm. The reproduction identity in
\src{Lib/SiegelWeil/Reproduction}{401}{reproducing_formula_modKernel}
expresses convolution with a holomorphic coefficient through values of
theta lifts to a definite group. The normalization and lattice estimates
for that passage are supplied in Section~\ref{full:gluing}.
At the primes of the coefficients,
the comparison with the integral period lattice uses
\src{Lib/PadicHodge/Kisin/FrameTheorem}{942}{mem_kisinModule_iff_crysForms}.
The global reciprocity law for a principal idele enters the construction
of the auxiliary characters in Section~\ref{full:selmer}. The principal
idele of a totally positive element has trivial Artin image by
\src{Lib/ClassField/Global/ArtinReciprocity}{532}{artinMap_principalIdele_eq_one_of_isTotallyPositive}.

\paragraph{The interval and determinant formulations.}
In the earlier account, an upper estimate for a character sum on
arbitrarily large intervals is converted into zero exclusion by separating
poles of its transform. This belongs to the line of work of Landau and
Tur\'an on oscillations of prime-counting remainders \cite{widder,turan}.
In Parts~\ref{part:criterion} and~\ref{part:arithmetic} the estimate holds
at every sufficiently large cutoff. The quadratic twist is what permits
the shorter residue argument. The shared numerical feature is the choice
\(m\asymp\sqrt{x}\). In the interval calculation the competing errors
have sizes \(x/m\) and \(m\). In \eqref{eq:rb} the gain is the explicit
factor \(1/m\) after the common leading term of the two determinants
has cancelled.

In Section~\ref{full:cyclotomic}, the refined Coates--Sinnott
theorem computes the parity component of a Fitting ideal
\cite{greitherpopescu}. Ferrero--Washington verifies its Iwasawa
\(\mu=0\) hypothesis for the abelian fields used here \cite{ferrwash}.
At \(2\) we use the classical Stickelberger ideal
\cite[Theorem~6.10]{washingtoncyclo}. The formal proof uses the
prime-field valuation of Gauss sums \cite{blache} and Kolyvagin derivatives
of Jacobi sums at large primes, as in Rubin's construction for
Gauss sums \cite{rubingauss}.

\paragraph{References to the Lean proof.}
Each numbered theorem, lemma, proposition and corollary with a proof has
a Lean citation at the end of that proof. A citation marked
\emph{formal context} gives the source passage for the surrounding
argument or the formal conclusion in which the calculation is used.
Several intermediate lemmas in the prose break up a single formal
argument and have no separately named Lean counterpart. Each link points to the cited lines in a fixed revision of the source.
The readable Lean project \cite{lean} contains the background results in
\nolinkurl{grh/src/Lib/} and the proof in \nolinkurl{grh/src/New/}.
Its main statements and their proofs are collected in
\Slink{Statements}{L1}{\nolinkurl{grh/src/Statements.lean}} and
\Slink{Main}{L1}{\nolinkurl{grh/src/Main.lean}}.
Sutherland reports the kernel and axiom checks for this revision
\cite{sutherland}.

\begingroup
\small
\phantomsection
\endgroup
\end{document}